\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{fancyhdr,booktabs,longtable,array,tabularx,graphicx,mathrsfs}
\usepackage[expansion=false]{microtype}
\DeclareMathAlphabet{\mathsf}{T1}{lmss}{m}{n}

\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue,linkcolor=blue,citecolor=blue,
            urlcolor=blue,filecolor=blue,linktoc=all,bookmarksdepth=3,bookmarksnumbered=true,
            pagebackref=true]{hyperref}
\renewcommand*{\backrefalt}[4]{\ifcase #1 Not cited.\or
  Cited on page~#2.\else Cited on pages~#2.\fi}
\makeatletter
\let\rh@tocpart\l@part
\renewcommand*{\l@part}[2]{\rh@tocpart{#1}{#2}}
\newcommand*{\l@references}[2]{\rh@tocpart{#1}{#2}}
\providecommand*{\toclevel@references}{0}
\renewcommand\part{%
  \if@noskipsec\leavevmode\fi
  \par\nobreak\addvspace{2.5ex}\nobreak
  \@afterindentfalse\secdef\@part\@spart}
\long\def\@part[#1]#2{%
  \def\@currentlabelname{#1}%
  \ifnum\c@secnumdepth>\m@ne
    \refstepcounter{part}
  \fi
  {\parindent\z@\raggedright\interlinepenalty\@M\normalfont
    \ifnum\c@secnumdepth>\m@ne
      \Large\bfseries\leavevmode%
      \addcontentsline{toc}{part}{\thepart\hspace{1em}#1}%
      \partname\nobreakspace\thepart\quad
    \else
      \leavevmode\phantomsection%
      \addcontentsline{toc}{part}{#1}%
    \fi
    \Large\bfseries #2\markboth{}{}\par}%
  \nobreak\vskip 1ex\@afterheading}
\renewcommand*{\l@subsection}{\@dottedtocline{2}{1.5em}{3.4em}}
\renewcommand*{\l@subsubsection}{\@dottedtocline{3}{4.9em}{4.2em}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newenvironment{papertable}[1]{%
  \begin{center}\begin{minipage}{\linewidth}\centering\normalfont
  \refstepcounter{table}\textbf{Table \thetable.} #1\par\smallskip
}{\par\end{minipage}\end{center}}
\newcommand{\sectionopening}[1]{#1\par\smallskip}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\papertitle}{Simple Critical Zeros in Level-One Automorphic Families}
\newcommand{\paperauthor}{Baiying Liu}
\title{\papertitle}
\author{\paperauthor}
\date{}
\hypersetup{pdftitle={\papertitle},pdfauthor={\paperauthor}}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ind}{\mathbf1}
\numberwithin{equation}{section}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Rea}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\allowdisplaybreaks[1]
\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
We study the zeros of standard \(L\)-functions of level-one
Hecke--Maa\ss{} cusp forms on \(\mathrm{GL}_n\) over \(\mathbb Q\).
For fixed \(n\ge2\) we count each form once in a dilated spectral
region \(T\Omega\) and its zeros up to height \(T\) with multiplicity.
As \(T\to\infty\), the lower limiting family proportions of simple
zeros on the critical line and of distinct zeros exceed \(42.5205\%\)
and \(68.416\%\), respectively. The latter bound holds even when
each pair of zeros reflected across the critical line is counted once.

We estimate prime sums with natural weights and use the singular
values of a triangular operator to count distinct zeros.
For individual forms with spectral parameters of size \(O(T)\),
the proportion of distinct zeros is at least \(0.88365/n-o(1)\)
uniformly. For almost all forms in \(T\Omega\), the proportion
of simple zeros on the critical line exceeds
\(c/\sqrt{\log(2n)}\) for an absolute \(c>0\).
\end{abstract}
\tableofcontents

\section{Introduction}\label{ax28u:natural}

In this section, we compare the proportions of simple critical
zeros and distinct zeros for level-one Hecke--Maa\ss{} forms.
We specify the spectral measures in Section~\ref{sec:normalizations}
and explain the role of Fourier support in Section~\ref{sec:outline}.

Let \(F\) be a level-one Hecke--Maa\ss{} cusp form of degree
\(n\ge2\) and \(L(s,F)\) its standard \(L\)-function
\cite{Goldfeld}. Let \(\mathcal Z(T,F)\) be the set of distinct
zeros of the completed function \(\Lambda(s,F)\) with \(|\Im s|\le T\). For
\(m_F(\rho)=\operatorname{ord}_{s=\rho}\Lambda(s,F)\), put
\[
 \begin{gathered}
 N(T,F)=\sum_{\rho\in\mathcal Z(T,F)}m_F(\rho),\qquad
 N_{\rm d}(T,F)=\#\mathcal Z(T,F),\\
 N_0(T,F)=\#\{\rho\in\mathcal Z(T,F):
      \Rea\rho=1/2,\ m_F(\rho)=1\}.
 \end{gathered}
\]

To separate multiplicity from location, write \(M_j\) for the number of distinct locations of
order \(j\) in this range and \(M_{j,\mathrm{off}}\) for the
number of these off the critical line. Suppressing \(T,F\), we have
\[
 N-N_0=M_{1,\mathrm{off}}+\sum_{j\ge2}jM_j,\qquad
 N-N_{\rm d}=\sum_{j\ge2}(j-1)M_j .
\]
Even if every zero lies on the critical line, both sums over
\(j\ge2\) remain to be estimated. We bound these quantities
on average over the forms, without assuming a Riemann hypothesis.

For \(n\ge2\) take an orthonormal basis of cuspidal Hecke
eigenforms on
\[
 X=\mathrm{SL}_n(\mathbb Z)\backslash\mathrm{SL}_n(\mathbb R)/
        \mathrm{SO}(n).
\]
For even \(n\) we include both reflection types,
corresponding to the trivial character and the determinant
on \(\mathrm O(n)\). The corresponding
standard \(L\)-functions are those of \(\mathrm{GL}_n\) over
\(\mathbb Q\) with trivial central character. Let \(t_F\) be the
vector of imaginary parts of the Langlands parameters at infinity.
For a compact permutation-invariant set \(\Omega\) of positive
volume and null boundary in \(\sum_j t_j=0\), put
\[
 \mathcal F_\Omega(T)=\{F:t_F\in T\Omega\}.
\]
In the following two proportions, the sums run over
\(\mathcal F_\Omega(T)\) with each form counted once,
\[
 \kappa_n=\liminf_{T\to\infty}
       \frac{\sum_F N_0(T,F)}{\sum_F N(T,F)},\qquad
 \kappa_n^{\rm d}=\liminf_{T\to\infty}
       \frac{\sum_F N_{\rm d}(T,F)}{\sum_F N(T,F)} .
\]
The degree is fixed in the limit in \(T\). A common zero of
two forms is counted separately for each of them.

\begin{theorem}[Natural proportions]\label{ax28u:thm}
Put
\[
 b_n=1-\max_{\substack{0\le s\le n\\s\ {\rm even}}}
             \frac{s(n-s)}{n^2},\qquad
 C(b)=\frac b2+\frac1{\sqrt2}\cot\frac b{\sqrt2}.
\]
For every \(n\ge2\),
\begin{equation}\label{ax28u:kappa}
 \kappa_n\ge 2-C(b_n)>1/n,\qquad
 \kappa_n^{\rm d}\ge 1/C(b_n)>12/19.
\end{equation}
In particular \(\kappa_n\ge 2-C(3/4)>5/12\).
\end{theorem}

The uniformity in Theorem~\ref{ax28u:thm} follows from
\(s(n-s)\le n^2/4\), whence \(b_n\ge3/4\). For a single form, separating the logarithms of
prime powers below \(T^{1-\epsilon}\) gives support only up to
\(1/n\) on the scale \(n\log T\). The central term in the second
moment is then at least \(n\) for a probability density, by
Cauchy--Schwarz. By averaging over \(F\) we can estimate the
off-diagonal terms for the primes up to \(T^{nb}\) for every
fixed \(b<b_n\). The resulting bound for simple critical zeros
is positive uniformly in the degree.

The uniform estimates can be sharpened. For the distinct count
we can even identify a zero with its reflection in the critical
line. Let \(N_{\rm orb}(T,F)\) count the orbits of the distinct
locations under \(\rho\mapsto1-\bar\rho\). By the functional
equation the off-line locations occur in pairs of equal
multiplicity. Thus
\[
 N-N_{\rm orb}=\sum_{j\ge2}(j-1)M_j+
                         \frac12\sum_{j\ge1}M_{j,\mathrm{off}} .
\]
A double zero on the line and a reflected pair of simple
zeros each contribute one to this difference. Write
\[
 \kappa_n^{\rm orb}=\liminf_{T\to\infty}
       \frac{\sum_F N_{\rm orb}(T,F)}{\sum_F N(T,F)} .
\]

\begin{theorem}[Uniform lower bounds]\label{ax28z:thm}
For every \(n\ge2\),
\[
 \kappa_n>0.425205,\qquad
 \kappa_n^{\rm d}\ge\kappa_n^{\rm orb}>0.68416 .
\]
\end{theorem}
The first version of this paper \cite[Theorem~1.2]{Lfirst}
gave \(42.5\%\) for simple critical zeros and \(68.40\%\)
for reflection orbits. Theorem~\ref{ax28z:thm} increases these
uniform bounds by \(0.0205\) and \(0.016\) percentage points,
respectively. The degree-dependent estimates in
Table~\ref{ax28aa:comparison} are unchanged.

Each orbit contributes at least two to \(N\) unless it consists
of a simple critical zero. Consequently
\[
 N_0\ge 2N_{\rm orb}-N,\qquad
 \kappa_n\ge 2\kappa_n^{\rm orb}-1>0.368 .
\]
The stronger bound \(\kappa_n>0.425205\) follows from
Proposition~\ref{ax28ce:result}.

To count simple critical zeros we separate the positive eigenvalues
of the operator in the explicit formula into three ranges.
The trace inequality involves a second Hermitian operator.
We choose its coefficients separately for prime shifts with
different endpoints. This improves the mean square for one
or two successive shifts. In Section~\ref{ax28ce:variation}
we retain the forward shifts on the last interval and cancel
the fourth moment joining the two ends before estimating the
remaining integrals.

For the orbit estimate we invert
a triangular operator and study its singular values on two
reflected intervals. The use of a common subspace on the
two intervals gives more than \(68.1309\%\) at support
\(3/4\). To pass to \(68.416\%\), we use the full spectral
projection above the singular value threshold.
In Lemma~\ref{ns:jointbound} a third diagonal integral lets
us bound both triangular parts of the operator in the same
quadratic form. The two estimates share a calculation of translated step
functions in Lemma~\ref{ax28gt:transfer}. We select the prime
according to the sum of its displacement and the input coordinate.
This reduces both the square of the omitted sum and its pairing
with the full sum. We compute the pairing before applying
Cauchy--Schwarz on short subintervals of the intermediate
variable. For simple critical zeros the extension of the
quadratic weight to the first interval produces a term
with the same two prime factors as the correction from
the functional equation. We add their vector coefficients
before taking the norm in Lemma~\ref{ax28ga:apply}.
For the orbit estimate we select the prime on
a longer interval in the terms containing \(M_0-I_-\).
This permits us to combine the quadratic and higher powers
before estimating their common factor in \eqref{ax28vo:markcost}. We retain the square in the
variance estimate and bound the mixed fourth moment in
the same eigenbasis. The final comparison reduces to
positivity of three polynomials of degree at most four.

It suffices
to bound the sum of the squared singular values truncated
at one on the block joining two intervals of length \(7/500\).
A prime of displacement above \(3/4\) occurs at most once
in each product in the inverse. A cubic polynomial in the
short translations removes the multiplicity coming from its
possible positions. This permits the use of the translation
estimate for both zero counts. In Lemma~\ref{ax28vo:corner}
we separate the primes according to size and evaluate the signed
mixed terms for products of two through five primes. We then enlarge the
central square in the fourth moment. A linear combination of the
trace inequalities eliminates two unknown traces and reduces the
comparison to the smallest possible rank in Lemma~\ref{ns:rank}.

Up to total displacement \(3/4\) we use the diagonal
estimate of Lemma~\ref{ax28tri:gram}. For shifts of
opposite signs we regroup the Hecke products in
Lemma~\ref{ax28pe:mean}. This gives
\(\kappa_n>0.42181675\) in Proposition~\ref{ax28ce:base}.

In Theorem~\ref{ax28z:thm} we use \(c=3/4,\ b=c+\delta\), with
\[
 (\delta,b)=
 \begin{cases}
 (9/800,0.76125)&\text{for simple critical zeros},\\
 (7/500,0.764)&\text{for reflection orbits}.
 \end{cases}
\]
For \(u,v\in[0,b]\), the inequality \(u-v>c\) implies
\((u,v)\in[c,b]\times[0,\delta]\). We estimate one triangle
of this rectangle directly. On the other, two logarithmic
derivative identities give the factorization in
Lemma~\ref{ax28ce:factor}.

Summing over the prime divisors of one factor leaves a short
prime sum on \([0,\delta]\). A weight in the intermediate
variable relates its fourth moment to the second moment of
the longer factor.
The fourth moment identity of Lemma~\ref{ax28vh:identity}
controls both triangular restrictions of the test operator
by its norm on the whole rectangle.

Simultaneous translation
\((u,v)\mapsto(u+t,v+t)\) preserves \(u-v\). The estimate
therefore involves integrals along the diagonals of two kernels.
Lemma~\ref{ax28rt:contraction} bounds both integrals by
one quadratic form. We also average the translated coefficient
of the selected prime in \eqref{ax28gt:F}. This reduces the
variation in the longer factor and the error in moving
the prime from one factor to the other.
Proposition~\ref{ax28ga:test} gives the singular value
inequality, and Proposition~\ref{ax28ce:result} proves
the first assertion of Theorem~\ref{ax28z:thm}.

For the degree-dependent refinements
in Table~\ref{ax28aa:comparison} we combine the larger
support in Theorems~\ref{ax28x:result} and~\ref{ax28tri:main}
with the functional equation in Section~\ref{ax28dg:section}.
A feature of the reflected sums is that the mixed term for
two lengths depends on their sum. This allows one length
to exceed the limit for a single square. We use several
pairs of lengths simultaneously in Proposition~\ref{ax28ml:combined}.

\paragraph{Earlier work.}
Selberg \cite{Selberg} proved that a positive proportion of the
zeros of the Riemann zeta function lie on the critical line.
Levinson \cite{Levinson} and Conrey \cite{Conrey} obtained more
than one third and more than two fifths, respectively. Bui, Conrey and Young \cite{BCY} and Pratt, Robles,
Zaharescu and Zeindler \cite{PRZZ} improved these bounds.
For the bound of more than two thirds see \cite{AF,Claude}.
 Montgomery \cite{Montgomery} used the pair
correlation of the zeros to show, on the Riemann hypothesis, that
at least two thirds of them are simple. See also \cite{CGG}.

For families of \(L\)-functions, averages of the explicit formula
with test functions of restricted Fourier support were introduced
in the study of low-lying zeros \cite{ILS}, in connection with
the symmetry types of Katz and Sarnak \cite{KS}. See also
Hughes and Rudnick \cite{HR}.

Averages of
Hecke eigenvalues over families of Hecke--Maa\ss{} forms on
\(\mathrm{SL}_n(\mathbb Z)\) and their low-lying zeros are studied
in \cite{ST,MT}, and for \(n=3\) by the Kuznetsov formula in
\cite{Blomer,GK}. The families of \cite{B,C,L} and of this paper
are counted by the spherical Weyl law \cite{Muller,LV,LM,FM}.

\paragraph{The critical line and multiplicities.}
Claim~4.1 of \cite[p.~9]{GLNnotes} formulates a Riemann
hypothesis for standard and Rankin--Selberg \(L\)-functions.
Appendix~A of \cite{GLNnotes} identifies the corresponding
Lean declaration in \cite[lines~132--137]{GLNrepo}. The notes
report the claim without verifying its proof. The standard case includes
the representations considered here, without an algebraicity
condition. Indeed, the central character is trivial and the
polar multiset in \cite[(4.1)]{GLNnotes} is empty for a
cuspidal representation of degree \(n\ge2\).

Under this assertion \(M_{j,\mathrm{off}}=0\) for every \(j\)
and \(N_{\rm orb}=N_{\rm d}\). The deficits \(N-N_0\) and \(N-N_{\rm d}\)
would then be precisely the two sums over multiple zeros
at the beginning of this section. Claim~4.1 gives no estimate
for either sum.
Theorems~\ref{ax28u:thm} and~\ref{ax28z:thm} are independent
of Claim~4.1 and its proposed proof.

\paragraph{Comparison of the percentages.}
The first two pairs of columns in Table~\ref{ax28aa:comparison}
give the natural proportions of Axiom Math
\cite[Table~1]{B}, \cite[Theorem~1.1 and the table following
Corollary~1.2]{C}, and of the author \cite[Theorem~1.3]{L}.
The last pair follows from Proposition~\ref{ax28x:tableprop}.

In the last column we give the lower bound for \(100\kappa_n^{\rm orb}\),
which also holds for \(100\kappa_n^{\rm d}\).
For the comparison in degree two, take \(t_F=(r,-r)\) up to
permutation, with \(T\le r\le2T\), and include both parities.
In degree three take \(\Omega\) disjoint from the walls.
Our bounds hold for every \(\Omega\) specified above.

\begin{papertable}{Lower bounds for the two zero proportions in percent}\label{ax28aa:comparison}
\small
\setlength{\tabcolsep}{4.1pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
&\multicolumn{2}{c}{Axiom Math}
&\multicolumn{2}{c}{Liu \cite[Table~1]{L}}
&\multicolumn{2}{c}{This paper}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(lr){6-7}
\(n\)&Simple critical&Distinct&Simple critical&Distinct&Simple critical&Distinct\\
\midrule
2&86.688392&93.375172&86.761819&93.435119&67.3012&81.6105\\
3&81.530203&91.315489&82.633733&91.392798&60.1934&76.4632\\
4&28.747331&63.094645&36.6910&68.7362&58.4738&75.1444\\
5&4.805296&36.332568&7.03229&41.0486&53.3099&73.1892\\
6&1.784354&28.390682&2.14742&31.3496&50.8677&72.1730\\
7&0.678640&21.622157&1.21464&27.5474&49.1027&71.3523\\
8&0.257526&16.241141&0.699447&24.4449&48.7510&71.3382\\
10&0.033969&8.846819&0.177490&18.2921&48.3342&71.1064\\
16&0.000021&1.212090&\(4.62710\cdot10^{-4}\)&5.60936&44.3824&69.2436\\
32&\(6.97330238\cdot10^{-16}\)&0.004837&\(3.88273\cdot10^{-13}\)&0.159226&42.8057&68.4714\\
\bottomrule
\end{tabular}
\end{papertable}

For \(4\le n\le32\) both percentages improve on the earlier
family bounds. See Table~\ref{ax28x:tab} and
\cite[Tables~1 and~8]{L}.
In degree four the simple critical percentage increases from
\(36.6910\%\) to \(58.4738\%\). In degree five it increases from
\(7.03229\%\) to \(53.3099\%\). In degree six it still exceeds
\(50\%\), compared with \(2.14742\%\) in \cite[Table~1]{L}.

The corresponding bounds for distinct zeros increase from
\(68.7362\%\) to \(75.1444\%\) in degree four and from
\(41.0486\%\) to \(73.1892\%\) in degree five. By
Table~\ref{ax28x:tab} the bound for reflection
orbits exceeds \(75\%\) through degree four and \(70\%\)
through degree eleven, and again in degrees thirteen and fourteen.
For large \(n\), \cite[Theorem~1.3]{L} bounds
\(-\log\kappa_n\) by \(O(n\log n)\), and
\cite[Corollary~1.2]{L} gives
\(-\log\kappa_n^{\rm d}\le\log n+\log(5/4)+O(1/n)\).
Theorem~\ref{ax28z:thm} bounds both by absolute constants.

In degrees two and three the estimates in \cite{B,L} are stronger
for the specified families. The proof in \cite[Section~4]{L}
combines an inequality on five consecutive ordinates with the
estimates of \cite[(3.7) and Theorem~A.14.1]{B}. These allow
\(b<3/2\) in degree two and \(b<4/3\) in degree three.
The estimate in Section~\ref{ax28x:main} reaches each fixed
\(b<1\). The holomorphic degree-two family of \cite{B,L} is
outside the scope of the present paper.

\paragraph{Distinct zeros of individual forms.}
The triangular inverse also gives an estimate without averaging
over forms. For \(A>0\) write
\[
 d_n(A)=\liminf_{T\to\infty}
 \inf_{\max_i|t_{i,F}|\le AT} n\,\frac{N_{\rm orb}(T,F)}{N(T,F)} ,
\]
where the infimum is over the level-one forms specified above.

\begin{theorem}[Distinct zeros of an individual form]\label{ax28uo:main}
For every fixed \(A>0\) and \(n\ge2\) we have
\begin{equation}\label{ax28uo:uniform}
 d_n(A)>D_n,\qquad
 D_n\ \text{as in Table~\ref{tab:individualcomparison}} .
\end{equation}
In particular, \(d_n(A)>0.88365\) for all \(n\ge2\),
\(d_n(A)>0.93\) for \(n\ge6\), and \(d_n(A)>15/16\)
for \(n\ge20\).

For a fixed form \(F\), put \(b=1/n\). Then
\begin{equation}\label{ax28uo:fixed}
 \liminf_{T\to\infty}\frac{N_{\rm orb}(T,F)}{N(T,F)}
 \ge b-\sum_{j\ge1}\frac{j!\,b^{2j+1}}{(2j+1)!}
 =\frac1n-\frac1{6n^3}-\frac1{60n^5}+O(n^{-7}) .
\end{equation}
The estimate for fixed \(F\) can be sharpened to
\begin{equation}\label{ax28iv:intro}
 \liminf_{T\to\infty}\frac{N_{\rm orb}(T,F)}{N(T,F)}
 \ge \frac1n-\frac1{12n^3}
       -\frac{0.02674313}{n^4}+O(n^{-13/3}),
\end{equation}
where the implied constant is absolute.
\end{theorem}

\begin{papertable}{Uniform lower bounds for \(d_n(A)\) in the two versions}\label{tab:individualcomparison}
\small
\setlength{\tabcolsep}{8pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}lrrr@{}}
\toprule
Degree \(n\)&\cite[Theorem~1.3]{Lfirst}&This paper \(D_n\)&Increase\\
\midrule
\(2\)&0.8832&0.88365&0.00045\\
\(3\)&0.91&0.91369&0.00369\\
\(4\)&0.91&0.92414&0.01414\\
\(5\)&0.91&0.92866&0.01866\\
\(6,7\)&0.91&0.93092&0.02092\\
\(8,9\)&0.91&0.93320&0.02320\\
\(10\)--\(12\)&0.91&0.93427&0.02427\\
\(13\)--\(15\)&0.91&0.93503&0.02503\\
\(16\)--\(19\)&0.93&0.93538&0.00538\\
\(n\ge20\)&\(15/16\)&\(15/16\)&0\\
\bottomrule
\end{tabular}
\end{papertable}

Table~\ref{tab:individualcomparison} compares the constants
in the two theorem statements. Dividing each entry in the last
column by \(n\) gives the increase in the lower bound for the
orbit proportion. The bound \(0.93/n\) now holds from degree
six onwards, compared with degree sixteen in
\cite[Theorem~1.3]{Lfirst}. In degree three the proof in
\cite[p.~233]{Lfirst} already gives \(d_3(A)>0.9118\).

For comparison, \cite[Theorem~1.1]{L} gives
\[
 \frac{N_{\rm d}(T,F)}{N(T,F)}\ge
 \frac{1}{n(1+e^{2/n}/4)}-o_{n,A}(1)
\]
in the same range and a lower limit of at least
\(1/(n+1/(3n))\) for fixed \(F\). The coefficient of \(1/n\)
in the first estimate is less than \(0.8\).
In \eqref{ax28uo:fixed} the ratios of successive terms are
at most \(b^2/10\le1/40\), so the sum is at most
\(20b^3/117<b^3/(3+b^2)\). Thus both estimates improve,
even counting each reflection orbit once. The proofs below
use no result of \cite{L}.

\paragraph{The choice of weight for individual forms.}
The uniform estimate reduces by \eqref{ax28gv:reduction} to
an upper bound for the series \(\mathcal L(\mu)\) of
Section~\ref{ax28gv:section}. The first version used a single
autocorrelation \(h\) of support radius \(8/3\) in this argument
\cite[Section~26.3]{Lfirst}. The choice of \(h\) affects both
the bound for \(\int h\,d\mu\) and the first term after division
by the weight. These involve, respectively,
\[
 \frac{n-1}{4n}+\frac{1}{n^2}\int_0^\infty h(y)\,dy
 \qquad\text{and}\qquad
 \frac{y(1-y)}{h(y)} .
\]
As \(n\) increases, the integral carries less weight.
We therefore vary the support radius with the degree, as in
Table~\ref{tab:individualweights}, and change the polynomial
defining the autocorrelation in degree two.

In \cite[Lemma~26.3]{Lfirst} the estimate for the tail starts
with the third term. We now estimate the second and third
terms separately. In the notation of Lemma~\ref{ax28gv:sharp},
the difference \(D_1(y)=M_1-\eta-y(1-y)/h(y)\) satisfies
\[
 G_2(y)\le0.94D_1(y),\qquad G_3(y)\le0.05D_1(y).
\]
For \(j\ge4\), \(G_j\) vanishes outside \([0,1/4]\), where
\(D_1\ge0.07\). The bound \(\sum_{j\ge4}\sup G_j<0.0007\) therefore gives
\(\sum_{j\ge4}G_j(y)\le0.01D_1(y)\). Convexity of \(D_1\)
allows us to apply these inequalities to the means of the
displacements in the successive terms of the series.

\paragraph{A fixed form.}
For bounds with explicit constants in every degree see
Propositions~\ref{ax28bg:fixedexact} and~\ref{ax28iv:fixed}.
The improvement in the term of order \(1/n^3\) comes from
separating shifts of length at most \(1/(2n)\). On this
interval the products in the fourth moment are still within
the range of separation of the logarithms. On the shorter
interval of length \(1/(3n)\) we have the corresponding
separation for the sixth moment.

We use the two moments on
disjoint rectangles in Proposition~\ref{ax28le:fixed}.
In Proposition~\ref{ax28si:bound} we project a common singular
subspace onto the output intervals of the rectangles.
Reflection in the antidiagonal allows us to double the
weight on the lower half of the output interval for the
intermediate displacements. The longer shifts have
negligible mass on this half.
On the upper half we increase the weight by \(3/25\) for
inputs in the first tenth of the interval and decrease it by
\(3/25\) on the reflected set. Reflection preserves the sum
of the two weights, while the unequal weights reduce the
integral \(C_{\rm s}\) in Proposition~\ref{ax28si:bound}.
Thus the coefficient subtracted at order \(n^{-4}\) in
\eqref{ax28iv:intro} decreases from \(0.026758\)
in \cite[Theorem~1.3]{Lfirst} to \(0.02674313\).

\paragraph{Simple zeros on the critical line for a set of forms of density one.}
The family inequality
\(\kappa_n>1/n\) leaves open the corresponding question for
a prescribed form. We can, however, count the forms satisfying
this inequality at the height under consideration. For \(0\le c<1\)
put
\begin{equation}\label{eq:proportion-forms}
 P_n(c)=\liminf_{T\to\infty}
 \frac{\#\{F\in\mathcal F_\Omega(T):N_0(T,F)>cN(T,F)\}}
      {\#\mathcal F_\Omega(T)} .
\end{equation}

\begin{theorem}[Proportion of forms]\label{thm:members}
We have
\[
 \begin{aligned}
 P_n(1/n)&>0.70667 &&(n\ge2),\\
 P_n(1/n)&>0.78356 &&(n\ge3),\\
 P_n(1/n)&>0.82949 &&(n\ge4),\\
 P_n(1/n)&>0.91725 &&(n\ge16),\\
 P_n(1/n)&>0.94355 &&(n\ge32),\\
 P_n(1/n)&>0.95677 &&(n\ge64).
 \end{aligned}
\]
\end{theorem}

The forms counted in the numerator of
\eqref{eq:proportion-forms} may vary with \(T\).
In small degrees a lower threshold gives a statement for
a set of forms of density one.

\begin{corollary}[Forms of density one]\label{cor:density-one}
We have
\[
 P_2(0.19304)=P_3(0.06151)=P_4(0.02004)=P_5(0.00057)=1 .
\]
\end{corollary}

We next give a density-one result in every degree. The lower
bound for the proportion of simple critical zeros decreases
more slowly than \(1/n\).

\begin{theorem}[Simple critical zeros for almost all forms]\label{ax28maj:main}
There is an absolute \(c>0\) such that for every fixed
\(n\ge2\) and every \(\Omega\) as above,
\begin{equation}\label{ax28maj:goal}
 P_n\left(\frac{c}{\sqrt{\log(2n)}}\right)=1 .
\end{equation}
In particular, \(P_n(1/n)=1\) for all sufficiently large \(n\).
For every fixed \(0<\epsilon\le1/2\) we also have
\begin{equation}\label{ax28nf:result}
 P_n\left(\frac c{\sqrt{1+\log(1/\epsilon)}}\right)\ge1-\epsilon .
\end{equation}
\end{theorem}

The two estimates have different uniformity. In
\eqref{ax28maj:goal} the lower bound depends on the degree
and the exceptional proportion tends to zero. In
\eqref{ax28nf:result} we prescribe this proportion in advance.
Equivalently for \(0<t\le c/\sqrt{1+\log 2}\),
\[
 P_n(t)\ge 1-\exp(1-c^2/t^2).
\]
We give no numerical value for the first degree from which
\(P_n(1/n)=1\) follows. Theorem~\ref{thm:members} gives
explicit estimates throughout the range. These estimates do not
provide the same lower bound for a prescribed form.

We can also locate groups of simple critical zeros on the
scale of the mean spacing. Write \(\ell=n\log T\), so
the mean spacing is asymptotic to \(2\pi/\ell\).

\begin{theorem}[Simple critical zeros in intervals]\label{ax28df:intro}
There are absolute constants \(A>1\) and \(c>0\) with the
following property. For \(Y=n^2\) the assertion below holds
for a set of forms of density one. For \(Y=1/\epsilon\),
\(0<\epsilon\le1/2\) fixed, it holds for a set of lower
limiting proportion at least \(1-\epsilon\). In both cases
\(n\ge2\) is fixed and the family is \(\mathcal F_\Omega(T)\).

Put \(J_Y=\log(2+Y)\). For every integer
\(1\le k\le T\ell/(A\sqrt{J_Y})\) there are at least
\[
 \frac{c T\ell}{k\sqrt{J_Y}}
 \quad\text{disjoint intervals of length}\quad
 \frac{A k\sqrt{\log(2+\min(k,Y))}}{\ell}
\]
each containing \(k\) ordinates in \([-T,T]\) of simple
critical zeros of \(L(s,F)\), separated by at least \(1/\ell\).
The assertion holds simultaneously for all these \(k\).
\end{theorem}

In particular, for \(k=2\) we obtain \(\gg T\ell/\sqrt{\log(2n)}\)
disjoint pairs on a set of forms of density one. Their
spacings are between \(1/\ell\) and \(O(1/\ell)\), with
absolute constants. More generally, put
\[
 D_Y(u)=\frac{u}{\sqrt{\log(2+\min(u,Y))}},\qquad
 Q_Y=\frac{T\ell}{\sqrt{J_Y}} .
\]
By Theorem~\ref{ax28df:main} and
Corollaries~\ref{ax28de:main} and~\ref{ax28dl:pairs},
we may choose a single \(1/\ell\)-separated set
\(\mathcal Z_F'\) of \(\asymp Q_Y\) such ordinates.
On every interval of length \(u/\ell\), \(u\ge1\),
there are at most \(O(D_Y(u))\) selected points.
For absolute constants \(c_0>0,\ u_0>1\),
\[
 \#\{(z,z')\in(\mathcal Z_F')^2:
                     c_0u\le\ell|z-z'|\le u\}
            \asymp Q_YD_Y(u)\qquad(u_0\le u\le T\ell).
\]
All these estimates hold simultaneously in \(u\).

\paragraph{Comparison of the methods.}
For \(n\ge4\) the passage from harmonic to natural weights is
central to the proofs in \cite{C,L}. The Kuznetsov formula
first gives an average with weight \(L(1,F,\mathrm{Ad})^{-1}\).
One then has to control the effect of removing this weight.
In degree four, \cite[Section~5]{L} imposes a convolution
inequality on the limiting Rankin--Selberg measure. In higher
degrees, \cite[Sections~9--12]{L} enlarges the range of the
prime variance estimate by averaging the end moduli in the
Kuznetsov formula.

We begin with the natural average of the prime sums. We integrate
a positive kernel over a compact subset of \(X\). At regular
spectral parameters the integral is rapidly decreasing unless
the rational matrix on the geometric side is close to an
involution. The signature \((n-s,s)\) of this involution determines
both the number of nearby matrices and the decay in the integral.

Their combination gives the number \(b_n\) in
Theorem~\ref{ax28u:thm}. A second choice of the kernel restricts
the trace to a neighborhood of the identity modulo the center.
For this trace we allow arbitrary integral indices and obtain a
single bound for all higher prime powers.

\paragraph{New ingredients.}
To go beyond \(b_n\), we retain the orthogonal factor in the
polar decomposition on the real group. We choose vectors indexed
by diagonal sign matrices so that selected signatures make no
contribution at the stationary points. This extends the estimate
for the prime sums with an explicit factor on each successive
interval of Fourier support.

On the side of the zeros we use the self-adjoint operator of
\cite[Sections~9--10]{C}, following \cite{Claude,AF}.
A simple critical zero contributes a positive operator
of rank at most one and trace at most one. The remaining
zeros contribute at most one positive eigenvalue for every
two zeros counted with multiplicity. We use these two
bounds separately in Lemma~\ref{ax28ct:matrix}. This gives
the three linear terms in \eqref{ax28fc:branch}.

Write \(G\) for the central term and \(B\) for the sum of
the positive prime shifts in the explicit formula. We include
half the central term in \(U=B+G/2\). The identity
\[
 U^2-G^2/4=B^2+(GB+BG)/2
\]
leads to a single mean square for one and two successive
shifts. In a product of two primes we add both orders of the
primes before taking the square. The angular factor is
evaluated at the sum of the displacements. This gives the
integral \(V_D^\circ\) in \eqref{ax28sc:data}.

To refine the estimate, for a prime shift taking \(v\)
to \(u>v\) we give the shift and its adjoint the respective
coefficients
\[
 (1+t(v,u))/2,\qquad (1-t(v,u))/2
\]
in \(U\). Thus \(X=U+U^*\) is unchanged. For the uniform
bound we vary \(t\) on the triangle \(u-v\le\min(v,b-u)\).
This restriction keeps the products in the mean square
within the spherical range. Furthermore in any closed product
of at most four factors of \(U\), the total displacement
in each direction is at most \(2b/3+o(1)\), which equals
\(1/2\) at \(b=3/4\).

After a dilation by a factor
\(\lambda<1\) it is less than \(1/2\), so that a second
moment suffices to evaluate the traces. In
Proposition~\ref{ax28pe:bound} we compute the three resulting
integrals. The largest improvement comes from matching
opposite edges in the product of four translations.

For distinct zeros the positive index counts at most one per
reflection orbit. After removing the smallest primes, the
positive shifts in the explicit formula form a nilpotent operator.
The inverse of the identity plus this operator is a finite sum.
The trace estimate uses the product of the primes as a single
Hecke index. A weight at the intermediate points of the shifts
reduces the contribution from products of two or more primes.

We further reduce the contribution of the longer sums by the
functional equation. At a displacement \(x>b_n\) we project
the coefficients onto divisor sums with factors of lengths
\(T^{nu}\) and \(T^{n(x-u)}\). Reflection of the second
factor changes the total exponent on the scale \(n\log T\)
from \(x\) to \(1+2u-x\). Thus we may use the estimate with
coefficient one for
\[
 0<u<(x+b_n-1)/2 .
\]
The two factors now have opposite signs in the height
integral. We interchange the second factors in the geometric
trace to return to a product with the same sign. For the
inverse, more than \(69\%\) of the squared diagonal lies in
this projection before weighting. With the weights of
Table~\ref{ax28x:tab} the fraction is still at least \(2/3\).
For the simple critical zeros the corresponding fraction
depends also on the endpoints of the shift. We compute it
in Proposition~\ref{ax28dg:joint}.

A different refinement uses reflection in the midpoint
of the Fourier interval. The two restrictions of the kernel
at the ends are translates. A projection for the full
operator therefore bounds the errors of approximation at
both ends. Section~\ref{ax28jo:section} estimates the
intersection of these errors.

To make use of the variation
along the last interval we estimate the fourth moments on
subintervals in Lemma~\ref{ax28ow:moment}. We then apply
the weighted trace estimate of Lemma~\ref{ax28jo:weighted}
and use the second moment of the compression at the other end
in Lemma~\ref{ax28ow:variance}. This gives the orbit bounds
of Section~\ref{ax28jo:values}.

For a single form the proof uses only shifts of total
length less than \(1/n\). We subtract a vertical average from
the logarithmic derivative of the Rankin--Selberg function.
The minimum principle preserves the sign of the contribution
of every reflected pair of zeros. A second average then gives
a weighted estimate for the prime powers. The contribution of
the smaller singular values of the inverse is estimated on
two reflected intervals. For \(n\ge20\) this gives
\(d_n(A)>15/16\).

For Theorem~\ref{thm:members} we estimate the variance of the prime term. A general
estimate for products of four Hecke operators gives support
below \(1/2\). By imposing both determinant conditions we reach
\[
 |u|<\frac12+\frac1{2n^2}\qquad(n\ge2).
\]
This extension and a trace inequality on a partition of the
Fourier interval give the first bounds in
Theorem~\ref{thm:members}. To apply the triangular inverse
we also need an estimate for products of primes. We separate
the common prime factors of two indices and average the
determinant congruences over the remaining coprime divisors.
In degree five the second moment of the inverse alone gives
a lower bound for the orbit proportion below \(1/2\) at the
limit of this support.

We use the fourth moment on five
disjoint rectangles. Each displacement there is at most half
the length of the full interval, so the Hecke products in the
fourth moment remain in the same range. The resulting orbit
proportion exceeds \(1/2\) on a set of forms of density one.
A related estimate for the full family uses a positive integral
for the fourth moment on a square and a separate estimate on
a corner of that square.

\paragraph{The argument for density one.}
The proof of Theorem~\ref{ax28maj:main} starts from the same
estimate for products of primes. We apply it to the approximate
functional equation for the standard \(L\)-function on the
critical line. The natural length of each of its two sums
is \(T^{n/2}\). The extra \(1/(2n^2)\) in the support permits
a short mollifier even at this length.

The difficulty is to estimate the fourth moment needed to remove
small intervals about the simple zeros. We approximate the first
derivative by a polynomial of length less than \(T^{n/4}\).
We also extend the mollifier by means of successive intervals of
primes. As the summation variable in the approximate functional
equation approaches \(T^{n/2}\), we omit these intervals one at
a time.

Conditions on the partial sums of the prime polynomials
bound the effect of each omission. The probability of the
corresponding conditions for independent Gaussian variables is
of order \(1/\sqrt{\log(2n)}\). This accounts for the dependence
on the degree in \eqref{ax28maj:goal}.

To prove \eqref{ax28nf:result} we choose \(N\) in terms of
\(\epsilon\). The difficulty comes from the last interval of
the approximate functional equation, near the exponent \(1/2\).
Estimating its full second moment over the family would give
a lower bound of order \(1/(1+\log(1/\epsilon))\).

Instead we separate a prime divisor from each integer having
one in a specified range. Both resulting polynomials are short
enough for the variance estimate. Cauchy--Schwarz gives a first
absolute moment in the height variable. We then remove the small
set of heights where the contribution could be large.
The integers left over after the separation of a prime have
smaller second moment over the family. This permits
\(N\asymp1+\log(1/\epsilon)\), and the factor \(N^{-1/2}\)
gives \eqref{ax28nf:result}.

For Theorem~\ref{ax28df:intro} we use the fourth moment at
two heights. As the heights separate, the initial prime
sums at these heights become nearly independent. This gives
the factor \(1/\sqrt{\log(2+H)}\) in \eqref{ax28df:local}
for averages over intervals of length \(H/\ell\). A further
condition on a partial sum chosen in terms of \(H\) gives
an upper bound for the number of intervals needed in the
integral near simple critical zeros.

To obtain an upper bound for a
single set of ordinates at every length, we use the shortest
primes to form a polynomial independent of the length.
We remove one set on which this polynomial is large.
On its complement, an estimate for the covariance at two
heights gives bounds that can be summed over the lengths.
Section~\ref{sec:outline} describes the arguments in more detail.

\paragraph{Acknowledgment.}
OpenAI Codex (GPT) and Anthropic Claude assisted the author
with drafting the manuscript, checking references, searching
for improved bounds, and reviewing the proofs.

\section{Notation and preliminaries}\label{sec:normalizations}
\sectionopening{In this section, we specify the measures in
the local spectral estimate of Section~\ref{ax28u:arch} and
in the natural average of Section~\ref{ax28u:primes}. The
normalizations must agree in the diagonal term of
\eqref{ax28u:diag}.}

\paragraph{The real group.}
Let \(G=\mathrm{SL}_n(\mathbb R)\), \(K=\mathrm{SO}(n)\),
\(\Gamma=\mathrm{SL}_n(\mathbb Z)\), and \(Z=K\cap\{\pm I\}\).
Write \(\bar\Gamma=\Gamma/Z\) for the effective group on \(G/K\).
The map \(gK\mapsto gg^t\) identifies \(G/K\) with the space
\(\mathcal P\) of positive definite symmetric matrices of
determinant one. The action is \(g.P=gPg^t\). Put
\[
 \mathfrak p=\{B\in M_n(\mathbb R): B^t=B,\ \operatorname{tr}B=0\},
 \qquad d=\dim\mathfrak p=(n-1)(n+2)/2 .
\]
Give \(\mathcal P\) the invariant metric whose quadratic form at
the origin, in the coordinates \(\exp(2B)\), is
\(\operatorname{tr}(B^2)\). Write \(dP\) for its volume element,
\(V_X=\operatorname{vol}(X)\), and use the trace inner product
for Euclidean measure on \(\mathfrak p\). We normalize the
cuspidal basis in \(L^2(X,dP)\).

\paragraph{The adelic realization.}
Let \(K_f=\prod_p\mathrm{GL}_n(\mathbb Z_p)\), let
\(\mathbb A\) be the adeles of \(\mathbb Q\), and use
\(\mathbb A^\times\) for the adelic center. We identify
\begin{equation}\label{ax28norm:quotient}
 X\simeq
 \mathrm{GL}_n(\mathbb Q)\mathbb A^\times\backslash
 \mathrm{GL}_n(\mathbb A)/(K_f\,\mathrm{SO}(n)).
\end{equation}
Indeed, for \(g_f\) at the finite places, choose a rational
basis matrix for the lattice
\(\mathbb Q^n\cap g_f\prod_p\mathbb Z_p^n\) of column vectors.
Multiplication on the left by the inverse basis matrix
reduces \(g_f\) to \(K_f\). We can choose the sign of the
determinant so that the remaining real matrix has positive
determinant, and then normalize it to determinant one.

A rational matrix preserving the finite condition up to
scalars belongs to \(\mathbb Q^\times\mathrm{GL}_n(\mathbb Z)\),
by clearing the valuations of those scalars. On the positive
real component the remaining transformations, after
normalization, belong to \(\Gamma\). For odd \(n\) a negative
determinant can be absorbed by \(-I\).

This identification preserves cuspidality. For each standard
parabolic with unipotent radical \(U\), finite Iwasawa
decomposition writes the finite component as \(u_f l_f k_f\)
with \(l_f\) in the Levi subgroup. Reduce \(l_f\) on each
diagonal block by a rational basis matrix. The change by
\(u_f\) is immaterial in the constant term.
Since \(U(\mathbb A_f)=U(\mathbb Q)U(\prod_p\mathbb Z_p)\),
the integral for the constant term then reduces to the
classical integral over \(U(\mathbb Z)\backslash U(\mathbb R)\),
up to normalization.

Let \(J=\operatorname{diag}(-1,1,\ldots,1)\). Right translation
by \(J\) at infinity acts on \(X\) by \(g\mapsto JgJ\).
For odd \(n\), \(-J\in\Gamma\cap K\) and the action is trivial.
For even \(n\) take a simultaneous eigenbasis for this involution
and the Hecke algebra. Write \((-1)^{e_F}\) for its eigenvalue,
where \(e_F\in\{0,1\}\).

Twisting the real representation by
\(\operatorname{sgn}(\det)^{e_F}\) makes its fixed vector
\(\mathrm O(n)\)-invariant. The spherical principal series
description, as in \cite[Section~2]{BHM}, gives the parameters
\(\mu_j\) of the twist. Untwisting replaces each inducing
character \(|\,\cdot\,|^{\mu_j}\) by
\(\operatorname{sgn}^{e_F}|\,\cdot\,|^{\mu_j}\). The restriction
to \(\mathrm{SL}_n(\mathbb R)\) is unchanged.

\paragraph{Spectral parameters and coefficients.}
Put \(t_{j,F}=\Im\mu_j\) and
\(\Gamma_{\mathbb R}(s)=\pi^{-s/2}\Gamma(s/2)\).
The completed standard function has the form
\[
 \Lambda(s,F)=G_F(s)L(s,F),\qquad
 G_F(s)=\prod_{j=1}^n\Gamma_{\mathbb R}(s+e_F+\mu_j).
\]
The Satake parameters \(\alpha_{i,F}(p)\) are normalized by
\[
 L_p(s,F)=\prod_{i=1}^n(1-\alpha_{i,F}(p)p^{-s})^{-1}.
\]
Write \(\lambda_F(m)\) for the Dirichlet coefficients of \(L(s,F)\)
and \(a_F(p^j)=\sum_i\alpha_{i,F}(p)^j\). Thus
\[
 a_F(p)=\lambda_F(p),\qquad
 -\frac{L'}{L}(s,F)=\sum_{p,j\ge1}\frac{a_F(p^j)\log p}{p^{js}}
 \qquad(\Rea s>1).
\]
For analytic continuation and the functional equation of
\(L(s,F)\) we use Godement--Jacquet \cite{GJ}. For nonvanishing
on \(\Rea s=1\) see Jacquet--Shalika \cite{JS}. We follow the
normalization of \cite[Section~3.1]{BTZ}.

On a regular spectral set, that is, where the \(t_{j,F}\) are
distinct, the parameters \(\mu_j\) are purely imaginary.
Indeed unitarity pairs each \(\mu_j\) with
\(-\overline{\mu_j}\).

\begin{lemma}[Spherical Weyl law]\label{lem:weyl}
Let \(h\) be a nonnegative bounded permutation-invariant function
of compact support on \(\sum_j t_j=0\), with discontinuity set of
measure zero. Then
\begin{equation}\label{ax28u:weyl}
 T^{-d}\sum_F h(t_F/T)\longrightarrow
 V_X\,\mathcal J(h),\qquad
 \mathcal J(h)=(2\pi)^{-d}\int_{\mathfrak p} h(\operatorname{eig}Y)\,dY .
\end{equation}
\end{lemma}
\begin{proof}
Here and in estimates with \(h\) the sum is over the whole cuspidal
basis. Use \cite[Theorems~1.1--1.2 and Remark~1.3]{FM}
for \(\mathrm{SL}_n\) and the unit of the finite spherical Hecke
algebra. The condition \(\mathrm{(TWN+)}\) holds for this
group as stated there. The real parts of the parameters are bounded,
so \cite[Theorem~1.2]{FM} gives \(O(T^{d-2})\) for the
number of non-tempered forms in this range.

The factor \(1/|W\lambda|\) in \cite[(1.1)]{FM} counts each
form once against invariant \(h\). The remainder estimates for
\(A_1,A_2\) also give \(o(T^d)\). For the Weyl law on
\(\mathrm{SL}_n\) see also \cite{Muller,LV,LM}.
The Weyl law is applied on \(X\), so it already includes both
reflection types in even degree.

By strong approximation for \(\mathrm{SL}_n\)
\cite{PR}, there is one real quotient.
At the finite places give the hyperspecial compact
subgroups volume one. At the real place take \(dg=dP\,dk\),
where \(dk\) is probability Haar measure on \(K\).

If \(dg\) is multiplied by a constant, the density \(\beta\)
in the inversion formula \cite[(2.3)]{FM} is divided by it, so
the leading term of \cite[Theorem~1.1]{FM} does not depend on
this normalization. If \(z\)
is the order of the center of \(\mathrm{SL}_n(\mathbb Z)\), then
the generic compact fiber on the quotient has volume \(1/z\).
Thus the group volume \(V_X/z\) times the rational center sum
\(z\) gives \(V_X\).

The leading spherical Plancherel density \cite{Helgason} is
proportional to
\(\prod_{i<j}|t_i-t_j|\), as is the eigenvalue image of Lebesgue
measure on \(\mathfrak p\), by differentiation of orthogonal
conjugation. The proportionality constant in \eqref{ax28u:weyl}
can equally be fixed by the heat kernel at the origin. The
positive Laplacian has eigenvalue \(\|t\|^2+\|\rho_{\rm rt}\|^2\)
on the tempered spectrum, where \(\rho_{\rm rt}\) is half the sum
of positive roots.

At time \(T^{-2}\) the diagonal is asymptotic
to \((4\pi)^{-d/2}T^d\), which gives the displayed normalization
on the Gaussian by spherical inversion and the polynomial bound
for the Plancherel density. Compare the calculation in
\cite[Section~3]{C}. Apply the Weyl law first
to boxes and use upper and lower step function
approximations, symmetrized over the Weyl group.
\end{proof}

\paragraph{Natural weights.}
In the smooth averages below take \(h=h_0^2\) where \(h_0\)
is nonnegative, smooth, permutation invariant, of compact
regular support and not identically zero. Put
\begin{equation}\label{eq:natural}
 Z_h=\sum_F h(t_F/T),\qquad
 \mathbb E_h V_F=\frac{1}{Z_h}\sum_F h(t_F/T)V_F,\qquad
 m_a(F)=\int_X a|F|^2 .
\end{equation}
Here the sums are over the full cuspidal basis, and
\(0\le a\le1\) is smooth and compactly supported on \(X\).
By Lemma~\ref{lem:weyl}, \(Z_h\sim V_X\mathcal J(h)T^d\).
Lemma~\ref{ax28u:tail} will allow us to remove \(m_a(F)\)
in averages of bounded quantities.

\section{Outlines of the proofs}\label{sec:outline}
\sectionopening{In this section, we explain how the geometry of
the Hecke correspondences determines the Fourier support. We then
describe the passage from a mean square over the primes to the
results of Section~\ref{ax28u:natural}.}

\proofstep{The prime sums}
For \(0<b<b'<1\), put \(\ell=n\log T\).
The explicit formula in Section~\ref{ax28u:zeros} associates
the Fourier variable \(u\) with the primes satisfying
\[
 \left|\log p-\ell |u|\right|\ll T^{-1+\epsilon}.
\]
For \(|u|\le b\) their contribution involves a nonnegative
Hermitian form
\[
 \sum_{p,q\le T^{nb'}}c_{pq}\lambda_F(p)\overline{\lambda_F(q)},
 \qquad c_{pq}=0\quad\text{if }|\log(p/q)|>T^{-1+\epsilon},
\]
after a small enlargement of \(\epsilon\).
Proposition~\ref{ax28u:prime} bounds its natural average with
the factor \(m_a(F)\) by the diagonal term, up to \(o(1)\),
for \(b'<b_n\).

\proofstep{Rational matrices near involutions}
Apply Bessel's inequality to the kernel in \eqref{ax28u:kernel}
and its Hecke translates. For \(p\asymp q\asymp Q\) each
nonintegral rational matrix has coefficient \(O(Q^{-n})\).
Lemma~\ref{ax28u:osc} restricts it to distance
\(O(T^{-1+\epsilon})\) from a bounded involution.
For signature \((r,s)\), \(r+s=n\), the integrated kernel
contributes \(O(T^{-rs})\) after normalization.
The count in Lemma~\ref{ax28u:graph} then gives, for \(rs>0\),
\[
 T^{-rs+r(x-r)_++s(x-s)_++O_n(\epsilon)},\qquad
 x=\frac{\log Q}{\log T},\quad y_+=\max(y,0).
\]
In the last range \(x\ge\max(r,s)\) the exponent is
\(nx-n^2+rs+O_n(\epsilon)\). Since \(s\) is even, a power
saving holds for every signature if \(x\le nb'<nb_n\).
The scalar case uses the exclusion of the identity in the
effective group. Higher powers of primes are treated separately
in Section~\ref{ax28u:powers}.

\proofstep{The inequalities for zeros}
For a nonnegative probability density \(g\in L^2([-b/2,b/2])\)
extended by zero, put
\begin{equation}\label{eq:energy-density}
 W(t)=\int g(u)g(u-t)\,du,\qquad
 \mathcal C(g)=\int g^2+\iint |u-v|g(u)g(v)\,du\,dv .
\end{equation}
For \(b<b_n\) the mean square in Proposition~\ref{ax28u:pair}
and the trace inequalities in Lemma~\ref{ax28u:inertia} give
\[
 \kappa_n\ge2-\mathcal C(g),\qquad
 \kappa_n^{\rm d}\ge1/\mathcal C(g).
\]
Minimizing \(\mathcal C(g)\) gives the constants in
Theorem~\ref{ax28u:thm}. Compare \cite[Section~8]{L} for the use
of the cosine density.

\begin{lemma}[The cosine density]\label{lem:cosine}
For \(0<b\le1\) the minimum of \(\mathcal C(g)\) is \(C(b)\).
The unique minimizing density up to equality almost everywhere is
\begin{equation}\label{eq:cosine}
 g_b(u)=\frac{\cos(\sqrt2 u)}{\sqrt2\sin(b/\sqrt2)}
           \ind_{[-b/2,b/2]}(u).
\end{equation}
\end{lemma}
\begin{proof}
The function \(g_b\) is positive on its interval and has integral
one. There
\[
 g_b(u)+\int |u-v|g_b(v)\,dv=C(b).
\]
Indeed the second derivative vanishes in the interior and
the function is even. Evaluation at the right endpoint gives
the constant. In particular \(\mathcal C(g_b)=C(b)\).
For \(w=g-g_b\) put \(V(u)=\int_{-b/2}^u w(v)\,dv\).
Since \(V\) vanishes at both endpoints, integration by parts
and the Poincar\'e inequality give
\[
 \mathcal C(g)-C(b)=\int w^2-2\int V^2
            \ge (1-2b^2/\pi^2)\int w^2 .
\]
This proves the lemma.
\end{proof}

\proofstep{The third trace}
Write \(X=G+B+B^*\), \(Z=-\mathrm i(B-B^*)\) and
\(U=(X+\mathrm i Z)/2\). In Lemma~\ref{ax28ct:matrix}
we obtain a lower bound for the trace of a piecewise cubic
function of \(X\) in terms of the number of simple critical
zeros. To obtain an upper bound we use
\[
 X^2-Z^2+\mathrm i(XZ+ZX)=4U^2 .
\]
In Lemma~\ref{ax28ns:comm} we use the square of the commutator
\(V\mapsto XV-VX\). This reduces the matrix inequality to
\eqref{ax28ns:pair}. Lemma~\ref{ax28ns:roots} reduces the
latter to polynomial inequalities in one real variable.

On expanding \(\operatorname{tr}X^3\), we combine
\(\operatorname{tr}(B^2B^*)\) and the terms involving \(G\)
in the joint mean square of Lemma~\ref{ax28ct:joint}.
The result is Proposition~\ref{ax28sc:main}.
We then vary the relative coefficients of a prime shift
and its adjoint in \eqref{ax28pe:operator}.
Proposition~\ref{ax28pe:bound} gives the resulting correction,
evaluated for \(b=3/4\) in Section~\ref{ax28fd:uniform}.

\proofstep{The orthogonal factor}
Right averaging over \(K\) recovers the original spherical
multiplier. Before this averaging we choose vectors whose
inner products vanish for the signatures with
\(1-rs/n^2<\sup I\), where \(b'<\sup I\).
Lemma~\ref{ax28x:stationary} excludes these signatures.
Proposition~\ref{ax28x:angularmin} determines the smallest value
of the coefficient \(D_I\) in the prime integral on each
additional interval \(I\). The computation amounts to minimizing
a linear functional on polynomials nonnegative at finitely many
specified points.

\proofstep{Use of the functional equation}
We estimate the two signs of a mollified Dirichlet polynomial
in Lemma~\ref{ax28dg:twosigns}. Lemma~\ref{ax28dg:reflection}
applies the functional equation to the longer factor.
The resulting projection reduces the coefficients in the
mean squares of the explicit formula and of the inverse.
We use Propositions~\ref{ax28dg:joint} and~\ref{ax28ml:combined}
in Section~\ref{sec:computation}.

\proofstep{The two end intervals}
Section~\ref{ax28ce:section} treats \(b=3/4+9/800\).
The direct and reflected estimates give the mean squares
in Lemma~\ref{ax28ce:local}. The two identities in
Lemma~\ref{ax28ce:factor} and the selection of a prime
divisor in Lemma~\ref{ax28gt:transfer} yield the
factorization used in Proposition~\ref{ax28ga:test}.
The fourth moment of Lemma~\ref{ax28af:gram} enters this
proposition through the centered Gram matrix, with the
translation estimate of Lemma~\ref{ax28rt:contraction}. The bound
on the singular values determines the subspace used in
Lemma~\ref{ax28ce:finite} for comparison with the zeros.

\proofstep{Reflection orbits}
Write the explicit formula on an interval of length \(b\) as
\(A_F=P+U_FP+PU_F^*+E_F\), where \(P\) is a positive contraction
and \(U_F\) is a sum of shifts to the right. For
\(B_F=(I+U_F)^{-1}=I+R_F\) we have
\[
 B_FA_FB_F^*=P-R_FPR_F^*+B_FE_FB_F^* .
\]
On a suitable subspace \(P\) is close to the identity and the
last term is small in trace norm. This reduces the count to the
trace of \(R_FPR_F^*\). We improve the estimate by introducing
a factor \(1-q(v)\) at each intermediate point of the successive
translations. The endpoints carry the factors
\(\sqrt{1-q(v)^2}\). Lemma~\ref{ax28mob:identity} gives the
corresponding congruence.

In Lemma~\ref{ax28mob:trace} a product
of \(j\) distinct primes contributes a factor \(j!\) after
summing over their orders. Section~\ref{sec:computation} evaluates this
series. Section~\ref{ax28br:section} refines the trace estimate
on the nonpositive spectral subspace by bounding the sum of
the smaller squared singular values. In
Section~\ref{ax28jo:section} we retain the same singular
subspace on two end intervals. A weighted estimate for
the compression of its projection is combined with
Lemma~\ref{ax28vo:corner} in Section~\ref{ax28vo:common}.
The dependence on the rank in Lemma~\ref{ns:rank} reduces
the proof of Proposition~\ref{ax28vo:result} to one endpoint.
This gives the second assertion of Theorem~\ref{ax28z:thm}.

\proofstep{The proportion of forms}
In Proposition~\ref{ax28y:prod} we use the Smith normal form to
estimate the coefficients of the product of two Hecke operators.
In the variance argument the two indices are products of two
primes at most \(T^{nb'}\), giving the condition \(2b'<1\).
To reach the range in \eqref{eq:tau} we retain the
restriction on each prime ratio. In Section~\ref{sec:variance-plus}
we vary the basis vectors of the graph lattice in succession.

Each difference removes one translation in the second
determinant while preserving the two congruences. At the
last step a nonzero determinant would be smaller than the
product of two relatively prime divisors. For composite
indices the images of the two determinant forms may be proper
subgroups. The average in Lemma~\ref{ax28da:average} controls
the two indices simultaneously.

On a partition of the interval supporting \(g\), we assign real
vectors of norm less than one to the subintervals. This allows us
to decrease the coefficient of pairs in opposite ends of the
interval. Theorem~\ref{ax28v:thm} combines the resulting trace
inequality with the prime variance for the shorter differences
and the mean square for the longer ones.

Section~\ref{ax28cv:section} gives
another estimate by splitting the trace from the triangular
inverse at a prescribed displacement. The shorter terms
converge in mean absolute value and the longer terms have
bounded mean. Section~\ref{ax28br:section} uses a fourth
moment of the inverse on disjoint rectangles. This gives
Corollary~\ref{cor:density-one} for \(n=3,4,5\) and the bounds
for \(n\ge32\) and \(n\ge64\) in Theorem~\ref{thm:members}.

\proofstep{A set of forms of density one}
Write \(Z\) for the real function obtained by multiplying the
standard \(L\)-function on the critical line by a factor of
modulus one, and \(\partial=(n\log T)^{-1}d/dt\).
On removing neighborhoods of the simple zeros, the quotient
\((\partial Z)^2/Z\) has only removable singularities. Expanding
the square of
\[
 \partial^2 Z+a_0 Z-\beta_0(\partial Z)^2/Z
\]
against a nonnegative weight gives Lemma~\ref{ax28ls:diff}.
The constants in \eqref{ax28ls:gap} force a positive proportion
of simple zeros once we have the derivative estimates in
Proposition~\ref{ax28maj:moments}.

Proposition~\ref{ax28cv:l1} reduces the mollified moments to
sums over squarefree indices. For the additional prime sums
the limiting integrals in Lemma~\ref{ax28maj:transfer} are Gaussian.
We impose the conditions \eqref{ax28maj:event} by polynomials
of degree bounded in each variable independently of the number
of subsequent intervals. This is needed to stay within the
support of Proposition~\ref{ax28cv:l1}.

The second and fourth
moments then contain the same factor \(p_N\) from
Lemma~\ref{ax28maj:walklem}. On normalizing the second moment
the fourth is \(O(1/p_N)\). Thus the simple zeros must occupy
a proportion \(\gg p_N\). Lemma~\ref{ax28ee:sharp} gives a
first estimate for the last interval, with exceptional
proportion \(O(\exp(-\sqrt N))\) by \eqref{ax28ee:lastmass}.

In Section~\ref{ax28nf:section} we reduce this exceptional
proportion to \(O(\exp(-N/2))\). We select a prime from the
first of a sequence of intervals containing a divisor of the
index. The absence of primes in the preceding intervals is
needed in Lemma~\ref{ax28nf:smallprimes} to sum the resulting
estimates over all the choices of this prime. We bound the
first absolute moment of both the resulting polynomial and its
derivative, which allows a further cutoff in height.

\proofstep{Intervals of ordinates}
Section~\ref{ax28df:section} treats two heights in the same
Gaussian integral. Lemma~\ref{ax28df:moment} bounds the
contribution of an arbitrary union of intervals in
\eqref{ax28df:set}. In Lemma~\ref{ax28df:howmany} we bound
the number of intervals on which the restricted partial sums
occur, using a further estimate for their derivatives.

In Section~\ref{ax28df:selection} we then use one measure
on the neighborhoods of the simple zeros for all lengths.
Proposition~\ref{ax28dl:removal} controls the measure of
a union of intervals of different lengths. For this result
we need the approximation in Lemma~\ref{ax28dl:approx},
proved in Section~\ref{ax28dl:section}. It separates the
prime sums into three ranges and uses a different estimate
on each range.

\proofstep{Individual forms}
In Section~\ref{ax28uo:section} the separation of distinct
logarithms replaces the estimates for the family. The prime
powers in the inverse give rise to the measure \(\nu_\ell\)
of Section~\ref{ax28uo:rs}. Lemma~\ref{ax28uo:mass} bounds
a weighted integral of this measure uniformly in \(F\).
In Section~\ref{ax28bg:section} we estimate the contribution
of the larger singular values of the inverse.

For fixed \(F\)
we first use a fourth moment in Section~\ref{ax28iv:section}.
In Section~\ref{ax28le:section} we combine fourth and sixth
moments on disjoint rectangles. In Section~\ref{ax28si:section}
a common left singular subspace on all rectangles gives the
coefficient of \(1/n^4\) in \eqref{ax28iv:intro}. These arguments
give the remaining assertions of Theorem~\ref{ax28uo:main}.

\part{Natural averages of Hecke eigenvalues}

\section{Rational matrices near involutions}\label{ax28u:graphs}
\sectionopening{In this section, we count the rational matrices
that occur in Proposition~\ref{ax28u:prime}. We pass from a
matrix to its graph and apply Lemma~\ref{ax28u:block} in
coordinates adapted to an involution.}

For an \(n\)-plane \(L\) rational in
\(\mathbb R^{2n}\), its height is the Euclidean covolume of
\(L\cap\mathbb Z^{2n}\) in \(L\). All implicit constants may depend
on \(n\), fixed compact sets and the constants in the size bounds.
Fix \(0<\delta<1\) sufficiently small and \(Q\ge1\).

\begin{lemma}[Finite abelian groups]\label{ax28u:groups}
Let \(G\) be an abelian group of order \(l\) generated by at most
\(n\) elements and let \(S(G)\) be its number of subgroups. For every
\(\epsilon>0\),
\[
 \frac{S(G)^2}{|\operatorname{Aut}G|}\ll_\epsilon l^{-1+\epsilon}.
\]
There are \(O_\epsilon(l^\epsilon)\) possible isomorphism types.
\end{lemma}
\begin{proof}
At a prime \(p\) write \(a_i\) for the number of cyclic factors
of order at least \(p^i\) in the primary component \(G_p\).
Use \(b_i\) for the analogous numbers for a subgroup \(H\).
Then
\[
 |\operatorname{Hom}(H,G_p)|=p^{\sum_i a_i b_i},\qquad
 |\operatorname{Aut}G_p|=p^{\sum_i a_i^2}
 \prod_{i\ge1}\prod_{j=1}^{a_i-a_{i+1}}(1-p^{-j}).
\]
The first formula follows on pairs of cyclic factors. For the
second, an endomorphism is invertible exactly when it is invertible
modulo \(p\). Ordered by the lengths of the factors, this reduction
is block triangular with independent unrestricted diagonal blocks.
The product is bounded below by \(2^{-n}\). Divide the number of
homomorphisms by \(|\operatorname{Aut}H|\) to bound the number of
subgroups of that type. Use
\[
 2b_i(a_i-b_i)-a_i^2\le 2\lfloor a_i^2/4\rfloor-a_i^2\le-a_i.
\]
The number of types at \(p\) is at most
\((1+v_p(l))^n\), also for the subgroups. Multiplication and the
divisor bound give both assertions.
\end{proof}

\begin{lemma}[A block of fractional entries]\label{ax28u:block}
Let \(1\le m\le n\), \(\mathbb T=\mathbb R/\mathbb Z\). The number
of choices of a homomorphism \(f:G\to\mathbb T^m\) and an ordered
\(m\)-tuple \(x_1,\ldots,x_m\in G\) for which all \(f(x_i)\)
lie within \(O(\delta)\) of zero is
\[
 \ll_\epsilon S(G)l^{m+\epsilon}\sum_{h=0}^m(l\delta^m)^h .
\]
If some \(f(x_i)\ne0\) the term \(h=0\) may be omitted.
\end{lemma}
\begin{proof}
Let \(W\) be the real span of the lifts to the box about zero of
\emph{all} points of \(f(G)\) in that box. It is rational. Write
\(h=\dim W\), \(\Delta=\operatorname{covol}(W\cap\mathbb Z^m)\), and let
\(J\) be the inverse image under \(f\) of \(W\bmod\mathbb Z^m\).
Use \(\Delta=1\) in dimension zero. For fixed \(J,W\) there are at most
\(l^h(l/|J|)^{m-h}\) possible \(f\). Indeed a basis of the primitive
lattice of \(W\) extends to one of \(\mathbb Z^m\), and in these
coordinates the last \(m-h\) characters factor through \(G/J\).

The lattice of \(w\in W\) with \(w\bmod\mathbb Z^m\in f(G)\)
has covolume \(\Delta|\ker f|/|J|\). Its last successive minimum
is \(O(\delta)\) by the definition of \(W\) if \(h>0\). Hence the number of
elements of \(G\) mapping into the box is
\[
 \ll |\ker f|\frac{\delta^h |J|}{\Delta|\ker f|}
 =\frac{\delta^h |J|}{\Delta}.
\]
Indeed \(h\) independent vectors of length \(O(\delta)\) give covering
radius \(O(\delta)\), so the fundamental Voronoi regions at the
counted lattice points fit in a ball of that order. The formula
is immediate for \(h=0\). In particular \(\Delta\ll l\).
Multiplying the \(m\)-th power by the bound for the maps gives at most
\(O(l^m |J|^h\delta^{mh}\Delta^{-m})\).

For \(D\le\Delta<2D\) there are \(O(D^m(1+\log D)^m)\) choices of \(W\).
By Minkowski's second theorem its integral lattice contains \(h\)
independent vectors whose product of lengths is \(O(D)\).
Separate the lengths into dyadic ranges and count integral vectors
in each ball. Summing over \(D,h,J\) proves the lemma.
\end{proof}

\begin{lemma}[Counting rational graphs]\label{ax28u:graph}
Count rational \(n\times n\) matrices \(\gamma\) in a fixed compact set,
of graph height \(\asymp Q\), within \(O(\delta)\) of a bounded
involution with eigenspace dimensions \(r,s\) for \(+1,-1\).
For \(r+s=n\), \(rs>0\), their number is
\begin{equation}\label{ax28u:graphbound}
 \ll_\epsilon Q^{n+\epsilon}
 (1+Q\delta^r)^r(1+Q\delta^s)^s .
\end{equation}
For \(rs=0\), excluding the scalar involution itself, it is
\[
 \ll_\epsilon Q^{n+\epsilon} (Q\delta^n)(1+Q\delta^n)^{n-1}.
\]
\end{lemma}
\begin{proof}
In the graph \(y=\gamma x\) change variables to \(u=x+y,\ v=x-y\).
The linear transformation is \(\sqrt2\) times an orthogonal matrix.
Twice any integral point of the transformed plane is the image
of an integral point of the original one. Thus the height changes
by a bounded factor in either direction.

For an involution the transformed plane is the product of its two
eigenspaces. Choose \(r\) coordinates of \(u\) and \(s\) of \(v\)
as independent variables so that the inverse projection has bounded
norm. Such a choice with a uniform bound follows by the expansion
of the Gram determinant of an orthonormal basis.

The same choice
works in a fixed small neighborhood. Expressing the other coordinates,
first those of \(v\) and then those of \(u\), gives a bounded rational
matrix \(Z\) whose two diagonal blocks of sizes \(r,s\) are
\(O(\delta)\), by smooth dependence on the plane. There are finitely
many choices of coordinates.

The projected integral lattice is
\(\{x\in\mathbb Z^n:Zx\in\mathbb Z^n\}\). Its index \(l\) is
\(\asymp Q\), since its covolume is multiplied by
\(\det(I+Z^t Z)^{1/2}\) in passing to the graph. Hence the columns
of \(Z\bmod1\) generate a subgroup of \(\mathbb T^n\) of order \(l\).
Fix an isomorphism class \(G\) of order \(l\).

A presentation
of \(Z\bmod 1\) consists of an embedding \(G\hookrightarrow
\mathbb T^n\) and an ordered generating \(n\)-tuple of \(G\).
The embedding is determined by \(n\) characters of \(G\).
Changing the isomorphism with the subgroup gives exactly
\(|\operatorname{Aut}G|\) presentations.
Each entry has \(O(1)\) possible integral lifts.

After dividing by this multiplicity we may omit injectivity and
generation for an upper bound. The two small blocks involve disjoint
sets of characters and elements. Apply Lemma~\ref{ax28u:block} twice
and Lemma~\ref{ax28u:groups}, and sum over \(l\asymp Q\).
For a single block use \(S(G)\le S(G)^2\). In this case all entries
are small, so an integral \(Z\) would be zero and give the excluded
involution. This removes \(h=0\).
\end{proof}

\section{A local spectral kernel}\label{ax28u:arch}
\sectionopening{In this section, we construct a positive operator
on the symmetric space of Section~\ref{sec:normalizations}.
The regularity of the spectral parameters enters in
Lemma~\ref{ax28u:osc}, which restricts the application of
Lemma~\ref{ax28u:graph} to a neighborhood of the involutions.}

Put
\[
 B(P,Z)=\tfrac12\log(P^{-1/2} Z P^{-1/2}),\qquad
 \check f(B)=(2\pi)^{-d}\int_{\mathfrak p} f(Y)e^{i\operatorname{tr}(BY)}\,dY .
\]
Let \(f\) be smooth, conjugation-invariant under the orthogonal group
and compactly supported where the eigenvalues have pairwise gaps
at least \(\tau>0\). We also write \(f(t)\) for \(f(\operatorname{diag}t)\).
Choose an invariant smooth cutoff \(\omega\) equal to one near zero
and supported in a sufficiently small ball. Define
\begin{align}
 L_T(P,Z)&=T^d\omega(B(P,Z))\check f(T B(P,Z)),\notag\\
 K_T(P,Q)&=\int_{\mathcal P}L_T(P,Z)\overline{L_T(Q,Z)}\,dZ .
 \label{ax28u:kernel}
\end{align}
Both kernels are invariant under simultaneous translation.
They have fixed bounded spatial support about the diagonal.

\begin{lemma}[The spherical multiplier]\label{ax28u:mult}
The diagonal value and the spherical multiplier \(m_T\) of \(L_T\)
satisfy
\[
 T^{-d}K_T(P,P)=J(f)+o(1),\qquad
 J(f)=(2\pi)^{-d}\int_{\mathfrak p}|f(Y)|^2\,dY,\qquad
 m_T(F)=f(-t_F/T)+o(1)
\]
uniformly for bounded \(t_F/T\), with the sign corresponding to the
spherical integral with exponent \(+it_F\). The opposite convention
reverses the sign.
\end{lemma}
\begin{proof}
In \(Z=P^{1/2}\exp(2U/T)P^{1/2}\) the measure is
\(T^{-d}j(U/T)\,dU\), with \(j(0)=1\). The first formula follows
by dominated convergence and Euclidean Plancherel.
For the second, apply the spherical integral formula to the
average of \(F(g\exp(U/T))\) over the orthogonal conjugates of \(U\).
In the Iwasawa decomposition the logarithmic diagonal of
\(\exp(kUk^t/T)\) is
\[
 T^{-1}\operatorname{diag}(kUk^t)+O(\|U\|^2/T^2)
\]
by differentiating the triangular decomposition. The real parts
of the parameters and the half-sum of the positive roots are
bounded for fixed \(n\). Hence on bounded \(U\) the spherical
function differs by \(o(1)\) from the orthogonal average of
\(\exp(i\operatorname{tr}(kUk^t\operatorname{diag}(t_F/T)))\).
On the support of \(\omega\) the spherical integral is bounded,
uniformly in the imaginary parameters. Integrate against \(\check f(U)\),
use its rapid decrease, and apply Fourier inversion.
\end{proof}

\begin{lemma}[Decay away from involutions]\label{ax28u:osc}
For \(a\in C_c^\infty(\mathcal P)\), let
\[
 I_T(g)=T^{-d}\int_{\mathcal P}a(P)K_T(P,g.P)\,dP .
\]
The integral vanishes outside a fixed compact set in
\(\mathrm{SL}_n(\mathbb R)\). Put \(\delta=T^{-1+\epsilon}\)
with \(0<\epsilon<1\). Uniformly on this compact set the integral
is \(O_A(T^{-A})\) for every \(A>0\), unless \(g\) is within
\(O(\delta)\) of an involution with bounded norm. Near such an
involution of signature \((r,s)\) we have
\begin{equation}\label{ax28u:loss}
 |I_T(g)|\ll T^{-rs}.
\end{equation}
Here \(s\) must be even.
\end{lemma}
\begin{proof}
Compactness follows from the support of the kernels and properness
of the action. We give the phase reduction explicitly, since uniformity
at distance \(T^{-1+\epsilon}\) is important. On the full space
\(\mathcal S\) of symmetric matrices set \(D_g P=gPg^t-P\).
We first write
\begin{equation}\label{ax28u:phase}
 I_T(g)=\int_{\mathcal S^2} e^{iT\operatorname{tr}(Y D_g P)}
                  A_{T,g}(P,Y)\,dP\,dY ,
\end{equation}
with Euclidean measures, uniformly smooth amplitudes of fixed compact
support, \(P\) positive definite and \(P^{1/2}YP^{1/2}\) having
eigenvalue gaps bounded below on that support.

To see this, put \(Q=g.P\) and use the variable \(U\) of
Lemma~\ref{ax28u:mult} for \(Z\). Enlarge the \(P\)-integral by
a positive scalar variable in a compact subinterval of \((0,\infty)\)
with smooth density of integral one. Scale \(P,Q,Z\) simultaneously.
The logarithms in both factors are unchanged and the volume conversion
to \(dP\) on the positive cone gives a smooth factor.

In the second
factor extend \(\check f\) to \(\mathcal S\) by multiplying in the
orthogonal scalar coordinate by a Schwartz function equal to one at
zero with smooth compactly supported Fourier transform. This leaves
its value unchanged since \(\det Z=\det Q\). The ambient Fourier
support still has separated eigenvalues, since the extension just
adds scalar matrices to the frequencies.

For \(E=Q^{-1/2}(Z-Q)Q^{-1/2}\) use the exact linear map
\[
 \mathcal L_{Q,Z}(V)=\tfrac12\int_0^1
 (d\log)_{I+tE}(Q^{-1/2}VQ^{-1/2})\,dt,\qquad
 B(Q,Z)=\mathcal L_{Q,Z}(Z-Q).
\]
It is invertible near \(Z=Q\), where it is half the indicated
congruence. In the ambient Fourier integral for the conjugated
factor change its frequency \(\Xi\) to \(Y=\mathcal L_{Q,Z}^*\Xi\).
The phase is exactly
\[
 T\operatorname{tr}(Y D_gP)-T\operatorname{tr}(Y(Z-P)).
\]
At \(Z=Q=P\) we have \(P^{1/2}YP^{1/2}=\Xi/2\). Taking the support
of \(\omega\) small, the eigenvalue gaps persist uniformly.
Indeed if the two logarithmic coordinates have norm at most
\(\eta_0\), then \(e^{-4\eta_0}Q\le P\le e^{4\eta_0}Q\).
Thus \(P^{1/2}Q^{-1/2}=k+O(\eta_0)\) with \(k\) orthogonal,
and \(P^{1/2}YP^{1/2}=k\Xi k^t/2+O(\eta_0\|\Xi\|)\).

All
fixed \(P\)-derivatives of \(T(Z-P)\) are \(O(1+\|U\|)\), since
\(Z-P=P^{1/2}(\exp(2U/T)-I)P^{1/2}\).
Thus derivatives in \(P,Y\) of the remaining exponential and the
smooth factors grow at most polynomially in \(U\), absorbed by
\(\check f(U)\). The powers of \(T\) cancel. Integrating in \(U\)
proves \eqref{ax28u:phase} with the asserted bounds.

Choose orthonormal singular vector bases for \(D_g\), in which
\(\operatorname{tr}(Y D_gP)=\sum_i\sigma_i P_iY_i\).
For each \(\sigma_i\ge\delta\) restrict both coordinates to
\(|P_i|,|Y_i|\le 2c\) by smooth cutoffs equal to one on
\([-c,c]\), where \(c>0\) is a sufficiently small fixed constant.
The error is \(O_A(T^{-A})\). Indeed, on the complementary part
with \(|P_i|\ge c\), repeated integration in \(Y_i\) gives any
power of \((Tc\delta)^{-1}\), and similarly for \(|Y_i|\ge c\).
The number of coordinates is fixed and the bases are orthonormal.

If any support remains, set these coordinates equal to zero to
obtain \(P',Y'\). They move by \(O_n(c)\), so \(P'\) stays uniformly
positive definite and \(R=P'^{1/2}Y'P'^{1/2}\) has separated eigenvalues.
Also \(\|D_gP'\|+\|D_g^*Y'\|\ll\delta\). Consequently
\(V=P'^{-1/2}gP'^{1/2}\) satisfies
\[
 VV^t=I+O(\delta),\qquad V^t R V=R+O(\delta),\qquad
 RV-VR=(I-VV^t)RV+V(V^t R V-R)=O(\delta).
\]
In an orthonormal eigenbasis of \(R\), the off-diagonal entries of
\(V\) are \(O(\delta)\) and the diagonal entries are
\(\pm1+O(\delta)\). Undo the changes of basis. Since \(\det g=1\),
the resulting involution has an even number of negative eigenvalues.

Finally, at an involution with eigenspaces of dimensions \(r,s\),
\(D_g\) has rank \(rs\) on \(\mathcal S\), by congruence with the
diagonal sign matrix. Its \(rs\) nonzero singular values are bounded
below on the compact set of such bounded involutions. These lower
bounds persist in a small neighborhood. Return to the original
integral \eqref{ax28u:phase} and integrate in \(Y\) first. Its inner
integral is \(O_N((1+T\|D_gP\|)^{-N})\). Integration in the \(rs\)
corresponding \(P\)-coordinates proves \eqref{ax28u:loss}.
\end{proof}

\section{The spectral mass in the cusp}\label{ax28u:mass}
\sectionopening{In this section, we combine Lemma~\ref{lem:weyl}
with a local estimate for cusp forms. This allows us to
integrate the kernel of Section~\ref{ax28u:arch} against a
compactly supported function \(a\), and to remove the factor
\(m_a(F)\) when counting zeros in Section~\ref{ax28u:finish}.}

\begin{lemma}[Mass outside a compact set]\label{ax28u:tail}
For every fixed compact spectral set \(E\) and every \(\xi>0\)
there is \(0\le a\le1\) smooth of compact support on \(X\) such that,
with \(m_a(F)\) as in \eqref{eq:natural},
\[
 \limsup_{T\to\infty}T^{-d}\sum_{t_F/T\in E}(1-m_a(F))<\xi .
\]
\end{lemma}
\begin{proof}
By Borel's reduction theory \cite{Borel}, it suffices to
consider a Siegel set \(g=ua_0\) with \(u\) bounded
upper unitriangular, \(a_0=\operatorname{diag}(a_1,\ldots,a_n)\)
positive of determinant one, \(y_i=a_i/a_{i+1}\ge c>0\).
Here the simple roots are in order from the top. Write
\(Y_{ij}=a_i/a_j\) for \(i<j\). Volume is a constant times
\(\prod_{i<j}Y_{ij}^{-1}\,du\prod_i d\log y_i\).
Such sets, including fixed enlargements, have finite overlap.

Indeed the \((n+1-j)\)-th successive minimum of the lattice spanned
by the horizontal vectors of \(g\) is comparable to \(a_j\).
Use the last \(n+1-j\) vectors for the upper bound, and the
first nonzero coefficient of an integral combination outside
the span of the last \(n-j\) for the lower bound. Thus if
\(\gamma ua_0=u'a'_0 k\) for two such representatives,
\(a_i'\asymp a_i\), and \(|\gamma_{ij}|\ll a_i/a_j\).
At every sufficiently large \(y_i\) integrality forces the
lower left block to vanish. Then \(k\) is block diagonal at
these positions, so \(a'_0ka_0^{-1}\) and hence \(\gamma\)
are bounded.

For \(y_i>T^2\) write \(u=n_i(z)\operatorname{diag}(u_1,u_2)\)
where \(n_i(z)\) is the unipotent radical of type \((i,n-i)\).
Extend the bounded \(z\)-region to finitely many integral unit cubes.
The periodic function of \(z\) has mean zero by cuspidality.
The invariant length of each derivative direction is \(O(1/y_i)\)
by conjugation with the bounded Levi unipotents and \(a_0\).
Poincar\'e's inequality on this torus and finite overlap give
\[
 \int_{y_i>T^2}|F|^2\,dg
 \ll T^{-4}\int_X|\nabla F|^2\ll_E T^{-2}.
\]
Indeed the Laplace eigenvalue is \(O_E(T^2)\). Sum using
\eqref{ax28u:weyl} on a containing ball.

For the remaining range we give the counting argument of
Blomer, Harcos and Maga \cite[Section~3.5, (74)]{BHM}
in our coordinates.
The number of integral unimodular \(\gamma\) with
\(A=g^{-1}\gamma g\) within \(O(1/T)\) of \(\mathrm{SO}(n)\) is
\[
 \ll \prod_{i<j}(1+Y_{ij}/T).
\]
Indeed \(\gamma=ua_0 A a_0^{-1}u^{-1}\) gives
\(|\gamma_{ij}|\ll a_i/a_j\) for all \(i,j\).
At each sufficiently large \(y_i\), both \(\gamma\) and \(A\)
are block upper triangular. Since \(A^{-1}=A^t+O(T^{-1})\),
the strictly upper blocks of \(A\) are \(O(1/T)\).
Within each diagonal block there are boundedly many choices
for the integral entries of \(\gamma\). For the remaining
entries in order of increasing \(j-i\), \((u^{-1}\gamma u)_{ij}\)
equals \(\gamma_{ij}\) plus known terms. This gives the count.

It follows that
\[
 \sum_{t_F/T\in E}|F(g)|^2\ll_E T^d\prod_{i<j}(1+Y_{ij}/T).
\]
In fact for a unit linear combination \(v\) of these forms, interior
elliptic estimates and Sobolev embedding on a lifted ball of radius
\(1/T\) give, for \(2m>d/2\),
\[
 |v(g)|^2\ll T^d\sum_{k=0}^m T^{-4k}
                \int_{B(g,1/T)}|\Delta^k v|^2 .
\]
The covering multiplicity is bounded by the preceding count with
a larger fixed constant, and \(\|\Delta^k v\|_{L^2(X)}\ll_E T^{2k}\).
Take the supremum over \(v\).
Thus the normalized integral over \(R<\max_i y_i\le T^2\) is
bounded by a constant times the integral there of
\(\prod_{i<j}(Y_{ij}^{-1}+1/T)\prod_i d\log y_i\).
The term without \(1/T\) is \(O(R^{1-n})\), and the others
total \(O(T^{-1}(1+\log T)^{n-1})\). Choose \(R\) large
and \(a=1\) on the compact image of \(\max y_i\le R\).
\end{proof}

\section{A mean square for primes with natural weights}\label{ax28u:primes}
\sectionopening{In this section, we apply Lemmas~\ref{ax28u:graph}
and~\ref{ax28u:osc} to the Hecke translates of the local kernel.
The resulting estimate for the natural average \eqref{eq:natural}
accounts for the term \(b_n\) in Theorem~\ref{ax28u:thm}.}

\begin{proposition}[The prime mean square]\label{ax28u:prime}
Let \(a\) be as in Lemma~\ref{ax28u:tail} and \(0<b'<b_n\).
For a Hermitian positive semidefinite matrix \((c_{pq})\) indexed by
primes \(p,q\le T^{nb'}\), suppose that
\[
 |c_{pq}|\ll(pq)^{-1/2},\qquad
 c_{pq}=0\ \text{if}\ |\log(p/q)|>T^{-1+\epsilon},\qquad
 \sum_p c_{pp}\ll1,\qquad \sum_p c_{pp}/p=o(1),
\]
where \(\epsilon>0\) is sufficiently small in terms of \(n,b'\).
Then
\begin{equation}\label{ax28u:pr}
 \limsup_{T\to\infty}
 \left(\mathbb E_h m_a(F)\sum_{p,q}c_{pq}\lambda_F(p)
               \overline{\lambda_F(q)}
          -\frac{\int_X a}{V_X}\sum_p c_{pp}\right)\le0.
\end{equation}
\end{proposition}
\begin{proof}
We first specify the convention for the Hecke action.
Write \(\lambda_F^{\rm op}(H)\) for the eigenvalue of the
classical operator \(H\) acting on \(F\) by translations on
the left as below. The standard character on these operators
will be
\begin{equation}\label{ax28norm:dual}
 \lambda_F(H)=\overline{\lambda_F^{\rm op}(\overline H)}
             =\lambda_{\bar F}^{\rm op}(H),
\end{equation}
where \(\overline H\) conjugates the coefficients.
In fact the classical representative \(\Gamma A\) with
\(\det A>0\) corresponds in \eqref{ax28norm:quotient} to the
finite right coset \(A_f^{-1}K_f\). Translation by
\(A_f^{-1}\) there is translated back to the real component
by multiplication on the left by \(A\). The elementary
divisors give the inverse finite double coset. Thus by
unitarity the eigenvalues on \(F\) for these classical
double cosets are the conjugates of the standard ones.
We give the computation for each elementary symmetric function
in Section~\ref{sec:finite-hecke}.

We use \(\bar F\) in Bessel's inequality and keep the
original spectral weight \(h(t_F/T)\). Since
\(t_{\bar F}=-t_F\) up to permutation, choose the restriction
of \(f\) in Lemma~\ref{ax28u:mult} to be
\(h_0(t)+\nu h_1(t)\), with \(h_1\) smooth, invariant, nonnegative,
equal to one on the support of \(h_0\) and of compact regular support.

The invariant extension by eigenvalues is smooth since it vanishes
near repeated eigenvalues. Use the corresponding sign if the spherical
convention is reversed. With \(\nu>0\) fixed we have
\(|m_T(\bar F)|^2\ge h(t_F/T)\) for all large \(T\).
Also \(m_a(\bar F)=m_a(F)\). The parameter \(\nu\)
will tend to zero after the limit in \(T\).

Let \(\Gamma=\mathrm{SL}_n(\mathbb Z)\), with \(\bar\Gamma\) its
effective image. Use integral matrices \(A\) of determinant \(p\)
modulo left multiplication by \(\Gamma\), and put
\(A_0=p^{-1/n}A\). The usual unitary normalization of the standard
Hecke operator is
\[
 \mathcal T_p v(P)=p^{-(n-1)/2}\sum_A v(A_0.P).
\]
The elementary divisors are \(1,\ldots,1,p\), so
\(\mathcal T_p\bar F=\lambda_F(p)\bar F\)
by \eqref{ax28norm:dual}.

Periodize \(L_T(P,Z)\) in \(Z\) over \(\bar\Gamma\). Apply Bessel's
inequality in \(Z\) for the orthonormal system
\(\{F\}\) on \(X\) to finite linear combinations of its translates
in \(P\) by the \(\mathcal T_p\). Their cuspidal coefficients are the
corresponding combinations of \(m_T(\bar F)\lambda_F(p)\bar F(P)\).
Decompose \((c_{pq})\) into a sum of positive rank-one matrices
and add. Unfolding the squared norms bounds the unnormalized
spectral sum at \(P\) by
\begin{equation}\label{ax28u:bessel}
 \sum_{p,q}\frac{c_{pq}}{(pq)^{(n-1)/2}}
 \sum_{A,B}\ \sum_{\gamma_1\in\bar\Gamma}
 K_T(P,(A_0^{-1}\gamma_1 B_0).P),
\end{equation}
where \(\det B=q\). Only the positivity of the squared norms is used.
For the integral against \(a\) use a smooth compactly supported
lift to \(\mathcal P\) whose \(\bar\Gamma\)-sum is \(a\). For example
multiply the pullback of \(a\) by a nonnegative bump and divide by
the sum of its translates, positive on a neighborhood of the
support. Its integral is \(\int_X a\).

Write \(\gamma=A^{-1}\gamma_1B\), choosing either representative
of a central sign. Then \(\det\gamma=q/p\), and the matrix in the
kernel is \((p/q)^{1/n}\gamma\).
We distinguish the two possibilities.

\proofstep{Integral matrices}
An integral \(\gamma\) requires \(p=q\), so \(\gamma\in\Gamma\).
Each such element modulo the center occurs exactly
\[
 d_p=1+p+\cdots+p^{n-1}
\]
times. Indeed the lattices \(\mathbb Z^n A\) are precisely the
index-\(p\) sublattices, counted by the hyperplanes modulo \(p\).
For each \(A\), the equality \(A\gamma=\gamma_1B\) determines \(B\)
and then \(\gamma_1\) modulo the center. The identity of the
effective group occurs once per \(A\). Only boundedly many integral
matrices meet the compact set of Lemma~\ref{ax28u:osc}. Those other
than the identity in the effective group contribute \(o(T^d)\)
in total by \eqref{ax28u:loss}. The identity contributes, after
division by \(T^d\),
\begin{equation}\label{ax28u:diag}
 \left(\int_X a\right)J(f)\sum_p c_{pp}+o(1),
\end{equation}
using \(d_p/p^{n-1}=1+O(1/p)\) and the two diagonal hypotheses.

\proofstep{Nonintegral matrices}
The lattice
\[
 \{v\in\mathbb Z^n:v\gamma\in\mathbb Z^n\}
 \supseteq \mathbb Z^n A
\]
is proper, so equality holds because the index on the right is prime.
It determines \(A\), and \(A\gamma\) determines \(B,\gamma_1\).
Moreover the denominator of \(\gamma\) is \(p\), and its determinant
then determines \(q\), also when \(p=q\). Thus summing over all primes
introduces no further multiplicity. The graph of \(\gamma^t\) has
height \(p\det(I+\gamma\gamma^t)^{1/2}\asymp p\) on the compact set.

Group \(Q\le p<2Q\) dyadically. Then \(q\asymp Q\) and
\((p/q)^{1/n}=1+O(\delta)\) with \(\delta=T^{-1+\epsilon}\).
For the rapidly decreasing part of Lemma~\ref{ax28u:osc}, a
polynomial bound for the number of matrices suffices, from the
denominators and compactness alone. Otherwise \(\gamma^t\) lies
within \(O(\delta)\) of a bounded involution of the same signature
as in that lemma. The coefficient of each term in
\eqref{ax28u:bessel} is \(O(Q^{-n})\).
By Lemma~\ref{ax28u:graph}, after division by \(T^d\) the contribution
for \(rs>0\) is
\begin{equation}\label{ax28u:exp}
 \ll_\epsilon Q^\epsilon T^{-rs}
     (1+Q\delta^r)^r(1+Q\delta^s)^s .
\end{equation}
Set \(x=\log Q/\log T\), \(u=\min(r,s)\), \(v=\max(r,s)\).
Up to \(O_n(\epsilon)\) its exponent in \(T\) is
\[
 -rs+r(x-r)_++s(x-s)_+
 =
 \begin{cases}
 -rs & x\le u,\\
 u(x-n)&u\le x\le v,\\
 nx-n^2+rs&v\le x .
 \end{cases}
\]
Since \(s\) is even and \(x\le nb'<nb_n\), these quantities are
uniformly negative in the indicated ranges. For \(rs=0\) we obtain
\(O_\epsilon(Q^\epsilon Q\delta^n(1+Q\delta^n)^{n-1})\), also
with a power saving. Choosing \(\epsilon\) small, the sum over
\(O_n(\log T)\) intervals is \(o(1)\).

Finally divide \eqref{ax28u:diag} by \(Z_h/T^d\) and use
\eqref{ax28u:weyl}. Since \(J(f)\to\mathcal J(h)>0\) as
\(\nu\downarrow0\), this proves \eqref{ax28u:pr}.
\end{proof}

\section{Higher prime powers and the variance of the prime sum}
\label{ax28u:powers}
\sectionopening{In this section, we estimate a trace in which the
two Hecke indices may have common prime factors of arbitrary
multiplicity. For higher prime powers the diagonal sum tends
to zero in Section~\ref{ax28u:zeros}. In the variance estimate
of Section~\ref{sec:variance-plus} the main diagonal terms
cancel. In both cases we may restrict the orthogonal factor
of the real kernel to a neighborhood of the identity, allowing
a fixed constant in the diagonal bound.}

\subsection{The coefficients of a Hecke operator}\label{sec:finite-hecke}
In this subsection, we bound the coefficients in the trace
of Proposition~\ref{ax28y:prod} by evaluating a positive sum
on triangular representatives. We work with the double cosets of \(\Gamma\) in
\(\mathrm{GL}_n^+(\mathbb Q)\), keeping the determinant as part of
the index. Write \(c_H(A)\) for the coefficient of the left coset
\(\Gamma A\) in a finite Hecke operator \(H\). It is constant on
the double coset. On the real quotient the action is
\[
 (Hv)(g)=\sum_{\Gamma A}c_H(A)v(A_0g),\qquad
 A_0=(\det A)^{-1/n}A .
\]
The adjoint uses the inverse double coset and the conjugate
coefficient. Indeed for the double coset of \(A\), unfold the
pairing on the quotient to \(\Gamma_A\backslash G\), where
\(\Gamma_A=\Gamma\cap A^{-1}\Gamma A\). The substitution
\(g\mapsto A_0g\) preserves Haar measure and takes this quotient
onto \(\Gamma_{A^{-1}}\backslash G\). Folding back gives the
adjoint with no extra index factor.

Transposition reverses
convolution and fixes each double coset by the Smith normal form.
Indeed, if both integral changes of basis have determinant \(-1\),
insert the same diagonal reflection on either side of the diagonal
form. Thus the algebra is commutative. These identities continue
to hold upon passing to the action on the real quotient.

Choose the upper triangular representative \(R\) of \(\Gamma A\)
in Hermite normal form with positive diagonal. One can first
clear a common denominator. Put
\begin{equation}\label{eq:hermite}
 \chi(R)=\prod_{i=1}^n R_{ii}^{(n+1-2i)/2},\qquad
 \mathcal N(H)=\sum_{\Gamma A}|c_H(A)|\chi(R).
\end{equation}
The diagonal is the same for any upper triangular representative
with positive diagonal. Multiplying two such representatives
multiplies their diagonals. It follows by taking products of the
left coset representatives that
\begin{equation}\label{eq:hecke-norm}
 \mathcal N(H_1H_2)\le\mathcal N(H_1)\mathcal N(H_2),
 \qquad \mathcal N(H^*)=\mathcal N(H).
\end{equation}
For the equality use the automorphism \(A\mapsto w_0 A^{-t}w_0\),
where \(w_0\) reverses the coordinates. It preserves \(\Gamma\),
takes each double coset to its inverse by the Smith normal form,
and reverses and inverts the diagonal of a triangular matrix.

For a rational matrix \(\gamma\) of positive determinant write
\[
 \Lambda_\gamma=\{v\in\mathbb Z^n:v\gamma\in\mathbb Z^n\},
 \quad C_\gamma=\mathbb Z^n/\Lambda_\gamma,\quad
 r=|C_\gamma|,\quad r'=|C_{\gamma^{-1}}|.
\]
We write vectors on the left. Since
\(\Lambda_\gamma\gamma=\Lambda_{\gamma^{-1}}\), we have
\(\det\gamma=r'/r\).

\begin{lemma}[A bound for the coefficients]\label{lem:hecke-coefficient}
For every \(\rho>0\) we have
\begin{equation}\label{eq:hecke-coefficient}
 |c_H(\gamma)|\ll_\rho
 \mathcal N(H)(rr')^{-n/2+\rho}
 \bigl(|\operatorname{Aut}C_\gamma|\,
       |\operatorname{Aut}C_{\gamma^{-1}}|\bigr)^{1/2}.
\end{equation}
\end{lemma}
\begin{proof}
Take the positive Smith diagonal \(D\) in the double coset,
ordered so that the valuations at each prime are decreasing.
The negative valuations with signs changed give the exponents
of the cyclic factors of \(C_\gamma\), and the positive ones
give those of \(C_{\gamma^{-1}}\). Let \(a_{p,k}\) and \(a'_{p,k}\)
count the exponents at \(p\) at least \(k\) in the two groups.
Summing \(n+1-2i\) over the first \(a'_{p,k}\) and over the last
\(a_{p,k}\) positions gives
\[
 \chi(D)^2=(rr')^n
     \prod_p p^{-\sum_{k\ge1}(a_{p,k}^2+(a'_{p,k})^2)} .
\]
By the automorphism formula in Lemma~\ref{ax28u:groups}, the
reciprocal of the product is at most
\(2^{2n\omega(rr')}|\operatorname{Aut}C_\gamma|
|\operatorname{Aut}C_{\gamma^{-1}}|\), where \(\omega(l)\)
counts the distinct prime factors of \(l\).
Use the divisor bound and
\(|c_H(\gamma)|\chi(D)\le\mathcal N(H)\).
\end{proof}

Let \(E_{p,i}\), \(0\le i\le n\), be the sum over the sublattices
of \(\mathbb Z^n\) with quotient \((\mathbb Z/p\mathbb Z)^i\),
multiplied by \(p^{-i(n-i)/2}\). The lattice belonging to
\(\Gamma A\) is \(\mathbb Z^n A\). Thus \(E_{p,1}=\mathcal T_p\).
In the Satake convention of Proposition~\ref{ax28u:prime},
\[
 \lambda_F(E_{p,i})=e_i(\alpha_{1,F}(p),\ldots,\alpha_{n,F}(p)),
\]
where \(e_i\) is the elementary symmetric function and the
convention is \eqref{ax28norm:dual}.

We recall the computation of the normalized Satake transform in
this case. For a triangular representative let \(S\) be the set of
the \(i\) positions with diagonal \(p\). The remaining diagonal
entries are one. Since the lattice contains \(p\mathbb Z^n\), uniqueness of
the reduced representative gives
\[
 R_{ab}=p\,\delta_{ab}\qquad(a\in S,\ 1\le b\le n).
\]
The free entries modulo \(p\)
are at the positions \(a<b\) with \(a\notin S,\ b\in S\).
If their number is \(N_S\), then
\(\chi(R)=p^{i(n-i)/2-N_S}\). For the upper triangular
Borel \(B\), the normalized spherical vector at \(R_p^{-1}\)
contributes
\[
 \delta_B^{1/2}(R_p^{-1})\prod_{b\in S}\alpha_{b,F}(p)^{-1}
 =\chi(R)\prod_{b\in S}\alpha_{b,F}(p)^{-1}.
\]
Thus summing the \(p^{N_S}\) choices and multiplying by
\(p^{-i(n-i)/2}\) gives the inverse monomial on \(F\).
The multiset of inverses of the Satake parameters equals
that of their conjugates by unitarity. Summing over \(S\)
and using \eqref{ax28norm:dual} gives the asserted formula.
The same calculation at all parameters equal to one gives
\begin{equation}\label{eq:elementary-norm}
 \mathcal N(E_{p,i})=\binom ni .
\end{equation}

\subsection{A restriction on the orthogonal factor}\label{sec:small-angle}
In this subsection, we modify the kernel of
Section~\ref{ax28u:arch} so that only scalar involutions occur.
Fix \(h,a\) as in \eqref{eq:natural}. Use the multiplier of
Proposition~\ref{ax28u:prime} with a fixed \(\nu>0\), so that
\(|m_T(\bar F)|^2\ge h(t_F/T)\) for all large \(T\).
Write \(K_0=K/Z\). On \(G/Z\) use the measure \(dg=dP\,dk\)
in \(g=P^{1/2}k\), with \(dk\) of mass one on \(K_0\).
Write \(k(x)\) for the orthogonal factor in \(x=\exp(B)k(x)\).
For a smooth nonnegative \(\psi\) of integral one on \(K_0\), put
\begin{align}
 L_T^\psi(g,g_1)&=L_T(gg^t,g_1g_1^t)\psi(k(g^{-1}g_1)),\notag\\
 K_T^\psi(g,g_2)&=\int_{G/Z}L_T^\psi(g,g_1)
                 \overline{L_T^\psi(g_2,g_1)}\,dg_1 .
 \label{eq:short-kernel}
\end{align}
Averaging \(L_T^\psi\) over right translation of \(g_1\) by
\(K_0\) recovers \(L_T\). In particular the multiplier on
the spherical forms is unchanged.

Let \(\mathcal K_\psi\) denote the periodization of \(K_T^\psi\)
in the second argument over \(\bar\Gamma\). Define
\begin{equation}\label{eq:trace-functional}
 \mathcal B_\psi(H)=T^{-d}\int_{\bar\Gamma\backslash(G/Z)}
 a(gg^t)(H\mathcal K_\psi)(g,g)\,dg ,
\end{equation}
where \(H\) acts on the first variable. Take a smooth compact
lift \(\widetilde a\) on \(\mathcal P\) whose \(\bar\Gamma\)-sum
is \(a\), as in Proposition~\ref{ax28u:prime}. Put
\[
 J_\psi(x)=T^{-d}\int_{G/Z}\widetilde a(gg^t)
                                K_T^\psi(xg,g)\,dg .
\]

\begin{lemma}[The trace near the identity]\label{lem:kernel-trace}
For every finite Hecke operator \(H\),
\begin{align}
 T^{-d}\sum_F h(t_F/T)m_a(F)|\lambda_F(H)|^2
     &\le\mathcal B_\psi(HH^*),\label{ax28y:bess}\\
 \mathcal B_\psi(H)
     &=\sum_{\gamma\in\mathrm{GL}_n^+(\mathbb Q)/Z}
                   c_H(\gamma)J_\psi(\gamma_0).
 \label{eq:unfolded-trace}
\end{align}
For fixed \(\psi\), \(J_\psi\) is bounded and vanishes outside a
fixed compact set. There is a fixed \(\psi\) for which, with
\(\delta=T^{-1+\epsilon}\), \(0<\epsilon<1\),
\begin{equation}\label{eq:scalar-support}
 J_\psi(x)\ll_A T^{-A}\quad\text{for every }A>0
 \quad\text{unless}\quad \min_{z\in Z}\|x-z\|\ll\delta .
\end{equation}
For this choice write \(\mathcal B=\mathcal B_\psi\).
In particular \(\mathcal B(1)\ll1\).
\end{lemma}
\begin{proof}
\proofstep{Bessel's inequality}
The periodized \(L_T^\psi\) gives a right convolution operator
on the quotient. Its product with its adjoint has kernel
\(\mathcal K_\psi\), by unfolding. These convolutions commute
with the left Hecke operations. Thus applying \(H\) to the
first variable of the periodized \(L_T^\psi\) and taking the
squared norm in the second variable gives the diagonal of
\(H\mathcal K_\psi H^*=HH^*\mathcal K_\psi\).

Against the orthonormal system \(\{F\}\) the
coefficients are \(m_T(\bar F)\lambda_F(H)\bar F(g)\) by
\eqref{ax28norm:dual}. This holds also for complex coefficients
of \(H\).
Integrate Bessel's inequality to obtain \eqref{ax28y:bess}.
For \eqref{eq:unfolded-trace} lift the integral to \(G/Z\)
and use simultaneous left invariance to transfer each translate
in the second variable to the first. This enumerates the
rational matrices in each left coset once modulo \(Z\).

\proofstep{The restriction to scalar matrices}
The spatial cutoffs give compactness. By integration over \(K_0\)
the diagonal of \(K_T^\psi\) is the diagonal of \(K_T\) times
\(\int_{K_0}\psi^2\). Lemma~\ref{ax28u:mult} and Cauchy--Schwarz
give \(J_\psi(x)\ll1\), so \(\mathcal B_\psi(1)\ll1\) since only
boundedly many integral matrices occur.

The proof of Lemma~\ref{ax28u:osc} applies with two additional
smooth factors and with the order of the arguments of the
kernel reversed. Indeed, in the coordinates
\(g=P^{1/2}k_0,\ g_1=R^{1/2}k_1\) the extra factors are
smooth in \(P,R,x,k_0,k_1\) on the spatial support.

After the substitution
\(R=P^{1/2}\exp(2U/T)P^{1/2}\) their derivatives of any fixed
order in \(P\) are uniformly bounded there. Simultaneous scalar
dilation leaves the angular arguments unchanged. Thus the
amplitude in \eqref{ax28u:phase} still satisfies all the required
bounds after integration in \(k_0,k_1\). Reversing the arguments
conjugates the kernel.

Take the support of \(\psi\) sufficiently near the identity
in \(K_0\), shrinking the support of \(\omega\) in
\eqref{ax28u:kernel} if necessary. On the support of both
factors of \eqref{eq:short-kernel}, the product
\[
 g^{-1}xg=(g^{-1}g_1)((xg)^{-1}g_1)^{-1}
\]
is then so close to the identity modulo \(Z\) that
\(|\operatorname{tr}x|>n-1\). Every nonscalar involution has
absolute trace at most \(n-2\). This proves
\eqref{eq:scalar-support}.
\end{proof}

\subsection{The trace for general indices}\label{ax28y:product}
In this subsection, we combine Lemmas~\ref{lem:hecke-coefficient}
and~\ref{lem:kernel-trace} to treat general integral indices.
For a finite set \(\mathcal I\) of positive integers write
\(\mathcal D(\mathcal I)=\{r:r\mid m\text{ for some }m\in\mathcal I\}\).
Only the number of these divisors will occur in the error term.

\begin{proposition}[A trace estimate for integral indices]\label{ax28y:prod}
Fix \(\theta>0\), \(0<\epsilon<1\) and \(\delta=T^{-1+\epsilon}\).
Let \(\mathcal I\subset[1,Y]\) with \(Y\le T^{\theta}\).
For each \(m\in\mathcal I\) let \(U_m\) be supported on integral
matrices of determinant \(m\), with
\(\mathcal N(U_m)\ll_\rho T^\rho\) for every \(\rho>0\).
Put \(u_m=c_{U_mU_m^*}(I)\). Suppose
\[
 |z_{mm'}|\ll(mm')^{-1/2},\qquad
 z_{mm'}=0\quad\text{unless}\quad |\log(m/m')|\ll\delta .
\]
Then for every \(\rho>0\),
\begin{align}
 \sum_{m,m'\in\mathcal I}z_{mm'}\mathcal B(U_mU_{m'}^*)
 &=\mathcal B(1)\sum_{m\in\mathcal I} z_{mm}u_m\notag\\
 &\quad+O_\rho\bigl(T^\rho|\mathcal D(\mathcal I)|
             \delta^n(1+Y\delta^n)^{n-1}\bigr).
 \label{ax28y:trace}
\end{align}
Moreover \(0\le u_m\le\mathcal N(U_m)^2\).
\end{proposition}
\begin{proof}
\proofstep{The two indices}
In \eqref{eq:unfolded-trace} a matrix from \(U_mU_{m'}^*\)
has the form \(\gamma=B^{-1}A\) with \(A,B\) integral of
determinants \(m,m'\), respectively. Since
\(\mathbb Z^n B\subseteq\Lambda_\gamma\) and
\(\mathbb Z^n A\subseteq\Lambda_{\gamma^{-1}}\), we have
\[
 m=ar',\qquad m'=ar
\]
for the same positive integer \(a\). The logarithmic condition
gives \(r'\asymp r\) and \(\det\gamma=1+O(\delta)\).
If either \(\gamma\) or its inverse is integral, its determinant
must be one. Then \(m=m'\) and the integral matrices give
exactly the first term on the right of \eqref{ax28y:trace}.
The coefficient of the identity in \(U_mU_m^*\) is the sum of
the absolute squares of the left coset coefficients of \(U_m\).
The upper bound follows from \eqref{eq:hecke-norm}.

For a nonintegral \(\gamma\), \eqref{eq:hecke-norm} and
Lemma~\ref{lem:hecke-coefficient} give
\begin{equation}\label{eq:total-coefficient}
 \sum_{m,m'}\big|z_{mm'}c_{U_mU_{m'}^*}(\gamma)\big|
 \ll_\rho \frac{T^\rho}{r^{n+1}}
  \max\bigl(|\operatorname{Aut}C_\gamma|,
           |\operatorname{Aut}C_{\gamma^{-1}}|\bigr).
\end{equation}
Indeed summing over \(a\le Y\) gives \(\sum_{a\le Y}1/a\)
after taking out \((rr')^{-1/2}\) from the coefficient bound.
Here and below we use arbitrarily small positive exponents in
the intermediate estimates. There are only polynomially many
matrices in the compact set since \(r\gamma\) is integral and
\(r\le Y\). Hence by \eqref{eq:scalar-support} we may restrict
to \(\gamma\) within \(O(\delta)\) of \(Z\), with an error
smaller than any power of \(T^{-1}\). We used here that
\(\gamma_0-\gamma=O(\delta)\).

\proofstep{Counting with the group fixed}
For an abelian group \(D\) of order \(r>1\), the number of
these matrices with \(C_\gamma\simeq D\) is
\begin{equation}\label{eq:fixed-group}
 \ll_\rho\frac{r^{n+\rho}}{|\operatorname{Aut}D|}
       (r\delta^n)(1+r\delta^n)^{n-1}.
\end{equation}
To see this, use the columns of \(\gamma^t\) modulo \(\mathbb Z^n\).
They generate the image of \(v\mapsto v\gamma\bmod\mathbb Z^n\),
which is isomorphic to \(D\). As in Lemma~\ref{ax28u:graph},
write these columns as \(f(x_i)\) for an injection
\(f:D\to\mathbb T^n\) and generators \(x_1,\ldots,x_n\).
Each fractional matrix has \(|\operatorname{Aut}D|\) such
presentations and boundedly many lifts near \(Z\).

Apply the proof of Lemma~\ref{ax28u:block} with \(m=n\).
All the \(f(x_i)\) are in the small box. Their lifts belong
to the space \(W\) in that proof. Since the \(x_i\) generate
\(D\), the inverse image of \(W\bmod\mathbb Z^n\) is all of
\(D\). Thus only the subgroup \(J=D\) occurs, saving the
factor \(S(D)\). Also \(\dim W\ge1\), since \(r>1\).
The bound before division by \(|\operatorname{Aut}D|\) is
therefore \(O_\rho(r^{n+\rho}\sum_{h=1}^n(r\delta^n)^h)\).
This proves \eqref{eq:fixed-group}.

If the second group in \eqref{eq:total-coefficient} has the
larger automorphism group, count the inverses instead.
Inversion preserves the \(O(\delta)\) condition and interchanges
\(r,r'\), which are comparable and both in \(\mathcal D(\mathcal I)\).
In either order the automorphism factor cancels. There are
\(O_\rho(r^\rho)\) group types by Lemma~\ref{ax28u:groups}.
Thus for each possible index the bound is
\(O_\rho(T^\rho\delta^n(1+Y\delta^n)^{n-1})\), proving
\eqref{ax28y:trace}.
\end{proof}

\subsection{Higher powers of primes}\label{sec:power-sums}
In this subsection, we apply Proposition~\ref{ax28y:prod} to
the coefficients in the logarithmic derivative of \(L(s,F)\).
Let \(V_{p,j}\) be the sum over all sublattices of index \(p^j\),
multiplied by \(p^{-j(n-1)/2}\), with \(V_{p,0}=1\).
We first give a bound which is polynomial in \(j\).

\begin{lemma}[The power sums of the Satake parameters]\label{lem:power-operator}
For \(j\ge1\) put
\begin{equation}\label{eq:power-operator}
 P_{p,j}=\sum_{i=1}^{\min(n,j)}(-1)^{i+1}iE_{p,i}V_{p,j-i}.
\end{equation}
Then \(\lambda_F(P_{p,j})=a_F(p^j)\) in our Satake convention,
and \(\mathcal N(P_{p,j})\ll_n (1+j)^{n-1}\).
\end{lemma}
\begin{proof}
For fixed diagonal \(p^{b_1},\ldots,p^{b_n}\) with
\(\sum b_i=j\), \(b_i\ge0\), there are
\(p^{\sum_i(i-1)b_i}\) reduced upper triangular representatives.
Multiplying this number by \(\chi\) and by \(p^{-j(n-1)/2}\)
gives one. Consequently
\[
 \mathcal N(V_{p,j})=\binom{n+j-1}{n-1}.
\]
The asserted bound follows from \eqref{eq:hecke-norm}
and \eqref{eq:elementary-norm}.

In the Hecke algebra we have the formal identity
\begin{equation}\label{eq:reciprocal-hecke}
 \left(\sum_{i=0}^n(-1)^iE_{p,i}t^i\right)
 \left(\sum_{j\ge0}V_{p,j}t^j\right)=1 .
\end{equation}
Indeed fix a lattice of index \(p^j\), \(j>0\), with quotient
\(D\), and set \(d_0=\dim_{\mathbb F_p}D/pD\).
The intermediate lattices with elementary quotient of order
\(p^i\) in \(\mathbb Z^n\) correspond to subspaces of codimension
\(i\) in \(D/pD\). Denote their number by \(B_p(d_0,i)\).
In the coefficient of the given lattice the common normalization
is \(p^{-j(n-1)/2}\), with remaining factor
\[
 \sum_{i=0}^{d_0}(-1)^i p^{i(i-1)/2}B_p(d_0,i)
    =\prod_{k=0}^{d_0-1}(1-p^k)=0 .
\]
The identity follows by induction using
\(B_p(d,i)=B_p(d-1,i)+p^{d-i}B_p(d-1,i-1)\), with zero
values outside \(0\le i\le d\). Indeed by duality we may count
subspaces of dimension \(i\). Those outside a fixed hyperplane
meet it in dimension \(i-1\), with \(p^{d-i}\) choices for
the extension. This proves \eqref{eq:reciprocal-hecke}.
On \(F\) the first factor is
\(\prod_i(1-\alpha_{i,F}(p)t)\). Its negative logarithmic
derivative multiplied by \(t\) now gives
\eqref{eq:power-operator} and the stated eigenvalue.
\end{proof}

\begin{proposition}[Higher prime powers]\label{ax28x:powers}
Let \(J\ge2\) be an integer and
\[
 0<b'<\frac{n}{n-1+1/J},\qquad
 \mathcal I=\{p^j:j\ge J,\ p^j\le T^{nb'}\}.
\]
For a Hermitian positive semidefinite matrix indexed by
\(\mathcal I\) suppose that
\[
 |c_{mm'}|\ll(mm')^{-1/2},\qquad
 c_{mm'}=0\quad\text{if }|\log(m/m')|>T^{-1+\epsilon}.
\]
For sufficiently small \(\epsilon>0\) there is \(\tau>0\)
such that
\begin{equation}\label{eq:power-mean}
 \mathbb E_h m_a(F)\sum_{m,m'\in\mathcal I}
 c_{mm'}a_F(m)\overline{a_F(m')}
 \ll \sum_{p^j\in\mathcal I} c_{p^j,p^j}(1+j)^{2n-2}
          +T^{-\tau}.
\end{equation}
In particular, if \(c_{p^j,p^j}\ll(\log p)^2/(p^j\log^2T)\),
the left side is \(O((\log T)^{-2})\).
\end{proposition}
\begin{proof}
Write \((c_{mm'})\) as a sum of positive rank-one matrices
and apply \eqref{ax28y:bess} to each linear combination of the
\(U_{p^j}=P_{p,j}\). By Lemma~\ref{lem:power-operator},
\(\mathcal N(U_{p^j})\ll_n(1+\log T)^{n-1}\). Apply
Proposition~\ref{ax28y:prod} with \(Y=T^{nb'}\).
Apart from one, each divisor is a power \(p^k\) with
\(p\le Y^{1/J}\) and \(k\le\log Y/\log 2\). Hence
\[
 |\mathcal D(\mathcal I)|\ll Y^{1/J}\log T .
\]
The exponent of \(T\) in the error of \eqref{ax28y:trace} is
at most
\[
 nb'/J-n+n(n-1)(b'-1)_++O_n(\epsilon+\rho).
\]
This is negative for the stated \(b'\) and sufficiently small
\(\epsilon,\rho>0\). The bound on \(u_m\), together with
\(\mathcal B(1)\ll1\) and \(Z_h\asymp T^d\), proves
\eqref{eq:power-mean}. Finally
\(\sum_{p,\,j\ge2}(\log p)^2p^{-j}(1+j)^{2n-2}<\infty\).
\end{proof}

Thus for the higher powers together we can take any
\(b'<2n/(2n-1)\). The estimate for the primes in
Proposition~\ref{ax28u:prime} retains the restriction \(b'<b_n\).

\subsection{Variance of the prime term}\label{ax28y:variance}
In this subsection, we apply the same trace estimate to a
product of four Hecke operators. We will use the resulting
variance bound in Theorem~\ref{thm:members}.

\begin{proposition}[The prime variance]\label{ax28y:var}
Under the hypotheses of Proposition~\ref{ax28u:prime} with
\(b'<1/2\) and sufficiently small \(\epsilon>0\), we have
\begin{equation}\label{eq:prime-variance}
 \mathbb E_h m_a(F)
 \left|\sum_{p,q}c_{pq}\lambda_F(p)\overline{\lambda_F(q)}
                    -\sum_p c_{pp}\right|^2=o(1).
\end{equation}
More precisely, for some \(\tau>0\) the left side is
\(O(T^{-\tau}+\sum_p c_{pp}^2)\).
For \(c_{pp}\ll(\log p)^2/(p\log^2T)\) this is
\(O((\log T)^{-4})\).
\end{proposition}
\begin{proof}
Put \(H_1=\sum_{p,q}c_{pq}\mathcal T_p\mathcal T_q^*\),
\(b_p=c_{pp}\), and
\[
 u_p=c_{\mathcal T_p\mathcal T_p^*}(I)
     =\frac{1+p+\cdots+p^{n-1}}{p^{n-1}},
 \qquad B_0=\sum_p b_pu_p .
\]
Proposition~\ref{ax28y:prod} gives
\(\mathcal B(H_1)=\mathcal B(1)B_0+O(T^{-\tau})\)
for sufficiently small \(\tau>0\).
Since \(H_1\) is self-adjoint, it remains to compute
\(\mathcal B(H_1H_1^*)\).

By commutativity,
\[
 H_1H_1^*=\sum_{p,q,r,s}c_{pq}\overline{c_{rs}}\,
                 U_{ps}U_{rq}^*,\qquad
 U_{ps}=\mathcal T_p\mathcal T_s .
\]
This definition includes \(U_{p^2}=\mathcal T_p^2\).
For \(m=ps,\ m'=rq\) there are at most four ordered
factorizations of the pair. The combined coefficient is
\(O((mm')^{-1/2})\), supported on
\(|\log(m/m')|\le2T^{-1+\epsilon}\). Also
\(\mathcal N(U_m)\le n^2\). In \eqref{ax28y:trace} take
\(Y=T^{2nb'}\) and use \(|\mathcal D(\mathcal I)|\le Y\).
As \(2b'<1\), the error is \(O(T^{-\tau})\) for sufficiently
small \(\epsilon,\rho,\tau>0\).

The equality \(ps=rq\) holds precisely when
\(p=q,\ r=s\) or \(p=r,\ q=s\). In the first case the sum
of the diagonal coefficients is
\[
 \sum_{p,r}b_p b_r u_{pr}=B_0^2+O_n\left(\sum_p b_p^2\right).
\]
Indeed \(u_{pr}=u_pu_r\) for \(p\ne r\), since for coprime
indices the intermediate lattice of the specified index is
unique, and \(u_{p^2}\le n^4\). Moreover
\(\sum_p |b_p|^2\ll\sum_p |b_p|/p=o(1)\).
In the second case it remains to take \(p\ne q\), giving
\[
 \sum_{p\ne q}|c_{pq}|^2u_{pq}
       \ll_n T^{-1+\epsilon}\log T=o(1).
\]
In fact a distinct \(q\) in the support requires
\(p\gg T^{1-\epsilon}\), and there are \(O(pT^{-1+\epsilon})\)
choices for it. We conclude that
\[
 \mathcal B\bigl((H_1-B_0)(H_1-B_0)^*\bigr)
       \ll T^{-\tau}+\sum_p b_p^2 .
\]
Apply \eqref{ax28y:bess} to \(H_1-B_0\), use \(Z_h\asymp T^d\)
and observe that
\[
 \left|B_0-\sum_p b_p\right|^2
     \ll\left(\sum_p |b_p|/p\right)^2\ll\sum_p |b_p|^2 .
\]
The last assertion follows by summing \((\log p)^4/p^2\).
\end{proof}

\part{Simple critical zeros and distinct zeros}

\section{The explicit formula and the second moment}\label{ax28u:zeros}
\sectionopening{In this section, we deduce a second moment for
the sum over zeros from the estimates of
Sections~\ref{ax28u:primes} and~\ref{ax28u:powers}. We keep a
general weight \(W\) for the applications in
Sections~\ref{ax28u:finish} and~\ref{ax28ct:section}.}

Fix
\(0<b<b'<b_n\), a bounded nonnegative continuous even \(W\)
supported in \([-b,b]\), and \(0\le H\le1\) smooth of compact
support in \((-1,1)\). Put
\[
 \ell=n\log T,\quad M=T\ell/(2\pi),\quad z_\rho=(\rho-1/2)/i,
 \qquad \|S\|_W^2=M^{-1}\int W(u)|S(u)|^2\,du.
\]
With \(\widehat H(v)=\int H(x)e^{-2\pi ivx}\,dx\), take
\(\widehat H_T(v)=\widehat H(v)\chi_0(v/T^\beta)\), where
\(\chi_0\) is smooth, even, real, one near zero, supported on
\([-2,2]\), and \(0<\beta<\min(\epsilon,1/30),\ \epsilon<1/4\) with \(\epsilon\)
sufficiently small for Propositions~\ref{ax28u:prime}
and~\ref{ax28x:powers}. At nonreal \(z_\rho\)
set \(w_z=H_T(z/T)\), using the entire Fourier inverse.
At real \(z\) project this value onto \([0,1]\). Define
\[
 S_F(u)=\sum_{|\Rea z|\le T}w_z e^{i\ell uz}
\]
with multiplicities. The functional equation pairs \(z\)
with \(\bar z\) and \(w_{\bar z}=\overline{w_z}\).

\begin{proposition}[The second moment over the family]\label{ax28u:pair}
For \(h,a,m_a(F)\) as in Proposition~\ref{ax28u:prime},
\begin{equation}\label{ax28u:energy}
 \limsup_{T\to\infty}\mathbb E_h m_a(F)\|S_F\|_W^2
 \le \|H\|_2^2\left(W(0)+\int_{\mathbb R}|u|W(u)\,du\right).
\end{equation}
Uniformly on the spectral set,
\(N=2M+O(T)\) and \(\sum w_z=M\int H+O_H(T)\).
\end{proposition}
\begin{proof}
For \(G_F\) as in Section~\ref{sec:normalizations}
and \(x=1/2,2\), put
\(B_x(t)=2\Rea(G_F'/G_F)(x+it)\).
Stirling gives
\[
 B_x(t)=\sum_j\log(2+|t+t_{j,F}|)+O_n(1),\qquad
 \int_{-T}^T|B_x(t)-\ell|^2dt\ll T .
\]
For the integral scale by \(T\) and use local integrability of
\(\log^2|x|\). By \cite[Proposition~3.3]{MS}, see also \cite{LRS},
\[
 |\Rea\mu_j|\le 1/2-1/(n^2+1),\qquad
 |\alpha_{j,F}(p)|\le p^{1/2}.
\]
In particular the Stirling estimates hold uniformly up to the
walls, and the finite logarithmic derivative at \(2+it\) is
bounded uniformly in \(F\).

Center the Hadamard product of \(\Lambda(s,F)\) at \(1/2\),
first dividing out a possible central zero. By the functional
equation the linear exponential has purely imaginary logarithmic
derivative. The real parts of the convergence terms cancel in
pairs under \(\rho\mapsto1-\bar\rho\), with absolute convergence
by the strip bound and order one. Restoring the central zero
and taking real parts at \(2+it\), we obtain
\[
 \sum_{\rho=\sigma+i\gamma}
 \frac{2-\sigma}{(2-\sigma)^2+(t-\gamma)^2}
 =\tfrac12 B_2(t)+O_n(1).
\]
Thus a unit interval about \(t\) contains \(O(\log(2+T+|t|))\)
zeros. On integrating from \(a_1\) to \(a_2\) in \([-T,T]\),
each summand with \(|\gamma|\le4T\) gives
\(\pi\ind_{[a_1,a_2]}(\gamma)\) up to
\(O(\sum_{j=1,2}(1+|\gamma-a_j|)^{-1})\).
These errors sum to \(O(\log^2 T)\) and the other integrals
sum to \(O(\log T)\) by the unit count. Consequently
\[
 \#\{\rho:a_1\le\Im\rho\le a_2\}
 =(a_2-a_1)\ell/(2\pi)+O(T).
\]

On the real axis \(H_T-H\) is rapidly small in every Schwartz
seminorm. All derivatives of \(H_T\) at \(x+iy\) for
\(|y|\le1/(2T)\) decrease faster than any power of \(1+|x|\),
uniformly in \(T\), by integration by parts. Hence
\(w_z=H(\Rea z/T)+O_H(T^{-1})\), proving the trace formula by
partial summation. For \(|\Rea z|>T\), all derivatives of \(H\)
vanish at \(\Rea z/T\). Taylor expansion gives
\(H_T(z/T)\ll_{A,k}T^{-A}(1+|\Rea z|/T)^{-k}\) for any \(A,k\).
Using \(|e^{i\ell uz}|\le T^{nb/2}\) and the unit count,
we may remove the projection at the real points and extend the
sum to all zeros with \(O_A(T^{-A})\) error.

Apply the explicit formula of
\cite[Proposition~2.1, (2.16)]{RS}
to \(H_T(t/T)e^{i\ell ut}\), whose Fourier transform is smooth
of compact support. There is no pole term and the finite conductor
is one. With
\[
 \Theta^\pm_m(u)=\frac T{2\pi}
      \widehat H_T\left(\frac{T}{2\pi}(\pm\log m-\ell u)\right)
\]
we obtain
\begin{align}
 S_F(u)&= M\widehat H_T(-Mu)
 -\sum_{p,j\ge1}\frac{\log p}{p^{j/2}}
 \left(a_F(p^j)\Theta^+_{p^j}(u)+
       \overline{a_F(p^j)}\Theta^-_{p^j}(u)\right)
 + E_F(u),\notag\\
 \|E_F\|_W^2&\ll
 \frac{1}{\ell M}\int_{\mathbb R}|H_T(t/T)|^2
              |B_{1/2}(t)-\ell|^2dt+O_A(T^{-A})
 \ll \ell^{-2}. \label{ax28u:explicit}
\end{align}
Indeed the gamma integral has factor \(B_{1/2}(t)/(2\pi)\)
against the test. The logarithmic derivative of the dual gamma
factor at \(1/2-it\) is the conjugate of the original one at
\(1/2+it\) by unitarity. Replace \(B_{1/2}\) by \(\ell\)
and apply Plancherel to the difference. Outside \([-T,T]\)
use the rapid decrease of \(H_T-H\).
The central term has squared norm tending to \(W(0)\|H\|_2^2\).
Its support and the two signed prime-power supports are mutually
disjoint. For either sign,
\begin{equation}\label{ax28u:theta}
 |\ell u\mp\log m|\le4\pi T^{-1+\beta}
 \quad\text{on the support},\qquad
 M^{-1}\int|\Theta_m^\pm|^2=\ell^{-2}\|H_T\|_2^2 .
\end{equation}
Only \(m\le T^{nb'}\) can occur for large \(T\).

\proofstep{Primes}
Use Proposition~\ref{ax28u:prime} for the Gram matrix
\[
 c_{pq}=\frac{(\log p)(\log q)}{M\sqrt{pq}}
 \int W(u)\Theta_p^+(u)\overline{\Theta_q^+(u)}\,du .
\]
Cauchy--Schwarz and \eqref{ax28u:theta} give the required size and
support bounds. Uniform continuity of \(W\) and the prime number
theorem give
\[
 \sum_p c_{pp}=
 \frac{\|H_T\|_2^2}{\ell^2}\sum_{p\le T^{nb'}}
 \frac{\log^2 p}{p} W(\log p/\ell)+o(1)
 \longrightarrow \|H\|_2^2\int_0^b u W(u)\,du .
\]
Also \(\sum_p c_{pp}/p\ll\ell^{-2}\).
Since \(\Theta_m^-(-u)=\overline{\Theta_m^+(u)}\) and \(W\)
is even, the two signed sums have identical squared norm for each form.
Since \(0\le a\le1\), these two contributions and the central term
give the right side of \eqref{ax28u:energy}.

\proofstep{Higher powers}
For either sign take the Gram matrix
\[
 c_{mm'}=\frac{(\log p)(\log q)}{M\sqrt{mm'}}
 \int W(u)\Theta^\pm_m(u)\overline{\Theta^\pm_{m'}(u)}\,du,
 \qquad m=p^j,\quad m'=q^k,\quad j,k\ge2 .
\]
Conjugate the matrix for the negative sign. By \eqref{ax28u:theta}
the matrix vanishes unless \(|\log(m/m')|\le8\pi T^{-1+\beta}\),
and \(c_{mm}\ll(\log p)^2/(m\ell^2)\). The other coefficients
satisfy the size condition by Cauchy--Schwarz. Hence
Proposition~\ref{ax28x:powers} with \(J=2\) bounds the mean
squared norm of this contribution by \(O(\ell^{-2})\).
The triangle inequality with \eqref{ax28u:explicit} concludes
the proof.
\end{proof}

\section{Counting the zeros}\label{ax28u:finish}
\sectionopening{In this section, we prove Theorem~\ref{ax28u:thm}.
We express the moment of Proposition~\ref{ax28u:pair} as the trace
of the square of a self-adjoint operator. Its rank is bounded by the number of distinct
locations, and its positive index also detects simple critical zeros.}

Write \(N=N(T,F)\), \(N_0=N_0(T,F)\) and \(N_{\rm d}=N_{\rm d}(T,F)\).
\begin{lemma}[Rank and positive index]\label{ax28u:inertia}
For \(g\) as in \eqref{eq:energy-density}, let \(W\) be
its autocorrelation. Then
\begin{equation}\label{ax28u:finite}
 N_0\ge 4\sum_z w_z-2N-M\|S_F\|_W^2,\qquad
 N_{\rm d}\,M\|S_F\|_W^2\ge\left(\sum_z w_z\right)^2 .
\end{equation}
\end{lemma}
\begin{proof}
On \(L^2(\mathbb R)\) put
\[
 v_z(u)=\sqrt{g(u)}e^{i\ell uz},\qquad
 A=\sum_z w_z v_z v_{\bar z}^* ,
\]
where \(xy^*\) has kernel \(x(u)\overline{y(v)}\).
Conjugation permutes the terms under adjunction. Hence \(A=A^*\),
\(\operatorname{tr}A=\sum_z w_z\) and
\(\operatorname{tr}A^2=M\|S_F\|_W^2\) by the squared kernel integral.
The rank is at most \(N_{\rm d}\), which gives the second inequality.

Write \(A=A_1+B\) with \(A_1\) the contribution of the simple
real \(z\)'s. It is positive semidefinite, of rank and trace at most
\(N_0\) by the choice of the real weights. A multiple real point in
\(B\) has positive index at most one. A nonreal pair of multiplicity
\(m\) has the same bound, by factoring its contribution through
\(\left(\begin{smallmatrix}0&mw_z\\m\overline{w_z}&0\end{smallmatrix}\right)\).
Intersecting the subspaces on which each contribution is nonpositive
shows that the positive spectral projection \(P\) of \(B\) has
rank at most \((N-N_0)/2\). Put \(Q=I-P\).
On the first compression, \(4x-x^2\le4\). On the second,
\(QAQ\le QA_1Q\), so the positive eigenvalues have number and sum
at most \(N_0\) by the min--max principle. For those eigenvalues
use \(4x-x^2\le1+2x\), and for the other eigenvalues use
\(4x-x^2\le0\). Dropping the two off-diagonal squares from
\(\operatorname{tr}A^2\) gives
\[
 4\operatorname{tr}A-\operatorname{tr}A^2
 \le4\operatorname{rank}P+3N_0\le2N+N_0 .
\]
This is the first inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ax28u:thm}]
Use \(W\) and \(\mathcal C(g)\) as in \eqref{eq:energy-density}.
For fixed \(h\), Lemma~\ref{ax28u:tail} and \eqref{ax28u:weyl}
allow a choice of \(a\) with \(\liminf_T\mathbb E_h m_a(F)\ge1-\xi\)
for any \(0<\xi<1\). Multiply the first inequality of
\eqref{ax28u:finite} by \(m_a(F)/(2M)\), use \(0\le m_a(F)\le1\)
and Proposition~\ref{ax28u:pair}. For \(\int H>1\) this gives
\[
 \liminf_T\mathbb E_h\frac{N_0}{2M}
 \ge (2\textstyle\int H-2)(1-\xi)-\tfrac12\|H\|_2^2\mathcal C(g).
\]
Similarly, taking square roots in the second inequality and applying
weighted Cauchy--Schwarz before passing to the limit gives
\[
 \liminf_T\mathbb E_h\frac{N_{\rm d}}{2M}
 \ge \frac{(1-\xi)^2(\int H)^2}{2\|H\|_2^2\mathcal C(g)} .
\]
Let \(\xi\downarrow0\) and approximate \(\ind_{[-1,1]}\)
from inside by \(H\). The bounds become \(2-\mathcal C(g)\) and
\(1/\mathcal C(g)\). To remove \(h\), take \(0\le h_0\le1\)
supported in the regular interior of \(\Omega\) with
\(\mathcal J(h_0^2)\) approaching \(\mathcal J(\ind_\Omega)\).
The walls and the boundary have measure zero.

The two numerators
are nonnegative. For the denominator use \(N=2M+O(T)\) uniformly
also at the walls, by the same counting proof with the archimedean
bound of \cite[Proposition~3.3]{MS}. By \eqref{ax28u:weyl} the
lower bounds for the sharp family
therefore carry the additional factor
\(\mathcal J(h_0^2)/\mathcal J(\ind_\Omega)\), which tends to one.

\proofstep{The choice of the density}
Apply Lemma~\ref{lem:cosine} and let \(b\uparrow b_n\).
Comparison with the constant density gives
\(C(3/4)<4/3+1/4=19/12\) and \(C(1)<1+1/3\).
Since \(C'(b)=-\tfrac12\cot^2(b/\sqrt2)\), we have
\(2-C(b_n)>5/12>1/n\) for \(n\ge3\). For \(n=2\)
use \(b_2=1\). This proves \eqref{ax28u:kappa}.
\end{proof}

\begin{lemma}[Removal of the weights]\label{ns:transfer}
Let \(\mathcal B_T\) be a set of forms independent of \(h,a\).
Suppose that for every \(h=h_0^2\le1\) as in \eqref{eq:natural}
supported in the regular interior of \(\Omega\), and every
\(\xi>0\), we can choose \(a\) such that
\[
 \limsup_T\mathbb E_h(1-m_a)\le\xi,\qquad
 \limsup_T\mathbb E_h(m_a\ind_{\mathcal B_T})\le e+\xi
\]
with \(0\le e\le1\) independent of \(h,\xi\). Then
\[
 \limsup_T\frac{\#(\mathcal B_T\cap\mathcal F_\Omega(T))}
                   {\#\mathcal F_\Omega(T)}\le e .
\]
\end{lemma}
\begin{proof}
By \(0\le m_a\le1\),
\[
 \#(\mathcal F_\Omega(T)\setminus\mathcal B_T)
 \ge Z_h\big(1-\mathbb E_h(1-m_a)
                 -\mathbb E_h(m_a\ind_{\mathcal B_T})\big).
\]
Divide by \(\#\mathcal F_\Omega(T)\) and apply \eqref{ax28u:weyl}.
The lower limit is at least
\((1-e-2\xi)\mathcal J(h)/\mathcal J(\ind_\Omega)\).
Let \(\xi\downarrow0\) for fixed \(h\), then exhaust the regular
interior as above. In particular, when the second estimate holds
for every fixed \(a\), Lemma~\ref{ax28u:tail} supplies the first.
\end{proof}

\part{Larger Fourier support and explicit proportions}

\section{The orthogonal factor and the range of the prime sums}
\label{ax28x:main}
\sectionopening{In this section, we retain the orthogonal factor
of the polar decomposition in the kernel of
Section~\ref{ax28u:arch}. By excluding selected signatures in
\eqref{ax28u:exp}, we extend the estimate of
Proposition~\ref{ax28u:prime} to each fixed support below one.
The coefficient of the prime term changes only on the additional
intervals.}

Write \(K_0=\mathrm{SO}(n)/Z\) where \(Z=\mathrm{SO}(n)\cap\{\pm I\}\),
and let \(M_0\) be the diagonal sign matrices of determinant one
modulo \(Z\). For \(d_0\in M_0\) put
\[
 \sigma(d_0)=1-\frac{s(n-s)}{n^2}
\]
where \(s\) is the number of negative signs. The choice of representative
does not affect \(\sigma\). Its minimum is \(b_n\), and it is one
only at the identity. For an open interval \(I\subset(0,1)\)
we call a choice of real vectors \(v_m\), \(m\in M_0\), admissible
on \(I\) if
\begin{equation}\label{ax28x:vectors}
 \left\|\frac1{|M_0|}\sum_m v_m\right\|=1,\qquad
 \langle v_m,v_{m'}\rangle=0
 \quad\text{when }\sigma(m^{-1}m')<\sup I .
\end{equation}
Write \(D_I=|M_0|^{-1}\sum_m\|v_m\|^2\). Let \(D(u)=D_I\)
on the intervals of any finite partition of \((0,1)\) with
such choices. Values at their endpoints are immaterial.

\begin{theorem}[The second moment with larger support]\label{ax28x:result}
For every bounded nonnegative probability density \(g\)
supported in \([-1/2,1/2]\) put
\begin{equation}\label{ax28x:func}
 \mathcal E_D(g)=\int g^2+
 \iint |u-v|D(|u-v|)g(u)g(v)\,du\,dv.
\end{equation}
In the families of Theorem~\ref{ax28u:thm} we have
\[
 \kappa_n\ge 2-\mathcal E_D(g),\qquad
 \kappa_n^{\rm d}\ge 1/\mathcal E_D(g).
\]
More precisely, the mean square in Proposition~\ref{ax28u:pair}
holds on every strict support \(b<1\), with \(|u|\) replaced
by \(|u|D(|u|)\) in the integral.
\end{theorem}

On \((0,b_n)\) take \(v_m=1\). On any remaining interval the
vectors \(\sqrt{|M_0|}\,e_m\) in the standard orthonormal basis
always suffice. This yields \(D_I=|M_0|\), where
\(|M_0|=2^{n-2}\) for even \(n\) and \(2^{n-1}\) for odd \(n\).
Intermediate choices in Section~\ref{ax28x:weights} give better
bounds. In particular the extension to strict support one does
not assert the coefficient one on the entire interval.

\subsection{A kernel on the group}\label{ax28x:group}
In this subsection, we construct a kernel on the group whose
right average over \(K_0\) recovers the kernel in
\eqref{ax28u:kernel}.
Use probability Haar measure
on \(K_0\) and the quotient Haar measure on
\(\mathrm{SL}_n(\mathbb R)/Z\) giving \(dP\,dk\) in
\(g_0=P^{1/2}k\). Matrices representing elements of the quotient
can be chosen locally. All expressions below are independent
of the central sign.

For a regular symmetric matrix \(Y\), order its eigenvalues increasingly.
Let \(m(Y)\in K_0\) act on its successive eigenlines by the signs
of \(m\in M_0\). This is smooth in \(Y\), since the spectral
projections are smooth even when no global choice of eigenvectors
has been made. Put \(r(k)=(\operatorname{tr}k)^2\) and let
\(\theta\) be smooth, zero on \((-\infty,1]\), one on
\([2,\infty)\), with \(0\le\theta\le1\). For small fixed
\(\eta>0\) put
\begin{align}
 p_m(Y,k)&=\prod_{m'\ne m}
 \theta\left(\frac{r(m(Y)k)-r(m'(Y)k)}{\eta}\right),\notag\\
 l_\eta&=\int_{K_0}p_m(Y,k)\,dk,\qquad
 l_\eta'=\int_{K_0}p_m(Y,k)^2\,dk. \label{ax28x:parts}
\end{align}
Use the empty product one. The supports for different \(m\) are
disjoint. Left translation by the sign group and conjugation show
that both integrals are independent of \(m,Y\). Ties between
two scores form a null set. Indeed their difference is real
analytic and nonzero at \(k=m(Y)^{-1}\), and \(K_0\) is connected.
Thus \(l_\eta,l_\eta'\to |M_0|^{-1}\) by dominated convergence.

Fix a choice in \eqref{ax28x:vectors}. For \(f\) as in
Lemma~\ref{ax28u:mult}, define the vector-valued symbol
\begin{equation}\label{ax28x:symbol}
 F_\eta(Y,k)=
 \frac{f(Y)}{|M_0|l_\eta}\sum_{m\in M_0}p_m(Y,k)v_m
 \quad(Y\in\mathfrak p).
\end{equation}
It is extended by zero off the regular support of \(f\).
Take the inverse Fourier transform only in \(Y\). For the
polar decomposition \(g_0^{-1}h_0=\exp(B)k\), put
\begin{align}
 L^\eta_T(g_0,h_0)&=T^d\omega(B)\check F_\eta(TB,k),\notag\\
 K^\eta_T(g_0,g_1)&=
 \int\langle L^\eta_T(g_0,h_0),L^\eta_T(g_1,h_0)\rangle\,dh_0 .
 \label{ax28x:ktr}
\end{align}
Use the complex inner product linear in the first argument.
Averaging the first expression over right translation of \(h_0\)
by \(K_0\) gives exactly \(L_T(g_0g_0^t,h_0h_0^t)\) times
the mean vector in \eqref{ax28x:vectors}. By Plancherel, the
diagonal satisfies
\begin{equation}\label{ax28x:diagonal}
 T^{-d}K^\eta_T(g_0,g_0)
 =J(f)D_I\frac{l_\eta'}{|M_0|l_\eta^2}+o(1) .
\end{equation}
Indeed the cross products between distinct \(p_m\) vanish,
and the scaled volume density tends to one as in
Lemma~\ref{ax28u:mult}. The quotient multiplying \(D_I\)
tends to one as \(\eta\downarrow0\).

\begin{lemma}[Vanishing at the stationary points]\label{ax28x:stationary}
Let \(\widetilde a\) be a smooth compactly supported function
on \(\mathcal P\) whose \(\bar\Gamma\)-sum is the spatial
weight \(a\). Put
\[
 J_T(\gamma)=T^{-d}\int
 \widetilde a(g_0g_0^t)K^\eta_T(g_0,\gamma g_0)\,dg_0
\]
on the real group modulo \(Z\), for \(\det\gamma=1\).
For fixed \(\eta\), fixed \(0<\epsilon<1\) and
\(\delta=T^{-1+\epsilon}\), the integral vanishes outside a fixed
compact set. It is \(O_A(T^{-A})\) for each \(A>0\) except
within \(O(\delta)\) of bounded involutions of signatures
\((n-s,s)\) with
\[
 1-s(n-s)/n^2\ge\sup I.
\]
Near such an involution it is \(O(T^{-s(n-s)})\).
\end{lemma}
\begin{proof}
The spatial supports give compactness. We use both Fourier
variables so that the angular restrictions hold on the support
of a smooth amplitude. Write
\[
 P=g_0g_0^t,\quad Q=\gamma P\gamma^t,\quad R=h_0h_0^t,
 \qquad g_0=P^{1/2}k_0,\quad h_0=R^{1/2}k_1 .
\]
As in \eqref{ax28u:phase} we extend the positive matrices by
a scalar coordinate. This time there are two independent scalar
coordinates. Replace \(g_0,h_0\) by
\(e^{t/\sqrt n}g_0,e^{t'/\sqrt n}h_0\) respectively and multiply
the integral by the identity
\[
 1=T\int \chi(t)|\varphi(T(t'-t))|^2\,dt\,dt',
\]
where \(\chi\) is smooth of compact support and integral one,
and \(\varphi\) is Schwartz of norm one with smooth compactly
supported Fourier transform. In both factors of \eqref{ax28x:ktr}
the polar logarithm acquires the scalar component
\((t'-t)I/\sqrt n\), while the orthogonal part is unchanged.
Use the original cutoff on its trace-free component.

The two
factors \(\varphi,\overline\varphi\) extend the two Fourier
inversions to the full symmetric space. Insert a smooth cutoff
equal to one near \(t'-t=0\) and supported sufficiently near zero.
The resulting error is rapidly decreasing, since the original
spatial integral grows at most polynomially. With the same letters
for the enlarged positive matrices, the changes to Lebesgue
measure in \(P,R\) have smooth positive densities on compact sets.

Write \(\mathcal S\) for the full symmetric space,
\(D_\gamma P=\gamma P\gamma^t-P\), and \(D_0=d+1\).
The two logarithms are \(B(P,R)\) and \(B(Q,R)\) conjugated
by the orthogonal factors of \(g_0,\gamma g_0\), respectively.
Use the linear maps \(\mathcal L_{P,R},\mathcal L_{Q,R}\)
of Lemma~\ref{ax28u:osc}, taking the cutoffs small enough for
invertibility. Absorb the orthogonal conjugations and apply the
adjoints of the two maps to the respective Fourier variables.
Calling the results \(Y_1,Y_2\), put \(V=R-P,\ Y=Y_2,\ U=Y_1-Y_2\).
The phase is exactly
\begin{align*}
 T\operatorname{tr}(Y_1(R-P)-Y_2(R-Q))
 &=T\operatorname{tr}(UV+Y D_\gamma P).
\end{align*}
The integral is now \(T^{D_0}\) times an integral in
\(P,V,Y,U\in\mathcal S\) and \(k_0,k_1\in K_0\), with uniformly
smooth compactly supported amplitude. The factor \(T^{D_0}\)
comes from the two kernels, the normalization \(T^{-d}\) and
the extra scalar integration.

Expand the sum over \(m\) in \eqref{ax28x:symbol} in both
factors. Terms with
\(\langle v_m,v_{m'}\rangle=0\) are identically zero.
For each remaining term restrict \(U,V\) to a ball of small fixed
radius \(c\), up to harmless constant factors, and use the singular
vector cutoffs of Lemma~\ref{ax28u:osc} on \(P,Y\).
The errors are rapidly small by integration in the corresponding
dual coordinates. The factor \(T^{D_0}\) is absorbed by taking
sufficiently many derivatives.

We show why only the indicated signatures remain. At a point
with
\begin{equation}\label{ax28x:critical}
 U=V=0,\qquad D_\gamma P=D_\gamma^*Y=0,
\end{equation}
we have \(R=P=Q\). The two original symmetric frequency variables
before the adjoint substitutions are
\[
 2g_0^t Yg_0,\qquad 2g_0^t\gamma^tY\gamma g_0 .
\]
They agree, and their common trace-free part \(Y_*\) is regular.
The matrix \(d_*=g_0^{-1}\gamma g_0\) belongs to \(K_0\) and commutes
with \(Y_*\), so \(d_*=d_1(Y_*)\) for some \(d_1\in M_0\).
The two angular arguments are \(k=g_0^{-1}h_0\) and \(d_*^{-1}k\).
The supports of \(p_m(Y_*,k)\) and \(p_{m'}(Y_*,d_*^{-1}k)\)
require \(m'=md_1\), since the largest score is separated from
the others by at least \(\eta\). Thus \(\sigma(d_1)\ge\sup I\).

For the uniform assertion fix a term with
\(\langle v_m,v_{m'}\rangle\ne0\), and let \(\mathcal K\) be the
closed support of its amplitude in the variables
\((P,V,Y,U,k_0,k_1,\gamma)\). Let \(\mathcal C\subset\mathcal K\)
be the closed set where \eqref{ax28x:critical} holds. The
preceding paragraph applies at every point of \(\mathcal C\),
since separation of the largest score by at least \(\eta\) is a
closed condition.

Thus \(\gamma\) is an allowed involution at
every point of \(\mathcal C\). The allowed and the excluded
bounded involutions form disjoint compact sets. Hence there are
\(\kappa>0\) and an open neighborhood \(\mathcal N\) of
\(\mathcal C\) on which \(\gamma\) has distance at least
\(2\kappa\) from every excluded involution, \(P\) is uniformly
positive, and \(P^{1/2}YP^{1/2}\) is regular with half of its gap
on \(\mathcal C\).

If \(\mathcal C\) is empty take
\(\mathcal N=\emptyset\). The function
\(\|U\|+\|V\|+\|D_\gamma P\|+\|D_\gamma^*Y\|\) is continuous and
positive on the compact set \(\mathcal K\setminus\mathcal N\), so
it is at least some \(\kappa_1>0\) there. On the support left by
the cutoffs it is at most \(C(c+\delta)\), since the large
singular coordinates were restricted to size \(O(c)\).

Choose
\(c\) with \(Cc<\kappa_1/2\), small enough that the
\(O_n(c)\) perturbation in the projection below preserves
positivity and at least half the remaining spectral gap
uniformly on \(\mathcal N\). Then take \(T\) so large that
\(C\delta<\kappa_1/2\) and \(C\delta<\kappa\). The remaining
support then lies in \(\mathcal N\).

At each of its points the
projection of \(P,Y\) onto the small singular spaces as in
Lemma~\ref{ax28u:osc} gives an involution within
\(O(\delta)<\kappa\) of \(\gamma\), which is therefore allowed.
If the remaining support is empty, the term is
\(O_A(T^{-A})\).
Finally integration in \(U,Y\) gives arbitrary decay in
\(T(\|V\|+\|D_\gamma P\|)\). Integration in \(V\) cancels
\(T^{D_0}\), and the \(s(n-s)\) singular directions bounded away
from zero give the asserted remaining power.
\end{proof}

\subsection{The prime sum on the extended interval}\label{ax28x:primes}
In this subsection, we apply Lemma~\ref{ax28x:stationary}
to the terms of prime index. Proposition~\ref{ax28x:powers}
already covers the higher powers on this interval.

\begin{proposition}[The extended prime range]\label{ax28x:prime}
For an interval \(I\) with vectors as in \eqref{ax28x:vectors},
Proposition~\ref{ax28u:prime} holds for \(b'<\sup I\) with its
diagonal term multiplied by \(D_I\).
\end{proposition}
\begin{proof}
Periodize \(L_T^\eta\) on the group and apply Bessel's inequality
in each vector coordinate to the orthonormal system
\(\{F\}\) as in Proposition~\ref{ax28u:prime}.
The right \(K_0\)-average in the integration variable gives exactly
the spherical multiplier times a vector of norm one. Integrate the first
variable against \(a(g_0g_0^t)\) on the group quotient and use a
compact lift as before.

The geometric side is now the group version
of \eqref{ax28u:bessel} with kernel \(K_T^\eta\).
For primes the proof of \eqref{ax28u:exp} applies verbatim for
every remaining signature by Lemma~\ref{ax28x:stationary}.
Indeed \(x\le nb'<n\sup I\le n-s(n-s)/n\), and the scalar estimate
requires only \(b'<1\). In \eqref{ax28x:diagonal} take \(T\to\infty\)
first, then \(\eta\downarrow0\), then the spectral enlargement
\(\nu\downarrow0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ax28x:result}]
We specify the treatment of the finitely many boundaries of the
partition. Fix \(b<1\). Inside each interval \(I\) retain first
a closed subinterval of its interior. For \(u\) in that subinterval
only primes \(p\le T^{nb'}\), \(b'<\sup I\), occur for large \(T\).
Apply Proposition~\ref{ax28x:prime} to the prime Gram matrix
restricted to these \(u\). Its diagonal tends to
\(\|H\|_2^2\int_I u W(u)\,du\) with the integral restricted to the
chosen subinterval.

This follows by sandwiching the weight between
continuous majorants and minorants, since the prime limiting measure
has no atoms. For negative \(u\) use reflection. Treat the remaining
small neighborhoods in \([-b,b]\) with the mutually orthogonal
vectors on \((0,1)\) and any \(b'\) strictly between \(b\) and one.
Choose \(\beta\) sufficiently small for these finitely many bounds
at each stage.

Different fixed positive values of \(\beta\) in
the definition of \(H_T\) give the same estimate for \(S_F\).
Indeed their difference on the strip \(|\Im z|\le 1/(2T)\)
is \(O_A(T^{-A})\) for any \(A\), by rapid decrease of
\(\widehat H\) and the Fourier cutoffs. The number of zeros
and the exponential factors grow only polynomially in \(T\).
The total extra contribution from the neighborhoods tends to zero with
the lengths of the neighborhoods, since \(|M_0|\) is fixed.
The gamma term is unchanged, and Proposition~\ref{ax28x:powers} proves
the asserted second moment bound.

For a fixed test \(g\) supported on an interval of length
strictly less than one use Lemma~\ref{ax28u:inertia} and the
same limiting argument as for Theorem~\ref{ax28u:thm}.
For general \(g\) on \([-1/2,1/2]\) first use
\(g_c(u)=c^{-1}g(u/c)\), \(0<c<1\). As \(c\uparrow1\) the
integrals in \eqref{ax28x:func} converge by scaling and dominated
convergence, since \(D\) has only finitely many jumps and the
level sets of \(|u-v|\) have plane measure zero.
\end{proof}

\subsection{Choice of vectors and numerical bounds}\label{ax28x:weights}
In this subsection, we choose vectors in \eqref{ax28x:vectors}
for the estimates in Theorems~\ref{ax28x:result}
and~\ref{ax28tri:main}. Section~\ref{sec:computation} applies
these choices to obtain Table~\ref{ax28x:tab}.
We identify a sign matrix with its diagonal.
For \(z=n-2s\) write
\[
 P_j^{(n)}(z)=[t^j](1+t)^{(n+z)/2}(1-t)^{(n-z)/2},
 \qquad K_j^{(n)}(z)=\binom nj^{-1}P_j^{(n)}(z)
 \quad(0\le j\le n).
\]
Here \(P_j^{(n)}\) are Krawtchouk polynomials \cite{Szego}. For \(j\) even,
\(0<j<n\), and \(q_j\ge0\) define
\begin{equation}\label{ax28x:char}
 v_m=\left(1,\left(\sqrt{q_j/\binom nj}\prod_{i\in J}m_i
                 \right)_{J\subset\{1,\ldots,n\},\ |J|=j,\ 0<j<n,\ j\ {\rm even}}\right).
\end{equation}
Each product is well defined on the quotient and has mean zero.
Indeed one can reverse the signs at one index in \(J\) and one
outside it. For \(s\) negative signs in \(m^{-1}m'\) this gives
\[
 \langle v_m,v_{m'}\rangle=1+\sum_j q_jK_j^{(n)}(n-2s),
 \qquad D_I=1+\sum_jq_j.
\]

\begin{proposition}[A polynomial choice of vectors]\label{ax28x:poly}
List the distinct values of \(|n-2s|\) for \(0<s<n\) even in
increasing order \(a_1,\ldots,a_L\). Define
\[
 \beta_i=\frac34+\frac{a_i^2}{4n^2},\quad
 \beta_0=0,\quad \beta_{L+1}=1,\qquad
 R_l(z)=\prod_{i=1}^l(z^2-a_i^2)
       =\sum_{j=0}^{2l} c_{l,j}P_j^{(n)}(z).
\]
For \(0\le l\le L\) all \(c_{l,j}\) are nonnegative,
\(c_{l,0}>0\), and the odd coefficients vanish. On \((\beta_l,\beta_{l+1})\)
we may take
\begin{equation}\label{ax28x:d}
 D_l=\frac{R_l(n)}{c_{l,0}},\qquad
 q_j=\frac{c_{l,j}}{c_{l,0}}\binom nj\quad(0<j\le2l,\ j\ {\rm even}),
\end{equation}
with the other coefficients zero.
\end{proposition}
\begin{proof}
For \(l=0\) this is immediate. The generating function, interpreted
as a formal series also for a real argument \(z\), gives
\[
 k!P_k^{(k-1)}(z)=
 \prod_{h=0}^{k-1}(z-k+1+2h).
\]
Indeed the polynomial on the left is monic by expansion of
\(\exp(z\operatorname{arctanh}t)\), and at each indicated root
the generating function is a polynomial of degree \(k-1\).

For odd \(n\), \(a_i=2i-1\), so \(R_l=(2l)!P_{2l}^{(2l-1)}\).
To take the coefficient of \(t^{2l}\) multiply the generating
function in dimension \(n\) by \((1-t^2)^{-(n-2l+1)/2}\).
This proves the assertions for odd \(n\).

For even \(n\) we use
\begin{equation}\label{ax28x:sub}
 2^k P_k^{(k-1)}(z/2)
 =[u^k](1-u^2)^{k-n/2}
      (1+u)^{(n+z)/2}(1-u)^{(n-z)/2}.
\end{equation}
For this identity take coefficients of the formal series also
when the index exceeds the upper parameter. Substitute
\(t=2u/(1+u^2)\) in the coefficient integral. We have
\[
 1\pm t=\frac{(1\pm u)^2}{1+u^2},\qquad
 \frac{dt}{t}=\frac{1-u^2}{1+u^2}\frac{du}{u}.
\]
After multiplication by \(2^k\), the factor \(t^{-k}\)
cancels all powers of \(1+u^2\) in the denominator. The
remaining coefficient is that of \(u^k\) in
\[
 (1-u^2)(1+u)^{k-1+z/2}(1-u)^{k-1-z/2}
 =(1-u^2)^{k-n/2}(1+u)^{(n+z)/2}(1-u)^{(n-z)/2}.
\]
If \(n\equiv2\pmod4\), then \(a_i=4i-2\), so \(R_l\) is
\(k!\) times \eqref{ax28x:sub} with \(k=2l\).
If \(4\mid n\), then \(a_i=4i-4\), so \(R_l\) is \(z k!\)
times \eqref{ax28x:sub} with \(k=2l-1\). Use
\[
 zP_j^{(n)}=(j+1)P_{j+1}^{(n)}+(n-j+1)P_{j-1}^{(n)}
 \quad(1\le j<n)
\]
by differentiating the generating function. For even \(n\)
we have \(L=\lfloor n/4\rfloor\). Thus \(k\le n/2-1\) in
both cases, and every even coefficient of
\((1-u^2)^{k-n/2}\) is positive. In the last case the term with \(P_1^{(n)}\) thus
supplies a positive constant coefficient.

For the vectors \eqref{ax28x:char}, the inner product is now
\(R_l(n-2s)/c_{l,0}\). It vanishes at every excluded signature
and equals \(D_l\) at the identity. This proves \eqref{ax28x:d}.
\end{proof}

The choice in Proposition~\ref{ax28x:poly} gives a closed formula
in every degree. We next determine the least possible coefficient
among all the vectors in \eqref{ax28x:vectors}. This also permits
the use of characters of degree greater than \(2l\).

\begin{proposition}[Optimal choice of the sign characters]\label{ax28x:angularmin}
Fix \(0\le l\le L\), put \(\nu=L-l\), and let
\(\mathcal D_{n,l}\) be the minimum of \(D_I\) for
\(I=(\beta_l,\beta_{l+1})\). For \(0\le r\le L\) put
\[
 x_r=\begin{cases}r&n\ \mathrm{odd},\\
                 r(n/2-r)&n\ \mathrm{even},\end{cases}
 \qquad
 w_r=\frac{\binom n{2r}}{1+\ind_{\{4r=n\}}}.
\]
Let \(\mathcal A_\nu\) consist of the subsets of \(\{1,\ldots,L\}\)
formed by \(\lfloor\nu/2\rfloor\) disjoint pairs of consecutive
integers and, when \(\nu\) is odd, the additional singleton
\(\{L\}\) disjoint from the pairs. Then
\begin{equation}\label{ax28x:angularlp}
 \mathcal D_{n,l}=\min_{S\in\mathcal A_\nu}
       \sum_{r=0}^L w_r P_S(x_r),\qquad
 P_S(x)=\prod_{i\in S}(1-x/x_i).
\end{equation}
For a minimizing set take \(q_{2r}=w_r P_S(x_r)\) for
\(1\le r\le L\) in \eqref{ax28x:char} and all other \(q_j=0\).
\end{proposition}
\begin{proof}
Average the Gram matrix of any admissible vectors
over simultaneous translations by \(M_0\) and permutations of the
coordinates. These operations preserve positive semidefiniteness,
the prescribed zeros, the mean of all the entries and the mean of
the diagonal entries. The resulting matrix has entries
\(A(m^{-1}m')\) with \(A\) constant on each permutation orbit.
Conversely every real positive semidefinite matrix is a Gram matrix.

The characters of \(M_0\) are products of coordinates. Two subsets of
indices represent the same character on the determinant-one signs
exactly when they agree or are complementary, as is seen by reversing
two signs at a time. For odd \(n\) take the unique even subset in
each pair. For even \(n\) only even subsets descend through the
central sign, and we take the smaller subset of a complementary
pair, counting a tie just once. Thus the possible sizes are
\(2r\), \(0\le r\le L\), with multiplicities \(w_r\), since
\(L=(n-1)/2\) for odd \(n\) and \(L=\lfloor n/4\rfloor\) for
even \(n\). These give all \(|M_0|\) characters.

For a character \(\chi\) of size \(2r\) the eigenvalue is
\(\sum_{m\in M_0}A(m)\chi(m)\). To determine its dependence on
\(r\), put \(t=\min(s,n-s)\) for an element with \(s\) negative
signs. The allowed orbits have \(0\le t\le\nu\) for odd \(n\),
and \(t=0,2,\ldots,2\nu\) for even \(n\). Indeed
\(|n-2s|=n-2t\) and the first \(l\) values in increasing order
are excluded. The sum of \(\chi\) on the orbit of \(t\) equals
\[
 \frac{P_t^{(n)}(n-4r)}{1+\ind_{\{2t=n\}}}.
\]
This follows by expanding the generating function over the
subsets of size \(t\). Complementation leaves the product unchanged
since \(2r\) is even. The denominator accounts for the quotient
when the two sizes coincide.

The polynomials \(P_t^{(n)}(z)\) have leading coefficient \(1/t!\)
and parity \(t\), by the generating function. For even \(n\) use
\((n-4r)^2=n^2-16x_r\). In either case the displayed orbit sums
are polynomials in \(x_r\) of successive degrees \(0,\ldots,\nu\).
Consequently the eigenvalues of all such matrices, before imposing
positivity and normalization, are precisely \(|M_0|P(x_r)\) for
real polynomials of degree at most \(\nu\). The mean of all matrix
entries is \(P(0)\), and the mean of the diagonal is the trace
divided by \(|M_0|\). We have obtained the linear program
\begin{equation}\label{ax28x:angularprogram}
 \min_{\deg P\le\nu}\ \sum_{r=0}^L w_r P(x_r),
 \qquad P(0)=1,\qquad P(x_r)\ge0\quad(1\le r\le L).
\end{equation}
Fourier inversion on \(M_0\) gives the vectors stated in the
proposition. In the case \(4r=n\), the two equal characters in
\eqref{ax28x:char} each receive half the squared coefficient.

The nodes are strictly increasing. The constant polynomial one
is feasible, and each nonempty sublevel set is compact since the
positive weights bound every value and interpolation bounds the
coefficients. Choose an extreme point of the minimizing face.
It has \(\nu\) distinct zero nodes. Otherwise a nonzero polynomial
of degree at most \(\nu\) vanishing at zero and at all the zero
nodes could be added and subtracted in sufficiently small multiples,
contradicting extremality.

Thus the polynomial is \(P_S\).
Starting at zero with value one, its sign changes at each simple
root. The first and second roots must therefore be consecutive
nodes, and likewise each succeeding pair. An unpaired last root
must be \(x_L\). Conversely these conditions ensure nonnegativity
at all nodes. This proves \eqref{ax28x:angularlp}.
\end{proof}

For example take \(n=9\) and \(l=2\). The nodes are \(0,1,2,3,4\)
and the weights are \(1,36,126,84,9\). The three pairs
\(\{1,2\},\{2,3\},\{3,4\}\) give \(112,16,40\), respectively.
The minimum is attained by \(q_2=12,\ q_8=3\) with the other
coefficients zero. Thus on \((\beta_2,\beta_3)\) the factor
\(40\) in \eqref{ax28x:d} can be reduced to \(16\).

\begin{proposition}[Strict improvement]\label{ax28x:strict}
For every \(n\ge3\) the lower bounds \(2-C(b_n)\) and
\(1/C(b_n)\) in Theorem~\ref{ax28u:thm} can both be increased.
\end{proposition}
\begin{proof}
Here \(\beta_1=b_n\) in the notation of Theorem~\ref{ax28u:thm}.
For the first additional interval, \(a_1=0,1,2\) according as
\(4\mid n\), \(n\) is odd, or \(n\equiv2\pmod4\). In particular
\[
 D_1=1+\frac{n(n-1)}{n-a_1^2}
\]
since \(2P_2^{(n)}(z)=z^2-n\). For \(b=b_n+h\le \beta_2\)
take the density \(g_b\) of Lemma~\ref{lem:cosine}. The two
triangles with \(|u-v|>b_n\) in its square of support have
total area \(h^2\), whence
\[
 \mathcal E_D(g_b)
 \le C(b)+(D_1-1)b\|g_b\|_\infty^2 h^2
 = C(b_n)-\tfrac12\cot^2(b_n/\sqrt2)h+O_n(h^2).
\]
Take \(h>0\) sufficiently small and apply Theorem~\ref{ax28x:result}.
\end{proof}

\section{Distinct zeros and reflection orbits}
\label{ax28tri:section}
\sectionopening{In this section, we prove a lower bound for reflection
orbits. We apply it in Section~\ref{sec:computation} and
refine it in Section~\ref{ax28br:section}. We order the translations occurring
in the explicit formula of Section~\ref{ax28u:zeros} by the sign
of their displacement. The inverse of a triangular operator then
reduces the problem to estimating products of primes with a bound
on the product itself.}

Write \(D(x)=D_I\) for the factors attached to any finite
partition and choices of vectors in \eqref{ax28x:vectors}. Put
\begin{equation}\label{ax28tri:integral}
 L_D(b)=\int_0^b(b-x)D(x)
       \sum_{j\ge1}\frac{j!\,x^{2j-1}}{(2j-1)!}\,dx
 \qquad(0\le b\le1).
\end{equation}
The series converges uniformly for \(0\le x\le1\) by the
ratio test.

For \(0<b\le1\) let \(q:[0,b]\to[0,1)\) be Lipschitz.
For \(j\ge1\) write \(y=(y_1,\ldots,y_j)\) and put
\[
 s_i=y_1+\cdots+y_i,\quad s_0=0,\qquad
 \mathcal R_j(b)=\{(v,y_1,\ldots,y_j):v\ge0,\ y_i\ge0,\
                                      v+s_j\le b\}.
\]
On this simplex put
\[
 w_j(v,y)=
 \sqrt{(1-q(v)^2)(1-q(v+s_j)^2)}
              \prod_{i=1}^{j-1}(1-q(v+s_i)).
\]
Let \(\bar w_j\) be the average of \(w_j\) over all \(j!\)
permutations of the \(y_i\). Define
\begin{equation}\label{ax28mob:integral}
 L_{D,q}(b)=\int_0^b q(v)^2\,dv+
 \sum_{j\ge1}j!\int_{\mathcal R_j(b)}
 D(s_j)\bar w_j(v,y)^2
                 \left(\prod_{i=1}^j y_i\right)dy\,dv .
\end{equation}
The sum over \(j\ge1\) is bounded by \(L_D(b)\), since \(0\le w_j\le1\)
and the \(j\)-fold convolution of \(x\ind_{x\ge0}\) has density
\(x^{2j-1}/(2j-1)!\) on \(x>0\). This last identity follows
by induction from
\(\int_0^x y(x-y)^r\,dy=x^{r+2}/((r+1)(r+2))\).
In particular \(L_{D,0}(b)=L_D(b)\).

\begin{theorem}[Reflection orbits]\label{ax28tri:main}
For every \(0<b\le1\) and every \(q\) as above we have
\begin{equation}\label{ax28tri:lower}
 \kappa_n^{\rm d}\ge\kappa_n^{\rm orb}\ge b-L_{D,q}(b).
\end{equation}
In particular,
\begin{equation}\label{ax28tri:uniform}
 \kappa_n^{\rm orb}
 \ge b_n-\sum_{j\ge1}\frac{j!\,b_n^{2j+1}}{(2j+1)!}
 >0.67556 .
\end{equation}
\end{theorem}

The factor \(D\) in \eqref{ax28tri:integral} is evaluated at the
logarithm of the entire product of primes divided by \(n\log T\).
It occurs only once per product. We first delete the primes
with normalized logarithm below a small fixed threshold.
The remaining triangular operator is then nilpotent of bounded
order, so its inverse is a finite polynomial with no final
remainder. All bounds required when restoring the deleted
primes will be uniform in this threshold after the height limit.

\subsection{Products of primes with bounded total multiplicity}
\label{ax28tri:products}
In this subsection, we extend Proposition~\ref{ax28x:prime}
to products of primes and use Proposition~\ref{ax28y:prod} to
bound the terms with repeated factors.
Let \(h,a\) be the smooth spectral and spatial weights of
Proposition~\ref{ax28u:prime}. Put
\[
 m_a(F)=\int_X a(P)|F(P)|^2\,dP,\qquad
 \mathcal E(Y)=\mathbb E_h\big(m_a(F)Y_F\big),\qquad
 \alpha_a=V_X^{-1}\int_X a .
\]
Thus \(0\le m_a(F),\alpha_a\le1\).
Write \(\Omega_0(m)=\sum_p v_p(m)\), and put
\[
 H_m=\prod_{p\mid m}\mathcal T_p^{v_p(m)},\qquad
 \lambda_F(H_m)=\prod_{p\mid m}\lambda_F(p)^{v_p(m)}.
\]
The Hecke normalization is that of Proposition~\ref{ax28u:prime},
with the simultaneous dual convention handled by conjugating
the coefficients. The operator \(H_m\) retains the multiplicity
of every chain of sublattices.

\begin{lemma}[Products of bounded length]\label{ax28tri:gram}
Fix a positive integer \(J\), \(0<b'<1\), and
\(\delta=T^{-1+\epsilon}\) with \(\epsilon>0\) sufficiently
small in terms of the strict supports below. Suppose that \(C\)
is a positive semidefinite Hermitian matrix indexed by integers
\(1<m\le T^{nb'}\) with \(\Omega_0(m)\le J\), satisfying
\begin{equation}\label{ax28tri:hyp}
 |C_{mm'}|\ll(mm')^{-1/2},\qquad
 C_{mm'}=0\ \text{if } |\log(m/m')|>\delta .
\end{equation}
Then
\begin{equation}\label{ax28tri:rough}
 \mathcal E\!\left(\sum_{m,m'} C_{mm'}\lambda_F(H_m)
                      \overline{\lambda_F(H_{m'})}\right)
 \ll_{n,J,h,a}\sum_m C_{mm}+o(1).
\end{equation}
For squarefree \(m\) put
\(u_m=\prod_{p\mid m}(1+p^{-1}+\cdots+p^{1-n})\).
If all the indices are squarefree, \(b'<\sup I\) for an admissible
interval \(I\) in \eqref{ax28x:vectors}, and
\(\sum_m C_{mm}=O(1)\), then
\begin{equation}\label{ax28tri:sharp}
 \limsup_{T\to\infty}\left\{
 \mathcal E\!\left(\sum_{m,m'} C_{mm'}\lambda_F(H_m)
                   \overline{\lambda_F(H_{m'})}\right)
 -\alpha_a D_I\sum_m C_{mm}u_m\right\}\le0.
\end{equation}
\end{lemma}
\begin{proof}
Decompose \(C\) into positive rank-one matrices and use
\eqref{ax28y:bess}. The upper bound before division by \(Z_h/T^d\)
is \(\sum C_{mm'}\mathcal B(H_mH_{m'}^*)\).
By \eqref{eq:hecke-norm} and \eqref{eq:elementary-norm},
\(\mathcal N(H_m)\le n^J\), including the repeated primes.
Proposition~\ref{ax28y:prod} with \(Y=T^{nb'}\) and
\(|\mathcal D(\mathcal I)|\le Y\) gives \eqref{ax28tri:rough},
since \(Y\delta^n\) saves a fixed power of \(T\) and the
identity coefficient of \(H_mH_m^*\) is at most \(n^{2J}\).

For \eqref{ax28tri:sharp} use instead the vectors on \(I\),
as in Proposition~\ref{ax28x:prime}. For squarefree \(m\) the
operator \(H_m\) is the sum over index-\(m\) sublattices
normalized by \(m^{-(n-1)/2}\), since the intermediate lattice
at each step is unique by coprimality. The number of such
lattices is \(m^{n-1}u_m\), by the product of the prime counts.
Thus the identity coefficient is \(u_m\), bounded in terms of
\(n,J\).

For a nonintegral matrix \(\gamma\) in the unfolding,
both indices \(r=|C_\gamma|\), \(r'=|C_{\gamma^{-1}}|\)
are squarefree since \(m=ar',\ m'=ar\) for some integer
\(a\ge1\). Thus \(C_\gamma,C_{\gamma^{-1}}\) are cyclic with
automorphism groups of order at most \(r,r'\), respectively.
The coefficient estimate \eqref{eq:total-coefficient}, which
precedes any use of the angular restriction, bounds the total
absolute coefficient at \(\gamma\) by \(O_\rho(T^\rho r^{-n})\)
for each \(\rho>0\). No coprimality of \(r,r'\) is needed.

The graph height of \(\gamma^t\) on the compact set is
\(r\det(I+\gamma\gamma^t)^{1/2}\asymp r\), and the scalar
normalization changes the matrix by \(O(\delta)\).
By Lemmas~\ref{ax28u:graph} and~\ref{ax28x:stationary}, for
\(Q\le r<2Q\) a mixed signature \((v,s)\), \(v+s=n\),
contributes at most
\[
 \ll_{\epsilon,\rho} T^\rho Q^\epsilon T^{-vs}
             (1+Q\delta^v)^v(1+Q\delta^s)^s .
\]
Here \(b'<\sup I\le1-vs/n^2\) for every surviving signature.
The exponent calculation in \eqref{ax28u:exp} gives a power
saving for sufficiently small \(\epsilon,\rho\). For a scalar
signature the bound is
\(O_{\epsilon,\rho}(T^\rho Q^\epsilon Q\delta^n
     (1+Q\delta^n)^{n-1})\), again with a saving.
Summing dyadically gives \(o(1)\).
For the integral matrices only the identity modulo the center
contributes to leading order, by the same stationary estimate
and compactness.

The diagonal formula \eqref{ax28x:diagonal},
division by \(Z_h/T^d\), and then removal of the angular cutoff
and spectral enlargement as in Proposition~\ref{ax28x:prime}
give \eqref{ax28tri:sharp}. The bounded diagonal sum suffices
for these limits. For the uniform estimate one can take
\(b<b'<b_n\) and use the spherical kernel of
Proposition~\ref{ax28u:prime} directly for squarefree indices,
with \(D_I=1\). This use of the spherical kernel requires
strict support. The endpoint \(b_n\) is reached by a limit.
\end{proof}

\subsection{Deleting the small primes}
\label{ax28tri:cut}
In this subsection, we truncate the prime sum so that the
positive shifts have a fixed positive lower bound. We control
the resulting error in Lemma~\ref{ax28tri:boundary}.
Fix \(0<b<1\) and \(0<\theta<\min(b,1/2)\). Put
\(\ell=n\log T,\ M=T\ell/(2\pi),\ x_m=(\log m)/\ell\).

Choose \(0\le H_0\le1\) smooth of compact support in
\((-1,1)\), and write \(H=H_0^2\). We need a positive
contraction whose convolution kernel has compact support.
With the Fourier convention of Section~\ref{ax28u:zeros},
truncate \(\widehat H_0\) smoothly by \(\chi(v/T^\beta)\),
where \(\chi\) is real, even, one near zero and supported on
\([-2,2]\). Denote its inverse transform by \(G_T\) and put
\begin{equation}\label{ax28tri:height}
 H_T(z)=\frac{G_T(z)^2}{\max(1,\sup_{x\in\mathbb R}|G_T(x)|)^2},
 \qquad p_T(t)=M\widehat H_T(-Mt).
\end{equation}
Here \(\beta>0\) is sufficiently small compared with the
support margins specified below. On the real line \(0\le H_T\le1\)
and \(H_T-H=O_A(T^{-A})\) for every \(A>0\) in all Schwartz
seminorms. Moreover \(\widehat H_T\) is supported in
\([-4T^\beta,4T^\beta]\). The bounds on \(H_T\) in the strip
\(|\Im z|\le1/(2T)\) used in Section~\ref{ax28u:zeros} apply
to \(G_T\) and hence to its normalized square. In particular
the extension of the finite sum and the gamma error there
hold with this cutoff.

On \(L^2([0,b])\) let \(J_x\) translate to the right by \(x\ge0\)
with extension by zero. Thus \(J_x f(u)=f(u-x)\) for \(x\le u\)
and \(J_x f(u)=0\) otherwise. Use the kernels and operator
\begin{align}
 A_F(u,v)&=\sum_{|\Rea z|\le T}H_T(z/T)e^{i\ell(u-v)z},
 \qquad z=(\rho-1/2)/i,\notag\\
 P(u,v)&=p_T(u-v),\qquad
 U_F=-\sum_{\theta\le x_p\le b}\frac{x_p}{\sqrt p}
                          \lambda_F(p)J_{x_p}.\label{ax28tri:op}
\end{align}
We use Lebesgue measure on \([0,b]\) without any factor \(1/b\).
The self-adjoint operator \(A_F\) has positive index at most
\(N_{\rm orb}(T,F)\), by the reflected pair argument in
Lemma~\ref{ax28u:inertia}. Indeed each repeated real \(z\)
gives a single rank-one operator after combining multiplicities,
and each nonreal pair factors through a Hermitian two by two
matrix with zero diagonal.
Also \(0\le P\le I\) and
\begin{equation}\label{ax28tri:p}
 \operatorname{tr}P=Mb\int H_T,\qquad
 \operatorname{tr}(P-P^2)=Mb\int H(1-H)+O_H(1).
\end{equation}
Use the positive rank-one integral
\(P(u,v)=M\int H_T(y)e^{2\pi iMy(u-v)}\,dy\),
Plancherel after extension by zero, and
\(\operatorname{tr}P^2=M\int(b-|y|/M)_+|\widehat H_T(y)|^2\,dy\).

\begin{lemma}[The error after truncation]\label{ax28tri:boundary}
Define the self-adjoint error \(E_F\) by
\begin{equation}\label{ax28tri:err}
 A_F=P+U_FP+PU_F^*+E_F.
\end{equation}
Then
\begin{equation}\label{ax28tri:small}
 \limsup_{T\to\infty}M^{-1}\mathcal E(\|E_F\|_{\rm HS}^2)
 \ll_{n,b,h,a,H}\theta^2 .
\end{equation}
\end{lemma}
\begin{proof}
Use \eqref{ax28u:explicit} at \(t=u-v\).
The squared Hilbert--Schmidt norm of a kernel \(S(u-v)\)
is \(\int_{-b}^b(b-|t|)|S(t)|^2\,dt\).
The gamma error contributes \(o(M)\) to the expected squared
norm by \eqref{ax28u:explicit}. For the higher prime powers
use \eqref{eq:power-mean} on the Gram matrix with weight
\(M^{-1}(b-|t|)_+\).

Its diagonal is
\(\ll_H(\log p)^2/(\ell^2 p^j)\) at \(p^j\) by Plancherel,
since the coefficient of \(p_T(t-x_m)\) for \(m=p^j\) is
\(-(\log p)a_F(p^j)/(\ell\sqrt m)\).
Each translate has support radius \(8\pi T^{-1+\beta}\)
in \(\ell t\). A nonzero Gram entry therefore requires
\(|\log(m/m')|\le16\pi T^{-1+\beta}\).
The matrix hypotheses hold with \(\beta<\epsilon\)
and any fixed \(b<b'<1\) for all large \(T\).
Each sign consequently gives \(o(M)\) in expected squared norm.

For the primes with \(x_p<\theta\) the squared norm divided
by \(M\) is a positive quadratic form in \(\lambda_F(p)\)
for the positive sign. Its Gram matrix satisfies
\eqref{ax28tri:hyp} by the same support bound. Its diagonal
is \(\ll_H x_p^2/p\), by \(\int|p_T(t)|^2\,dt=M\int H_T^2\).
Use \eqref{ax28tri:rough} with \(J=1\) and
\[
 \sum_{x_p<\theta}\frac{x_p^2}{p}\longrightarrow\frac{\theta^2}{2}
\]
by partial summation and the prime number theorem.
The same bound holds for the adjoint sign.

For \(\theta\le x_p\le b'\) the difference between
\(p_T(u-v-x_p)\) and the kernel of \(J_{x_p}P\) is supported
on \(u<x_p\). This includes the entire square for \(x_p>b\).
Its squared norm is at most
\[
 \int_0^\infty\int_0^\infty|\widehat H_T(s+t)|^2\,ds\,dt
 \ll_H1
\]
by \(s=M(x_p-u)\), \(t=Mv\).
Apply \eqref{ax28tri:rough} to the Gram matrix of these
differences multiplied by \(x_p/\sqrt p\), this time without
division by \(M\). Its support is unchanged and the diagonal
sum is \(O_H(\sum_{x_p\le b'}x_p^2/p)=O_H(1)\).
This gives an expected squared boundary error \(O_{n,b,h,a,H}(1)\).
The other sign gives the adjoint. The triangle inequality
in the weighted mean square proves \eqref{ax28tri:small}.
\end{proof}

\subsection{A weighted triangular inverse}
\label{ax28tri:inverse}
In this subsection, we change the operator in
\eqref{ax28tri:err} by an invertible congruence. For \(q=0\),
the inverse of \(I+U_F\) suffices. For nonzero \(q\), the
choice of the two multipliers below reduces the contribution
of the longer products of primes.
Suppress the index \(F\) and write \(S=-U_F\), so that
\[
 A_F=P-SP-PS^*+E_F.
\]
Let \(X\) denote multiplication by \(q\), and put
\begin{equation}\label{ax28mob:operators}
 Y=I-X,\quad G=(I-X^2)^{1/2},\qquad
 C=G(I-SY)^{-1},\qquad Z=X+CSG .
\end{equation}
Since \(G\) is invertible and \((SY)^j=0\) for \(j>b/\theta\),
the operator \(C\) is invertible. The multiplier \(Y\) weights
the intermediate points of successive translations. The two
copies of \(G\) in \(CSG\) weight their endpoints.

\begin{lemma}[The weighted congruence]\label{ax28mob:identity}
The congruence with \(C\) gives
\begin{equation}\label{ax28mob:identity-eq}
 CA_F C^*=P-ZPZ^*+C E'_F C^*,\qquad
 \limsup_{T\to\infty}\frac1M\mathcal E(\|E'_F\|_{\rm HS}^2)
 \ll_{n,b,h,a,H,q}\theta^2 .
\end{equation}
\end{lemma}
\begin{proof}
We have
\[
 C^{-1}=(I-SY)G^{-1},\qquad
 C^{-1}Z=(X+SY)G^{-1},
\]
since \(G^2-YX=Y\).
Put \(P_0=G^{-1}PG^{-1}\) and
\[
 D_0=P_0-XP_0X-P,\qquad D_1=YP_0(I+X)-P .
\]
Expansion, with cancellation of the terms quadratic in \(S\),
gives
\begin{align*}
 C^{-1}(P-ZPZ^*)(C^{-1})^*
 &=P_0-XP_0X-SYP_0(I+X)-(I+X)P_0YS^*\\
 &=P-SP-PS^*+D_0-SD_1-D_1^*S^* .
\end{align*}
Hence \(E'_F=E_F-D_0+SD_1+D_1^*S^*\).

Both \(D_i\) have kernels \(p_T(u-v)\) times bounded Lipschitz
functions vanishing at \(u=v\). Indeed the respective factors are
\[
 \frac{1-q(u)q(v)}{\sqrt{(1-q(u)^2)(1-q(v)^2)}}-1,\qquad
 \frac{(1-q(u))(1+q(v))}{\sqrt{(1-q(u)^2)(1-q(v)^2)}}-1 .
\]
Thus \(\|D_i\|_{\rm HS}^2\ll_{q,b,H}M^{-1}\) by integrating
\(|u-v|^2|p_T(u-v)|^2\) and changing variable to \(M(u-v)\).
For \(SD_1\) apply \eqref{ax28tri:rough} with \(J=1\)
to the Gram matrix of the Hilbert--Schmidt operators
\(x_p J_{x_p}D_1/\sqrt p\), \(\theta\le x_p\le b\).
Its entries satisfy \eqref{ax28tri:hyp} by the same support
argument as in Lemma~\ref{ax28tri:boundary}.

Its diagonal sum
is \(O(M^{-1}\sum_{x_p\le b}x_p^2/p)=O(M^{-1})\).
In particular \(\mathcal E(\|SD_1\|_{\rm HS}^2)=o(1)\).
Now apply \eqref{ax28tri:small} and the triangle inequality.
This treats the failure of the multiplication operator \(X\)
to commute with the height cutoff before applying the inverse.
\end{proof}

\subsection{The two traces of the inverse}\label{ax28mob:traces}
In this subsection, we apply Lemma~\ref{ax28tri:gram} to
\(Z\) and \(C\) in \eqref{ax28mob:operators}. The two traces
have different factors of integration before restriction to
the diagonal.
For any \(x\in[0,b]\) and bounded function \(c\) on \([0,b-x]\)
write \(J_x[c]\) for the operator
\[
 (J_x[c]f)(u)=\ind_{u\ge x}c(u-x)f(u-x).
\]

\begin{lemma}[The two traces of the inverse]\label{ax28mob:trace}
For fixed \(\theta\) and every \(\zeta>0\), with sufficiently
small Fourier cutoff exponent \(\beta>0\), we have
\begin{align}
 \limsup_{T\to\infty}\frac1M\mathcal E(\operatorname{tr}(ZPZ^*))
 &\le\left(\int H\right)L_{D,q}(b)+\zeta ,
 \label{ax28mob:ztrace}\\
 \limsup_{T\to\infty}\frac1M\mathcal E(\operatorname{tr}(PCC^*))
 &\le\left(\int H\right)(b+L_D(b))+\zeta .
 \label{ax28mob:ctrace}
\end{align}
\end{lemma}
\begin{proof}
Put \(g(v)=\sqrt{1-q(v)^2}\) on \([0,b]\). In the expansion
of \(CSG\), an ordered product of \(j\) primes gives the translation
by \(s_j\) with \(y_i=x_{p_i}\), where the primes are listed in
order of application to the argument. Apart from the scalar
\(\prod_i (x_{p_i}\lambda_F(p_i)/\sqrt{p_i})\), the multiplier on
the initial variable \(v\) is
\[
 w_j(v,y)=
 g(v)g(v+s_j)\prod_{i=1}^{j-1}(1-q(v+s_i)).
\]
The corresponding
multiplier for \(C=G\sum_{j\ge0}(SY)^j\) is
\[
 w'_j(v,y)=g(v+s_j)
                          \prod_{i=0}^{j-1}(1-q(v+s_i)).
\]
Each multiplier is between zero and one.

For \(x,y\in[0,b]\) and two multipliers \(c,d\) use the
rank-one integral for \(P\) to obtain
\begin{equation}\label{ax28mob:two}
 \begin{aligned}
 M^{-1}\operatorname{tr}(J_x[c]P J_y[d]^*)
 &=\widehat H_T(M(x-y))
      \int_{\max(x,y)}^b c(u-x)\overline{d(u-y)}\,du,\\
 M^{-1}\operatorname{tr}(J_y[d]^*P J_x[c])
 &=\widehat H_T(M(x-y))
      \int_0^{b-\max(x,y)} c(v)\overline{d(v)}\,dv .
 \end{aligned}
\end{equation}
In the first trace the shifts end at the same point \(u\).
In the second they start at the same point \(v\).
In either case the phase from an exponential of frequency
\(Mt\) is \(e^{-2\pi iMt(x-y)}\). The diagonal factor for
\(x=y,\ c=d\) is thus \((\int H_T)\int_0^{b-x}|c(v)|^2\,dv\)
in both formulas.

Put \(J=\lfloor b/\theta\rfloor\). Let \(\mathcal I_\theta\)
consist of the integers \(1<m\le T^{nb}\) with \(x_p\ge\theta\)
for every \(p\mid m\). For \(m\in\mathcal I_\theta\), set
\[
 d_m=\frac{\Omega_0(m)!}{\prod_p v_p(m)!}
                         \prod_{p\mid m}x_p^{v_p(m)} .
\]
For \(j=\Omega_0(m)\le J\), let \(c_m(v)\) be the sum of
\(w_j(v,y)\prod_i y_i\) over all ordered
factorizations \(m=p_1\cdots p_j\), with \(y_i=x_{p_i}\).
Define \(c'_m\) in the same way using \(w'_j\). Then
\[
 Z=X+\sum_m\frac{\lambda_F(H_m)}{\sqrt m}J_{x_m}[c_m],
 \qquad C=G+\sum_m\frac{\lambda_F(H_m)}{\sqrt m}J_{x_m}[c'_m],
\]
where \(0\le c_m,c'_m\le d_m\le J!\) and both sums run over
\(\mathcal I_\theta\).
In the two traces the constant terms have no interaction with
the others by \eqref{ax28mob:two}, since \(x_m\ge\theta\).
Their normalized contributions are at most
\((\int H_T)\int q^2\) and \((\int H_T)b\), respectively.

Use the first identity in \eqref{ax28mob:two} for \(ZPZ^*\)
and the second for \(PCC^*\) by cyclicity. The resulting
matrices on the \(\lambda_F(H_m)\) are positive semidefinite,
being the Gram matrices for the corresponding squared norms
of \(ZP^{1/2}\) and \(P^{1/2}C\) divided by \(M\).
They satisfy \eqref{ax28tri:hyp} for \(\beta<\epsilon\),
since \(M(x_m-x_{m'})=T\log(m/m')/(2\pi)\). Their diagonal
entries are bounded above by
\[
 \frac{d_m^2}{m}(b-x_m)\int H_T .
\]
For use on the diagonal let
\[
 \mu_T=\sum_{\theta\le x_p\le b}\frac{x_p^2}{p}\delta_{x_p}.
\]
By the prime number theorem and partial summation
\(\mu_T\) converges weakly on \([\theta,b]\) to \(x\,dx\).
In particular its mass is bounded and its largest atom tends to
zero. In the \(j\)-fold product, \(2\le j\le J\), the mass
where two coordinates agree is at most
\(\binom{j}{2}\|\mu_T\|^{j-1}\max_p(x_p^2/p)\), where the
maximum runs over the primes in \(\mu_T\).

Consequently the sum of \(d_m^2/m\) over the nonsquarefree
\(m\in\mathcal I_\theta\) tends to zero. Indeed for fixed \(j\)
we may majorize by \((j!)^2\) times that product measure on the
coincidences, as each such \(m\) is represented at least once.
By \eqref{ax28tri:rough}, the restriction to these indices gives
\(o(1)\) in expected squared norm after division by \(M\).

For squarefree indices, \(u_m=1+O_{n,J}(T^{-n\theta})\).
For such an \(m\) with \(j\) distinct primes we have
\[
 c_m(v)=j!\bar w_j(v,y)\prod_i y_i,\qquad
 c'_m(v)=j!\bar w'_j(v,y)\prod_i y_i,
\]
where the second average is formed in the same way. Hence for
any bounded piecewise continuous \(f\) with finitely many
discontinuities,
\begin{align}
 &\sum_{\substack{m\in\mathcal I_\theta\\m\ \mathrm{squarefree}}}
  \frac{u_m f(x_m)}{m}\int_0^{b-x_m} c_m(v)^2\,dv \notag\\
 &\qquad\longrightarrow\sum_{j=1}^J j!
 \int_{\substack{\mathcal R_j(b)\\ y_i\ge\theta}}
 f(s_j)\bar w_j(v,y)^2
        \left(\prod_i y_i\right)dy\,dv .
 \label{ax28tri:limit}
\end{align}
Indeed summing over ordered tuples counts each such integer
\(j!\) times, removing one of the factorials in the square.
The remaining sum is an integral against the product of the
measures \(\mu_T\) above with the coincidences removed.
The integral in \(v\) is continuous and vanishes at \(s_j=b\).
The discontinuities of \(f(s_j)\) lie in hyperplanes of limiting
measure zero. This proves \eqref{ax28tri:limit}, and the same
proof applies with \(c'_m,\bar w'_j\).

To apply \eqref{ax28tri:sharp} with the varying factors \(D_I\),
delete from the squarefree indices those \(x_m\) within
\(\xi>0\) of any partition endpoint. The diagonal sum of
the deleted indices has upper limit \(O_{J,H,D}(\xi)\)
by \eqref{ax28tri:limit}. Their expected squared norm divided
by \(M\) satisfies the same bound up to a fixed factor by
\eqref{ax28tri:rough}. For the retained indices the matrix
between distinct intervals vanishes for all large \(T\).

For each nonempty retained interval \(I\) choose \(b'<\sup I\)
larger than the retained \(x_m\), then take \(\epsilon\)
sufficiently small in Lemma~\ref{ax28tri:gram} for these finitely
many choices. This determines a permissible upper bound for
\(\beta\). Apply \eqref{ax28tri:sharp} separately on the retained
intervals. Use \eqref{ax28tri:limit} with \(f=D\).
For the first trace drop the lower bounds \(y_i\ge\theta\)
and extend the sum over \(j\) to infinity.

The second trace
admits the same estimate with \(\bar w'_j\le1\).
Since \(\alpha_a\le1\), adding the constant terms gives the
right sides of \eqref{ax28mob:ztrace} and
\eqref{ax28mob:ctrace} before the additional \(\zeta\).
Use the triangle inequality for the weighted mean square
to restore both deleted sets of indices, taking \(\xi\)
sufficiently small in terms of \(\zeta\) and then choosing
\(\beta\) as above.
\end{proof}

\subsection{From the inverse to the orbit count}
\label{ax28tri:finish}
In this subsection, we use Lemma~\ref{ax28mob:trace}
to bound the dimension of a subspace on which the transformed
operator is nonpositive.

\begin{lemma}[Dimension after spectral restriction]\label{ns:restrict}
Let \(P\) be a positive trace class contraction with
\(\operatorname{tr}P\ll M\), and let \(C\) be bounded.
For \(0<\gamma<1\) and \(K>1\), put
\(Q_0=\ind_{[1-\gamma,1]}(P)\) and \(V_0=\operatorname{ran}Q_0\).
Then
\begin{equation}\label{ax28tri:dimension}
 \operatorname{tr}P-\gamma^{-1}\operatorname{tr}(P-P^2)
 \le\dim V_0\le(1-\gamma)^{-1}\operatorname{tr}P\ll_\gamma M .
\end{equation}
There is a subspace \(V_F\subset V_0\) such that
\[
 \|C^*v\|\le K\|v\|\quad(v\in V_F),\qquad
 \dim V_F\ge\dim V_0-
       \frac{\operatorname{tr}(PCC^*)}{(1-\gamma)K^2}.
\]
\end{lemma}
\begin{proof}
For \(0\le x\le1\),
\[
 x-\gamma^{-1}x(1-x)\le\ind_{[1-\gamma,1]}(x)
                         \le(1-\gamma)^{-1}x .
\]
Summing over the eigenvalues of \(P\) gives
\eqref{ax28tri:dimension}. On \(V_0\) put \(B=Q_0CC^*Q_0\)
and take \(V_F=\operatorname{ran}\ind_{[0,K^2]}(B|_{V_0})\).
Then \(\|C^*v\|^2=\langle Bv,v\rangle\le K^2\|v\|^2\)
on \(V_F\). Since \((1-\gamma)Q_0\le P\),
\[
 K^2(\dim V_0-\dim V_F)\le\operatorname{tr}B
 \le (1-\gamma)^{-1}\operatorname{tr}(PCC^*).
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ax28tri:main}]
Fix \(0<\gamma<1\) and \(K>1\). Apply Lemma~\ref{ns:restrict}
to \(P,C\) in \eqref{ax28mob:identity-eq}. This bounds \(C^*\)
on \(V_F\) uniformly in \(F\).

Use the congruence \eqref{ax28mob:identity-eq}.
It preserves the positive index since \(C\) is invertible.
If \(Q_F\) projects onto \(V_F\), then by the
dimension bound in \eqref{ax28tri:dimension} the trace norm
of the compressed error satisfies
\[
 \|Q_F C E'_F C^* Q_F\|_1
 \le (\dim V_F)^{1/2} K^2\|E'_F\|_{\rm HS}
 \le C_\gamma \sqrt M K^2\|E'_F\|_{\rm HS}.
\]
Sum \eqref{ax28mob:identity-eq} over an orthonormal basis of
the nonpositive spectral subspace of its compression to \(V_F\).
The contribution of \(P\) is at least \(1-\gamma\) per vector,
and \(Z P Z^*\) is positive. The remaining positive subspace
has dimension at most \(N_{\rm orb}(T,F)\). We obtain
\begin{align}
 (1-\gamma)(\dim V_0-N_{\rm orb}(T,F))
 &\le K^{-2}\operatorname{tr}(P CC^*)+
                  \operatorname{tr}(Z P Z^*)\notag\\
 &\quad+C_\gamma\sqrt M K^2\|E'_F\|_{\rm HS}.
 \label{ax28tri:finite}
\end{align}

With the spectral weight \(h\) fixed, choose \(a\) by
Lemma~\ref{ax28u:tail} so that
\(\liminf_T\mathcal E(1)\ge1-\xi_0\) for any given
\(0<\xi_0<1\). Apply \(\mathcal E\) to \eqref{ax28tri:finite}.
By Cauchy--Schwarz and \eqref{ax28mob:identity-eq}, the upper limit
of the last term divided by \(M\) is
\(O_{\gamma,n,b,h,a,H,q}(K^2\theta)\).
Use Lemma~\ref{ax28mob:trace} and \eqref{ax28tri:p} for
the other two terms, taking the height limit with a permissible
\(\beta\) for each fixed \(\theta,\zeta\).

Let \(\zeta\downarrow0\)
and then \(\theta\downarrow0\) with \(K,\gamma,H,h,a,q\) fixed.
In particular the upper bound for the contribution of
\(K^{-2}\operatorname{tr}(P CC^*)/M\) is at most
\(K^{-2}(\int H)(b+L_D(b))\), independently of the degree
\(J\) of the finite inverse. We may now let \(K\to\infty\).
Using \(0\le m_a(F),\alpha_a\le1\) and
\eqref{ax28tri:dimension} gives
\[
 \liminf_{T\to\infty}\mathbb E_h\frac{N_{\rm orb}(T,F)}{2M}
 \ge(1-\xi_0)\frac b2
        \left(\int H-\gamma^{-1}\int H(1-H)\right)
       -\frac{\int H}{2(1-\gamma)}L_{D,q}(b).
\]
Here we choose \(H_0\) sufficiently close to the interval
indicator that the first parenthesis is positive.
Approximate \(\ind_{[-1,1]}\) from inside by \(H_0\), and let
\(\xi_0,\gamma\downarrow0\). This proves the bound \(b-L_{D,q}(b)\)
for the smooth spectral average.

For the sharp family use \(0\le h\le1\) supported in the regular
interior of \(\Omega\) with its Weyl mass tending to that of
\(\Omega\), as in the proof of Theorem~\ref{ax28u:thm}.
The numerator is nonnegative and the denominator uses
\(N=2M+O(T)\) uniformly also at the walls by the counting
argument in Section~\ref{ax28u:zeros}. This gives
\eqref{ax28tri:lower} for \(b<1\), since each orbit accounts
for at least one distinct location. At \(b=1\), restrict \(q\) to smaller
intervals tending to \([0,1]\). The nonnegative integrals
converge by monotone convergence.

For \(b\le b_n\) choose constant vectors there and take \(q=0\), so \(D(x)=1\)
for \(0<x<b\). Integration of \eqref{ax28tri:integral} gives
\(L_D(b)=\sum_{j\ge1}t_j(b)\), where
\(t_j(b)=j! b^{2j+1}/(2j+1)!\).
The function \(b-\sum_j t_j(b)\) is increasing on \([0,1]\).
Indeed the positive derivatives have successive ratios
\(t'_{j+1}(b)/t'_j(b)=b^2/(2(2j+1))\le1/6\) for \(b>0\),
so their sum is at most \((1/2)/(1-1/6)=3/5\).
For the terms themselves the ratios are \(b^2/(2(2j+3))\).
Thus at \(b=3/4\) the first ratio is \(9/160\) and all later
ones are at most \(9/224\). Since \(b_n\ge3/4\), this gives
\[
 b_n-\sum_{j\ge1}t_j(b_n)
 \ge\frac34-\frac9{128}\left(1+\frac{9/160}{1-9/224}\right)
 =\frac{46479}{68800}>0.67556 .
\]
\end{proof}

The orbit estimate also implies \(\kappa_n\ge2\kappa_n^{\rm orb}-1\),
since an orbit other than a simple critical zero accounts for
at least two zeros with multiplicities. The simple critical
estimate of Theorem~\ref{ax28u:thm} remains stronger than this
last consequence of \eqref{ax28tri:uniform}. Indeed
\(C(b)\le1/b+b/3\), since \(C(b)\) is the minimum of \(\mathcal C\)
in Lemma~\ref{lem:cosine} and the constant density \(1/b\) gives
\(\mathcal C=1/b+b/3\).

Moreover
\(3-1/b-7b/3+b^3/3\) is concave and nonnegative on
\([3/4,1]\), as is seen from its second derivative and the
two endpoint values. Use \(2t_1(b)=b^3/3\) and \(t_2(b)>0\).
The weighted choice of \(q\) in Section~\ref{sec:computation}
improves the orbit bound. A further improvement follows in
Section~\ref{ax28br:section}.

\section{The third trace and simple critical zeros}\label{ax28ct:section}
\sectionopening{In this section, we use the bound for the positive
index in Lemma~\ref{ax28u:inertia} to distinguish three parts of the
spectrum of the operator given by the explicit formula. A cubic
polynomial on each part allows us to use two successive prime
shifts. We estimate their contribution by Lemma~\ref{ax28tri:gram}
and apply the result in Section~\ref{sec:computation}.}

Let \(I=[0,b]\), \(0<b\le1\), and let \(g\) be a bounded
probability density on \(I\). Take \(D\) as in
Section~\ref{ax28tri:section}. Define
\begin{align}
 d\mu_D(u,v)&=g(u)g(v)(u-v)D(u-v)\,du\,dv
                         \quad(0<v<u<b),\notag\\
 h_g(u,v)&=g(u)+g(v),\notag\\
 V_D^\circ&=\frac12\int_{0<v<x<u<b}D(u-v)g(u)g(v)
       (g(x)+g(u+v-x))^2(u-x)(x-v)\,dv\,dx\,du .
 \label{ax28sc:data}
\end{align}
The two terms in the last square correspond to the two orders of
the primes. In particular \(D\) is evaluated at the sum of their
displacements.

We use real parameters
\[
 \nu,\ \alpha,\ \lambda_0,\ \lambda_1,\ \lambda_2,\ \Delta,\
 K,\ P,\ L,\ \tau .
\]
Put
\begin{align}
 j&=2+\Delta,\qquad d_1=1+\Delta+\lambda_0-\lambda_1,\qquad
 d_2=4+\lambda_0-\lambda_2,\notag\\
 \sigma&=4-j+d_1-d_2/2=1-\lambda_1+(\lambda_0+\lambda_2)/2 .
 \label{ax28ct:choices}
\end{align}
We require
\begin{equation}\label{ax28fc:par}
 -24\le j\le4,\quad d_1,d_2\ge0,\quad \sigma>0,\quad
 K,P>0,\quad K(2-\tau)\ge(3\nu+L)^2 .
\end{equation}
For \(x\le0\) put \(\Phi(x)=\nu x^3-x^2+(\alpha+4)x+\lambda_0\).
For \(x\ge0\) put
\begin{equation}\label{ax28fc:branch}
 \Phi(x)=\nu x^3-x^2+\alpha x+\lambda_0+
              \max\{-24x,\ jx-d_1,\ 4x-d_2\}.
\end{equation}
The two values at zero agree. All three linear functions are
used only as lower bounds. If the slope \(-24\) is replaced by a fixed \(j_0\le j\),
one replaces \(28\) by \(4-j_0\) in \eqref{ax28fc:low}
and uses \(j_0\) in the scalar tests below.

For real \(x,y\) define
\[
 R(x,y)=P(x-y)^2+(3P-K/4)(x+y)^2+L(x+y)+\tau ,
 \qquad t_+=\max(t,0).
\]
We impose the inequality
\begin{equation}\label{ax28ns:pair}
 \Phi(x)+\Phi(y)\le P(x^4+y^4)-\frac{R(x,y)_+^2}{8P}
                         \qquad(x,y\in\mathbb R).
\end{equation}
Lemma~\ref{ax28ns:roots} reduces it to polynomial inequalities
in one real variable.

\begin{proposition}[The third trace]\label{ax28sc:main}
Under \eqref{ax28fc:par} and \eqref{ax28ns:pair}, put
\[
 f(t)=-t^2+\nu t^3-Pt^4,\qquad
 q(t)=\tau-2+(3\nu+L)t-Kt^2/4 .
\]
Then
\begin{align}
 \sigma\kappa_n&\ge 2+\alpha+(b-\tfrac12)\lambda_0+\tfrac12\lambda_2
                +\mathcal A_D(g),\label{ax28sc:bound}\\
 \mathcal A_D(g)&=\int_I f(g)+\int q(h_g)\,d\mu_D-KV_D^\circ .
 \label{ax28fc:objective}
\end{align}
\end{proposition}

\subsection{Comparison of the positive eigenvalues}\label{ax28ct:inertia}
In this subsection, we explain the three terms in the maximum
in \eqref{ax28fc:branch}. We use the trace norm \(\|\cdot\|_1\)
and the Hilbert--Schmidt norm \(\|\cdot\|_2\).
The coefficients \(d_1,d_2\) allow us to count separately
the simple critical zeros and pairs of the remaining zeros.

\begin{lemma}\label{ax28ct:matrix}
Let \(A,X,S\) be Hermitian matrices of size \(k\).
Suppose \(A-S\) has positive index at most \(r\), and
\(S\ge0\) has rank and trace at most \(s\), for nonnegative
integers \(r,s\). Then
\begin{align}
 \operatorname{tr}\Phi(X)
 &\ge \nu\operatorname{tr}X^3-\operatorname{tr}X^2
       +(\alpha+4)\operatorname{tr}X+k\lambda_0\notag\\
 &\quad-d_2r-(4-j+d_1)s-28\|X-A\|_1 .
 \label{ax28fc:low}
\end{align}
\end{lemma}
\begin{proof}
With the eigenvalues \(x_i\) of \(X\) in decreasing order,
write \(T_l=\sum_{i>l}(x_i)_+\).
There is a subspace of codimension at most \(r\) on which
\(A\le S\) as quadratic forms. On its intersection with the
kernel of \(S\), of codimension at most \(r+s\), we have
\(A\le0\). By interlacing,
\[
 T_r\le s+\|X-A\|_1,\qquad T_{r+s}\le\|X-A\|_1 .
\]
Indeed \(T_r\) is at most the trace of the positive part
of the first compression of \(X\). This trace is the maximum
of the traces of its further compressions. Similarly for
\(T_{r+s}\).

For the first \(r\) positive eigenvalues take \(4x-d_2\),
for the next \(s\) take \(jx-d_1\), and for the rest take
\(-24x\). Stop if the list runs out. Since \(d_1,d_2\ge0\),
the contribution of the linear functions, including \(4x\)
for \(x\le0\), is at least
\[
 4\operatorname{tr}X-d_2r-d_1s-(4-j)T_r-(j+24)T_{r+s}.
\]
The two preceding bounds give \eqref{ax28fc:low}.
\end{proof}

\subsection{The commutator and the sum of two products}\label{ax28ct:scalar}
In this subsection, we give the complementary upper estimate
for \(\operatorname{tr}\Phi(X)\) in Lemma~\ref{ax28ct:matrix}.
It involves a second Hermitian matrix \(Z\). For the application
to primes the matrix \((X+\mathrm i Z)/2\) will first contain the positive shifts
and half the central term. In Section~\ref{ax28pe:section}
we shall also include some negative shifts.

\begin{lemma}\label{ax28ns:comm}
For Hermitian matrices \(X,Z\) of the same size, put
\(U=(X+\mathrm i Z)/2\).
Condition \eqref{ax28ns:pair} is equivalent to the inequality
\begin{align}
 \operatorname{tr}\Phi(X)
 &\le K\|U^2\|_2^2+(16P-K)\Rea\operatorname{tr}U^4\notag\\
 &\qquad-L\operatorname{tr}(XZ^2)-\tfrac{\tau}2\operatorname{tr}Z^2
 \label{ax28ns:trace}
\end{align}
for all such \(X,Z\), in all finite dimensions.
\end{lemma}
\begin{proof}
In an eigenbasis of \(X\) let \(x_i\) be its eigenvalues.
Writing \(J(x)=Px^4-\Phi(x)\), we first show that
\eqref{ax28ns:trace} is equivalent to
\begin{equation}\label{ax28ns:reduced}
 \tfrac12\sum_{i,l}R(x_i,x_l)|Z_{il}|^2
       \le \operatorname{tr}J(X)+P\operatorname{tr}Z^4 .
\end{equation}
Indeed put \(D_0=X^2-Z^2\), \(E_0=XZ+ZX\).
Since \(D_0+\mathrm i E_0=4U^2\),
\[
 \|D_0\|_2^2\pm\|E_0\|_2^2
 =\begin{cases}
 16\|U^2\|_2^2 &\text{for the plus sign},\\
 16\Rea\operatorname{tr}U^4 &\text{for the minus sign}.
 \end{cases}
\]
Expanding the products gives
\[
 \operatorname{tr}(X^4+Z^4)-\tfrac12\|XZ-ZX\|_2^2
   =\|D_0\|_2^2+\tfrac12\|E_0\|_2^2 .
\]
In the sum in \eqref{ax28ns:reduced} the multipliers
\((x_i-x_l)^2\) and \((x_i+x_l)^2\) give the two
squared norms of \(XZ-ZX\) and \(E_0\), respectively.
The multiplier \(x_i+x_l\) gives \(2\operatorname{tr}(XZ^2)\).
Substitution proves the equivalence.

For necessity take \(X=\operatorname{diag}(x,y)\) and \(Z\)
with zero diagonal and both other entries equal to
\(\sqrt{R(x,y)_+/(4P)}\). Then \eqref{ax28ns:reduced}
gives \eqref{ax28ns:pair}.

Conversely, \eqref{ax28ns:pair} at \(x=y\) gives \(J(x)\ge0\).
On the Hilbert space of matrices with the Hilbert--Schmidt
inner product, let \(\mathcal R\) act on matrix units by
multiplication by \(R(x_i,x_l)_+\), and put
\[
 \mathcal J W=\tfrac12(J(X)W+WJ(X)).
\]
Then \(\mathcal R\ge0\) and \(\mathcal R^2\le16P\mathcal J\).
Let \(\Pi\) project orthogonally onto the diagonal matrices
in an eigenbasis \((v_i)\) of \(Z\). On its range,
\[
 (\Pi\mathcal R\Pi)^2\le\Pi\mathcal R^2\Pi\le16P\Pi\mathcal J\Pi,
 \qquad
 \Pi\mathcal J\Pi=\operatorname{diag}
                   \big(\langle J(X)v_i,v_i\rangle\big).
\]
The first inequality follows by inserting \(1-\Pi\) in the
difference. By operator monotonicity of the square root,
\(\Pi\mathcal R\Pi\le4\sqrt P(\Pi\mathcal J\Pi)^{1/2}\).
For completeness this monotonicity follows by integrating
\(I-t(tI+A)^{-1}\) against \(dt/(\pi\sqrt t)\) on the positive
ray, using the order reversal of inversion. Since \(\Pi Z=Z\),
with \(z_i\) the eigenvalues of \(Z\),
\[
 \tfrac12\langle Z,\mathcal R Z\rangle
 \le 2\sum_i \sqrt P z_i^2\sqrt{\langle J(X)v_i,v_i\rangle}
 \le P\operatorname{tr}Z^4+\operatorname{tr}J(X).
\]
This implies \eqref{ax28ns:reduced}.
\end{proof}

\subsection{The inequalities in one variable}\label{ax28ns:scalarsection}
In this subsection, we reduce the scalar hypothesis of
Lemma~\ref{ax28ns:comm} to tests of degree at most six on a
half-line. We give the rational verification in
Section~\ref{sec:computation}.

Use the indices \(i=-,0,1,2\) for the negative half-line and
the three functions in \eqref{ax28fc:branch}, respectively.
Put
\[
 (j_-,j_0,j_1,j_2)=(4,-24,j,4),\qquad d_-=d_0=0.
\]
Define
\begin{align*}
 Q(w)&=(3P-K/4)w^2+Lw+\tau,\\
 A(w)&=Kw^2/16-(3\nu+L)w/4+(2-\tau)/4,\\
 G_{il}(w)&=Pw^4/8-\nu w^3/4+w^2/2
           -(\alpha+(j_i+j_l)/2)w-2\lambda_0+d_i+d_l,\\
 F_{il}(w)&=G_{il}(w)-Q(w)^2/(8P).
\end{align*}

\begin{lemma}\label{ax28ns:roots}
Suppose \eqref{ax28fc:par} holds. The following conditions
imply \eqref{ax28ns:pair}.
\begin{enumerate}
\item For each \(i\), take \(w\le0\) if \(i=-\), and
\(w\ge0\) otherwise. Then
\[
 G_{ii}(w)\ge0,\qquad F_{ii}(w)\ge0\quad\text{if } Q(w)>0 ,
\]
where the first inequality is required on the entire half-line.
\item For \(i=0,1,2\) and \(w\ge0\) with \(Pw^2+Q(w)>0\),
\[
 F_{i0}(w)+A(w)w^2-(j_i-j_0)w/2\ge0 .
\]
\item For \(0\le l<i\le2\) with \(e=j_i-j_l>0\) and \(w\ge0\),
\[
 \left.
 \begin{aligned}
   4w A(w)&>e,\\
   16A(w)^2 Q(w)+Pe^2&>0
 \end{aligned}
 \right\}
 \quad\Longrightarrow\quad 16A(w)F_{il}(w)\ge e^2 .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Put \(w=x+y,\ t=x-y\).
The first condition gives \eqref{ax28ns:pair} for \(x=y\),
so \(\Phi(x)\le Px^4\) on the line. This suffices whenever
\(R(x,y)\le0\). For \(R(x,y)=Pt^2+Q(w)>0\) subtract the
two cubic polynomials from the right side of
\eqref{ax28ns:pair}. For indices \(i,l\) the difference is
\begin{equation}\label{ax28fc:quadratic}
 F_{il}(w)+A(w)t^2-(j_i-j_l)t/2.
\end{equation}
Here \(A(w)\ge0\) by \eqref{ax28fc:par}.

For two nonpositive arguments the difference increases with
\(|t|\). It suffices to consider \(t=0\) or \(R=0\). For
\(x\ge0\ge y\) one has \(t\ge|w|\) and \(j_i\le j_-=4\).
Thus \eqref{ax28fc:quadratic} is nondecreasing in \(t\).
At \(t=|w|\) one argument is zero. For \(w\le0\) this
case follows from the two nonpositive arguments, and for
\(w\ge0\) it is the second condition, since \(d_i\ge0\)
and \(d_0=0\).

For two nonnegative arguments order the indices so
\(j_i\ge j_l\). It suffices to consider \(0\le t\le w\)
by replacing \(t\) by \(|t|\). The cases \(t=0,\ t=w\)
and \(R=0\) have been covered. If \(j_i=j_l\) or
\(A(w)=0\), the minimum on each remaining interval is at
an endpoint. Otherwise the only interior minimum is at
\(t=e/(4A(w))\). The conditions \(t<w,\ R>0\) give
the two strict inequalities in the third test. The value
at this point is \(F_{il}(w)-e^2/(16A(w))\).
\end{proof}

\subsection{One and two successive shifts}\label{ax28ct:prime}
In this subsection, we estimate the mean squares required by
Lemmas~\ref{ax28ct:matrix} and~\ref{ax28ns:comm}. Take
\(b<b'<1\) and suppose that \(g\) is strictly positive
and Lipschitz on \(I\).
We use the compact Fourier cutoff \(H_T\) in
\eqref{ax28tri:height}, so that \(0\le H_T\le1\) on the
real axis.

Write \(N_*=2M\), \(x_p=(\log p)/\ell\) and
\(p_T(t)=M\widehat H_T(-Mt)\). Use the weights \(h,a,H\)
of Section~\ref{ax28tri:cut}, taking the cutoff exponent
\(\beta\) sufficiently small in terms of \(b'\).
Let \(P_T\) be convolution on the real line with \(p_T\).
Its Fourier multiplier is \(H_T(\xi/M)\), and it is a positive
contraction. In particular
\[
 \|p_T\|_2^2=M\int H_T^2,\qquad
 \|p_T*p_T\|_2^2=M\int H_T^4,\qquad
 \operatorname{supp}(p_T)\subset[-\eta_T,\eta_T],
 \quad \eta_T=4T^\beta/M .
\]
Each of these kernels is \(M\) times a uniformly Schwartz
function of \(Mt\), for fixed \(H\).

Write \(M_g\) for multiplication by \(g\) on \(I\), and
extend \(g\) by zero when evaluating it outside \(I\). Denote by
\(B_z\) the operator on \(L^2(I)\) with kernel
\[
 B_z(u,v)=\sqrt{g(u)g(v)}\,p_T(u-v-z)
 \qquad(z\in\mathbb R).
\]
Thus \(B_z^*=B_{-z}\). Put
\begin{equation}\label{ax28ct:X}
 G=B_0,\qquad
 B=-\sum_{p\le T^{nb'}}\frac{x_p\lambda_F(p)}{\sqrt p}\,B_{x_p},
 \qquad Y=B+B^*,\qquad X=G+Y.
\end{equation}
These operators are trace class, since \(B_z\) is the integral
of the rank-one operators with vectors
\(\sqrt{g(u)}e^{2\pi\mathrm i u\xi}\) against
\(H_T(\xi/M)e^{-2\pi\mathrm i z\xi}\,d\xi\).
Here \(\int g=1\), so each rank-one operator has trace norm one.
Also \(0\le G\le\|g\|_\infty I\). For large \(T\) we have \(x_p>4\eta_T\)
for all primes. Thus \(B\) is supported on \(u-v>3\eta_T\).
Consequently, for real \(c\) and \(1\le l\le4\),
\begin{equation}\label{ax28ct:zero}
 \operatorname{tr}(B+cG)^l=c^l\operatorname{tr}G^l .
\end{equation}
For \(l=1\) use the integral of rank-one operators.
For \(2\le l\le4\) any product with at least one \(B\)
has zero trace. In a cyclic integral each \(G\) can move the
variable back by at most \(\eta_T\).

Take \(A\) from Lemma~\ref{ax28u:inertia} on the same interval,
using \(H_T\) in the weights of the zeros. The arguments for
\eqref{ax28u:explicit} apply to \eqref{ax28tri:height} as in
Section~\ref{ax28tri:cut}. The higher powers of primes and the
gamma error give
\begin{equation}\label{ax28ct:comparison}
 \frac1{N_*}\mathbb E_h\big(m_a(F)\|X-A\|_2^2\big)=o(1),
 \qquad
 \operatorname{tr}X=M\int H_T,\qquad
 \operatorname{tr}A=M\int H+O_H(T).
\end{equation}
Indeed the prime terms in \(X\) have exactly the kernels in
\eqref{ax28u:explicit}, since \(x_p M=(\log p)T/(2\pi)\).
For the remaining terms use Proposition~\ref{ax28x:powers}
and the archimedean estimate in Proposition~\ref{ax28u:pair},
with the autocorrelation of \(g\).

For the limiting means write
\[
 \langle W\rangle
  =\lim\frac{\mathbb E_h(m_a(F)W)}{N_*}.
\]
First fix \(h\). Choose a sequence of heights realizing
\(s_*=\liminf_{T\to\infty}\mathbb E_h(s/N_*)\), where
\(s=N_0(T,F)\). For fixed \(a,H\) we may pass to a subsequence
on which the finitely many normalized traces and inner products
in each argument converge, by the bounds below. In the
fourth-degree calculation we first combine the polynomial
traces into \(\mathcal R(U_t)\) at finite height.

No separate
limit for the fourth moments of \(X\) and \(Z_t\) over the
full support is used.
We discard neighborhoods of the angular breakpoints and let
their lengths tend to zero after taking the height limit.
Then let \(\mathbb E_h(1-m_a(F))\) tend to zero by
Lemma~\ref{ax28u:tail} and let \(H\) tend to
\(\ind_{[-1,1]}\) from inside. We may again pass to
subsequences in these limits. We take the limit in the
projection parameter \(\epsilon\) of
Section~\ref{ax28ct:finish} next, and exhaust the regular
spectral region last.

For the next two subsections put
\begin{equation}\label{ax28fc:W}
 W=B^2+\tfrac12(GB+BG),\qquad U=B+G/2,\qquad
 Z=-\mathrm i(B-B^*) .
\end{equation}
Thus \(U=(X+\mathrm iZ)/2\) as in Lemma~\ref{ax28ns:comm}.

\begin{lemma}[The joint mean square]\label{ax28ct:joint}
For \(t,z\in\mathbb R\),
\begin{align}
 \big\langle\|tW-zB\|_2^2\big\rangle
 &\le t^2 V_D^\circ+\int (t h_g/2-z)^2\,d\mu_D ,
 \label{ax28ct:gram}\\
 \big\langle\operatorname{tr}G^l\big\rangle
 &=\int_I g^l\qquad(1\le l\le4).
 \label{ax28ct:central}
\end{align}
\end{lemma}
\begin{proof}
\proofstep{The diagonal kernel integrals}
The extension of \(g\) by zero satisfies
\[
 \int_{\mathbb R}|g(v+t)-g(v)|^j\,dv\ll_g |t|
 \qquad (j=1,2).
\]
Use the Lipschitz bound in the intersection and boundedness
on the two end intervals. Uniformly in \(z\), for any fixed
bounded continuous \(f\) on \(I^2\),
\begin{align}
 \frac1{N_*}\int_{I^2} f(u,v)|B_z(u,v)|^2\,du\,dv
 &=\frac{\int H_T^2}{2}
   \int_{v,v+z\in I} f(v+z,v)g(v+z)g(v)\,dv+o(1).
 \label{ax28ct:single}
\end{align}
This follows on writing \(u=v+z+t\) and using uniform
continuity of \(f\) on the intersection and the translation
estimate for \(g\) on its complement.

For \(B_zB_{z'}\) replace \(g(x)\) at the intermediate
variable by \(g(v+z')\) and integrate \(x\) on the line.
The Hilbert--Schmidt norm of the resulting error is \(O_{g,H}(1)\)
uniformly in \(z,z'\). In fact the squared norm of the kernel
\[
 (g(x)-g(v+z'))p_T(x-v-z')\sqrt{g(v)}
 \quad (x\in\mathbb R,\ v\in I)
\]
is bounded by a constant times
\(\int |t||p_T(t)|^2\,dt=O_H(1)\).
The remaining convolution by the translate of \(p_T\) has
operator norm at most one. Consequently \(B_zB_{z'}\)
has kernel, up to this error,
\[
 \sqrt{g(u)g(v)}\,g(v+z') (p_T*p_T)(u-v-z-z').
\]
The same translation estimate and Plancherel give
\begin{equation}\label{ax28ct:double}
 \frac{\|B_zB_{z'}\|_2^2}{N_*}
 =\frac{\int H_T^4}{2}
  \int_{\mathbb R}g(v)g(v+z+z')g(v+z')^2\,dv+o(1)
\end{equation}
uniformly in the shifts. In particular \(\|B_z\|_2\) and
\(\|B_zB_{z'}\|_2\) are \(O_{g,H}(\sqrt M)\).

\proofstep{The products of primes}
Use the Gram matrix of the kernels in
\(tW-zB\), divided by \(N_*\), incorporating all
scalar coefficients except the Hecke eigenvalues. Combine the
two orders of each pair of distinct primes before taking the
Gram matrix. The kernel at index \(m\) is supported on
\(|u-v-x_m|\le2\eta_T\), so the nonzero indices are at most
\(T^{nb'}\) for large \(T\).

By the preceding norm bounds
and Cauchy--Schwarz, the Gram matrix satisfies
\eqref{ax28tri:hyp} with \(J=2\) for sufficiently small
\(\beta\). The sums of \(x_p^2/p\) for \(p\le T^{nb'}\)
are bounded, so the diagonal sum is bounded. The terms with
index \(p^2\) alone have diagonal sum
\(O_{g,H,t}(\sum_p x_p^4/p^2)=O_{g,H,t}(\ell^{-4})\).
By \eqref{ax28tri:rough} their squared norm tends to zero in
the normalized mean. Remove these terms by the triangle
inequality.

\proofstep{The angular factors}
Separate the remaining indices
according to the finitely many intervals containing \(x_m\).
Remove
intervals of width \(2\zeta\) about the endpoints.
The remaining parts are mutually orthogonal in the space
of kernels for large \(T\), since
\(|u-v-x_m|\le2\eta_T\). On each nonempty part of an
interval \(I_0\) choose \(b'_{I_0}\) strictly between its
right endpoint and \(\sup I_0\). Apply \eqref{ax28tri:sharp}
with this bound and the factor \(D_{I_0}\).

By \eqref{ax28tri:rough} the removed parts contribute
\(O(\zeta)+o(1)\) in normalized mean square for fixed
remaining parameters. Indeed the two diagonal measures for
\(x_p\) and \(x_p+x_{p'}\) have bounded limiting densities by
the prime number theorem. More precisely,
\(\sum_{p\le T^{nb'}}(x_p^2/p)\delta_{x_p}\)
converges weakly to \(x\,dx\) on \([0,b']\).

Replacing \(u_m\) in \eqref{ax28tri:sharp} by one
introduces an error \(o(1)\) by the diagonal norm bounds
and \(\sum_p x_p^2/p^2=O(\ell^{-2})\).
Take the height limit at fixed \(\zeta,a,H\). Restoring
the removed intervals changes the resulting bound by at most
\(O(\sqrt\zeta)\), by the triangle inequality.
Then let \(\zeta\downarrow0\).

For each division one may choose a sufficiently small Fourier
cutoff exponent before taking the height limit. Indeed for
two fixed exponents the rank-one integral gives
\[
 \|B_z^{(\beta_1)}-B_z^{(\beta_2)}\|_1
 \le M\|H_T^{(\beta_1)}-H_T^{(\beta_2)}\|_{L^1}
       =O_A(T^{-A})
\]
for every \(A>0\), uniformly in \(z\). The prime coefficients
have polynomial growth, so this suffices also for the products.
For the zeros use the strip estimate in the proof of
Theorem~\ref{ax28x:result}.

\proofstep{The two diagonal contributions}
At a prime with displacement \(y=x_p\) the kernel, apart
from its scalar Hecke coefficient and the factor
\(-x_p/\sqrt p\), is
\[
 \tfrac t2(B_0B_y+B_yB_0)-zB_y .
\]
By the approximation before \eqref{ax28ct:double}, it equals
\[
 \sqrt{g(u)g(v)}
 \left(\tfrac t2(g(v)+g(v+y))(p_T*p_T)(u-v-y)
                         -z p_T(u-v-y)\right)
\]
up to \(O_{g,H,t}(1)\) in Hilbert--Schmidt norm.
Writing \(u=v+y+s\), replace \(g(v+y+s)\) in the squared
norm by \(g(v+y)\) by the translation estimate above.
The error after division by \(N_*\) tends to zero uniformly
in \(y\). By Plancherel the two Fourier multipliers are
\(H_T^2\) and \(H_T\) on the scale \(M\).
At fixed height cutoff \(H\) the diagonal sum is therefore
bounded in the limit by
\[
 \frac12\int_{0<v<u<b}\int_{\mathbb R}
 \left(\tfrac t2 h_g(u,v)H(\xi)^2-zH(\xi)\right)^2
               d\xi\,d\mu_D(u,v).
\]
Here we used \(\alpha_a\le1\). The shift integrals are continuous
before insertion of \(D\) by the translation estimate, and
the finitely many breakpoints have measure zero.
Exhaustion of the height cutoff gives the integral in
\eqref{ax28ct:gram}.

For two distinct primes we add the kernels before
squaring. The approximation before \eqref{ax28ct:double}
gives, uniformly in \(z,z'\ge0\),
\begin{align*}
 \frac{\|B_zB_{z'}+B_{z'}B_z\|_2^2}{N_*}
 &=\frac{\int H_T^4}{2}
 \int_{\mathbb R}g(v)g(v+z+z')\\
 &\quad\cdot(g(v+z)+g(v+z'))^2\,dv+o(1).
\end{align*}
The diagonal sum for distinct products is one half of
the sum over ordered pairs, since each kernel already
includes both orders. The product measure \(z z'\,dz\,dz'\)
and the substitutions \(x=v+z'\), \(u=x+z\) give the bound
\(t^2 V_D^\circ(\int H_T^4)/2+o(1)\) with \(D\) evaluated
at \(z+z'\). A prime is never a product of two primes,
so there is no mixed term on the diagonal. This proves
\eqref{ax28ct:gram} on exhausting the height cutoff.
In particular the two mean squares are bounded separately,
and Cauchy--Schwarz bounds the mixed inner product.

\proofstep{The central operator}
For \(l=1\) use \(\operatorname{tr}G=M\int H_T\), and for
\(l=2\) use \eqref{ax28ct:single}. In
\(\operatorname{tr}G^3=\operatorname{tr}(G^2 G^*)\)
apply the approximation before \eqref{ax28ct:double}
with \(z=z'=0\). The error is \(O_{g,H}(\sqrt M)\).
Replace \(g(u)\) by \(g(v)\) in the resulting integral
by the same translation estimate and use
\[
 \int_{\mathbb R}(p_T*p_T)(t)\overline{p_T(t)}\,dt
 =M\int H_T^3.
\]
Thus \(\operatorname{tr}G^3/N_*=(\int H_T^3)\int_I g^3/2+o(1)\).
For \(l=4\) use
\(\operatorname{tr}G^4=\|G^2\|_2^2\) and
\eqref{ax28ct:double} at \(z=z'=0\).
This proves \eqref{ax28ct:central}, since the mass
\(\mathbb E_h m_a(F)\) tends to one in the chosen limits.
\end{proof}

\subsection{Completion of the square}\label{ax28ct:finish}
In this subsection, we prove Proposition~\ref{ax28sc:main}.
To estimate the term \(k\lambda_0\) in Lemma~\ref{ax28ct:matrix},
we use projections of rank \(k\) with
\(\lim_{\epsilon\downarrow0}\lim_{T\to\infty}k/N_*=b\). We then apply \eqref{ax28ct:gram} to \(W-\omega B\)
and to \(B\).

\begin{lemma}[Finite-rank approximation]\label{ns:finite}
Let \(b<1\) and \(g\) be as in Section~\ref{ax28ct:prime}.
For fixed \(\epsilon>0\), let \(Q\) project orthogonally onto
the span of
\[
 \sqrt{g(u)}\exp\left(\frac{2\pi\mathrm i k u}{b+\epsilon}\right),
 \qquad k\in\mathbb Z,\quad |k|\le (1+\epsilon)M(b+\epsilon).
\]
Then \(\operatorname{rank}Q=(1+\epsilon)(b+\epsilon)N_*+O(1)\)
and, uniformly in \(F\),
\begin{equation}\label{ax28sc:rapid}
 \|B-QBQ\|_1+\|G-QGQ\|_1=O_A(T^{-A})\qquad(A>0).
\end{equation}
\end{lemma}
\begin{proof}
Since \(\int_I g=1\), the set \(\{g>0\}\) has positive measure.
A trigonometric polynomial vanishing almost everywhere on this
set is identically zero. Thus the displayed functions are linearly
independent, giving the rank formula.

In the rank-one integral for \(B_z\), replacing \(H_T\)
by \(H\) gives trace norm error at most
\(M\|H_T-H\|_{L^1(\mathbb R)}\).
For \(|\xi|\le M\) multiply \(\exp(2\pi\mathrm i u\xi)\)
by a smooth cutoff equal to one on \(I\) and supported in
the interior of an interval of length \(b+\epsilon\).
Each omitted Fourier coefficient is
\(O_{A,\epsilon}((1+|k|)^{-A})\) by integration by parts.

After multiplication by \(\sqrt g\) the error in \(L^2(I)\)
is smaller than any power of \(T^{-1}\).
In trace norm the rank-one operator has error at most twice
the vector error under compression. The sum of the absolute
prime coefficients in \(B\) is polynomially bounded by the
local parameter estimate used in Proposition~\ref{ax28u:pair}.
This proves \eqref{ax28sc:rapid}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ax28sc:main}]
First take \(b<1\) and \(g\) as in Section~\ref{ax28ct:prime}.
Let \(Q\) be the projection of Lemma~\ref{ns:finite}, and
write \(k=\operatorname{rank}Q\). Take
\(s=N_0(T,F)\), \(r=\lfloor (N(T,F)-s)/2\rfloor\),
and let \(S\) be the contribution to \(A\) of the simple
critical zeros. By Lemma~\ref{ax28u:inertia}, \(QAQ,QSQ\)
on the range of \(Q\) satisfy the conditions of
Lemma~\ref{ax28ct:matrix}. Apply that lemma to \(QXQ\).
By \eqref{ax28ct:comparison},
\[
 \|Q(X-A)Q\|_1\le\sqrt k\,\|X-A\|_2,\qquad
 \big\langle\|Q(X-A)Q\|_1\big\rangle=0 .
\]
Bound the same trace \(\operatorname{tr}\Phi(QXQ)\)
from above by Lemma~\ref{ax28ns:comm}, with \(QZQ\) in
place of \(Z\). In the polynomial traces on the two sides
we can then remove \(Q\) with an error \(O_l(T^{-l})\)
for every \(l>0\). Indeed \eqref{ax28sc:rapid} also holds
for \(X,Z,U\). Expand each difference of products, using
the trace norm on the difference of two factors and the
polynomial bounds for the other factors.

\proofstep{The trace identities}
In view of \eqref{ax28ct:zero} and \eqref{ax28fc:W},
\begin{align*}
 \operatorname{tr}X^2&=\operatorname{tr}G^2+2\|B\|_2^2,
 &\operatorname{tr}Z^2&=2\|B\|_2^2,\\
 \operatorname{tr}X^3&=\operatorname{tr}G^3+3\operatorname{tr}(XZ^2),
 &\operatorname{tr}(XZ^2)&=2\Rea\operatorname{tr}(WB^*),\\
 \|U^2\|_2^2&=\|W\|_2^2+\tfrac1{16}\operatorname{tr}G^4,
 &\operatorname{tr}U^4&=\tfrac1{16}\operatorname{tr}G^4 .
\end{align*}
For the second line take the real part of
\(\operatorname{tr}(X+\mathrm iZ)^3=\operatorname{tr}G^3\),
then expand \(XZ^2\) and use cyclicity of the trace.
For the last line use \(U^2=W+G^2/4\) and
\(\operatorname{tr}(WG^2)=0\), by the same support
argument as in \eqref{ax28ct:zero}.

Put \(\omega=(3\nu+L)/K\). Combining
\eqref{ax28fc:low} and \eqref{ax28ns:trace} gives
\begin{align*}
 &(\alpha+4)\operatorname{tr}X+k\lambda_0-d_2r
             -(4-j+d_1)s+\operatorname{tr}f(G)\\
 &\qquad\le K\|W-\omega B\|_2^2+
        (2-\tau-K\omega^2)\|B\|_2^2+
        28\|Q(X-A)Q\|_1+o(1).
\end{align*}
Both coefficients of the squared norms are nonnegative by
\eqref{ax28fc:par}. By Lemma~\ref{ax28ct:joint} the limiting
mean of the right side is at most
\[
 K V_D^\circ+
 \int\left(K(h_g/2-\omega)^2+2-\tau-K\omega^2\right)d\mu_D
 = K V_D^\circ-\int q(h_g)\,d\mu_D .
\]

By \eqref{ax28ct:comparison} and the uniform zero count,
\(\langle\operatorname{tr}X\rangle=1\),
\(\langle s\rangle=s_*\) and \(\langle r\rangle=(1-s_*)/2\).
The factor \(m_a(F)\) in the mean of \(s\) may be removed
in the limit since \(0\le s\le N_*+O(T)\).
Let \(\epsilon\downarrow0\), so that
\(\langle k\rangle\to b\).

Using \eqref{ax28ct:choices} gives \eqref{ax28sc:bound}
with \(s_*\) in place of \(\kappa_n\).
Choose \(0\le h_0\le1\) supported in the regular interior
of the spectral set with
\(\mathcal J(h_0^2)/\mathcal J(\ind_\Omega)\to1\).
By \eqref{ax28u:weyl}, nonnegativity of \(N_0\) and the
uniform count in Proposition~\ref{ax28u:pair}, the same bound
holds for \(\kappa_n\).

\proofstep{Bounded densities}
Approximate a bounded probability density by uniformly bounded
positive smooth densities of integral one, using periodic
convolution and mixing with an arbitrarily small proportion
of the constant density \(1/b\). All integrals in
\eqref{ax28fc:objective} converge by \(L^1\) approximation
and uniform boundedness.

For the reflected argument in
\eqref{ax28sc:data} use \(x\mapsto u+v-x\).
For \(b=1\) use \(\lambda^{-1}g(u/\lambda)\) on
\([0,\lambda]\), \(0<\lambda<1\), and let \(\lambda\uparrow1\).
After the change of variables \(D(\lambda(u-v))\)
converges almost everywhere since \(D\) has finitely many
jumps. This proves the proposition.
\end{proof}

\subsection{The choice of a second Hermitian operator}\label{ax28pe:section}
In this subsection, we improve Proposition~\ref{ax28sc:main}
by keeping \(X\) fixed and varying \(Z\) in
Lemma~\ref{ax28ns:comm}. We give the formula here and prove
it in Sections~\ref{ax28pe:arithmetic} and~\ref{ax28pe:pairing}.
The coefficients for the uniform and degree dependent bounds
are given in Sections~\ref{ax28fd:uniform} and~\ref{sec:computation}.

Keep the hypotheses of Proposition~\ref{ax28sc:main} and take
\(D=1\) on \((0,b_n)\). Choose \(b/2<r_0\le\min(b,b_n)\)
such that \(l_0=2r_0-b\le3/4\). Put
\begin{equation}\label{ax28pe:triangle}
 \mathcal S=\{(v,u):0<v<u<b,\quad
                    \max(u,b-v)+u-v\le r_0\}.
\end{equation}
Equivalently, in the interval \([b-r_0,r_0]\) of length
\(l_0\) we require \(u-v\le\min(v-b+r_0,r_0-u)\).
In particular \(u-v\le l_0/3\).
Take a bounded real symmetric function \(t:I^2\to\mathbb R\), continuous
almost everywhere, equal to one for \(v<u\) outside
\(\mathcal S\). Write
\begin{align*}
 A(x)&=\int_I |x-y|g(y)\,dy,&
 A_t(x)&=\int_I |x-y|t(x,y)^2g(y)\,dy,\\
 D_0(x)&=\int_I(x-y)g(y)\,dy,&
 D_t(x)&=\int_I(x-y)t(x,y)g(y)\,dy .
\end{align*}
Use \(R\) from \eqref{ax28ns:pair}, without the positive part.
Write \(\mu_1,\mathcal A_1\) for \(\mu_D,\mathcal A_D\) with \(D\equiv1\).
For \(0<v<v+s<v+z<v+s+z<b\) write
\[
 a=t(v,v+s),\quad c=t(v+z,v+s+z),\quad
 d=t(v,v+z),\quad e=t(v+s,v+s+z)
\]
and put
\begin{align*}
 F(a,c,d,e)={}&2(4P-K/4)(a-c)(d-e)\\
 &+4(2P-K/4)(ac+de-2)+8P(1-acde).
\end{align*}
Define
\begin{align}
 \mathcal L_2(t)&=\int_{v<u}(1-t(u,v)^2)
                R(g(u),g(v))\,d\mu_1(u,v),\notag\\
 \mathcal L_3(t)&=\frac K4\int_I g^2\big(A(A-A_t)+D_t^2-D_0^2\big)
                     -2P\int_I g^2(A-A_t)^2,\notag\\
 \mathcal L_4(t)&=\int_{\substack{0<s<z\\0<v<b-s-z}}
       sz\,g(v)g(v+s)g(v+z)g(v+s+z) F(a,c,d,e)\,dv\,ds\,dz .
 \label{ax28pe:terms}
\end{align}

\begin{proposition}\label{ax28pe:bound}
With the above notation, put
\(\mathcal L(t)=-\mathcal L_2(t)+\mathcal L_3(t)+\mathcal L_4(t)\).
Then
\begin{equation}\label{ax28pe:result}
 \sigma\kappa_n\ge
 2+\alpha+(b-\tfrac12)\lambda_0+\tfrac12\lambda_2+
                         \mathcal A_D(g)+\mathcal L(t).
\end{equation}
\end{proposition}

For \(t=1\) all three integrals vanish. In the proof,
\(\mathcal L_j\) comes from a cyclic product with \(j\)
different vertices after matching the primes.

\subsection{Means of the squares and of the cyclic products}\label{ax28pe:arithmetic}
In this subsection, we estimate separately the terms arising
from the two sides of Lemma~\ref{ax28ns:comm}. First take
\(b<1,\ r_0<b_n,\ l_0<3/4\), and assume that \(g\) is
positive and Lipschitz.

Let \(t\) be constant on each
rectangle of a fixed finite interval partition of \(I\) in
both variables, with \(t=1\) on the diagonal squares. A
rectangle on which \(t\ne1\) lies in
\(\mathcal S\) or its reflection across the diagonal, up to
boundaries. Use \(B,G,X\) of \eqref{ax28ct:X}. For a symmetric
function \(f\), denote by \(B[f]\) the operator with kernel
\(f(u,v)B(u,v)\). Define
\begin{align}
 Z_t&=-\mathrm i(B[t]-B[t]^*),\notag\\
 U_t&=(X+\mathrm i Z_t)/2
   =G/2+B[(1+t)/2]+B[(1-t)/2]^* .
 \label{ax28pe:operator}
\end{align}
Thus a negative translation in \(U_t\) has length at most
\(l_0/3\) and satisfies the two endpoint restrictions in
\(\mathcal S\).

Each operator in \eqref{ax28pe:operator} is trace class.
Indeed it is a finite linear combination of interval
restrictions of \(G,B,B^*\). Use the direct sum of the
projections in Section~\ref{ax28ct:finish} on the intervals
of the partition, using the length of the corresponding
interval in place of \(b\).

Its rank for \(k_0\)
intervals is \((1+\epsilon)(b+k_0\epsilon)N_*+O(1)\).
The rapid trace norm estimate \eqref{ax28sc:rapid} applies to
every block by restricting the two vectors separately in the
rank-one integral. In particular the projection can be removed
in polynomial traces after the finite dimensional comparison.
Here \(G\) is the full central operator.

For \(\omega=(3\nu+L)/K\), subtract
\(\nu\operatorname{tr}X^3-\operatorname{tr}X^2\) from the
upper side in \eqref{ax28ns:trace}. The result is
\begin{align}
 \mathcal R(U_t)={}&K\|U_t^2-\omega U_t\|_2^2+
        (2-\tau-K\omega^2)\|U_t\|_2^2\notag\\
 &+\Rea\operatorname{tr}\big((16P-K)U_t^4+
                  2(L-\nu)U_t^3+(2+\tau)U_t^2\big).
 \label{ax28pe:squares}
\end{align}
Indeed
\(8\Rea\operatorname{tr}(U_t^2U_t^*)=
\operatorname{tr}(X^3+XZ_t^2)\) by cyclicity. Expanding the
two squares and the real parts gives the identity. Both
squared norms have nonnegative coefficients.

In an operator with superscript \(\circ\) replace the variables
\(\lambda_F(p)\) by independent standard circular complex
Gaussian variables \(\zeta_p\), with
\(\mathbf E|\zeta_p|^2=1,\ \mathbf E\zeta_p^2=0\), and replace
their conjugates accordingly. This notation will only be used
in the proof of the diagonal formula. We use the iterated
limits of Section~\ref{ax28ct:prime}.

For a Hilbert--Schmidt operator \(V\) with kernel \(V(u,v)\),
let \(\|V\|_{2,J}^2\) denote the squared norm on the set
\(|u-v|\in J\). Fix \(\max(r_0,1/2)<c_0<b_n\).

\begin{lemma}\label{ax28pe:mean}
For \(V_t=U_t\) and \(V_t=U_t^2-\omega U_t\) we have
\begin{align*}
 \big\langle\|V_t\|_{2,[0,c_0]}^2\big\rangle
 &\le\lim\mathbf E\|V_t^\circ\|_{2,[0,c_0]}^2/N_* ,\\
 \big\langle\operatorname{tr} U_t^j\big\rangle
 &=\lim\mathbf E\operatorname{tr}(U_t^\circ)^j/N_*
                                      \quad(2\le j\le4).
\end{align*}
On \(|u-v|>c_0\) one has \(V_t(u,v)=V_1(u,v)\). Consequently
\begin{equation}\label{ax28pe:comparison}
 \langle\mathcal R(U_t)\rangle\le -\mathcal A_D(g)
 +\lim\frac{\mathbf E(\mathcal R(U_t^\circ)-\mathcal R(U_1^\circ))}{N_*}.
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Closed paths}
In a trace of \(U_t^j\), \(2\le j\le4\), let \(m,m'\)
be the products of the primes on the positive and negative
translations, respectively. Write \(x_m=(\log m)/\ell\).
On a closed path
\[
 |x_m-x_{m'}|\le4\eta_T,\qquad
 \max(x_m,x_{m'})\le 2l_0/3+O(\eta_T).
\]
Indeed each negative step has length at most \(l_0/3\).
If there are three such steps and one positive step, read
the three backwards as \(y_0<y_1<y_2<y_3\). Put
\(s_i=y_i-y_{i-1}\). By \eqref{ax28pe:triangle},
\[
 s_1\le y_0-b+r_0,\qquad s_3\le r_0-y_3,\qquad
 2(y_3-y_0)\le l_0+s_2\le 4l_0/3 .
\]
The displacements \(x_p\) differ from the lengths of the shifts
by \(O(\eta_T)\). A path with only one sign and at least one
prime cannot close since \(x_p>4\eta_T\) for large \(T\).

Choose \(2l_0/3<\theta<1/2\). After division
by \(N_*\) the coefficients \(z_{mm'}\) of
\(\lambda_F(H_m)\overline{\lambda_F(H_{m'})}\) are supported
on \(m,m'\le T^{n\theta}\), with
\(\Omega_0(m),\Omega_0(m')\le4\), and satisfy
\begin{equation}\label{ax28pe:coeff}
 |z_{mm'}|\ll \frac{c(m)c(m')}{\sqrt{mm'}},
 \qquad c(m)=\prod_{p\mid m} x_p^{v_p(m)},\quad c(1)=1,
 \qquad |\log(m/m')|\le\delta=T^{-1+\epsilon_1}
\end{equation}
on their support. Take \(\epsilon_1>0\) small and the Fourier
cutoff exponent \(\beta\) smaller still. For the coefficient
bound, each translation without its scalar coefficient has
bounded operator norm and Hilbert--Schmidt norm \(O(\sqrt{N_*})\)
by Section~\ref{ax28ct:prime}. The same holds for every interval
restriction. Use two Hilbert--Schmidt norms in the trace and
operator norms otherwise. There are boundedly many orders
and splittings.

Apply \eqref{ax28y:bess} with the scalar support kernel to
\(\sum_{m\ne m'} z_{mm'}H_m H_{m'}^*\).
In the square, two pairs \((m,m'),(l,l')\) give the indices
\(ml',m'l\). They are at most \(T^{2n\theta}\), with at
most eight prime factors, boundedly many splittings and the
logarithmic restriction \(2\delta\).

Proposition~\ref{ax28y:prod}
gives \(o(1)\) for its error since \(2\theta<1\), using
the bound \(T^{2n\theta}\) for the cardinality of \(\mathcal D(\mathcal I)\).
For equal product indices the two reduced ratios coincide.
Writing this ratio as \(p/q\ne1\) in lowest terms, we have
\(p,q\gg1/\delta,\ p\asymp q\). The absolute contribution of
the identity is at most
\[
 C(\log T)^2\sum_{p\ll T^{n\theta}}
            \sum_{\substack{q\ne p\\ |p-q|\ll\delta p}}\frac1{pq}
 \ll \delta(\log T)^3 .
\]
The logarithms allow for the two common divisors, and the
identity coefficients are bounded by \eqref{eq:hecke-norm}.
This proves convergence to zero in the second mean for the
off-diagonal terms.

On the diagonal, terms with nonsquarefree \(m\) have total
absolute coefficient \(o(1)\), by
\[
 \sum_{p\le T^{n\theta}}x_p^2/p=O(1),\qquad
 \sum_p x_p^4/p^2=O(\ell^{-4}).
\]
Their contribution tends to zero in the first mean by
\eqref{ax28tri:rough} with the absolute diagonal coefficients.
On squarefree indices \(m>1\), center \(H_m H_m^*\) at
\(u_m=\prod_{p\mid m}(1+p^{-1}+\cdots+p^{1-n})\).
Apply \eqref{ax28y:bess} to the centered sum and
Proposition~\ref{ax28y:prod} to the linear terms and the
square, now with products \(ml\le T^{2n\theta}\).
In the square the identity coefficient for \((m,l)=1\)
is \(u_m u_l\), so these terms cancel in centering.

The pairs with a common prime have total absolute weight
\(O(\sum_p x_p^4/p^2)=o(1)\) and bounded identity coefficients.
Also \(\sum_m|z_{mm}|(u_m-1)\ll\sum_p x_p^2/p^2=o(1)\).
Thus only the scalar diagonal remains in the first mean.
The index one gives its scalar coefficient exactly.
This is also the Gaussian expectation up to \(o(1)\), since
the Gaussian moments for repeated primes are bounded at these
orders. The mass \(\mathbb E_h m_a(F)\) tends to one in the
prescribed limits.

\proofstep{The two squared norms}
Each kernel in a squared norm uses zero, one or two prime
translations. Group its terms according to the positive and
negative products \((a,d)\), allowing the index \((1,1)\).
For two positive translations by the same prime discard the
corresponding sum of kernels by \eqref{ax28tri:rough}, since
its displacement is at most \(b+2\eta_T\) and the normalized
diagonal sum is \(O(\sum_p x_p^4/p^2)\).

Take the adjoint
to treat two negative translations by the same prime. The
same omissions have vanishing Gaussian mean square. We restore
these sums by the triangle inequality after obtaining bounded
mean squares for the remaining kernels.

A product with a changed factor has at least one exterior
endpoint in \([b-r_0,r_0]\), since it has at most two
factors. Its endpoints are at distance at most \(r_0\).
Thus \(V_t=V_1\) on \(|u-v|>c_0\). On this part use
Lemma~\ref{ax28ct:joint} with the original factor \(D\).
Indeed one can insert \(c_0\) among the division points
in that proof. A strip of width \(\xi\) at the cut contributes
\(O(\xi)+o(1)\) to the normalized mean square of the
unchanged terms by \eqref{ax28tri:rough}. The central
terms vanish near that cut.

Consider \(h=|u-v|\le c_0\), with integration variable \(v\) and first coordinate
\(u\). If \(u\ge v\) and a term has both signs, let \(s\)
be the length of its negative step. According as this step
is first or last, \eqref{ax28pe:triangle} gives
\[
 b-v+2s\le r_0\qquad\text{or}\qquad u+2s\le r_0 .
\]
Thus \(h+2s\le r_0\). If \(u<v\) and the term has both
signs, take \(s\) to be the length of the positive step.
Then \(h+s\le l_0/3\), so \(h+2s\le2l_0/3\).
Take \(s=0\) for all other terms. In all cases
\[
 s\le l_0/3,\qquad h+2s\le c_0,\qquad
 x_a=h+s+O(\eta_T),\qquad x_d=s+O(\eta_T)
\]
with \(a,d\) interchanged when \(u<v\). For the terms
with only central factors we use \(h\le2\eta_T\).

Split into the regions \(u\ge v\) and \(u<v\).
In each use the positive Gram matrix
of the kernels divided by \(N_*\), with scalar coefficients
included, and apply \eqref{ax28y:bess} with \(\psi=1\)
before regrouping. By \eqref{ax28ct:single} and
\eqref{ax28ct:double}, or by the bounds for restricted
products preceding \eqref{ax28pe:coeff}, its entries are
\(O((ada'd')^{-1/2})\). The product indices are
\[
 m=ad',\qquad m'=a'd,\qquad
 |x_m-x_{m'}|\le4\eta_T,\qquad
 \max(x_m,x_{m'})\le c_0+O(\eta_T).
\]
For the last inequality use \(h+s+s'\le c_0\) for two terms
at the same endpoints. There are boundedly many splittings
of these indices, each with at most three prime factors.
The interchange for \(u<v\) just interchanges the product
indices in the following estimates.

For squarefree product indices the nonintegral matrices give
\(o(1)\) by the proof of \eqref{ax28tri:sharp}, since
\(c_0<b_n\). For repetitions we retain the geometric mean
in \eqref{eq:hecke-coefficient}.
Write \(Q\le r<2Q,\ r'\asymp Q,\ m=cr',\ m'=cr\),
\(x=\log Q/\log T\). For squarefree indices the coefficient
at each matrix is \(O_\rho(T^\rho Q^{-n})\) after the sum
over \(c\), for arbitrary \(\rho>0\).

If both terms use
both signs, a repetition makes one index the square of a
prime with displacement at most \(l_0/3+O(\eta_T)\).
Thus \(x\le 2nl_0/3+o(1)<n/2\). Both groups have at most two
generators, giving the additional factor \(O(Q)\) in the
coefficient bound. The scalar exponent is \(2x-n\).
For a mixed signature of smaller dimension \(j\) the exponent
in \eqref{ax28u:exp}, including this factor, is
\(x-j(n-j)\) for \(x\le j\) and at most \(2x-n\) otherwise.
These are strictly negative.

In the remaining case of a repetition one term has both
signs and the other has one or two steps of the same sign.
One product index is prime. In the other a prime \(q\) is
squared, with \(x_q=s+O(\eta_T)\) for the shorter step of the
term with both signs. In particular
\[
 x_q\le l_0/3+O(\eta_T),\qquad x+n x_q\le nc_0+o(1)
\]
by \(h+2s\le c_0\). One group is cyclic and the other has
automorphism group of size at most its order times \(q^2\).
Indeed the only possibly noncyclic primary component has
order \(q^2\). Compared to the squarefree estimate the
additional factor is therefore at most
\(T^{\min(nl_0/3,nc_0-x)+o(1)}\).
For a scalar signature the exponent is at most \(n(c_0-1)\).
For a mixed signature the three ranges of \eqref{ax28u:exp}
give upper bounds
\[
 nl_0/3-(n-1),\qquad n(c_0-1),\qquad n^2(c_0-b_n),
\]
respectively. In the last range use
\((n-1)x+nc_0-n^2 b_n\le n^2(c_0-b_n)+o(1)\).
All the bounds are strictly negative. We can therefore
choose the omitted exponents \(O_n(\epsilon_1+\rho)\)
sufficiently small, then sum over the dyadic intervals.

\proofstep{Integral matrices including the terms of ratio one}
Integral matrices require \(m=m'\), or \(a/d=a'/d'\).
Except for ratio one, all these ratios are reduced and the
two indices \((a,d)\), \((a',d')\) coincide. Ratio one
includes the central term and \((p,p)\) for every prime.
We keep all their mutual inner products. Their total
absolute weight is
\[
 O\left(\left(1+\sum_{p\le T^{n b'}}x_p^2/p\right)^2\right)=O(1),
\]
where \(b'>b\) is the original prime cutoff. Indeed the
kernel at \((p,p)\) after division by \(\sqrt{N_*}\) has
norm \(O(x_p^2/p)\). All the other diagonal weights have
bounded sum by the same prime estimate. For \(m=m'\)
squarefree the identity coefficient is \(u_m\), which can
be replaced by one with error \(O(\sum_p x_p^2/p^2)\) times
a bounded factor. The repeated identity indices arise
only from pairing \((p,p)\) with itself, and contribute
\(O(\sum_p x_p^4/p^2)\). The other integral matrices are
negligible by the proof of \eqref{ax28tri:sharp}.

The resulting sum is the Gaussian squared norm in expectation
up to \(o(1)\). Indeed the equality of the product indices is
exactly the matching of prime multiplicities, and the factorial
for a repeated prime occurs only in the negligible terms just
estimated. This argument retains the full squared norm of the
sum of the central kernel and the expected kernels at \((p,p)\).
Division by the spectral mass and removal of the spectral
enlargement as in \eqref{ax28tri:sharp} give the factor
\(\alpha_a\le1\) multiplying a nonnegative bounded expectation.

\proofstep{Assembly of the bound}
At \(t=1\) the central terms in \(\mathcal R(U_1)\)
contribute \(-\int_I f(g)\) in the limit. For the remaining
terms the arithmetic upper bound of Lemma~\ref{ax28ct:joint}
is \(K V_D^\circ-\int q(h_g)\,d\mu_D\), as in the proof
of Proposition~\ref{ax28sc:main}. On \(|u-v|\le c_0\)
this upper bound for the two norms uses exactly the Gaussian
pairings, since \(D=1\) there.

On the complementary set the
norms are unchanged. We may therefore add the differences of
the full Gaussian expectations to the bound for \(t=1\).
The coefficients of the squared norms are nonnegative,
and the three cyclic products have been evaluated with
equality. This gives \eqref{ax28pe:comparison}.
\end{proof}

\subsection{Evaluation of the paired translations}\label{ax28pe:pairing}
In this subsection, we finish the proof of
Proposition~\ref{ax28pe:bound}. We evaluate the difference
on the right of \eqref{ax28pe:comparison} by matching
the prime translations in pairs.

\begin{proof}[Proof of Proposition~\ref{ax28pe:bound}]
Apply Lemma~\ref{ax28ct:matrix} and Lemma~\ref{ax28ns:comm}
with the compression above. The comparison to the operator
\(A\) associated with the zeros is still \eqref{ax28ct:comparison}
since \(X\) is unchanged. Use \eqref{ax28pe:squares} and
Lemma~\ref{ax28pe:mean}. As in Section~\ref{ax28ct:finish},
the normalized rank tends to \(b\), and the normalized means
of \(s,r\) tend to \(s_*,(1-s_*)/2\), respectively. Hence
\[
 \sigma s_*\ge 2+\alpha+(b-\tfrac12)\lambda_0+\tfrac12\lambda_2
     +\mathcal A_D(g)
     -\lim\frac{\mathbf E(\mathcal R(U_t^\circ)-\mathcal R(U_1^\circ))}{N_*}.
\]
For this calculation use the equivalent expression
\eqref{ax28ns:reduced}. The terms in the negative of the
upper side which depend on \(Z=Z_t\) are
\begin{align}
 &\frac P2\|[X,Z]\|_2^2+
  (3P/2-K/8)\|XZ+ZX\|_2^2+
   L\operatorname{tr}(XZ^2)+\frac{\tau}{2}\operatorname{tr}Z^2
                       -P\operatorname{tr}Z^4 .
 \label{ax28pe:reduced}
\end{align}
We evaluate only the Gaussian expressions here. We suppress
the superscript \(\circ\). In a trace of length \(j=2,3,4\)
the Gaussian expectation pairs translations of equal prime
and opposite sign, by independence and the circular Gaussian
moment formula. For four factors the case of just one prime
has negligible weight by \(\sum_p x_p^4/p^2=o(1)\).

For fixed paired displacements, set each translated variable
equal to its value at the exact shifts. The normalized cyclic
kernel integral then has the factor
\(\tfrac12\int H_T^j\), up to an error \(o(1)\) uniform in
the shifts. To see this, keep the starting coordinate and
use the errors in the first \(j-1\) displacements as the
other variables. The final error is minus their sum.

At
fixed errors the integrated change in the product of the
densities and rectangle indicators is bounded by a constant
times the sum of absolute errors, by translation in \(L^1\).
The integral of this bound against the absolute kernels is
\(O(1)\) before division by \(N_*\), by Schwartz scaling.
The remaining convolution at zero is \(M\int H_T^j\).
The prime measures with weights \(x_p^2/p\) tend to \(x\,dx\)
as in Lemma~\ref{ax28ct:joint}. The finitely many boundaries
give null sets. Finally \(\tfrac12\int H_T^j\) tends to one
on exhaustion of the height cutoff.

The terms with two translations in \eqref{ax28pe:reduced}
therefore give
\(\int_{v<u} t(u,v)^2 R(g(u),g(v))\,d\mu_1(u,v)\).
Indeed the commutator with \(G\) gives the difference of the
two densities and the sum of the products gives their sum.
The two directions contribute equally in the squared norms.
The change is \(-\mathcal L_2(t)\). All terms with three
translations have expectation zero.

Write \(Y=B+B^*\). The remaining part of
\eqref{ax28pe:reduced} is
\[
 (4P-K/4)\operatorname{tr}(Y^2 Z^2)+
 (2P-K/4)\operatorname{tr}(YZYZ)-P\operatorname{tr}Z^4 .
\]
On an edge \((x,y)\) of a cyclic product the factor for
\(Z\) in place of \(Y\) is
\(-\mathrm i\,\operatorname{sgn}(x-y)t(x,y)\).
For the two pairings with adjacent edges matched, the cyclic
lists of vertices are \(x,y,x,z\) and \(z,x,y,x\).
Put \(a_1=\operatorname{sgn}(x-y)t(x,y)\),
\(a_2=\operatorname{sgn}(x-z)t(x,z)\). Summing the factors
for these two lists in the three traces gives respectively
\[
 a_2^2+a_1a_2,\qquad -2a_1a_2,\qquad 2a_1^2a_2^2 .
\]
The common measure is
\(g(x)^2g(y)g(z)|x-y||x-z|\,dx\,dy\,dz\). Integrating in
\(y,z\) gives
\[
 \int_I g^2\big((4P-K/4)AA_t+(K/4)D_t^2-2P A_t^2\big).
\]
Subtracting its value at \(t=1\) gives \(\mathcal L_3(t)\).

In the third pairing opposite edges are matched. The four
vertices in cyclic order, up to rotation and reversal, are
\(v,v+s,v+s+z,v+z\) with \(0<s<z\). There are eight such
orders and the Jacobian from the initial position and the
two absolute displacements is one. In the indicated order
the four signed values are \(-a,-e,c,d\). Averaging over
the eight orders gives
\[
 (a-c)(d-e)/4,\qquad (ac+de)/2,\qquad acde
\]
in the three traces. Subtracting the values at \(t=1\) and
multiplying by eight proves the formula for \(\mathcal L_4(t)\).
This gives \eqref{ax28pe:result} by the same exhaustion as in
Section~\ref{ax28ct:finish}.

For a general \(t\) in the proposition use successively
finer equal subdivisions. Set the value equal to one on
rectangles meeting the boundary of \(\mathcal S\) or
its reflection, and sample in the interior of each remaining
rectangle, respecting symmetry. These functions converge
almost everywhere, and every evaluation at a pair of vertices
in the integrals above uses a linear map of rank two.
Bounded convergence applies to all terms.

The same holds
for approximating a bounded density \(g\) by uniformly bounded
positive smooth densities as in Section~\ref{ax28ct:finish}.
To remove the strict inequalities on the support, replace
\((b,r_0)\) by \((\lambda b,\lambda r_0)\), \(0<\lambda<1\),
and use \(\lambda^{-1}g(u/\lambda)\) and
\(t(u/\lambda,v/\lambda)\). This multiplies \(l_0\) by
\(\lambda\). The change of variables back to the original
interval preserves \eqref{ax28pe:triangle}. Letting
\(\lambda\uparrow1\) proves the proposition.
\end{proof}

\subsection{A rational test for the uniform bound}\label{ax28fd:uniform}
In this subsection, we choose a quadratic density and a quadratic
coefficient in Proposition~\ref{ax28pe:bound}. The verification
of the scalar inequalities will also be used in
Section~\ref{sec:computation}.

\begin{proposition}\label{ax28ce:base}
There is a choice satisfying the hypotheses of
Proposition~\ref{ax28pe:bound} at \(b=3/4\) for which the resulting
lower bound \(\kappa_*\) for \(\kappa_n\) satisfies
\[
          0.42181675<\kappa_*<0.42181676 .
\]
\end{proposition}
\begin{proof}
Take \(r_0=b=3/4\) and
\[
 g(u)=\frac{1-r(u-b/2)^2}{b(1-r b^2/12)},\qquad r=29/50 .
\]
For \((v,u)\in\mathcal S\) use
\begin{equation}\label{ax28pe:t}
 t(v,u)=\frac{-13-53z+49w^2+103z^2}{100},
 \qquad z=3(u-v)/b,\quad w=(u+v)/b-1 .
\end{equation}
Extend by symmetry and put \(t=1\) elsewhere. Take
\begin{align*}
 10^{11}(\nu,\alpha,\lambda_0,\lambda_1,\lambda_2)
    &=(17464392371,-173253869900,-2491657586,\\
    &\hspace{14pt}156964552680,225460890912),\\
 10^{11}(\Delta,K,P,L,\tau)
    &=(125947890649,14846127898,1176607651,\\
    &\hspace{14pt}798729379,-743244169).
\end{align*}
They satisfy \eqref{ax28fc:par}. We check \eqref{ax28ns:pair}
by Lemma~\ref{ax28ns:roots}.

\proofstep{Verification by subdivision}
For a polynomial \(P_0\) of degree at most \(m\) on an interval
\(w=u+vx\), \(0\le x\le1\), write \(P_0(u+vx)=\sum c_i x^i\).
Its coefficients in the Bernstein basis \cite{Farouki} of degree
\(m\) are
\begin{equation}\label{ax28fd:bern}
 b_j=\sum_{i\le j} c_i\binom ji\big/\binom mi,\qquad
 0\le j\le m .
\end{equation}
On a ray \(w=u\pm y,\ y\ge0\), take \(c_i\) from
\(P_0(u\pm y)\), and use \(b_j=c_j/\binom mj\), corresponding
to \(y=x/(1-x)\) and multiplication by \((1-x)^m\).

For the implication \(q_1,\ldots,q_k>0\Rightarrow p\ge0\)
use the polynomials \(p,-q_1,\ldots,-q_k\), each in its own
degree. If all coefficients of any one of them are
nonnegative, the implication holds on the interval.
Otherwise bisect and repeat on the two halves. The coefficients
for the left and right halves are the first and last entries,
respectively, in the successive lists obtained by replacing
adjacent entries by their averages. Take the last entries
in reverse order. These formulas follow from the binomial
theorem.

Take \(u=0\) on both half-lines. For the first two conditions
of Lemma~\ref{ax28ns:roots} the maximum numbers of successive
bisections are
\[
 \begin{array}{c|rrrr}
 i&0&1&2&-\\ \hline
 G_{ii}&4&8&6&0\\
 F_{ii}&3&14&5&0\\
 \text{second condition}&3&3&20&\text{--}
 \end{array}
\]
For the third condition the corresponding numbers for
\((i,l)=(1,0),(2,0),(2,1)\) are \(7,7,15\).

\proofstep{Evaluation of the integrals}
For \(\mathcal A_1\) integrate the polynomials in
\eqref{ax28sc:data} and \eqref{ax28fc:objective} successively
in \(x,v,u\). For \(\mathcal L_2,\mathcal L_3\) write
\(x=u/b,\ y=v/b\). In the lower triangle the coefficient
changes for \(\max(x/2,2x-1)<y<x\). For \(y>x\) use
\((x,y)\mapsto(1-x,1-y)\). Integrate in \(y\) first,
then in \(x\) with division points \(1/3,2/3\).

For \(\mathcal L_4\) use units of \(b\) for \(v,s,z\)
and put \(v'=1-v-s-z\). Expand \(F\) in the four variables
\(a-1,e-1,c-1,d-1\). For each factor present in a monomial
we impose on \((v,v')\) the corresponding lower bounds
\[
 \begin{array}{c|cccc}
       &a-1&e-1&c-1&d-1\\ \hline
 v     &s&z-s&0&z\\
 v'    &0&z&s&z-s
 \end{array}
\]
from \eqref{ax28pe:triangle}. Denote the two maxima by
\(L_0,R_0\). They are linear in \(X,Y\) on each of the
two regions
\[
 (s,z)=(X,2X+Y),\qquad (s,z)=(X+Y,2X+Y),\qquad X,Y\ge0 .
\]
Both substitutions have absolute Jacobian one. With
\(v=L_0+Z,\ s+z+L_0+R_0=A_0X+B_0Y\), integrate each monomial
by
\[
 \int_{\substack{X,Y,Z\ge0\\A_0X+B_0Y+Z\le1}}
 X^iY^jZ^k\,dX\,dY\,dZ
 =\frac{i!j!k!}{A_0^{i+1}B_0^{j+1}(i+j+k+3)!}.
\]
This follows by three successive integrations.
We obtain
\begin{align*}
 12.27&<10^6\mathcal L_2(t)<12.28,\qquad
 93.38<10^6\mathcal L_3(t)<93.39,\\
 290.61&<10^6\mathcal L_4(t)<290.62 .
\end{align*}
With all quantities evaluated before rounding,
\[
 421816.75<
 \frac{10^6}{\sigma}\big(2+\alpha+\lambda_0/4+\lambda_2/2+
                       \mathcal A_1(g)+\mathcal L(t)\big)
 <421816.76 .
\]
The assertion follows from Proposition~\ref{ax28pe:bound}.
\end{proof}

\section{The functional equation and the angular coefficients}\label{ax28dg:section}
\sectionopening{In this section, we reduce the contribution of
the prime shifts of length greater than \(b_n\) in
Theorem~\ref{ax28x:result} and of products of primes in
Theorem~\ref{ax28tri:main} and Proposition~\ref{ax28pe:bound}.
We apply the functional equation to one factor of a divisor sum.
The two indices then have opposite signs in the height integral.
We interchange the second factors in the geometric trace
before applying the estimate for positive shifts.}

We keep \(n\) fixed and use the natural weights of
\eqref{eq:natural}. The spectral weight \(h\) has regular support.
Write \(\mathcal E(Y)=\mathbb E_h(m_a(F)Y_F)\),
\(\alpha_a=V_X^{-1}\int_Xa\), \(s_t=1/2+\mathrm i t\),
\(\ell=n\log T\) and \(x_m=(\log m)/\ell\). We use
\([Y]_w=T^{-1}\int w(t/T)Y(t)\,dt\), with \(w\) smooth,
nonnegative and compactly supported, of integral one. Define
\[
 \mathcal C(D,f)=
 \begin{cases}
 D & Df\le1,\\
 \big(\sqrt f+\sqrt{(D-1)(1-f)}\big)^2 & Df>1
 \end{cases}
 \qquad(D\ge1,\ 0\le f\le1).
\]
Take any of the angular coefficients \(D(x)\) in
Theorem~\ref{ax28x:result}, using \(D=1\) below \(b_n\).
Values at finitely many endpoints do not matter.

\begin{proposition}\label{ax28dg:prime}
In Theorem~\ref{ax28x:result} we may replace \(D\) by
\begin{equation}\label{ax28dg:primefactor}
 D_*(x)=
 \begin{cases}
 1 & 0<x<b_n,\\[2pt]
 \mathcal C\big(D(x),(x+b_n-1)/(2x)\big)& b_n<x<1 .
 \end{cases}
\end{equation}
In particular the two new lower bounds are
\(2-\mathcal E_{D_*}(g)\) and \(1/\mathcal E_{D_*}(g)\)
with the same admissible densities. For \(n\ge3\), on every open
interval of the partition above \(b_n\),
\begin{equation}\label{ax28dg:strict}
 D_*(x)\le\frac{7+2\sqrt6}{12}\,D(x)<D(x),
 \qquad
 D_*(x)\le \tfrac23 D(x)+O(\sqrt{D(x)}).
\end{equation}
\end{proposition}

The coefficient \(D_*\) applies to the height averages in
the explicit formula. For the two squares in
\eqref{ax28pe:squares} and the trace of the triangular inverse
we obtain different coefficients in Propositions~\ref{ax28dg:joint}
and~\ref{ax28dg:inverse}. The Gram matrix estimates for
arbitrary coefficients in Section~\ref{ax28tri:products}
remain unchanged.

\subsection{The diagonal of a mollified Dirichlet polynomial}\label{ax28dg:coeffs}
In this subsection, we give a coefficient estimate for use
both here and in Section~\ref{ax28ls:section}. The estimate
for the diagonal requires only a bound on the total length.
The convergence in the first mean in Proposition~\ref{ax28ls:mom}
will require a separate estimate for the variance.

Let \(\mu_F(d)\) be the Dirichlet coefficients of \(1/L(s,F)\).
For \(P,W\in C_c^\infty(\mathbb R)\) define
\begin{equation}\label{ax28ls:polys}
 M_P(t)=\sum_d\frac{\mu_F(d)}{d^{s_t}}P(x_d),\qquad
 D_W(t)=\sum_m\frac{\lambda_F(m)}{m^{s_t}}W(x_m),\qquad
 X_{P,W}=M_P D_W .
\end{equation}
Only restrictions of \(P,W\) to \([0,\infty)\) matter. Suppose
these restrictions are supported in \([0,b_P]\), \([0,b_W]\),
respectively.

Let \(k=1\) or \(2\) and \(b=k(b_P+b_W)<1\).
Write
\[
 X_{P,W}(t)^k=\sum_{m\le e^{b\ell}}\lambda_F(U_m)m^{-s_t}
\]
using the convolution of the corresponding Hecke operators.
Write \(U_m=b_mH_m\) on squarefree indices, including
\(H_1=1\), and put
\[
 \mathfrak D_k(P,W)=\sum_{m\ {\rm squarefree}}\frac{|b_m|^2}{m}.
\]

\begin{lemma}\label{ax28dg:diag}
For \(k=1,2\), the diagonal \(\mathfrak D_k(P,W)\)
has a limit depending only on \(P,W\). In particular
\begin{equation}\label{ax28dg:one}
 \lim_{T\to\infty}\mathfrak D_1(P,W)=
 |P(0)W(0)|^2+
 \int_0^\infty\!\!\int_0^\infty
     |P'(u)W(v)-P(u)W'(v)|^2\,du\,dv .
\end{equation}
For \(P=P_0(\,\cdot\,/\theta)\), \(0<\theta\le1\), the
limiting value of \(\mathfrak D_2(P,W)\) is
\(O_{P_0,W}(\theta^{-4})\). We also have the following
estimates for all the coefficients and any subset
\(\mathcal A\) of the indices.
\begin{equation}\label{ax28ls:remove}
 \begin{aligned}
 &\sum_m\frac{\mathcal N(U_m)^2}{m}\ll1 ,\\
 &\lim_{\xi\downarrow0}\limsup_{T\to\infty}
 \sum_{\substack{m:\ p\mid m\ {\rm for\ some}\ p<T^\xi\\
                  \text{or }p^2\mid m\ {\rm for\ some}\ p}}
       \frac{\mathcal N(U_m)^2}{m}=0 .
 \end{aligned}
\end{equation}
\begin{equation}\label{ax28ls:rough}
 \mathcal E\left(\left[
 \left|\sum_{m\in\mathcal A}\lambda_F(U_m)m^{-s_t}\right|^2
 \right]_w\right)
 \ll \sum_{m\in\mathcal A}\frac{\mathcal N(U_m)^2}{m}+o(1).
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Hecke coefficients}
By \eqref{eq:reciprocal-hecke}, the factors for
\(\mu_F(p^i)\) and \(\lambda_F(p^j)\) are \((-1)^i E_{p,i}\)
and \(V_{p,j}\), respectively, with \(E_{p,i}=0\) for \(i>n\).
Thus \(U_m\) is supported on integral matrices of determinant \(m\).
The norm bounds of Lemma~\ref{lem:power-operator} and
\eqref{eq:hecke-norm}, with the divisor bound, give
\(\mathcal N(U_m)\ll_\rho T^\rho\) for every \(\rho>0\).
Indeed the local majorants for each exponent \(j\ge1\) are
\(O_n((1+j)^{C_n})\) even after summing over its splittings,
and the functions \(P,W\) are bounded.

In the first bound of \eqref{ax28ls:remove} the constant is controlled by a fixed finite
number of smooth seminorms of \(P,W\) on fixed compact supports.
This control will also be used for a variable Fourier parameter.

Define \(\widetilde P(z)=\int_{\mathbb R} P(u)e^{zu}\,du\),
and similarly \(\widetilde W\). Invert with factors
\(e^{-zu}\,dz/(2\pi i)\), integrating vertically upwards
on \(\Rea z=1\). Use variables \(z_i,s_i\) for the \(i\)-th
copy of \(P,W\), \(1\le i\le k\). Before integration the
coefficient for \(p^j\) in this copy equals
\[
 B_{i,p^j}=\sum_{r=0}^j(-1)^r E_{p,r}V_{p,j-r}
                  e^{-(r z_i+(j-r)s_i)x_p}.
\]
For \(j>0\) we can subtract \(e^{-js_i x_p}\) from each
exponential by \eqref{eq:reciprocal-hecke}. Put
\(\Delta=1+\sum_i(|z_i|+|s_i|)\). The mean value bound on the
segment between the exponents, and the bound by the sum of
the two moduli, give
\[
 \mathcal N(B_{i,p^j})\ll_n
 (1+j)^{C_n}e^{-jx_p}\min(1,\Delta x_p).
\]
This estimate holds also on any lines with real parts at least
one. It holds with a change of constant and exponent for the
coefficient \(B_{p^j}\) in the product of all \(k\) copies,
since at least one exponent in every splitting is positive.
The coefficients before integration are multiplicative over
distinct primes. With \(B_1=1\) it follows that
\begin{equation}\label{ax28ls:eulerbound}
 \sum_{m\ge1}\frac{\mathcal N(B_m)^2}{m}
 \le\prod_p\left(1+C_n\frac{e^{-2x_p}\min(1,\Delta x_p)^2}{p}\right)
 \ll (2+\Delta)^{C'_n}.
\end{equation}
Indeed \(\sum_{p\le y}(\log p)^2/p\ll(\log y)^2\)
handles \(x_p\le1/\Delta\), and Mertens' estimate bounds the
sum of \(1/p\) on \(1/\Delta<x_p\le1\) by \(O(1+\log\Delta)\),
also if \(e^{\ell/\Delta}<2\). The ranges \(j<x_p\le j+1\)
for \(j\ge1\) have a summable exponential weight.
For terms with a prime \(p<T^\xi\), the product bound can be
multiplied by \(O_n(\Delta^2\xi^2)\) by summing the local factors
of positive degree for these primes.

For repetitions at larger
primes one can multiply it by
\(O_n(\sum_{p\ge T^\xi}p^{-2})\).
Minkowski's inequality for the weighted square sum, followed by
integration against the rapidly decreasing transforms, proves
\eqref{ax28ls:remove}. The corresponding seminorm control follows by
a fixed number of integrations by parts in these transforms.

\proofstep{A preliminary estimate over the family}
In fact apply \eqref{ax28y:bess} before integration in \(t\).
In the resulting trace the coefficients are
\((mm')^{-1/2}[\exp(-it\log(m/m'))]_w\), rapidly decreasing
in \(T|\log(m/m')|\) apart from the displayed size factor.
Outside \(|\log(m/m')|\le T^{-1+\epsilon}\) the contribution
is smaller than every power of \(T^{-1}\). Indeed in
\eqref{eq:unfolded-trace} the denominator of each rational
matrix divides \(m'\), its determinant is \(m/m'\), and its
determinant-one normalization lies in a fixed compact set.

There are only polynomially many such matrices. Their coefficients
are polynomially bounded by \eqref{eq:hecke-coefficient}, since
the orders \(r,r'\) of \(C_\gamma,C_{\gamma^{-1}}\) are at most
\(e^{b\ell}\) and these groups have at most \(n\) generators. On the spectral side the same polynomial
bound follows from the parameter bounds in
Proposition~\ref{ax28u:pair}.
Use Proposition~\ref{ax28y:prod} on the remaining trace,
with at most \(T^{nb}\) divisors, choosing \(\epsilon,\rho\)
small since \(b<1\).

The normalization \(Z_h\asymp T^d\)
and the bound on the identity coefficient prove
\eqref{ax28ls:rough}. In particular, with \(k=1\) and
\(W(v)=W_0(v)e^{-iyv}\) for fixed \(W_0\), the left side
is \(O((1+|y|)^C)\) uniformly for \(T\) large. Indeed the
divisor bound and the trace errors use only the suprema of
the weights, and \eqref{ax28ls:eulerbound} uses finitely many
derivatives.

On a squarefree index \(m\), write \(U_m=b_m H_m\), where
\(H_m\) is the product of the prime operators. Before integration
the scalar coefficient is
\begin{equation}\label{ax28ls:scalar}
 \prod_{p\mid m}\sum_{i=1}^k(e^{-s_i x_p}-e^{-z_i x_p}).
\end{equation}
The same bounds as \eqref{ax28ls:remove} hold for the scalar
coefficients by this product.

\proofstep{The limiting diagonal}
Use variables \(w_j,t_j\) for the transforms of
\(\overline P,\overline W\) in the conjugate factor.
The sum defining \(\mathfrak D_k(P,W)\) is an integral against all
\(4k\) transforms. By \eqref{ax28ls:scalar} the remaining
factor in this integral is
\[
 \prod_p\left(1+\frac1p
 \sum_{i=1}^k(e^{-s_i x_p}-e^{-z_i x_p})
 \sum_{j=1}^k(e^{-t_j x_p}-e^{-w_j x_p})\right).
\]
This product is absolutely summable on expansion, with a
polynomial bound in the contour variables by Cauchy--Schwarz
and \eqref{ax28ls:eulerbound}. This justifies the interchange
even though we sum over all squarefree integers after inversion.
For fixed variables it tends to
\begin{equation}\label{ax28ls:limprod}
 \prod_{i,j=1}^k
 \frac{(s_i+w_j)(z_i+t_j)}{(s_i+t_j)(z_i+w_j)} .
\end{equation}
Indeed divide by the product over \(i,j\) of
\[
 \frac{\zeta(1+(s_i+t_j)/\ell)\zeta(1+(z_i+w_j)/\ell)}
      {\zeta(1+(s_i+w_j)/\ell)\zeta(1+(z_i+t_j)/\ell)} .
\]
The local quotients are \(1+O_k(p^{-2})\) since the linear
terms agree, and each tends to one. The pole of \(\zeta\)
gives \eqref{ax28ls:limprod}. Dominated convergence applies by
the polynomial bound and rapid decay of all transforms.

For \(k=1\) write the ratio as
\[
 1+\frac{(z_1-s_1)(w_1-t_1)}{(s_1+t_1)(z_1+w_1)} .
\]
Represent the two reciprocals by integrals of
\(e^{-(s_1+t_1)v}\), \(e^{-(z_1+w_1)u}\) on the positive
half-line. Inversion gives \eqref{ax28dg:one}.
For \(k=2\), \(P=P_\theta\), take the \(z_i,w_j\) lines
at \(1/\theta\) from the start. Put \(z_i=Z_i/\theta\),
\(w_j=Y_j/\theta\), so their transforms with the integration
measures become those for \(P_0,\overline P_0\) on the line
of real part one.

Each ratio in \eqref{ax28ls:limprod} is
bounded by \(C\theta^{-1}(1+|s_i|+|t_j|+|Z_i|+|Y_j|)^2\)
by the positive real parts of the denominators.
The four ratios prove the asserted bound, with no dependence
on \(n\) in the limiting estimate.
\end{proof}

\subsection{The two signs in the height integral}\label{ax28dg:signs}
In this subsection, we extend Lemma~\ref{ax28dg:diag} to
coefficients in two variables and estimate both signs of the
height in the second factor.

Use \(M_P,D_W,\mu_F\) as in \eqref{ax28ls:polys}. For a smooth
function \(K\) on the closed positive quadrant, with a smooth
extension of compact support, put
\begin{align*}
 X_K^+(t)&=\sum_{d,m}\mu_F(d)\lambda_F(m)(dm)^{-s_t}K(x_d,x_m),\\
 X_K^-(t)&=\sum_{d,m}\mu_F(d)\overline{\lambda_F(m)}
                         d^{-s_t}m^{-\bar s_t}K(x_d,x_m).
\end{align*}
Define
\[
 \mathcal Q_+(K)=|K(0,0)|^2+
             \iint_{u,v\ge0}|K_u-K_v|^2\,du\,dv,\qquad
 \mathcal Q_-(K)=\iint_{u,v\ge0}|K_u+K_v|^2\,du\,dv .
\]
Fix an angular choice of coefficient \(D_0\) admissible up to \(b_0\le1\),
meaning \eqref{ax28x:vectors} with \(\sup I=b_0\). This includes
\(D_0=1,\ b_0=b_n\).

\begin{lemma}\label{ax28dg:twosigns}
For \(X_K^+\) assume \(u+v<b_0\) throughout the support on the
quadrant. For \(X_K^-\) assume that this support is in
\([0,U]\times[0,V]\) with \(U+V<b_0\). Then
\begin{equation}\label{ax28dg:mom}
 \limsup_T\mathcal E\big([|X_K^\pm|^2]_w\big)
 \le\alpha_a D_0\mathcal Q_\pm(K).
\end{equation}
For the plus sign the same upper bound applies to a linear
combination with a sum on squarefree integers \(m>1\) having at
most \(J\) prime factors, for any fixed \(J\), of length exponent
strictly less than \(b_0\), with the right side
given by the corresponding squarefree diagonal.

Here the added
coefficients before \(m^{-s_t}\lambda_F(m)\) are bounded, their
squared sum with weight \(1/m\) is bounded, and the part of that
sum with a prime divisor below \(T^\xi\) tends to zero as
\(\xi\downarrow0\) after the height limit.
The added coefficients are independent of \(F,t\).
More precisely, if \(Y\) denotes the new sum, with combined
coefficients \(b_m\) before \(\lambda_F(m)m^{-s_t}\) at
squarefree \(m\), the conclusion is
\begin{equation}\label{ax28dg:direct}
 \limsup_{T\to\infty}\left\{
 \mathcal E([|Y|^2]_w)-
 \alpha_aD_0\sum_{m\ {\rm squarefree}}\frac{|b_m|^2}{m}\right\}\le0 .
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{A positive geometric trace}
Use the periodized kernel of \eqref{ax28x:ktr} and write
\(\mathcal B_\eta\) for \eqref{eq:trace-functional} with its
kernel, summing the vector coordinates. Fix the angular smoothing
and the spectral enlargement in Proposition~\ref{ax28x:prime}.
For a Hecke operator \(H\), possibly depending on \(t\), the
proof of \eqref{ax28y:bess} gives
\[
 \mathcal E(|\lambda_F(H)|^2)
 \le (T^d/Z_h)\mathcal B_\eta(HH^*).
\]
The functional on the right is positive on squares, by the
squared kernel integral. In particular it has Cauchy--Schwarz,
also after averaging with \(w\).

We record why the contributions omitted in passing to squarefree
indices are small in this geometric norm. With a fixed angular
symbol, the diagonal of its kernel is bounded by \(O(T^d)\)
and its spatial support is compact about the diagonal. For the
part with nonsquarefree indices we will use instead a finite
decomposition in the angular variable. Take a real smooth partition
of unity \(\sum_j\psi_j(k)=1\) on \(K_0\) with each support contained
in a sufficiently small translate of a neighborhood of the identity.

Multiply \(L_T^\eta\) by \(\psi_j(k)\) before periodizing. By
Cauchy--Schwarz, \(\mathcal B_\eta(HH^*)\) is at most the number
of pieces times the sum of the corresponding positive traces.
For each piece the two orthogonal parts belong to the same small
set. Thus \(|\operatorname{tr}x|>n-1\) on their joint spatial
support, exactly as in Lemma~\ref{lem:kernel-trace}, shrinking
\(\omega\) if necessary.

Multiplication by the smooth angular
cutoff leaves the proof of Lemma~\ref{ax28x:stationary} unchanged.
Hence each piece satisfies \eqref{eq:scalar-support} and the bound
at the identity. The proof of Proposition~\ref{ax28y:prod} applies
to each of these traces, since it uses only those bounds and the
unfolding. No spherical multiplier bound for the pieces is needed.

Consequently \eqref{ax28ls:rough} holds also with the geometric
norm on the left for all integral indices of length exponent
strictly below one and coefficients of subpower Hecke norm.
Here and below the exponent is taken in units of \(\ell\).
For \(K=P(u)W(v)\) the proof of \eqref{ax28ls:remove} applies
without change. For general \(K\), use its double transform on
lines of real part one.

The local factors before integration are
exactly those of the same proof, with the two variables of the
transform. Its rapid decay proves the same estimates by
Minkowski. The restriction on the length of the total index
holds after inversion. Thus both the small primes and the
repeated prime divisors have negligible geometric norm in the
successive limits. The extra terms in the statement satisfy the
same conclusion by their hypotheses and
\(\mathcal N(H_m)\le n^J\) there.

\proofstep{The direct diagonal}
On the retained squarefree indices, including one, the coefficient
of \(H_m\) in the direct sum before \(m^{-s_t}\) is
\[
 b_m(K)=\sum_{d\mid m}\mu(d)K(x_d,x_{m/d})
\]
with \(\mu\) the ordinary M\"obius function. Include any additional
coefficients of the statement in \(b_m\). For fixed \(\xi>0\)
the number of factors is bounded, \(b_m\ll_\xi1\), and
\(u_m=1+o(1)\) uniformly. The geometric calculation in
Lemma~\ref{ax28tri:gram}, after Fourier truncation of the height
integral as in the proof of \eqref{ax28ls:rough}, gives the diagonal
\(\sum_m|b_m|^2/m\) times
\[
 c_{\eta,f,a}=\left(\int_X a\right)
      J(f)D_0\frac{l_\eta'}{|M_0|l_\eta^2}
\]
up to \(o(1)\) for the geometric norm squared before multiplication
by \(T^d/Z_h\). Indeed the nonidentity terms of the unfolded trace
were estimated in absolute value there. The index one meets only
itself up to rapid decay. This is an equality for that trace and
can be polarized. Let \(\xi\downarrow0\) using the preceding
estimates and their scalar versions.

In the absence of extra terms,
\eqref{ax28ls:limprod} for one factor on each side gives
\(\sum_m |b_m(K)|^2/m\to\mathcal Q_+(K)\), with the sum over
squarefree \(m\). Indeed the ratio is
\(1+(z-s)(w-t)/((s+t)(z+w))\), and the double inversion gives
the two derivatives as in \eqref{ax28dg:one}.

\proofstep{The opposite signs}
First write \(K=\sum_i P_i(u)W_i(v)\), a finite sum with the
indicated rectangular support. In the Hecke algebra let \(A_i\)
have eigenvalue \(M_{P_i}(t)\) and \(B_i\) have eigenvalue
\(D_{\overline{W_i}}(t)\), using \eqref{ax28norm:dual}.
Then the operator for \(X_K^-\) is \(H=\sum_i A_iB_i^*\).
Commutativity gives the identity
\[
 HH^*=\sum_{i,j}(A_iB_j)(A_jB_i)^* .
\]
Each product on the right has the allowed length. Apply the
polarized direct trace formula to this identity. After division
by \(c_{\eta,f,a}\) when it is positive, the resulting limit is
\[
 |K(0,0)|^2+\iint_{u,v\ge0}
   \big(|K_u|^2+|K_v|^2-2\Rea(K_{uv}\overline K)\big)\,du\,dv
       =\mathcal Q_-(K).
\]
For the equality use
\(\partial_u\partial_v|K|^2=
 2\Rea(K_{uv}\overline K+K_u\overline{K_v})\);
its integral cancels the boundary term.

General smooth \(K\) follow by Fourier expansion on a larger
rectangle, multiplying the two variables by fixed compact cutoffs
equal to one on the support, keeping \(U+V<b_0\) after enlargement.
For precision, the separated terms with unit Fourier coefficient
have spectral norms bounded by a fixed polynomial in the two
frequencies uniformly for large \(T\). For one term the absolute
value in the minus case equals \(|M_P D_{\bar W}|\).

Use \eqref{ax28ls:rough} and the finite seminorm bound of
\eqref{ax28ls:remove}, whose proof handles modulations of both
factors. Thus the rapidly decreasing coefficients permit
truncation in the spectral norm, and the derivatives converge
uniformly. For each finite truncation use Bessel's inequality,
then let the angular smoothing and spectral enlargement tend to
zero as in Proposition~\ref{ax28x:prime}. The normalized
constant tends to \(\alpha_aD_0\), proving the lemma.
\end{proof}

\subsection{Reflection of the second factor}\label{ax28dg:reflect}
In this subsection, we use the functional equation to bring
the total length below the threshold \(b_n\) of
Lemma~\ref{ax28dg:twosigns}. Write
\(\Lambda(s,F)=G_F(s)L(s,F)\) and
\(\Lambda(s,F)=\varepsilon_F\overline{\Lambda(1-\bar s,F)}\).
Choose a square root of \(\varepsilon_F\) and define
\[
 e^{\mathrm i\phi_F(t)}=\varepsilon_F^{-1/2}
                   G_F(s_t)/|G_F(s_t)|.
\]
The factors are finite and nonzero for our regular spectral
parameters.

\begin{lemma}\label{ax28dg:reflection}
Let \(I_0=(c,c')\), \(b_n\le c<c'\le1\), and fix
\(0<\alpha<(c+b_n-1)/2\). Suppose
\[
 K(u,v)=\sum_i P_i(u)\Phi_i(u+v),
 \qquad P_i\in C_c^\infty(\mathbb R),\quad
 P_i|_{(\alpha,\infty)}=0,\quad
 \Phi_i\in C_c^\infty(I_0),
\]
with a fixed finite sum. Then
\begin{equation}\label{ax28dg:short}
 \limsup_T\mathcal E\big([|X_K^+|^2]_w\big)
 \le\alpha_a\mathcal Q_+(K)
 =\alpha_a\int_{I_0}\int_0^\alpha
          \left|\sum_iP_i'(u)\Phi_i(x)\right|^2du\,dx .
\end{equation}
\end{lemma}

\begin{proof}
Put \(K^\vee(u,v)=\sum_iP_i(u)\Phi_i(1+u-v)\).
Its support on the quadrant has \(u\le\alpha\) and
\(v\le1+\alpha-c\), so the sum of the side lengths is
strictly less than \(b_n\). Since \(x<1\) on \(I_0\) and
\(\alpha<c\), changing variables gives
\(\mathcal Q_-(K^\vee)=\mathcal Q_+(K)\), with the common
integral as in \eqref{ax28dg:short}.

\proofstep{The exact transform}
First suppose \(|t+t_{j,F}|\ge\delta T\)
for all \(j\), with \(\delta>0\) fixed. We show that
under this restriction
\begin{equation}\label{ax28dg:fe}
 X_K^+=e^{-2i\phi_F(t)}X^-_{K^\vee}+o(1)
\end{equation}
in the joint \(L^2\) norm for \(\mathcal E,w\), with
\(\phi_F\) as above.
By linearity take one summand \(P,\Phi\). For fixed \(d\),
put \(u=x_d\). The sum over \(m\) without \(P(u)\) equals
\[
 \frac1{2\pi i}\int_{(B\ell)}
       \widetilde\Phi(z)e^{-uz} L(s_t+z/\ell,F)\,dz,
 \qquad \widetilde\Phi(z)=\int\Phi(x)e^{zx}\,dx ,
\]
for any fixed \(B>2\). Shift to \((-B\ell)\).
The standard \(L\)-function is entire and polynomially bounded
on fixed vertical strips for each \(F\), by the functional
equation and Stirling on the left, absolute convergence on the
right, and Phragm\'en--Lindel\"of using finite order. Thus the
shift follows by rapid decrease of the transform. Put
\[
 R(z)=\frac{\overline{G_F(s_t-\bar z/\ell)}}{G_F(s_t+z/\ell)} .
\]
The functional equation replaces \(L\) in the integral by
\(\varepsilon_F R(z)\sum_m\overline{\lambda_F(m)}
m^{-\bar s_t}e^{x_mz}\). Here
\(\varepsilon_FR(0)=e^{-2i\phi_F(t)}\).

Choose \(\eta>0\) with \(1+2\alpha-c+2\eta<b_n\).
Insert a real smooth compact cutoff \(\rho(v)\) equal to one on
\([0,1+\alpha-c+\eta]\) and zero above \(1+\alpha-c+2\eta\)
at \(v=x_m\). The error, including the \(d\)-sum, is rapidly
small on the support of \(w(t/T)\). In fact for
\(z=-B\ell+iy\), Stirling gives
\[
 |R(z)|\ll_B(T+|y|/\ell)^{nB},\qquad
 |\widetilde\Phi(z)|\ll_{B,j}e^{-B\ell c}(1+|y|/\ell)^{-j}.
\]
For the first bound the imaginary parts of corresponding gamma
arguments agree in absolute value, and the numerator has positive
real arguments when the imaginary parts vanish. For the second
bound integrate by parts. Using
\((|\mu_F(m)|+|\lambda_F(m)|)/\sqrt m\le2d_n(m)\)
by the parameter bounds of Proposition~\ref{ax28u:pair}, the
error is
\[
 \ll_B \ell e^{B\ell(1+\alpha-c)}
 \sum_{d\le e^{\alpha\ell}}d_n(d)
 \sum_{m\ge e^{(1+\alpha-c+\eta)\ell}}d_n(m)m^{-B}
 \ll_B \ell e^{\ell(O(1)-B\eta)} .
\]
Here \(d_n\) is the \(n\)-fold divisor function and the constant
in \(O(1)\) is independent of \(B\). Choose \(B\) sufficiently
large.

\proofstep{The gamma quotient}
Move the finite sum to \(z=-1+iy\). There are no poles of
the quotient in the shift. On the restricted set,
\[
 |R(z)/R(0)-e^{-z}|\ll_\delta
                   \ell^{-1}(1+|y|)^{n+1}.
\]
For \(|y|\le\ell\), Stirling applied to the \(n\) real gamma factors
gives logarithmic derivative \(-1+O_\delta(1/\ell)\) in \(z\)
along the segment from zero. For \(|y|>\ell\) the quotient
is \(O((T+|y|/\ell)^{n/\ell})\) by the same matched gamma
arguments. With \(R(z)/R(0)\) replaced by \(e^{-z}\) the
inversion gives precisely \(\Phi(1+u-v)\), and the cutoff
\(\rho\) is one on the required support.

For the error, take the absolute value of the gamma difference
before taking the norm. At fixed \(y\) the polynomial in the
integrand has absolute value
\[
 \left|M_{P(u)e^{-zu}}(t)D_{\rho(v)e^{\bar z v}}(t)\right|.
\]
The sum of the support lengths is strictly below one, so
\eqref{ax28ls:rough} and \eqref{ax28ls:remove} bound its
joint norm by a fixed polynomial in \(1+|y|\), uniformly
for large \(T\). By Minkowski's inequality and rapid decay
of \(\widetilde\Phi(-1+iy)\), the error norm is
\(O_\delta(\ell^{-1})+o(1)\). This proves \eqref{ax28dg:fe}.
Apply the minus case of Lemma~\ref{ax28dg:twosigns} to
\(K^\vee\rho\), with \(D_0=1,\ b_0=b_n\). Since \(\rho=1\) on
the support of \(K^\vee\), the resulting quadratic form is
\(\mathcal Q_-(K^\vee)\).

\proofstep{The excluded heights}
At fixed \(\delta\), partition \(h\) into finitely many
nonnegative smooth squares \(h_j\) supported on sets of diameter
at most \(\delta\) in the ordered spectral coordinates, extended
by Weyl symmetry. For instance, multiply its smooth square root
by a smooth partition with sum of squares one. Omit zero weights.
On each piece the excluded \(t/T\) lie within \(2\delta\) of
one of the \(n\) negatives of the coordinates of a fixed
representative.

Majorize \(w\) restricted to these intervals
by a smooth nonnegative weight of integral \(O_{n,w}(\delta)\).
Apply the direct bound of Lemma~\ref{ax28dg:twosigns} to \(K\),
with this weight normalized and \(D_0=|M_0|,\ b_0=1\).
Its limiting bound is independent of the piece. Combining the
pieces with the factors \(Z_{h_j}/Z_h\), of sum one, gives
an excluded contribution \(O_{n,w,K}(\delta)\) in mean square.
Let \(\delta\downarrow0\) after the height limit.
\end{proof}

\subsection{Projection onto the reflected sums}\label{ax28dg:projection}
In this subsection, we prove Proposition~\ref{ax28dg:prime}.
We first give the projection argument in a form that
also applies to products of several primes.

Suppose a family of Dirichlet polynomials on an interval \(I_0\) with
angular coefficient \(D\) has limiting squarefree diagonal \(L>0\).
Suppose further that the projection onto tests in
Lemma~\ref{ax28dg:reflection}, with respect to this diagonal,
has squared norm \(fL\). Equivalently, \(fL\) is the supremum
of the squared limiting diagonal pairings divided by the
limiting test diagonal. Here we assume the extra sums meet
the hypotheses of Lemma~\ref{ax28dg:twosigns} and have support
in a fixed compact subset of \(I_0\). Then the limiting upper
bound on the joint squared norm is
\begin{equation}\label{ax28dg:optimization}
                  \alpha_a L\,\mathcal C(D,f).
\end{equation}
Indeed for a single test with nonzero pairing, denote its
corresponding fraction by \(f_0\) and rescale so its pairing
is \(L\). Its diagonal is \(L/f_0\). Split the sum into
\(z\) times this test and the remainder. Apply
\eqref{ax28dg:short} to the first and the direct bound of
Lemma~\ref{ax28dg:twosigns} to the second. The triangle
inequality bounds the limiting norm by
\[
 \sqrt{\alpha_a L}
 \inf_{z\ge0}\left(\frac z{\sqrt{f_0}}+
                    \sqrt{D(1-2z+z^2/f_0)}\right)
       =\sqrt{\alpha_a L\,\mathcal C(D,f_0)}.
\]
The minimum is attained at zero for \(Df_0\le1\), and otherwise
at \(f_0-\sqrt{f_0(1-f_0)/(D-1)}\). Now let \(f_0\uparrow f\).
The function \(\mathcal C(D,f)\) is nonincreasing and continuous
in \(f\). If all pairings vanish, use the direct bound alone.

\begin{proof}[Proof of Proposition~\ref{ax28dg:prime}]
Take \(I_0=(c,c')\) as in the reflection lemma, within one
angular interval, and \(\Phi\in C_c^\infty(I_0)\).
Consider
\[
 \sum_p x_p\Phi(x_p)\lambda_F(p)p^{-s_t},
 \qquad L=\int_{I_0}x|\Phi(x)|^2\,dx .
\]
The prime number theorem gives the indicated diagonal.
Use the test \(K(u,v)=P(u)(u+v)\Phi(u+v)\), with \(P(0)=1\).
Its prime coefficient is \(x_p\Phi(x_p)\), since \(P\) vanishes
above \(\alpha<c\). Its pairing is \(L\), and its diagonal is
\(\|P'\|_{L^2(0,\alpha)}^2\int_{I_0}x^2|\Phi(x)|^2\,dx\).
Approximate \((1-u/\alpha)_+\) on the positive half-line by
the allowed \(P\), taking \(-P'\) smooth of integral one
compactly supported in \((0,\alpha)\) and tending to \(1/\alpha\)
in \(L^2(0,\alpha)\). Thus \(f\ge\alpha/c'\) when \(L>0\).
Let \(\alpha\uparrow(c+b_n-1)/2\) in
\eqref{ax28dg:optimization}.

To apply this to \eqref{ax28u:explicit}, first weight the
positive prime kernel by \(\Phi(u)\) before squaring. Replace
\(\Phi(u)\Theta_p^+(u)\) by \(\Phi(x_p)\Theta_p^+(u)\).
By \eqref{ax28u:theta} the error has a Gram matrix with diagonal
sum \(o(1)\) and the same support and size conditions, so
Proposition~\ref{ax28x:prime} with mutually orthogonal vectors
makes it negligible. For the cutoff of Section~\ref{ax28u:zeros}
write \(p_T^{\,0}(u)=M\widehat H_T(-Mu)\). Thus
\(\ell\Theta_p^+(u)=p_T^{\,0}(u-x_p)\). For complex \(c_p\)
Plancherel on the whole line gives
\[
 \frac1M\int_{\mathbb R}\left|\sum_p c_p p_T^{\,0}(u-x_p)\right|^2du
 =\frac1T\int_{\mathbb R}|H_T(t/T)|^2
                    \left|\sum_p c_p p^{-\mathrm i t}\right|^2dt ,
\]
using the frequency \(\ell t/(2\pi)\). The rapidly decreasing
error in replacing \(H_T\) by \(H\) is negligible
by the polynomial coefficient bounds. Normalize \(|H|^2\)
by its integral to apply the estimate.

On a finite subdivision use these estimates for smooth squares
in the open subintervals, approximating the desired continuous
nonnegative weight on compact subintervals. Errors in the
weight and the omitted neighborhoods of boundaries are bounded
using the mutually orthogonal vectors as in the proof of
Theorem~\ref{ax28x:result}.

As the mesh tends to zero the
fractions \((c+b_n-1)/(2c')\) converge to
\((x+b_n-1)/(2x)\) away from endpoints. Use the old estimate
below \(b_n\), reflection for negative displacements and
the unchanged estimates for higher powers and the central term.
The same dilation and dominated convergence argument as in
Theorem~\ref{ax28x:result} now gives \eqref{ax28dg:primefactor}.

For \eqref{ax28dg:strict} write \(n=4k+j\),
\(j\in\{-1,0,1,2\}\), \(k\ge1\). Form three sign columns
by stacking \(k\) copies of the array with successive triples
\((+++),(+--),(-+-),(--+)\). For \(j\ge0\) append \(j\)
copies of \((+++)\), and for \(j=-1\) omit one such triple.
With the all-plus column these
give four elements of \(M_0\), every two differing in
\(s=2k\) positions.

This even \(s\) minimizes \(|n-2s|\)
among the even integers \(s\in[0,n]\). Thus on any interval
above \(b_n\) the four vectors in every translate are mutually
orthogonal. The mean of their averages over translations is
the full mean vector, so Jensen's inequality gives \(1\le D/4\).
Now \((x+b_n-1)/(2x)\ge1/3\) and \(D\ge4\). Hence
\[
 \frac{D_*(x)}{D}\le
 \frac{(1+\sqrt{2(D-1)})^2}{3D}
 \le\frac{7+2\sqrt6}{12}.
\]
The middle expression decreases for \(D\ge4\) and equals
\(2/3+O(D^{-1/2})\), as claimed.
\end{proof}

\subsection{The joint mean square}\label{ax28dg:jointsec}
In this subsection, we improve Lemma~\ref{ax28ct:joint}
above \(b_n\) and combine this estimate with the change
of the second operator in Proposition~\ref{ax28pe:bound}.

Use the notation and limiting means of
Section~\ref{ax28ct:prime}. For \(v\ge0,\ x>0,\ v+x\le b\),
and real \(t_0,z_0\), put
\begin{align*}
 A&=z_0-t_0(g(v)+g(v+x))/2,\\
 C(y)&=t_0(g(v+y)+g(v+x-y)),\\
 L_{v,x}&=x A^2+\tfrac12\int_0^x y(x-y)C(y)^2\,dy,\\
 R_{v,x}(u)&=A+t_0\int_u^{x-u}g(v+y)\,dy
                 \qquad(0\le u\le x/2).
\end{align*}
For \(x>b_n,\ L_{v,x}>0\), put
\[
 F_{v,x}=L_{v,x}^{-1}\int_0^{(x+b_n-1)/2}R_{v,x}(u)^2\,du ,
\]
and put \(F_{v,x}=0\) otherwise. Define
\begin{equation}\label{ax28dg:jointvalue}
 \mathcal L_{t_0,z_0}(g)=
 \int_{v\ge0,\ 0<x\le b-v}
 g(v)g(v+x)L_{v,x}\mathcal C(D(x),F_{v,x})\,dx\,dv .
\end{equation}

\begin{proposition}\label{ax28dg:joint}
For \(0<b<1\) and strictly positive Lipschitz \(g\) on
\([0,b]\) we have \(0\le F_{v,x}\le1\) and
\begin{equation}\label{ax28dg:jointbound}
 \big\langle\|t_0 W-z_0 B\|_2^2\big\rangle
        \le\mathcal L_{t_0,z_0}(g).
\end{equation}
Thus in \eqref{ax28sc:bound} we may replace
\eqref{ax28fc:objective} by
\begin{equation}\label{ax28dg:obj}
 \int_I f(g)-K\mathcal L_{1,\omega}(g)
             -(2-\tau-K\omega^2)\mathcal L_{0,1}(g),
 \qquad \omega=(3\nu+L)/K.
\end{equation}
This is at least the original objective. The improvement
is strict for \(b>b_n\) and \(2-\tau-K\omega^2>0\).
The replacement of \(\mathcal A_D(g)\) in
\eqref{ax28sc:bound} and in \eqref{ax28pe:result} is valid
for every \(0<b\le1\) and bounded probability density \(g\).
The term \(\mathcal L(t)\) is unchanged.
\end{proposition}

\begin{proof}
\proofstep{Reduction to a height integral}
Use the same \(b',H,H_T,\eta_T,N_*\) as in
Lemma~\ref{ax28ct:joint}. Remove the terms with equal primes
as there. Extend the first variable of the kernels by zero
to the real line. In each product \(B_yB_{y'}\) replace the
intermediate factor by \(g(v+y')\) as before
\eqref{ax28ct:double}, with \(O_{g,H}(1)\) error in
Hilbert--Schmidt norm. At total displacement \(x\), replace
the output factor \(\sqrt {g(u)}\) by \(\sqrt {g(v+x)}\)
in both the single and double kernels. The squared error
is \(O_{g,H}(1)\) by
\[
 \int_{\mathbb R}
 |\sqrt{g(v+s)}-\sqrt{g(v)}|^2\,dv
 \le\int_{\mathbb R}|g(v+s)-g(v)|\,dv\ll_g |s|
\]
and the uniform Schwartz bounds on the two scaled kernels.
Finally replace \(p_T*p_T\) by \(p_T\). The squared error
is \(O_g(M\|H_T^2-H_T\|_2^2)\) by Plancherel.
All these error kernels at index \(m\) are supported
on \(|u-v-x_m|\le2\eta_T\). Apply \eqref{ax28tri:sharp}
with the mutually orthogonal vectors, \(D=|M_0|\), to
their Gram matrices after division by \(N_*\). The size and
support conditions follow as in Lemma~\ref{ax28ct:joint}.

Since the indices are squarefree with at most two prime
factors, \(u_m\le4\). The limiting upper bound is at most
\(4|M_0|\) times the upper limit of the diagonal sum.
The diagonal sum is \(O_{g,H,t_0,z_0}(1/M)+
O_{g,t_0,z_0}(\|H_T^2-H_T\|_2^2)\) since
\(\sum_{p\le T^{nb'}}x_p^2/p\ll1\). Thus the errors vanish
as we take the height limit, exhaust the spatial weight
and finally exhaust \(H\).

Plancherel in the first variable now gives the integral over
\(v\in I\) of the height mean square with weight \(H_T^2/2\)
of a direct sum over \(m\), with \(x=x_m\le b-v\). Before
\(\lambda_F(m)m^{-s_t}\) its coefficients are
\[
 \sqrt{g(v)g(v+x)}
 \begin{cases}
  x A & m=p,\\
  y(x-y)C(y) & m=pq,\ p<q,\ y=x_p .
 \end{cases}
\]
Indeed \(B\) has a minus sign and \(B^2\) adds the two orders.
We may replace \(H_T^2/2\) by \(H^2/2\) with rapid error and
normalize its integral, which tends to one on exhaustion.
The prime number theorem gives the limiting diagonal density
\(g(v)g(v+x)L_{v,x}\,dx\). The factor \(1/2\) in \(L_{v,x}\)
arises on using ordered pairs. The coefficients with a prime
below \(T^\xi\) have vanishing diagonal in the successive limits
by the same prime measures as in Lemma~\ref{ax28ct:joint}.

\proofstep{Pairings on an interval}
Work first on \(I_0=(c,c')\) above \(b_n\) of constant
angular coefficient, retaining a closed subinterval of its interior
and taking the coefficients zero elsewhere. Put
\(a_v(x)=\sqrt{g(v)g(v+x)}\) on the retained part with
\(x\le b-v\), and zero elsewhere. The diagonal pairing with
the test \(P(u)\Phi(u+v)\) in Lemma~\ref{ax28dg:reflection}
is
\begin{equation}\label{ax28dg:pairing}
 \int_{I_0} a_v(x)\overline{\Phi(x)}
            \int_0^\alpha -\overline{P'(u)}R_{v,x}(u)\,du\,dx ,
\end{equation}
where the integrand is zero off the indicated support.
Indeed the test coefficients after taking out \(\Phi(x)\)
are \(P(0)\) on primes and \(P(0)-P(y)-P(x-y)\) on products.
The latter equals
\(\int_0^\alpha -P'(u)\ind_{\{u<y<x-u\}}\,du\), since
\(\alpha<x/2\). Use the weak limit
\(\sum_{x_p\le b'}(x_p/p)\delta_{x_p}\to dy\) on
\([0,b']\), with the repeated prime diagonal negligible.
The product contribution after interchanging integrals is
\(\tfrac12\int_u^{x-u} C(y)\,dy\), which proves
\eqref{ax28dg:pairing}.

By \eqref{ax28dg:short} the test diagonal is the squared
\(L^2\) norm of \(-P'(u)\Phi(x)\), also for finite sums
of such tensors. These sums are dense on \((0,\alpha)\times I_0\),
since \(-P'\) may be any smooth function compactly supported
in \((0,\alpha)\), by integration backwards and extension to
the left. Hence the projected squared norm and total diagonal
on the retained interval are respectively
\[
 \int_{I_0} a_v(x)^2\int_0^\alpha R_{v,x}(u)^2\,du\,dx ,
 \qquad \int_{I_0} a_v(x)^2 L_{v,x}\,dx .
\]
The former is at most the latter by diagonal Cauchy--Schwarz.
This holds on every smaller retained interval and for all
\(\alpha<(c+b_n-1)/2\). Taking shrinking intervals and
increasing \(\alpha\) gives the claimed pointwise bound on
\(F_{v,x}\) by continuity, also by one-sided limits on
the boundary. Apply \eqref{ax28dg:optimization} with the
ratio of these two integrals. For zero total diagonal use
the direct estimate.

\proofstep{Passage to the integral}
For any fixed finite subdivision the retained closed intervals
may be taken separated by positive gaps. Their squared norms
add up to rapid error by the decay of the Fourier transform
of \(H^2\) and polynomial coefficient bounds. On the gaps
use the direct estimate with coefficient \(|M_0|\), so that the
limiting norm of the omitted part tends to zero as their total
length tends to zero. Below \(b_n\) take the direct bound with
coefficient one.

These arguments hold for each fixed \(v\). A uniform
bound for the full height mean square at all \(v\) follows
from \eqref{ax28ls:rough} applied to the two kinds of terms,
using \(\mathcal N(H_m)\le n^2\) and the uniform diagonal
bound. Thus the integrated upper limit is bounded by the
integral of the upper limits. Let the gaps shrink, then let
the mesh tend to zero, taking
\(\alpha\uparrow(c+b_n-1)/2\) on each interval.

At points
with \(L_{v,x}>0\) in the interior the ratios converge to
\(F_{v,x}\) by continuity. At points of zero density the
coefficient is bounded by \(|M_0|\) for the orthogonal choice, or
by the fixed maximum of the chosen coefficients. Dominated convergence
gives \eqref{ax28dg:jointbound}, using \(\alpha_a\le1\) and
exhausting \(H\).

The two squares in the proof of Proposition~\ref{ax28sc:main}
have nonnegative multipliers \(K\) and \(2-\tau-K\omega^2\).
Applying \eqref{ax28dg:jointbound} gives \eqref{ax28dg:obj}.
Taking the original coefficient \(D(x)\) recovers
\eqref{ax28fc:objective}. Since \(\mathcal C(D,f)\le D\)
the new bound is at least as strong. For \((t_0,z_0)=(0,1)\)
the coefficient in \eqref{ax28dg:jointvalue} is exactly \(D_*(x)\);
strictness follows from \eqref{ax28dg:strict} and positivity of
\(g\).

\proofstep{The short translations and the endpoints}
In the proof of Lemma~\ref{ax28pe:mean} the kernels on
\(|u-v|>c_0\) are unchanged. Only these can contribute to
the new integrals for \(x>b_n\). Use the estimate just proved
on that part, inserting \(c_0\) among the division points.
On the rest use the original diagonal with coefficient one.
This gives the asserted substitution with \(\mathcal L(t)\)
unchanged.

For the approximation and contraction in the proof
of Proposition~\ref{ax28pe:bound}, \(R_{v,x}\) converges
almost everywhere by \(L^1\) approximation and convergence
at both endpoints. For \(L_{v,x}\) use uniform boundedness
and the same argument. On \(0\le U\le L\), the expression
\(L\mathcal C(D,U/L)\) extends continuously by zero at
\(L=0\), since it is bounded by \(DL\). The breakpoints of
\(D\) have measure zero. Dominated convergence proves the
assertion.
\end{proof}

\subsection{An absolute first moment uniform in the degree}\label{ax28dg:firstsec}

In this subsection, Lemma~\ref{ax28dg:reflection} gives a bound independent of the degree
on the entire strict interval \((0,1)\) if we take one
absolute value in the height mean. We state the constant
explicitly to distinguish this estimate from the second moment.

\begin{corollary}\label{ax28dg:absolute}
Fix \(0<b<1\) and \(\Phi\in C_c^\infty((0,b))\). Choose
\[
 \max(0,b-3/4)<u_0<U<1/4,\quad u_0<b,\qquad
 P\in C_c^\infty(\mathbb R),\quad P|_{[0,u_0]}=1,\quad
 P|_{[U,\infty)}=0 .
\]
Put \(K(u,v)=P(u)v\Phi(u+v)\). In every fixed degree \(n\ge2\),
\begin{multline}
 \limsup_T\mathcal E\left(\left[
  \left|\sum_p x_p\Phi(x_p)\lambda_F(p)p^{-s_t}\right|
                         \right]_w\right)
\\
 \le \alpha_a\left(\sqrt{\mathcal Q_+(K)}
        +\frac{b-u_0}{\sqrt2}\|\widehat\Phi\|_1
         \sqrt{\int_0^b (b-u)|P'(u)|^2\,du}\right).
 \label{ax28dg:lone}
\end{multline}
Here \(\widehat\Phi\) uses the convention of
Section~\ref{ax28u:zeros}. Only the height limit is taken,
and the constant after division by \(\alpha_a\) is independent
of \(n,h,a,w\).
\end{corollary}

\begin{proof}
First, for any
\[
 K_1(u,v)=\sum_i P_i(u)\Phi_i(u+v),\qquad
 P_i|_{[U,\infty)}=0,\qquad
 \operatorname{supp}\Phi_i\cap[0,\infty)\subset[0,b_1],
 \quad b_1<1,
\]
with smooth compactly supported factors, the bound
\eqref{ax28dg:mom} holds with coefficient one. For \(b_1<b_n\)
this is the direct bound. Otherwise separate the total variable
at \(b_n\) by smooth cutoffs, deleting a small neighborhood
of \(b_n\) first. The two separated sums are orthogonal in
the height limit by rapid decrease of \(\widehat w\) and the
polynomial coefficient bound.

Apply the direct bound below
\(b_n\) and Lemma~\ref{ax28dg:reflection} above it, since
\(U<1/4\le (2b_n-1)/2\). The removed part has limiting squared
norm \(O_n(\eta)\) for a neighborhood of width \(O(\eta)\),
by the direct bound with coefficient \(|M_0|\). In fact
\(\partial_u-\partial_v\) annihilates cutoffs in \(u+v\).
Let \(\eta\downarrow0\) with \(n\) fixed. In particular the
estimate with coefficient one applies to \(K\), by writing \(v=(u+v)-u\).
Also \(\limsup_T\mathcal E(1)\le\alpha_a\), by the same
geometric trace with the identity operator alone and coefficient one.

Define \(\Lambda_\ell(p^j)=x_p a_F(p^j)\), zero on all other
integers, and
\[
 c_F(r)=\sum_{d\mid r}\mu_F(d)P(x_d)\lambda_F(r/d).
\]
Thus \(c_F(1)=1\) and \(c_F(r)=0\) for \(0<x_r\le u_0\).
The coefficient identity
\((\lambda_F*\Lambda_\ell)(m)=x_m\lambda_F(m)\)
follows from logarithmic differentiation. Associativity of
Dirichlet convolution therefore gives the exact identity
\[
 \sum_m\Lambda_\ell(m)\Phi(x_m)m^{-s_t}
 = X_K^+ -
 \sum_{r>1,\,s\ge1}c_F(r)\Lambda_\ell(s)
             (rs)^{-s_t}\Phi(x_r+x_s).
\]
The proper prime powers on the left have vanishing joint
squared norm by Proposition~\ref{ax28x:powers}, truncating
the Fourier transform of \(w\) as in \eqref{ax28ls:rough}.
For \(X_K^+\) use Cauchy--Schwarz and the estimate with coefficient one.

In the double sum take \(x_s\le b-u_0<3/4\) and insert
a smooth compact cutoff \(\chi(x_r)\) equal to one on
\([0,b]\) and zero above \(b+\eta<1\), with \(0\le\chi\le1\).
Fourier inversion of \(\Phi\) writes this sum as the integral
against \(\widehat\Phi(\xi)\) of the product
\[
 \left(\sum_{r>1}c_F(r)\chi(x_r)e^{2\pi i\xi x_r}r^{-s_t}\right)
 \left(\sum_{x_s\le b-u_0}
                 \Lambda_\ell(s)e^{2\pi i\xi x_s}s^{-s_t}\right).
\]
For the first factor use the estimate with coefficient one for
\(P(u)\chi(u+v)e^{2\pi i\xi(u+v)}\) with the constant
coefficient removed. The same proof applies on subtracting
the identity, which removes exactly the squared boundary term
from \(\mathcal Q_+\), by the polarized direct diagonal.
The limiting upper bound for its squared norm is
\(\alpha_a\int_0^{b+\eta}(b+\eta-u)|P'(u)|^2\,du\).

For the second factor use the prime diagonal with coefficient one
and Proposition~\ref{ax28x:powers}, obtaining the upper bound
\(\alpha_a (b-u_0)^2/2\). These bounds hold at each fixed
\(\xi\). To pass under the integral, the direct rough bound
\eqref{ax28ls:rough} for the first factor is uniform in
\(\xi\), since the modulation multiplies each total coefficient
by a scalar of absolute value one.

For the second factor the
Gram bounds and Fourier truncation errors are likewise uniform.
Apply Cauchy--Schwarz to the product before integrating, and
then dominated upper convergence. Let \(\eta\downarrow0\)
to obtain \eqref{ax28dg:lone}.
\end{proof}

\subsection{Products of primes in the inverse}\label{ax28dg:inversesec}
In this subsection, we apply the projection in
Section~\ref{ax28dg:projection} to the first trace of
Lemma~\ref{ax28mob:trace}. We begin with the inverse for
\(q=0\). This will also be used with an extra weight at the
first variable in Lemma~\ref{ax28jo:proj}.
For the unweighted inverse write
\[
 L(x)=\sum_{j\ge1}\frac{j!\,x^{2j-1}}{(2j-1)!},
 \qquad
 R_x(u)=e^{x-2u}\sum_{m\ge0}
             \frac{(-u(x-u))^m}{(m!)^2}.
\]
For \(b_n<x<1\) put
\[
 F_x=\frac1{L(x)}\int_0^{(x+b_n-1)/2}R_x(u)^2\,du,\qquad
 D_{\rm inv}(x)=\mathcal C(D(x),F_x),
\]
and take \(D_{\rm inv}=1\) below \(b_n\).

\begin{proposition}\label{ax28dg:inverse}
For every \(0<b\le1\),
\begin{equation}\label{ax28dg:invbound}
 \kappa_n^{\rm orb}\ge
 b-\int_0^b (b-x)L(x) D_{\rm inv}(x)\,dx .
\end{equation}
For \(b_n<x<1\), away from the partition endpoints,
\begin{equation}\label{ax28dg:invgain}
 0.69<F_x\le1,\qquad
 D_{\rm inv}(x)\le\frac{D(x)+1+2\sqrt{2(D(x)-1)}}3
                     <\frac{33}{40}D(x).
\end{equation}
The first bound of Lemma~\ref{ax28mob:trace} for \(q=0\)
holds with this coefficient in the limit \(\theta\downarrow0\).
With any bounded nonnegative piecewise continuous multiplier
\(\phi\) at the output, the upper bound for the normalized
trace is then
\begin{equation}\label{ax28dg:output}
 \left(\int H\right)\int_0^b\phi(r)
                     \int_0^r L(x)D_{\rm inv}(x)\,dx\,dr .
\end{equation}
\end{proposition}

\begin{proof}
\proofstep{Products in the inverse}
Take \(q=0,\ b<1\) in Section~\ref{ax28tri:inverse}.
Only the first estimate \eqref{ax28mob:ztrace} needs improvement.
Keep \(\theta>0\) fixed. By the first identity in
\eqref{ax28mob:two}, \(M^{-1}\operatorname{tr}(ZPZ^*)\)
is the integral over the common output \(r\in[0,b]\) of the
height mean square with weight \(H_T\) of
\[
 \sum_{\substack{m\in\mathcal I_\theta\\x_m\le r}}
             d_m\lambda_F(H_m)m^{-s_t}.
\]
Indeed \(c_m=d_m\) on the interval of integration of the translation.
Replace \(H_T\) by \(H\) and normalize its integral, and
discard repeated factors by \eqref{ax28tri:rough}, as in
Lemma~\ref{ax28mob:trace}. At a squarefree index with \(j\)
primes of exponents \(y_1,\ldots,y_j\), we have
\(d_m=j!\prod_i y_i\) and \(\lambda_F(H_m)=\lambda_F(m)\).

Use the same subdivision, gaps, and height orthogonality
as for \eqref{ax28dg:jointbound}. For an interval \(I_0\)
above \(b_n\), the squarefree diagonal at displacement \(x\)
and the pairing density against a tensor \(-P'(u)\Phi(x)\)
of the reflection lemma are given by
\begin{align*}
 L_\theta(x)&=\sum_{j\ge1}j!
     \int_{\Sigma_j^\theta(x)}\prod_i y_i\,d\mathbf y,\\
 R_{\theta,x}(u)&=\sum_{j\ge1}
     \int_{\Sigma_j^\theta(x)}
       \sum_{S\subseteq\{1,\ldots,j\}}(-1)^{|S|}
            \ind_{\{\sum_{i\in S}y_i\le u\}}\,d\mathbf y .
\end{align*}
Both are restricted to \(x\le r\). Here
\(\Sigma_j^\theta(x)\) means \(\sum_i y_i=x,\ y_i\ge\theta\),
with Lebesgue measure in the first \(j-1\) variables and
point mass one in dimension zero when nonempty. To see these
formulas, integrate over ordered primes, dividing by \(j!\).

Use the measure with atoms \(x_p^2/p\) for the diagonal and
that with atoms \(x_p/p\) for the pairing. The remaining
test coefficient is
\(\Phi(x)\sum_S(-1)^{|S|}P(\sum_{i\in S}y_i)\).
Integrating \(-P'\) backwards gives precisely the indicator
in the second formula. The prime measures converge as used
in \eqref{ax28dg:pairing}, and the repeated diagonals have
vanishing mass.

Thus the projected squared norm on any retained interval
is the integral of \(\int_0^\alpha R_{\theta,x}(u)^2\,du\)
there, with the same restriction \(x\le r\), by the density
of the tensors. Apply \eqref{ax28dg:optimization}. All these
arguments are first for fixed \(\theta\), when the sums
have bounded degree. For the integration in \(r\) the
height mean squares are bounded uniformly in \(r\) for fixed
\(\theta\), by \eqref{ax28ls:rough} and the diagonal bound
in Lemma~\ref{ax28mob:trace}.

On letting \(\theta\downarrow0\) we have \(L_\theta(x)\to L(x)\)
by \eqref{ax28tri:integral} and the simplex convolution there.
In the second sum an absolute majorant for the \(j\)-th
term is \(2^j x^{j-1}/(j-1)!\). Thus the limits in all
the integrated pairings and squared projected norms follow
by dominated convergence. They use \(R_{0,x}(u)\) obtained
by setting \(\theta=0\).

These limits may be taken for
each finite subdivision before refining it. The errors
from the gaps tend to zero uniformly after the height
limit, since \(L_\theta\le L\) and the factor \(|M_0|\)
in \eqref{ax28tri:sharp} is independent of \(\theta\).
The Fourier cutoff exponent may be chosen for each fixed
subdivision as in Lemma~\ref{ax28mob:trace}.

\proofstep{Evaluation of the pairing}
For \(0<u<x\) put \(w=u/x\). For \(1\le k<j\) the fraction
of the simplex for which the sum of a fixed set of \(k\)
coordinates is at most \(u\) equals
\[
 \sum_{m=k}^{j-1}\binom{j-1}{m}w^m(1-w)^{j-1-m}.
\]
Indeed the derivative in \(w\) is
\((j-1)!w^{k-1}(1-w)^{j-k-1}/((k-1)!(j-k-1)!)\),
which is the density obtained by splitting the simplex at
this sum. The values for \(k=0,j\) are one and zero.
Using \(\sum_{k=0}^m(-1)^k\binom jk=(-1)^m\binom{j-1}{m}\),
the \(j\)-th term of \(R_{0,x}(u)\) is therefore
\[
 \frac1{(j-1)!}
 \sum_{m=0}^{j-1} \binom{j-1}{m}^{\!2}
          (-u)^m(x-u)^{j-1-m}.
\]
Summing gives \(R_x(u)\) as stated. In fact the coefficient
of \(a^m b^l\) in
\(e^{a+b}\sum_{k\ge0}(ab)^k/(k!)^2\)
is \(\binom{m+l}{m}/(m!l!)\), by the binomial convolution.
Take \(a=-u,\ b=x-u\).

Refine the subdivision and take \(\alpha\) up to the allowed
endpoint on each piece, as for \eqref{ax28dg:jointbound}.
Continuity and diagonal Cauchy--Schwarz give \(0\le F_x\le1\).
After integration in \(r\) the limiting bound for
\eqref{ax28mob:ztrace} in the successive limits is
\[
  \left(\int H\right)
       \int_0^b (b-x)L(x)D_{\rm inv}(x)\,dx .
\]
The estimate for \(\operatorname{tr}(PCC^*)\) is unchanged
and its factor tends to zero as the truncation threshold
for \(C\) tends to infinity in \eqref{ax28tri:finite}.
The remaining argument of Theorem~\ref{ax28tri:main} gives
\eqref{ax28dg:invbound}, including \(b=1\) by exhaustion.

With the output weight insert \(\phi(r)\) in the first
integral of this proof. All upper bounds survive the
integration, giving \eqref{ax28dg:output}.

\proofstep{The part of the diagonal left after projection}
Let \(P_m\) be the Legendre polynomial normalized by
\(P_m(1)=1\). By Rodrigues' formula the summand for \(j=m+1\)
in \(R_{0,x}(u)\) equals \(x^mP_m(1-2u/x)/m!\).
In fact
\[
 P_m(1-2w)=\frac1{m!}\left(\frac d{dw}\right)^m
                   \big(w^m(1-w)^m\big).
\]
Integration by parts gives orthogonality on \([0,1]\) and
squared norm \(\binom{2m}m\int_0^1w^m(1-w)^m\,dw=1/(2m+1)\).
Thus
\[
 \int_0^xR_x(u)^2\,du
   =x\sum_{m\ge0}\frac{x^{2m}}{(m!)^2(2m+1)},\qquad
 L(x)-\int_0^xR_x(u)^2\,du\le\frac{x^7}{800}.
\]
The coefficients through \(x^5\) agree. At \(x^7\) the
difference is \(1/1260\). The remaining terms of \(L(x)\)
start at \(x^9/3024\) and have ratios at most \(1/18\).

Put \(t=x-2u,\ z=(x^2-t^2)/4\) and
\(p(z)=1-2z+3z^2/2\). On \(0\le z\le1/4\) the alternating
series gives
\[
 R_x(u)^2\le e^{2t}(1-z+z^2/4)^2\le e^{2t}p(z).
\]
On the omitted interval \(t\le1-b_n\le1/4\), so
\[
 \int_{(x+b_n-1)/2}^xR_x(u)^2\,du\le S(x),\qquad
 S(x)=\tfrac12\int_{-x}^{1/4}e^{2t}p((x^2-t^2)/4)\,dt.
\]
Since \(p'(z)\le-5/4\), on \(3/4\le x\le1\) we get
\begin{align*}
 S'(x)&\le\tfrac12 e^{-2x}
            -\tfrac{5x}{32}(e^{1/2}-e^{-2x})<0,\\
 S(3/4)&=\frac{245e^{1/2}-533e^{-3/2}}{1024}<\frac{557}{2000}.
\end{align*}
For the last inequality use \(e^{1/2}<1.649,\ e^{-3/2}>0.223\)
from the exponential series.

On this interval the first three terms of \(L(x)\) give
\(L(x)\ge 6x/5\). From the third term onward the ratios are
at most \(2/21\). Hence
\begin{equation}\label{ax28dg:omitted}
 \frac{L(x)}x\le 1+\frac{x^2}3+\frac{x^4}{18},\qquad
 1-F_x\le A(x):=\frac56\left(\frac{557}{2000x}+\frac{x^6}{800}\right).
\end{equation}
The functions \(A(x)\) and \(A(x)+3x/100\) are convex.
Their values at both endpoints are less than \(31/100\)
and \(1/3\), respectively. Finally
\(\mathcal C(D,2/3)/D\) decreases for \(D\ge4\)
and \((5+2\sqrt6)/12<33/40\). This proves \eqref{ax28dg:invgain}.
\end{proof}

\subsection{The weighted inverse}\label{ax28dg:weighted}
In this subsection, we extend Proposition~\ref{ax28dg:inverse}
to the inverse with a nonzero \(q\). In the diagonal sum
we first divide out the common factor at the two endpoints.
We then compare the projection of the remaining coefficients
with the projection computed for \(q=0\).

\begin{corollary}\label{ax28dg:weight}
Suppose \(0\le q\le Q\le1/20\), put \(\epsilon_x=3Qx/5\)
and define
\[
 H_\epsilon(F)=
   \left(\sqrt{(1-\epsilon^2)F}-\epsilon\sqrt{1-F}\right)_+^2
                          \qquad(0\le F\le1).
\]
In Theorem~\ref{ax28tri:main} we may use
\begin{equation}\label{ax28dg:weightedfactor}
 D_q(x)=
 \begin{cases}
 1 & 0<x<b_n,\\
 \mathcal C\big(D(x),\max\{2/3,H_{\epsilon_x}(F_x)\}\big) & b_n<x<1
 \end{cases}
\end{equation}
in \eqref{ax28mob:integral}. In particular \(D_q(x)<33D(x)/40\)
for \(b_n<x<1\) off the partition endpoints.
\end{corollary}

\begin{proof}
Fix \(0<b<1\). At output \(r\) and total displacement
\(x\) with \(b_n<x<r\), write \(v=r-x\).
For a sequence \(h=(h_j)_{j\ge1}\) of symmetric functions
of the prime displacements define
\[
 \|h\|_x^2=\sum_{j\ge1}j!\int_{\Sigma_j^0(x)}
                 |h_j(y)|^2\prod_i y_i\,d\mathbf y .
\]
This is the diagonal norm of the coefficients
\(j!\,h_j(y)\prod_i y_i\). Let \(\Pi_x h\) be the function
of \(u\) in the formula for \(R_{\theta,x}\) above with
\(\theta=0\) and \(h_j\) inserted under each integral,
restricted to \(0<u<(x+b_n-1)/2\).

For finite sequences of continuous functions, the diagonal
Cauchy--Schwarz inequality in the proof of
Proposition~\ref{ax28dg:inverse} gives
\(\|\Pi_x h\|_2\le\|h\|_x\). Indeed the same pairing with
\(-P'(u)\Phi(x)\) inserts \(h_j\) in the simplex integral.
Extend the functions to nearby simplexes by dilation, shrink
the interval to \(x\), and use the density of the tests there.
Thus \(\Pi_x\) extends by continuity to a contraction.
If \({\bf 1}\) is the sequence of constant functions one,
then \(\|{\bf 1}\|_x^2=L(x)\) and
\(\|\Pi_x{\bf 1}\|_2^2=F_xL(x)\).

Take \(h_j\) to be the permutation average of
\(\prod_{i=1}^{j-1}(1-q(v+s_i))\). The common endpoint
factor \(\sqrt{(1-q(v)^2)(1-q(r)^2)}\) cancels in the
fraction. Under the probability measure giving the
squared norm of \({\bf 1}/\sqrt{L(x)}\), the integer \(m=j-1\)
has probability proportional to \(a_mx^{2m}\), where
\[
 a_m=\frac{(m+1)!}{(2m+1)!},\qquad
 r_m=\frac{(m+1)a_{m+1}}{a_m}=\frac{m+2}{2(2m+3)} .
\]
Summing after a shift of the index gives
\[
 \mu=\mathbb E m=x^2\mathbb E r_m\le x^2/3,\qquad
 \operatorname{Var}(m)=\mu+x^2\operatorname{Cov}(m,r_m)\le\mu,
\]
since \(r_m\) decreases. We have \(0\le1-h_j\le mQ\)
and \(h_1=1\). For \(m\ge1\), \(m\ge2\mu\), whence
\(\left|h_j-(1-Q\mu)\right|\le Q|m-\mu|\) for all \(m\).
Consequently
\[
 \frac{\|h-(1-Q\mu){\bf 1}\|_x}{(1-Q\mu)\sqrt{L(x)}}
 \le\frac{Q\sqrt{\operatorname{Var}(m)}}{1-Q\mu}
 \le\frac{Qx}{\sqrt3(1-Qx^2/3)}\le\epsilon_x .
\]

Let \(e={\bf 1}/\sqrt{L(x)}\) and \(h'=h/\|h\|_x\).
The distance from \(e\) to the span of \(h'\) is at most
\(\epsilon_x\). Thus \(a=\langle e,h'\rangle\ge
\sqrt{1-\epsilon_x^2}\), by nonnegativity.
Set \(d=\Pi_x^*\Pi_x e/\sqrt{F_x}\). Then \(\|d\|\le1\)
and \(\langle d,e\rangle=\sqrt{F_x}\). Projecting onto
the orthogonal complement of \(e\) gives
\[
 \|\Pi_x h'\|_2\ge\Rea\langle h',d\rangle
 \ge a\sqrt{F_x}-\sqrt{(1-a^2)(1-F_x)} .
\]
Thus \(\|\Pi_x h'\|_2^2\ge H_{\epsilon_x}(F_x)\).
We also have \(\|\Pi_x h'\|_2^2\ge F_x-\epsilon_x>2/3\).
Indeed the difference of the projections onto \(e\) and \(h'\)
has eigenvalues \(\pm\sqrt{1-a^2}\) on their span when they
are independent. Its trace against the positive contraction
\(\Pi_x^*\Pi_x\) has absolute value at most \(\epsilon_x\).
Now use \eqref{ax28dg:omitted} and
\(A(x)+\epsilon_x\le A(x)+3x/100<1/3\).
For \(Q=0\) the assertion is Proposition~\ref{ax28dg:inverse}.

Apply \eqref{ax28dg:optimization} first at fixed
\(\theta\) on each retained interval as above. The limits
of the diagonal sums and pairings follow by the same
majorants since \(0\le h_j\le1\). Refinement gives the
pointwise bound since the weights are continuous in \(r,x\)
and piecewise continuous in the simplex variables. The
term of displacement zero contributes \(\int q^2\) after
exhausting the height weight, as in Lemma~\ref{ax28mob:trace}.
Since \(\mathcal C\) is nonincreasing in the second variable,
we obtain \eqref{ax28dg:weightedfactor}. The exhaustion
used in Theorem~\ref{ax28tri:main} gives \(b=1\) as well.
\end{proof}

\begin{remark}
One may use a second angular choice of coefficient \(D_0\le D(x)\)
admissible up to any \(\beta\in[b_n,1]\). In each projection
above replace the upper endpoint \((x+b_n-1)/2\) by
\((x+\beta-1)/2\), and use
\(D_0\mathcal C(D(x)/D_0,f)\) for the resulting fraction \(f\).
Indeed in Lemma~\ref{ax28dg:reflection} one now takes
\(1+2\alpha-c<\beta\) and uses coefficient \(D_0\) on the reflected
rectangle. The remaining length in the error estimate is still
strictly below one. In \eqref{ax28dg:optimization} the first
term inside the infimum is multiplied by \(\sqrt{D_0}\).
One may take the pointwise minimum over any fixed finite list
of these bounds, by the same subdivision argument. For the
joint estimate the minimizing choice may be made separately
at each fixed input \(v\) before integrating. These improvements
concern the specified height averages. They do not give a
degree-independent second moment for arbitrary prime coefficients
on a fixed interval above \(3/4\).
\end{remark}

\subsection{Several lengths in the reflected sums}
\label{ax28ml:section}

In this subsection, we improve the coefficient in
Proposition~\ref{ax28dg:inverse} and
Corollary~\ref{ax28dg:weight}. The mixed trace of two
reflected sums requires a bound on the
sum of their two lengths. We use this to retain the spherical
coefficient on a shorter interval while extending the other
interval past the endpoint in Lemma~\ref{ax28dg:reflection}.
We combine several such estimates in
Proposition~\ref{ax28ml:combined}.

\begin{lemma}\label{ax28ml:mixed}
Let \(I_0=(c,c')\) be as in Lemma~\ref{ax28dg:reflection}.
Take two tests \(K_i=\sum_j P_{ij}(u)\Phi_{ij}(u+v)\) there,
with \(P_{ij}\) vanishing above \(\alpha_i\), where
\[
 0<\alpha_1\le\alpha_2,\qquad
 1+\alpha_1+\alpha_2-c<b_n,\qquad 1+2\alpha_2-c<\beta\le1.
\]
Suppose the functions \(\sum_j P_{ij}'(u)\Phi_{ij}(x)\)
are orthogonal in \(L^2(du\,dx)\) on the positive quadrant.
For an angular coefficient \(D_0\) admissible up to \(\beta\),
\[
 \limsup_T\mathcal E\big([|X^+_{K_1}+X^+_{K_2}|^2]_w\big)
 \le\alpha_a\big(\mathcal Q_+(K_1)+D_0\mathcal Q_+(K_2)\big).
\]
\end{lemma}
\begin{proof}
Use \eqref{ax28dg:fe} for both sums with their common phase.
The proof of that identity uses only \(1+2\alpha_i-c<1\)
for the error after applying the functional equation. Treat the
excluded heights by the direct estimate there. On the remaining
heights majorize the reflected square by integration over all
heights and apply Bessel's inequality once to the sum with the spherical kernel.

\proofstep{The spherical trace of a mixed product}
Write \(J_i=K_i^\vee\), and first take finite separated
approximations \(J_i=\sum_a P_{ia}(u)W_{ia}(v)\) on the
rectangles with sides \(U_i=\alpha_i,\ V_i=1+\alpha_i-c\).
Use the Hecke operators of Lemma~\ref{ax28dg:twosigns}, so
\(A_{ia}\) has eigenvalue \(M_{P_{ia}}\) and \(B_{ia}\)
has eigenvalue \(D_{\overline{W_{ia}}}\). Put
\(H_i=\sum_a A_{ia}B_{ia}^*\). Commutativity gives
\[
 H_1 H_2^*=\sum_{a,b}(A_{1a}B_{2b})(A_{2b}B_{1a})^* .
\]
The two products have lengths at most \(U_1+V_2\) and
\(U_2+V_1\). Both are strictly below \(b_n\). Use the
symbol \(f(Y)\), independent of the angular variable.
All signatures are allowed at these lengths. Polarize
the equality for the direct geometric trace in the proof
of Lemma~\ref{ax28dg:twosigns}. With the common factor
\(J(f)\int_X a\) suppressed, the mixed term is
\begin{align*}
 &J_1(0,0)\overline{J_2(0,0)}
  +\iint_{u,v\ge0}\big((J_1)_u\overline{(J_2)_u}
                      +(J_1)_v\overline{(J_2)_v}\\
 &\hspace{43mm}{}-(J_1)_{uv}\overline{J_2}
                         -J_1\overline{(J_2)_{uv}}\big)\,du\,dv\\
 &=\iint_{u,v\ge0}(\partial_u+\partial_v)J_1\,
              \overline{(\partial_u+\partial_v)J_2}\,du\,dv .
\end{align*}
Here we integrated \(\partial_u\partial_v(J_1\overline{J_2})\)
on the quadrant. For \(J_i=K_i^\vee\) the last integral
is zero by orthogonality, on putting \(x=1+u-v\).
The same computation for the first square gives
\(\mathcal Q_+(K_1)\).

\proofstep{The longer reflected sum}
Let \(\mathscr L_s,\mathscr L_\eta\) be the periodized
scalar and vector kernels with the same \(f,\omega\)
in \eqref{ax28x:ktr}. Denote the corresponding traces
by \(\mathcal B_s,\mathcal B_\eta\). Write \(P_K\) for
right averaging by \(K_0\) in the integration variable.
For the mean vector \(\bar v\) of \eqref{ax28x:vectors}
we have
\[
 P_K(H_2\mathscr L_\eta)=(H_2\mathscr L_s)\bar v,
                    \qquad \|\bar v\|=1 .
\]
Indeed right averaging commutes with periodization and
the Hecke action in the first variable. Since \(P_K\)
is an orthogonal projection,
\begin{align*}
 &\mathcal B_\eta(H_2H_2^*)-\mathcal B_s(H_2H_2^*)\\
 &\qquad=T^{-d}\int_{\bar\Gamma\backslash(G/Z)}
 a(gg^t)\|(1-P_K)(H_2\mathscr L_\eta)(g,\cdot)\|_2^2\,dg
 \ \ge0 .
\end{align*}
Use \(U_2+V_2<\beta\) for the vector trace. The opposite
signs calculation in Lemma~\ref{ax28dg:twosigns} gives
the coefficient \(D_0\) after the angular limit.

All these calculations may first be made with
finite separated approximations on slightly larger rectangles
preserving the strict inequalities. Pass to the limit in the
spectral norm and in the polarized derivative integrals as at
the end of Lemma~\ref{ax28dg:twosigns}, removing the angular
smoothing and spectral enlargement for each finite approximation.
\end{proof}

Let \(b_n=\beta_1<\beta_2<\cdots\) be the endpoints above
\(b_n\) of a partition on which the angular coefficient is
constant, for instance those of Proposition~\ref{ax28x:poly}.
Fix \(x\in(\beta_l,\beta_{l+1})\), \(l\ge1\),
and use \(D=D(x)\) admissible up to \(\beta_{l+1}\).
Put
\[
 \alpha=(x+b_n-1)/2,\qquad
 0=d_0<d_1<\cdots<d_p\le(\beta_{l+1}-b_n)/2 .
\]
Define the increasing function
\[
     \mathcal F_x(t)=\frac1{L(x)}\int_0^t R_x(u)^2\,du
                   \qquad(0\le t\le x/2).
\]
Thus \(\mathcal F_x(\alpha)=F_x\). Put
\begin{align*}
 F_j^-&=\mathcal F_x(\alpha-d_j),& F_j^+&=\mathcal F_x(\alpha+d_j)
                       &&(0\le j\le p),\\
 F_{p+1}^-&=0,& F_{p+1}^+&=1,\\
 u_j&=F_{j-1}^--F_j^-,&v_j&=F_j^+-F_{j-1}^+
                       &&(1\le j\le p+1).
\end{align*}
For \(j=p+1\), \(v_j\) includes the part orthogonal to
all the indicated tests.

\begin{proposition}\label{ax28ml:combined}
For \(0\le z_1\le\cdots\le z_{p+1}<1\) put
\begin{equation}\label{ax28ml:bound}
 C=D\sum_{j=1}^{p+1}\left(
         \frac{u_j}{1+(D-1)z_j}+\frac{v_j}{1-z_j}\right).
\end{equation}
We may replace \(D_{\rm inv}\) by \(C\) in
\eqref{ax28dg:invbound} and \eqref{ax28dg:output}.
For \(C\le D\) and \(q\) as in Corollary~\ref{ax28dg:weight}
we may use in place of \(D_q\) the smaller of \(D_q\) and
\begin{equation}\label{ax28ml:angle}
    D-\left(\sqrt{(1-\epsilon_x^2)(D-C)}
                          -\epsilon_x\sqrt C\right)_+^2 .
\end{equation}
The choices can be made separately on each interval in
\(x\) and one may take the infimum over the \(z_j\).
\end{proposition}

\begin{proof}
Work on a retained interval \(I_0=(c,c')\) of
Section~\ref{ax28dg:projection} inside
\((\beta_l,\beta_{l+1})\). For sufficiently small \(\epsilon>0\) put
\[
 \alpha_c=(c+b_n-1)/2-\epsilon .
\]
Use the division points \(\alpha_c\pm d_i\). For the
two cutoffs at these points the mixed length is
\(b_n-2\epsilon\), and the longer length is
\(b_n+2d_i-2\epsilon<\beta_{l+1}\).
Thus Lemma~\ref{ax28ml:mixed} applies.
The derivatives of the tests on the successive intervals
in \(u\) are orthogonal for the diagonal norm of
Lemma~\ref{ax28dg:twosigns}.

\proofstep{The limiting quadratic forms}
At fixed prime cutoff \(\theta>0\) take the span of
the two polynomials for \(q=0\) and for \(q\) together
with finitely many tests on each interval. Take limits
of their joint Gram matrices along a subsequence realizing
the upper limit of the squared norm to be bounded.
By \eqref{ax28dg:direct} the map from the diagonal space
to the spectral space has squared norm at most \(\alpha_a D\).
The case \(\alpha_a=0\) is immediate. Otherwise divide
the map by \(\sqrt{\alpha_a}\), pair its values with a unit
vector, and use the representing vector of this functional
in the diagonal space.

Index the test spaces by \((j,-)\) on the intervals
from \(\alpha-d_j\) to \(\alpha-d_{j-1}\), and by
\((j,+)\) on the intervals from \(\alpha+d_{j-1}\)
to \(\alpha+d_j\), using the adjusted division points.
For \(j=p+1\) take the initial interval down to zero
on the minus side and the orthogonal complement of
all tests on the plus side. Write \(r_j,t_j\) for
the norms of the components of the representing vector
on the minus and plus sides, respectively. We have
\begin{align}
 &\frac1D\sum_{j=1}^{p+1}(r_j^2+t_j^2)\le1,\notag\\
 &\sum_{j=i+1}^{p+1}r_j^2+
         \frac1D\sum_{j=1}^i(r_j^2+t_j^2)\le1
                        \qquad(0\le i\le p).
 \label{ax28ml:system}
\end{align}
For \(i=0\) use Lemma~\ref{ax28dg:reflection}. For
\(i>0\) group the tests up to \(\alpha-d_i\) and
those between \(\alpha-d_i\) and \(\alpha+d_i\).
Apply Lemma~\ref{ax28ml:mixed} to arbitrary linear
combinations in these two groups and use duality for
the resulting weighted norm.

Set \(z_0=0\). Multiply the first inequality by
\(1-z_{p+1}\) and the inequality for \(i\) by
\(z_{i+1}-z_i\). Their sum gives
\[
 \frac1D\sum_{j=1}^{p+1}
        \big((1+(D-1)z_j)r_j^2+(1-z_j)t_j^2\big)\le1 .
\]
Cauchy--Schwarz bounds the squared norm for \(q=0\)
by \eqref{ax28ml:bound} with \(u_j,v_j\) replaced by
the squared lengths of the corresponding components
of the polynomial. This holds for every unit vector used
in the pairing.

Exhaust the test spaces, let \(\theta\) tend to zero
and refine the subdivision in \(x\) as in
Proposition~\ref{ax28dg:inverse}. First fix the output
coordinate. The derivatives are dense on each of the
indicated intervals, since a smooth function supported
inside one of them can be integrated from the right
endpoint and extended smoothly to the left of zero.
Let \(\epsilon\downarrow0\) on each retained interval.

Pairing with a derivative in \(u\) gives the integral
of \(R_x^2\) on that interval for the squared projection,
by the same density argument. The squared lengths divided
by the total diagonal therefore give \(u_j,v_j\) in
the limit. The expression is linear in the squared lengths
at fixed \(z_j\), so the passage to the integral follows
as in \eqref{ax28dg:output}.

\proofstep{The nonzero weight}
Take the smaller of \(C\) and \(D\) before applying
\eqref{ax28ml:angle}. For the same functional the norm of its representing
vector is at most \(\sqrt D\), and the component along
the unit vector of the unweighted polynomial has modulus
at most \(\sqrt C\) in the limit. By the proof of
Corollary~\ref{ax28dg:weight} the sine of the angle between
the two polynomials is at most \(\epsilon_x\) in the limit.
Indeed the norms and the inner product have the stated
diagonal limits by polarization at fixed output.
Resolving the weighted unit vector parallel and perpendicular
to the first, its pairing is at most
\[
 \max_{\substack{0\le v\le\sqrt C\\0\le t\le\epsilon_x}}
       \left(v\sqrt{1-t^2}+\sqrt{D-v^2}\,t\right).
\]
The square of this maximum is \eqref{ax28ml:angle},
by considering whether \(C\ge D(1-\epsilon_x^2)\).
This proves the weighted assertion. Use first a finite list
of choices on the retained intervals, then a countable
dense subset of the parameters and dominated convergence
with the original direct bound. The same limits give
\(b=1\) when needed.
\end{proof}

\section{Fourier support beyond three quarters}
\label{ax28ce:section}
\sectionopening{In this section, we increase the support in the
first estimate of Theorem~\ref{ax28z:thm}. The only additional
terms of large total displacement join two short intervals
at the ends. The functional equation controls a part of these
terms. To bound the remaining products we use a fourth moment
on the first interval and omit a subspace of this interval
in the comparison with the zeros.}

Put
\[
 c=\tfrac34,\quad m=c/2,\quad d=9/800,\quad b=c+d,\qquad
 J_-=[0,d],\quad J=[d,c],\quad J_+=[c,b].
\]
Write \(\Pi_-,\Pi_J,\Pi_+\) for multiplication by the three
indicators. Denote by \(g_0,t_0\) the functions of
Section~\ref{ax28fd:uniform} on the interval of length \(c\).
Keep its ten parameters and write
\[
 s=\tfrac{21}{25},\quad \lambda=1-d/c,\quad
 \xi_0=(1-2sd)/\lambda,\quad g_*=\xi_0/c,
\]
\[
 \omega=(3\nu+L)/K,\quad e=\omega-s,\quad k_1=2-\tau-K\omega^2.
\]
Take \(g=s\) off \(J\) in \([0,b]\) and \(g(d+\lambda x)=\xi_0 g_0(x)\)
on \(J\). Its integral is one. Set
\(t(d+\lambda x,d+\lambda y)=t_0(x,y)\) on \(J^2\)
and \(t=1\) elsewhere. The triangle in \eqref{ax28pe:triangle}
now has \(r_0=c,\ l_0=c-d\). Write
\(\kappa_*\) for the actual value of the lower bound
in Section~\ref{ax28fd:uniform} before rounding.

\begin{proposition}\label{ax28ce:result}
For every fixed \(n\ge2\),
\[
 \sigma(\kappa_n-\kappa_*)>0.16424d,\qquad
 \kappa_n>0.425205 .
\]
\end{proposition}

\subsection{Mean squares on short intervals}\label{ax28ce:mean}
In this subsection, we localize the mean squares of
Section~\ref{ax28dg:section} in the displacement variable.
We use the successive limits and weights of
Section~\ref{ax28ct:prime}. For a nonnegative quantity \(Z\)
put
\[
 \mathfrak m(Z)=\limsup \frac{\mathcal E(Z)}{N_*},\qquad
 \mathcal E(Z)=\mathbb E_h(m_a(F)Z),\qquad N_*=2M .
\]
The height limit precedes the exhaustion of the weights.
For an operator \(Y\), let
\[
 [Y]_2=\left(\mathfrak m(\|Y\|_2^2)/d\right)^{1/2},
 \qquad [Y]_1=\mathfrak m(\|Y\|_1)/d .
\]
Both expressions satisfy the triangle inequality and
\([Y Z]_1\le [Y]_2[Z]_2\). We shall use the same notation
for the corresponding upper limits with additional cutoffs,
specifying the order of the limits. All estimates are for
fixed \(n\).

For a sum \(V(t)=\sum_a v_a e^{-\mathrm i t\ell a}\) with
normalized displacements \(a\), let \(T_V\) be full-line
convolution by \(\sum_a v_a p_T(x-a)\). Its multiplier
is \(H_T(\xi/M)V(T\xi/M)\). We use \(T_V^{(j)}\) for
the convolution with \(H_T^j\) in place of \(H_T\).
In particular \(T_V T_U=T_{VU}^{(2)}\).
By Plancherel, for either end interval
\begin{equation}\label{ax28ce:side}
 \frac{\|T_V^{(j)}\Pi_\pm\|_2^2}{d N_*}
 =\frac{\|(T_V^{(j)})^*\Pi_\pm\|_2^2}{d N_*}
 =\frac12\int_{\mathbb R}H_T(y)^{2j}|V(Ty)|^2\,dy .
\end{equation}

Use \(S\) for the sum \(\sum_{x_p\le c}x_p\lambda_F(p)p^{-s_t}\).
Put \(R=1/2+d\) and introduce two reciprocal sums
\begin{align}
 P_0(u)&=(1-4u)_+,\qquad W_0(v)=(v-R)_+,\notag\\
 C_r&=\sum_{ik=r}\mu_F(i)P_0(x_i)\lambda_F(k)-\ind_{r=1},
 &D_r&=\sum_{ik=r}\mu_F(i)\lambda_F(k)W_0(x_k).
 \label{ax28ce:recip}
\end{align}
Write \(C,D\) for their Dirichlet polynomials with weights
\(r^{-s_t}\), restricted to \(x_r\le b\). In this section
\(D\) alone denotes this sum. The original angular coefficient
will only be used in estimates for negligible terms. For
each sum \(V\) use the subscripts \(s,l,h\) for restrictions
to \(x\le m,\ m<x\le c,\ c<x\le b\), respectively.

\begin{lemma}\label{ax28ce:local}
On \(0<x<c\) the mean square in \eqref{ax28ce:side} for
linear combinations of \(S,C,D\) is bounded in the limit
by the integral of the following matrix density applied
to the coefficients,
\begin{equation}\label{ax28ce:matrix}
 \begin{pmatrix}
 x&1-P_0(x)&(x-R)_+\\
 1-P_0(x)&16\min(x,1/4)&4(x-R)_+\\
 (x-R)_+&4(x-R)_+&(x-R)_+
 \end{pmatrix}.
\end{equation}
The coefficients may be bounded piecewise smooth functions
of \(x\). On \(c<x<b\) the lower right two by two matrix
still gives an upper bound for the sums \(C,D\).
For the restriction from an interval \(I\) to an interval
\(J_0\), the upper bound for
\(\mathfrak m(\|\ind_{J_0}T_V^{(j)}\ind_I\|_2^2)\)
has the additional factor \(|J_0\cap(I+x)|\) in the integral.

More generally, for a smooth tensor \(K_0(u,v)\) supported in
\(u\le1/4\), \(0<u+v<1\), the sum \(X_{K_0}^+\) of
Section~\ref{ax28dg:section} has squared density
\begin{equation}\label{ax28ce:density}
             \int_0^x |(\partial_u-\partial_v)K_0(u,x-u)|^2\,du .
\end{equation}
This applies also to the limits specified below on compact subintervals
in \(x\), including the overlap factor.
\end{lemma}

In this lemma and below, the piecewise linear factors in the
reciprocal sums stand for the following successive limits.
Use smooth \(P_\epsilon\) equal to one near zero, vanishing
before \(1/4\), and smooth \(W_\epsilon\) vanishing up to
\(R+\epsilon\). On \([0,1]\) they converge to \(P_0,W_0\)
together with their first derivatives in \(L^2\), with
uniformly bounded first derivatives.

Such functions result from
shifting the breakpoints slightly and smoothing. Take all
height limits at fixed \(\epsilon\) and let \(\epsilon\)
decrease to zero afterwards. The total cutoff may extend
to \(b+\epsilon/2\). We use the same approximants in all
coefficient identities before passing to the limit.

\begin{proof}
For smooth compactly supported tensors with \(u<1/4\),
use Lemma~\ref{ax28dg:twosigns} below \(b_n\) and
Lemma~\ref{ax28dg:reflection} above \(b_n\), as in the
proof of Corollary~\ref{ax28dg:absolute}. For a smooth
function of both variables write it in the coordinates
\(u,x=u+v\), extend smoothly, and use finite separated
approximations on a slightly larger rectangle, preserving
the support margins.

The error is bounded by the direct
estimate with the mutually orthogonal angular vectors
and the integral of the squared directional derivative.
The same is true near zero, with the constant coefficient
omitted on both sides when necessary. For \(C\) this follows
by removing the index one on the direct diagonal of
\eqref{ax28dg:direct}, where it is paired only with itself. A cutoff in \(x\)
commutes with this differentiation. Since \(R=1/2+d\)
and \(x\le b+\epsilon/2\), \(W_\epsilon(v)\) vanishes
for \(u=x-v\ge1/4-\epsilon/2\).
For \(C,D\) the derivatives on \(u+v=x\) therefore tend to
\[
            -4\ind_{u<1/4},\qquad -\ind_{u<x-R}.
\]
These give the last two columns of \eqref{ax28ce:matrix}
on pairing with one another. Below \(c\) we may include
the primes by the direct estimate. Their pairings come from
the prime coefficients \(1-P_0(x)\) and \(W_0(x)\), by the
prime number theorem.

The bounds hold with sharp cuts on the total index. In fact
multiplication of the combined coefficient by an indicator
preserves the estimates for small and repeated prime divisors
in Lemma~\ref{ax28dg:diag} and its extension to two variables.
After their removal the direct diagonal with coefficient
\(|M_0|\) bounds each omitted strip at fixed \(n\). Its mass
tends to zero with the width of the strip, by smooth
majorization on the scalar diagonal.

At \(x=c\) take these
limits from inside when using coefficient one for the primes.
In applications of the rough estimate first shrink the strips
at fixed spectral, spatial and height weights. Take the Fourier
cutoff exponent sufficiently small for the finitely many strict
margins before the height limit. Changing between two fixed
positive exponents changes \(p_T\) by \(O_A(T^{-A})\) in
\(L^2\) for every \(A\), by \eqref{ax28tri:height} and the
smoothness of \(H\). The sums
of the absolute coefficients at fixed cutoffs grow at most
polynomially, so the norms of the resulting differences tend
to zero.

\proofstep{The overlap factor}
Suppose the upper bound for the integral of the squared
kernel on the full line, with an extra smooth multiplier
\(\psi(x)\) on every displacement and in the normalization
\(\mathfrak m\), is \(\int|\psi|^2\,d\mu\). For the restriction
let \(w(x)=|J_0\cap(I+x)|\). Its squared norm is the integral
of the squared kernel against \(w\) in the difference variable.
Divide the support of \(w\) into intervals whose interior
division points have zero \(\mu\)-mass.

On each interval
use the maximum of \(w\) and insert a smooth multiplier
equal to one on a neighborhood of the interval. This preserves
the kernel there, since \(p_T^{*j}\) is supported in
\([-j\eta_T,j\eta_T]\). Bound the integral on the interval
by that on the line. Shrink the neighborhoods after taking
the height limit, then let the mesh tend to zero. The result is
\begin{equation}\label{ax28ce:overlap}
 \mathfrak m(\|\ind_{J_0}T_V^{(j)}\ind_I\|_2^2)
                      \le\int w(x)\,d\mu(x).
\end{equation}
In our application the bound for the full line follows by
Plancherel with height weight \(H_T^{2j}/2\), replacing
\(H_T\) by \(H\) with rapid error and normalizing by the
integral, which tends to one.
\end{proof}

\subsection{Two applications of logarithmic differentiation}\label{ax28ce:two}
In this subsection, we give two identities for the block
from \(J_-\) to \(J_+\). For the first we use the coefficients
of \(L(s,F)\), and for the second those of its reciprocal.
The second identity will reduce a mean square of the longer
factor in Section~\ref{ax28ce:block}.

Use \(B\) from \eqref{ax28ct:X} with prime cutoff \(b<b'<1\).
Write \(B_{+-}=\Pi_+B\Pi_-\). In the two adjacent blocks
\(B_{J-},B_{+J}\) use only primes with \(x_p\le c\).
We write \(V\) for \(T_V\) in operator products.
Let \(N=4\Pi_-S\Pi_-\), \(S_{+-}=\Pi_+S\Pi_-\), and put
\[
 D_1=\Pi_+ T_{X^+_{K_1}}^{(2)}\Pi_-,
 \qquad D_2=\Pi_+ T_{X^+_{K_2}}^{(2)}\Pi_-,
 \qquad K_1(u,v)=P_0(u)v,\quad K_2(u,v)=u W_0(v).
\]
In each tensor insert a smooth cutoff in \(u+v\) equal to
one on a neighborhood of \([c-d,c+d]\), supported inside
\((0,b+\epsilon/2)\) with \(b+\epsilon/2<b'\).
As before \(P_0,W_0\) stand for their smooth approximations.
In \(C,D\) keep the cutoff equal to one up to \(b\) and on a
slightly larger interval containing these tensor supports.
Decrease the margins to zero in the final estimates.

\begin{lemma}\label{ax28ce:factor}
With \(I_-\) the identity on \(L^2(J_-)\), we have
\begin{align}
 s^{-1}B_{+-}(I_-+N)
     &\simeq \Pi_+ S C\Pi_- -D_1-S_{+-}N,\label{ax28ce:fact1}\\
 \Pi_+ S_s D\Pi_- &\simeq -D_2 .\label{ax28ce:fact2}
\end{align}
Here \(\simeq\) means equality up to a sum \(E_1+E_2\)
with \([E_1]_1=[E_2]_2=0\). Also
\[
             [N]_2^2\le 8d^2/3,\qquad [S_{+-}]_2^2\le cd/2.
\]
\end{lemma}
\begin{proof}
Let \(T_\Lambda\) be the convolution corresponding to
\(\sum_{x_r\le b'}\Lambda_\ell(r) r^{-1/2-\mathrm i t}\),
and use the subscripts \(\le c,>c\) to restrict it.
The identity \(\lambda_F*\Lambda_\ell(r)=x_r\lambda_F(r)\)
of Corollary~\ref{ax28dg:absolute} gives
\[
 D_1=\Pi_+T_\Lambda P_T\Pi_-+\Pi_+T_\Lambda T_C\Pi_- .
\]
Indeed the multiplier of a product of two convolutions
contains \(H_T^2\), and the total cutoff is redundant
between the two end intervals for large \(T\), by the
support of \(p_T*p_T\).

In the product with \(T_{\Lambda,>c}\), the intermediate
variable is at most \(d+\eta_T\) and is nonnegative since
all displacements in \(C\) are at least \(x_2>\eta_T\).
We can restrict this variable to \(J_-\) up to an error
of vanishing normalized mean trace norm.

Indeed the squared Hilbert--Schmidt
norm of \(\Pi_+T_{\Lambda,>c}\ind_{(d,d+\eta_T]}\) has
upper mean zero by \eqref{ax28ce:side} with length
\(\eta_T\), the direct bound with the orthogonal vectors
and Proposition~\ref{ax28x:powers}. Apply Cauchy--Schwarz
with the bounded squared norm in mean of \(T_C\Pi_-\).
Thus the second term in the display is, up to such errors,
\[
 \Pi_+T_{\Lambda,\le c}T_C\Pi_-
       +(\Pi_+T_\Lambda\Pi_--\Pi_+T_{\Lambda,\le c}\Pi_-) \Pi_-T_C\Pi_- .
\]
Here we can replace \(\Pi_-T_C\Pi_-\) by \(N\).
Indeed the density of \(C-4S\) in \eqref{ax28ce:matrix}
is zero for \(0<x<d\). By \eqref{ax28ce:overlap}
the difference has vanishing \([\,\cdot\,]_2\), and
\(\Pi_+T_{\Lambda,>c}\Pi_-\) has bounded
\([\,\cdot\,]_2\) at fixed \(n\).
The proper powers can be removed in each single factor by
Proposition~\ref{ax28x:powers} and \eqref{ax28ce:side},
since the nonnegative weight \(H_T^{2j}/2\) already
has Fourier support of size \(O_j(T^\beta)\) in the scaled
height variable.

The Gram matrix for the proper powers
has diagonal \(O_j(x_p^2/p^l)\) at \(p^l,\ l\ge2\).
Take \(\beta\) sufficiently small for the logarithmic
restriction of that proposition. For products again use
\(\|AB\|_1\le\|A\|_2\|B\|_2\) at the two ends. We may also
replace \(P_T\) in the first term of the preceding identity
for \(D_1\) by the identity operator.

Apply the direct prime
bound with the orthogonal vectors at fixed \(n\) to the
height weight \(|H_T^2-H_T|^2\), whose integral tends to zero
on exhaustion. Finally \(\Pi_+T_\Lambda\Pi_-\) with powers
removed equals \(-s^{-1}B_{+-}\). Rearranging gives
\eqref{ax28ce:fact1}.

For the second identity use the convolution of arithmetic
functions
\[
 (\Lambda_\ell*\mu_F)(r)=-x_r\mu_F(r),
\]
obtained by differentiating \(1/L\). On multiplication of
the series for \(D\) by that for \(\Lambda_\ell\), the factor
\(W_\epsilon(x_k)\) requires \(x_k>R+\epsilon\). Hence at
total displacement \(x\le b+\epsilon/2\) the index of
\(\Lambda_\ell\) has displacement at most
\(b-R-\epsilon/2<1/4\).

We may therefore restrict the first
factor to \(x_p\le m\) after removing proper powers as above.
The coefficient identity proves \eqref{ax28ce:fact2}, since
the outer cutoff is again redundant on the indicated block.
For the first norm bound apply \eqref{ax28ce:overlap} and
integrate \((d-x)16x\) over \([0,d]\), dividing by \(d\).
For the second integrate \((d-c+x)x\) over \([c-d,c]\).
\end{proof}

\subsection{The two squares from the first to the last interval}
\label{ax28ce:block}
In this subsection, we combine the two terms of
\eqref{ax28pe:squares} on the block joining \(J_-\) to
\(J_+\). Define the operator into the direct sum of two
copies of \(L^2(J_+)\) by
\begin{equation}\label{ax28ce:Y}
 Y=\binom{\sqrt K(B_{+J}B_{J-}-eB_{+-})}
                {\sqrt{k_1}B_{+-}},\qquad
 \mathbf v=\binom{-e\sqrt K}{\sqrt{k_1}},\quad
 G_1=\|\mathbf v\| .
\end{equation}
We estimate the singular values of \(Y\) by writing
\(Y(I_-+N)\) as a product and several additional terms.
We first give a fourth moment estimate for the right
factor and a general singular value inequality. We then
construct the left factor in Section~\ref{ax28gt:section}.

Put
\[
 W=T_{S_s}\Pi_-,\qquad P_-=\Pi_- P_T^2\Pi_-,
               \qquad N_0=(N+N^*)/2.
\]
On \([0,m]\) take a decreasing positive step function \(w\),
extended constantly at the ends, and let \(M_w\) denote the
corresponding multiplication operator. Write
\[
 w(t)=\sum_i b_i\ind_{t\le a_i}\quad(0\le t\le m),
 \qquad 0<a_1<\cdots<a_p=m,\qquad b_i\ge0 .
\]
For this subsection, put
\begin{equation}\label{ax28ga:AV}
 A_w=\int_0^m t w(t)\,dt,\quad
 V_w=\frac1d\int_{[0,m]^2}(d-|x-y|)_+xy\,w(\max(x,y))^2\,dx\,dy .
\end{equation}

Write \(W_w=M_{\sqrt w}W\).

\begin{lemma}\label{ax28af:gram}
Trim the prime displacements in \(W\) to a compact interval
\(I\subset(0,m)\), and let \(W_i=T_{S|_{I\cap[0,a_i]}}\Pi_-\).
Set
\[
 G_w=\sum_i b_i W_i^*W_i,\qquad C_w=G_w-A_wP_- .
\]
At fixed \(I\) put \(A_w(I)=\int_I tw(t)\,dt\) and
\(C_{w,I}=G_w-A_w(I)P_-\). Then
\begin{equation}\label{ax28ga:gram}
 \mathfrak m(\operatorname{tr}G_w)\le d A_w(I),\qquad
 [\alpha_1 C_{w,I}+\alpha_2 N_0]_2^2
      \le\alpha_1^2 V_w+\alpha_2^2\,4d^2/3
                    \qquad(\alpha_1,\alpha_2\in\mathbb R).
\end{equation}
On exhaustion of \(I\) the same estimates hold with
\(A_w,C_w\) in place of \(A_w(I),C_{w,I}\).
In estimates of \(\|W_w R^*\|_2^2\) we may use
\(\operatorname{tr}G_w R^*R\) as an upper bound in the
normalized mean if \(\|R\|_{\rm op}\) is uniformly bounded.
For arbitrary \(R\) and fixed \(I\), the same inequality
holds before taking limits if \(W_w\) uses the trimmed
primes and \(W_i\) includes displacements up to \(a_i+\eta_T\)
in \(I\).
\end{lemma}

\begin{proof}
For output \(y\le a_i\) and input in \(J_-\) a prime has
displacement at most \(a_i+\eta_T\). Use this restriction
and then omit the condition on \(y\). For \(a_p=m\) use
the full output line, in accordance with the extension of
\(w\). Summation with the coefficients \(b_i\) proves the
last assertion. By \eqref{ax28ce:side} the strips added at
the division points have vanishing squared norm in the
limit, and the same holds for the deleted parts on exhaustion
of \(I\). This proves the assertion for bounded \(R\) and
also gives the trace estimate for \(G_w\).

\proofstep{The centered fourth moment}
For each \(i\) subtract
\(\sum_{x_p\in I,\ x_p\le a_i}x_p^2/p\) times \(P_-\)
from \(W_i^*W_i\). In the sum with weights \(b_i\)
this gives \(C_{w,I}\) up to a term tending to zero in
\([\,\cdot\,]_2\) at fixed \(I\), by the prime number
theorem and \(0\le P_-\le I_-\), \(\operatorname{tr}P_-\le
(1+o(1))dN_*\). Since \(A_w(I)\to A_w\), we can use
\(C_w\) after exhaustion. With an additional smooth
multiplier \(\psi\) in the displacement, the corresponding
height polynomial before restriction to \(J_-\) is
\begin{align*}
 \sum_{x_p,x_q\in I}
 &\frac{x_p x_q}{\sqrt{pq}}
 \lambda_F(p)\overline{\lambda_F(q)}
 (p/q)^{-\mathrm i t} w(\max(x_p,x_q))\psi(x_p-x_q)\\
 &\qquad-\psi(0)\sum_{x_p\in I}\frac{x_p^2}{p}w(x_p).
\end{align*}
Its height multiplier is \(H_T^2\). For \(N_0\) the
multiplier is \(H_T\), and its displacements have both
signs. Before extending the convolution to the line restrict its
primes to \(x_p\le d+\epsilon\), which is exact on \(J_-^2\)
for large \(T\). Let \(\epsilon\downarrow0\) afterwards.

Apply Bessel's inequality once to the entire square
with the two multipliers as above. In the resulting
positive geometric trace, interchange the second
factors as in Lemma~\ref{ax28dg:twosigns}. In a product
of two prime pairs the direct indices are \(pq'\)
and \(p'q\), both of length at most \(2\sup I<c\).
To justify the interchange with the weights expand
\(\psi\) in an absolutely convergent Fourier series
on a larger interval.

The weight \(w(\max(x_p,x_q))\)
is a sum of products of the two initial-interval
indicators. Thus for each pair of Fourier modes the
interchange is an identity of finite sums in the Hecke
algebra. The direct products have bounded geometric norms
uniformly in the modes, by the rough estimate in the proof
of Lemma~\ref{ax28dg:twosigns} and the bounded number of
splittings.

The repeated indices have squared mass
\(O(\sum_p x_p^4/p^2)=o(1)\). Use geometric
Cauchy--Schwarz to remove them and pass to the polarized
direct diagonal. With \(N_0\) the two direct lengths
are at most \(\sup I+d+\epsilon<c\) in the mixed terms.
The height weights here are powers of \(H_T\) and have
the same normalization after exhaustion.

On the diagonal the terms \(p=q,\ p'=q'\) cancel
with the linear and scalar terms from the subtraction.
For \(p\ne q\), equality \(pq'=p'q\) requires
\(p=p',q=q'\). In the mixed terms with \(N_0\)
a product of two primes cannot equal a prime, and
there is no identity contribution.

Thus for the centered
part we may take as \(\mu\) in \eqref{ax28ce:overlap}
the image under \((x,y)\mapsto x-y\) of
\(xy w(\max(x,y))^2\,dx\,dy\) on \(I^2\).
This gives \(V_w\) on applying the overlap factor
and enlarging \(I\) to \([0,m]\). The two
directions of \(N_0\) have disjoint kernel supports
and give \(4d^2/3\) by Lemma~\ref{ax28ce:factor}.
This proves \eqref{ax28ga:gram}.
\end{proof}

\subsection{A singular value estimate on two triangles}
\label{ax28ga:section}
In this subsection, we use the direct mean square on the
part of the block on which the displacement is less than
\(c\). The other part will be estimated by applying
Lemma~\ref{ax28af:gram} to a product. For any kernel from
\(J_-\) to \(J_+\) denote its restrictions to \(u-v<c\)
and \(u-v>c\) by subscripts \(<,>\), respectively, with
\(u\) the output. These restrictions will occur in
Hilbert--Schmidt pairings. Set
\[
 \gamma=(4+\alpha)s+\lambda_0+f(s).
\]
Our parameters give \(1.2718<\gamma<1.2719\).

\begin{lemma}\label{ax28vh:identity}
Let \(Z\) be any Hilbert--Schmidt operator from \(L^2(J_-)\)
to a finite direct sum of copies of \(L^2(J_+)\). Split its
kernel into \(R_1=Z_>\) on \(u-v>c\) and \(R_2=Z_<\) on
\(u-v<c\), with output \(u\) and input \(v\). Put
\[
 A=Z^*Z,\qquad X=R_1^*R_1,\qquad V=R_2,\qquad D=R_1-R_2 .
\]
Then
\begin{align}
 \|A-X\|_2^2+\|V^*V\|_2^2&=2\|Z^*V\|_2^2,
                  \label{ax28vh:half}\\
 \|X\|_2^2+\|V^*V\|_2^2
 &=\tfrac12\big(\|Z^*D\|_2^2+\|DZ^*\|_2^2\big)
 \le \|Z\|_{\rm op}^2\|Z\|_2^2 .
                  \label{ax28vh:four}
\end{align}
If \(A\le U\le \gamma I_-\) with \(U\) of trace class, then
\begin{equation}\label{ax28vh:distance}
 \|U-X\|_2^2\le 2\gamma\big(\operatorname{tr}U-\|R_1\|_2^2\big).
\end{equation}
\end{lemma}
\begin{proof}
On \(v<v'\) the kernel of \(Z^*V\) at \((v,v')\)
is that of \(A-X\), since the omitted integral in \(X\)
is precisely over \(u<c+v'\). On \(v>v'\) it is that of
\(V^*V\), since \(u<c+v'\) then implies \(u<c+v\).
Each of these two self-adjoint kernels contributes half
its squared norm on its respective triangle. This proves
\eqref{ax28vh:half}.

Substitute \(A-X=Z^*V+V^*Z-V^*V\) in the cross term
of \(\|A-(A-X)\|_2^2\), using \eqref{ax28vh:half} for
the last square. The sum on the left of \eqref{ax28vh:four}
is therefore
\[
 \|A\|_2^2-4\Re\operatorname{tr}(AZ^*V)
       +2\operatorname{tr}(AV^*V)+2\|Z^*V\|_2^2 .
\]
This is the stated half sum by expanding \(D=Z-2V\).
Use \(\|D\|_2=\|Z\|_2\) for the inequality.
Finally,
\[
 \|U-X\|_2^2-\|A-X\|_2^2
   =\operatorname{tr}\big((U-A)(U+A-2X)\big)
   \le 2\gamma\operatorname{tr}(U-A)
\]
by \(U-A\ge0\), \(X\ge0\) and \(U+A\le 2\gamma I_-\).
Use \eqref{ax28vh:half} and
\(\operatorname{tr}A=\|R_1\|_2^2+\|V\|_2^2\).
\end{proof}

\subsection{Averaging simultaneous translations}\label{ax28rt:section}
In this subsection, we average the first triangle under
translation of both variables. This preserves the displacement.
For the second moment in Lemma~\ref{ax28af:gram} only the
integral of a kernel along each diagonal matters. We shall
estimate these integrals before and after averaging by one
quadratic form.

Translate \(J_+\) by \(-c\) and dilate both intervals
unitarily to \([0,1]\). Thus \(\widetilde R(r,v)=d R(c+dr,dv)\)
for a Hilbert--Schmidt operator \(R=R_>\). Define
\[
 f_r(z)=\widetilde R(r,r-z),\qquad f(z)=\int_0^1 f_r(z)\,dr,
\]
using zero extension. The support of \(f_r\) is in \([0,r]\).
Write \(X_1=R^*R\) and let \(X_2\) be the positive operator
on \(J_-\) with dilation \(F^*F\), where
\(F\varphi=\int_0^1 f(1-v)\varphi(v)\,dv\).
For a Hilbert--Schmidt kernel \(X\) on \(J_-\) put,
almost everywhere,
\[
 b_X(t)=\int_{\mathbb R}\widetilde X(v,v-t)\,dv,\qquad
                  B=b_{X_1},\quad H=b_{X_2}.
\]
If \(X\) has dilated kernel \(k(v-v')\), then
\(b_X(t)=(1-|t|)k(t)\) for \(|t|<1\).

\begin{lemma}\label{ax28rt:contraction}
For \(\mathbf B=(B,H)^t\) define
\begin{align}
 M(t)&=\begin{pmatrix}1&t-1\\t-1&2-t\end{pmatrix},
        \qquad 0\le t\le1,\notag\\
 \mathcal M(\mathbf B)&=\int_{-1}^1
     \mathbf B(t)^*M(|t|)\mathbf B(t)\frac{dt}{1-|t|}.
 \label{ax28rt:form}
\end{align}
Then
\begin{equation}\label{ax28rt:joint}
 \mathcal M(\mathbf B)\le\|X_1\|_2^2,\qquad
 \operatorname{tr}(X_1-X_2)\ge
 \int_0^d\int_0^r\frac{r-v}{d}\|R(c+r,v)\|^2\,dv\,dr .
\end{equation}
\end{lemma}
\begin{proof}
By Cauchy--Schwarz,
\(\|f(z)\|^2\le(1-z)\int_z^1\|f_r(z)\|^2\,dr\)
for \(0<z<1\). Integration gives the trace assertion.
For column functions put
\[
 [g,h](t)=\int_{\mathbb R}h(z)^*g(z+t)\,dz .
\]
We have \(B=\int_0^1[f_r,f_r]\,dr,\ H=[f,f]\).
Also \(H=\int_0^1[f_r,f]\,dr\), with
\([f_r,f](t)=0\) for \(t>r\). Hence
\begin{align*}
 \int_0^1\frac{|H(t)|^2}{1-t}\,dt+\int_{-1}^0|H(t)|^2\,dt
 &\le\int_0^1\int_{\mathbb R}|[f_r,f](t)|^2\,dt\,dr\\
 &\le\int_{\mathbb R}\widehat H(\xi)\widehat B(\xi)\,d\xi .
\end{align*}
The last inequality follows from Plancherel and
Cauchy--Schwarz in the column space. Both transforms
are nonnegative. Double this inequality, use
\(|H(t)|=|H(-t)|\) and apply Plancherel again. We obtain
\[
 \int_{-1}^1\frac{|H|^2}{1-|t|}\,dt
        \le\int_{-1}^1(2\Rea(\overline B H)-|H|^2)\,dt .
\]
Thus \(\mathcal M(\mathbf B)\le
\int_{-1}^1 |B|^2\,dt/(1-|t|)\le\|X_1\|_2^2\), the last
inequality by Cauchy--Schwarz on each diagonal.
\end{proof}

Let \(0<\theta<1\). On \(L^2[0,d]\) write
\[
 T_\theta=(1-\theta)I+\theta P_{\rm av},\qquad
 P_{\rm av}\varphi=d^{-1}\int_0^d\varphi .
\]
Here \(P_{\rm av}\) projects onto the constants. For a
Hilbert--Schmidt column operator \(\mathcal B\) from the line to \(J_+\)
put \(B_x(r)=\mathcal B(c+r,x+r)\) for \(0<r<d\) and define
\begin{equation}\label{ax28rt:long}
 \mathcal B_\theta^2=
 \int_{\mathbb R}
   \frac{\langle T_\theta^{-1}B_x,B_x\rangle_{L^2[0,d]}}{w(x+d)}\,dx .
\end{equation}
The inverse is \(I+\theta(I-P_{\rm av})/(1-\theta)\).

\begin{lemma}\label{ax28rt:translated}
Take the trimmed \(W\) and the enlarged cuts of
Lemma~\ref{ax28af:gram}. With \(X_\theta=(1-\theta)X_1+\theta X_2\),
\[
 \big|\operatorname{tr}R^*\mathcal B W\big|
 \le\tfrac12\left(\mathcal B_\theta^2+
                         \operatorname{tr}G_w X_\theta\right).
\]
\end{lemma}
\begin{proof}
For a full-line convolution \(S\) with bounded multiplier
put \(F_{S,x}(r)=(S R^*)(x+r,c+r)\), using zero extension
of \(R^*\). We have
\begin{equation}\label{ax28rt:short}
 \int_{\mathbb R}\langle T_\theta F_{S,x},F_{S,x}\rangle\,dx
                =\operatorname{tr}(\Pi_-S^*S\Pi_- X_\theta).
\end{equation}
Indeed for the identity operator on the left the result
is the term with \(X_1\). For \(P_{\rm av}\) translate each
function \(R(c+r,\cdot)^*\) by \(d-r\) to the right.
The translates are supported in \([0,d]\) and \(S\)
commutes with translations. Their integral in \(r\)
divided by \(\sqrt d\) is the kernel of \(F^*\)
transported back to \([0,d]\). This gives the term
with \(X_2\).

For \(S\Pi_-=W\) apply Cauchy--Schwarz with the positive
operator \(w(x+d)T_\theta\) to the pairing of \(F_{S,x}\)
with \(B_x\). The trace contracts a column with a linear
functional, and \(T_\theta\) commutes with conjugation.
For \(x+d\le a_i\), all \(x+r\le a_i\).
Thus \(F_{S,x}\) is unchanged if we use the enlarged
\(W_i\) in place of \(W\). In this part of the integral
replace \(W\) by \(W_i\), then extend to the line by
positivity. For the last coefficient \(b_p\) take the
whole line from the start. Summing \eqref{ax28rt:short}
with coefficients \(b_i\) proves the lemma.
\end{proof}

\subsection{The singular value criterion}\label{ax28rt:criterion}
In this subsection, we combine Lemmas~\ref{ax28vh:identity},
\ref{ax28rt:contraction} and~\ref{ax28rt:translated}.
We keep the dependence of the mean square on the displacement
within the first triangle.

For \(0\le t\le1\) set
\begin{align*}
 v_C(t)&=\frac{(1-\theta)^2(2-t)+2\theta(1-\theta)(1-t)+\theta^2}
                        {1+t-t^2},&
 v_N(t)&=\frac{2-t}{1+t-t^2},\\
 G_w^\circ(t)&=\int_{dt}^m y(y-dt)w(y)^2\,dy .
\end{align*}
Define
\begin{equation}\label{ax28rt:dual}
 R_*^2=\int_0^1(1-t)
     \left(\frac{s^2d}2 G_w^\circ(t)v_C(t)+8d^2 t v_N(t)\right)dt .
\end{equation}
Write \(\mathcal Q\) for a nonnegative continuous function
on \([0,1]\). In the next statement \(r_*\in(0,\gamma)\)
and \(\ell_0>0\). With real \(z_0,z_1\) put
\begin{align*}
 J_*&=\sqrt{\gamma r_*-z_1^2-(z_0-z_1)^2},&
 H_*&=R_*z_1/J_*,&
 D_*&=R_*(2z_1-z_0)/J_*,\\
 a_*&=sA_w/2,&
 A_*&=a_*-H_*+s\ell_0/2,&
 L_*&=2(\theta a_*-D_*)/s .
\end{align*}
Use only \(J_*>0\) and require
\((1-\theta)a_*>H_*-D_*\), \(\theta a_*>D_*>0\).
Then \(A_*,L_*>0\). Set
\[
 T_*=s\sqrt{D_-}+\frac{2d}{\sqrt3}\sqrt{2\gamma},
 \qquad F_*=\frac{R_*}{J_*}(\gamma r_*-r_*z_1).
\]

\begin{proposition}\label{ax28ga:test}
Suppose that in the successive limits we have
\begin{align}
 s^{-1}Y(I_-+N)&\simeq \mathcal B W+\mathcal D+\mathcal U+\mathcal J,
                    & [\mathcal J]_1&\le E,\notag\\
 \mathfrak m(\mathcal B_\theta^2)&\le d B_\theta,
                    &[(\mathcal B W+\mathcal D+\mathcal U)_<]_2^2&\le D_-,
 \label{ax28ga:data}
\end{align}
and for every continuous \(\phi\ge0\),
\begin{equation}\label{ax28rt:displace}
 \mathfrak m\left(\int_{u-v>c}
  \phi\left(\frac{u-v-c}{d}\right)
  \|(\mathcal D+\mathcal U)(u,v)\|^2\,du\,dv\right)
  \le d^2\int_0^1(1-t)\phi(t)\mathcal Q(t)\,dt .
\end{equation}
Use common approximants with \(W\) trimmed as in
Lemma~\ref{ax28af:gram}. Take the triangular restrictions
of the approximating products themselves. If
\begin{align}
 &\frac{s B_\theta}2+a_* r_*+s\sqrt\gamma E
             +F_*+\frac{s\ell_0r_*}2+\frac{T_*^2}{4A_*}
                       \notag\\
 &\hspace{54pt}+\frac{sd}2\int_0^1
       \frac{(1-t)\mathcal Q(t)}{\ell_0+L_*t}\,dt<r_* ,
 \label{ax28ga:criterion}
\end{align}
then the singular values \(y_i\) of \(Y\) satisfy
\begin{equation}\label{ax28ce:singval}
 \mathfrak m\left(\sum_i\min(y_i^2,\gamma)\right)<d r_* .
\end{equation}
\end{proposition}
\begin{proof}
At fixed \(I\) use \(A_w(I),C_{w,I}\) throughout the
Gram matrix calculation and take the indicated limits.
We write \(A_w,C_w\) for brevity.
Include \(a_i<x_p\le a_i+\eta_T\) in \(W_i\) when \(x_p\in I\).
The proof of \eqref{ax28ga:gram} applies with these enlarged
cuts. The scalar diagonals converge to the same integrals
by smooth majorization of the strips.

\proofstep{The test operator}
Let \(T_0\) multiply the left singular vectors of \(Y\)
by \(\min(1,\sqrt\gamma/y_i)\) for \(y_i>0\), acting
as the identity on their orthogonal complement.
Use \(\mathfrak l\) for a subsequential limit of
\(\mathcal E(\cdot)/(dN_*)\) attaining the upper limit of
\(\operatorname{tr}(Y^*T_0^2Y)=\sum_i\min(y_i^2,\gamma)\).
Pass to further subsequences as necessary.
Then
\begin{equation}\label{ax28ga:center}
 r:=\mathfrak l(\operatorname{tr}Y^*T_0^2Y)\le\gamma,\quad
 \mathfrak l(\operatorname{tr}P_-^2)=1,\quad
 \mathfrak l(\operatorname{tr}P_-C_w)\le0 .
\end{equation}
Indeed use the Fourier projection of
Section~\ref{ax28ct:finish} on \(J_-\). At fixed \(\epsilon\)
its rank divided by \(dN_*\) tends to
\((1+\epsilon)(d+\epsilon)/d\). By Lemma~\ref{ns:finite}
and the polynomial bounds for the factors, compression of
\(Y^*T_0^2Y\) and of \(P_-\) to this space has rapidly
decreasing trace norm error. In detail, write \(Q\) for
this projection. Apply the rank-one approximation on the
input side of \(B_{J-}\) and \(B_{+-}\), where \(g=s\).

This gives \(\|Y(I_--Q)\|_1=O_j(T^{-j})\) for every
\(j>0\). The proof for \(P_-\) uses \(H_T^2\) in
place of \(H_T\). Use \(0\le Y^*T_0^2Y\le\gamma I_-\),
\(\mathcal E(1)\to1\) by Lemma~\ref{ax28u:tail} and
\eqref{ax28u:weyl}, and let \(\epsilon\downarrow0\).
Since \(0\le P_-\le I_-\) and
\(\operatorname{tr}P_-=dM\int H_T^2\), Cauchy--Schwarz
on the same space gives the second assertion on exhaustion.
Finally \(G_w\ge0\) and \eqref{ax28ga:gram} give the third.

Suppose \(r\ge r_*\) and take
\[
 Z=(r_*/r) T_0^2Y,\qquad U=Z^*Y,\qquad
 R_1=Z_>,\quad R_2=Z_<,\quad X_1=R_1^*R_1 .
\]
Thus \(Z^*Z\le U\le\gamma I_-\) and
\(\mathfrak l(\operatorname{tr}U)=r_*\).
Keep \(Y,T_0,Z\) fixed when trimming \(W\). By
\eqref{ax28sc:rapid} we can choose the exponent of
the auxiliary Fourier cutoff separately for the explicit
factors of the Gram matrix. No continuity of a spectral
projection under this change is needed.

Apply Section~\ref{ax28rt:section} to \(R=R_1\) and put
\[
 h=r_*-\mathfrak l(\operatorname{tr}X_1),\quad
 \delta=\mathfrak l(\operatorname{tr}(X_1-X_2)),\quad
 q_i=\mathfrak l(\operatorname{tr}P_-X_{i+1})\quad(i=0,1).
\]
By positivity and \eqref{ax28rt:joint},
\[
 0\le q_0\le r_*-h,\qquad 0\le q_1\le r_*-h-\delta,
 \qquad \mathfrak l(\|R_2\|_2^2)\le h.
\]
By Lemma~\ref{ax28vh:identity},
\begin{equation}\label{ax28ga:triangle}
 \mathfrak l(\|X_1\|_2^2)\le\gamma r_*,\qquad
 \mathfrak l(\|U-X_1\|_2^2)\le 2\gamma h .
\end{equation}

\proofstep{The two centered integrals}
Use \(B,H\) of Lemma~\ref{ax28rt:contraction} and put
\(p_-=b_{P_-}\). We claim
\begin{equation}\label{ax28rt:center}
 \mathfrak l\left(\mathcal M
    \binom{B-q_0p_-}{H-q_1p_-}\right)
       \le\gamma r_*-q_1^2-(q_0-q_1)^2 .
\end{equation}
Indeed \(P_-\) has kernel depending only on the difference,
supported on \(|t|\le2\eta_T/d\) in the dilated coordinates.
In every term with \(p_-\) we may replace \(M(|t|)\) by \(M(0)\).
The error tends to zero by Cauchy--Schwarz, since the
eigenvalues of \(M\) are bounded away from zero
and the three squared norms with weight \((1-|t|)^{-1}\)
are bounded in normalized mean by \eqref{ax28rt:joint},
\eqref{ax28ga:triangle} and \eqref{ax28ga:center}.

The inner products with \(p_-\) for this weight give
the traces against \(P_-\). Thus centering subtracts
\((q_0,q_1)M(0)(q_0,q_1)^t=q_1^2+(q_0-q_1)^2\)
in the limit, proving \eqref{ax28rt:center}.

We deduce
\begin{equation}\label{ax28rt:pair}
 \mathfrak l\big(\operatorname{tr}
       ((s/2)C_w X_\theta-N_0X_1)\big)
       \le R_*\sqrt{\gamma r_*-q_1^2-(q_0-q_1)^2}.
\end{equation}
The kernels of \(C_w,N_0\) depend only on displacement,
since each \(W_i\) has the full output line. Write
\(c_w(t),n_0(t)\) for these kernels after dilation. We can
use the two centered integrals in the trace for an upper
bound by \eqref{ax28ga:center}, \(q_i\ge0\) and
\(\operatorname{tr}P_-N_0=0\) by kernel supports.
Apply Cauchy--Schwarz with \(M\) in \eqref{ax28rt:center}.
For
\[
 L_\theta=\begin{pmatrix}1-\theta&-1\\\theta&0\end{pmatrix},
 \qquad \mathbf k(t)=\binom{(s/2)c_w(t)}{n_0(t)}
\]
the other square is
\[
 \mathfrak l\left(\int_{-1}^1(1-|t|)
  \mathbf k(t)^* L_\theta^t M(|t|)^{-1} L_\theta
                     \mathbf k(t)\,dt\right).
\]
The two diagonal entries of the matrix between
\(\mathbf k(t)^*\) and \(\mathbf k(t)\) are
\(v_C(|t|)\) and \(v_N(|t|)\).

We bound this square by \eqref{ax28rt:dual}. To see
this, approximate the positive matrix uniformly on
\([0,1]\) by positive step matrices. The error is bounded
by the uniform error times the sum of the unweighted
squares in Lemma~\ref{ax28af:gram}. Express each constant
matrix as a sum of positive rank one matrices. Apply the
proof of that lemma to the corresponding linear
combinations on each interval of absolute displacements.

Use smooth cutoffs equal to one on a neighborhood of
the required displacements, including the central
subtraction with the value of the cutoff at zero.
The kernel support justifies the restriction. Shrink
the neighborhoods after taking the height limit.
The limiting diagonal measures after centering have no
atoms. The mixed term has no identity contribution.
Here we apply the geometric upper bound to each positive
square before separating the terms on its scalar diagonal.

Consequently the two terms in the bound are
\begin{align*}
 &\frac{s^2}{4d}\int_{[0,m]^2}(d-|x-y|)_+xy\,
        w(\max(x,y))^2 v_C(|x-y|/d)\,dx\,dy,\\
 &\frac1d\int_{-d}^d(d-|x|)4|x|v_N(|x|/d)\,dx ,
\end{align*}
where the first integrand is zero for \(|x-y|\ge d\).
In the first integral take \(y>x\), double and put
\(x=y-dt\). This proves \eqref{ax28rt:pair}.

\proofstep{The two triangles}
Pair the first line of \eqref{ax28ga:data} with \(Z\)
and take the real part of the trace. The term \(YN\)
moved to the right gives \(-\mathfrak l(\operatorname{tr}N_0U)\).
Use the whole \(Z\) on the trace norm error, with
\(\|Z\|_{\rm op}\le\sqrt\gamma\). On \(u-v<c\) pair
all three retained terms together with \(R_2\).
For the product on \(u-v>c\) apply
Lemma~\ref{ax28rt:translated} at the finite stage.
Put \(\mathcal I_+=\mathfrak l(\Rea\operatorname{tr}
 R_1^*(\mathcal D+\mathcal U))\). We obtain
\begin{align*}
 r_*\le{}&s B_\theta/2+a_*((1-\theta)q_0+\theta q_1)
          +s\sqrt{D_-h}+s\mathcal I_++s\sqrt\gamma E\\
 &+\mathfrak l\big(\operatorname{tr}
       ((s/2)C_w X_\theta-N_0X_1-N_0(U-X_1))\big).
\end{align*}
The last term with \(U-X_1\) is at most
\(2d\sqrt{2\gamma h/3}\) by \eqref{ax28ga:gram}
and \eqref{ax28ga:triangle}. Take the tangent in
\eqref{ax28rt:pair} at \(q_i=z_i\). Its upper bound is
\[
 \frac{R_*}{J_*}
 \big(\gamma r_*-(z_0-z_1)q_0-(2z_1-z_0)q_1\big).
\]
After addition of the linear term in \(a_*\), both
coefficients of \(q_i\) are positive. Substitute
\(r_*-h,r_*-h-\delta\), respectively, to get
\[
 r_*\le sB_\theta/2+a_*r_*+F_*+s\sqrt\gamma E
         +T_*\sqrt h-(a_*-H_*)h+s\mathcal I_+-sL_*\delta/2.
\]
Finally apply \(2xy\le p x^2+y^2/p\) at
\(t=(u-v-c)/d\) with \(p=\ell_0+L_*t\). By
\eqref{ax28rt:joint} and \eqref{ax28rt:displace},
\[
 2\mathcal I_+\le \ell_0(r_*-h)+L_*\delta+
             d\int_0^1\frac{(1-t)\mathcal Q(t)}{\ell_0+L_*t}\,dt .
\]
The terms in \(\delta\) cancel. Since
\(T_*\sqrt h-A_*h\le T_*^2/(4A_*)\), we have
a contradiction to \eqref{ax28ga:criterion}.
\end{proof}

\begin{corollary}\label{ns:affine}
Under the hypotheses of Proposition~\ref{ax28ga:test}, let \(B_*\) denote the left side of \eqref{ax28ga:criterion}.
If \(B_*<r_*\) and \(A_*<1\), then the mean in
\eqref{ax28ga:center} satisfies
\[
 r\le r_*-\frac{r_*-B_*}{1-A_*}.
\]
\end{corollary}
\begin{proof}
We already have \(r<r_*\). Take \(Z=T_0^2Y\) without
rescaling and put \(h=r-\mathfrak l(\operatorname{tr}X_1)\). In the preceding proof the trace of \(U\) is now
\(r\), so \(q_0\le r-h,\ q_1\le r-h-\delta\).
In \eqref{ax28rt:center} majorize \(\gamma r\) by
\(\gamma r_*\), keeping the same tangent in \eqref{ax28rt:pair}.
The two positive coefficients of \(q_0,q_1\) sum to
\(a_*-H_*\). The estimate of \(2\mathcal I_+\) has
\(\ell_0(r-h)\) in its first term. Consequently
\[
 r\le B_*-(a_*-H_*+s\ell_0/2)(r_*-r),
\]
which gives the assertion.
\end{proof}

\subsection{A joint estimate for the two triangles}\label{ns:jointsection}
In this subsection we estimate the two terms involving
\(N_0\) in Proposition~\ref{ax28ga:test} together.
We introduce a third coordinate for \(U-X_1\) and use
\eqref{ax28vh:distance} to control its square.

Use the unscaled \(Z\) and deficit \(h\) of
Corollary~\ref{ns:affine}. For \(0<\mu<1,\ \tau'>0\) put
\[
 v=\mu+\tau',\qquad \alpha'=1-\mu^2/v,\qquad
 0<k<2\alpha',\qquad \Delta(t)=\alpha'(2-t)-k(1-t)^2.
\]
Take \(\nu_0=1\) here and \(\nu_0=1/2\) in
Section~\ref{ax28vo:section}. In \eqref{ax28ga:data} read
\(Y(I_-+\nu_0N)\) in place of \(Y(I_-+N)\).
Thus after pairing with \(Z\) the coefficient of \(N_0\) is
\(\nu_0\).
Define
\begin{align*}
 V_C(t)&=\frac{(1-\theta)^2(2-t)+2\theta(1-\theta)(1-t)
                +\alpha'\theta^2/k}{\Delta(t)},\\
 V_N(t)&=\frac1v+\left(\frac{\tau'}v\right)^2
                         \frac{2-t}{\Delta(t)},\\
 R_3^2&=\int_0^1(1-t)\left(
 \frac{s^2d}2G_w^\circ(t)V_C(t)+8\nu_0^2d^2tV_N(t)\right)dt .
\end{align*}
For real \(z,z',r_0\) and \(p>0\) put
\begin{align*}
 \phi(b,c',u)&=b^2-2kc'(b-c')+2\mu b(u-b)+v(u-b)^2,\\
 (l_0,l_1,l_r)&=\tfrac12\nabla\phi(z,z',r_0),\\
 L_3'&=2(\theta a_*-p l_1)/s,\\
 A_3&=a_*+s\ell_0/2-p(l_0+l_1+\tau'\gamma),\\
 C_3&=a_*+s\ell_0/2+p(\gamma/2-l_0-l_1-l_r).
\end{align*}

\begin{lemma}\label{ns:jointbound}
Under \eqref{ax28ga:data} and \eqref{ax28rt:displace},
with the approximations of Proposition~\ref{ax28ga:test},
suppose \(p l_0<(1-\theta)a_*,\ L_3'>0,\ A_3>0,\ C_3<1\).
Then
\begin{align}
 (1-C_3)r\le{}&sB_\theta/2+s\sqrt\gamma E
 +\frac{R_3^2}{2p}+\frac p2\phi(z,z',r_0)+\frac{s^2D_-}{4A_3}
 \notag\\
 &+\frac{sd}2\int_0^1\frac{(1-t)\mathcal Q(t)}{\ell_0+L_3't}\,dt .
 \label{ns:jointineq}
\end{align}
\end{lemma}
\begin{proof}
Adjoin \(D=b_{U-X_1}\) to \(B,H\) of
Lemma~\ref{ax28rt:contraction} and replace \(M(t)\) by
\[
 M_3(t)=\begin{pmatrix}
 1&k(t-1)&\mu\\ k(t-1)&k(2-t)&0\\ \mu&0&v
 \end{pmatrix}.
\]
The Schur complement of \(v\) has leading entry \(\alpha'\)
and determinant \(k\Delta(t)>0\) by concavity and the
endpoint values. The terms involving \(H\) in the integrated
form are \(k\) times a nonpositive quantity by the proof of
Lemma~\ref{ax28rt:contraction}. The other terms are
\((1-\mu)|B|^2+\mu|B+D|^2+\tau'|D|^2\)
before integration with weight \((1-|t|)^{-1}\).
By Cauchy--Schwarz on each diagonal the mean of the form is at most
\[
 \mathfrak l\big((1-\mu)\|X_1\|_2^2+\mu\|U\|_2^2+
                         \tau'\|U-X_1\|_2^2\big)
 \le\gamma r+2\tau'\gamma h .
\]

We have \(\mathfrak l(\operatorname{tr}P_-U)=r\).
Indeed, for the input projection \(Q\) of \eqref{ax28ga:center},
\[
 \|(I_--P_-)^{1/2}U^{1/2}\|_2
 \le\sqrt{\gamma}\,\|(I_--P_-)^{1/2}Q\|_2+
                   \|Y(I_--Q)\|_2 .
\]
The first squared norm on the right is
\(\operatorname{rank}Q-\operatorname{tr}(P_-Q)\).
Both squared norms tend to zero in normalized mean on
exhausting the cutoffs, by the input estimates there.
Subtract \(p_-(q_0,q_1,r-q_0)^t\) from the three coordinates,
where \(p_-=b_{P_-}\). As in \eqref{ax28rt:center}, the
centered form has mean at most
\(\gamma r+2\tau'\gamma h-\phi(q_0,q_1,r)\).
The correction uses \(M_3(0)\) by support of \(p_-\).

The trace in \eqref{ax28rt:pair} now contains
\(-\nu_0 N_0 U\) in place of \(-N_0X_1\). For the two
kernels used there the coefficient matrix becomes
\[
 L=\begin{pmatrix}1-\theta&-1\\ \theta&0\\0&-1\end{pmatrix}
\]
with the second kernel multiplied by \(\nu_0\).
Centering gives an upper bound by \eqref{ax28ga:center}
and \(\operatorname{tr}P_-N_0=0\).
The diagonal entries of \(L^tM_3(t)^{-1}L\) are \(V_C,V_N\)
by the same Schur complement. The positive matrix approximation
and scalar diagonal calculation in the proof of \eqref{ax28rt:pair}
therefore give \(R_3^2\) as an upper bound on the dual square.
By Young's inequality the whole trace contributes at most
\[
 \frac{R_3^2}{2p}+\frac p2
 (\gamma r+2\tau'\gamma h-\phi(q_0,q_1,r)).
\]
Since \(\phi\) is the positive quadratic form induced by
\(M_3(0)\), its tangent gives
\[
 \phi(q_0,q_1,r)\ge2(l_0q_0+l_1q_1+l_r r)-\phi(z,z',r_0).
\]
After adding \(a_*((1-\theta)q_0+\theta q_1)\), use
\(q_0\le r-h,\ q_1\le r-h-\delta\).
Bound \(2\mathcal I_+\) as in Proposition~\ref{ax28ga:test}
with \(L_3'\) in place of \(L_*\). The terms in \(\delta\)
cancel. The remaining dependence on \(h\) is bounded by
\(s\sqrt{D_-h}-A_3h\le s^2D_-/(4A_3)\), proving
\eqref{ns:jointineq}.
\end{proof}

\subsection{Moving a prime divisor to the short factor}
\label{ax28gt:section}
In this subsection, we construct the operator \(\mathcal B\)
in Proposition~\ref{ax28ga:test}. In a product of two
Dirichlet polynomials the intermediate sum need not be
supported on primes. We select a prime divisor in the
coefficient of \(C\) and sum over all choices. This gives
a prime sum on the interval of integration, to which
Lemma~\ref{ax28af:gram} applies.

Put
\[
 a=1/4,\qquad \rho=d/2,\quad l=a-\rho,\qquad
 \mathbf e=\binom{\sqrt K}{0},\qquad
 \mathbf h=-8\mathbf v-2g_*\mathbf e .
\]
In this section \(a\) in the displacement integrals is
independent of the spatial weight in \(\mathcal E\).

\proofstep{The scalar diagonal}
For a list \(\vec y=(y_1,\ldots,y_j)\) of positive
displacements, let \(\zeta=\sum_i y_i\) and put
\[
 \Delta_{\vec y}F(t)=
 \sum_{I\subseteq\{1,\ldots,j\}}(-1)^{|I|}
           F\left(t+\sum_{i\in I}y_i\right).
\]
Let \(d\nu(\vec y)\) be the measure
\(\prod_i(dy_i/y_i)/j!\) on each such space, summed over
\(j\ge1\), with a unit mass at the empty list. For
\(0<\zeta<b\) we use the identity of measures
\begin{equation}\label{ax28gt:mob}
 \int_{\sum_i y_i\in d\zeta}
   \Delta_{\vec y}F(0)\Delta_{\vec y}G(0)\,d\nu
        =d\zeta\int_0^\zeta F'(u)G'(u)\,du
\end{equation}
for real \(F,G\in H^1[0,b]\), using their continuous
representatives. For smooth \(F\) use the scalar squarefree
diagonal in the proof of Lemma~\ref{ax28dg:twosigns} with
tensor \(F(u)\Phi(u+v)\), \(\Phi\in C_c^\infty((0,b))\).
Here we need only the scalar identity, available up to
\(b<1\) by taking the mutually orthogonal angular vectors.
The alternating sum is \(\Delta_{\vec y}F(0)\Phi(\zeta)\).

With a fixed positive lower bound on the \(y_i\), the prime
number theorem gives the measure above, dividing by \(j!\)
for the order of the primes. Coincidences have limiting
measure zero. Remove the lower bound by \eqref{ax28ls:remove}
and its two-variable version. The directional derivative of
the tensor is \(F'(u)\Phi(u+v)\). Testing in \(\zeta\) and
polarizing proves \eqref{ax28gt:mob} for smooth functions.

For almost every \(\zeta\) the identity holds simultaneously on
a countable rational vector space of smooth functions dense
in \(H^1[0,b]\). At each such \(\zeta\) it extends by continuity
to that Sobolev space, with values of the alternating sum
in \(L^2\) of the disjoint union of the simplices of total
displacement \(\zeta\). Uniform approximation of the functions
and passage to an almost everywhere convergent subsequence
identify the extension with the finite alternating sums.
This permits measurable families of translates depending
on \(\zeta\) and the other variables below.

Use \(P_0\) also for negative arguments and set
\begin{align*}
 P_1(y)&=d^{-1}\int_{-\rho}^{\rho}P_0(y+t)\,dt,&
 R_1^\circ(y)&=\min(1,\max(0,(a+\rho-y)/d)).
\end{align*}
Thus \(P'_1=-4R_1^\circ\), and \(P_1=P_0\) outside
\([l,a+\rho]\). We average just the translated term in
the following difference. For \(t\ge-\rho\), let
\begin{equation}\label{ax28gt:F}
 F_{\vec y}(t)=
 \frac{\Delta_{\vec y}P_0(0)-\Delta_{\vec y}P_1(t)}{\zeta+t},
                  \qquad \zeta=\sum_j y_j.
\end{equation}
For \(\zeta+t\le l\) this is zero on nonempty lists
and four on the empty list, which also specifies the
value at a zero denominator. Indeed \(\zeta\le a\)
and the two affine functions have the same slope.
For the empty list write
\(\gamma_1(t)=(1-P_1(t))/t\).

For a nonempty list \(\vec t\) of sum \(h\), write
\(\vec t^{(i)}\) for the list with \(t_i\) deleted. For
\(|\delta|\le\rho\) we have
\begin{align}
 H_\delta(u)&=(u+\delta)P_0(u)-uP_1(u+\delta),\notag\\
 \Delta_{\vec t}P_0(0)-\sum_i t_i F_{\vec t^{(i)}}(t_i+\delta)
   &=\frac{\Delta_{\vec t}H_\delta(0)}{h+\delta}.
 \label{ax28gt:all}
\end{align}
At \(h+\delta=0\) the quotient on the right is defined
by continuity to be zero. Indeed, multiply by \(h+\delta\). A subset of sum \(u\)
contributes to the sum over \(i\) with coefficient
\((h-u)P_0(u)+uP_1(u+\delta)\), apart from its sign.
Subtraction gives the identity. Both sides vanish for
\(h+\delta\le l\). The derivative \(H_\delta'\) vanishes
unless \(l\le u+\delta\le a+\rho\).
We shall use the mean of its square in
Lemma~\ref{ax28gt:transfer}.

\proofstep{The long factor}
For a squarefree \(r\) let \(\vec y\) list the displacements
of its prime divisors, so \(\zeta=x_r\). Allow \(r=1\).
For a prime \(q\) put \(z=x_q\). Define \(L_\rho\) from the
line to \(J_+\) by the kernel
\begin{equation}\label{ax28gt:operator}
 \ind_{J_+}(u)
 \sum_{\substack{q,r:\ z>m,\ z+\zeta\le c\\
                         y_i\ge\xi\ \text{for all }i}}
 \frac{z\lambda_F(q)\lambda_F(r)}{\sqrt{qr}}\,
    F_{\vec y}(u-\rho-z-\zeta)\,p_T(u-y-z-\zeta).
\end{equation}
Here \(y\) is the input and \(0<\xi<d\). The prime above
\(m\) is unique. Use \(L_\rho^{(0)},L_\rho^{(+)}\) for
the parts with \(r=1,r>1\), respectively.

The density in the middle interval is the quadratic
\[
 g_M=\xi_0g_0(m),\qquad C_g=\frac{29g_M}{50\lambda^2},
 \qquad \widetilde g(y)=g_M-C_g(y-b/2)^2 .
\]
For a prime displacement \(z>m\) in \(S_l\) multiply
the coefficient by \(p(c-z)\), where
\(p(x)=g_M-C_g(x-m)^2\). Denote this sum by \(S_l^p\).
It accounts for both orders of a short and a long prime
in Lemma~\ref{ax28ga:apply}. Put
\begin{align}
 \mathcal B_0&=\Pi_+\{2\mathbf e T_{S_l^p}
                  +\mathbf v T_{C_l}+\mathbf h T_{D_l}\},
 &\mathcal B&=\mathcal B_0+\mathbf v L_\rho .
 \label{ax28gt:long}
\end{align}

\proofstep{Order of the limits}
We use the order specified in Section~\ref{ax28ce:mean}.
At fixed \(n\) and fixed spectral weight we let the height
tend to infinity, then remove the auxiliary Fourier
approximations and shrink the strips at \(c\) for the
joint sum. These limits precede exhaustion of the spatial
and height weights. We next remove the smooth approximations
of the reciprocal factors. In Lemma~\ref{ax28gt:transfer}
take the margin \(\varepsilon=2\xi\) both in the choice of
the prime and at the upper endpoint \(M_1\). Let
\(\xi\downarrow0\) with these margins. In \eqref{ax28gt:F} and
\eqref{ax28gt:operator} we use \(P_0,P_1\) themselves at fixed \(\xi\).
The spectral set is exhausted last.

For a function of \(\delta\) write
\(\overline{V}=d^{-1}\int_{-\rho}^{\rho}V(\delta)\,d\delta\).
At fixed output \(u\in J_+\) use \(\delta=u-c-\rho\), and at
fixed input \(v\in J_-\) use \(\delta=v-\rho\).

\subsection{The mean square of the longer factor}\label{ax28rt:mean}
In this subsection, we estimate \eqref{ax28rt:long}
for the operator in \eqref{ax28gt:long}. In the coordinates
of Lemma~\ref{ax28rt:translated} the reciprocal weight
is independent of the translation variable. Only the
coefficient of the selected prime varies in that variable.

Write \(\mathbf E\) for uniform averaging in
\(t\in[-\rho,\rho]\) and put
\[
 r(x)=1/w(x+d),\quad V_0=G_1^2,\quad
 [A]_\theta^2=\mathbf E|A|^2+
           \frac{\theta}{1-\theta}\operatorname{Var} A .
\]
At displacement \(c-x\) set
\[
 z=c-x,\quad A_x(t)=\gamma_1(x+t),\quad h_0=8e-2g_*,
 \qquad H_p(x)=\|\mathbf h\|^2-4Kh_0(p(x)-g_*) .
\]
In terms with a nonempty remaining list, let \(c-u>m\)
be the displacement of its exterior prime and \(u-x\)
the sum of the list. For \(0\le x\le y\le u\le m\) define
\[
 I=\ind_{\{y-x<a\}},\qquad
 N_t=I-R_1^\circ(y+t),\qquad
 L_t=1/\max(l,u+t).
\]

\begin{lemma}\label{ax28gt:joint}
In \eqref{ax28ga:data} we may take
\begin{align}
 B_\theta={}&\int_0^m r(x)\big\{
 4V_0-4Kep(x)+4Kp(x)^2 z-H_p(x)(z-R)_+\notag\\
 &\hspace{48pt}+(2V_0-4Kep(x)z)\mathbf E A_x
                     +V_0 z[A_x]_\theta^2\big\}\,dx \notag\\
 &+16V_0\int_{0<x<y<u<m} r(x)
        \big\{(c-u)[L_tN_t]_\theta^2+2 I\mathbf E(L_tN_t)\big\}
                         \,dx\,dy\,du .
 \label{ax28gt:JB}
\end{align}
\end{lemma}
\begin{proof}
\proofstep{The upper bound on the full square}
Use output \(c+\rho+t\), input \(x+\rho+t\). In these
coordinates the kernels are sums of \(p_T(c-x-z')\)
with \(z'\) the total displacement. The coefficients
of \(\mathcal B_0\) are independent of \(t\). For \(L_\rho\),
at fixed \(\xi\) the lengths of the lists are bounded and
the coefficients in \eqref{ax28gt:F} are uniformly Lipschitz
on the required range, since the nonempty numerator vanishes
for \(\zeta+t'\le l\).

Thus the translated kernel can first
be approximated by step functions of \(t\). The squared error
in normalized mean tends to zero by the rough direct estimate
at each output. Indeed the sum of the reciprocal weights of
the lists is bounded at fixed \(\xi\) by the prime number
theorem. The operator \(T_\theta^{-1}\) is bounded.

For every step approximation take the positive square
with \(T_\theta^{-1}\) before using any mean value estimate.
By taking its matrix square root on the step space, it
suffices to use the direct bound for each resulting sum.
Apply Plancherel in \(x\) with height weight \(H_T^2/2\)
as in \eqref{ax28ce:side}, first using smooth upper
cutoffs in \(z'\) on each weight interval. These give
the required restrictions by kernel support, as in
Lemma~\ref{ax28ce:local}.

Below \(c\) apply
Lemma~\ref{ax28dg:twosigns}, with the additional
coefficients of \eqref{ax28gt:operator} at fixed \(\xi\).
The limiting mass of a strip at \(c\) tends to zero for
these coefficients by integration over the prime above
\(m\). On this strip use \eqref{ax28tri:rough} for the
added coefficients of bounded length at fixed \(\xi\),
and Lemma~\ref{ax28ce:local} for the other terms.

Remove the strip by the triangle inequality before
estimating the remaining positive form.
The same argument allows the cutoffs at the ends of the
steps to shrink, since the displacement measures have
no atoms. The scalar diagonal therefore has \(x=c-z'\)
and the weight \(r(x)\). The factor \(d\) in
\eqref{ax28ga:data} comes from the output interval.

On this diagonal we may use the actual coefficients
depending on \(t\). To remove \(\xi\) after the reciprocal
approximations, apply \eqref{ax28gt:mob} to their squares.
The derivative of each translated difference on the
remaining list is bounded by \(4/l\) after division,
and vanishes on the part where the denominator is below
\(l\). Thus exhaustion of the lists gives convergence
in the scalar mean square, also after the bounded operator
on the output. Cauchy--Schwarz gives convergence of the
pairings. In particular we need no arithmetic identity for
a mixed term alone.

\proofstep{The two contributions}
With \(L_\rho^{(+)}\) omitted the vector coefficient
of \(S_l\) is \(2p(x)\mathbf e+A_x(t)\mathbf v\).
In the pairing with \(D_l\) we have \(z>R\),
so \(x+t\le a-d+\rho=l\), \(A_x(t)=4\).
By \eqref{ax28ce:matrix} the terms with \(D_l\) then give
\[
 (z-R)_+\{\|\mathbf h\|^2+
       2\mathbf h^t(2p(x)\mathbf e+8\mathbf v)\}
             =-H_p(x)(z-R)_+ .
\]
The other entries of the same matrix give the rest of
the first integral in \eqref{ax28gt:JB}.

For \(L_\rho^{(+)}\) fix \(c-u\) and use the derivative
variable \(v\in(0,u-x)\) of \eqref{ax28gt:mob}. Set
\(y=v+x\). The negative derivative of the selected
coefficient on the remaining list is \(4L_tN_t\).
In fact the second argument in \eqref{ax28gt:F}
is \(x+t\), and \(u+t\le l\) implies \(N_t=0\).
The exterior prime gives \((c-u)\,du\) in the square.
In a pairing it gives \(du\). Since \(c-u>a\)
and \(u-x<R\), the corresponding coefficients of
\(C_l,D_l\) are
\[
 \Delta_{\vec y}P_0(0),\qquad
 \Delta_{\vec y}\big((c-x-R-\,\cdot\,)_+\big)(0).
\]
Their negative derivatives in \(v\) are \(4I\)
and \(\ind_{\{y<c-R\}}\), respectively. On \(y<c-R=a-d\)
we have \(I=R_1^\circ(y+t)=1\), so the second pairing
vanishes. There is no prime term on a nonempty remaining
list. This proves the second integral of \eqref{ax28gt:JB}.
\end{proof}

To bound the two integrals by integrals in one variable, put
\[
 W_0^\circ(y)=\int_0^y r(x)\,dx,\qquad
 W_1^\circ(y)=W_0^\circ(y)-W_0^\circ((y-a)_+),\qquad
 F_1(u)=\int_a^u W_1^\circ(y)\,dy .
\]
Both \(W_i^\circ\) are nondecreasing. Write
\(W_a=W_0^\circ(a),\ W_e=W_0^\circ(a+d)\) and
\(\eta=d^2 r(d)/2\). For \(a-d\le u\le m\) let
\begin{align*}
 D(u)&=r(u)(u^2-(a-d)^2)/2,&
 j(u)&=1/\max(l,u-\rho),\\
 M(u)&=W_e((u-a)_++d/6).
\end{align*}
Define
\begin{align}
 J_1(u)&=
 \begin{cases}
 M(u)/l,&u<a+d,\\
 u F_1(u)/(u^2-\rho^2),&u\ge a+d,
 \end{cases}\notag\\
 J_2(u)&=
 \begin{cases}
 (M(u)+\eta)/l^2,&u<a+d,\\
 (F_1(u)-dW_a/6+\eta)/(u^2-\rho^2),&u\ge a+d .
 \end{cases}
 \label{ax28rt:J}
\end{align}

\begin{lemma}\label{ax28gt:weighted}
An upper bound for \eqref{ax28gt:JB} is
\begin{equation}\label{ax28gt:weightedbound}
       B^{(0)}+B^{(1)}+\frac{\theta}{1-\theta}V_B .
\end{equation}
Here \(B^{(0)}\) is the first integral with
\(\mathbf E A_x,[A_x]_\theta^2\) replaced respectively by
\[
 (4,16)\quad (x\le a),\qquad
 \left(\min\left(4,\frac{x}{x^2-\rho^2}\right),
       \min\left(16,\frac{1}{x^2-\rho^2}\right)\right)\quad(x>a).
\]
The other two quantities are
\begin{align*}
 B^{(1)}&=16V_0\int_{a-d}^m\big((c-u)J_2(u)+2J_1(u)\big)\,du,\\
 V_B&=V_0\int_{a-d}^m(c-u)
 \left\{\frac{d^2 r(u) j(u)^4}{12}+
 16\left(\frac{dW_e j(u)^2}{15}
      +\frac{d^2j(u)^4D(u)}{12}\right)\right\}du .
\end{align*}
\end{lemma}
\begin{proof}
First consider the terms without the additional variances.
The coefficient \(2V_0-4Kep(x)z\) is positive, since
\(2V_0>4Keg_Mc\). We have \(0<\gamma_1(H)\le4\) and
\(\gamma_1(H)\le1/H\) for \(H>0\), by convexity and
\(P_1\ge0\). For \(x>a\) use
\[
 \mathbf E(x+t)^{-2}=\frac1{x^2-\rho^2},\qquad
 \mathbf E(x+t)^{-1}\le\frac{x}{x^2-\rho^2}
\]
by integration and pairing \(t,-t\).
This gives \(B^{(0)}\).

For the second integral put \(\Psi_t(y)=1-R_1^\circ(y+t)\).
The integrand vanishes for \(u<a-d\). At \(y\le u\),
integration over \(0<x<y\) with \(I=1\) gives weight
\(W_1^\circ(y)\). For \(I=0\) there is only the square,
and it vanishes unless \(a\le y\le a+d\). Its contribution
before the factor \(L_t^2\) is bounded by
\(\int_a^{a+d}W_0^\circ(y-a)\,dy\le\eta\).

For \(i=1,2\), if \(u<a+d\), then
\[
 \mathbf E\int_0^u W_1^\circ(y)\Psi_t(y)^i\,dy
 \le W_e\,\mathbf E (u-a+t+t')_+\le M(u)
\]
with \(t'\) an independent copy of \(t\). Indeed
\(\Psi_t(y)=\mathbf E_{t'}\ind_{\{y+t+t'>a\}}\)
and \(\mathbf E(t+t')_+=d/6\).
For \(u\ge a+d\) we have
\[
 \int_0^u W_1^\circ(y)\Psi_t(y)^i\,dy
 \le F_1(u)+W_a(t-c_i),\qquad c_1=0,\quad c_2=d/6 .
\]
To see this, subtract the integral with \(\ind_{\{y>a\}}\)
in place of \(\Psi_t^i\). The difference in the functions
is nonnegative to the left of \(a\) and nonpositive to
the right. Replace \(W_1^\circ(y)\) by \(W_a\) for
an upper bound. The integral of the difference is \(t\)
for \(i=1\), and \(\int\Psi_t(1-\Psi_t)=d/6\)
over the linear transition. Multiply by \(L_t^i\) and
average. The term \(tL_t^i\) has nonpositive mean.
As \(F_1(u)\ge d W_a\) for \(u\ge a+d\), the two
bounds for the reciprocals now give \eqref{ax28rt:J}.
This proves the bound by \(B^{(1)}\).

\proofstep{The variance}
On \(l<H<a+\rho\),
\[
 \gamma_1(H)=4-\frac{2(H-l)^2}{dH},\qquad
 \gamma_1'(H)=-\frac2d(1-l^2/H^2).
\]
The derivative agrees at both endpoints with that of
the adjoining expression. Thus \(A_u\) is constant for
\(u<a-d\) and otherwise has Lipschitz constant at most
\(j(u)^2\). This gives the first term of \(V_B\)
by \(\operatorname{Var}t=d^2/12\).

For the other variance use
\(2\operatorname{Var}(L_t N_t)=
\mathbf E|L_t N_t-L_{t'}N_{t'}|^2\).
By symmetry suppose \(t\ge t'\) and write the difference as
\[
 L_t(N_t-N_{t'})+(L_t-L_{t'})N_{t'} .
\]
The first summand is nonnegative and independent of \(x\),
while \(L_t\le L_{t'}\). The mixed term is nonpositive after
integration in \(x\), since
\[
 \int_0^y r(x)N_{t'}\,dx
 =W_0^\circ(y)\Psi_{t'}(y)-W_0^\circ((y-a)_+)\ge0 .
\]
Indeed, for \(y>a\), monotonicity of \(r\) gives
\(W_0^\circ(y-a)/W_0^\circ(y)\le(y-a)/y
\le\min(1,(y-a)/d)\le\Psi_{t'}(y)\).
Thus we may add the estimates for the two squares.
The difference of the two \(N_t\)'s is supported on
\(|y-a|\le d\), where the integral of the weight
in \(x\) is at most \(W_e\). For \(q=|t-t'|\le d\),
\[
 \int_{\mathbb R}|R_1^\circ(y+t)-R_1^\circ(y+t')|^2\,dy
            =q^2/d-q^3/(3d^2).
\]
Indeed the difference has modulus \(q/d\) on an interval
of length \(d-q\) and varies linearly to zero on two
intervals of length \(q\). Half the mean of this integral
is \(d/15\), since \(\mathbf E q^2=d^2/6,\ \mathbf E q^3=d^3/10\).
For the other term use \(|L_t-L_{t'}|\le qj(u)^2\),
\(|N_{t'}|\le1\) and
\(\int_{a-d}^u W_0^\circ(y)\,dy\le D(u)\).
This gives the second term of \(V_B\).
\end{proof}

\subsection{The product with the selected prime}\label{ax28gt:product}
In this subsection, we apply the identity \eqref{ax28gt:all}
to the second factor of \(\Pi_+S_l C\Pi_-\) in
Lemma~\ref{ax28ce:factor}. We place a prime on the right
and move the remaining factors to the left. Its coefficient
depends on the output point. The estimate of the resulting
error uses the derivative in \eqref{ax28gt:der}.

Let \(M_1=m+d\) and let \(C'\) be the part of \(C\) with
\(x_r\le M_1\), omitting prime indices with \(x_p>m\).
For the product estimate set
\(J_0=1/l-1/(m+\rho)\), \(U_0=d/6+8d^3/45\) and
\(U_2=(U_0+4d^2/45)J_0\). Put \(p=x(1-x)\) and
\begin{align*}
 D_d(x)&=p(1+2d(1-2x))^2+4d^2p^2/3,\\
 B_d(x)&=x(1-x)^2(4-x+4d(1-4x+x^2))/6 .
\end{align*}
For \(l\le H\le m+\rho\) write
\begin{align*}
 Z(H)&=\frac1d\int_{-\rho}^{\rho}
           \frac{((c+t-H)^2-m^2)_+}{2}\,dt,\\
 S(H)&=\frac85d^3+d\int_{(a+\rho-H)_+/d}^1
               (D_d(x)+8d B_d(x))\,dx,\\
 V(H)&=2(H-m+\rho)_+^4/(3md).
\end{align*}
Divide each of \([l,a+\rho]\), \([a+\rho,m-\rho]\),
\([m-\rho,m+\rho]\) into \(128\) equal parts to obtain
\(\mathcal P\). Let \(\mathcal Q\) consist of \(128\) equal
parts of \([0,1]\). With \(R(u)=12(u^3/3-u^2/2+u/3)\), put
\begin{align}
 E_t&=\sum_{[i,j]\in\mathcal P}\!
 \sqrt{(Z(i)-Z(j))\big(S(j)(1/i-1/j)+V(j)-V(i)\big)}
 \notag\\
 &\quad+d^2\sum_{[i,j]\in\mathcal Q}
 \sqrt{(R(j)-R(i))(j^3-i^3)/6}.
 \label{ax28gt:transferbound}
\end{align}

\begin{lemma}\label{ax28gt:transfer}
One has
\begin{equation}\label{ax28gt:error}
        [\Pi_+T_{S_l}T_{C'}\Pi_--L_\rho W]_1\le E_t .
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{The short index}
First retain only squarefree indices of \(C'\) with all
prime displacements at least \(\xi\), keeping the smooth
functions of Section~\ref{ax28ce:mean}. On subtracting
the retained sum by Lemma~\ref{ax28dg:twosigns} the
upper diagonal for the difference equals the full scalar
diagonal minus the retained one. Use the sharp cuts of
Lemma~\ref{ax28ce:local}. At fixed \(\xi\) the retained
diagonal converges to the integral over the finite lists
with entries at least \(\xi\).

On these lists the
replacement of the smooth function by \(P_0\) gives
vanishing additional squared error by uniform convergence
and the bound on the number of prime divisors. The full
diagonal converges by convergence of the first derivatives
in \(L^2\), with the contribution of the omitted prime
indices subtracted. By \eqref{ax28gt:mob} the difference
of the two diagonals tends to zero as \(\xi\downarrow0\).

We may restore primes below \(\xi\) using their bounded
multiplier \(\gamma_1\). All changes in the product are
controlled by \([AB]_1\le[A]_2[B]_2\) and
\([\Pi_+T_{S_l}]_2<\infty\).
For the composite indices enlarge \(M_1\) to
\(M_1+\varepsilon\), \(0<\varepsilon<d\), with an error
tending to zero by Lemma~\ref{ax28ce:local}. We state
the bounds after \(\varepsilon\downarrow0\).

For a short list of sum \(h\) at input \(v=\rho+\delta\)
replace the coefficient of \(C'\) by
\[
         \sum_{i}t_i F_{\vec t^{(i)}}(t_i+\delta),
\]
where \(t_i\le m\), and if the remaining list is
nonempty require \(t_i+v>d\). Initially impose
\(t_i+v>d+\varepsilon\) in this case, with
\(0<\xi<d/2\) and \(\varepsilon=2\xi\). Since
\(v\le d\), every such mark satisfies \(t_i>\xi\). A coefficient
\(b_r(v)\) at a short index \(r\) gives the kernel
\[
 \ind_{J_-}(v)\frac{\lambda_F(r)}{\sqrt r}
                         b_r(v)\,p_T(y-v-x_r).
\]
Here \(y\) is the intermediate point before the exterior
prime. At fixed \(v\) we may apply Plancherel and the
direct estimate to the difference before multiplication
by \(\Pi_+T_{S_l}\).

\proofstep{The common interval}
Put \(H=h+\delta\). By support, \(H=y-\rho+O(\eta_T)\).
There is no difference for \(H\le l\), since \(h\le a\),
the functions in the alternating sums are affine, and
the single prime has coefficient \(4h\) in both sums.
Also the exterior prime exceeds \(m\) in displacement.
We can therefore restrict to
\[
                     l\le H\le m+\rho .
\]
For precision, first use fixed neighborhoods of this
interval. At fixed cutoffs the short sums have bounded
coefficients, boundedly many splittings and bounded
reciprocal mass. The rough upper bound permits integration
in \(v\) after the height limit. The limiting displacement
measures have no atoms at the ends. Use smooth majorants
in \(h+\delta\) as in \eqref{ax28ce:overlap} and then
shrink the neighborhoods. Insert the indicators of
\(y-\rho\in[i,j]\) at the intermediate point and apply the
product inequality on each part, ignoring shared endpoints
of measure zero. The same limiting argument applies to all
these fixed cuts. For the exterior prime, the displacement
at output \(c+\rho+t\) is \(c+t-H\), so its squared bound
on this part is \(Z(i)-Z(j)\). We shall prove that the
squared short difference has density at most
\[
 S(H)/H^2+V'(H).
\]
At each \(H\) in this interval all inputs occur
in the upper integral, since \(a-d\le h\le m+d\).

First consider a short index with a prime of displacement
\(q>m\). This index is composite. The remaining displacement
\(h-q=H-\delta-q<\rho-\delta=d-v\), so no mark is allowed. Subsets
containing that prime have zero value in the alternating
sum for \(C'\), and \(P_0\) is affine on the other
subsets. A nonzero coefficient thus requires exactly
one other prime and equals \(4(h-q)\).
The squared density is bounded by
\[
 16\int_m^h\frac{h-q}{q}\,dq\le \frac8m(h-m)^2
                       \qquad (h>m).
\]
There is only one prime above \(m\). At fixed \(H\),
averaging gives \(8(H-m+\rho)_+^3/(3md)\), whose
primitive vanishing at \(l\) is \(V(H)\).

\proofstep{The full sum and the small primes}
On the other lists the error before division by \(H\)
is the sum of
\[
 \Delta_{\vec t}H_\delta(0),\qquad
 \sum_{i:\ t_i+v\le d}t_i\Delta_{\vec t^{(i)}}
                   \big(P_0-P_1(\,\cdot\,+t_i+\delta)\big)(0).
\]
Here \(h\ge a-d>4d\). At fixed \(\xi\) use \(d+2\xi\)
in the condition on the omitted prime. Enlarge the integral
of the nonnegative square to all lists of total \(h\),
including those with entries below \(\xi\), before expanding.
The extra terms are defined by the same alternating sums.
We give the pairings at their limits as \(\xi\downarrow0\).

For the first term use \eqref{ax28gt:mob}. Put
\[
 x=(a+\rho-u-\delta)/d,\qquad t=(\rho-\delta)/d,\qquad
 I_x(t)=\ind_{\{t<x\}} .
\]
For \(0\le x,t\le1\), we have \(u=a+d(t-x)\)
and \(P_1(u+\delta)=2dx^2\), whence
\begin{align}
 H_\delta'(u)&=A(x,t):=x-I_x(t)+dL(x,t),\notag\\
 L(x,t)&=(8x-2-4t)I_x(t)+4tx-6x^2 .
 \label{ax28gt:der}
\end{align}
Set \(A=0\) for \(x\notin[0,1]\). Integration gives
\(\int_0^1 A(x,t)\,dt=0\). Also, over \([0,1]^2\),
\begin{align*}
 \int(x-I_x)^2&=1/6,& \int L^2&=8/45,\\
 \int(x-I_x)L&=0,&\int t(x-I_x)L&=-1/45 .
\end{align*}
For example, integrating \(L^2\) in \(t\) gives
\(4x(1-x)(1-2x)^2+4x^2(1-x)^2/3\).
Under reflection in both variables \(L\) is unchanged
and \(x-I_x\) changes sign almost everywhere. Thus
\[
 d\int A^2=U_0,\qquad d\int 2(1-t)A^2=U_0+4d^2/45 .
\]
These bound the average of \(\int_0^h |H_\delta'|^2\)
at fixed \(H\), for the uniform input and for density
\(2v/d^2\), respectively. We use the latter in
Lemma~\ref{ax28ga:apply}.

For the uniform input retain \(u\le h=H-\delta\), or
\(x\ge(a+\rho-H)/d\). Since
\(\int_0^1(x-I_x)L\,dt=2x(1-x)(1-2x)\),
we have \(\int_0^1 A(x,t)^2\,dt=D_d(x)\).
Thus the first square contributes the integral of \(D_d\)
in \(S(H)\).

For an omitted prime of displacement \(q\) put
\(G_q(u)=P_0'(u)-P_1'(u+q+\delta)\).
Extraction of one mark gives measure \(q\,dq\)
in the square with equal marks. This follows from
\(j/j!=1/(j-1)!\) for a list of length \(j\). By
\eqref{ax28gt:mob} we may enlarge the integration in \(u\)
to the real line. For a bounded random shift \(V\) with independent
copy \(V'\), put \(I(u)=\ind_{\{u<a\}}\). Then
\begin{equation}\label{ns:steps}
 \int_{\mathbb R}|I(u)-\mathbf E I(u+V)|^2\,du
 =\mathbf E|V|-\tfrac12\mathbf E|V-V'| .
\end{equation}
Indeed, subtract the integrated variance from the mean
squared difference and use the length of the interval
between the two jumps. With \(\delta\) fixed, take
\(V=q+\delta+t'\), where \(t'\) is uniform on \([-\rho,\rho]\).
The variance term is \(d/6\). Write \(q=dz\). The mark is
omitted for \(z\le t\le1\), and \(V\) is then uniform on
\(d[z-t,1+z-t]\). Thus the equal marks contribute at most
\[
 16d^3\int_0^1 z\int_z^1
 \left((t-z)^2-(t-z)+\tfrac13\right)\,dt\,dz
 =22d^3/45 .
\]
For distinct marks \(q,z\) the ordered choices give
measure \(dq\,dz\), and the remaining list is nonempty.
With \(\Delta_z F(u)=F(u)-F(u+z)\), the integral is
\[
 \int_0^{h-q-z}\Delta_z G_q(u)\,\Delta_q G_z(u)\,du .
\]
Bound the product by half the sum of the squares,
extend each square to the real line and use symmetry.
Put \(w=z/d\), \(\beta=t-q/d\), so \(0\le w,\beta\le t\).
After rescaling by \(d\), the first factor divided by \(-4\)
is the difference between an interval indicator of length \(w\)
and its average translate by \(V\) uniform on \([-\beta,1-\beta]\).
By the lengths of the intersections, its squared integral is
\begin{align*}
 &2\mathbf E\min(w,|V|)-\mathbf E\min(w,|V-V'|)\\
 &\qquad=w-w^2-w^3/3+(w-\beta)_+^2+(w+\beta-1)_+^2 .
\end{align*}
Indeed, integrate \((w-|V|)_+\) on the stated interval and
\((w-|V-V'|)_+\) against the triangular density.
Integration in \(w,\beta,t\) now gives at most
\[
 16d^3\int_0^1\left[t(t^2/2-t^3/3-t^4/12)
 +t^4/12+(2t-1)_+^4/12\right]dt=10d^3/9 .
\]
Together the two contributions give at most \(8d^3/5\).
For absolute convergence before pairing use Cauchy--Schwarz
on the remaining lists with squared integrals bounded
by \(32z,32q\). The same argument with the first square
justifies the following mixed term.

\proofstep{The pairing with the omitted primes}
At fixed \(H,q\), use \eqref{ax28gt:mob} on the remaining
list to get the integral
\[
 \int_0^{h-q}\Delta_q H_\delta'(u)\,G_q(u)\,du .
\]
Put \(z=q/d\), \(y=x-z\) and \([y]_0^1=\max(0,\min(y,1))\).
For \(z\le t\le1\) the integrand divided by four is
\[
 B=(A(x,t)-A(y,t))([y]_0^1-I_x(t)).
\]
It vanishes for \(y\le0\) since \(x\le z\le t\), and for
\(y\ge1\) almost everywhere. By \eqref{ax28gt:der},
\[
 A(w,t)=
 \begin{cases}
 w(1+d(4t-6w)),&0\le w\le t,\\
 -(1-w)(1+d(2-6w+4t)),&t<w\le1 .
 \end{cases}
\]
The condition \(u\le h-q\) becomes \(y\ge(a+\rho-H)/d\),
independent of \(t,z\), and \(u\ge0\) holds throughout
\(0\le y,z\le1\) since \(a>2d\). We can therefore retain
the signed integral. Put \(F_w=1+d(2-6w+2z)\). For
\(0\le w\le1\), integrating the two branches yields
\[
 \int_z^1 A(w,t)\,dt=(\min(w,z)-wz)F_w .
\]
Write \(y-I_x(t)=y-1+\ind_{\{t\ge x\}}\). When \(x\le1\),
the integral of \(A(x,t)-A(y,t)\) from \(x\) to \(1\) is
\(z(1-x)(1+d(2-4x-6y))\). Using \(A(x,t)=0\) for \(x>1\)
gives in both cases
\begin{align*}
 \int_z^1 B\,dt
 &=(1-y)(\min(y,z)-yz)F_y\\
 &\quad+yz(1-y-z)_+(1-d(2+6y+4z)).
\end{align*}
Both summands are nonnegative. Integrating the first in
\(z\) on \([0,y]\) and \([y,1]\), and the second on
\([0,1-y]\), gives \(\int_0^1\int_z^1B\,dt\,dz=B_d(y)\).
Since \(|du\,dq|=d^2\,dy\,dz\), twice the pairing gives
the term \(8d^2\int B_d\) in \(S(H)\).
In particular \(S\) is increasing, and on each part
\[
 \int_i^j(S(H)/H^2+V'(H))\,dH
 \le S(j)(1/i-1/j)+V(j)-V(i).
\]
To justify this limit, each omitted prime has displacement
at most \(d+2\xi<2d\), so even two omitted primes leave a
nonempty list. The equal-mark integral is bounded by a
constant times \(dq\,q d\) by \eqref{ns:steps}.
For distinct marks Cauchy--Schwarz gives a bound
\(32\sqrt{qz}\,dq\,dz\) before averaging. For the mixed term
the two derivatives are bounded and the integration ranges
are bounded, with \(H\ge l>0\). The cutoff boundaries have
measure zero. Dominated convergence therefore applies as
\(\varepsilon=2\xi\downarrow0\). By the product inequality the total error
thus far is at most the first sum in \eqref{ax28gt:transferbound}.

\proofstep{The two factorizations of the kernel}
We justify the rearrangement at fixed \(\xi,\varepsilon\).
For a mark \(t=x_p\), exterior prime \(z=x_q\) and remaining
list \(\vec y\) of sum \(\zeta\), write
\[
                 r'=u-v-z-\zeta-t,\qquad u\in J_+,\quad v\in J_- .
\]
Only \(|r'|\le2\eta_T\) occurs. For a nonempty remaining
list, \(t+v>d+\varepsilon\) and \(z>m\) imply
\(z+\zeta\le c+d-v-t+2\eta_T<c\) and \(\zeta+t\le m+d+\varepsilon\) whenever
the kernel can be nonzero, for all sufficiently large \(T\).
Thus either restriction can be imposed or dropped without
altering that kernel. The large prime cannot occur in
the remaining list. We may now include coincidences of the
mark with a prime of that list. In the short factor, at
fixed input, the repeated indices have boundedly many
splittings, and the squared coefficient sum with reciprocal
weights is
\[
             O_\xi\left(\sum_{x_p\ge\xi}p^{-2}\right)=o(1).
\]
Indeed the other prime sums are bounded by fixed powers
of \(\sum_{\xi\le x_p\le c}1/p\). Apply \eqref{ax28tri:rough}
to the short polynomial using \(H_{pr}=H_pH_r\) for the
Hecke products, then use the product inequality. For an
empty remaining list the restrictions are already separate.

We claim that in the resulting sum of kernels one can
replace
\[
 F_{\vec y}(t+v-\rho)(p_T*p_T)(r')
 \quad\text{by}\quad
 F_{\vec y}(u-\rho-z-\zeta)(p_T*p_T)(r')
\]
with vanishing \([\,\cdot\,]_1\) error. The arguments
differ by \(r'\). At fixed \(\xi\) the list lengths are
bounded and the functions \eqref{ax28gt:F} are uniformly
bounded and Lipschitz on the required compact interval.
For nonempty lists the denominator on the nonzero part is
at least \(l\). Extend the functions continuously to a
common larger period with bounded Lipschitz constants, for
instance by linear interpolation across the added interval.

The Fej\'er sums approximate them uniformly in all lists
at fixed \(\xi\). The error on the first side is bounded
by applying the rough estimate at each input to the short
factor, and on the second side at each output to the long
factor. In both cases the other factor is a prime sum.
The normalized squared bounds for the errors in the factors
are \(O_\xi(\epsilon_0^2)\) for uniform approximation error
\(\epsilon_0\), by the bounded number of splittings and the
reciprocal prime sums above. For the empty list use
\(\sum_{x_p\le m}x_p^2/p=O(1)\). These estimates also
justify the approximation with the coincidences included.

For a single frequency \(k\), the coefficient of the
Fourier polynomial depends only on the remaining list.
Include it in the long index \(qr\). For a nonempty list
retain \(\ind_{\{t+v>d+\varepsilon\}}\) in the right prime
kernel throughout. At each input this restricts its diagonal
sum to a subinterval. Apart from separate
modulations of the input and the marked prime, the difference
kernel is
\[
 (e^{\mathrm i k r'}-1)(p_T*p_T)(r')
       =(p_{T,k}*p_{T,k}-p_T*p_T)(r'),\qquad
 p_{T,k}(y)=e^{\mathrm i k y}p_T(y).
\]
Expand the difference using \(p_{T,k}-p_T\) in one factor
at a time. Its squared \(L^2\) norm divided by \(N_*\) is
\(O_{k,H}(M^{-2})\) by
\(|e^{\mathrm i k y}-1|\le |ky|\) and the uniform Schwartz
bounds of Section~\ref{ax28ct:prime}. The support has not
increased, so the normalized Gram matrices of the corresponding
factors satisfy \eqref{ax28tri:hyp} and their diagonal
sums tend to zero.

The other factor has bounded normalized
mean squared norm. The product inequality and
\eqref{ax28tri:rough} give a vanishing error for each mode.
Pass first to the height limit for the finite polynomial
and then let \(\epsilon_0\downarrow0\). This proves the claim.

Since the intermediate integration is on the full line,
the new kernel is exactly that of
\[
 L_\rho^{(0)}W+L_\rho^{(+)}W_\varepsilon .
\]
Here \(W_\varepsilon\) is \(W\) with the sum at input \(v\)
restricted to \(x_p+v>d+\varepsilon\).
To restore the omitted terms in the second summand,
restrict the intermediate point to \([0,d+\varepsilon+\eta_T]\)
by support. For the left factor use the calculation
of Lemma~\ref{ax28gt:joint} for \(L_\rho^{(+)}\) alone,
with unit weight. For fixed output shift \(t\) the variables
\[
 (H,y)=(u+t,u-\zeta+\rho+t)
\]
have absolute Jacobian one in \((u,\zeta)\), where
\(c-u\) is the prime displacement and \(\zeta\) the
sum on the remaining list. At intermediate point \(y\) the integral
of the squared numerator derivative over the remaining
list is bounded by
\[
 16\int_{\mathbb R}\left|\ind_{\{v<a\}}
                 -R_1^\circ(v+y-\rho)\right|^2\,dv
                 =16\left(\mathbf E_{t'}|y-\rho+t'|-d/6\right)
\]
by \eqref{ns:steps}. Here \(t'\) is a fresh uniform translate. For the
exterior prime the squared mass after division
is bounded by
\[
 \int_l^{m+\rho}\frac{c+\rho-H}{H^2}\,dH
       =(c+\rho)J_0-\log((m+\rho)/l)<3/4 .
\]
Indeed \(H=u+t\) in the coordinates of that lemma.
For the numerical inequality use
\(\log x\ge2(x-1)/(x+1)\) for \(x\ge1\).
Again split the product, now at \(y/d\in[i,j]\in\mathcal Q\).
The part beyond \(d\) vanishes on removing the auxiliary cuts
by absolute continuity. For \(0\le u\le1\),
\(\mathbf E_{t'}|du-\rho+t'|-d/6=d(u^2-u+1/3)\).
Thus the limiting squared bound on this part for the left
factor is \(d^2(R(j)-R(i))\). For the omitted prime it is
\[
 \frac1d\int_{di}^{dj}\int_0^y(y-v)\,dv\,dy=d^2(j^3-i^3)/6 .
\]
Here we first let \(T\to\infty\), then remove the auxiliary cuts.
Taking products and summing gives the second sum in
\eqref{ax28gt:transferbound}.
This proves \eqref{ax28gt:error}.
\end{proof}

\subsection{The estimates on the two triangles}\label{ax28ga:estimates}
In this subsection, we complete the factorization in
Proposition~\ref{ax28ga:test}. The identities of
Lemma~\ref{ax28ce:factor} lead to cancellations in the
scalar diagonal when \(u-v<c\). For \(u-v>c\) only
the two tensors in that lemma occur in
\eqref{ax28rt:displace}.

Use \(\mathcal B\) in \eqref{ax28gt:long} and put
\begin{align*}
 \mathcal D&=-\mathbf v D_1+\mathbf h D_2,\qquad
 \mathcal U=\Pi_+ S_s(\mathbf v C_s+g_M\mathbf e S_s)\Pi_-,\\
 \chi_h&=\|\mathbf h\|^2+8\mathbf v^t\mathbf h,\qquad
 Q_D(x)=G_1^2(4x^2+1/12)+\chi_h(x-R)^3/3 .
\end{align*}
Take
\begin{equation}\label{ax28ga:D}
 \mathcal Q(t)=Q_D(c+dt),\qquad
 D_-=\frac d2\left\{G_1^2c+
   \left(2g_M\sqrt{K c^3/12}+G_1\sqrt{(c-a+d)U_2}\right)^2\right\}.
\end{equation}
Write \(g_d=\xi_0g_0(0)\), \(g_1=1.38\,\xi_0\)
and put
\[
 A_s=m^2/2,\qquad B_s=3A_s,\qquad Z_2=7m^4/12,\qquad
 U_e=\sqrt{2c}\,d^{3/2}/5.
\]
Put \(f_\ell(t)=\|\mathbf v+t g_M\mathbf e\|^2/t\) and
\[
 J_\ell=(m+d/4)f_\ell(m)+(m/4+3d/64)(f_\ell(m+d)-f_\ell(m)).
\]
Set
\[
 L_g=c-d/4,\qquad
 \overline g=g_M-C_g(L_g^2/16+d^2/64),\qquad
 V_g=\|4\mathbf v+\widetilde g(0)\mathbf e\|.
\]
For the remaining terms take
\begin{align}
 E_l&=\frac{11d}{28}\sqrt{J_\ell},\qquad
 E_h=\frac{4d^{3/2}}{15\sqrt2}\sqrt{4G_1^2+\chi_h(c-R+3d/14)},
 \label{ax28ga:localE}\\
 E_N&=V_gU_e+\frac{4\sqrt K}{\sqrt6}d
       \left(\frac{11}{28}\overline g L_g^2+
                  g_M d(\sqrt2-1)\sqrt{5cd/4}\right),\notag\\
 E_g&=\sqrt K\left\{g_dU_e+C_g\rho^2 d(m+\rho)
   +2C_g\sqrt{A_s}\left(2\sqrt{\frac{Z_2d^2}{12}}
             +\sqrt{\frac{B_sd^4}{80}}\right)\right\},\notag\\
 E&=G_1 E_t+E_l+E_h+E_N+E_g .
 \label{ax28ga:E}
\end{align}

\begin{lemma}\label{ax28hl:local}
Let \(T_U\) be a scalar convolution and \(T_V\) a column
of convolutions with bounded, compactly supported squared
displacement densities \(f_U,f_V\) as in Lemma~\ref{ax28ce:local}.
For the column take the sum of the squared densities.
Set
\[
 A_-(y)=\frac1d\int_0^d f_U(y-v)\,dv,\qquad
 A_+(y)=\frac1d\int_c^b f_V(u-y)\,du .
\]
Extend the densities by zero. For a bounded piecewise continuous
multiplier \(q_0\) in the intermediate coordinate, we have
\begin{equation}\label{ax28hl:split}
 [\Pi_+ T_V M_{q_0}T_U\Pi_-]_1
      \le\int |q_0(y)|\sqrt{A_-(y)A_+(y)}\,dy .
\end{equation}
\end{lemma}
\begin{proof}
Partition a fixed compact interval containing all the
intermediate points into cells \(I_i\). By \eqref{ax28ce:overlap},
the two squared norms in the product inequality on a cell
are bounded by \(\int_{I_i}A_-\) and \(\int_{I_i}A_+\).
The factors \(1/d\) come from the normalization of
\([\,\cdot\,]_2^2\). Multiply the geometric mean by
\(\sup_{I_i}|q_0|\), sum and then take the mesh to zero.

In the applications both \(A_\pm\) are continuous, by
integration of bounded densities over moving intervals.
The argument takes the limits for each fixed partition first.
One may enlarge any displacement interval by a fixed small
amount to accommodate kernel supports, then shrink the enlargement
by the same overlap estimate.
\end{proof}

\begin{lemma}\label{ax28ga:apply}
The estimates \eqref{ax28ga:data} and \eqref{ax28rt:displace} hold with the bounds of
\eqref{ax28gt:weightedbound}, \eqref{ax28ga:D}, \eqref{ax28ga:localE} and \eqref{ax28ga:E}.
\end{lemma}

\begin{proof}
\proofstep{The two convolutions}
Write \(M_J=M_g\Pi_J\). By \eqref{ax28ce:Y},
\eqref{ax28ce:fact1} and \eqref{ax28ce:fact2},
\begin{align*}
 s^{-1}Y(I_-+N)\simeq{}&
    \mathbf e\Pi_+ S M_J S\Pi_-(I_-+N)\\
    &+\Pi_+(\mathbf v SC+\mathbf h S_s D)\Pi_-
                       +\mathcal D-\mathbf v S_{+-}N .
\end{align*}
Indeed \(s^{-1}B_{+J}B_{J-}=\Pi_+ S M_J S\Pi_-\).
In each product between \(J_-\) and \(J_+\)
the two displacements have sum in
\([c-d-2\eta_T,c+d+2\eta_T]\). We may drop the
\(2\eta_T\) in restrictions on the separate factors.
First enlarge their intervals by a small fixed amount.
The strips have vanishing contribution by
Lemma~\ref{ax28ce:local} and the product inequality
as the enlargements decrease to zero.

\proofstep{Terms containing \(N\)}
Partition the intermediate interval as in
Lemma~\ref{ax28hl:local}. In the term without \(N\) extend
\(g|_J\) by the same quadratic \(\widetilde g\) on
\([0,b]\) and subtract the contributions on \(J_\pm\).
Since \(N=4\Pi_- S\Pi_-\), the subtraction on \(J_-\)
and \(-\mathbf v S_{+-}N\) together give
\[
 -\Pi_+ S M_q\Pi_-S\Pi_- ,\qquad
 q(y)=4\mathbf v+\widetilde g(y)\mathbf e,
\]
where \(S\) acts on each component. On \(0\le y\le d\)
we have \(0<\widetilde g(0)\le\widetilde g(y)\le g_M<4e\).
Therefore
\[
 \|4\mathbf v+\widetilde g(y)\mathbf e\|^2
    =16k_1+K(4e-\widetilde g(y))^2\le V_g^2 .
\]
On each subinterval of the intermediate variable the squared
norm of the left factor is bounded by \(V_g^2\) times the
corresponding scalar square. The two scalar densities are
\(y^2/(2d)\) and \((cy-y^2/2)/d\).
Their geometric mean integrates to at most \(U_e\).
The partition argument of Lemma~\ref{ax28hl:local} now
gives the first term of \(E_N\).

For \(\Pi_J S\Pi_-N\) on the right we claim a squared
density bound
\begin{equation}\label{ax28ce:extra}
 A_N(y)=\frac{16d^2}6(y-3d/4)
                (1+\ind_{\{y\le2d\}})\qquad(d\le y\le c).
\end{equation}
Here the estimate on a fixed interval is the integral
of this bound before taking the mesh to zero.
Let \(v\in[0,d]\) be the integration variable and \(t,z\) the two
prime displacements in the order in which they act.
On an output interval \(I\) the support requires
\(v+t\in[0,d]+[-\eta_T,\eta_T]\) and
\(v+t+z\in I+[-2\eta_T,2\eta_T]\).
At each such \(v\) the squared integral in the output
of the kernel without coefficients is at most
\(\|p_T\|_2^2\) by contraction of the second convolution.

Group by prime product. The Gram matrix on the interval
divided by \(dN_*\) satisfies \eqref{ax28tri:hyp} by the
restriction on differences. Since \(t+z\le c+2\eta_T\),
apply \eqref{ax28tri:sharp} below a fixed cutoff strictly
less than \(c\), treating the remaining strip by
\eqref{ax28tri:rough} and then shrinking it. Repetitions
are negligible by the latter estimate and
\(\sum_p x_p^4/p^2=o(1)\), and the weights \(u_{pq}\)
can be replaced by one since \(\sum_p x_p^2/p^2=o(1)\).

In the limiting diagonal the primes give \(t\,dt\,z\,dz\)
and \(\|p_T\|_2^2/N_*\) tends to one on exhaustion.
Putting \(y=v+t+z\), the ordered terms give
\[
 \frac{16}{d}\int_0^d\int_0^{d-v}t(y-v-t)\,dt\,dv
               =\frac{16d^2}6(y-3d/4).
\]
Use \(2|ab|\le|a|^2+|b|^2\) for the two orders only
on the common input range, where \(v+t,v+z\le d\)
in the limit. Then \(y\le2d\), giving \eqref{ax28ce:extra}.
The boundary sets have measure zero.
The left prime has density \(c+\rho-y\) on \(J\).
By the same partition and product inequality as in
\eqref{ax28hl:split}, the remaining contribution with \(N\)
is at most
\[
       \sqrt K\int_d^c\widetilde g(y)\sqrt{(c+\rho-y)A_N(y)}\,dy .
\]
For the term without the indicator extend the integral
to \([3d/4,c+\rho]\), where \(\widetilde g\) is positive.
Then
\[
 \int_{3d/4}^{c+\rho}\widetilde g(y)
       \sqrt{(c+\rho-y)(y-3d/4)}\,dy
                       =\frac{\pi}{8}L_g^2\overline g .
\]
Indeed with \(y=b/2+d/8+(L_g/2)t\) the normalized
weight becomes \(2\sqrt{1-t^2}\,dt/\pi\) on \([-1,1]\).
Its first two moments are \(0\) and \(1/4\).
On \([d,2d]\) the extra factor is \(\sqrt2-1\), and
the integrand is at most \(g_M\sqrt{5cd/4}\).
Using \(\pi/8<11/28\) gives \(E_N\).

\proofstep{The two orders of the prime shifts}
It remains to account for the subtraction on \(J_+\)
and to evaluate the extended product. All intermediate
points lie in \([0,b]\), since the displacements
are at least \(x_2>\eta_T\). Reflection \(y\mapsto b-y\)
interchanges the two scalar densities just used on
\(J_-\). Since \(0\le\widetilde g\le g_d\) on \(J_+\),
this subtraction contributes at most \(\sqrt K g_dU_e\).

Let \(z>m\) be the long prime displacement in a mixed
pair. The two quadratic factors may be evaluated at
\(u-z\) and \(v+z\), respectively. For instance,
expand \(\widetilde g(y)\) about \(u-z\) in the
intermediate variable when the long prime acts last.
Each error contains \((u-y-z)^j p_T(u-y-z)\),
\(j=1,2\), times bounded separated polynomials in
\(u,z\).

The squared kernel norm divided by \(N_*\)
is \(O_H(M^{-2j})\) before summing the primes.
The support is unchanged, so \eqref{ax28tri:rough}
and the product inequality give vanishing trace norm
in our normalization. Similarly expand about \(v+z\)
when the long prime acts first. The intermediate
integration is now on the full line and the scalar
convolutions commute.

Put \(\alpha'=u-c-\rho,\ \beta'=v-\rho\). Then
\begin{align*}
 \widetilde g(u-z)+\widetilde g(v+z)
   =2p(c-z)+C_g\{2(z-m)(\alpha'-\beta')-(\alpha')^2-(\beta')^2\}.
\end{align*}
The first term gives \(2\mathbf e\Pi_+ S_l^p W\).
For the other terms, the squared mass of the long prime
with multiplier \(z-m\) is
\(\int_m^c z(z-m)^2\,dz=Z_2\).
Without that multiplier the mass is \(B_s\), and
the short mass is \(A_s\). Both endpoint coordinates
have second and fourth moments \(d^2/12,d^4/80\).
Use the product inequality, putting the long prime
on the side of the endpoint multiplier. This gives
the last term in \(E_g\).

In the pairs with both primes long or both short
the intermediate point lies in \([m,m+d]\) up to
vanishing margins. There
\(|\widetilde g-g_M|\le C_g\rho^2\). Sum the two
geometric means in \eqref{ax28hl:split} by
Cauchy--Schwarz. Each sum of densities on this interval
is at most \(m+\rho\) by integration of the full prime
density. Thus replacing \(\widetilde g\) by \(g_M\)
gives at most \(C_g\rho^2d(m+\rho)\) before multiplication
by \(\mathbf e\). This proves the bound \(E_g\).

\proofstep{Separating the remaining factors}
Since \(D_s=0\), two short factors now give \(\mathcal U\).
The leading mixed term together with
\(\mathbf v S_s C_l,\mathbf h S_sD_l\) gives
\(\mathcal B_0 W\) between the projections. In \(S_l C\)
the second displacement is at most \(M_1\). Apply
Lemma~\ref{ax28gt:transfer} to \(S_l C'\).
In the following two applications
we commute the scalar convolutions on the full line, component
by component, before applying \eqref{ax28hl:split}. This places the
column on the left and gives a scalar intermediate space.

\proofstep{Two displacements above \(m\)}
It remains in this range to bound
\(g_M\mathbf e S_l^2\) and \(\mathbf v S_l\) times the
prime part of \(C\) with \(m<x_p\le m+d\), between the
two projections. Every prime above \(m\) has coefficient
one in \(C\), since \(m>a\). This prime part can be extended
to \(m<x_p\le c\) in the product.

Indeed the other displacement
exceeds \(m\), so an added displacement can occur only in
\((m+d,m+d+2\eta_T]\), with vanishing trace norm in the
normalization of \eqref{ax28hl:split}. To see this, first
bound the squared norm of the added factor by the mass of
a fixed larger strip and use the bounded squared norm of
the other factor.

Thus in \eqref{ax28hl:split} we take \(q_0=1\),
\(T_U=T_{S_l}\), and on the left we take the prime column
with coefficient \(x_p g_M\mathbf e+\mathbf v\) before
\(\lambda_F(p)p^{-s_t}\) on \(m<x_p\le c\).
The two densities on this interval are
\[
           t,\qquad t\|\mathbf v/t+g_M\mathbf e\|^2 .
\]
On the common support \(y=m+h\), \(0\le h\le d\),
the first displacement ranges from \(m\) to \(m+h\),
and the second from \(m\) to \(m+d-h\).
Since \(f_\ell''(t)=2G_1^2/t^3>0\), integration of the
chord on \([m,m+d]\) gives
\begin{align*}
 A_-(y)&=\frac hd(m+h/2),\\
 A_+(y)&\le\frac{d-h}d
 \left(f_\ell(m)+\frac{d-h}{2d}(f_\ell(m+d)-f_\ell(m))\right).
\end{align*}
Under the probability density \(8\sqrt{h(d-h)}/(\pi d^2)\),
the means of \(h\) and \(h(d-h)\) are \(d/2\) and
\(3d^2/16\), respectively. Hence Cauchy--Schwarz against
this density bounds the integral of the geometric mean by
\((\pi d/8)\sqrt{J_\ell}\). Use \(\pi/8<11/28\).

\proofstep{A displacement above \(c\)}
Take \(T_U=T_{S_s}\) and
\(T_V=\mathbf v T_{C_h}+\mathbf h T_{D_h}\).
The two densities are \(t\) on \((0,m)\) and
\[
      f_V(x)=4G_1^2+\chi_h(x-R)\qquad(c<x<b),
\]
by \eqref{ax28ce:matrix}. We have
\(\chi_h=4Kg_*(g_*-4e)<0\) and
\(f_V(b)=4k_1+K(2e-g_*)^2\).
On the common support \(0\le y\le d\),
\[
 A_-(y)=\frac{y^2}{2d},\qquad
 A_+(y)=\frac1d\int_c^{b-y}f_V(x)\,dx
                  =\frac{d-y}{d}(f_V(c)+\chi_h(d-y)/2).
\]
The weight \(y\sqrt{d-y}\) has integral \(4d^{5/2}/15\)
and the corresponding mean of \(d-y\) is \(3d/7\).
Cauchy--Schwarz with this weight in \eqref{ax28hl:split}
gives \(E_h\).

This proves the first line of \eqref{ax28ga:data}.
For \(\mathcal B\) use Lemma~\ref{ax28gt:weighted}.

On the triangle \(u-v>c\) the two short factors in
\(\mathcal U\) contribute zero in the squared limit,
since their total displacement is at most \(2m=c\).
Along \(u'+v'=x\) the vector derivative for
\(\mathcal D\) in \eqref{ax28ce:density} is
\[
 4\mathbf v(x+a-2u')\ind_{0<u'<a}
      +\mathbf h(x-R-2u')\ind_{0<u'<x-R}.
\]
Here \(0<x-R\le a\). Integrating its square gives \(Q_D(x)\).
The overlap is \(c+d-x\). Inserting the continuous
factor \(\phi((x-c)/d)\) and setting \(x=c+dt\)
gives \eqref{ax28rt:displace}.
We justify the use of sharp triangles and the
approximations for the other triangle below.

Fix a total displacement \(x\in(c-d,c)\) and input
\(v\in J_-\) with \(v+x\in J_+\). Compute the joint
squarefree coefficient at output \(u=v+x\) in
\(\mathcal B W+\mathcal D+\mathcal U\). If \(L_\rho W\) is
temporarily replaced by \(\Pi_+S_l C_s\Pi_-\), the
terms with \(\mathbf v\) give exactly \(-\mathbf v S\)
on the scalar diagonal. Indeed \(D_1=S+SC\) on
squarefree coefficients, and two displacements above
\(m\) cannot occur.

The terms with \(\mathbf h\)
cancel by \(D_2=-S_s D\), since \(D_s=0\) and
\(x<c\). The remaining two-prime coefficient has
modulus at most \(2\sqrt K g_M\,t(x-t)\) on a pair of
displacements \(t,x-t\), whether both are short or
only one is, since \(0<p\le g_M\). Its squared density is at most
\(4K g_M^2\int_0^{x/2}t(x-t)\,dt=4Kg_M^2 x^3/12\).

Restore \(L_\rho W\). There is at most one exterior
prime \(z>m\), and \(h=x-z<m\). On the singleton exterior prime both products
\(L_\rho W\) and \(\Pi_+S_l C_s\Pi_-\) vanish.
On a nonempty remaining list every prime can be marked,
including \(t\le d\), since \(W\) has been restored
and \(z+h-t\le c\).
The residual is therefore exactly the one in
\eqref{ax28gt:all}, with \(\delta=v-\rho\), multiplied
by the exterior prime weight and the vector \(\mathbf v\)
up to a sign. It vanishes when \(H=h+\delta\le l\).
Thus \(h\ge a-d\) whenever it contributes. By
\eqref{ax28gt:mob} the squared density is bounded by
\[
 G_1^2(c-a+d)\int_l^{m+\rho}\frac{dH}{H^2}
                       \int_{\mathbb R}|H_\delta'(y)|^2\,dy .
\]
Here \(z\,dz\) was used for the unique exterior prime,
and the derivative is extended by zero outside its support.
This term and the two-prime term are orthogonal to the
single prime. Use the triangle inequality between them.
The area of the triangle divided by \(d\) is \(d/2\).
Under its uniform probability measure the marginal in
\(v\) has density \(2v/d^2\). Thus the average of the
double integral is at most \(U_2\) by the calculation
after \eqref{ax28gt:der}. This gives \(D_-\).

\proofstep{Justification of the joint diagonal}
We take triangular restrictions only in squared norms. In the
products \(\mathcal B W,\mathcal U\) first use squarefree lists
with all prime displacements at least \(\xi\), and for
the short prime use a fixed upper cutoff \(m'<m\).
Their difference from the full products is an error in
the first line of \eqref{ax28ga:data}, before any
triangular restriction, tending to zero in trace norm
by the product inequality and the individual second
moments.

For the reciprocal factors use the subtraction
in the proof of Lemma~\ref{ax28gt:transfer}. At fixed
\(\xi\) subtract the retained squarefree sum in
\eqref{ax28dg:direct} before removing the smooth cutoffs,
first on compact subintervals of \((0,c)\). Pass to the
endpoints as in Lemma~\ref{ax28ce:local}. For displacements
in an interval \(A\subset(0,c]\), the scalar bound for
the squared error, apart from bounded multipliers, is
\[
 \int_{\substack{\zeta\in A\\ \min_i y_i<\xi}}
          |\Delta_{\vec y}F_\zeta(0)|^2\,d\nu(\vec y),
 \qquad F_\zeta(t)=P_0(t)\ \text{or}\ (\zeta-R-t)_+ .
\]
It tends to zero by \eqref{ax28gt:mob} and dominated
convergence. Thus no uniform bound on the derivatives of
the smooth approximations is needed.

Use these same replacements in the centered estimate.
In all products one can discard indices with
total displacement above a fixed \(b'\in(b,1)\) by
kernel support, before using any estimate on the line.
At fixed cutoffs the products have bounded
coefficients and boundedly many splittings. Repeated factors
have vanishing mean squared norm by
\eqref{ax28tri:rough}, since the diagonal mass has a
factor \(O_\xi(\sum_{x_p\ge\xi}p^{-2})\).

Away from \(c\), at fixed output \(u\) use Plancherel
in the input on the direct side, with a smooth multiplier
of the total displacement. The height multiplier is
\(H_T^2\) for all terms. The products are permissible
added coefficients in \eqref{ax28dg:direct} together
with the smooth tensors of \(\mathcal D\). The scalar
diagonal is that of their entire sum.

Restricting the
input to \(J_-\) and the required half of the interval
of differences gives precisely the indicator
\(\ind_{\{u-x\in J_-,\,x<c\}}\) in the upper integral.
Indeed use smooth upper cutoffs equal to one on fixed
neighborhoods of the required differences as in
\eqref{ax28ce:overlap}, then shrink the neighborhoods.

The bounds at fixed cutoffs are uniform in \(u\),
so one can integrate the upper limits in \(u\).
The strip at \(c\) for the products is handled separately
by \eqref{ax28tri:rough}, with limiting mass tending to
zero at fixed \(\xi\) by the prime number theorem. For
\(\mathcal D\) use Lemma~\ref{ax28ce:local} on either
side. This also proves the assertion about \(\mathcal U\)
on the upper triangle.

Take the height and weight limits and the reciprocal
approximations as in Section~\ref{ax28gt:section}.
To exhaust the prime cutoffs on the scalar diagonal of
the products, let \(B_1\) be any scalar list coefficient
in a factor, possibly at fixed output. For the product
with a prime, Cauchy--Schwarz gives
\[
 \left|\sum_i t_i B_1(\vec t^{(i)})\right|^2
                    \le x\sum_i t_i |B_1(\vec t^{(i)})|^2 .
\]
On extracting the distinguished prime the right side
integrates with measure \(dt\) times the remaining list
measure, times \(x\). Bounded multipliers are harmless.
Thus removing a small part of the other factor in its
integrated squared diagonal gives a vanishing error here,
and a deleted interval of prime displacements of vanishing
length has the same property.

This applies to \(L_\rho\) by
Lemma~\ref{ax28gt:joint} and monotone convergence for its
own square. It applies to the reciprocal factors by
\eqref{ax28gt:mob}. The identity on the full lists is
therefore valid after the cutoffs have been exhausted.
The same argument permits the prime strip below \(m\)
to be restored before \(\xi\downarrow0\).
This proves the remaining estimates in \eqref{ax28ga:data}.
\end{proof}

\subsection{Verification of the singular value bound}\label{ax28rt:numbers}
In this subsection, we give the parameters for
Proposition~\ref{ax28ga:test} and verify its hypotheses
by rational upper sums. The scalar inequalities in the
comparison with the zeros are checked separately in
Section~\ref{ax28ce:compare}.

\begin{lemma}\label{ax28ce:sing}
For the parameters in this section,
\[
 \mathfrak m\left(\sum_i\min(y_i^2,\gamma)\right)<0.44013d .
\]
\end{lemma}
\begin{proof}
Take \(w=w_i\) on \(((i-1)/32,i/32)\), extended
constantly at the ends, where
\[
 2(w_1,\ldots,w_{12})=(60,44,37,33,30,28,27,26,24,20,18,18).
\]
Use
\[
 r_*=0.4449,\quad \theta=0.87,\quad
 \ell_0=0.081,\quad z_0=0.43,\quad z_1=0.375 .
\]

\proofstep{The three integrals in Lemma~\ref{ax28gt:weighted}}
For \(r(x)=1/w(x+d)\) use endpoints
\(e_0=0,\ e_{12}=m,\ e_i=i/32-d\) for \(1\le i<12\).
On \([0,m]\) the primitive of \(W_0^\circ\) vanishing
at zero is
\[
 W_2^\circ(u)=\frac12\sum_{i=1}^{12}
        \frac{(u-e_{i-1})_+^2-(u-e_i)_+^2}{w_i}.
\]
Thus \(F_1(u)=W_2^\circ(u)-W_2^\circ(a)-W_2^\circ(u-a)\)
for \(u\ge a\).

For \(B^{(0)}\) divide each interval into \(256\) equal
parts. On a part \([x,y]\) replace \(p\) in the positive
terms by \(p(y)\), and in the negative terms by \(p(x)\).
In the subtracted term use \(H_p(y)(c-y-R)_+\). Indeed
\(H_p(x)=Kh_0(h_0+4g_*-4p(x))+64k_1\) is decreasing and
positive, since \(h_0>18\) and \(p(x)\le1.38\).

In the coefficient of the first moment use
\(2V_0-4Kep(x)(c-y)\). In all other positive terms
use \(c-x\) for the displacement. Take the bounds
for the first and second moments at \(x\). For \(x\le a\)
use \(4,16\) also on the part containing \(a\).
For \(x>a\) one can omit the minima in this upper sum.

For \(B^{(1)}\) use \(64\) equal parts on \([a-d,a+d]\)
and \(512\) on \([a+d,m]\). Use right endpoints in
\(M,F_1\) and left endpoints for \(c-u,1/(u^2-\rho^2)\)
and \(u/(u^2-\rho^2)\). For \(V_B\) use \(128\) equal
parts on \([a-d,m]\), taking right endpoints for \(r,D\)
and left endpoints for \(c-u,j\).
In \eqref{ax28gt:transferbound} integrate the
polynomials exactly, splitting the integral for \(Z(H)\)
at \(t=H-m\) when this point lies inside the interval.
Round each square root upwards to a multiple of \(10^{-12}\).
These sums and \eqref{ax28ga:D}--\eqref{ax28ga:E} give
\begin{align*}
 B^{(0)}&<0.38850,&B^{(1)}&<0.02694,&V_B&<0.000188,\\
 B_\theta&<0.41670,& D_-&<0.005462,& G_1E_t&<0.013487,\\
 E_l&<0.004047,&E_h&<0.000393,&E_N&<0.003237,\\
 E_g&<0.000259,& E&<0.02143 .
\end{align*}

\proofstep{The two remaining integrals}
For \eqref{ax28rt:dual} use \(d<1/32\) to write
\[
 G_w^\circ(t)=\int_0^m y^2w(y)^2\,dy
         -dt\int_0^m y w(y)^2\,dy+w_1^2d^3t^3/6 .
\]
This function is decreasing by its definition. Use
\(2048\) equal parts of \([0,1]\). In the numerators
of \(v_C,v_N\) use the left endpoint, and in the common
denominator take the smaller endpoint value. In the
factor \(8d^2 t\) use the right endpoint and in the
other factors the left endpoint. For the integral in
\eqref{ax28ga:criterion}, including the factor \(sd/2\),
use \(4096\) parts. Take the right endpoint in the
quadratic term of \(Q_D(c+dt)\), the left endpoint
in the cubic term and in \((1-t)/(\ell_0+L_*t)\).

All these comparisons can be made with rational numbers.
For a square root take the enclosing multiples of
\(10^{-12}\) by integer squaring. In each upper sum round
the upper integrand on a part upwards to a multiple of
\(10^{-12}\). For \(H_*,D_*,F_*\) use the upper bound
for \(R_*\) and the lower bound for \(J_*\). This gives
\begin{align*}
 a_*&=0.3596044921875,& R_*&<0.06134,& H_*&<0.03541,\\
 D_*&<0.03021,& L_*&>0.67296,& A_*&>0.35822,\\
 F_*&<0.03767,& T_*&<0.08280 .
\end{align*}
Since \(2z_1>z_0\) we have \(D_*>0\). Moreover
\((1-\theta)a_*>0.0467>H_*>H_*-D_*\) and
\(\theta a_*>0.3128>D_*\), so both coefficient conditions hold.
The last integral with its factor is less than \(0.02977\).
The left side of \eqref{ax28ga:criterion} is less than
\(0.44385\), using \(1.2718<\gamma<1.2719\).
Since \(A_*\le a_*+s\ell_0/2<0.394\), by Lemma~\ref{ax28ga:apply} and Corollary~\ref{ns:affine},
\[
 r<0.4449-(0.4449-0.44385)/(1-0.35822)<0.44327 .
\]
For the sharper estimate use Lemma~\ref{ns:jointbound} with
\[
 (k,\mu,\tau',p)=(1.13,0.104,0.694,0.0922),\qquad
 (z,r_0,p l_1)=(0.431,0.443,0.030195).
\]
Here \(z'=(z+(p l_1)/(pk))/2\). In both integrals of
\eqref{ns:jointineq} use \(4096\) equal parts with the
rounding convention above. In the integral for \(R_3^2\)
use left endpoints in \(1-t,G_w^\circ\) and the two
numerators involving \(2-t\), the right endpoint in
\(8d^2t\), and the smaller endpoint value for \(\Delta\)
by concavity. In the other integral proceed as for
\eqref{ax28ga:criterion}. With \(\gamma\) bounded above by
\(1.2719\), this gives \(p l_0<(1-\theta)a_*\) and
\[
 A_3>0.28475,\quad C_3<0.41977,\quad L_3'>0.673,\quad
 R_3^2<0.00386129 .
\]
The last integral with its factor is below \(0.029764\).
Substitution in \eqref{ns:jointineq} gives \(r<0.44013\).
\end{proof}

\subsection{Comparison with the zeros}\label{ax28ce:compare}
In this subsection, we use Lemma~\ref{ax28ce:sing} to
choose the subspace on which to apply
Lemma~\ref{ax28ct:matrix}. The number \(\gamma\) in
\eqref{ax28ce:singval} is determined by the change in the
two traces when one dimension is removed from \(J_-\).

\begin{lemma}\label{ax28ce:finite}
Let \(V_{\rm end}\) be the contribution to \(V_1^\circ(g)\)
in \eqref{ax28sc:data} from \(v\in J_-,u\in J_+\). Put
\[
 C_+=sd\sqrt{\frac{K\gamma\cdot0.4449}{6k_1}}
             +\frac{K\gamma s^2d^2}{6k_1}.
\]
For \(g,t\) of this section,
\begin{align}
 \sigma\kappa_n\ge{}&
 2+\alpha+(b-\tfrac12)\lambda_0+\lambda_2/2
       +\mathcal A_1(g)+\mathcal L(t) \notag\\
 &+s^2G_1^2cd^2+KV_{\rm end}-(0.44013+C_+)d-23sd^2/(20\sqrt3) .
 \label{ax28ce:bound}
\end{align}
\end{lemma}
\begin{proof}
First use \(j_0=17/10\) in place of \(-24\) in
\eqref{ax28fc:branch}. The test in Section~\ref{ax28fd:uniform}
for the same parameters has unchanged bisection depths
in the first two conditions and depths \(4,7,15\) in the
third. In the proof of Lemma~\ref{ax28ct:matrix} the
perturbation in each of \(T_r,T_{r+s}\) can be bounded by
\(\operatorname{tr}(X-A)_+\), since it is enough to bound
traces of compressions from above. Thus the error term
in \eqref{ax28fc:low} may be taken to be
\(-(23/10)\operatorname{tr}(X-A)_+\).

\proofstep{The choice of subspace}
Approximate \(t\) by rectangles as in
Section~\ref{ax28pe:pairing}, first imposing \(r_0<c\)
at fixed \(b\). Keep the two end intervals whole,
subdivide only \(J\) and take the Fourier projections of
Section~\ref{ax28pe:arithmetic}. Let \(Q_J\) be their sum
over the subintervals of \(J\), and \(Q_+\) the projection
on the last interval. Intersect the initial space of the
first interval with the range of
\[
                  Q_0=\ind_{[0,\gamma]}(Y^*Y).
\]
Write \(Q_-\) for the resulting projection and \(k_-\)
for the codimension in the initial space. Then
\begin{equation}\label{ax28ce:rank}
 \gamma k_-+\|YQ_0\|_2^2\le \sum_j\min(y_j^2,\gamma),
\end{equation}
since \(k_-\le\#\{j:y_j>\sqrt\gamma\}\).
Put \(Q=Q_-\oplus Q_J\oplus Q_+\). Use the limits of
Section~\ref{ax28ct:prime}, passing to subsequences for
the normalized means when necessary. Thus if
\(\delta_-=\langle k_-\rangle\), the normalized mean
rank of \(Q\) is \(b-\delta_-\), by the initial ranks.

For the restriction \(U_{JJ}\) of \eqref{ax28pe:operator}
to \(J^2\) set
\[
 U'=\begin{pmatrix}
 (s/2)I&0&0\\
 Q_J B_{J-}Q_-&Q_J U_{JJ}Q_J&0\\
 Q_+ B_{+-}Q_-&Q_+ B_{+J}Q_J&(s/2)I+B_+
 \end{pmatrix},\qquad X'=U'+(U')^* .
\]
Here \(B_+=Q_+B_{++}Q_+\) retains the forward prime shifts
within the last interval. The comparison to the zeros is
\begin{equation}\label{ax28ce:traces}
 \langle\operatorname{tr}X'\rangle=1-s\delta_-,
 \qquad
 \mathfrak m\big(\operatorname{tr}(X'-QAQ)_+\big)
                            \le sd^2/(2\sqrt3) .
\end{equation}

Indeed \eqref{ax28ct:comparison} holds for this piecewise
smooth density, whose autocorrelation is continuous.
Thus \(Q(X-A)Q\) has vanishing normalized mean trace norm,
by Cauchy--Schwarz and the rank bound. Between distinct
intervals the central kernel \(G\) of \eqref{ax28ct:X}
has squared norm \(O_{g,H}(1)\), since
\(\int |z||p_T(z)|^2\,dz=O_H(1)\). On an end interval
the difference \(sQ_\pm-Q_\pm GQ_\pm\) is positive,
with trace bounded by the corresponding trace on the
initial space.

The latter has normalized limit zero by
\eqref{ax28sc:rapid}, the initial rank and the full
central trace \(sdM\int H_T\) there. The omitted shifts
\(x_p>c\) in \(B_{J-},B_{+J}\) lie in a strip of width
\(\eta_T\) at \(c\), with vanishing normalized mean square
by \eqref{ax28tri:rough} applied first to a fixed larger
strip. On \(J\) we can remove the Fourier projections
with rapid error and all prime terms have trace zero.
This proves the trace equality.

It remains to bound the positive part for the omitted
prime terms with both endpoints in the first interval.
On either end the upper mean of the squared norm of the
sum of this block and its adjoint is at most
\[
       2s^2\int_0^d(d-x)x\,dx=s^2 d^3/3
\]
by disjoint kernel supports and \eqref{ax28ce:overlap}.
On the initial Fourier space the sum has trace zero
up to rapid error by \eqref{ax28sc:rapid}. For either sign,
the trace of the positive part on that space is therefore
half the trace norm up to rapid error. Compression to
any subspace can only decrease this trace. Using
Cauchy--Schwarz with the initial rank on the first end alone
gives \eqref{ax28ce:traces}.

\proofstep{The squares and the cyclic traces}
Consider \(\mathcal R(U')\) as given by \eqref{ax28pe:squares}.
Write \(\binom{A_1}{A_2}=(Q_+\oplus Q_+)YQ_-\).
On the block from \(J_-\) to \(J_+\) the two weighted
operators in the squares are, up to rapid error,
\[
 \binom{A_1+\sqrt{K/k_1}\,B_+A_2}{A_2}.
\]
Indeed we may remove \(Q_J\) in the intermediate variable
by \eqref{ax28sc:rapid}. For \(D_i=A_i^*A_i\) we have
\(D_1+D_2\le\gamma Q_-\) and
\(\operatorname{tr}(D_1+D_2)\le\|YQ_0\|_2^2\).
Since \(\operatorname{tr}(D_1-D_2)^2\ge0\),
\[
 4\|A_2A_1^*\|_2^2\le\operatorname{tr}((D_1+D_2)^2)
             \le\gamma\|YQ_0\|_2^2 .
\]
The mean of \(\|B_+\|_2^2\) is at most \(s^2d^3/6\)
by the same one-sided displacement integral as above.
Apply Cauchy--Schwarz to the mixed trace, then use
Lemma~\ref{ax28ce:sing} and \(\|A_2\|_{\rm op}^2\le\gamma\).
The two squares together are bounded in mean by
\(\langle\|YQ_0\|_2^2\rangle+C_+d\).
This block is absent from the cyclic traces by triangularity.
On the adjacent blocks remove the intermediate projections
on \(J\) in the same way. Omitting the exterior projections
for an upper bound leaves
\[
 (U_{JJ}+(s/2-\omega)I)B_{J-},\qquad
 B_{+J}(U_{JJ}+(s/2-\omega)I)+B_{++}B_{+J}
\]
in the first square and \(B_{J-},B_{+J}\) in the second.
On \(J^2\) all factors are restricted to \(J\).

Here one may remove the intermediate \(Q_+\) by
\eqref{ax28sc:rapid} since it is the full initial projection.
On the last diagonal block the two operators are
\[
 (s^2/4-\omega s/2)I+(s-\omega)B_++B_+^2,\qquad
 (s/2)I+B_+ .
\]
Keep the scalar squares on the finite dimensional space.
For \(1\le j\le4\), \(\operatorname{tr}(B_+^j)\) is rapidly
decreasing by removal of the initial projections and strict
forward displacement. Thus the scalar cross terms and
nonscalar cyclic traces vanish in the limit. Remove the
projections in the remaining Hilbert--Schmidt terms.
For these terms and the preceding three blocks the Gaussian upper bound of
Lemma~\ref{ax28pe:mean} applies with coefficient one.
Indeed the exterior endpoints have distance \(h\le c\).
In a product with a changed factor \(h\le r_0\), and
for steps of opposite sign the shorter length \(z\)
satisfies \(h+2z\le r_0\) in the positive direction
and \(h+2z\le2l_0/3\) in the negative direction.
Here \(l_0=2r_0-b\). Choose \(\max(r_0,1/2)<c_0<c\).

For \(h\le c_0\) the restrictions of the intermediate
variable and the scalar multiples of single kernels
preserve the coefficient and support bounds of that lemma,
including the inequalities for repeated prime divisors.
For \(c_0<h\le c\) there is only one sign of translation.
The diagonal sums of one and two prime terms over this
strip give \(O_n(c-c_0)\) in upper mean squared norm by
\eqref{ax28tri:rough}, as in Lemma~\ref{ax28ct:joint}.

Let \(c_0\uparrow c\) at fixed degree and fixed weights
before exhausting the weights. For the cyclic
traces in \(J\) use equality with the Gaussian pairings
in Lemma~\ref{ax28pe:mean}, since \(2l_0/3<1/2\).
All interval indicators and densities have bounded variation
at fixed subdivisions. We can remove the subdivisions
and let \(r_0\uparrow c\) as in Section~\ref{ax28pe:pairing}.

\proofstep{Comparison of the Gaussian integrals}
The full Gaussian value for \(\mathcal R\) is
\(-\mathcal A_1(g)-\mathcal L(t)\) by
Section~\ref{ax28pe:pairing}. The two squared norms from
\(J_-\) to \(J_+\) in this calculation contribute at least
\[
  s^2(K e^2+k_1)\int_{J_+}\int_{J_-}(u-v)\,dv\,du
             =s^2G_1^2cd^2 .
\]
Indeed the one-prime term in the first square has the
two central factors \(s/2\) and coefficient \(s-\omega=-e\).
It is orthogonal to the two-prime terms. Their square,
including the coefficient \(K\), contributes an additional
\(KV_{\rm end}\) by the two orders in \eqref{ax28sc:data}. Every edge on such a path has at least
one endpoint outside \(J\), hence has \(t=1\). The scalar factors
\(s/2\) in the adjacent blocks give the same integral as
the corresponding central convolutions, since
\(\tfrac12\int H_T^j\) tends to one for every \(j\ge1\).
The two scalar diagonal blocks of \(U'\) give \(-f(s)\)
per dimension in \(\mathcal R(U')\). Thus the change
from the reduced dimension is \(f(s)\delta_-\).

\proofstep{The signs in the two adjacent blocks}
Work in the limiting Gaussian integrals of
Section~\ref{ax28pe:pairing}. At fixed subdivisions
the central convolutions act at zero displacement and
each paired integral has height factor tending to one.
One can consequently replace \(G/2\) on each end by
the multiplier \(s/2\) in these integrals.

The three
blocks in order \(J_-,J,J_+\) are lower triangular,
and all the prime steps within either end are forward.
In particular dropping these steps leaves every cyclic
trace of \eqref{ax28pe:squares} unchanged at fixed
dimensions. A path contributing to such a trace must
stay in one block, and a forward step within an end
cannot return there using only central and forward steps.

Only the first adjacent block now loses a term in the
first square of \eqref{ax28pe:squares}, namely \(B_{J-}B_{--}\).
It consists of two forward primes. In the cross term
with a retained path the circular Gaussian expectation
vanishes unless that path also consists of two forward
primes. Indeed the two unconjugated variables from the
omitted path require two conjugated variables in the
adjoint of the retained path. In every surviving pairing
the product of scalar factors is nonnegative. Each
forward edge has the factor \((1+t)/2\ge0\), and the
two minus signs on each path cancel. To check the sign,
on the triangle of \eqref{ax28pe:t} we have
\(0\le z\le1,\ |w|\le1-z\), so
\[
 -13-\frac{53^2}{4\cdot103}\le100t
       \le36-151z+152z^2\le37 .
\]
The rectangle approximations preserve \(t\ge-1\).
The remaining density factors in the exact displacement
integrals are nonnegative. Thus omitting this path
can only decrease the Gaussian value of this square.
The second square is unchanged on the adjacent blocks.
The block on \(J^2\) is unchanged throughout.

On the first diagonal end block the single and double
prime terms in either square are orthogonal to the central
term, by the same Gaussian pairing. Thus retaining only the
central term can only decrease the two squared norms. We get
\[
 \langle\mathcal R(U')\rangle\le
 -\mathcal A_1(g)-\mathcal L(t)+f(s)\delta_-
             +\langle\|YQ_0\|_2^2\rangle+C_+d-s^2G_1^2cd^2-KV_{\rm end} .
\]

Apply Lemmas~\ref{ax28ct:matrix} and~\ref{ax28ns:comm}
to \(X'\), with \(Z'=(U'-(U')^*)/\mathrm i\).
The rank and trace estimates for the simple zeros in
Lemma~\ref{ax28u:inertia} hold on every range of \(Q\).
In the proof of Proposition~\ref{ax28pe:bound} the changes
in the trace and the dimension in \eqref{ax28fc:low},
together with the term \(f(s)\delta_-\), now subtract
\[
       ((4+\alpha)s+\lambda_0+f(s))\delta_-=\gamma\delta_- .
\]
By \eqref{ax28ce:rank} and Lemma~\ref{ax28ce:sing},
\(\gamma\delta_-+\langle\|YQ_0\|_2^2\rangle<0.44013d\).
The positive part in \eqref{ax28ce:traces} contributes
at most \(23sd^2/(20\sqrt3)\). This proves \eqref{ax28ce:bound}.
\end{proof}

\subsection{The effect of the two end intervals}\label{ax28ce:variation}
In this subsection, we compare the integrals in
Lemma~\ref{ax28ce:finite} with their values for the
interval of length \(c\) in Section~\ref{ax28fd:uniform}.

\begin{proof}[Proof of Proposition~\ref{ax28ce:result}]
Denote by \(\Delta_d\) the value for \(b,g,t\) minus
the value for \(c,g_0,t_0\), divided by \(d\).
For an indeterminate \(z\) put
\[
 F(z)=\int_0^c f(zg_0),\qquad
 J(z)=z^2\int q(zh_{g_0})\,d\mu_1,\qquad
 Q(z)=\int_0^c g_0(y)q(s+z g_0(y))\,dy ,
\]
where \(d\mu_1\) in \(J(z)\) is formed with \(g_0\).
Changing variables on the middle interval gives
\begin{align*}
 \Delta_d\int f(g)
      &=2f(s)+\frac{\lambda F(\xi_0)-F(1)}d,\\
 \Delta_d\int q(h_g)\,d\mu_1
      &=\frac{\lambda^3 J(\xi_0)-J(1)}d+
              s\lambda\xi_0 c Q(\xi_0)+s^2 q(2s)(cd+d^2/3).
\end{align*}
Indeed the mean distance of a point in \(J_-\)
from \(d+\lambda y\) is \(d/2+\lambda y\). The two
ends together give \(d+\lambda c=c\), and the distance
integral with both variables in the ends is \(cd^2+d^3/3\).

\proofstep{The fourth moment}
Write \(V_\sharp=V_1^\circ(g_0)\) in the notation of
\eqref{ax28sc:data}. The part with both outer variables
in the middle interval is multiplied by \(\lambda^5\xi_0^4\).
For exactly one outer variable in the ends use
\((x+y)^2\le2(x^2+y^2)\) and reflection in the two
outer variables. Define
\begin{align*}
 D(x)&=s^2\left(d^3/24+\lambda x d^2/6\right)
       +\xi_0^2\lambda^2\int_0^x(x-z)(\lambda z+d/2)g_0(z)^2\,dz,\\
 V_e&=4s\xi_0\lambda\int_0^c g_0(x)D(x)\,dx.
\end{align*}
In fact, for \(u=d+\lambda x\),
\[
 D(x)=\frac1d\int_0^d\int_v^u
                      (u-y)(y-v) g(y)^2\,dy\,dv .
\]
Split at \(y=d\) and use \(y=d+\lambda z\) on the
second interval. The equal contribution when the other outer
variable is in \(J_+\) is included in \(V_e\).
After subtraction of \(V_{\rm end}\), pairs in the ends
lie in the same interval, with total area \(d^2\) and distance
at most \(d\).
Since \(\int_v^u(u-y)(y-v)\,dy=(u-v)^3/6\), we get
\[
 -K\Delta_d V_1^\circ+KV_{\rm end}/d
 \ge (1-\lambda^5\xi_0^4)KV_\sharp/d
       -K\left(V_e+ds^2(2g_1)^2d^3/12\right).
\]

\proofstep{The auxiliary Hermitian operator}
In \(\mathcal L_2(t)\) the factors other than
\(R(g(u),g(v))\) in \eqref{ax28pe:terms} acquire the factor
\(\lambda^3\xi_0^2<1\). On \(5/4\le x,y\le1.38\) and
\(\xi_0\le z\le1\), put \(w=x+y\). The formula for \(R\)
preceding \eqref{ax28ns:pair} and the chosen parameters give
\[
 \left|\frac d{dz}R(zx,zy)\right|
 =\left|2zP(x-y)^2+w\{L-2z(K/4-3P)w\}\right|\le0.0061 .
\]
Use \(2.5\xi_0\le zw\le2.76\) in the braces
and \(|x-y|\le0.13\).
Since \(\mathcal L_2(t_0)>12.27\cdot10^{-6}\) and
\(\int_0^{c/3}z(c-3z)\,dz=c^3/54\),
\[
 \Delta_d\mathcal L_2\le
 0.0061(1-\xi_0)(1.38)^2c^3/(54d)
 -(1-\lambda^3\xi_0^2)12.27\cdot10^{-6}/d .
\]
The parts of \(\mathcal L_3,\mathcal L_4\) with all
vertices in \(J\) are multiplied by \(\lambda^5\xi_0^4\).

For \(x\) in the middle
interval the increment in \(A,A_t\) is \(sdc\) and that
in \(D_0,D_t\) is \(2sd(x-b/2)\). By symmetrizing, the
part of \(\mathcal L_3\) from the ends divided by \(d\) is
\begin{multline*}
 \frac{Ks}{4}\int_{\substack{v<u\\u,v\in J}}
 g(u)g(v)(u-v)(1-t)
 \left\{c(1+t)(g(u)+g(v))\right.\\
 \left.{}-4\big((u-b/2)g(u)-(v-b/2)g(v)\big)\right\}\,dv\,du.
\end{multline*}
Symmetry and decrease of \(g\) with the distance from the
midpoint imply \((u+v-b)(g(u)-g(v))\le0\).
The braces are at least
\((c(1+t)-2(u-v))(g(u)+g(v))\), nonnegative on the
changed edges since \(u-v\le1/4,\ -0.21\le t\le0.38\) by \eqref{ax28pe:t}.

Put \(h=c-d\). At separation \(p\) the interval of changed
edges has length \(h-3p\) for \(0<p<h/3\).
For \(d<u<c\) we have
\[
 g(u)\ge\xi_0g_0(0)=
 \frac{\xi_0(1-29c^2/200)}{c(1-29c^2/600)}>5/4 .
\]
Hence the preceding contribution is at least
\[
 \frac{Ks}{2}(5/4)^3
 \int_0^{h/3}p(h-3p)\big(c(1-0.38^2)-2.42p\big)\,dp
 >0.000312 .
\]

All extra terms in \(\mathcal L_4\) are nonnegative.
A least vertex in the first interval makes the first and
third arguments of \(F\) in \eqref{ax28pe:terms} equal to one,
and a greatest vertex in the last makes the second and fourth
equal to one. In either case use \(4P-K/4>0,\ 2P-K/4<0\)
and \(|t|\le1\) in each term of \(F\).

Write \(p\) for the shorter step in \eqref{ax28pe:terms}.
Restrict to
\[
 0<v<d,\qquad d<p<h/3,\qquad d-v+p<z<c-v-2p .
\]
Only the least vertex lies outside \(J\). The step \(z\)
starting at \(v+p\) exceeds \(v+p-d\), while the step \(p\)
starting at \(v+z\) belongs to the triangle. Hence for
\(t'=t(v+z,v+z+p)\) we have \(F(1,t',1,1)=K(1-t')\).
By \eqref{ax28pe:t}, \(1-t'\ge0.64+1.51w-1.52w^2\)
with \(w=3p/h\). Integrating \(z\) on the indicated
interval and averaging over \(v\) gives
\((h-3p)(h-p+d)/2\). Including also the disjoint
reflected region gives the following lower bound for the
additional contribution divided by \(d\),
\[
 sK(5/4)^3\int_d^{h/3}p(h-3p)(h-p+d)
 (0.64+1.51w-1.52w^2)\,dp>0.001045 .
\]

For the numerical inequalities one may integrate the
quadratics and their powers using
\[
 \int_{0<v<u<c} v^i u^j (u-v)\,dv\,du
       =\frac{c^{i+j+3}}{(i+1)(i+2)(i+j+3)} .
\]
For \(KV_\sharp\) use the same polynomial integration as in
Section~\ref{ax28fd:uniform}. In particular \(KV_\sharp>0.001854\).
The comparisons are
\begin{align*}
 \Delta_d\int f(g)&>0.82513,&
 \Delta_d\int q(h_g)\,d\mu_1&>-0.19091,\\
 -K\Delta_d V_1^\circ+KV_{\rm end}/d&>-0.00074,&
 \Delta_d\mathcal L&>-0.00161 .
\end{align*}
In the last inequality use
\(\mathcal L_3(t_0)+\mathcal L_4(t_0)<384.01\cdot10^{-6}\).
Since \(\lambda_0>-0.02492\), we have
\begin{align*}
 \lambda_0+\Delta_d(\mathcal A_1(g)+\mathcal L(t))+KV_{\rm end}/d
     &>0.60694,\\
 C_++23sd/(20\sqrt3)-s^2G_1^2cd&<0.00256 .
\end{align*}
Here the second comparison uses the ten rational parameters
of Section~\ref{ax28fd:uniform} directly. Hence
\eqref{ax28ce:bound} gives
\[
 \sigma(\kappa_n-\kappa_*)>(0.60694-0.44013-0.00256)d>0.16424d .
\]
Now use \(\kappa_*>0.42181675\) and \(0.545200<\sigma<0.545201\).
Hence \(\kappa_n>0.42181675+0.16424d/0.545201>0.425205\).
\end{proof}

\section{The explicit bounds by degree}\label{sec:computation}
\sectionopening{In this section, we apply
Proposition~\ref{ax28x:angularmin} to the choice of angular
weights. Propositions~\ref{ax28dg:joint} and~\ref{ax28ml:combined}
give the corrections from the
functional equation. We compute the simple critical
percentages for \(2\le n\le32\), and the orbit bounds for
\(n=2,3,4,5\).
Section~\ref{ax28jo:values} completes the calculation for
the remaining degrees.}

\begin{proposition}[Explicit percentages]\label{ax28x:tableprop}
For \(2\le n\le32\) the entries in Table~\ref{ax28x:tab}
are strict lower bounds for the indicated percentages.
In the natural family average, more than half of the zeros
are simple and on the critical line for \(2\le n\le6\).
The proportion of reflection orbits exceeds \(3/4\) for
\(2\le n\le4\) and \(7/10\) for \(2\le n\le11\).
\end{proposition}

\begin{papertable}{Lower bounds in percent for simple critical zeros and reflection orbits}\label{ax28x:tab}
\small\setlength{\tabcolsep}{2.65pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}rrrrr@{\hspace{1.1em}}rrrrr@{}}
\toprule
\(n\)&\(k_s\)&\(k_b\)&\(100\kappa_n\)&\(100\kappa_n^{\rm orb}\)&
\(n\)&\(k_s\)&\(k_b\)&\(100\kappa_n\)&\(100\kappa_n^{\rm orb}\)\\
\midrule
2&100000&100000&67.3012&81.6105&18&78846&78163&45.0127&69.5910\\
3&100000&98266&60.1934&76.4632&19&77379&77244&44.1193&69.1282\\
4&100000&96300&58.4738&75.1444&20&76656&76718&43.6834&68.9014\\
5&96774&88293&53.3099&73.1892&21&76852&76935&43.9493&69.0333\\
6&91972&84911&50.8677&72.1730&22&77185&77198&44.2624&69.1923\\
7&87456&82889&49.1027&71.3523&23&76542&76626&43.6197&68.8707\\
8&84605&82451&48.7510&71.3382&24&76097&76253&43.2698&68.6957\\
9&84455&82852&48.2438&71.0913&25&76333&76444&43.5041&68.8075\\
10&84768&83363&48.3342&71.1064&26&76499&76637&43.7616&68.9372\\
11&82056&80452&46.4204&70.2471&27&76092&76236&43.2754&68.6999\\
12&80012&79093&45.7279&69.9071&28&75836&75961&43.0039&68.5626\\
13&80140&79369&45.8880&70.0238&29&75947&76106&43.1912&68.6562\\
14&80369&79881&46.2464&70.2451&30&76127&76271&43.4164&68.7631\\
15&78886&78383&44.9434&69.5528&31&75806&75965&43.0337&68.5814\\
16&77632&77499&44.3824&69.2436&32&75578&75761&42.8057&68.4714\\
17&78005&77822&44.6489&69.3917&&&&&\\
\bottomrule
\end{tabular}
\end{papertable}

Write the percentages in Table~\ref{ax28x:tab} as
\(p_0/10^4,\ p_{\rm orb}/10^4\), respectively. The support
lengths are \(k_s/10^5\) for the simple critical zeros and
\(k_b/10^5\) for the reflection orbits. For both estimates
take \(D_l=\mathcal D_{n,l}\) as in \eqref{ax28x:angularlp}
and \(D(x)=D_l\) for \(\beta_l<x<\beta_{l+1}\).

\begin{proof}
\proofstep{Simple critical zeros}
Take \(b=k_s/10^5\). The parameters in
Tables~\ref{ax28dc:a} and~\ref{ax28dc:b} satisfy
\eqref{ax28fc:par} and the tests of Lemma~\ref{ax28ns:roots}.
For the latter, use \eqref{ax28fd:bern} on the positive and
negative half-lines. For a conditional inequality
\(p\ge0\) when \(q_1,\ldots,q_i>0\), use the list
\(p,-q_1,\ldots,-q_i\). Check the nonnegativity of all
coefficients of at least one member on each subinterval.
Use the degree of each polynomial for its change of basis.
In these \(31\) cases at most \(26\) successive
bisections on any one interval suffice.

\proofstep{Choice of the density}
Put \(m=256/b\). Write \(g_x\) for the step function with
values \(x_i\) on \([i/m,(i+1)/m)\), \(0\le i<256\).
To specify the coefficients, let \(\widetilde{\mathcal A}(x)\)
be the polynomial on the right of \eqref{ax28fc:objective}
with \(g=g_x\) and \(V_D^\circ\) replaced by
\[
 V_D=2\int_{0<v<z<u<b}
 D(u-v)g(u)g(v)g(z)^2(u-z)(z-v)\,dv\,dz\,du .
\]
This expression uses the two orders separately. We use it only
to choose the density. In the final inequality we use
\(V_D^\circ\) and add \(\mathcal L(t)\) as in
\eqref{ax28pe:result}.

Begin with \(x_i=10^{-9}\lfloor10^9/b\rfloor\).
Perform the following simultaneous update \(36\) times,
\[
 y_i=x_i+\frac{m}{6\sigma}\,
          \frac{\partial\widetilde{\mathcal A}}{\partial x_i}(x),
 \qquad \sum_i(y_i-\lambda)_+=m,\qquad
 x_i\longleftarrow10^{-9}\lfloor10^9(y_i-\lambda)_+\rfloor .
\]
The \(256\) variables are independent in the differentiation.
The equation for \(\lambda\) has a unique solution, obtained
by sorting the \(y_i\) in decreasing order. The list stays
symmetric by reflection. Normalize only after the last update,
\[
 g_i=\frac{mx_i}{\sum_jx_j},\qquad g=g_{(g_i)} .
\]
In particular \(\int_I g=1\). The iteration defines a
finite list of rational numbers, so we need no convergence
of the iteration.

\proofstep{Integration of the step functions}
For \(i\le j\) put \(mu=j+r,\ mv=i+s,\ t=j-i+r-s\).
In the following integral \(0<r,s<1\) and \(t>0\). Write
\[
 \mathcal I_{ij}(G)=\iint_{t>0} D(t/m)G(r,s)\,dr\,ds,\qquad
 P_t(x)=3tx^2-2x^3,\qquad e=\lfloor r+s\rfloor .
\]
Put
\begin{align*}
 U_{ij}&=g_i^2t^3+
   \sum_{k=i+1}^j(g_k^2-g_{k-1}^2)P_t(j+r-k),\\
 W_{ij}&=g_ig_jt^3+\sum_{k=i+1}^j(g_k-g_{k-1})g_{i+j-k+e}
                 \big(2P_t(j+r-k)-t^3\big).
\end{align*}
For the two integrals in \eqref{ax28fc:objective} we have
\[
 \int_I f(g)=\frac1m\sum_i f(g_i),\qquad
 \int q(h_g)\,d\mu_D=\frac1{m^3}
 \sum_{i\le j}g_i g_j q(g_i+g_j)\mathcal I_{ij}(t).
\]
For the quartic terms we have
\begin{equation}\label{ax28sc:sum}
 \begin{aligned}
 3m^5 V_D&=\sum_{i\le j}g_i g_j\mathcal I_{ij}(U_{ij}),\\
 6m^5 V_D^\circ&=\sum_{i\le j}g_i g_j\mathcal I_{ij}(U_{ij}+W_{ij}).
 \end{aligned}
\end{equation}
Indeed \(P_t(x)=6\int_0^x y(t-y)\,dy\).
Start with \(g_i^2\) at \(v\) and add the jumps of \(g^2\)
at \(k/m\) when integrating in \(x\) over \([v,u]\).
This gives \(U_{ij}\). In the integral with
\(g(x)g(u+v-x)\), the jump at \(k/m\) is
\((g_k-g_{k-1})g_{i+j-k+e}\) for almost all \(r,s\).
The opposite jump occurs at \(u+v-k/m\).
Since \(P_t(t-y)=t^3-P_t(y)\), the two give \(W_{ij}\).
This proves \eqref{ax28sc:sum} by expanding the square and
reflecting the middle variable.

For the evaluation take \(t,r\) as variables. With \(l=j-i\)
the bounds for \(r\) are \(\max(0,t-l)\) and
\(\min(1,1+t-l)\). Split at their midpoint \((1+t-l)/2\)
to keep \(e\) fixed. Split the interval
\((\max(0,l-1),l+1)\) for \(t\) at \(l\) and all \(m\beta_j\)
in it. The integrals are now of polynomials with rational
coefficients.

\proofstep{Coefficients of the short shifts}
Take \(r_0=\min(b,b_n,(b+3/4)/2)\) in
\eqref{ax28pe:triangle}. For cell indices \(0\le i\le j<256\),
take the coefficient on the corresponding rectangle and its
reflection in the diagonal to be
\begin{equation}\label{ax28pe:cell}
 t_{ij}=
 \begin{cases}
 -a_n/100 & \max(j+1,256-i)+j+1-i\le mr_0,\\
 1 &\text{otherwise}.
 \end{cases}
\end{equation}
Diagonal cells with \(t_{ii}\ne1\) are admissible through the
approximation at the end of the proof of
Proposition~\ref{ax28pe:bound}.
Thus \(t=1\) outside \(\mathcal S\) and its reflection.
The integers in increasing degree order are
\begin{align*}
 (a_n)_{2\le n\le17}&=(33,56,65,48,28,26,25,23,21,18,16,15,15,13,11,12),\\
 (a_n)_{18\le n\le32}&=(13,10,9,9,10,9,8,9,9,8,7,8,8,7,6).
\end{align*}
For \(\mathcal L_2,\mathcal L_3\) integrate first in
the second variable, splitting at cell endpoints and on the
diagonal. The resulting polynomials in the first variable
have degree at most four on each cell, since \(g\) is constant
there and \(A,A_t,D_0,D_t\) are at most quadratic.

For \(\mathcal L_4\) use units of \(1/m\). The four
coordinates \(mv,m(v+s),m(v+z),m(v+s+z)\) have integer
parts
\[
 i,\quad i+d,\quad i+e,\quad i+d+e+q,\qquad
 0\le d\le e,\quad q\in\{-1,0,1\}.
\]
Keep all four indices in \([0,255]\).
Use \(g,t\) at these cells to evaluate the four densities
and \(F\) in \eqref{ax28pe:terms}. Multiply their product by
\[
 \frac{W_q(d,e)}{120m^5(1+\ind_{d=e})},\qquad
 \begin{array}{ll}
 W_1=5(4de+2d+2e+1),&
 W_{-1}=5(4de-2d-2e+1)\ind_{d>0},\\
 W_0=80de\quad(d>0),&
 W_0=10e+\ind_{e=0}\quad(d=0).
 \end{array}
\]
Indeed, with \(V,Y,Z\) the fractional parts of the first
three coordinates, integrate
\((d+Y-V)(e+Z-V)\) on the unit cube with both factors
positive. The domain for \(q=1\) is
\(V+(1-Y)+(1-Z)\le1\), and that for \(q=-1\) is
\(Y+Z<V\) if \(d>0\), empty otherwise.
The simplex formula in Section~\ref{ax28fd:uniform} gives
\(W_{\pm1}/120\). The total integral is \(de+1/12\)
for \(d>0\), \(e/6+1/24\) for \(d=0<e\), and \(1/20\)
for \(d=e=0\). Subtraction gives \(W_0/120\).
When \(d=e\), symmetry in \(Y,Z\) gives the factor \(1/2\)
for \(s<z\). The factor \(F\) is invariant under interchanging
the two displacements.

\proofstep{The longer shifts in the two squares}
We give the additional terms from Proposition~\ref{ax28dg:joint}.
For \(0\le U\le T_0\) and \(D\ge1\) put
\begin{equation}\label{ax28dg:round}
 \begin{aligned}
 r_-(t)&=10^{-12}\lfloor10^{12}\sqrt t\rfloor,\quad
 r_+(t)=r_-(t)+10^{-12},\\
 \Delta_D(T_0,U)&=\big(r_-((D-1)U)-r_+(T_0-U)\big)_+^2 .
 \end{aligned}
\end{equation}
If \(L_{v,x}\le T_0\) and \(F_{v,x}L_{v,x}\ge U\), we have
\[
 L_{v,x}\big(D-\mathcal C(D,F_{v,x})\big)\ge\Delta_D(T_0,U).
\]
Indeed the left side equals
\((\sqrt{(D-1)F_{v,x}L_{v,x}}-\sqrt{(1-F_{v,x})L_{v,x}})_+^2\).

Let \(h=1/m\). For \(i<j\) restrict \(v,v+x\) to cells
\(i,j\), respectively. Intersect the range of \(x\) with
each angular interval above \(b_n\), omitting intersections of
zero length. Write \([a,c]\) for the resulting interval and
\(D\) for its angular coefficient. The corresponding set
\(E\) of pairs \((v,x)\) has area
\[
 |E|=h^2\int_{a/h-j+i}^{c/h-j+i}(1-|u|)_+\,du .
\]
Put \(\alpha_0=(a+b_n-1)/2,\ k_0=\lfloor\alpha_0/h\rfloor\).
For \((t_0,z_0)=(0,1)\) take \(T_0=c,\ U=\alpha_0\).
For \((t_0,z_0)=(1,\omega)\), with \(\omega=(3\nu+L)/K\) as in
Proposition~\ref{ax28dg:joint}, put
\[
 A=\omega-\frac{g_i+g_j}2,\qquad
 T_0=cA^2+2\int_{ih}^{(j+1)h}
          (y-ih)((j+1)h-y)g(y)^2\,dy .
\]
This majorizes \(L_{v,x}\) by \((s+t)^2\le2(s^2+t^2)\)
and reflection in the middle of \([v,v+x]\).
With \(u_k=(k+1/2)h\) take
\begin{align*}
 B_-(u)&=A+\int_{(i+1)h+u}^{jh-u}g(y)\,dy,\qquad
 B_+(u)=A+\int_{ih+u}^{(j+1)h-u}g(y)\,dy,\\
 U&=h\sum_{k=0}^{k_0-1}
                \max\{0,B_-(u_k),-B_+(u_k)\}^2 .
\end{align*}
Here \(2k_0\le j-i-1\), since \(a\le(j-i+1)h\)
and \(2h\le1-b_n\) whenever these intervals occur.
On \([0,k_0h]\), \(B_-\le R_{v,x}\le B_+\).
Both bounds are affine on each cell in \(u\). Their
midpoint values therefore bound the mean of \(R_{v,x}\)
on the cell. Cauchy--Schwarz gives \(U\le F_{v,x}L_{v,x}\).

\proofstep{Evaluation}
For the two pairs \((t_0,z_0)\) define
\[
 Z_{t_0,z_0}=\sum_E |E|g_i g_j\Delta_D(T_0,U),\qquad
 Z=KZ_{1,\omega}+(2-\tau-K\omega^2)Z_{0,1}.
\]
The integrals in \(T_0,U\) are sums over the cells of \(g\).
For the \(31\) degrees the rational comparisons give
\[
 p_0<
 \frac{10^6}{\sigma}
 \left(2+\alpha+(b-\tfrac12)\lambda_0+\tfrac12\lambda_2+
                         \mathcal A_D(g)+\mathcal L(t)+Z\right)
 <p_0+1 .
\]
For example, the middle expression lies between
\(584738.91\) and \(584738.92\) in degree four and between
\(533099.97\) and \(533099.98\) in degree five.
Propositions~\ref{ax28pe:bound} and~\ref{ax28dg:joint}
give the bounds for the simple critical zeros. Without
\(\mathcal L(t)+Z\) the bound of Proposition~\ref{ax28sc:main}
alone falls short of \(p_0\) in every degree.

\proofstep{The coefficient for reflection orbits}
We specify one step function \(\widehat D\) in each degree.
Take \(\widehat D=1\) below \(b_n\). On every angular
interval \((\beta_l,\beta_{l+1})\) with \(l\ge1\) use
the cuts
\[
 p=8,\qquad d_j=j(\beta_{l+1}-b_n)/16
                     \quad(0\le j\le8)
\]
in Proposition~\ref{ax28ml:combined}. Divide the angular
interval into \(96\) equal parts. On a part \([a,c]\) put
\begin{align*}
 y&=(a+b_n-1)/(2a),\qquad
 Z(t)=c^2t(1-t),\qquad B(z)=1-z+z^2/4-z^3/36,\\
 P(w)&=\frac{\displaystyle\int_0^w
      \bigg(B(Z(t))\sum_{j=0}^9\frac{a^j(1-2t)^j}{j!}\bigg)^2dt}
      {1+c^2/3+c^4/18}.
\end{align*}
Use \(V_0^-=V_0^+=\max\{69/100,P(y)\}\) and take
\[
 V_j^-=P(y-d_j/a),\qquad
 V_j^+=\max\{V_0^+,P(y+d_j/a)\}\quad(1\le j\le8),
 \qquad V_9^-=0,\quad V_9^+=1 .
\]
Then \(V_j^\pm\le F_j^\pm\) for \(a<x<c\).
Indeed on substituting \(u=xt\) in \(\mathcal F_x\)
the upper endpoint is at least \(y\pm d_j/a\), since
\(2d_j\le1-b_n\). The polynomial \(B\) is positive
and decreasing on \([0,1/4]\). The alternating series
and \(x^2t(1-t)\le Z(t)\) give the lower bound \(B(Z(t))\)
for the series in \(R_x(xt)\). Use
\(x(1-2t)\ge a(1-2t)\ge0\) for the exponential and
\eqref{ax28dg:omitted} for the denominator.

We may use \(V_j^\pm\) in place of \(F_j^\pm\) to
get an upper bound in \eqref{ax28ml:bound}. Indeed the
coefficients of the successive masses are nondecreasing
in the order \(u_9,\ldots,u_1,v_1,\ldots,v_9\).
Apply summation by parts, since the new cumulative
masses in that order are no larger than the original ones.
Use the resulting pairs
\[
              (U_j,W_j)=(V_{j-1}^--V_j^-,V_j^+-V_{j-1}^+).
\]
Read the pairs from left to right. After adjoining a pair
to the list, as long as the last two pairs, \((U,W)\) followed
by \((U',W')\), satisfy \(UW'>U'W\), replace them by their sum.
This uses a common parameter \(z\) on the joined intervals.

For each remaining pair minimize
\(D(U/(1+(D-1)z)+W/(1-z))\) on \(0\le z<1\).
The minimizing \(z\) is nondecreasing in \(U/W\), hence
the choices are admissible. In fact the derivative changes
sign at
\[
 z=\frac{\sqrt{(D-1)U}-\sqrt W}
         {\sqrt{(D-1)U}+(D-1)\sqrt W}
\]
if the numerator is positive, and otherwise take \(z=0\).
Use limits for \(W=0\). The decrease from \(D(U+W)\)
is \((\sqrt{(D-1)U}-\sqrt W)_+^2\). Thus with
\[
 M_0'=\max\left\{\Delta_D(1,V_0^-),
                       \sum_{(U,W)}\Delta_D(U+W,U)\right\}
\]
we may take \(C=D-M_0'\) in Proposition~\ref{ax28ml:combined}.
The first choice uses a single \(z\) on all intervals.

Set \(e=3c/100\) for \(n=3,4\), \(e=3c/160\) for \(n=5\)
and \(e=0\) for \(n\ge6\). If \(e=0\) set \(M'=M_0'\).
Otherwise take
\[
 M'=\max\{\Delta_D(1,2/3),
    (r_-((1-e^2)M_0')-e\,r_+(D-M_0'))_+^2\}.
\]
Finally set
\begin{equation}\label{ax28dg:factors}
 \widehat D(x)=D-10^{-6}\lfloor10^6M'\rfloor\qquad(a<x<c).
\end{equation}
For \(n\ge6\) this gives a valid coefficient in
\eqref{ax28dg:output}. For \(n=3,4,5\) the weight below
satisfies \(3x\|q\|_\infty/5\le e\). Use
\eqref{ax28ml:angle} and Corollary~\ref{ax28dg:weight}.
In degree two \(b_2=1\).

\proofstep{Reflection orbits in degrees two through five}
In the remainder of this proof use \(D=\widehat D\).
Put \(b=k_b/10^5\) with \(k_b\) from Table~\ref{ax28x:tab}.
On \(0\le x\le1\) take
\[
 q(bx)=Q(x)=\frac{a}{10}x^2(1-x)^2,\quad
 V(x)=1-Q(x),\quad W(x)=1-Q(x)^2 ,
\]
where
\[
 a=\begin{cases}
 8,& n=2,3,4,\\
 5,& n=5 .
 \end{cases}
\]
The constant term in \eqref{ax28mob:integral} is
\(ba^2/63000\) by the beta integral.
We give a polynomial recursion for the first five terms of the
series. Define
\begin{align*}
 P_1(x,t)&=t,\\
 P_{j+1}(x,t)&=\int_0^t P_j(x,r)V(x+r)^2(t-r)\,dr
                                   \quad(1\le j<5).
\end{align*}
Use \(R_j=P_j\) for \(j=1,3,4,5\) and put
\[
 R_2(x,t)=\int_0^t r(t-r)
     \left(\frac{V(x+r)+V(x+t-r)}2\right)^2\,dr.
\]
Then an upper bound for the \(j\)-th term, \(1\le j\le5\), is
\begin{equation}\label{eq:orbit-polynomial}
 T_j=j!b^{2j+1}\int_0^1 D(bt)
       \int_0^{1-t}W(x)W(x+t)R_j(x,t)\,dx\,dt .
\end{equation}
Indeed, write \(x=v/b\), \(t=s_j/b\) in
\eqref{ax28mob:integral} and scale each gap by \(b\).
For \(j=2\) we average the two orders before squaring.
For \(j\ge3\) majorize the square of the average by the
average of the squares. By symmetry of the simplex the latter
has the same integral as \(w_j^2\). Fixing the last gap
\(t-r\) gives the recursion by induction.

For \(6\le j\le18\) use \(\bar w_j^2\le1\), giving
\[
 T_j=\frac{j!}{(2j-1)!}
             \int_0^b (b-t)D(t)t^{2j-1}\,dt
\]
as an upper bound. The remaining terms are at most
\(e_n=2^{n+1}19!/39!\), since \(D_l\le|M_0|\le2^n\)
and successive terms with \(D=1\) have ratio less than \(1/2\).

For clarity, the recursion integrates \(r^i(t-r)\) to
\(t^{i+2}/((i+1)(i+2))\), and the inner integral in
\eqref{eq:orbit-polynomial} integrates \(x^i\) to
\((1-t)^{i+1}/(i+1)\). Split the last integrals at the
discontinuities of \(D(bt)\) or \(D(t)\) and use
\(\int_u^v t^i\,dt=(v^{i+1}-u^{i+1})/(i+1)\).
Writing \(B(b,D,a)=b-ba^2/63000-\sum_{j=1}^{18}T_j\),
the rational comparisons in these four degrees are
\[
 p_{\rm orb}<10^6\big(B(b,D,a)-e_n\big)<p_{\rm orb}+1 .
\]
For instance, in degree four we have \(b=0.96300\),
\(a=8\) and \(p_{\rm orb}=751444\). In degree five we have
\(b=0.88293\), \(a=5\) and \(p_{\rm orb}=731892\).
Propositions~\ref{ax28pe:bound}, \ref{ax28dg:joint}
and~\ref{ax28ml:combined} prove the bounds for the simple critical
zeros for \(2\le n\le32\). Theorem~\ref{ax28tri:main} and
Proposition~\ref{ax28ml:combined} prove those for the reflection
orbits for \(2\le n\le5\). The orbit
bounds for \(6\le n\le32\), with the same \(k_b\) and
\(\widehat D\), are proved in Section~\ref{ax28jo:values}.
\end{proof}

\begin{papertable}{Coefficients in the comparison of the positive eigenvalues in units of \(10^{-11}\)}\label{ax28dc:a}
\small\setlength{\tabcolsep}{3.2pt}
\renewcommand{\arraystretch}{1.03}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
\(n\)&\(\nu\)&\(\alpha\)&\(\lambda_0\)&\(\lambda_1\)&\(\lambda_2\)\\
\midrule
2&-9327338900&118925242600&-100&-109317668100&-159286100600\\
3&-60473096400&819218364500&-100&-754909114800&-1099355845600\\
4&-72887091400&996020146900&-100&-918183558700&-1337338208500\\
5&-126863210830&1786555492622&-21&-1649667425203&-2408054591582\\
6&-99249845921&1396539370807&-5430969952&-1289923767085&-1883999879835\\
7&-59888390045&827295339185&-4016974244&-763641581704&-1116182845577\\
8&-32790760700&439252862200&-2302445300&-404908584200&-591645490600\\
9&-35639150000&479698204800&-2621101200&-442292877100&-646381516900\\
10&-40889525124&554556864903&-3252512141&-511493860256&-747654888841\\
11&-20890022600&273143064900&-1182351900&-251502272100&-367298028300\\
12&-6003580202&74477530597&-148453103&-68393760498&-99658270863\\
13&-7461955100&93200926100&-223853700&-85618460000&-124799654500\\
14&-9189528545&115638478326&-332164729&-106271831794&-154958948948\\
15&-1135970800&13754483600&-7404900&-12614575000&-18358894300\\
16&6720403400&-76686841400&-254622500&70095151600&101649456600\\
17&3766285400&-44026768100&-74149500&40298672200&58527855900\\
18&4047817600&-47220079200&-80021200&43216658400&62759354000\\
19&7470659100&-84680459500&-321460800&77371183500&112152934500\\
20&11020709900&-120437770300&-792094300&109799267900&158775429200\\
21&11025159000&-120478450200&-799930600&109835695600&158827168900\\
22&9745626500&-108043935300&-593535700&98586933700&142701935200\\
23&12320050146&-132402929267&-1052913972&120582045708&174172519968\\
24&13810128300&-144848501700&-1440561200&131713316600&189938116600\\
25&13009150026&-138387970933&-1207820523&125952313091&181807589811\\
26&12939836300&-137799216100&-1199890900&125424692600&181058606600\\
27&13658675900&-143682005300&-1388065800&130677578400&188484546800\\
28&14053405500&-146673636800&-1510442200&133331028000&192208430400\\
29&14123044100&-147186639300&-1538758600&133784936400&192846857500\\
30&13952241700&-145937433200&-1483743300&132680560300&191302533400\\
31&14277330500&-148275634900&-1593214500&134744530300&194186405000\\
32&14656710500&-151286512700&-1707017600&137425834500&197966048300\\
\bottomrule
\end{tabular}
\end{papertable}

\begin{papertable}{Coefficients in the mean squares in units of \(10^{-11}\)}\label{ax28dc:b}
\small\setlength{\tabcolsep}{3.2pt}
\renewcommand{\arraystretch}{1.03}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
\(n\)&\(\Delta\)&\(K\)&\(P\)&\(L\)&\(\tau\)\\
\midrule
2&-89822329100&3575515700&280235700&1105798900&-2021512000\\
3&-622438502400&71977274700&3836153700&43763410400&-63265608000\\
4&-757540536500&93030474800&4949497200&56651971400&-82133507900\\
5&-1365583246097&188664363797&10024893645&115166911183&-173410322800\\
6&-1068286466489&144976506483&7366367047&83234193489&-117408896416\\
7&-631644235191&74785847595&3766076222&41319378721&-55924865700\\
8&-334145294300&30726857400&1553842800&16051871600&-20544844900\\
9&-365113814500&35063433500&1766592200&18389449900&-23515099300\\
10&-422464031385&43414282489&2174041609&22912310773&-29217477668\\
11&-207162955700&14610682500&750917700&7367689300&-9323080700\\
12&-56107915541&1495362707&80199632&681317711&-826793801\\
13&-70277902100&2263365200&120571400&1042624400&-1264000800\\
14&-87281789225&3350770745&177165219&1559567303&-1884606910\\
15&-10330826700&57605500&3939000&13499300&-16419300\\
16&57099840000&2188459000&128895200&810007100&-959658500\\
17&32898217000&667509700&38224200&264565500&-315776000\\
18&35273494100&774344200&44398000&313149300&-384982000\\
19&62990922700&2721141100&161641800&984434600&-1162703600\\
20&89079172900&5995903900&383303700&1740423300&-2007524900\\
21&89106473300&5997921600&383671600&1730932800&-1984328200\\
22&80094172000&4688104600&289411200&1518478400&-1764281300\\
23&97658345287&7414532883&500916631&1736401227&-1957848799\\
24&106384083200&8956315100&677556300&1000295400&-1016000600\\
25&101891724777&8166852895&575398141&1562930959&-1739770993\\
26&101475084400&8088859600&567423300&1576952900&-1743411400\\
27&105582568000&8820885900&656595900&1153813200&-1218282000\\
28&107629078000&9166487900&713377400&731095100&-694599000\\
29&107976565300&9219509000&724126500&632064300&-564143800\\
30&107129172800&9082365100&698072300&852189200&-834403700\\
31&108705245800&9328599500&749140900&390588700&-264944100\\
32&110796671900&9819785700&799259300&247616800&-74171100\\
\bottomrule
\end{tabular}
\end{papertable}

\part{The proportion of forms}

\section{The variance beyond half support}\label{sec:variance-plus}
\sectionopening{In this section, we extend Proposition~\ref{ax28y:var}
to the range \(0<b'<\tau_n\), where
\begin{equation}\label{eq:tau}
 \tau_n=\frac12+\frac{1}{2n^2}<b_n .
\end{equation}
Sections~\ref{ax28v:section} and~\ref{ax28cv:section} use these estimates to count forms
having a prescribed proportion of simple critical zeros.}

We treat primes and products of primes together. After
removing a common divisor of the two Hecke indices we are led
either to equal determinants or to coprime divisors of the
determinants. In the latter case their ratio is prescribed up
to \(O(T^{-1+\epsilon})\) on a logarithmic scale. We vary one basis vector
at a time.

Taking differences preserves both divisibilities
and makes the corresponding vectors of the two matrices equal.
When the matrices agree, their common determinant is too small
to be a nonzero multiple of the product of the two divisors. We count the differences
which make either determinant zero by averaging over the
remaining vectors.

\begin{proposition}[The variance for larger support]\label{ax28da:range}
Let \(n\ge2\). The conclusions of Proposition~\ref{ax28y:var}
hold whenever
\begin{equation}\label{ax28da:support}
 0<b'<\frac12+\frac1{2n^2}
\end{equation}
and \(\epsilon>0\) is sufficiently small in terms of \(n,b'\).
\end{proposition}

\subsection{Integral vectors in a rational subspace}
\label{ax28da:lattices}
In this subsection, we bound the contribution of the systems
for which a determinant vanishes or all its coefficients have
a large common divisor. Both estimates will be used in
Lemma~\ref{ax28da:count}.
Let \(1\le d<n\) and \(1\le X_1\le\cdots\le X_d\le T^{\theta}\)
for fixed \(\theta>0\). Write \(W=(w_1,\ldots,w_d)\) for an
ordered system of independent vectors of \(\mathbb Z^n\)
with \(\|w_i\|\le C X_i\), where \(C\) is fixed. Put
\[
 \Lambda(W)=\mathbb Z^n\cap\operatorname{span}_{\mathbb R}
                      \{w_1,\ldots,w_d\},\qquad
 V=\prod_{i=1}^d X_i^n .
\]
Write \(D(W)\) for the index of the lattice generated by the
\(w_i\) in \(\Lambda(W)\). By the Smith normal form it is
the gcd of the minors of order \(d\) of the matrix with
entries \((w_i)_l\) in positions \((i,l)\).

\begin{lemma}[Averages over systems of integral vectors]\label{ax28da:average}
Suppose the successive minima of \(\Lambda(W)\) lie in
\([s_i,2s_i)\), \(1\le i\le d\), with fixed nondecreasing
dyadic \(s_i\). The number of systems \(W\) is
\begin{equation}\label{ax28da:minima}
 \ll V\left(\prod_{i=1}^d\frac{s_i}{X_i}\right)^{n-d}.
\end{equation}
Without the restriction on the minima, for \(M,H\ge1\) and
every \(\rho>0\) we have
\begin{align}
 \#\{W:D(W)\ge M\}&\ll_\rho T^\rho V M^{-(n-d)},
 \label{ax28da:gcd}\\
 \sum_W\#\{v\in\Lambda(W):\|v\|\le H\}
 &\ll_\rho T^\rho V\prod_{i=1}^d\max(1,H/X_i).
 \label{ax28da:inspan}
\end{align}
\end{lemma}
\begin{proof}
A lattice with successive minima \(\lambda_i\) has a basis
\(u_i\) of lengths \(O_n(\lambda_i)\). To see this, choose
independent vectors of lengths at most \(\lambda_i\) successively.
Extend a basis of the intersection of the lattice with the span
of the first \(i-1\) vectors to one for the first \(i\).
The former intersection is primitive of corank one in the latter.

The projection of the latter lattice onto the orthogonal complement
of the old span in the new one is therefore cyclic. Its generator
has length at most \(\lambda_i\). Lift this generator and subtract
multiples of the old basis vectors to put the parallel component
in their centered parallelepiped. Induction gives the assertion.

For the specified minima, Minkowski's second theorem gives
covolume \(\asymp\prod_i s_i\). In the basis just constructed,
the coefficient of \(u_i\) in a vector of norm at most \(H\)
is \(O_n(H/s_i)\), by Cramer's rule in the real span.
Thus the number of lattice points in that ball is
\begin{equation}\label{ax28da:ball}
 \ll_n\prod_{i=1}^d\max(1,H/s_i).
\end{equation}
The number of possible lattices is
\[
 \ll_n\prod_{i=1}^d s_i^n\prod_{i<l}\frac{s_i}{s_l}.
\]
Indeed count their integral bases of lengths \(O_n(s_i)\).
Each lattice has \(\gg_n\prod_{i<l}(s_l/s_i)\) such bases,
by replacing each \(u_l\) by
\(u_l+\sum_{i<l}m_{li}u_i\) with independent integral
\(0\le m_{li}\le s_l/s_i\), using the original vectors on the
right and a sufficiently large constant in the length bounds.

We have \(s_i\ll X_i\) by independence of the first \(i\)
vectors of \(W\). For fixed lattice the number of choices of
\(w_i\) is
\[
 \ll \prod_{l=1}^d\max(1,X_i/s_l)
 \ll \frac{X_i^d}{\prod_l s_l}\prod_{l>i}\frac{s_l}{s_i}.
\]
Multiplication cancels the ratios in the bound for the number
of lattices and proves \eqref{ax28da:minima}.
The condition \(D(W)\ge M\) gives
\(M\prod_i s_i\ll\prod_i X_i\) by comparing covolumes.
This proves \eqref{ax28da:gcd} after summing over the
\(O((1+\log T)^d)\) choices of minima. For
\eqref{ax28da:inspan}, multiply \eqref{ax28da:minima} by
\eqref{ax28da:ball}. Since \(n-d\ge1\), each factor
\((s_i/X_i)^{n-d}\max(1,H/s_i)\) is
\(O(\max(1,H/X_i))\). Summing gives the result.
The last two estimates also apply after permuting the
length bounds and the corresponding vectors together.
\end{proof}

\subsection{The two determinants}\label{ax28da:determinants}
In this subsection, we apply Lemma~\ref{ax28da:average}
to two determinants that differ by a translation of the
matrix entries. Fix \(n\ge2\) and put
\[
 0<\Delta<1/n,\qquad Y_1=T^{(n+\Delta)/2},\qquad
 \eta=\frac1{10n^2},\qquad 0<\epsilon<\eta,\qquad
 \delta=T^{-1+\epsilon}.
\]
For a rational matrix \(\gamma\) of positive determinant
write \(r=|C_\gamma|\), \(r'=|C_{\gamma^{-1}}|\) as in
Section~\ref{sec:finite-hecke}. In particular
\(\det\gamma=r'/r\). Define
\[
 \sigma_\Delta=\max\{n\Delta,(n-1)\Delta+(n-2)\eta\}<1 .
\]

\begin{lemma}[Two determinant conditions]\label{ax28da:count}
Let \(T^{n-\eta}/2\le Q\le 2Y_1^2\). Count nonintegral
\(\gamma\) with \(r,r'\asymp Q\) and
\(\min_{z\in Z}\|\gamma-z\|\ll\delta\). Impose either one of
the following conditions.
\begin{enumerate}
\item We have \(r=r'\).
\item For fixed positive integers \(\alpha,\beta_1\) with
\(a_{\circ}=\alpha\beta_1\), and a fixed real \(P_1>0\), suppose
\begin{equation}\label{ax28cv:scales}
 Q\ll Y_1^2/a_{\circ},\qquad
 a_{\circ} Q/Y_1\ll P_1\ll \sqrt{a_{\circ} Q}.
\end{equation}
There are positive integers \(u\mid r,\ v\mid r'\) satisfying
\begin{equation}\label{ax28cv:close}
 P_1\le\alpha u<2P_1,\qquad
 0<|\log(\alpha u/(\beta_1v))|\ll\delta,\qquad
 (\alpha u,\beta_1v)=1 .
\end{equation}
\end{enumerate}
In either case the number of matrices is
\begin{equation}\label{ax28da:bound}
 \ll_\rho Q^n T^{-1+\sigma_\Delta+(n^2+1)\epsilon+\rho}
 \qquad(\rho>0).
\end{equation}
The implied constant is uniform in the parameters of the second
condition for fixed constants in the size restrictions.
\end{lemma}
\begin{proof}
Multiplication by a central sign allows us to assume
\(\|\gamma-I\|\ll\delta\).

\proofstep{Bases and multiplicity}
Take nondecreasing dyadic \(R_i\le\lambda_i<2R_i\) for the
successive minima of \(\Lambda_\gamma\). Then \(R_i\ge1\) and
\(\prod_iR_i\asymp Q\). As in Lemma~\ref{ax28da:average},
choose a basis \(a_1,\ldots,a_n\) with \(\|a_i\|\ll_n R_i\),
taking its determinant positive. Put \(A=((a_i)_l)_{i,l}\) and \(B=A(\gamma-I)\). This is a nonzero integral
matrix, with vectors \(b_i=a_i(\gamma-I)\). Thus
\begin{equation}\label{ax28da:pair}
 \det A=r,\qquad \det(A+B)=r',\qquad
 \|a_i\|\le C R_i,\qquad \|b_i\|\le C R_i\delta .
\end{equation}
We can count pairs \(A,B\) under these conditions with a fixed
sufficiently large \(C\ge1\) and divide the bound by
\begin{equation}\label{ax28da:many}
 \mathcal M=\prod_{i<l}(R_l/R_i)
\end{equation}
up to a constant. Indeed the triangular changes of basis in
Lemma~\ref{ax28da:average} applied simultaneously to \(A,B\)
give \(\gg_n\mathcal M\) such pairs. Each pair determines
\(\gamma=I+A^{-1}B\).

Fix \(c>0\) with \(Cc<1\) and let \(k\) be the number of
indices with \(R_i\delta\le c\). Put \(j=n-k\), so
\(b_1=\cdots=b_k=0\) and \(1\le j\le n\). Call the first
\(k\) basis vectors short and the other \(j\) long. Write
\[
 R=\prod_{i\le k}R_i,\qquad
 \mathcal S=
 \prod_{i<l\le k}(R_l/R_i)
 \prod_{k<i<l\le n}(R_l/R_i),\qquad
 \mathcal V=\prod_i R_i^n\prod_{i>k}(R_i\delta)^n .
\]
The number of pairs subject only to the length bounds is
\(O(\mathcal V)\), since \(R_i\delta>c\) on the long vectors.
The product of the ratios between the two groups in
\eqref{ax28da:many} is \((\prod_{i>k}R_i)^k/R^j\).
Consequently
\begin{equation}\label{ax28da:shape}
 \frac{\mathcal V}{\mathcal M}
 \asymp Q^n\frac{(Q\delta^n)^j}{\mathcal S}.
\end{equation}

\proofstep{Equal determinants}
Fix the independent short vectors and write \(E\) for their
real span, with \(E=\{0\}\) when \(k=0\). If some \(b_i\) is
outside \(E\), then for fixed \(B\) the polynomial
\(\det(A+B)-\det A\) in the long vectors of \(A\) is nonzero.
In the quotient by \(E\) it is a nonzero constant times the
difference of two determinants of order \(j\) related by a
nonzero translation.

The homogeneous part of degree \(j-1\)
is the sum of the entries of the translation times their
cofactors. The monomials of a cofactor determine the omitted
pair of indices, so this part is nonzero. For \(j=1\) the
difference is a nonzero constant. The projection to the
quotient is surjective, so the assertion holds in the original
variables as well.

A nonzero polynomial of bounded degree vanishes on a fraction
\(O(1/H)\) of the points of an integer box with every side
of length at least \(H\ge1\). This follows by induction on
the number of variables, separating the zeros of the leading
coefficient in the last variable and using the univariate
root bound elsewhere. Apply this in boxes containing the balls
for the long vectors. The resulting count is
\(O(\mathcal V/R_{k+1})=O(\delta\mathcal V)\).

If every \(b_i\) lies in \(E\), then \(k\ge1\). Fix dyadic
minima \(s_l\), \(1\le l\le k\), of \(E\cap\mathbb Z^n\).
By \eqref{ax28da:minima} the number of choices of the short
vectors is
\[
 \ll \prod_{l\le k}R_l^n
           \left(\prod_{l\le k}\frac{s_l}{R_l}\right)^j .
\]
By \eqref{ax28da:ball} there are
\(O(\prod_{l\le k}\max(1,R_i\delta/s_l))\) choices of each
\(b_i\) for \(i>k\). Since \(B\ne0\), we have
\(s_1\ll R_n\delta\). By \eqref{ax28da:shape} the bound for
the pairs divided by \(\mathcal M\), in units of
\(Q^n/\mathcal S\), is at most a constant times
\begin{align*}
 &(Q\delta^n)^j\left(\prod_{l\le k}\frac{s_l}{R_l}\right)^j
       \prod_{i>k}(R_i\delta)^{-n}
       \prod_{i>k,\,l\le k}\max(1,R_i\delta/s_l)\\
 &\hspace{18mm}\asymp
       \prod_{i>k,\,l\le k}\max(\delta,s_l/R_i)\ll\delta .
\end{align*}
Indeed \(s_l\ll R_l\le R_i\), and the factor for \(i=n,l=1\)
is \(O(\delta)\). These estimates prove \eqref{ax28da:bound}
for equal determinants, since \(Q\delta^n\ll T^{\Delta+n\epsilon}\)
and the dyadic sums contribute only powers of \(1+\log T\).

\proofstep{The pairs of divisors}
Let \(\mathcal P\) be all pairs satisfying \eqref{ax28cv:close}.
For positive integers \(d,e\),
\begin{equation}\label{ax28cv:pairs}
 \#\{(u,v)\in\mathcal P:d\mid u,\ e\mid v\}
 \ll\delta P_1\left(1+\frac{P_1}{a_{\circ}de}\right).
\end{equation}
Indeed write \(u=du_0,\ v=ev_0\). The nonzero integer
\(\alpha d u_0-\beta_1 e v_0\) has absolute value
\(O(\delta P_1)\). For each of its possible values the steps
in \(\alpha d u_0\) are multiples of \(a_{\circ}de\), since
\((\alpha d,\beta_1e)=1\) whenever a solution occurs.
This proves \eqref{ax28cv:pairs}. Since
\(P_1/a_{\circ}\gg Q/Y_1\gg T^{(n-\Delta)/2-\eta}\), we have
\[
 |\mathcal P|\ll\delta P_1^2/a_{\circ},\qquad uv\asymp P_1^2/a_{\circ} .
\]

\proofstep{The differences}
The first \(k\) vectors of \(B\) vanish by the choice
of \(k\) in \eqref{ax28da:shape}. For fixed \(B\) put
\[
 \vartheta=\frac{P_1^2}{a_{\circ}Q},\qquad
 \lambda=c_1\vartheta^{1/j},\qquad
 L_t=R_{n+1-t},\qquad H_t=\lambda L_t\quad(1\le t\le j).
\]
We have \(T^{-\eta-\Delta}\ll Q/Y_1^2\ll\vartheta\ll1\).
Choose \(c_1>0\) sufficiently small that \(\lambda<1\) and
\(C^n\lambda^j\prod_i R_i<P_1^2/(2a_{\circ})\), with \(C\) the
constant of \eqref{ax28da:pair}. We have \(H_t\gg
T^{1-\epsilon-(\eta+\Delta)/j}\), which exceeds one for
large \(T\).

Let \(B^{(t)}\) be \(B\) with its last \(t-1\) vectors set to
zero. Count \(A^{(t)}\) together with \((u,v)\in\mathcal P\)
subject to
\[
 u\mid\det A^{(t)}\ne0,\qquad
 v\mid\det(A^{(t)}+B^{(t)})\ne0 .
\]
The bounds on the vector lengths of \(A^{(t)}\) are \(CR_i\)
for \(i\le n+1-t\), and \(CH_s\) for \(i=n+1-s,\ s<t\).
Write \(F_t\) for the count divided by
\(V_t=\prod_{i\le n+1-t}R_i^n\prod_{s<t}H_s^n\).
At \(t=j+1\) the determinants agree and have absolute value
less than \(P_1^2/(2a_{\circ})\), whereas they are nonzero multiples
of \(uv\ge P_1^2/(2a_{\circ})\) by coprimality. Thus \(F_{j+1}=0\).

\proofstep{The index of the congruence lattice}
At stage \(t\le j\) vary the vector in position \(i_0=n+1-t\).
Write \(W,W'\) for the two systems of the other \(n-1\)
vectors, both independent for any counted completion. Their
length parameters are \(R_i\) for \(i<i_0\) and \(H_s\)
for \(s<t\), with a fixed enlargement for \(W'\).
As \(B^{(t)}\) is fixed, \(W'\) is a fixed translate of \(W\).
The coefficient gcd's of the two determinant forms in the
varying vector are \(D(W),D(W')\) by the cofactor formula.
For a fixed pair put
\[
 d=(u,D(W)),\qquad e=(v,D(W')) .
\]
Whenever the congruences are soluble their solutions form a
coset of a lattice of index \(uv/(de)\). Each form has image
of order \(u/d\) or \(v/e\) modulo the corresponding modulus,
and the two images are attained independently by the Chinese
remainder theorem.

If the counted vectors affinely span \(\mathbb R^n\), their
differences give \(n\) independent lattice vectors of length
\(O(L_t)\). The covering radius is \(O(L_t)\), and comparison
of volumes of the Voronoi regions gives \(O(L_t^n de/(uv))\)
vectors. For fixed \(W,W'\) put
\[
 D_1=\min(D(W),2P_1/\alpha),\qquad
 D_2=\min(D(W'),3P_1/\beta_1).
\]
Summing by the actual pair \(d,e\) of gcd's and using
\eqref{ax28cv:pairs}, we obtain
\begin{equation}\label{ax28cv:full}
 \sum_{(u,v)\in\mathcal P}\frac{(u,D(W))(v,D(W'))}{uv}
 \ll_\rho T^\rho\delta\left(1+\frac{a_{\circ} D_1D_2}{P_1}\right).
\end{equation}
Indeed a given class contributes
\(O(\delta(1+a_{\circ}de/P_1))\). Both gcd's divide fixed nonzero
integers of size at most a fixed power of \(T\), so the
divisor bound applies.

Put \(V'_t=V_t/L_t^n\). By \eqref{ax28da:gcd} with \(n-1\)
vectors, summing over dyadic ranges up to the two caps gives
\[
 \sum_W D_1^2\ll_\rho T^\rho V'_t P_1/\alpha,\qquad
 \sum_W D_2^2\ll_\rho T^\rho V'_t P_1/\beta_1 .
\]
For the second estimate sum over the translated systems.
In each estimate the tail above the cap contributes at most
the same bound. Thus
\(\sum_W D_1D_2\ll_\rho T^\rho V'_t P_1/\sqrt{a_{\circ}}\)
by Cauchy--Schwarz. Substituting in \eqref{ax28cv:full}
and including the factor \(L_t^n/V_t\), the contribution to
\(F_t\) is \(O_\rho(T^\rho\delta\sqrt{a_{\circ}})\).
This estimate does not require independence of the two gcd's.

\proofstep{Vectors in a proper affine subspace}
For each \(W,u,v\), cover the remaining counted vectors by
\(O(\lambda^{1-n})\) sets of diameter at most \(H_t\) in
their affine span. Assign each vector to one set and subtract
a fixed counted vector of that set. If the two new determinants
are nonzero, this difference is counted at stage \(t+1\).
Indeed it retains both divisibilities and removes the vector of
\(B^{(t)}\) at \(i_0\). Each difference occurs at most once
per set. Since \(V_{t+1}/V_t=\lambda^n\), the contribution is
\(O(\lambda F_{t+1})\).

If a determinant vanishes, the difference lies in
\(\Lambda(W)\) or \(\Lambda(W')\). Allow all \((u,v)\) in
\(\mathcal P\). By \eqref{ax28da:inspan} the contribution is
\[
 \ll_\rho T^\rho\lambda^{1-n}
 \frac{\delta P_1^2}{a_{\circ} L_t^n}
 \prod_{i<i_0}\max(1,H_t/R_i)
 \prod_{s<t}\max(1,H_t/H_s)
 \ll_\rho T^\rho\delta\lambda^{1-n}\vartheta\mathcal S .
\]
In fact the last product is one, and
\(\prod_{i<i_0}\max(1,H_t/R_i)\le\prod_{i<i_0}(L_t/R_i)\).
Since \(Q\asymp(\prod_{i<i_0}R_i)\prod_{s\le t}L_s\),
the remaining product of ratios \(\prod_{s<t}(L_s/L_t)\)
is bounded by \(\mathcal S\).

\proofstep{Summation over the shapes}
Iteration from \(F_{j+1}=0\) gives
\[
 F_1\ll_\rho T^\rho\delta
       \big(\sqrt{a_{\circ}}+\mathcal S\vartheta^{1-(n-1)/j}\big).
\]
Sum over \(B\), divide by the basis multiplicity
\eqref{ax28da:many}, and use \eqref{ax28da:shape}.
The resulting bound is
\[
 \ll_\rho Q^n T^\rho\delta (Q\delta^n)^j
       \left(\sqrt{a_{\circ}}
              +T^{(\eta+\Delta)((n-1)/j-1)_+}\right).
\]
By \eqref{ax28cv:scales},
\(Q\delta^n\ll T^{\Delta+n\epsilon}/a_{\circ}\), so
\(a_{\circ}^{-j}\sqrt{a_{\circ}}\le1\). For \(j=n\) the exponent beyond
\(Q^n\) is at most \(-1+n\Delta+(n^2+1)\epsilon+\rho\).
For \(j<n\) use \(j+(n-1)/j-1\le n-1\) and
\((n-1)/j-1\le n-2\).
Summing the dyadic lengths proves the result, using smaller
positive exponents in the intermediate estimates.
\end{proof}

\subsection{Application to the variance}\label{ax28da:application}
In this subsection, we use Proposition~\ref{ax28y:prod}
for the smaller indices and Lemma~\ref{ax28da:count}
for the remaining ones.

\begin{proof}[Proof of Proposition~\ref{ax28da:range}]
Choose \(\max(0,2nb'-n)<\Delta<1/n\), so all primes under
consideration are at most \(Y_1\). Retain the notation
\[
 b_p=c_{pp},\qquad
 u_p=c_{\mathcal T_p\mathcal T_p^*}(I)
    =\frac{1+p+\cdots+p^{n-1}}{p^{n-1}},\qquad
 B_0=\sum_p b_pu_p .
\]
Write
\[
 H_{\rm d}=\sum_p b_p\mathcal T_p\mathcal T_p^*,\qquad
 H_{\rm o}=\sum_{p\ne q}c_{pq}\mathcal T_p\mathcal T_q^* ,
\]
conjugating the coefficients if required by the Hecke convention.
Color the primes independently in two colors with equal
probabilities. For the disjoint sets \(\mathscr P_1,\mathscr P_2\) so obtained put
\[
 H_{12}=\sum_{p\in\mathscr P_1,\ q\in\mathscr P_2}
                  c_{pq}\mathcal T_p\mathcal T_q^* .
\]
Since \(H_{\rm o}\) is four times the expectation of \(H_{12}\),
Jensen's inequality bounds \(|\lambda_F(H_{\rm o})|^2\)
by sixteen times the expectation of \(|\lambda_F(H_{12})|^2\).
We will show uniformly in the coloring that
\begin{equation}\label{ax28da:goal}
 \mathcal B((H_{\rm d}-B_0)(H_{\rm d}-B_0)^*)
       +\mathcal B(H_{12}H_{12}^*)
       \ll T^{-\tau}+\sum_p b_p^2
\end{equation}
for some \(\tau>0\).

\proofstep{The integral contributions}
Since \(Y_1\delta^n\) tends to zero with a power saving for
small \(\epsilon>0\), Proposition~\ref{ax28y:prod} with prime
indices and diagonal coefficients \(b_p\) gives
\[
 \mathcal B(H_{\rm d})=\mathcal B(1)B_0+O(T^{-\tau}).
\]
By commutativity the products \(H_{\rm d}H_{\rm d}^*\) and
\(H_{12}H_{12}^*\) are sums of
\[
 c_{pq}\overline{c_{p'q'}}\,U_m U_{m'}^*,\qquad
 m=pq',\quad m'=qp',\qquad U_{uv}=\mathcal T_u\mathcal T_v
\]
for primes \(u,v\), allowing equality. The combined
coefficient at \(m,m'\) is \(O((mm')^{-1/2})\), supported
on \(|\log(m/m')|\le2\delta\), since there are at most four
ordered factorizations of the pair. Also
\(\mathcal N(U_m)\le n^2\) by \eqref{eq:hecke-norm} and
\eqref{eq:elementary-norm}.

In \eqref{eq:unfolded-trace} an integral matrix requires
\(m=m'\), as in the proof of Proposition~\ref{ax28y:prod}.
In the diagonal product \(p=q,\ p'=q'\), and the integral
contribution equals
\[
 \mathcal B(1)\sum_{p,p'} b_p b_{p'}u_{pp'}
 =\mathcal B(1)B_0^2+O_n\left(\sum_p b_p^2\right).
\]
Indeed \(u_{pp'}=u_pu_{p'}\) for \(p\ne p'\) by uniqueness
of the intermediate lattice at coprime indices, and
\(u_{p^2}\le n^4\). The first main term cancels on centering,
since \(B_0\ll1\) and \(H_{\rm d}\) is self-adjoint.
In the colored product \(p,p'\in\mathscr P_1\), \(q,q'\in\mathscr P_2\).
Thus \(m,m'\) are both squarefree, and \(m=m'\) requires
\(p=p',q=q'\). This integral contribution is
\[
 \mathcal B(1)\sum_{p\in\mathscr P_1,\,q\in\mathscr P_2}|c_{pq}|^2u_{pq}
 \ll_n\delta\log T .
\]
In fact a distinct \(q\) in the support requires \(p\gg1/\delta\),
and there are \(O(p\delta)\) choices of \(q\) for each such \(p\).

\proofstep{Squares and smaller indices}
For the nonintegral part of the diagonal product separate the
terms \(m=m'=p^2\). Apply Proposition~\ref{ax28y:prod} to this
sum alone with diagonal coefficients \(b_p^2\ll p^{-2}\).
The divisor set has size \(O(Y_1)\), so the error is
\begin{equation}\label{ax28da:squares}
 \ll_\rho T^\rho Y_1\delta^n(1+Y_1^2\delta^n)^{n-1}
 \ll_\rho T^{-n/2+(n-1/2)\Delta+O_n(\epsilon+\rho)} .
\end{equation}
This saves a power for \(\Delta<1/n\) and \(n\ge2\).
For the remaining nonintegral terms write
\(m=ar'\), \(m'=ar\) as in Proposition~\ref{ax28y:prod}.
When \(\max(r,r')\le T^{n-\eta}\), use the proof of
\eqref{ax28y:trace} restricted to these indices. In
\eqref{eq:total-coefficient} one still sums over \(a\le Y_1^2\).
In \eqref{eq:fixed-group} both indices are now at most
\(T^{n-\eta}\), also after inversion. The resulting bound is
\[
 \ll_\rho T^\rho T^{n-\eta}\delta^n
                     (1+T^{n-\eta}\delta^n)^{n-1},
\]
which saves a power for sufficiently small \(\epsilon,\rho>0\).

\proofstep{The two prime divisors}
For larger indices \(a=1\), since a proper divisor of either
product is at most \(Y_1<T^{n-\eta}\). In particular
\(r=m'\) and \(r'=m\) are squarefree. If
\(Q\le\max(r,r')<2Q\) then \(r,r'\asymp Q\).
The groups of squarefree orders \(r,r'\) are cyclic with
automorphism groups of sizes at most \(r,r'\). Thus the
combined absolute coefficient of a given matrix is
\(O_\rho(T^\rho Q^{-n})\) by \eqref{eq:total-coefficient}.

By \eqref{eq:scalar-support} we may impose the distance
condition in Lemma~\ref{ax28da:count}, since
\(\det\gamma=1+O(\delta)\) and there are polynomially many
matrices in the compact set. In the diagonal product \(r=r'\).
In the colored product the smaller prime divisor of \(r=qp'\)
has a distinct partner in \(r'=pq'\), namely \(p\) for \(q\)
or \(q'\) for \(p'\). These satisfy the logarithmic restriction
in the lemma.

In its second condition use \(\alpha=\beta_1=1\)
and take \(P_1\) dyadic with the smaller prime in \([P_1,2P_1)\).
Indeed both prime divisors of \(r\) are at most \(Y_1\), so
the smaller is at least \(r/Y_1\) and at most \(\sqrt r\).
Thus \eqref{ax28cv:scales} holds. Sum over \(O_n(\log T)\)
choices of \(P_1\). The bound \eqref{ax28da:bound} shows that in
either product the contribution for this \(Q\) is
\begin{equation}\label{ax28da:off}
 \ll_\rho T^{-1+\sigma_\Delta+(n^2+1)\epsilon+2\rho}.
\end{equation}
Since \(\sigma_\Delta<1\), take \(\epsilon,\rho>0\)
sufficiently small that the exponent in \eqref{ax28da:squares}
is negative and
\[
 n\epsilon+\rho<\eta,\qquad
 (n^2+1)\epsilon+2\rho<1-\sigma_\Delta .
\]
Sum over the \(O_n(\log T)\) dyadic
intervals. This proves \eqref{ax28da:goal}, decreasing
\(\tau>0\) if necessary.

Finally apply \eqref{ax28y:bess} to \(H_{\rm d}-B_0\)
and \(H_{12}\), use Jensen's inequality as above and divide
by \(Z_h/T^d\asymp1\). For the change of center we have
\[
 \left|B_0-\sum_p b_p\right|^2
 \ll_n\left(\sum_p |b_p|/p\right)^2\ll_n\sum_p |b_p|^2 .
\]
Thus the left side of \eqref{eq:prime-variance} is
\(O(T^{-\tau}+\sum_p b_p^2)\). This tends to zero since
\(\sum_p |b_p|^2\ll\sum_p |b_p|/p=o(1)\). For
\(b_p\ll(\log p)^2/(p\log^2 T)\) the bound is
\(O((\log T)^{-4})\) by convergence of
\(\sum_p(\log p)^4/p^2\).
\end{proof}

In particular we may take any \(b^\prime<5/8\) in degree two. The proof uses the restrictions on the individual
prime pairs in the variance. A corresponding extension of
\eqref{ax28y:trace} for arbitrary coefficients of that size
does not follow from this argument.

\section{Counting the forms above a given proportion}
\label{ax28v:section}
\sectionopening{In this section, we attach a vector to each member of
a partition of the interval supporting the density. The vectors
allow us to decrease the coefficient of the pairs from two intervals
whose vectors have negative inner product. We estimate the resulting
diagonal terms by restricting the operator of
Lemma~\ref{ax28u:inertia} to spaces of weighted trigonometric
polynomials.}

Let \(I=[-b/2,b/2]\), let \(g\) be a bounded probability density
on \(I\), and let \(\zeta\) have the constant value
\(\zeta_i\in\mathbb R^k\) on each interval \(I_i\) of a finite
partition of \(I\), where \(\max_i|\zeta_i|<1\).
Extend both functions by zero. Put
\begin{equation}\label{ax28v:weight}
 W_{\zeta}(t)=\int_{\mathbb R}
 \frac{g(u)g(u-t)}{1-\langle\zeta(u),\zeta(u-t)\rangle}\,du,
 \qquad
 r(u)=\frac{|\zeta(u)|^2}{1-|\zeta(u)|^2}.
\end{equation}
The weight is even, nonnegative and supported in \([-b,b]\).
It is continuous since it is a finite linear combination of
correlations of the \(L^2\) functions \(g\ind_{I_i}\).

Recall \(\tau_n\) from \eqref{eq:tau}. For \(0<b\le b_n\)
one can take \(D=1\). More generally, for
\(0<b\le1\) we may use the step function \(D\) of
Section~\ref{ax28x:main}, with \(D=1\) on \((0,b_n)\).
For \(a_0>0\) write
\begin{align}
 E_{a_0}
 &=\int_I\big(g(u)^2+r(u)(a_0-g(u))^2\big)\,du
   +\int_{-b}^b |t|D(|t|)W_{\zeta}(t)\,dt,\notag\\
 L&=\int_{\tau_n<|t|\le b}|t|D(|t|)W_{\zeta}(t)\,dt .
 \label{ax28v:energy}
\end{align}
For the simple count we use
\[
 B_{a_0}=2a_0-a_0^2/2,\qquad C_{a_0}=B_{a_0}-1 .
\]

\begin{theorem}[Weighted trace inequalities]\label{ax28v:thm}
For \(1\le a_0<2+\sqrt2\) we have
\begin{equation}\label{ax28v:simple}
 \kappa_n\ge\frac{B_{a_0}-E_{a_0}}{C_{a_0}} .
\end{equation}
For every \(a_0>0\) we have
\begin{equation}\label{ax28v:distinct}
 \kappa_n^{\rm d}\ge\kappa_n^{\rm orb}\ge\frac{2a_0-E_{a_0}}{a_0^2}.
\end{equation}
Let \(P_n(c)\) denote the lower limiting proportion of forms
with \(N_0>cN\), as in \eqref{eq:proportion-forms}.
If \(1\le a_0<2+\sqrt2\), \(0\le c<1\) and
\(B_{a_0}-cC_{a_0}>E_{a_0}\), then
\begin{equation}\label{ax28v:ratio}
 P_n(c)\ge
 \frac{B_{a_0}-cC_{a_0}-E_{a_0}}
      {B_{a_0}-cC_{a_0}-E_{a_0}+L}.
\end{equation}
For \(0\le c<1\) and \(a_0>0\) with \(2a_0-ca_0^2>E_{a_0}\),
\begin{equation}\label{eq:orbit-exceptional}
 \liminf_{T\to\infty}
 \frac{\#\{F\in\mathcal F_\Omega(T):N_{\rm orb}(T,F)>cN(T,F)\}}
      {\#\mathcal F_\Omega(T)}
 \ge\frac{2a_0-ca_0^2-E_{a_0}}{2a_0-ca_0^2-E_{a_0}+L}.
\end{equation}
\end{theorem}

In \eqref{ax28v:ratio} and \eqref{eq:orbit-exceptional} we
may replace \(\tau_n\) in the
definition of \(L\) by any \(0<\tau\le\tau_n\), since the
integrand is nonnegative.
At \(a_0=2\) the two constants for simple zeros are \(2\) and \(1\).
The proof of \eqref{ax28v:ratio} uses the variance estimate of
Proposition~\ref{ax28da:range}. For the two family estimates on
\(b\le b_n\) we need only Proposition~\ref{ax28u:pair}.

\subsection{The finite inequality}\label{ax28v:finite}
In this subsection, we strengthen the finite inequalities in
Lemma~\ref{ax28u:inertia} by completing a square on each
pair of subintervals. Write \(A\) for the operator of Lemma~\ref{ax28u:inertia} and
\(\|\cdot\|_2\) for the Hilbert--Schmidt norm of an operator.
In the order of \eqref{ax28v:simple} and \eqref{ax28v:distinct}
put
\begin{equation}\label{ax28v:delta}
 \delta=
 \begin{cases}
 \operatorname{tr}A^2-2a_0\operatorname{tr}A+
        a_0^2N/2+C_{a_0}N_0 &\text{for simple critical zeros},\\
 \operatorname{tr}A^2-2a_0\operatorname{tr}A+
        a_0^2N_{\rm orb} &\text{for reflection orbits}.
 \end{cases}
\end{equation}

\begin{lemma}[A finite inequality]\label{ax28v:trace}
Take \(a_0\ge1\) for simple critical zeros and \(a_0>0\)
for reflection orbits. For either choice in \eqref{ax28v:delta},
let \(Q_i\) be finite
rank orthogonal projections with mutually orthogonal ranges. Put
\(d_{ij}=\langle\zeta_i,\zeta_j\rangle\). Then
\begin{equation}\label{ax28v:operator}
 \delta+\sum_{i,j}\frac{d_{ij}}{1-d_{ij}}\,
       \|Q_i(a_0I-A)Q_j\|_2^2\ge0 ,
\end{equation}
where \(I\) in an operator expression denotes the identity.
\end{lemma}
\begin{proof}
\proofstep{Approximation by an operator bounded above by \(a_0 I\)}
We first construct a self-adjoint \(A_0\le a_0I\) with
\(\|A-A_0\|_2^2\le\delta\).
For simple zeros write \(s=N_0\) and \(S=A_1\) as in
Lemma~\ref{ax28u:inertia}. Let \(P\) be the positive spectral
projection of \(A-S\), let \(U\) be the positive spectral
projection of \((I-P)A(I-P)\), and put \(V=I-P-U\).
By that lemma
\[
 \operatorname{rank}P\le(N-s)/2,\qquad
 \operatorname{rank}U\le s,\qquad
 \operatorname{tr}(UA)\le s,\qquad \operatorname{tr}(VA)\le0 .
\]
Take \(A_0=a_0P+U\). Since \(a_0\ge1\), we have \(A_0\le a_0I\)
and
\begin{align*}
 \delta-\|A-A_0\|_2^2
 &=a_0^2\big((N-s)/2-\operatorname{rank}P\big)
       +s-\operatorname{rank}U\\
 &\quad+2(a_0-1)\big(s-\operatorname{tr}(UA)\big)
           -2a_0\operatorname{tr}(VA)\ge0.
\end{align*}
For reflection orbits let \(P_+\) be the positive spectral
projection of \(A\) and take \(A_0=a_0P_+\).
As in Section~\ref{ax28tri:cut}, \(\operatorname{rank}P_+\le
N_{\rm orb}\). Thus
\[
 \delta-\|A-A_0\|_2^2
 =a_0^2(N_{\rm orb}-\operatorname{rank}P_+)
       -2a_0\operatorname{tr}((I-P_+)A)\ge0 .
\]

\proofstep{Completion of the square}
Put \(R=A-A_0\), \(B=a_0I-A\) and \(B_0=B+R\).
For \(1\le \nu\le k\) let \(Z_\nu=\sum_i \zeta_{i,\nu}Q_i\), where
\(\zeta_{i,\nu}\) is the \(\nu\)-th coordinate of \(\zeta_i\).
Positivity of \(B_0\) gives
\[
 0\le\sum_\nu\|B_0^{1/2}Z_\nu B_0^{1/2}\|_2^2
 =\sum_\nu\operatorname{tr}(Z_\nu B_0 Z_\nu B_0)
 =\sum_{i,j}d_{ij}\|Q_iB_0Q_j\|_2^2 .
\]
Subtract this sum from \(\|R\|_2^2\) and discard the squares
of the blocks of \(R\) involving the orthogonal complement of
\(\sum_i Q_i\). With \(R_{ij}=Q_iRQ_j\) and \(B_{ij}=Q_iBQ_j\)
we obtain
\begin{align*}
 \delta
 &\ge\sum_{i,j}\big(\|R_{ij}\|_2^2-d_{ij}\|B_{ij}+R_{ij}\|_2^2\big)\\
 &=\sum_{i,j}\left((1-d_{ij})
    \left\|R_{ij}-\frac{d_{ij}}{1-d_{ij}}B_{ij}\right\|_2^2
       -\frac{d_{ij}}{1-d_{ij}}\|B_{ij}\|_2^2\right).
\end{align*}
Every \(1-d_{ij}\) is positive. Omitting the first term in each
summand proves \eqref{ax28v:operator}.
\end{proof}

\subsection{Restriction to the subintervals}\label{ax28v:compress}
In this subsection, we choose the projections in
Lemma~\ref{ax28v:trace} by a Fourier expansion on each subinterval.
Put \(N_*=2M\), \(\mu_H=\tfrac12\int H\) and
\(q_H=\tfrac12\|H\|_2^2\) in the notation of
Section~\ref{ax28u:zeros}. Write
\[
 J_H=\int_I r(u)\big(a_0^2-2a_0\mu_Hg(u)\big)\,du .
\]

\begin{lemma}[An estimate for each form]\label{ax28v:bound}
With \(a_0\) as in Lemma~\ref{ax28v:trace}, uniformly for
the forms in the spectral set,
\begin{equation}\label{ax28v:per}
 \frac12\|S_F\|_{W_{\zeta}}^2+J_H
 \ge 2a_0\mu_H-
 \begin{cases}
   a_0^2/2+C_{a_0}N_0/N_*\\
   a_0^2N_{\rm orb}/N_*
 \end{cases}
 +o(1)
\end{equation}
in the two cases of \eqref{ax28v:delta}.
\end{lemma}
\begin{proof}
\proofstep{The projections}
Let \(P_i\) be multiplication by \(\ind_{I_i}\).
Given \(\epsilon>0\), place each \(I_i\) inside an open interval
of length \(l_i\) and choose \(\xi>0\) with
\((1+\xi)l_i<|I_i|+\epsilon\) for all \(i\).
Take \(Q_i\) to project onto the span of
\[
  \ind_{I_i}(u)\sqrt{g(u)}e^{2\pi i j u/l_i},
  \qquad j\in\mathbb Z,\quad |2\pi j/l_i|\le(1+\xi)T\ell.
\]
The projections have orthogonal ranges and
\(\operatorname{rank}Q_i\le (|I_i|+\epsilon)N_*+O(1)\)
since \(N_*=T\ell/\pi\).

For each \(z=z_\rho\) occurring in \(A\), multiply
\(e^{i\ell uz}\) by a smooth cutoff supported inside the larger
interval and equal to one on \(I_i\). Expand in a Fourier series
on that larger interval. For the omitted frequencies we have
\[
 |2\pi j/l_i-\ell\Rea z|\ge
       \frac{\xi}{1+\xi}|2\pi j/l_i|.
\]
Integrating the real oscillation by parts \(p\) times bounds
the coefficient by \(O_p(T^{C_n}(1+\ell)^p |j|^{-p})\), since
\(|\Im z|\le1/2\) and the intervals are bounded.
Summing over \(|j|\gg T\ell\), then multiplying by
\(\ind_{I_i}\sqrt g\), gives
\(\|(P_i-Q_i)v_z\|_{L^2}\ll_{j_0} T^{-j_0}\) for every \(j_0>0\).
The same holds for \(v_{\bar z}\). Their original norms grow at
most polynomially in \(T\). Since \(N\ll T\log T\) and
\(w_z\ll_H1\), the expansion of the operator into terms of rank
one gives
\[
 \|P_iAP_j-Q_iAQ_j\|_2\ll_{j_0} T^{-j_0}.
\]
Both operators have at most polynomially growing norms. Hence
their squared norms differ by \(o(1)\). For \(i=j\) the traces
also differ by \(o(1)\), since the difference has rank at most
\(2N\) and its trace is bounded in modulus by \(\sqrt{2N}\)
times its Hilbert--Schmidt norm.

\proofstep{The diagonal contribution}
By the kernel formula for \(A\),
\[
 \operatorname{tr}(P_iAP_i)=\sum_z w_z\int_{I_i}g,\qquad
 \sum_{i,j}\frac{\|P_iAP_j\|_2^2}{1-d_{ij}}
       =M\|S_F\|_{W_{\zeta}}^2 .
\]
Since \(A\) is supported on \(I\times I\), we have
\(\operatorname{tr}A^2=\sum_{i,j}\|P_iAP_j\|_2^2\).
Expand the squared norms in \eqref{ax28v:operator} and use the
approximations above. The coefficient of \(\|P_iAP_j\|_2^2\)
becomes \(1+d_{ij}/(1-d_{ij})=1/(1-d_{ij})\).
The terms involving the identity in \(a_0I-A\), divided by
\(N_*\), give
\[
 \sum_i\frac{d_{ii}}{1-d_{ii}}\left(
 a_0^2\frac{\operatorname{rank}Q_i}{N_*}
       -2a_0\frac{\operatorname{tr}(Q_i A Q_i)}{N_*}\right)
 \le J_H+O(\epsilon)+o(1).
\]
Here \(d_{ii}\ge0\), and
\(\sum_z w_z/N_*=\mu_H+o(1)\) by Proposition~\ref{ax28u:pair}.
Using \(N/N_*=1+o(1)\) in \eqref{ax28v:delta} gives
\eqref{ax28v:per} with an additional \(O(\epsilon)\) error.
Taking first the limit in \(T\) and then \(\epsilon\downarrow0\)
proves the uniform assertion.
\end{proof}

\subsection{Passage to the proportions}\label{ax28v:limits}
In this subsection, we apply Lemma~\ref{ax28v:bound}
first to the whole family and then to the forms with
\(N_0(T,F)\le cN(T,F)\).

\begin{proof}[Proof of Theorem~\ref{ax28v:thm}]
First take \(b<b_n\) for the original estimate or \(b<1\) for
the estimate with \(D\) of Section~\ref{ax28x:main}. Put
\[
 K=W_{\zeta}(0)+\int_{-b}^b |t|D(|t|)W_{\zeta}(t)\,dt .
\]
As \(H\) tends to \(\ind_{[-1,1]}\) from inside,
\(\mu_H,q_H\to1\) and
\begin{equation}\label{ax28v:central}
 q_H K+J_H\longrightarrow E_{a_0},
 \qquad W_{\zeta}(0)=\int_I(1+r)g^2 .
\end{equation}

\proofstep{The two family estimates}
By Proposition~\ref{ax28u:pair}, or Theorem~\ref{ax28x:result}
on the extended support,
\[
 \limsup_{T\to\infty}\mathbb E_h m_a(F)
      \tfrac12\|S_F\|_{W_{\zeta}}^2\le q_H K .
\]
Multiply \eqref{ax28v:per} by \(m_a(F)\) and take expectations.
For fixed \(h\), Lemma~\ref{ax28u:tail} and \eqref{ax28u:weyl}
allow \(\limsup_T\mathbb E_h(1-m_a(F))\) to be arbitrarily small.
This removes \(m_a(F)\) from the constants and the normalized
counts, which are uniformly bounded. Let \(H\) tend to the
indicator as in \eqref{ax28v:central}. Since \(C_{a_0}>0\) in
the simple case, the lower limits of
\(\mathbb E_h N_0/N_*\) and \(\mathbb E_h N_{\rm orb}/N_*\) are
bounded below by the respective right sides of
\eqref{ax28v:simple} and \eqref{ax28v:distinct}.

\proofstep{The short and long prime sums}
Fix \(0<r_0<\tau_n\) and write \(S_{\rm pr}\) for the two signed
prime sums in \eqref{ax28u:explicit}. Put
\[
 X_F=\tfrac12\|\ind_{\{|t|>r_0\}}S_{\rm pr}\|_{W_{\zeta}}^2,
 \qquad
 L_{r_0}=\int_{r_0<|t|\le b}|t|D(|t|)W_{\zeta}(t)\,dt .
\]
We have
\begin{align}
 \limsup_{T\to\infty}\mathbb E_h m_a(F) X_F&\le q_H L_{r_0},\notag\\
 \tfrac12\|S_F\|_{W_{\zeta}}^2
 &=q_H(K-L_{r_0})+X_F+o(1)
       \quad\text{in } L^1(m_a(F)\,d\mathbb P_h),
 \label{ax28v:split}
\end{align}
where \(\mathbb P_h\) gives the expectation \(\mathbb E_h\).
Indeed, restrict the prime Gram matrix of
Proposition~\ref{ax28u:pair} to the integral over \(|t|>r_0\).
Apply Proposition~\ref{ax28u:prime}, or on the extended support
apply Proposition~\ref{ax28x:prime} on the intervals defining
\(D\) as in the proof of Theorem~\ref{ax28x:result}.
The prime number theorem gives the diagonal limits with the
restriction since its boundary has measure zero.

On
\(|t|\le r_0\) use Proposition~\ref{ax28da:range} with
\(r_0<b'<\tau_n\). The localization in \eqref{ax28u:theta}
ensures the required support for sufficiently small \(\beta\).
These applications may use the same \(\beta\) at each stage
of the finite subdivision. Changing between two fixed admissible
cutoffs changes the prime sum by \(O_j(T^{-j})\) for every \(j>0\)
on \([-b,b]\).

Indeed \(\widehat H\) is rapidly decreasing
where the cutoffs differ, and the number of primes and their
coefficients in \eqref{ax28u:explicit} grow at most polynomially
in \(T\) by \eqref{ax28u:theta} and \cite[Proposition~3.3]{MS}.
The variance estimate gives convergence in the indicated
\(L^1\) by Cauchy--Schwarz. Here \(D=1\) on the short interval.

The central term and the two signs have disjoint supports,
and the central term contributes \(q_H W_{\zeta}(0)+o(1)\).
The error and higher powers have mean squared norm \(o(1)\)
by the proof of Proposition~\ref{ax28u:pair} and, on the extended
support, Proposition~\ref{ax28x:powers}. Cauchy--Schwarz removes them
from the squared norm since the remaining terms have bounded
mean squared norm. This proves \eqref{ax28v:split}.

\proofstep{The exceptional set}
For \(\mathcal A_T=\{F:N_0\le cN\}\), multiply the first case of
\eqref{ax28v:per} by \(m_a(F)\ind_{\mathcal A_T}\), substitute
\eqref{ax28v:split} and take expectations. Since \(X_F\ge0\),
\[
 \limsup_{T\to\infty}\mathbb E_h m_a(F)\ind_{\mathcal A_T}
 \le
 \frac{q_H L_{r_0}}{2a_0\mu_H-a_0^2/2-cC_{a_0}
                         -J_H-q_H(K-L_{r_0})}
\]
whenever the denominator is positive. By \eqref{ax28v:central}
its limit is \(B_{a_0}-cC_{a_0}-E_{a_0}+L_{r_0}>0\).
Take this limit and then \(r_0\uparrow\tau_n\). Removing \(m_a(F)\)
as above and passing to the complementary event gives
\eqref{ax28v:ratio} for the smooth spectral weights.

\proofstep{The spectral region and the endpoints}
For the orbit count, take the event \(N_{\rm orb}\le cN\) and
use the second case of \eqref{ax28v:per}. The preceding argument
applies with \(a_0^2/2+cC_{a_0}\) replaced by \(ca_0^2\), so
the limiting denominator becomes
\(2a_0-ca_0^2-E_{a_0}+L_{r_0}>0\).
This proves \eqref{eq:orbit-exceptional} with smooth weights.

For each of these estimates approximate the region from
inside by \(0\le h_0\le1\) as in the proof of
Theorem~\ref{ax28u:thm}. The two counts and the indicators of
the complementary events are nonnegative. By \eqref{ax28u:weyl}
the factor \(\mathcal J(h_0^2)/\mathcal J(\ind_\Omega)\)
tends to one, and \(N/N_*\to1\) uniformly also at the walls.
This yields all four assertions for the stated family.

Finally replace \(g(u),\zeta(u)\) by
\(\tau^{-1}g(u/\tau),\zeta(u/\tau)\), respectively,
with \(\tau<1\). After a change of variables the integrals in
\eqref{ax28v:energy} converge as \(\tau\uparrow1\) by dominated
convergence, since \(D\) has only finitely many jumps and
\(1-d_{ij}\) is bounded away from zero. This proves the estimates
also at \(b=b_n\) and \(b=1\).
\end{proof}

\paragraph{Choice of the scalar.}
For fixed \(g,\zeta,D\), put \(R_j=\int_I r(u)g(u)^j\,du\)
for \(j=0,1\), and define \(E_0\) by \eqref{ax28v:energy}
at \(a_0=0\). Then \(E_{a_0}=E_0-2a_0R_1+a_0^2R_0\).
The maximum of the right side of \eqref{ax28v:distinct} is
\((1+R_1)^2/E_0-R_0\), attained at \(a_0=E_0/(1+R_1)\).
For a prescribed \(c\), the numerator in \eqref{ax28v:ratio}
is a concave quadratic with vertex
\[
 a_0=\frac{2(1-c+R_1)}{1-c+2R_0}.
\]
This choice maximizes the numerator whenever it lies in the
stated range.

\subsection{Numerical bounds for the proportion of forms}\label{sec:members}
In this subsection, we apply Theorem~\ref{ax28v:thm} to
step functions. All integrations reduce to rational
operations on the integers in Table~\ref{ax28y:tab}.

\begin{proof}[First estimates for Theorem~\ref{thm:members}]
Write \(m=64\). For each \(j\) in the table read the two
successive lines of integers as a single list \(v\) of length \(h\).
Use the list marked \(z\) if present and take \(z=0\) otherwise.
Extend these lists by \(v_{2h-1-i}=v_i,\ z_{2h-1-i}=-z_i\)
for \(0\le i<h\). On the successive intervals
\(I_i=[(i-h)/m,(i+1-h)/m)\), \(0\le i<2h\), take
\[
 Z=\sum_{i=0}^{2h-1}v_i,\qquad g_i=\frac{m v_i}Z,\quad
 \zeta_i=\frac{z_i}{100},\qquad a_0=\frac{2000m}Z .
\]
Thus \(\int g=1\), \(1<a_0<3\), and the vectors are scalars.

\begin{papertable}{Parameters and strict lower bounds for the proportion of forms}\label{ax28y:tab}
\small
\setlength{\tabcolsep}{3pt}
\resizebox{\linewidth}{!}{\begin{tabular}{@{}rrlc@{}}
\toprule
\(j\)&\(h\)&Parameters&Bound\\
\midrule
\(2\)&32&\(390,447,502,557,609,661,710,758,804,849,891,932,971,1008,1043,1075\)&\(>0.70667\)\\
&&\(1106,1135,1161,1186,1208,1228,1246,1262,1271,1276,1280,1283,1285,1287,1288,1289\)&\\
\addlinespace[3pt]
\(3\)&28&\(10,232,432,603,739,838,907,971,1032,1090,1144,1196,1244,1288\)&\(>0.78356\)\\
&&\(1329,1367,1400,1427,1448,1461,1468,1473,1477,1481,1484,1486,1487,1488\)&\\
\addlinespace[3pt]
\(4\)&26&\(139,377,573,720,823,908,990,1066,1139,1206,1269,1327,1380\)&\(>0.82949\)\\
&&\(1428,1471,1506,1534,1551,1560,1566,1570,1574,1577,1580,1581,1582\)&\\
\addlinespace[3pt]
\(5\)&24&\(620,714,804,891,974,1053,1128,1199,1265,1327,1384,1437\)&\(>0.82596\)\\
&&\(1484,1527,1564,1597,1615,1620,1625,1629,1632,1635,1636,1637\)&\\
\addlinespace[3pt]
\(8\)&24&\(335,474,608,736,858,973,1081,1182,1274,1359,1436,1504\)&\(>0.87817\)\\
&&\(1563,1613,1653,1685,1701,1706,1711,1714,1717,1718,1720,1720\)&\\
&\(z\)&\(1,1,1,2,2,2,3,3,3,4,5,6,7,8,9,11,11,10,9,8,7,5,3,1\)&\\
\addlinespace[3pt]
\(16\)&23&\(143,354,554,741,915,1076,1224,1359,1479,1585,1676,1752\)&\(>0.91129\)\\
&&\(1809,1844,1854,1848,1837,1825,1814,1804,1797,1792,1789\)&\\
&\(z\)&\(2,5,8,10,13,16,19,23,27,32,39,46,54,59,60,56,51,44,36,28,20,12,4\)&\\
\addlinespace[3pt]
\(\infty\)&21&\(99,443,761,1047,1294,1499,1660,1779,1861,1904,1919\)&\(>0.94147\)\\
&&\(1919,1911,1900,1890,1880,1872,1865,1861,1857,1856\)&\\
&\(z\)&\(2,10,17,25,33,40,48,55,63,69,72,71,66,59,52,44,36,28,20,12,4\)&\\
\bottomrule
\end{tabular}}
\end{papertable}

For \(j=2,3,4\) take \(n=j\), \(c=1/j\), and
\(\tau=\tau_j\) from \eqref{eq:tau}. Take \(D=1\) up to \(b_j\)
and \(D=4\) thereafter in degrees three and four, as
\(|M_0|=4\) in both cases and the orthogonal vectors of
Section~\ref{ax28x:main} give \(D_I=|M_0|\) on every interval.
In degree two take \(D=1\) throughout.
For \(j=5,8,16,\infty\), use \(D=1\) on the support of the
integral and \(\tau=1/2\). Here \(2h/m\le3/4\le b_n\).
Use \(c=1/j\) with \(1/\infty=0\).

Put
\[
 R_l=\frac1m\sum_{i=0}^{2h-1-l}
       \frac{g_i g_{i+l}}{1-\zeta_i\zeta_{i+l}}
 \quad (0\le l<2h),\qquad R_{2h}=0.
\]
As in Section~\ref{sec:computation}, \(W_{\zeta}\) is affine
on the consecutive intervals of length \(1/m\) in \([0,2h/m]\)
and has values \(R_l\) at \(l/m\).
Start \(L\) at zero and \(E_{a_0}\) at
\[
 \frac1m\sum_i\left(g_i^2+
   \frac{\zeta_i^2(a_0-g_i)^2}{1-\zeta_i^2}\right).
\]
Split the intervals further at \(\tau\) and the discontinuities of
\(D\). If \(W_{\zeta}(t)=c_0+c_1t\) on \((x,y)\), add
\[
 D\big((x+y)/2\big)
 \left(c_0(y^2-x^2)+\frac23c_1(y^3-x^3)\right)
\]
to \(E_{a_0}\), and also to \(L\) if \(x\ge\tau\).
Substitution in \eqref{ax28v:ratio} gives the strict bounds in the
table. More precisely, for the displayed decimal \(q\),
\[
 q<\frac{B_{a_0}-cC_{a_0}-E_{a_0}}
          {B_{a_0}-cC_{a_0}-E_{a_0}+L}<q+10^{-5}.
\]
For \(j=5,8,16\) this bound applies for every \(n\ge j\), by
monotonicity in \(c\). To deduce the uniform assertion for
\(n\ge4\), keep the lists for \(j=5\) and repeat the
calculation with
\[
 (c,\tau)=(1/5,13/25),\qquad (c,\tau)=(1/6,1/2).
\]
The two quotients exceed \(0.85243\) and \(0.85065\),
respectively. The first applies for \(n=5\), since
\(\tau_5=13/25\), and the second for every \(n\ge6\).
The lists for \(j=4\) give the stated bound \(0.82949\).

For \(j=\infty\), first use \(c=1/n\)
for sufficiently large \(n\), then let \(n\to\infty\).
The expression is continuous at \(c=0\). This gives
\(\liminf_{n\to\infty} P_n(1/n)>0.94147\). In
Section~\ref{ax28cv:application} we improve this last estimate
and the estimates from \(n=16\) onwards.
\end{proof}

\section{The proportion of forms from the triangular inverse}
\label{ax28cv:section}
\sectionopening{In this section, we apply the determinant estimate
of Section~\ref{sec:variance-plus} to the products of primes in
Section~\ref{ax28tri:section}. For the terms with relatively
prime indices we prove a mean square estimate. After removing
a common divisor we obtain convergence in mean absolute value.
This permits us to restrict the orbit inequality to a set of
forms defined by their zero counts.}

For \(0<b\le1\) let \(D,q\) be as in
Theorem~\ref{ax28tri:main}, with \(D=1\) on \((0,b_n)\).
For \(0<r\le\tau_n\) define
\begin{equation}\label{ax28cv:tail}
 L^{>r}_{D,q}(b)=
 \sum_{j\ge1}j!\int_{\mathcal R_j(b)\cap\{s_j>r\}}
 D(s_j)\bar w_j(v,y)^2\left(\prod_{i=1}^j y_i\right)dy\,dv .
\end{equation}
Thus \(L^{>r}_{D,q}(b)\) counts only the translations by more
than \(r\). The constant term \(\int q^2\) belongs to the
complementary part \(L^{\le r}_{D,q}(b)=L_{D,q}(b)-L^{>r}_{D,q}(b)\).

\begin{theorem}[A bound for the exceptional set]\label{ax28cv:thm}
Let \(0\le d<b-L_{D,q}(b)\), and put \(A_d=b-d-L_{D,q}(b)\).
Then
\begin{equation}\label{ax28cv:orbit}
 \liminf_{T\to\infty}
 \frac{\#\{F\in\mathcal F_\Omega(T):
       N_{\rm orb}(T,F)>dN(T,F)\}}{\#\mathcal F_\Omega(T)}
 \ge\frac{A_d}{A_d+L^{>r}_{D,q}(b)} .
\end{equation}
For \(0\le c<1\) take \(d=(1+c)/2\). If \(A_d>0\), then
\begin{equation}\label{ax28cv:simple}
 P_n(c)\ge\frac{A_d}{A_d+L^{>r}_{D,q}(b)} .
\end{equation}
In particular, taking \(r=b\), \(P_n(c)=1\) if \(b\le\tau_n\) and
\(c<2b-2L_{1,q}(b)-1\).
\end{theorem}

\subsection{A mean square for coprime indices}\label{ax28cv:coprime}
In this subsection, we use the Hecke products \(H_m\) and the expectation
\(\mathcal E(Y)=\mathbb E_h(m_a(F)Y_F)\) of
Section~\ref{ax28tri:products}. Write \(\lambda_m=\lambda_F(H_m)\)
in the rest of this section and take \(H_1=1\) at index one.

\begin{proposition}[The terms with coprime indices]\label{ax28cv:off}
Fix \(0<b'<\tau_n\) and an integer \(J\ge1\). Let \(p,q\)
in the following sum be squarefree integers greater than one,
at most \(T^{nb'}\), with at most \(J\) prime factors. Suppose
\[
 |c_{pq}|\ll(pq)^{-1/2},\qquad
 c_{pq}=0\quad\text{unless}\quad |\log(p/q)|\ll T^{-1+\epsilon}.
\]
For sufficiently small fixed \(\epsilon>0\) there is a \(\tau>0\)
such that, uniformly for these coefficients,
\begin{equation}\label{ax28cv:offmean}
 \mathcal E\left(\left|\sum_{(p,q)=1}c_{pq}\lambda_p
                                  \overline{\lambda_q}\right|^2\right)
 \ll T^{-\tau}.
\end{equation}
\end{proposition}
\begin{proof}
Choose \(\max(0,2nb'-n)<\Delta<1/n\) as in the proof of
Proposition~\ref{ax28da:range}, so all indices are at most \(Y_1\).
Color the primes independently in two colors with equal
probabilities. Retain \(p\) having all factors of the first
color and \(q\) having all factors of the second. Multiply
each retained coefficient by \(2^{\omega(p)+\omega(q)}\),
where \(\omega\) counts distinct prime divisors.

The original
sum is the expectation of these sums, since the probability
of retention is the reciprocal of this factor for coprime
indices and zero otherwise. Apply Jensen's inequality and
\eqref{ax28y:bess} as in Section~\ref{ax28da:application}.
It suffices to estimate \(\mathcal B(H_{12}H_{12}^*)\)
uniformly in the coloring, where \(H_{12}\) is the retained
linear combination of \(H_p H_q^*\).

\proofstep{The product indices}
With \(p,q\) and \(p',q'\) the two pairs in the square,
the resulting products are \(H_mH_{m'}^*\), where
\[
 m=pq',\qquad m'=qp'.
\]
Both are squarefree and \(\mathcal N(H_m),\mathcal N(H_{m'})
\le n^{2J}\). The combined coefficient is
\(O_J((mm')^{-1/2})\) and has \(|\log(m/m')|\ll\delta\).
In fact the coloring determines each factorization. For the
integral part \(m=m'\) requires \(p=p',q=q'\). Its contribution
is \(O_{n,J}(\delta\log T)\), since \(p\ne q\) implies
\(p\gg\delta^{-1}\), and for each \(p\) there are \(O(p\delta)\)
possible \(q\). For nonintegral matrices with
\(\max(r,r')\le T^{n-\eta}\), the argument for smaller indices
in Section~\ref{ax28da:application} applies without change.
Its error is
\[
 \ll_\rho T^\rho T^{n-\eta}\delta^n
                    (1+T^{n-\eta}\delta^n)^{n-1}.
\]

\proofstep{The common factor of the product indices}
For larger indices take \(Q\le\max(r,r')<2Q\) dyadically.
By the unfolding of Proposition~\ref{ax28y:prod},
\[
 m=a_{\circ}r',\qquad m'=a_{\circ}r
\]
for an integer \(a_{\circ}\ge1\). Here \(r,r'\asymp Q\) are squarefree,
and \(Q\ll Y_1^2/a_{\circ}\). For fixed \(\gamma,a_{\circ}\) the total
absolute coefficient is
\begin{equation}\label{ax28cv:coeff}
 \ll_\rho T^\rho/(a_{\circ} Q^n).
\end{equation}
Indeed \eqref{eq:hecke-coefficient} gives
\(O_\rho(T^\rho Q^{1-n})\), since both groups are cyclic.
The coefficient of the product is \(O_J((a_{\circ}Q)^{-1})\).
We may impose the distance condition of Lemma~\ref{ax28da:count}
by \eqref{eq:scalar-support} and \(\det\gamma=1+O(\delta)\).

Factor \(a_{\circ}=\alpha\beta_1\) according to the two colors.
Necessarily
\[
 p=\alpha u,\qquad q=\beta_1 v,\qquad
 p'=\alpha u',\qquad q'=\beta_1v',\qquad
 r'=uv',\quad r=vu' .
\]
Choose the pair with smaller first component, say \(p\le p'\).
The other choice follows by interchanging the pairs and
inverting \(\gamma\). Take \(P_1\le p<2P_1\) dyadically.
Since \(p\asymp q,\ p'\asymp q'\) and \(pp'\asymp a_{\circ}Q\),
\eqref{ax28cv:scales} holds. The coprime distinct integers
\(p,q\) satisfy \eqref{ax28cv:close}. Since \(u\mid r'\)
and \(v\mid r\), apply Lemma~\ref{ax28da:count} to
\(\gamma^{-1}\), which is also within \(O(\delta)\) of the center.
Multiplication by \eqref{ax28cv:coeff} and summation give
\[
 \ll_\rho T^{-1+\sigma_\Delta+(n^2+1)\epsilon+\rho}.
\]
Here the sum of \(1/a_{\circ}\), the dyadic sums, and even the
divisor bound for the possible splittings of \(a_{\circ}\) are
absorbed by using smaller exponents in the intermediate steps.
Since \(\sigma_\Delta<1\), the two errors save a power for
sufficiently small \(\epsilon,\rho\). This proves
\eqref{ax28cv:offmean}.
\end{proof}

\subsection{Common factors and the diagonal}\label{ax28cv:diagonal}
In this subsection, we remove the coprimality requirement of
Proposition~\ref{ax28cv:off}. To estimate the diagonal, we split
the longer products into two shorter products or a short product
and a prime. For \(0<b'<\tau_n\) fix \(\xi>0\) and let \(\mathcal I\)
consist of squarefree \(m\) with
\[
 1<m\le T^{nb'},\qquad \Omega_0(m)\le J,\qquad
 p\mid m\ \Longrightarrow\ p\ge T^\xi\quad(p\ {\rm prime}).
\]
Any subset of this set may also be used, by extending the
coefficients by zero.

\begin{proposition}[Convergence in the first mean]\label{ax28cv:l1}
If \(|c_{mm'}|\ll(mm')^{-1/2}\), with \(c_{mm'}=0\)
unless \(|\log(m/m')|\ll T^{-1+\epsilon}\), then for
sufficiently small fixed \(\epsilon>0\) and some \(\tau>0\),
\begin{equation}\label{ax28cv:mean}
 \mathcal E\left(\left|
  \sum_{m,m'\in\mathcal I} c_{mm'}\lambda_m\overline{\lambda_{m'}}
                   -\sum_{m\in\mathcal I}c_{mm}\right|\right)
 \ll T^{-\tau}.
\end{equation}
\end{proposition}
\begin{proof}
Use the same \(\Delta,\eta,Y_1\) as in
Proposition~\ref{ax28cv:off}. Put
\[
 W_0=T^{n/2-\eta},\qquad L_0=Y_1/W_0=T^{\Delta/2+\eta}.
\]
Then \(L_0^2<W_0\), since \(\Delta+3\eta<n/2\).
For every \(w\le W_0\) with at most \(J\) prime factors counted
with multiplicity,
\begin{equation}\label{ax28cv:fourth}
 \mathcal E(|\lambda_w|^4)\ll 1 .
\end{equation}
Indeed use \eqref{ax28y:bess} with \(H_{w^2}=H_w^2\).
Apply Proposition~\ref{ax28y:prod} with the sole index \(w^2\)
and coefficient \(1/w^2\), then multiply by \(w^2\).
The identity coefficient is bounded by \(n^{4J}\).
The error is
\(O_\rho(T^\rho w^2\delta^n(1+w^2\delta^n)^{n-1})\),
using the divisor bound, and saves a power since
\(w^2\delta^n\le T^{-2\eta+n\epsilon}\).
Use \(Z_h/T^d\asymp1\) and \(\mathcal B(1)\ll1\).

\proofstep{The off-diagonal sum}
Write \(m=wp,\ m'=wq\) with \(w=(m,m')\), so \((p,q)=1\).
For \(m\ne m'\) we have \(p,q\gg\delta^{-1}\), hence
\(w\ll Y_1\delta\le W_0\) for sufficiently small \(\epsilon\)
and large \(T\). In particular \(p,q>1\).
Multiplicativity gives the off-diagonal sum as
\[
 \sum_w \frac{|\lambda_w|^2}{w} Z_w,\qquad
 Z_w=\sum_{\substack{p,q>1\\(p,q)=1}} w c_{wp,wq}\lambda_p\overline{\lambda_q},
\]
where the coefficients vanish unless \(wp,wq\in\mathcal I\).
The coefficients of \(Z_w\) satisfy Proposition~\ref{ax28cv:off}
uniformly in \(w\). By Cauchy--Schwarz and
\eqref{ax28cv:fourth}, the mean absolute value is
\[
 \le\sum_w \frac{1}{w}
       \mathcal E(|\lambda_w|^4)^{1/2}
       \mathcal E(|Z_w|^2)^{1/2}\ll T^{-\tau}
\]
after decreasing \(\tau>0\), since \(\sum_{w\le W_0}1/w\ll\log T\).

\proofstep{A short diagonal sum}
For squarefree \(l\) write
\(u_l=\prod_{p\mid l}(1+p^{-1}+\cdots+p^{1-n})\).
For coefficients \(|b_l|\ll1/l\) supported on squarefree
\(1<l\le W_0\) with at most \(J\) prime factors all at least
\(T^\xi\), we claim
\begin{equation}\label{ax28cv:short}
 \mathcal E\left(\left|\sum_l b_l(|\lambda_l|^2-u_l)\right|^2\right)
 \ll T^{-\tau}.
\end{equation}
Apply \eqref{ax28y:bess} to the centered sum of
\(H_lH_l^*\). Its first moment on the geometric side has the
stated center times \(\mathcal B(1)\), up to a power saving,
by Proposition~\ref{ax28y:prod}. Apply this estimate also to
the adjoint, so that the two linear terms have the required
conjugations. The center is \(O(\log T)\), which preserves a
power saving. For the square of the absolute value use the same
proposition at indices \(ll'\le W_0^2\), with operators
\(H_{ll'}\), allowing repetitions.

Each index has \(O_J(1)\)
factorizations and the combined diagonal coefficient is
\(O_J(1/(ll'))\). Since \(W_0^2\delta^n\) saves a power, so does
the error using \(|\mathcal D|\le W_0^2\).
For \((l,l')=1\) the identity coefficient is \(u_lu_{l'}\).
For the other pairs the identity coefficient is \(O_{n,J}(1)\)
and their total contribution to the error in centering is
\[
 \ll_{n,J}(\log T)^2\sum_{p\ge T^\xi}p^{-2}
 \ll_{n,J}T^{-\xi}(\log T)^2 .
\]
These estimates prove \eqref{ax28cv:short}. The same estimate
holds for coefficients on primes \(T^\xi\le l\le T^{nb'}\)
by Proposition~\ref{ax28da:range}, applied to the diagonal
matrix. Indeed \(\sum_{T^\xi\le p\le T^{nb'}}1/p\ll_{\xi,n}1\)
by partial summation over primes, \(\sum |b_p|^2\ll T^{-\xi}\),
and \(\sum |b_p|(u_p-1)\ll T^{-\xi}\).
Split into the positive and negative parts of the real and
imaginary components if necessary.

\proofstep{Splitting the longer indices}
Write each \(m\in\mathcal I\) in one specified way as \(wp\)
with \(w\le W_0\) and \(p>1\) either prime or at most \(W_0\).
If a prime factor of \(m\) is at least \(L_0\), take its largest
prime factor for \(p\). Otherwise, when \(m\ge L_0\), take for
\(p\) the first partial product of its primes in increasing
order that reaches \(L_0\). Then \(L_0\le p<L_0^2<W_0\).
In both cases \(w\le Y_1/L_0=W_0\).
When \(m<L_0\), take \(p=m,\ w=1\).
Write \(b_{w,p}=c_{mm}\) on these specified pairs and zero on
the other pairs. By squarefreeness,
\begin{align*}
 \sum_m c_{mm}(|\lambda_m|^2-u_m)
 &=\sum_w\frac{|\lambda_w|^2}{w}
             \sum_p w b_{w,p}(|\lambda_p|^2-u_p)\\
 &\quad+\sum_{w>1} (|\lambda_w|^2-u_w)\sum_p b_{w,p}u_p .
\end{align*}
The inner centered sum on the first line satisfies
\eqref{ax28cv:short} uniformly, separating the primes if
needed. Use \eqref{ax28cv:fourth} and Cauchy--Schwarz as for
the off-diagonal sum. On the second line
\(\sum_p|b_{w,p}|u_p\ll(\log T)/w\), so \eqref{ax28cv:short}
also gives a power saving there after division of the
coefficients by \(\log T\). Finally
\(\sum_m|c_{mm}|(u_m-1)\ll_{n,J}T^{-\xi}\log T\).
This proves \eqref{ax28cv:mean}.
\end{proof}

\subsection{Restriction to the exceptional set}\label{ax28cv:traces}
In this subsection, we split the squared norm from the inverse
according to the total displacement of each product. We first
control the trace on an arbitrary set of forms and then use the
finite inequality \eqref{ax28tri:finite}.

\begin{lemma}[The two ranges of displacements]\label{ax28cv:split}
Fix \(0<\theta<\min(1/2,b)\), \(0<r<\tau_n\), \(b<1\),
and the weights \(h,a,H\) of Section~\ref{ax28tri:cut}.
Put \(h_H=\int H\) and \(V_Z=M^{-1}\operatorname{tr}(ZPZ^*)\).
For any \(\zeta>0\) and all sufficiently small Fourier cutoff
exponents \(\beta>0\), we have
\begin{equation}\label{ax28cv:two}
 \limsup_{T\to\infty}
 \mathcal E\left(\ind_{\mathcal A_T}
       \big(V_Z-h_H L^{\le r}_{D,q}(b)\big)\right)
 \le h_H L^{>r}_{D,q}(b)+\zeta
\end{equation}
for every sequence of sets of forms \(\mathcal A_T\).
\end{lemma}
\begin{proof}
Use the expansion of \(Z\) in Section~\ref{ax28mob:traces}.
In the normalized squared norm of \(ZP^{1/2}\) retain
squarefree indices and delete small neighborhoods of \(r\),
\(b\) and the discontinuities of \(D\). For fixed \(\theta\)
there are only finitely many lengths \(j\le\lfloor b/\theta\rfloor\).

By \eqref{ax28tri:rough} and \eqref{ax28tri:limit}, the
upper limit of the expected normalized squared norm of the
deleted terms tends to zero with the widths of the neighborhoods.
The full expected normalized squared norm is bounded by
Lemma~\ref{ax28mob:trace}. Thus by Cauchy--Schwarz the change
in the restricted expectation is arbitrarily small, uniformly
in the sets. Fix the widths before choosing \(\beta\).

For large \(T\) the remaining two parts are orthogonal by
\eqref{ax28mob:two}. For \(x_m<r\), the quadratic form
satisfies the assumptions of Proposition~\ref{ax28cv:l1}
with \(\xi=n\theta\), \(J=\lfloor b/\theta\rfloor\) and
\(r<b'<\tau_n\). Replacing it by the diagonal sum changes the
restricted expectation by \(o(1)\), since the indicator is
bounded by one. By \eqref{ax28tri:limit} the diagonal
contribution, including the separate constant term, is at most
\[
 h_H L^{\le r}_{D,q}(b)\mathcal E(\ind_{\mathcal A_T})+o(1).
\]
Here \(D=1\) on \((0,r)\). We have dropped the lower cutoffs
\(y_i\ge\theta\)
from nonnegative integrals.

The squared norm for \(x_m>r\) is nonnegative, so we may
omit the indicator. Applying \eqref{ax28tri:sharp} separately
on each retained interval as in Lemma~\ref{ax28mob:trace},
its normalized mean has upper limit at most
\(h_H L^{>r}_{D,q}(b)\). Taking the deleted neighborhoods
sufficiently small proves \eqref{ax28cv:two}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ax28cv:thm}]
First let \(b<1,\ r<\tau_n\), and put
\[
 \mathcal A_T=\{F:N_{\rm orb}(T,F)\le dN(T,F)\},\qquad
 \omega=\limsup_{T\to\infty}\mathcal E(\ind_{\mathcal A_T}).
\]
On this set \(N_{\rm orb}/(2M)\le d+o(1)\) uniformly. Multiply
\eqref{ax28tri:finite} by \(\ind_{\mathcal A_T}/M\) and apply
\(\mathcal E\) along a sequence realizing \(\omega\).
Use \eqref{ax28tri:dimension} for \(\dim V_0\),
Lemma~\ref{ax28cv:split} for the trace involving \(Z\),
and omit the indicator in the upper bounds for the trace
involving \(C\) and for the error. By \eqref{ax28mob:ctrace}
and \eqref{ax28mob:identity-eq}, for fixed \(\gamma\in(0,1)\)
and \(K>1\) we obtain
\begin{align*}
 &(1-\gamma)\left[b\left(h_H-\gamma^{-1}\int H(1-H)\right)
                                     -2d\right]\omega\\
 &\quad\le h_H\left(\omega L^{\le r}_{D,q}(b)
                +L^{>r}_{D,q}(b)+K^{-2}(b+L_D(b))\right)
                +O_{\gamma,n,b,h,a,H,q}(K^2\theta)+2\zeta .
\end{align*}
We have chosen \(\beta\) for both trace estimates before the
height limit. The quantity \(\omega\) is independent of these
cutoffs. Let \(\zeta\downarrow0,\ \theta\downarrow0\), then
\(K\to\infty\). Approximate \(\ind_{[-1,1]}\) from inside by
\(H_0\), with \(H=H_0^2\), and finally let \(\gamma\downarrow0\).
Since \(h_H\to2\), this gives
\[
 \big(A_d+L^{>r}_{D,q}(b)\big)\omega\le L^{>r}_{D,q}(b).
\]
Apply Lemma~\ref{ns:transfer} with \(\mathcal B_T=\mathcal A_T\)
and \(e=L^{>r}_{D,q}(b)/(A_d+L^{>r}_{D,q}(b))\).
This proves \eqref{ax28cv:orbit}.

To take \(b=1\), restrict \(q\) to shorter intervals. To take
\(r=\tau_n\), let \(r\uparrow\tau_n\) from below. The integrals
converge by dominated convergence, since the series for
\(L_D(1)\) converges and \(s_j=\tau_n\) is a null set.
The numerator \(A_d\) remains positive near the limit.
Finally each orbit other than a simple critical zero accounts for
at least two zeros with multiplicity. Thus \(N_0\ge2N_{\rm orb}-N\).
This proves \eqref{ax28cv:simple} and the last assertion.
\end{proof}

\subsection{Applications to simple critical zeros}
\label{ax28cv:application}
In this subsection, we apply Theorem~\ref{ax28cv:thm}
to obtain the bound in Theorem~\ref{thm:members} for \(n\ge16\).
The improvement for larger degrees will follow in
Section~\ref{ax28br:values}. We also treat degree two in
Corollary~\ref{cor:density-one}.

\begin{corollary}[A lower bound in terms of the displacement]\label{ns:partial}
For \(0\le x\le b\le3/4\), put
\[
 I(b,x)=\sum_{j\ge1}\frac{j!}{(2j)!}
        \left((b-x)x^{2j}+\frac{x^{2j+1}}{2j+1}\right).
\]
If \(1/2<b\le3/4\), \(c\ge0\) and \(b-(1+c)/2>I(b,b)\), then
\begin{equation}\label{eq:ratio-integral}
 P_n(c)\ge
 \frac{b-(1+c)/2-I(b,b)}{b-(1+c)/2-I(b,1/2)} .
\end{equation}
\end{corollary}
\begin{proof}
Take \(D=1,\ q=0,\ r=1/2\) in Theorem~\ref{ax28cv:thm}.
These choices are admissible since \(b_n\ge3/4\) and
\(\tau_n>1/2\). By \eqref{ax28mob:integral},
\[
 L_{1,0}^{\le x}(b)=\sum_{j\ge1}\frac{j!}{(2j-1)!}
           \int_0^x (b-v)v^{2j-1}\,dv=I(b,x)
 \quad (0\le x\le b),
\]
where the superscript restricts the total displacement to
\(s_j\le x\). Thus
\(L_{1,0}^{>1/2}(b)=I(b,b)-I(b,1/2)\).
The hypothesis implies \(c<2b-1<1\), so \eqref{ax28cv:simple}
gives \eqref{eq:ratio-integral}.
\end{proof}

\begin{proof}[Proof of the bound for \(n\ge16\) in Theorem~\ref{thm:members}]
Apply Corollary~\ref{ns:partial} with the values of \(b,c\) below.
Use the first \(18\) terms for each sum. For the numerator
subtract also \(2\cdot19!/39!\), which dominates the tail
by comparison with \(I(1,1)\). The resulting rational lower
bounds satisfy
\[
\begin{array}{c|cccc}
 c&1/16&1/32&1/64&0\\
 b&0.615&0.582&0.565&0.548\\ \hline
 \text{lower bound}&>0.91725&>0.94333&>0.95589&>0.96813
\end{array}
\]
For each of the first three choices the same bound holds for
\(P_n(1/n)\) whenever \(1/n\le c\), since \(P_n\) is
nonincreasing. The first column gives the bound for \(n\ge16\);
the next two are improved in Section~\ref{ax28br:values}.
The last column, by continuity of the bound at \(c=0\), gives
\(\liminf_{n\to\infty}P_n(1/n)\ge0.96813\), which is superseded by
Theorem~\ref{ax28maj:main}. The assertions for smaller degrees follow
from Section~\ref{sec:members}.
\end{proof}

\begin{proof}[Degree two in Corollary~\ref{cor:density-one}]
For \(n=2\) take \(a_0=2,\ \zeta=0,\ b=\tau_2=5/8\)
and the cosine density of Lemma~\ref{lem:cosine} in
\eqref{ax28v:ratio}. Then \(L=0\) and
\[
 2-E_2=2-C(5/8)>0.19304 .
\]
Indeed for \(z=b^2/2\) an upper bound for \(C(b)\) is
\[
 \frac b2+
 \frac{\sum_{i=0}^6(-z)^i/(2i)!}
      {b\sum_{i=0}^5(-z)^i/(2i+1)!}
\]
by the alternating series for sine and cosine.
\end{proof}

\section{The fourth moment of the triangular inverse}
\label{ax28br:section}
\sectionopening{In this section, we complete the proofs of
Theorems~\ref{ax28z:thm} and~\ref{thm:members},
Corollary~\ref{cor:density-one} and
Proposition~\ref{ax28x:tableprop}. In \eqref{ax28tri:finite}
we bounded the trace on a subspace by the entire trace of a
positive operator. We now give a lower bound for the trace
on the orthogonal complement. We restrict the kernel of the
inverse to disjoint rectangles on which the fourth moment can
be estimated by the results of Sections~\ref{ax28tri:section}
and~\ref{ax28cv:section}.}

\subsection{The second and fourth moments}\label{ax28br:kernel}
In this subsection, we describe the intervals on which we need
the moments. Put \(q=0\) in \eqref{ax28mob:operators} and write
\(R=Z=C-I,\ N_*=2M\). Take \(0<b<1\) and use
\(\theta,H_0,H_T,p_T\) as in Section~\ref{ax28tri:cut}.
With \(d_m,\mathcal I_\theta\) as in Section~\ref{ax28mob:traces},
write
\[
 k(t)=\sum_{m\in\mathcal I_\theta}
       \frac{d_m\lambda_F(H_m)}{\sqrt m}\,p_T(t-x_m),\qquad
 \mathcal K(u,v)=k(u-v),\qquad 0\le u,v\le b .
\]
We use \(\mathcal K\) also for the associated integral operator.
For fixed \(\theta\), the index lengths \(\Omega_0(m)\) are
bounded by \(J=\lfloor b/\theta\rfloor\).
We have
\begin{equation}\label{ax28br:boundary}
 \mathcal E\big(\|\mathcal K-RP\|_{\rm HS}^2\big)=O_{\theta,H}(1),
\end{equation}
where the implied constant may also depend on the fixed weights.
Indeed
\[
 R=\sum_{m\in\mathcal I_\theta}
            d_m\lambda_F(H_m)J_{x_m}/\sqrt m .
\]
For a single translation the squared norm of the difference of
the kernels \(p_T(u-v-x_m)\) and \((J_{x_m}P)(u,v)\) is \(O_H(1)\)
by the boundary integral in Lemma~\ref{ax28tri:boundary}.
The Gram matrix with the factors \(d_m/\sqrt m\) satisfies
\eqref{ax28tri:hyp} by the support of \(p_T\), and its
diagonal sum is bounded by a constant times
\(\sum_m d_m^2/m=O_{\theta}(1)\), as in the proof of
Lemma~\ref{ax28mob:trace}. Apply \eqref{ax28tri:rough}
without division by \(M\). The kernel \(k(t)\) vanishes for
\(t\le0\) once \(T\) is large.

For two intervals \(I,J_0\) in a common interval of length
\(l\le b\) put
\[
 A=\ind_I\mathcal K\ind_{J_0},\quad
 m_A=\frac{\operatorname{tr}(A^*A)}{N_*},\quad
 k_A=\frac{\operatorname{tr}((A^*A)^2)}{N_*},\quad
 u_A=\min(|I|,|J_0|).
\]
Thus \(A:L^2(J_0)\to L^2(I)\). We use translates of
\begin{equation}\label{ax28br:shapes}
 \mathcal T_l=[0,l]^2,\quad
 \mathcal S_{l,u}=[l-u,l]\times[0,u]\quad(0<u\le l/2),\quad
 \mathcal B_l=[l/2,l]\times[0,l] .
\end{equation}
Translating both coordinates by the same amount leaves both
traces unchanged. With \(t=y-x\), define
\begin{equation}\label{ax28br:second}
 m(I,J_0)=\sum_{j=1}^3 j!
 \int_{\substack{y\in I,\,x\in J_0\\y>x}}
             \frac{t^{2j-1}}{(2j-1)!}\,dx\,dy .
\end{equation}
For an integer \(i\ge1\) define
\[
 F_i(z)=\int_{\substack{y\in I\\ y>z}}
        \frac{(y-z)^{2i-1}}{(2i-1)!}\,dy,\qquad
 G_i(z)=\int_{\substack{x\in J_0\\ x<z}}
        \frac{(z-x)^{2i-1}}{(2i-1)!}\,dx .
\]
Set \(F_0=\ind_I,\ G_0=\ind_{J_0}\). Put
\begin{align}
 K_j(I,J_0)&=
 \sum_{\substack{a_1+a_2+a_3+a_4=j\\
                a_1+a_2,\,a_3+a_4,\,a_1+a_3,\,a_2+a_4>0}}
 c(a_1,a_2,a_3,a_4)
 \int_{\mathbb R}F_{a_1}G_{a_2}G_{a_3}F_{a_4}\,dz ,
 \label{ax28br:fourth}\\
 c(a_1,a_2,a_3,a_4)&=
 \frac{(a_1+a_2)!(a_3+a_4)!(a_1+a_3)!(a_2+a_4)!}
      {a_1!a_2!a_3!a_4!} .\notag
\end{align}
All four indices in the sum are nonnegative. The series
\(K(I,J_0)=\sum_{j\ge2}K_j(I,J_0)\) converges by the bound
proved below.

We write \(m(\mathcal T_l),K(\mathcal T_l)\), and similarly
for the other rectangles. All terms in \eqref{ax28br:fourth}
are nonnegative. Enlarge both intervals to \([0,l]\) after
translation. Then \(F_i(z)=(l-z)^{2i}/(2i)!\) and
\(G_i(z)=z^{2i}/(2i)!\) on \(0<z<l\).
For all \(j\) one has \(c(a_1,a_2,a_3,a_4)\le j!\).
Indeed the number of ordered partitions of \(j\) objects into
the four groups is at most
\(\binom j{a_1+a_2}\binom j{a_1+a_3}\), by specifying the
two subsets whose intersections give the groups.
Writing \(i=a_1+a_4\), integration gives
\[
 \int_0^l F_{a_1}G_{a_2}G_{a_3}F_{a_4}\,dz
 =\frac{l^{2j+1}}{(2j+1)!}
   \binom{2i}{2a_1}\binom{2j-2i}{2a_2}.
\]
Summing these binomials over all nonnegative group sizes gives
\((j+3)4^{j-1}\), since the sum of the even binomial coefficients
of order \(2i\) is \(4^i/2\) for \(i>0\), and one at \(i=0\).
This proves the summable bound
\[
 K_j([0,l],[0,l])\le
       \frac{j!(j+3)4^{j-1}}{(2j+1)!}\,l^{2j+1}.
\]
For \(l\le3/8,\ j\ge6\) the successive ratios of the bounds are
\(2l^2(j+4)/((2j+3)(j+3))<1/20\). Thus
\begin{equation}\label{ax28br:upper}
 K(I,J_0)\le\sum_{j=2}^5 K_j(I,J_0)
      +\frac{20}{19}\frac{6!\cdot9\cdot4^5}{13!}l^{13}.
\end{equation}

\subsection{A positive integral for the fourth moment}
\label{ax28br:positive}
In this subsection, we give the integral representation used
to apply Lemma~\ref{ax28tri:gram}. The bound on the Hecke
index involves the sum of two displacements.
For \(0\le z\le 2l\) put
\[
 f_z(s)=k(s)k(z-s)\ind_{[0,z]}(s),\qquad
 [W]=\frac1{N_*}\int_0^{2l}\int_{\mathbb R^2}
       W_z(s,r) f_z(s)\overline{f_z(r)}\,ds\,dr\,dz .
\]
We use \(W\ge0\) in the sense of positive semidefinite kernels
for each \(z\).

\begin{lemma}[The full square and its corner]\label{ax28br:geometry}
Write \(v=z/2,\ x=|s-v|,\ y=|r-v|,\ a=\max(x,y)\). Put
\[
 C_0=l-v,\qquad \delta_0=|l-u-v|,\qquad
 D_0=(u-\delta_0)_+ ,
\]
and define the kernels
\[
 W_0=(C_0-a)_+,\qquad W_1=(D_0-a)_+,\qquad
 W_2=(\min(D_0-a,\min(x,y)-\delta_0))_+ .
\]
Then
\begin{equation}\label{ax28br:length}
 k_{\mathcal T_l}=[W_0],\qquad
 k_{\mathcal S_{l,u}}=[W_1-W_2],\qquad
 2k_{\mathcal B_l}=k_{\mathcal T_l}+k_{\mathcal S_{l,l/2}},
\end{equation}
where the subscripts indicate the rectangles of restriction.
Moreover \(W_0,W_1,W_2\ge0\) and \(W_2\le2W_1\).
\end{lemma}
\begin{proof}
In the fourth trace let \(p,p'\) be the inputs and \(q,q'\)
the outputs. The four differences are
\[
 s=q-p,\quad z-s=q'-p',\quad r=q-p',\quad z-r=q'-p .
\]
The change to \(p,s,r,z\) has absolute Jacobian one. Each
output lies above both inputs. On the full square the length
of the interval of translations is therefore
\((l-\max(s,z-s,r,z-r))_+=W_0\).

For the corner let \(e=|p-p'|/2,\ e'=|q-q'|/2\).
Then \(e+e'=a,\ 2\max(e,e')=x+y\). The midpoint of the
two inputs belongs to both intervals
\[
 [e,u-e],\qquad [l-u-v+e',l-v-e'].
\]
Their intersection has length
\((\min(D_0-a,u-x-y))_+=W_1-W_2\).
For the third identity, divide both intervals at \(l/2\).
The upper right part of the operator vanishes. In the fourth
trace, either both outputs belong to \([l/2,l]\) or both
inputs belong to \([0,l/2]\). The intersection
of the two regions gives \(\mathcal S_{l,l/2}\), and the
corresponding two integrals are equal by reflecting about \(l/2\)
and interchanging inputs and outputs. This proves
\eqref{ax28br:length}.

For the positivity assertions, \(W_0\) is the integral of
\(\ind_{x\le t}\ind_{y\le t}\) from \(0\) to \(C_0\).
Similarly \(W_1\) uses \([0,D_0]\). For \(W_2\)
integrate
\(\ind_{\delta_0+t\le x\le D_0-t}
  \ind_{\delta_0+t\le y\le D_0-t}\)
over \(t\ge0\). Given points \(s_i\) and complex coefficients
\(b_i\), put \(B(t)=\sum_{|s_i-v|\le D_0-t} b_i\) and
\(E=(D_0-\delta_0)_+\). The quadratic forms of \(W_1,W_2\)
are respectively
\[
 \int_0^{D_0}|B(t)|^2\,dt,\qquad
 \int_0^{E/2}|B(t)-B(E-t)|^2\,dt.
\]
The second is at most twice the first.
\end{proof}

\subsection{Mean values on rectangles}\label{ax28br:means}
In this subsection, we estimate \(m_A,k_A\) for the rectangles
in \eqref{ax28br:shapes}. For a set of forms \(\mathcal A_T\)
write
\[
 \langle X\rangle_{\mathcal A}
 =\frac{\mathcal E(\ind_{\mathcal A_T}X)}
        {\mathcal E(\ind_{\mathcal A_T})}.
\]
When using this notation we take \(T\) along a sequence on
which the denominator has a positive limit \(\omega\).
For the unrestricted family the denominator is \(\mathcal E(1)\).

\begin{lemma}[Moments on a rectangle]\label{ax28br:moments}
Suppose \(l\le3/8\). In the following bounds take the height
limit for each fixed \(\theta,H_0\) and sufficiently small
\(\beta>0\), then let \(\theta\downarrow0\) and approximate
\(\ind_{[-1,1]}\) from inside by \(H_0\).
For each of the rectangles \eqref{ax28br:shapes},
\[
 \liminf\langle m_A\rangle_{\mathcal A}\ge m(I,J_0).
\]
If \(2l<\tau_n\), then
\begin{equation}\label{ax28br:short}
 \limsup\langle k_A\rangle_{\mathcal A}\le K(I,J_0).
\end{equation}
If \(2l<b_n\), then for the unrestricted family
\begin{align}
 \limsup\mathcal E(k_{\mathcal T_l})&\le K(\mathcal T_l),\notag\\
 \limsup\mathcal E(k_{\mathcal S_{l,l/2}})
 &\le K(\mathcal S_{l,l/2})+
       \frac{59 l^5}{186624(1-2l^2)} .
 \label{ax28br:long}
\end{align}
\end{lemma}
\begin{proof}
\proofstep{The second moment}
The matrix obtained by expanding \(m_A\) satisfies the size
and support conditions of \eqref{ax28tri:hyp} by Plancherel
and the support of \(p_T\). Apply Proposition~\ref{ax28cv:l1}
with \(\xi=n\theta\) on squarefree indices, taking
\(l<b'<\tau_n\). Indeed \(p_T\) restricts \(x_m\) to
\(x_m\le l+4T^\beta/M\).

The normalized contribution of
the nonsquarefree terms to the squared norm tends to zero
in mean by \eqref{ax28tri:rough} and the coincidence bound
in Lemma~\ref{ax28mob:trace}. Cauchy--Schwarz deals with their
cross terms. These estimates in mean absolute value remain
valid in \(\langle\cdot\rangle_{\mathcal A}\), since the denominator
tends to \(\omega>0\). On the diagonal the normalized integral
for the translation \(x_m\), before inserting \(d_m^2/m\), is
\[
 \frac12\left(\int H^2\right)|I\cap(J_0+x_m)|+o(1)
\]
uniformly in \(m\), by the uniform continuity of the overlap
length and the rapid decrease of \(\widehat H_T\).
The prime number theorem and \eqref{ax28tri:limit} give a
nonnegative sum of integrals with \(y_i\ge\theta\).
Keep the terms of lengths one, two and three. Letting
\(\theta\downarrow0\) and \(H_0\) approach the indicator
gives \eqref{ax28br:second} by the convolution formula
following \eqref{ax28mob:integral}.

\proofstep{The Hecke indices in the fourth trace}
For a positive kernel of Lemma~\ref{ax28br:geometry} we may
also restrict \(z\) to any subinterval of \([0,2l]\).
Collect the terms in \(f_z(s)\) according to \(m=m_1m_2\),
using \(H_{m_1}H_{m_2}=H_m\) even for repeated primes.
The coefficient of \(\lambda_F(H_m)\) is
\begin{equation}\label{ax28br:quad}
 \frac1{\sqrt m}\sum_{m_1m_2=m} d_{m_1}d_{m_2}
                 p_T(s-x_{m_1})p_T(z-s-x_{m_2}),
\end{equation}
where both factors belong to \(\mathcal I_\theta\).
There are at most \(2^{2J}\) splittings and
\(d_{m_1}d_{m_2}\le d_m\) by concatenating the ordered
factorizations, extending the definition of \(d_m\) to
length \(2J\). We have
\[
 |x_m-z|\le8T^\beta/M,\qquad
 \||p_T|*|p_T|\|_2\le\|p_T\|_1\|p_T\|_2\ll_H\sqrt M .
\]
Thus the Gram matrix of \([W]\) satisfies \eqref{ax28tri:hyp},
with diagonal bounded by \(O_{\theta,H}(d_m^2/m)\). Indeed
\(W\) is bounded and the convolution controls the integral
in \(s\) of the absolute value of \eqref{ax28br:quad}.
By \eqref{ax28tri:rough} with \(2J\), the expected contribution
from nonsquarefree indices to this squared norm tends to zero,
as for \(m_A\). This also treats products of two squarefree
factors sharing a prime. Cauchy--Schwarz again bounds the cross
terms.

When \(z\le z_0<\tau_n\), apply Proposition~\ref{ax28cv:l1}
to the squarefree terms with \(z_0<b'<\tau_n\),
\(\xi=n\theta\) and \(2J\) in place of \(J\).
We may therefore use the diagonal in the restricted average,
up to \(o(1)\). For \(2l<b_n\) the whole positive form has
upper limit in \(\mathcal E\) bounded by the upper limit of
its diagonal. This follows from \eqref{ax28tri:sharp} with
\(2l<b'<b_n,\ D_I=1\), since \(\alpha_a\le1\) and
\(u_m=1+o(1)\) uniformly for the squarefree products in question.

\proofstep{The diagonal}
When \(m_1m_2=m_3m_4=m\), replace
\(W_z(s,r)\) by \(W_{x_m}(x_{m_1},x_{m_3})\).
The summed error is \(o(1)\) by uniform continuity, the support
of the four factors and the bounded sum of \(d_m^2/m\).
At an endpoint of a restriction on \(z\), first delete a fixed
neighborhood of that endpoint.

Its contribution tends to zero
with the width by the product measure limit in
\eqref{ax28tri:limit}, since a hyperplane with given sum has
measure zero. The integral of the four translated factors
including \(1/N_*\) equals
\(\|\widehat H_T*\widehat H_T\|_2^2/2\), by integration first
at fixed \(z\) and then in \(z\). Its limit is
\(\tfrac12\int H^4\le1\).

Partition the \(j\) primes of \(m\) into the four intersections
of the splits \((m_1,m_2)\) and \((m_3,m_4)\), in the order
\((1,3),(1,4),(2,3),(2,4)\). Denote the four sizes by \(a_i\)
and the sums of the normalized logarithms in them by \(t_i\).
The four shifts are
\[
 t_1+t_2,\qquad t_3+t_4,\qquad t_1+t_3,\qquad t_2+t_4.
\]
The factor from the four ordered factorizations is the
numerator of \(c(a_1,a_2,a_3,a_4)\). On replacing each group
by ordered primes one divides by \(a_i!\) for that group.
Each prime now has weight \(x_p^2/p\).
By the same product measure argument as in
\eqref{ax28tri:limit}, the limit is obtained by integration
against \(y\,dy\) in each prime variable \(y\ge\theta\).

When the two kernels \(W_1,W_2\) are evaluated separately,
subtract their diagonal expressions with the same restrictions
before enlarging the domain. The resulting translation length
is nonnegative. Drop the restrictions on the positive variables.
For \(a_i>0\) the resulting density is
\(t_i^{2a_i-1}/(2a_i-1)!\), and an empty group has \(t_i=0\).
Writing \(v_0=p+t_2\), the two inputs are \(v_0-t_2,v_0-t_3\)
and the two outputs are \(v_0+t_1,v_0+t_4\).

Integration in
these four variables gives precisely \eqref{ax28br:fourth}.
The identity for \(\mathcal B_l\) in \eqref{ax28br:length}
holds also after summing the diagonal with each fixed \(j\),
by the same reflection and interchange of inputs and outputs.
This proves \eqref{ax28br:short} by taking \(z_0=2l\), since
both \(W_1\) and \(W_2\) can then be evaluated separately.
The same calculation with \(W_0\) gives the first bound
in \eqref{ax28br:long}.

\proofstep{The longer displacements}
For \(\mathcal S_{l,l/2}\) take \(z_0=4l/3\le1/2<\tau_n\).
For \(z\le z_0\) keep \(W_1-W_2\) as above. For \(z>z_0\)
use the positive kernel \(W_1-W_2/2\), which majorizes it by
Lemma~\ref{ax28br:geometry}. Its values are nonnegative also
pointwise. The excess in the diagonal integral is bounded by
\(\frac12\sum_{j\ge2}H_j\), where \(H_j\) denotes the integral
for \(W_2\) on \(z>z_0\) with the lower restrictions on the
\(j\) prime variables removed.

For \(j=2\) we have, writing \(t=z-s\),
\[
 H_2=2\int_{s,t>0,\ 4l/3<s+t\le2l} st\,(W_2)_{s+t}(s,s)\,ds\,dt .
\]
For \(s\le t\), the kernel here vanishes unless
\(s\le l/2,\ t\le l\), in which case it equals
\(\min(l/2-s,l-t)\). Consequently
\[
 H_2=4\int_{\substack{a,c\ge0\\a+c<l/6}}
       (l/2-a)(l-c)\min(a,c)\,da\,dc=\frac{59}{93312}l^5 .
\]
For the last equality integrate first over \(a,c\ge w\)
and then over \(0\le w\le l/12\).

For \(j\ge2\), we have \((W_2)_z(s,r)\le(W_2)_z(s,s)\)
pointwise. Order the \(j\) primes and divide by \(j!\).
For the split \((m_3,m_4)\), the sum of the products of the two
factorials is \(\sum_{i=1}^{j-1}\binom ji i!(j-i)!=(j-1)j!\). For the first split, at each fixed size \(i\)
the sum of the products of the factorials is \(j!\).
Convolving the two groups of \(i,j-i\) prime variables gives
\begin{align*}
 H_j&\le (j-1)j!\int_{s,t>0,\ 4l/3<s+t\le2l}
 (W_2)_{s+t}(s,s)
 \sum_{i=1}^{j-1}\frac{s^{2i-1}t^{2j-2i-1}}
 {(2i-1)!(2j-2i-1)!}\,ds\,dt\\
 &\le H_2\frac{(j-1)j!\,2^{2j-4}}{(2j-2)!}l^{2j-4}.
\end{align*}
Indeed \(s,t\le l\) on the support and the odd binomial
coefficients of order \(2j-2\) sum to \(2^{2j-3}\).
The successive ratios on the last line are at most \(2l^2\),
which proves \eqref{ax28br:long}.
\end{proof}

\subsection{Approximation by operators of bounded rank}
\label{ax28br:rect}
In this subsection, we combine Lemma~\ref{ax28br:moments}
with a bound for the sum of the smaller squared singular values.
For \(m\ge0,\ k\ge m^2/u,\ 0<d<u/2\) put
\begin{equation}\label{ax28br:D}
 \mathcal D(m,k;u,d)=
 \left((1-d/u)m-\sqrt{d(1-d/u)(k-m^2/u)}\right)_+ .
\end{equation}
Put \(\mathcal D=0\) when \(d\ge u/2\). This convention
will only be used for a lower bound.

\begin{lemma}[The mean squared error]\label{ax28br:rank}
Let \(\langle\cdot\rangle\) denote a probability average over
forms. Suppose that for a rectangle as in \eqref{ax28br:shapes},
\[
 \liminf\langle m_A\rangle\ge m,\qquad
 \limsup\langle k_A\rangle\le k .
\]
If \(B_F\) has rank at most \(r_F\) with
\(\limsup\langle r_F\rangle/N_*\le d\), then
\begin{equation}\label{ax28br:tail}
 \liminf \frac{\langle\|A-B_F\|_{\rm HS}^2\rangle}{N_*}
 \ge \mathcal D(m,k;u_A,d).
\end{equation}
The assertion holds also for the successive limits of
Lemma~\ref{ax28br:moments}.
\end{lemma}
\begin{proof}
Suppose \(d<u_A/2\). Taking adjoints if necessary, assume
\(|J_0|=u_A\).
To justify the dimension in this inequality, fix
\(\xi_0>0\). There is an input projection \(P_0\)
on \(L^2(J_0)\) of rank at most
\((|J_0|+\xi_0)N_*+O(1)\) with
\(\|A(I-P_0)\|_{\rm HS}\ll_j T^{-j}\) for each \(j>0\).
Indeed the rank-one integral for \(p_T\) uses the input
exponentials \(e^{-2\pi i Mtv}\) on \(J_0\).

The part with \(|t|>1\) is rapidly decreasing since \(H_T-H\)
is so in the Schwartz seminorms and \(H\) is supported in
\((-1,1)\). Multiply the exponentials by a smooth cutoff
equal to one on \(J_0\) and supported inside an interval of
length \(|J_0|+\xi_0/3\). Retain the Fourier modes of angular
frequency at most \(2\pi M(1+\xi_1)\) in absolute value,
where \(\xi_1>0\) and
\((1+\xi_1)(|J_0|+\xi_0/3)<|J_0|+\xi_0\).

Let \(P_0\) project onto the span of the retained modes
restricted to \(J_0\). For \(|t|\le1\) integration by parts
gives a coefficient \(O_j((1+|k|)^{-j})\) for each omitted
mode of index \(k\), since its frequency differs from
\(-2\pi Mt\) by at least a fixed multiple of \(|k|\).

The number of translations and their
coefficients grow at most polynomially in \(T\) by the local
parameter bound of \cite[Proposition~3.3]{MS}. Thus the same
approximation applies to the sum. Its first two squared
singular value moments change by \(o(1)\) after normalization,
since the original norms have at most polynomial growth.
Enlarge the rank to \(\lceil(|J_0|+\xi_0)N_*\rceil+O(1)\)
if necessary.

Set \(X=P_0 A^*A P_0,\ p=\operatorname{rank}P_0\). Let
\(U_F\) project onto the \(\min(p,r_F)\) largest
eigenvalues of \(X\) on the range of \(P_0\). By restricting
to the kernel of \(B_FP_0\) and using the min--max principle,
\[
 \|A-B_F\|_{\rm HS}^2\ge\operatorname{tr}X-\operatorname{tr}(U_F X).
\]
Write \(u'=p/N_*\) and denote the averages of the traces
of \(X,X^2,U_F\), divided by \(N_*\), by \(m',k',d'\).
Apply Cauchy--Schwarz in the averaged Hilbert--Schmidt
inner product to \(X-(m'/u')P_0\) and \(U_F-(d'/u')P_0\).
This gives
\[
 \frac{\langle\operatorname{tr}(U_FX)\rangle}{N_*}
 \le\frac{d'm'}{u'}+
       \sqrt{d'(1-d'/u')(k'-(m')^2/u')}.
\]
For \(d'<u'/2\) the resulting lower bound increases with \(m'\)
and decreases with \(k',d'\). Take the limits and then
\(\xi_0\downarrow0\) to obtain \eqref{ax28br:tail}.
\end{proof}

\subsection{The trace on the nonpositive subspace}
\label{ax28br:finish}
In this subsection, we apply Lemma~\ref{ax28br:rank} to
the compression used in Section~\ref{ax28tri:finish}.
Take finitely many rectangles as in \eqref{ax28br:shapes}
with disjoint interiors in \([0,b]^2\). Let
\[
 S(d)=\sum_A \mathcal D(m(I,J_0),k(I,J_0);u_A,d)
\]
where \(k(I,J_0)\) is the applicable upper bound in
\eqref{ax28br:short} or \eqref{ax28br:long}. We may decrease
\(m\) and increase \(k\) in evaluating this expression.

\begin{proposition}[The contribution from the complement]\label{ax28br:criterion}
Let \(0<d<b\) and \(l\le3/8\) for each rectangle.
\begin{enumerate}
\item In the full family, use \eqref{ax28br:long} for full and
middle squares with \(2l<b_n\). If
\begin{equation}\label{ax28br:mainineq}
 d+S(d)> L_D(b),
\end{equation}
then \(\kappa_n^{\rm orb}>b-d\).
\item If \(2l<\tau_n\) on each rectangle, use
\eqref{ax28br:short}. For \(0<r\le\tau_n\) put
\(L_{\rm long}=L^{>r}_{D,0}(b)\). If \eqref{ax28br:mainineq} holds, then
\begin{equation}\label{ax28br:ratio}
 \liminf_T\frac{\#\{F\in\mathcal F_\Omega(T):
                 N_{\rm orb}(T,F)>(b-d)N(T,F)\}}
                 {\#\mathcal F_\Omega(T)}
 \ge\frac{d+S(d)-L_D(b)}{d+S(d)-L_D(b)+L_{\rm long}} .
\end{equation}
\end{enumerate}
The assertions extend to the support endpoints by taking
limits from within the indicated ranges. In the second assertion
we require \(D=1\) on \((0,b_n)\).
\end{proposition}
\begin{proof}
Take \(b<1\), and \(r<\tau_n\) in the second assertion. We
first use smooth spectral and spatial weights. Let \(V_0,V_F\)
be as in Lemma~\ref{ns:restrict}, with
parameters \(\gamma,K\). Let \(r_F^0\) denote the dimension
of the nonpositive spectral subspace of \(CA_FC^*\) compressed
to \(V_F\). We have
\begin{equation}\label{ax28br:dim}
 r_F^0\ge\dim V_0-\frac{\operatorname{tr}(PCC^*)}{(1-\gamma)K^2}
                -N_{\rm orb}(T,F).
\end{equation}
Let \(Q_F\) project onto any subspace thereof of dimension
\(r_F\le r_F^0\). For \(q=0\) we have \(E'_F=E_F\) in
\eqref{ax28mob:identity-eq}. Put \(Y=RP^{1/2}\). Summing
\eqref{ax28mob:identity-eq} over an orthonormal basis of this
subspace, as in \eqref{ax28tri:finite}, gives
\[
 (1-\gamma)r_F
 \le\|Q_FY\|_{\rm HS}^2+C_\gamma\sqrt M K^2\|E_F\|_{\rm HS}.
\]
Since \(P\) is a positive contraction,
\begin{align}
 (1-\gamma)r_F+\|(I-Q_F)RP\|_{\rm HS}^2
 &\le \operatorname{tr}(RPR^*)+
         C_\gamma\sqrt M K^2\|E_F\|_{\rm HS} .
 \label{ax28br:finite}
\end{align}

\proofstep{The two averages}
In the first case suppose that for some \(h\) a sequence of
heights gives
\(\lim\mathbb E_h(N_{\rm orb}/N_*)\le b-d\).
Choose \(a\) with \(\liminf_T\mathcal E(1)\ge1-\xi\)
as in Lemma~\ref{ax28u:tail}. Use the average
\(\mathcal E/\mathcal E(1)\), passing to a subsequence on
which the denominator converges. The average of
\(N_{\rm orb}/N_*\) then has upper limit at most
\((b-d)/(1-\xi)\). In the second case take
\[
 \mathcal A_T=\{F:N_{\rm orb}(T,F)\le(b-d)N(T,F)\}.
\]
Use \(\langle\cdot\rangle_{\mathcal A}\) on a sequence realizing
\(\omega=\limsup_T\mathcal E(\ind_{\mathcal A_T})>0\).
The case \(\omega=0\) requires no estimate. The upper limit
of the average of \(N_{\rm orb}/N_*\) is now at most \(b-d\)
by \(N(T,F)/N_*=1+o(1)\).

In both cases divide \eqref{ax28br:dim} and
\eqref{ax28br:finite} by \(N_*\) and use the indicated
probability average, denoted by \(\langle\cdot\rangle\).
For \(\operatorname{tr}(PCC^*)\) use \eqref{ax28mob:ctrace}
on the entire family, dividing by the mass in the average.
For \(\operatorname{tr}(RPR^*)\) use \eqref{ax28mob:ztrace}
in the first case and \eqref{ax28cv:two} in the second.
Thus the two traces need only be estimated in mean.
For each \(\zeta,\theta>0\) choose \(\beta\) sufficiently small
for all these estimates and Lemma~\ref{ax28br:moments}.

Take the height limit first, followed by
\(\zeta\downarrow0,\ \theta\downarrow0,\ K\to\infty\).
The error in \eqref{ax28br:finite} disappears by
\eqref{ax28tri:small} and Cauchy--Schwarz, since its normalized
average has upper limit \(O_{\gamma,h,a,H,b,n,\omega}(K^2\theta)\)
for fixed \(\gamma,K\). Approximate the interval indicator
by \(H_0\), then let \(\gamma\downarrow0\) and, in the first
case, \(\xi\downarrow0\). By \eqref{ax28tri:dimension} and
\eqref{ax28tri:p}, the resulting bounds are
\begin{equation}\label{ax28br:both}
 \liminf\frac{\langle r_F^0\rangle}{N_*}\ge d,\qquad
 \limsup\frac{\langle\operatorname{tr}(RPR^*)\rangle}{N_*}
 \le
 \begin{cases}
 L_D(b)&\text{in the first case},\\
 L_D(b)-L_{\rm long}+L_{\rm long}/\omega&\text{in the second case}.
 \end{cases}
\end{equation}

\proofstep{Choice of the projections}
At each finite height and each fixed choice of cutoffs put
\(\lambda=\min(1,dN_*/\langle r_F^0\rangle)\), taking
\(\lambda=1\) when the denominator is zero, and take
\(r_F=\lfloor\lambda r_F^0\rfloor\). Then
\[
 \frac{\langle r_F\rangle}{N_*}
 =\min\left(d,\frac{\langle r_F^0\rangle}{N_*}\right)
     +O(N_*^{-1})\ \longrightarrow\ d
\]
in the preceding limits.
On each rectangle, restrict \(Q_FRP\) to the same intervals
as \(A\). This restriction has rank at most \(r_F\).
By Lemma~\ref{ax28br:rank} and disjointness,
\[
 \liminf N_*^{-1}\langle\|\mathcal K-Q_FRP\|_{\rm HS}^2\rangle
 \ge S(d).
\]
In the first case the division of \eqref{ax28br:long} by the
spatial mass has no effect in the limit \(\xi\downarrow0\).
By \eqref{ax28br:boundary} and the triangle inequality the
same lower bound holds with \(RP\) in place of \(\mathcal K\).

Now \eqref{ax28br:finite} and \eqref{ax28br:both} contradict
\eqref{ax28br:mainineq} in the first case. In the second
they give
\[
 (d+S(d)-L_D(b)+L_{\rm long})\omega\le L_{\rm long}.
\]
Remove the spatial weight and approximate the spectral region
from inside as in Sections~\ref{ax28tri:finish}
and~\ref{ax28cv:traces}. This gives \(\kappa_n^{\rm orb}\ge b-d\)
and \eqref{ax28br:ratio}, respectively. The first inequality
is strict since \(d\) may be decreased slightly, omitting
rectangles that contribute zero.

For endpoints contract \(b\) and all intervals by the same
factor tending to one from below, and replace \(d\) so that
\(b-d\) stays fixed. The nonzero contributions to \(S(d)\)
are continuous, by \eqref{ax28br:fourth} and its summable
bound. The same conclusion holds for \(L_D\) and \(L_{\rm long}\)
as \(r\) tends to \(\tau_n\) from below. This gives the
assertions at the endpoints.
\end{proof}

\subsection{Explicit proportions}\label{ax28br:values}
In this subsection, we evaluate Proposition~\ref{ax28br:criterion}.
We give the details of the rational inequalities, including the
smallest difference in degree five. Write \(I=[al,l]\),
\(J_0=[0,cl]\) after translation. The \(j\)-th term of
\eqref{ax28br:second} is
\[
 \frac{j!l^{2j+1}}{(2j+1)!}
 \left(1-a^{2j+1}-(1-c)^{2j+1}+(a-c)_+^{2j+1}\right).
\]
For \eqref{ax28br:fourth} put \(l=1\) and use
\[
 F_i(z)=\frac{(1-z)^{2i}-(a-z)_+^{2i}}{(2i)!},\qquad
 G_i(z)=\frac{z^{2i}-(z-c)_+^{2i}}{(2i)!}\qquad(i\ge1)
\]
on \(0\le z\le1\). Split the integral at \(a,c\) and integrate
\(z^h\) on each interval \([x,y]\) as
\((y^{h+1}-x^{h+1})/(h+1)\). Restoring \(l\), the coefficients
\(K_j/l^{2j+1}\) are as follows.
\[
\begin{array}{c|cccc}
 &j=2&j=3&j=4&j=5\\ \hline
 \mathcal T_l &1/10&3/70&23/2268&751/415800\\
 \mathcal S_{l,l/2}&13/192&179/5760&15661/1935360&60469/38707200\\
 \mathcal S_{l,l/4}&109/6144&6179/737280&2546413/990904320&6969457/11324620800
\end{array}
\]
For \(\mathcal B_l\) take the average of the first two lines
by \eqref{ax28br:length}. We next use \eqref{ax28br:upper}.
To check that \(\mathcal D(m,k;u,d)>D_1\ge0\), put
\(p=1-d/u\) and check the rational inequalities
\begin{equation}\label{ax28br:squared}
 2d<u,\qquad pm>D_1,\qquad (pm-D_1)^2>dp(k-m^2/u).
\end{equation}

The bound in the next lemma is superseded in
Section~\ref{ax28jo:values}. We retain it because its proof
contains the displays \eqref{ax28br:three} and \eqref{ax28br:L},
which are used later.

\begin{lemma}[Three squares]\label{ax28br:first}
For every \(n\ge2\) we have \(\kappa_n^{\rm orb}>0.67905\).
\end{lemma}
\begin{proof}
Put \(b=3/4,\ l=b/2,\ D=1\) and use the three squares
\[
 [0,l]^2,\quad [l,2l]^2,\quad [l,3l/2]\times[l/2,l] .
\]
The last is a translate of \(\mathcal S_{l,l/2}\).
With \(d=0.07095\), the following are lower bounds for \(m\),
upper bounds for \(k\) from \eqref{ax28br:long}, and strict
lower bounds for \(\mathcal D\) by \eqref{ax28br:squared}.
\begin{equation}\label{ax28br:three}
\begin{array}{c|ccc}
 &m&k&\mathcal D\\ \hline
 \mathcal T_l&0.008913900&0.0007877982&0.00147152\\
 \mathcal S_{l,l/2}&0.006708890&0.0005390014&0.00053919
\end{array}
\end{equation}
For \(0<b\le3/4\) use
\begin{equation}\label{ax28br:L}
 L_1(b)<\sum_{j=1}^6\frac{j!b^{2j+1}}{(2j+1)!}
         +2\frac{7!b^{15}}{15!}
\end{equation}
by the ratios in the proof of Theorem~\ref{ax28tri:main}.
Thus \(L_1(3/4)<0.074431584\), whereas
\(d+S(d)>0.07095+2(0.00147152)+0.00053919=0.07443223\).
Proposition~\ref{ax28br:criterion} gives
\(\kappa_n^{\rm orb}>0.67905\).
\end{proof}

\begin{proof}[Completion of the proof of Corollary~\ref{cor:density-one}]
Take \(n=3,4,5\) and put \(b=r=\tau_n,\ l=b/2,\ D=1\).
Use the following five rectangles, writing the endpoints in
units of \(l\),
\[
\begin{gathered}
 [0,1]^2,\qquad [1,3/2]\times[1/2,3/2],\qquad
 [3/2,2]\times[1,2],\\
 [1,5/4]\times[1/4,1/2],\qquad
 [3/2,7/4]\times[3/4,1].
\end{gathered}
\]
They have disjoint interiors. These are one copy of \(\mathcal T_l\),
two translates of \(\mathcal B_l\), and two translates of
\(\mathcal S_{l,l/4}\). In each case \(2l=\tau_n\) in the
limit. Write \(c_3=0.06151,\ c_4=0.02004,\ c_5=0.00057\)
and \(d=b-(1+c_n)/2\). With the three types in the above order,
\eqref{ax28br:second}, \eqref{ax28br:upper} and
\eqref{ax28br:squared} give the following bounds. We round
\(m,\mathcal D\) down and \(k\) up.
\[
\begin{array}{c|ccc}
 n&m&k&\mathcal D\\ \hline
 3&0.003599960&0.0001709520&0.00160301\\
  &0.003152567&0.0001434879&0.00137911\\
  &0.001020149&0.0000304355&0.00015952\\ \hline
 4&0.003145751&0.0001363008&0.00150339\\
  &0.002754611&0.0001143940&0.00130367\\
  &0.000890862&0.0000242588&0.00018444\\ \hline
 5&0.002949231&0.0001223118&0.00145320\\
  &0.002582445&0.0001026496&0.00126407\\
  &0.000834968&0.0000217660&0.00019230
\end{array}
\]
In degrees three and four, respectively, we have
\[
\begin{array}{c|cc}
 n&S(d)&L_1(b)\\ \hline
 3&>0.00468027&<0.029479780\\
 4&>0.00447961&<0.025708504
\end{array}
\]
For degree five, \(b=13/25,\ d=0.019715\), so that
\[
 d+S(d)>0.019715+0.00436594=0.02408094
   >0.024080766>L_1(b).
\]
The upper bounds for \(L_1\) follow from \eqref{ax28br:L}.
In all three cases \(d+S(d)>L_1(b)\) and \(L_{\rm long}=0\).
Apply \eqref{ax28br:ratio} and \(N_0\ge2N_{\rm orb}-N\).
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:members}]
For \(1/2<b\le3/4,\ 0\le c<2b-1\) use the two disjoint squares
\([0,1/4]^2,[b-1/4,b]^2\), with \(D=1,\ r=1/2\).
For \(d=b-(1+c)/2\) formula \eqref{ax28br:ratio} gives
\[
 P_n(c)\ge
 \frac{d+S(d)-I(b,b)}{d+S(d)-I(b,1/2)}
\]
when the numerator is positive, in the notation of
Corollary~\ref{ns:partial}. For each square the bounds
\(m>0.002620515,\ k<0.0001003112\) follow from the preceding
formulas. Use \eqref{ax28br:squared} and the truncation of \(I\)
in Section~\ref{ax28cv:application}. This gives
\[
\begin{array}{c|ccc}
 c&1/32&1/64&0\\
 b&0.578&0.561&0.543\\ \hline
 S(d)/2&>0.00012009&>0.00031655&>0.00055935\\
 \text{lower bound}&>0.94355&>0.95677&>0.96972
\end{array}
\]
Since \(P_n(c)\) is nonincreasing in \(c\) and \(1/n\le1/32\),
respectively \(1/n\le1/64\), the first two columns give the
bounds for \(n\ge32\) and \(n\ge64\).
\end{proof}

\begin{remark}
The column \(c=0\) gives \(\liminf_{n\to\infty}P_n(1/n)\ge0.96972\),
since the bound is continuous in \(c\) and the comparisons at
\(c=0\) are strict. This is superseded by
Theorem~\ref{ax28maj:main}, which gives \(P_n(1/n)=1\) for all
sufficiently large \(n\), but the present bound is explicit.
\end{remark}

\subsection{A common singular subspace on two end intervals}
\label{ax28jo:section}
In this subsection, we refine the first part of
Proposition~\ref{ax28br:criterion} by using the same singular
subspace at the two ends of the interval. Reflection relates
the two errors of approximation. We first reduce the estimate
for reflection orbits to three inequalities for compressions
of an orthogonal projection.

Take \(0<l<3/8,\ 2l\le b<1\) and \(0<d<l/2\).
In this subsection \(D\) denotes any bounded piecewise
continuous function equal to one below \(b_n\) and admissible
in place of \(D_{\rm inv}\) in \eqref{ax28dg:output}. This includes
\(\widehat D\) of \eqref{ax28dg:factors} by
Proposition~\ref{ax28ml:combined}. It occurs only in the first
estimate of \eqref{ax28jo:profile} and its consequences.
For the estimates with arbitrary coefficient matrices we
continue to use the original angular vectors. Put
\[
 f(y)=\sum_{j\ge1}\frac{j!y^{2j}}{(2j)!},\quad
 f_D(y)=\int_0^y D(t) f'(t)\,dt,\quad
 L=L_D(b)=\int_0^b f_D(y)\,dy,\quad m=L_1(l).
\]
Write \(k\) for an upper bound for the fourth moment
on \(\mathcal T_l\) in \eqref{ax28br:long}.
Use \(q=0\) in \eqref{ax28mob:operators}, so \(R=Z=C-I\).
Write \(Y=\mathcal K\) for the integral operator of
Section~\ref{ax28br:kernel}. Let \(\Pi_-,\Pi_+\) multiply
by the indicators of \([0,l]\) and \([b-l,b]\), respectively.
Then \(Y_-=\Pi_-Y\Pi_-\) and \(Y_+=\Pi_+Y\Pi_+\)
are translates of each other, since the kernel is \(k(u-v)\).
For large heights,
\[
 \Pi_-Y=Y_-,\qquad Y\Pi_+=Y_+ .
\]

Suppose for some smooth spectral weight \(h\) there is a
sequence on which \(\mathbb E_h(N_{\rm orb}/N_*)\) tends to
a value at most \(b-d\), with \(0<d<l/2\). Take the probability
average \(\langle\cdot\rangle=\mathcal E(\cdot)/\mathcal E(1)\)
and the successive limits in the first case of the proof of
Proposition~\ref{ax28br:criterion}.

In particular, take the
height limit first, then let \(\zeta,\theta\) decrease to zero,
let \(K\) increase to infinity, approximate the height indicator
from inside, and finally let \(\gamma,\xi\) decrease to zero.
For the finite list of bounded normalized mean traces used
below, take subsequences at these stages and write
\[
 \mathfrak t(V)=\lim N_*^{-1}\langle\operatorname{tr}V\rangle .
\]
All inequalities below hold for any such limits. In particular
\(\mathcal E(1)\) tends to one at the last stage.
\begin{lemma}\label{ax28jo:proj}
For any finite list of nonnegative piecewise continuous
functions \(\phi\) on \([0,b]\) with finitely many
discontinuities, take further subsequences for their
mean traces if necessary. For every such \(\phi\),
\begin{align}
 \mathfrak t(M_\phi YY^*)&\le\int_0^b\phi(y)f_D(y)\,dy,\notag\\
 \mathfrak t(M_\phi Y_+Y_+^*)&=\int_0^l\phi(b-l+z)f(z)\,dz .
 \label{ax28jo:profile}
\end{align}
Let \(\mathcal A v(u)=\overline{v(b-u)}\).
There are projections \(Q\) of ranks \(r_F\), depending also
on \(0<\epsilon<1\), such that with \(E=(I-Q)Y\),
\begin{equation}\label{ax28jo:split}
 \begin{aligned}
 E&=Y(I-\mathcal A Q\mathcal A),\qquad \mathcal A E\mathcal A=E^*,\\
 YY^*&\ge (1-\epsilon)Q+EE^*,\qquad
      \mathfrak t(Q)=d,\qquad \mathfrak t(EE^*)\le L-d .
 \end{aligned}
\end{equation}
In terms involving these projections we take a final limit
\(\epsilon\downarrow0\).
\end{lemma}
\begin{proof}
For the equality in \eqref{ax28jo:profile}, insert
\(\phi\) at the output in the second moment proof of
Lemma~\ref{ax28br:moments}. Use Proposition~\ref{ax28cv:l1}
since \(l<\tau_n\).
On \([a,c]\) the diagonal for a displacement \(t\) now contains
\(\int_{a+t}^c\phi(y)\,dy\), continuous in \(t\) and extended
by zero for \(t>c-a\). For \(j\) prime factors the density of
\(t\) in the limit \(\theta\downarrow0\) is
\(j!t^{2j-1}/(2j-1)!\), by \eqref{ax28tri:limit}.
Summation gives \(f\) by monotone
convergence. Repeated primes are treated as in
Lemma~\ref{ax28br:moments}.

\proofstep{Large singular values of the integral operator}
We claim that
\begin{equation}\label{ax28jo:traceclose}
 \mathfrak t\big(|RPR^*-YY^*|\big)=0 .
\end{equation}
By \eqref{ax28br:boundary} and Cauchy--Schwarz this holds for
\(RP^2R^*-YY^*\). For the difference \(R(P-P^2)R^*\), use
the positive Gram matrix with entries
\[
 \frac{d_m d_{m'}}{N_*\sqrt{mm'}}
 \operatorname{tr}\big(J_{x_m}(P-P^2)J_{x_{m'}}^*\big).
\]
The kernel of \(P-P^2\) is supported in
\(|u-v|\le8T^\beta/M\), so \eqref{ax28tri:hyp} holds for
fixed \(\theta\) and sufficiently small \(\beta\). Indeed,
in the trace the two second variables differ by \(x_m-x_{m'}\),
as in \eqref{ax28mob:two}. Since each \(J_x\) is a contraction,
the diagonal entries are at most
\(d_m^2\operatorname{tr}(P-P^2)/(mN_*)\).
The terms with repeated factors tend to zero in mean
square by \eqref{ax28tri:rough}, as in
Lemma~\ref{ax28mob:trace}.

On the squarefree terms use
\eqref{ax28tri:sharp} with an admissible interval ending at
one. Its fixed factor is harmless since the term tends
to zero. The upper limit of
\(\sum_m d_m^2/m\) on these terms is at most
\(\sum_{j\ge1} j!b^{2j}/(2j)!\), independently of \(\theta\),
by summing over ordered tuples and dropping the lower
restrictions in the limiting integrals. Thus
\eqref{ax28tri:p} gives \eqref{ax28jo:traceclose}.

It follows that the normalized mean traces of \(M_\phi YY^*\)
and \(M_\phi RPR^*\) have the same limit, since the absolute
difference is bounded by \(\|\phi\|_\infty\) times the trace
norm in \eqref{ax28jo:traceclose}. Apply \eqref{ax28dg:output}
to the latter with the indicated coefficient \(D\).
Here \(Z=R\), \(N_*=2M\), \(\int H\to2\)
and \(f'(x)=L(x)\) in the notation of
Section~\ref{ax28dg:inversesec}. This proves the first
estimate of \eqref{ax28jo:profile}.

Fix \(0<\epsilon<1\) and take \(\gamma<\epsilon/2\). On
the nonpositive subspace of dimension \(r_F^0\) used in
\eqref{ax28br:dim}, the compression of \(RPR^*\) is at
least \((1-\gamma)I\) plus the compression of \(CE_FC^*\),
by \eqref{ax28mob:identity-eq} for \(q=0\).
Write \(p_F\) for the number of eigenvalues of \(YY^*\)
at least \(1-\epsilon\). Intersect the subspace with the
orthogonal complement of these eigenvectors. Summing there gives
\[
 (\epsilon-\gamma)(r_F^0-p_F)_+
 \le \|RPR^*-YY^*\|_1+
             C_\gamma\sqrt M K^2\|E_F\|_{\rm HS},
\]
by the compressed error estimate in
Section~\ref{ax28tri:finish}. The right side divided by
\(N_*\) tends to zero in mean. Hence the lower limit of
\(\langle p_F\rangle/N_*\) is at least \(d\), by
\eqref{ax28br:both}. Choose \(r_F\le p_F\) with normalized
mean tending to \(d\), by the same scaling and rounding as
after \eqref{ax28br:both}. We let \(\epsilon\downarrow0\)
last in the notation \(\mathfrak t\).

Let \(\mathcal A v(u)=\overline{v(b-u)}\). Since the kernel
depends on \(u-v\), we have \(\mathcal A Y\mathcal A=Y^*\).
On an eigenspace of \(YY^*\) with eigenvalue \(\lambda>0\),
the map \(\lambda^{-1/2}Y\mathcal A\) is an antiunitary
involution. Indeed \((Y\mathcal A)^2=YY^*\) and
\(\mathcal A YY^*\mathcal A=Y^*Y\). Take an orthonormal
basis fixed by this involution, by applying real
Gram--Schmidt to its fixed vectors, whose complex span is
the whole eigenspace.

Let \(Q\) project onto \(r_F\) such
basis vectors taken from the indicated high eigenspaces.
This gives the first two identities of \eqref{ax28jo:split}
from the corresponding right singular vectors. Since \(Q\)
commutes with \(YY^*\), the orthogonal decomposition of
\(YY^*\) gives the stated operator inequality. Take the
trace and use \eqref{ax28jo:profile} with \(\phi=1\).
\end{proof}

We split the output space at \(l\), so the second summand
is \(L^2([l,b])\), containing \(L^2([b-l,b])\). Write
\begin{align}
 Q&=\begin{pmatrix}S&B\\ B^*&U\end{pmatrix},\quad
 W=I-U,\quad X=Y_+Y_+^*,\notag\\
 w&=\mathfrak t(UX),\qquad t=\mathfrak t(BXB^*),\qquad
 q_j=\mathfrak t(S^j)\quad(j=1,2).
 \label{ax28jo:qu}
\end{align}
Extend \(X\) by zero on \([l,b-l]\). In particular
\(\mathfrak t(X)=m,\ \mathfrak t(X^2)\le k\), by
\eqref{ax28jo:profile} and \eqref{ax28br:long}.
Let \(D_1\) be any nonnegative lower bound in
\eqref{ax28br:tail} for the central square
\[
 [b/2,b/2+l/2]\times[b/2-l/2,b/2].
\]
This square is a translate of \(\mathcal S_{l,l/2}\).

\begin{lemma}\label{ax28jo:intersection}
With this notation,
\begin{align}
 0\le q_1&\le w\le m,\qquad
 L-d\ge 2(m-w)-t+D_1,\label{ax28jo:final}\\
 \mathfrak t(U^2)&\le 2(L-2m+w+t-D_1)-d+q_2 .
 \label{ax28jo:u}
\end{align}
If \(w\le H\) and \(0<H<d/2\), then for every \(s\ge0\)
\begin{equation}\label{ax28jo:t}
 \begin{aligned}
 k&\ge\max(t,q_2)+\frac{2t^2}{H(1-H/d)}+E(s,H),\\
 E(s,H)&=2s(m-H)-ls^2+\int_0^l(s-f(z))_+^2\,dz .
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{ax28jo:split},
\[
 \|\Pi_-E\|_{\rm HS}=\|E\Pi_+\|_{\rm HS}
    =\|(I-Q)Y_+\|_{\rm HS}.
\]
The normalized mean of either squared norm is \(m-w\).
Taking the trace in the first interval gives \(q_1\le w\).
The intersection of the two parts of the error is
\(\Pi_-E\Pi_+=-BY_+\), contributing \(t\).
The central square is disjoint from both parts up to their
boundaries, and \(QY\) has rank \(r_F\).
This proves \eqref{ax28jo:final} by
Lemma~\ref{ax28br:rank}. The part of the error on \([l,b]\)
has normalized mean square at least \(m-w-t+D_1\).
Taking the trace in this interval gives
\(\mathfrak t(U)\le L-2m+w+t-D_1\).
Now \(Q^2=Q\) implies
\[
 \mathfrak t(U-U^2)=\mathfrak t(B^*B)=q_1-q_2,\qquad
 \mathfrak t(U^2)=2\mathfrak t(U)-d+q_2 .
\]
This gives \eqref{ax28jo:u}.

To prove \eqref{ax28jo:t}, let \(Q=VV^*\), where the columns
of \(V\) are the orthonormal singular vectors chosen in
Lemma~\ref{ax28jo:proj}. Write \(V_1=\Pi_-V,\ V_2=(I-\Pi_-)V\)
and put
\[
 D'=V_1^*V_1,\qquad J=V_2^*X V_2,\qquad M'=\mathfrak t(J^2).
\]
Since \(Y^*V=\mathcal A V\sqrt\Lambda\) column by column,
where \(\Lambda\) is diagonal with the associated eigenvalues
of \(YY^*\), we have \(J=\sqrt\Lambda\,\overline{D'}\,\sqrt\Lambda\).
Indeed \(J=V^*Y\Pi_+Y^*V\) and reflection sends the last
interval to the first. Consequently
\[
 M'=\mathfrak t(UXUX)\ge q_2,\qquad
 t=\mathfrak t(D'J)\le\sqrt{q_2M'}\le M' .
\]
For the lower bound use
\(\operatorname{tr}J^2\ge(1-\epsilon)^2\operatorname{tr}((D')^2)\)
and let \(\epsilon\downarrow0\).

Expand \(\mathfrak t(X^2)\) with \(I=U+W\) in both positions.
By Cauchy--Schwarz,
\begin{align*}
 t^2&=\mathfrak t(UWX)^2
       \le\mathfrak t(UW)\mathfrak t(UXWX),\\
 \mathfrak t(UW)&=q_1-q_2\le q_1(1-q_1/d)\le H(1-H/d).
\end{align*}
Here \(\operatorname{rank} S\le r_F\) and
\(\mathfrak t(Q)=d\).

For the last term let \(G=Y_+^*WY_+\). Then
\(\mathfrak t(WXWX)=\mathfrak t(G^2)\) and
\(\mathfrak t(G)=m-w\). Partition the interval of integration in
the reflected coordinate \(z=b-y\) into intervals \(I\).
Writing \(\Pi_I\) for the corresponding projections, we have
\[
 0\le u_I:=\mathfrak t(\Pi_I G\Pi_I)
 \le\mathfrak t(\Pi_I Y_+^*Y_+\Pi_I)=\int_I f(z)\,dz .
\]
Indeed \(W\) is a positive contraction, and reflection interchanges
\(Y_+\) and its adjoint after complex conjugation. Apply
\eqref{ax28jo:profile} on the output. Limits may be taken
on further subsequences for each fixed partition.

On each \(I\) use the input projection of rank at most
\((|I|+\delta)N_*+O(1)\) from the proof of
Lemma~\ref{ax28br:rank}. The Fourier approximation there
uses only the length of the interval of integration. Translate
the interval and restrict the output to \([b-l,b]\).
The Hilbert--Schmidt error for \(Y_+\Pi_I\) decreases rapidly
at fixed \(\delta>0\), so compression leaves \(u_I\) unchanged.
Discard the off-diagonal squares, apply Cauchy--Schwarz
to the compressed traces and then to the average, and let
\(\delta\downarrow0\). It follows that
\begin{align*}
 \mathfrak t(G^2)&\ge\sum_I\frac{u_I^2}{|I|}\\
 &\ge 2s(m-w)-ls^2+
       \sum_I|I|\left(s-\frac1{|I|}\int_I f(z)\,dz\right)_+^2 .
\end{align*}
For the second inequality complete the squares in \(u_I\).
Refining the partition gives \(\mathfrak t(G^2)\ge E(s,H)\).
Summing the three bounds gives \eqref{ax28jo:t}.
\end{proof}

\subsection{Fourth moments on subintervals}\label{ax28ow:section}
In this subsection, we vary the output interval in
Lemma~\ref{ax28br:moments}. We will use the two resulting
bounds in Section~\ref{ax28jo:weight} to estimate the
compressions of \(X\) and \(U\) in \eqref{ax28jo:qu}.

Use the coordinate \(z=y-b+l\) on the last interval.
For \(0<c\le l\) let \(P_c\) and \(Q_c\) be multiplication
by the indicators of \([0,c]\) and \([c,l]\) in this
coordinate, extended by zero to \([l,b-l]\).
For \(c,c'\le l\) define \(K(c,c')\) by summing
\eqref{ax28br:fourth} over \(j\ge2\), with
\([0,c],[0,c']\) in \(F_{a_1},F_{a_4}\), respectively,
and \([0,l]\) for both intervals of integration. Put
\[
 J(c)=K(l,l)-2K(c,l)+K(c,c).
\]

\begin{lemma}\label{ax28ow:moment}
If \(2l<b_n\), in particular if \(l<3/8\), then
\begin{equation}\label{ax28ow:two}
 \mathfrak t(P_c X P_{c'}X)\le K(c,c'),\qquad
 \mathfrak t(Q_c X Q_c X)\le J(c) .
\end{equation}
For \(0<c<l\) we also have
\begin{align}
 \mathfrak t(Q_c U)&\le L-L_D(b-l+c)-D_{\rm tail}(c),\label{ax28ow:R}\\
 D_{\rm tail}(c)&=\mathcal D\big(m-L_1(c),J(c);l-c,d\big).\notag
\end{align}
\end{lemma}
\begin{proof}
\proofstep{Two initial intervals}
In Lemma~\ref{ax28br:geometry} restrict the two outputs
to \([0,c]\) and \([0,c']\) after translation. Their
distances above the smaller input are \(\max(s,r)\)
and \(\max(z-s,z-r)\), where \(z\) now denotes the
sum of the displacements. The length of the possible
translations is
\[
 \min(H_z(s),H_z(r)),\qquad
 H_z(s)=(\min(c-s,c'-z+s))_+ .
\]
This kernel is positive semidefinite by integration of
\(\ind_{\{H_z(s)>v\}}\ind_{\{H_z(r)>v\}}\) in \(v\ge0\).
The sum of the two displacements is at most \(c+c'\le2l\).
Thus the proof of \eqref{ax28br:long} for the full square
applies. The outputs in the diagonal calculation are
\(v_0+t_1,v_0+t_4\), giving \(K(c,c')\).

\proofstep{A final interval}
The second assertion in \eqref{ax28ow:two} requires
positivity for the combination of kernels before taking
the diagonal bound. By inclusion and exclusion we need
the kernel for \((l,l)\), less those for \((c,l),(l,c)\),
plus the one for \((c,c)\).
For each product index \(m\), the entire coefficient of
\(\lambda_F(H_m)\) in \eqref{ax28br:quad} is symmetric
under \(s\mapsto z-s\), by interchanging \(m_1,m_2\).
Every linear combination of these coefficients retains this
symmetry, also after restriction to repeated prime factors.
It suffices to prove positivity on this space.

Fix \(0\le z\le2l\) and put \(C=l-z/2,\ D_0=l-c\).
For a symmetric test function \(\psi\) supported in \([0,z]\)
write
\[
 A(t)=\int_{|s-z/2|\le t}\psi(s)\,ds\quad(t\ge0),
 \qquad A(-t)=-A(t).
\]
The forms for \((l,l)\) and \((c,c)\) are the integrals
of \(|A(t)|^2\) from zero to \(C\) and
\((C-D_0)_+\), respectively. For \((c,l)\) we obtain
\[
 \frac14\int_{D_0/2}^{C}|A(t)+A(t-D_0)|^2\,dt,
\]
with the integral zero if \(C<D_0/2\). Indeed \(H_z(s)>v\)
restricts \(s\) to \((z/2-t,z/2+t-D_0)\) with \(t=C-v\).
The other mixed term is equal to this one.
For \(C\ge D_0/2\) the combination becomes
\[
 \frac12\int_{D_0/2}^{C}|A(t)-A(t-D_0)|^2\,dt
       +\int_0^{(D_0-C)_+}|A(t)|^2\,dt
\]
by the parallelogram identity. For \(C<D_0/2\) only
the full square remains. This proves the required positivity.
Apply \eqref{ax28tri:sharp} to this combination as in
\eqref{ax28br:long}, taking \(2l<b'<b_n\) and angular
factor one. The translation lengths for the two final
intervals are nonnegative pointwise. Hence we may drop
the lower cutoffs on the primes on the diagonal.
Writing \(F_i^{[0,c]}\) for the output factor of
\eqref{ax28br:fourth}, the new integrand is
\[
 (F_{a_1}^{[0,l]}-F_{a_1}^{[0,c]})G_{a_2}G_{a_3}
 (F_{a_4}^{[0,l]}-F_{a_4}^{[0,c]}) .
\]
This includes an index zero with the indicator convention,
giving \(J(c)\) and the second assertion of \eqref{ax28ow:two}.

Finally \(Q_cY_+\) is the restriction to
\([c,l]\times[0,l]\) after translation. Its normalized
second moment is \(m-L_1(c)\) by \eqref{ax28jo:profile}.
The proof of Lemma~\ref{ax28br:rank}, taking the adjoint
to put the shorter side at the input, now bounds the
squared error for \(Q_cY_+\) from below by \(D_{\rm tail}(c)\).

The finite rank approximation in that proof and
Cauchy--Schwarz give \((m-L_1(c))^2\le(l-c)J(c)\), as
required in \eqref{ax28br:D}. Apply the estimate with
approximant \(Q_cQY\Pi_+\), of rank at most \(r_F\).
Since \(\|Q_cE\|_{\rm HS}^2\ge\|Q_cE\Pi_+\|_{\rm HS}^2\),
taking the trace over the final interval in
\eqref{ax28jo:split} and using \eqref{ax28jo:profile}
proves \eqref{ax28ow:R}.
\end{proof}

\subsection{A weighted trace and the variance of a compression}\label{ax28jo:weight}
In this subsection, we use \eqref{ax28ow:two} and
\eqref{ax28ow:R} to estimate the weighted traces of the
compressions in Lemma~\ref{ax28jo:intersection}.
We apply both estimates in Section~\ref{ax28jo:values}.

Take \(0=c_0<c_1<\cdots<c_p=l\) and
\(0<\eta_1\le\cdots\le\eta_p<1\).
Write \(\eta(z)=\eta_i\) on \(c_{i-1}<z<c_i\).
Let \(A\) be multiplication by \(\eta(y-b+l)\) on
\([b-l,b]\) and by \(\eta_1\) on \([l,b-l]\).
Adjoin the latter interval to the first part of the
partition in the operator decomposition. Put
\begin{align*}
 h_{ij}&=(\eta_i+\eta_j)^{-1}\quad(1\le i,j\le p),
 \qquad h_{p+1,j}=h_{i,p+1}=0,\\
 \mathcal H&=\sum_{i,j=1}^p(h_{ij}-h_{i+1,j}-h_{i,j+1}
                     +h_{i+1,j+1})K(c_i,c_j),
\end{align*}
with \(h_{p+1,p+1}=0\). Write
\[
 F_1(z)=f_D(b-l+z),\qquad Z_U=UW,\qquad
 \mathcal C_U=\mathfrak t([A,U]^*[A,U]),\quad [A,U]=AU-UA.
\]
We may take further subsequences in this expression since
\(\|[A,U]\|_{\rm HS}^2\le4\|A\|_{\rm op}^2\operatorname{tr}U\).
The commutator in the following estimate also occurs in
Lemma~\ref{ax28ow:variance}, with the opposite sign.

\begin{lemma}\label{ax28jo:weighted}
Let \(0\le a\le\eta\) be piecewise continuous on
\([0,l]\) with finitely many jumps. We have
\begin{align}
 w&\le \tfrac12\mathfrak t(AU^2)+\mathcal H+
       \tfrac18\mathcal C_U+\mathcal I,\label{ax28jo:w}\\
 \mathcal I&=\int_0^l\left[
 a\left(F_1-\frac{f}{\eta}\right)+
 a^2\left(\frac1{2\eta}-(1-\eta_p/2)(1-F_1)_+^2\right)\right]dz .
 \notag
\end{align}
\end{lemma}
\begin{proof}
First take \(a=a_i\) on each interval \(I_i\) of a refinement
of this partition. For each fixed refinement and \(\delta>0\)
pass to further subsequences in the mean traces, preserving
the limits already taken. On \(b-l+I_i\) take a projection \(E_i\)
of rank \(\lceil(|I_i|+\delta)N_*\rceil\) which approximates
the output of \(Y_+\) on this interval.

Use the proof of
Lemma~\ref{ax28br:rank} for the adjoint, increasing the rank
if necessary. For fixed \(\delta>0\) the Hilbert--Schmidt
error decreases faster than every inverse power of \(T\).
Write \(\Phi=\sum_i a_i E_i\). Then
\(0\le\Phi\le A\) and \(\Phi A=A\Phi\). We have
\begin{align*}
 \mathfrak t(E_i X)&=\int_{I_i}f(z)\,dz,\qquad
 \mathfrak t(E_i U)\le\int_{I_i}F_1(z)\,dz,\\
 \mathfrak t(\Phi U)&\le
       \int_0^l a(z)F_1(z)\,dz-\mathfrak t(\Phi WXW).
\end{align*}
Indeed the restriction of \(E\Pi_+\) to the output
interval \([l,b]\) is \(WY_+\). Apply \eqref{ax28jo:split}
and \eqref{ax28jo:profile}, since the range of \(E_i\)
is supported on \(b-l+I_i\).

\proofstep{The weighted square}
Put \(T_A(U)=(AU+UA)/2,\ \Omega=X-\Phi-T_A(U)\).
In the original partition, expansion gives
\begin{align*}
 w&=\tfrac12\mathfrak t(AU^2)+\mathfrak t(\Phi U)
  +\sum_{i,j}h_{ij}\mathfrak t((X-\Phi)_{ij}^*(X-\Phi)_{ij})\\
 &\qquad-\sum_{i,j}h_{ij}\mathfrak t(\Omega_{ij}^*\Omega_{ij}).
\end{align*}
Indeed \((T_A(U))_{ij}=(\eta_i+\eta_j)U_{ij}/2\) and
\(U\) is self-adjoint. The terms involving \(X\) alone
are at most \(\mathcal H\) by summation by parts in both
indices and \eqref{ax28ow:two}. The coefficients of the
initial rectangles are nonnegative, since
\[
 h_{ij}=\int_0^\infty e^{-t\eta_i} e^{-t\eta_j}\,dt
\]
and both sequences in the integrand are nonincreasing.
We use here that \(X\) vanishes on the intervening
interval \([l,b-l]\). Since \(\Phi\) is block diagonal,
the other terms in the first sum give the integral of
\(a^2/(2\eta)-af/\eta\) as \(\delta\downarrow0\).

\proofstep{The error on the final interval}
The estimate for \(\mathfrak t(\Phi U)\) leaves the term
\[
 \mathcal S=\mathfrak t(\Phi WXW)+
   \sum_{i,j}h_{ij}\mathfrak t(\Omega_{ij}^*\Omega_{ij})
\]
to be subtracted. Use \(h_{ij}\ge1/(2\eta_p)\), replace
\(X\) by \(\Omega+\Phi+T_A(U)\) and complete the square
in \(\Omega+\eta_p W\Phi W\). We obtain
\[
 \mathcal S\ge(1-\eta_p/2)\mathfrak t(\Phi W\Phi W)
        +\mathfrak t(\Phi W T_A(U)W).
\]
Here \(W^2\le W\) gives
\(\mathfrak t((W\Phi W)^2)\le\mathfrak t(\Phi W\Phi W)\)
by applying the order inequality twice under the trace.

\proofstep{The commutator}
For each form set \(P=\operatorname{tr}(\Phi A WZ_U)\).
We have \(P\ge0\) since \(\Phi A\) and \(WZ_U\) are positive.
By cyclicity and \([W,A]=[A,U]\),
\begin{align*}
 \operatorname{tr}(\Phi W T_A(U)W)
 &=\Rea\operatorname{tr}(\Phi W A Z_U)\\
 &=P+\tfrac12\operatorname{tr}([Z_U,\Phi][A,U]).
\end{align*}
Now \(\Phi^2\le\Phi A\) and \(Z_U^2\le WZ_U\), so
\[
 \|[Z_U,\Phi]\|_{\rm HS}^2
 =2\operatorname{tr}(\Phi^2Z_U^2)
       -2\operatorname{tr}(\Phi Z_U\Phi Z_U)\le 2P .
\]
The subtracted trace is nonnegative by cyclicity.
Cauchy--Schwarz and completion of the square give
\[
 \operatorname{tr}(\Phi W T_A(U)W)
 \ge P-\sqrt{P/2}\,\|[A,U]\|_{\rm HS}
 \ge-\tfrac18\|[A,U]\|_{\rm HS}^2 .
\]
Thus \(\mathfrak t(\Phi W T_A(U)W)\ge-\mathcal C_U/8\).

Finally the mixed terms in \(\mathfrak t(\Phi W\Phi W)\)
are nonnegative. By Cauchy--Schwarz on each compression,
\[
 \mathfrak t(\Phi W\Phi W)\ge
 \sum_i a_i^2\frac{\big(|I_i|+\delta-
              \int_{I_i}F_1(z)\,dz\big)_+^2}{|I_i|+\delta}.
\]
Let \(\delta\downarrow0\), refine the partition and
approximate \(a\) by its averages on the refined intervals.
These averages are bounded above by \(\eta\). This proves \eqref{ax28jo:w}.
\end{proof}

Write \(R_i=L-L_D(b-l+c_i)-D_{\rm tail}(c_i)\) for \(1\le i<p\),
as in \eqref{ax28ow:R}. We now estimate the first term
in \eqref{ax28jo:w}. This step uses both the variation
of \(A\) and the second moment of the compression to
the first interval.

\begin{lemma}\label{ax28ow:variance}
Suppose \(0<\beta<1/2\) and put
\[
 s_i=(1-\beta)(\eta_i-\beta)+\tfrac12(\eta_i-\beta)^2,
 \qquad r=\sum_{i=1}^{p-1}(s_{i+1}-s_i)R_i .
\]
Then
\begin{equation}\label{ax28ow:var}
 \mathfrak t(AU^2)\le C_0 d-C_1 q_1+C_2 q_2+r-\tfrac14\mathcal C_U ,
 \quad
 \begin{aligned}
 C_0&=\beta+s_1+\tfrac12\beta^2,\\
 C_1&=3\beta+s_1,\qquad C_2=\beta+\tfrac12 .
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Use \(V_1,V_2,D'\) from the proof of
Lemma~\ref{ax28jo:intersection}. We have
\(V_2^*V_2=I-D'\), \(U=V_2V_2^*\) and
\(\mathfrak t((D')^j)=q_j\) for \(j=1,2\).
Put \(D_\beta=A-\beta I,\ B_0=V_2^*D_\beta V_2\). Then
\begin{align*}
 \mathfrak t(AU^2)
 &=\beta(d-2q_1+q_2)+(1-\beta)\mathfrak t((A-\beta I)U)
   +\mathfrak t\big(B_0(\beta I-D')\big),\\
 2\mathfrak t\big(B_0(\beta I-D')\big)
 &\le\mathfrak t(B_0^2)+\beta^2d-2\beta q_1+q_2,\\
 \mathfrak t(B_0^2)&=\mathfrak t(D_\beta U D_\beta U)\\
 &=\mathfrak t(D_\beta^2 U)-\mathfrak t(D_\beta^2 Z_U)
                         -\tfrac12\mathcal C_U .
\end{align*}
Here the identity in \(\beta I-D'\) has normalized mean
trace \(d\). The last equality follows by expanding
\([D_\beta,U]^*[D_\beta,U]\) and using \(U^2=U-Z_U\).
We may omit \(-\mathfrak t(D_\beta^2 Z_U)\) in the upper
bound since \(Z_U\) is positive.
For \(s(x)=(1-\beta)(x-\beta)+(x-\beta)^2/2\),
we have \(s'(x)>0\) for \(x\ge0\). Hence
\[
 \mathfrak t(s(A)U)=s_1(d-q_1)
  +\sum_{i=1}^{p-1}(s_{i+1}-s_i)\mathfrak t(Q_{c_i}U)
   \le s_1(d-q_1)+r
\]
by Lemma~\ref{ax28ow:moment}. Combining the inequalities
gives \eqref{ax28ow:var}.
\end{proof}

\subsection{The orbit bounds from the common subspace}\label{ax28jo:values}
In this subsection, we give a uniform estimate at support
\(3/4\) and complete the proof of the orbit estimates in
Proposition~\ref{ax28x:tableprop}. We use the same partition
and the same weights in all degrees.

\begin{lemma}\label{ax28vo:base}
For each \(n\ge2\) we have \(\kappa_n^{\rm orb}>0.681309\).
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{ax28vo:base} and the remaining orbit bounds]
We give the computation at \(l=3/8\), taking the support
limits from inside at the end. For the uniform estimate use
\[
 b=3/4,\qquad d=0.068691,\qquad D=1\text{ on }(0,b).
\]
For \(6\le n\le32\) put \(b=k_b/10^5,\ d=b-p_{\rm orb}/10^6\)
from Table~\ref{ax28x:tab} and take \(D=\widehat D\)
from \eqref{ax28dg:factors}. In all cases let
\begin{gather*}
 p=8,\qquad c_i=il/8\quad(0\le i\le8),\qquad\beta=9/100,\\
 1000(\eta_1,\ldots,\eta_8)=(10,17,45,72,94,110,114,123).
\end{gather*}
Thus \(C_0=0.02445,\ C_1=0.2004,\ C_2=0.59\)
in Lemma~\ref{ax28ow:variance}.

\proofstep{Second and fourth moments}
Use
\begin{equation}\label{ax28jo:L}
 L_D^-(x)=\sum_{j=1}^{18}\frac{j!}{(2j-1)!}
           \int_0^x(x-t)D(t)t^{2j-1}\,dt,\qquad
 L^+=L_D^-(b)+e_n ,
\end{equation}
with \(e_n\) from Section~\ref{sec:computation}, replacing
it by \(2\cdot19!/39!\) in the uniform calculation.
Integrate the powers separately between the discontinuities
of \(D\). Then \(L_D^-(x)\le L_D(x)\le L_D^-(x)+e_n\)
for \(0\le x\le b\). Write \(x_i=b-l+c_i\) for \(1\le i\le8\).

For \(K(c,c')\) and \(J(c)\), use the terms with
\(2\le j\le6\) and add to each sum
\[
 e_K=\frac{20}{19}\frac{7!\cdot10\cdot4^6}{15!}l^{15}
\]
by the proof of \eqref{ax28br:upper}. For \(J(c)\)
apply the error estimate once, since the combination
for each \(j\) restricts the two outputs to \([c,l]\).
For example, when \(c\le c'\), the integral in
\eqref{ax28br:fourth} for \(K(c,c')\) is
\[
 \int_0^c\frac{(c-z)^{2a_1}z^{2a_2+2a_3}(c'-z)^{2a_4}}
                   {\prod_{i=1}^4(2a_i)!}\,dz .
\]
Expand \(c'-z=(c'-c)+(c-z)\) and integrate by the
beta integral. Write \(\mathcal H^+\) for the resulting
upper bound for \(\mathcal H\).

We may use, by \eqref{ax28br:three} and the series for \(m\),
\[
 m_0=0.008913900<m<H_0=0.008914,\qquad k=0.0007877982 .
\]
For nonnegative rational \(x\) use the strict upper bound
\[
 R(x)=10^{-13}\big(1+\lfloor\sqrt{10^{26}x}\rfloor\big)
\]
for \(\sqrt x\). For \(D_1\) use \(\mathcal D(m_1,k_1;l/2,d)\)
with \(m_1=0.006708890,\ k_1=0.0005390014\), replacing the
square root by \(R\). For \(D_{\rm tail}(c_i)\) make the same replacement,
using the upper bound for \(J(c_i)\) and the lower bound
\(L_1^-(l)-L_1^-(c_i)\) for \(m-L_1(c_i)\).

Indeed the
difference of the omitted terms is nonnegative, and
\eqref{ax28br:D} increases with its first argument and
decreases with its second. As in \eqref{ax28br:D}, use zero
if \(2d\) is at least the shorter side of the rectangle.
This gives upper bounds \(R_i^+\) for \(R_i\) upon using
\(L^+-L_D^-(x_i)\) for \(L-L_D(x_i)\). Denote the corresponding
upper bound for \(r\) by \(r^+\).

\proofstep{The function in Lemma~\ref{ax28jo:weighted}}
For \(0\le z\le0.9\) we have
\[
 F(z)=\sum_{j=1}^4\frac{j!z^{2j}}{(2j)!}
 \le f(z)\le F(z)+\frac{z^{10}}{29000}=F^+(z).
\]
Indeed the first omitted term is \(z^{10}/30240\),
and the subsequent ratios are at most \(0.9^2/22\).
All our \(b\) are less than \(0.9\). Put
\[
 u=\min(l,l+b_n-b),\qquad G(z)=F^+(b-l+z),\qquad
 p_i(z)=F(z)-\eta_iG(z).
\]
On \(0\le z\le u\), \(F_1(z)=f(b-l+z)\le G(z)<1\).
Let \(v_i\) be the first multiple of \(1/1000\) in
\([\lfloor1310\eta_i\rfloor/1000,l]\) with \(p_i(v_i)\ge0\),
taking \(v_i=l\) if none exists. Use
\[
 I_i=[\max(v_i,c_{i-1}),\min(u,c_i)],\qquad
 a(z)=\sum_{i=1}^8(1+\eta_i)p_i(z)\ind_{I_i}(z)
\]
up to values at endpoints, omitting intervals of zero or
negative length. For every remaining interval \([x,y]\)
the rational comparisons give
\[
 x>1.31\eta_i,\qquad p_i(x)\ge0,\qquad (1+\eta_i)p_i(y)<0.06 .
\]
Since \(F'(z)\ge z\) and \((F^+)'(0.9)<1.31\), we have
\(0\le a\le0.06\). On the first three intervals,
\[
 a(z)\le (1+\eta_i)F(c_i)\le (1+\eta_i)c_i^2\le\eta_i .
\]
Indeed the successive ratios in \(F(z)\) are at most
\(1/6\) for \(0<z\le1\), and \(c_i=3i/64\).
On the remaining intervals use \(0.06<\eta_4\).
Thus \(0\le a\le\eta\). Substitution in \eqref{ax28jo:w}
gives \(\mathcal I\le-\mathcal P\), with
\begin{equation}\label{ax28jo:loss}
 \mathcal P=\sum_{i=1}^8\int_{I_i}\frac{p_i(z)^2}{2\eta_i}
  \left(1-\eta_i^2+\eta_i(2-\eta_8)(1+\eta_i)^2(1-G(z))^2\right)dz .
\end{equation}
Integrate each power \(z^j\) on \([x,y]\) as
\((y^{j+1}-x^{j+1})/(j+1)\).

\proofstep{Successive upper bounds for \(w\)}
Put
\begin{align*}
 A_0&=L^+-2m_0-D_1,\\
 C&=2(\mathcal H^+-\mathcal P)
       +C_0d+C_1(A_0-d)+r^+ .
\end{align*}
The proof of Lemma~\ref{ax28jo:intersection} gives
\(q_1=d-\mathfrak t(U)\ge d-A_0-w-t\). Hence
the commutator terms in twice \eqref{ax28jo:w} and
\eqref{ax28ow:var} cancel, giving
\[
 (2-C_1)w\le C+C_1t+C_2q_2 .
\]
For \(0\le z\le l\), the ratios of the series for \(f(z)\)
are at most \(l^2/6\), so \(f(z)\le\omega z^2\) with
\(\omega=0.514\). Given \(w\le H_i<d/2\), put
\begin{align*}
 s_i'&=\frac{6(m_0-H_i)_+}{5l},\qquad
 h_i=\min\{l,10^{-6}\lfloor10^6\sqrt{s_i'/\omega}\rfloor\},\\
 e_i&=2s_i'(m_0-H_i)-l(s_i')^2+
         (s_i')^2h_i-\tfrac23s_i'\omega h_i^3+\tfrac15\omega^2h_i^5 .
\end{align*}
The last three terms equal \(\int_0^{h_i}(s_i'-\omega z^2)^2\,dz\).
Thus \(E(s_i',H_i)\ge e_i\). Set \(g_i=H_i(1-H_i/d)\) and
\begin{align*}
 y_i&=(d-A_0-2H_i)_+,&
 z_i&=\big(R(g_i^2+8g_i(k-e_i))-g_i\big)/4 .
\end{align*}
By \eqref{ax28jo:final} and \eqref{ax28jo:t},
\[
 y_i\le t<z_i,\qquad q_2\le k-e_i-2t^2/g_i .
\]
If \(y_i\le z_i\), maximize the quadratic in \(t\)
over \([y_i,z_i]\), taking
\begin{align*}
 v&=\max\{y_i,\min(C_1g_i/(4C_2),z_i)\},\\
 Y_i&=\frac{C+C_1v+C_2(k-e_i-2v^2/g_i)}{2-C_1},\\
 H_{i+1}&=\min\{H_i,10^{-12}(1+\lfloor10^{12}Y_i\rfloor)\}.
\end{align*}
Thus \(w\le H_{i+1}\). In all \(28\) calculations
the rational comparisons give, for some \(i\le12\),
\begin{equation}\label{ax28jo:check}
 0<H_j<d/2\quad(0\le j\le i),\qquad y_i-z_i>2\cdot10^{-9} .
\end{equation}
For example, in the uniform calculation,
\begin{gather*}
 H_1=0.006076731374,\qquad H_2=0.006056211709,\qquad
 H_3=0.006054698964,\\
 0.0006216546<y_3<0.0006216547,\qquad
 0.0006211476<z_3<0.0006211477 .
\end{gather*}
This contradicts \(y_i\le t<z_i\).

\proofstep{Passage to the support limits}
The last comparison is strict. Decrease \(d\) slightly
and then contract \(b,l\) by a common factor sufficiently
close to one that the new \(b-d\) exceeds its initial value.
The same finite inequalities suffice. Indeed, rescale the
partition and the argument of \(a\) by this contraction,
preserving \(a\le\eta\). Use the same \(s_i'\) in
\eqref{ax28jo:t} and contract the intervals of integration
in the bounds for \(E(s_i',H_i)\) by the same factor.

All integrals converge by bounded convergence and the
summable bounds for their series. Keep every zero lower
bound for the errors of approximation, and keep the positive
ones by the strict rounding of the square roots. At each step
we may retain the rational upper bounds for \(z_i,H_{i+1}\)
by strict rounding, using \(w\le H_i\) whenever the minimum
retains \(H_i\).

The maximum of the quadratic depends
continuously on the endpoints while the interval is nonempty.
If the interval becomes empty the contradiction already holds.
This proves the asserted strict bounds by exhaustion of
the spectral set as in Section~\ref{ax28tri:finish}, in
particular \(\kappa_n^{\rm orb}>0.681309\).
\end{proof}

\subsection{A singular value estimate for the triangular inverse}
\label{ax28vo:section}

In this subsection, we combine the estimate on two triangles in
Section~\ref{ax28ce:section} with the common subspace in
Section~\ref{ax28jo:section}. In
the inverse, a prime of displacement above \(3/4\) can occur at any
position in a product. A polynomial of degree three on the right
cancels the factor counting these positions.
In the common subspace argument we retain the entire spectral
projection above the threshold. It suffices to truncate the squared singular values
of one block at one. The proof uses separate estimates for
products of two primes and for longer products.

\begin{proposition}\label{ax28vo:result}
For every fixed \(n\ge2\) one has
\[
                 \kappa_n^{\rm orb}>0.68416 .
\]
\end{proposition}

In the estimate for the block put
\[
 c=3/4,\quad m=c/2,\quad \delta=7/500,\quad b=c+\delta,\qquad
 J_-=[0,\delta],\quad J_+=[c,b].
\]
Use the notation of Section~\ref{ax28ce:section} with
\(\delta\) in place of its \(d\), in particular the norms
\([\,\cdot\,]_1,[\,\cdot\,]_2\) normalized by \(\delta N_*\).
Write \(\Pi_-,\Pi_+\) for the corresponding interval
projections until we return to the common subspace.
We use the proofs of the translation and transfer estimates in
Section~\ref{ax28ce:section} with the present interval length.
In particular \(2\delta<1/32,\ a-\delta>4\delta\)
for \(a=1/4\), and \(m+\delta<c-\delta\).
We give the new numerical bounds below.
Take \(Y=\mathcal K\) of Section~\ref{ax28br:kernel}
for the unweighted inverse and set \(\mathcal T=\Pi_+Y\Pi_-\).

\begin{lemma}[Truncated singular values on the two end intervals]\label{ax28vo:corner}
For the singular values \(y_i\) of \(\mathcal T\) we have
\begin{equation}\label{ax28vo:clip}
          \mathfrak m\left(\sum_i\min(y_i^2,1)\right)<0.38518\delta .
\end{equation}
\end{lemma}

\begin{proof}
We write \(d=\delta\) in formulas from Section~\ref{ax28ce:section}.
This \(d\) is unrelated to the rank parameter in
Section~\ref{ax28jo:section}. We take the limits of
Lemma~\ref{ax28jo:proj}. Use \(\vartheta\) for the lower
prime cutoff of the inverse, reserving \(\theta\) for
the average in \eqref{ax28rt:long}. For any prescribed
finite collection of auxiliary cutoffs take the Fourier
exponent sufficiently small before the height limit.
The estimates below specify the bounds which persist as
the auxiliary cutoffs are removed.

\proofstep{Products with short displacements}
Denote by \(\mathsf e,\mathsf u,\mathsf l,\mathsf h\)
the prime polynomials with coefficient \(x_p\) before
\(\lambda_F(p)p^{-s_t}\) on the respective intervals
\[
 (0,\delta],\quad(\delta,m],\quad(m,c],\quad(c,b].
\]
Thus \(S_s=\mathsf e+\mathsf u,\ S_l=\mathsf l,\ S=S_s+S_l\)
in Section~\ref{ax28ce:mean}. For products of polynomials
use full-line convolutions, writing \(T_{\mathsf F}\) for the
convolution with one height multiplier as in
\eqref{ax28ce:side}. Define
\[
 A=\Pi_-T_{\mathsf e}\Pi_-,\qquad
 M_0=(I_--A)^2(I_-+4A)=I_-+2A-7A^2+4A^3,\qquad
 W=T_{S_s}\Pi_- .
\]
Here \(4A\) is \(N\) in Lemma~\ref{ax28ce:factor} up to
an error of vanishing \([\,\cdot\,]_2\) from the strip at
\(\delta\). We use exactly \(4A\) below.

At fixed lower cutoff use bounded piecewise continuous
coefficients on the prime lists, taking bounded coefficients
on repeated indices or omitting them.
For a polynomial \({\mathsf F}\) on lists of \(j\) primes write
\(\mathcal M({\mathsf F})\) for the integral of its squared squarefree
coefficient against \(\prod dy_i/y_i\) divided by \(j!\),
including all marks and orders in that coefficient. For
example, for the \(j\)-th power of the prime sum restricted
to total displacement at most \(v\) the bound is
\[
                      T_j(v)=j!v^{2j}/(2j)! .
\]
Additional conditions on the individual primes can only
reduce this last bound. By \eqref{ax28tri:sharp} and
\eqref{ax28ce:side},
\[
 [\Pi_+T_{\mathsf F}]_2^2,\ [T_{\mathsf F}\Pi_-]_2^2\le\mathcal M({\mathsf F})
\]
for support up to \(c\). As throughout
Section~\ref{ax28ce:section}, first stay strictly inside
this support and use \eqref{ax28tri:rough} on the strip.
For \({\mathsf F}\) supported at most \(c-\delta\), we also use
\begin{equation}\label{ax28vo:small}
 [T_{\mathsf F}\Pi_- A^p]_2^2\le
       \binom{j+p}{p}\mathcal M({\mathsf F})\frac{p!\delta^{2p}}{(2p+1)!},
                 \qquad 1\le p\le3 .
\end{equation}
In fact each of the \(p\) first translations is positive.
Between the two end restrictions on \(A^p\) every
intermediate point lies in \(J_-\). The norm of the
kernel for a fixed list, with the coefficients removed,
squared and divided by \(\delta N_*\), is at most
\((1-s_p/\delta)_++o(1)\) for total displacement \(s_p\)
of these \(p\) translations, by contraction of the
remaining convolution and Plancherel.

This is uniform at
fixed cutoffs, by the support of \(p_T^{*p}\).
More precisely the bound before exhaustion, up to \(o(1)\), is
\(\tfrac12(1-(s_p-p\eta_T)/\delta)_+\int H_T^{2p}\)
for a prime kernel of radius \(\eta_T\). The additional
factor is a contraction up to \(o(1)\) by the uniform
approximation of the height weight. The total displacement
is at most \(c+p\eta_T\), and the Gram entries vanish for
differences exceeding \(2(p+1)\eta_T\).

Delete a fixed strip
at \(c\), then restore it by \eqref{ax28tri:rough}.
There are at most \(\binom{j+p}p\) choices of the first
group for each squarefree product. Use Cauchy--Schwarz
over these choices before integrating the two diagonal
factors. The first factor with the weight
\((1-s_p/\delta)_+\) gives \(p!\delta^{2p}/(2p+1)!\).
This proves \eqref{ax28vo:small} by the positive Gram
argument of \eqref{ax28ce:extra}, with the same treatment
of repeated indices. In particular
\begin{align}
 [M_0-I_-]_2&\le2\delta/\sqrt6+7\delta^2/\sqrt{60}
                          +4\delta^3/\sqrt{840}<0.011609,\notag\\
 [T_{\mathsf F}\Pi_- M_0]_2&\le b_j\sqrt{\mathcal M({\mathsf F})},\qquad
 [T_{\mathsf F}\Pi_-(M_0-I_-)]_2\le(b_j-1)\sqrt{\mathcal M({\mathsf F})},\notag\\
 b_j&=1+\sum_{p=1}^3 e_p
    \sqrt{\binom{j+p}p\frac{p!}{(2p+1)!}}\,\delta^p,
         \quad(e_1,e_2,e_3)=(2,7,4).
 \label{ax28vo:bj}
\end{align}
We may use \(b_1<1.016474,\ b_j\le1+0.02j^2\) for \(j\ge1\).
Indeed \(\binom{j+p}p\le(p+1)j^p\) for \(j\ge1\).

If \({\mathsf F}\) consists of a single prime in
\((\delta,c-\delta]\), the binomial factor in
\eqref{ax28vo:small} may be replaced by one. The prime is
uniquely determined, since every prime in \(A^p\) has
displacement at most \(\delta\). Thus we may replace
\(b_1-1\) by \(\sigma=0.011609\) for this restriction.
Products with different numbers of primes, or with disjoint
sets of squarefree lists, are orthogonal on the scalar
diagonal. In using this observation we apply the positive
Gram estimate to the sum before separating its diagonal.

\proofstep{Removing the terms with a prime above \(c\)}
In the next expansion impose \(x_p\ge\vartheta\)
throughout, including in \(A\) and \(M_0\). Write
\[
  \mathcal T^{(j)}=\Pi_+ T_{S^j}\Pi_-,\qquad
  \mathcal T^{(\ge3)}=\sum_{j\ge3} \mathcal T^{(j)}.
\]
Only totals up to \(b\) are relevant, with the usual
vanishing boundary strips. In a list contributing to
\(\mathcal T\) there is at most one \(\mathsf h\). If it occurs,
all remaining displacements sum to at most \(\delta\)
and there are \(j+1\) possible positions for it in a
list of length \(j+1\). Thus
\[
 \mathcal T\simeq\sum_{j\ge1}\mathcal T^{(j)}
          +(\Pi_+ T_{\mathsf h}\Pi_-)\sum_{j\ge0}(j+1)A^j .
\]
Here the error before multiplication by \(M_0\) tends
to zero in \([\,\cdot\,]_2\). At fixed cutoff the series
between the projections terminate by support.
For a prime above \(c\) the coordinate immediately before
it is at most \(\delta+\eta_T\), and the preceding
coordinates are increasing. We can therefore impose the
intermediate projections in \(A^j\), first keeping the prime
a fixed distance above \(c\), then shrinking the strip.

Multiplication on the right by \(M_0\) cancels
\(\sum_{j\ge0}(j+1)A^j=(I_--A)^{-2}\) against \((I_--A)^2\).
The part \(\mathcal T^{(1)}\) together with the remaining prime
above \(c\) can now be evaluated by \eqref{ax28ce:fact1}.
The term \(4\mathcal T^{(1)} A\) in that formula cancels upon
isolating the primes above \(c\). Explicitly, put
\(B_h=\Pi_+T_{\mathsf h}\Pi_-\).
Since \(-s^{-1}B_{+-}\) in that identity is
\(\mathcal T^{(1)}+B_h\) up to the boundary strips, we have
\[
  \mathcal T^{(1)}+B_h(I_-+4A)
             \simeq D_1-\Pi_+ T_S T_C\Pi_- .
\]
Here the temporary lower cutoff has been removed from
these terms, as justified below. With the reciprocal sum
\(C\) and tensor \(D_1\) of that section the result is
\begin{align}
 \mathcal T M_0\simeq{}& D_1-\Pi_+T_S T_C\Pi_-+\mathcal T^{(2)}+\mathcal T^{(\ge3)} M_0
             \notag\\
      &+(\mathcal T^{(1)}+\mathcal T^{(2)})(M_0-I_-) .
 \label{ax28vo:expand}
\end{align}

We detail the limiting interpretation here. With a fixed
lower cutoff \(\vartheta\) on primes, products having a
single height multiplier may be replaced by products
with the convolution multipliers, before multiplying by
\(M_0\). For a full-line product of \(j\) primes the error
has height factor \(H_T^j-H_T\). For the group with one
prime above \(c\) the same assertion holds with the
corresponding power \(j+1\).

The normalized squared errors
for the full sums tend to zero on exhaustion of the height
weight by the direct Gram estimate with angular factor
ending at one. Indeed, distinct lengths of squarefree
lists are orthogonal on the scalar diagonal, and the
majorant \(\sum_{j\ge1}T_j(b')\) for any \(b<b'<1\)
is summable, independent of \(\vartheta\). The diagonal of all lists containing a displacement
below \(\vartheta\) is bounded by
\[
 \frac{\vartheta^2}{2}\sum_{j\ge1}
          \frac{j!\,j\,(b')^{2j-2}}{(2j-2)!}
\]
by selecting one such entry. Since \(0\le H\le1\), the height error for each power
is dominated in square by \(H^2\) after the height limit.
For each fixed length the integral of the squared difference tends to
zero. The same proof applies to any subcollection of
ordered lists, since its multiplicities are bounded by
those of the full sum. Repeated prime factors and boundary
strips vanish at fixed \(\vartheta\) by
\eqref{ax28tri:rough}.

Multiplying such a vanishing
squared-norm error by \(M_0-I_-\) gives a vanishing trace
norm by \eqref{ax28vo:bj}. Conversely, when restoring the
primes below \(\vartheta\) in \(M_0\), its change in
\([\,\cdot\,]_2\) tends to zero by the same diagonal
calculation on \(J_-\). The squared mean of the other
factor is bounded at fixed \(n\) by the summable majorant
just given and the fixed angular factor.

These arguments
justify the use of \(\simeq\) in \eqref{ax28vo:expand},
where errors in either norm are allowed. They also permit
changing the power of \(H_T\) to two for each full-line
factorization of \(\mathcal T^{(\ge3)}\) below. All truncations of
ordered lists can first be imposed with fixed positive
margins, removed at fixed \(\vartheta\) after the height
limit. The scalar measure on each simplex before fixing
its total is absolutely continuous.

\proofstep{Selecting a short prime in the higher powers}
Let \({\mathsf F}\) be supported on lists of length \(j\ge2\),
all displacements at most \(c\), their sum at most \(c\),
and at most one entry in \((m,c]\). On a squarefree list
give it coefficient
\begin{equation}\label{ax28vo:mark}
      \frac{(j+1)!}{1+i}\prod_{\nu=1}^j x_\nu,\qquad
      i=\#\{\nu:\delta<x_\nu\le m\}.
\end{equation}
Here and below the accompanying Hecke eigenvalue and
the inverse square root of the index are understood.
Write \(\mathsf F_j\) for the part of length \(j\). For
\(0\le v\le c\), put \(h=(v-m)_+\) and
\begin{align*}
 B_j(v)&=j\left(T_j(h)+\frac{j!m h^{2j-1}}{(2j-1)!}\right),\\
 P_j(v)&=T_j(v)+\left(\frac{(j+1)^2}{j^2}-1\right)B_j(v)
       +((j+1)^2-1)\frac{j\,j!\delta^2 v^{2j-2}}{2(2j-2)!}.
\end{align*}
The squared mass of \(\mathsf F_j\) as a measure in the total
displacement is bounded by \(dP_j(v)\). Indeed, in the absence
of a prime at most \(\delta\), the coefficient relative to
\(S^j\) is one or \((j+1)/j\) according as zero or one entry
exceeds \(m\). Translating that entry by \(m\) gives \(B_j\)
for its mass in \(S^j\). If an entry is at most \(\delta\),
the ratio is at most \(j+1\). In the density of \(T_j\),
select this entry \(x\), replace \((v-x)_+^{2j-3}\) by
\(v^{2j-3}\) and use \(\int_0^\delta x\,dx=\delta^2/2\).
This gives the derivative of the last term.

With \(P_*=(20/19)49T_6(c)\) we obtain
\begin{equation}\label{ax28vo:tail}
 \mathcal M({\mathsf F})\le\sum_{j=2}^5 P_j(c)+P_*<0.05019 .
\end{equation}
Indeed the successive ratios of \((j+1)^2T_j(c)\) are below
\(1/20\) for \(j\ge6\). We first impose the fixed lower
cutoff on all primes.

We also need a bound on the density of \(\mathsf F\).
Since the majorants for the densities are increasing,
this density is at most
\[
 \sum_{j=2}^5 P'_j(c)+(20/19)49T'_6(c)<D_F:=0.34 .
\]
Indeed the successive ratios for the derivatives of
\((j+1)^2T_j\) at \(c\) are below \(1/20\) for \(j\ge6\).

Write \(B=M_0-I_-\), \(z=m+\delta/2\),
\(\mathsf u'=S|_{(\delta,z]}\), and let \(\mathsf H\)
be given by \eqref{ax28vo:mark} with \(z\) in place of
\(m\) in the definition of \(i\) only. Thus
\(\mathcal M(\mathsf H)\le\mathcal M(\mathsf F)\).
We have
\begin{align*}
 \mathcal T^{(\ge3)}M_0
 &\simeq \Pi_+T_{\mathsf F}W-\Pi_+T_{\mathsf F}T_{\mathsf e}\Pi_-
 +\Pi_+T_{\mathsf H}T_{\mathsf u'}\Pi_- B+\mathcal R,\\
 [\mathcal R]_1&<0.000178 .
\end{align*}
In the term with \(I_-\) select a prime in \((\delta,m]\).
In the term with \(B\) select one in \((\delta,z]\).
In either case the remaining total is at most
\(b-\delta=c\), hence at most one remaining entry exceeds \(m\).
The denominator in \eqref{ax28vo:mark} cancels the number
of choices. This gives the three displayed products, since
\(T_{\mathsf u}\Pi_-=W-T_{\mathsf e}\Pi_-\).
We estimate the unselected lists in \(\mathcal R\) separately
for each power of \(A\), then sum using \eqref{ax28vo:bj}.

For the remaining lists there are the following possibilities.
\begin{enumerate}
\item One entry is above \(m\) and all others are at most
\(\delta\). Put the large prime on the left. For \(k\ge2\)
small entries on the right the multiplicity is \(k+1\).
The large entry exceeds \(z\) in the term with \(B\).
For \(2\le k\le5\) it is at least \(c-(k+1)\delta\).
Integrate the small entries independently over \([0,\delta]\).
For \(k\ge6\) integrate two separately and use the simplex
bound of total \(m+\delta\) for the rest. This gives at most
\begin{align*}
 &\sum_{k=2}^5(k+1)b_k
 \sqrt{\frac{c^2-(c-(k+1)\delta)^2}{2}\,k!(\delta^2/2)^k}\\
 &\quad+\sqrt{(c^2-m^2)/2}\,\frac{\delta^2}{2}
   \sum_{k\ge6}(k+1)b_k
     \sqrt{\frac{k!}{(2k-4)!}}(m+\delta)^{k-2}<0.000083 .
\end{align*}
Use \(1+0.02k^2\) for \(b_k\), with successive ratios
below \(1/2\) from \(k=8\).
\item Two entries exceed \(m\). This case occurs only
with \(I_-\), since two entries above \(z\) have sum above \(b\).
Put one large prime on the left. For \(k\ge1\) small primes
the factor is \(\binom{k+2}2\), since the large primes are
already ordered. If the right large prime has displacement
\(m+t\), the small primes have total at most \(\delta-t\).
Integrating \(T_k(\delta-t)\) for \(0\le t\le\delta\) gives
the bound
\[
 \sqrt{\frac{(m+\delta)^2-m^2}2}
 \sum_{k\ge1}\binom{k+2}2
 \sqrt{(m+\delta)\delta T_k(\delta)/(2k+1)}<0.000094 .
\]
The successive ratios are below \(1/10\) from \(k=6\).
\item All entries are at most \(\delta\). Split the ordered
list at its first partial sum at least \(b/3\). The first
group has at least \(19\) entries and total at most
\(b/3+\delta\), and the other group has total at most
\(2b/3\). The first passage condition uses only the first
group. For its right factor and the remaining left factor
use
\[
 \sum_{j\ge19} b_j\sqrt{T_j(b/3+\delta)}
          \sum_{k\ge1}\sqrt{T_k(2b/3)} < 10^{-7}.
\]
Both groups are nonempty for displacements from \(J_-\)
to \(J_+\). The sums are bounded by geometric series
using \(T_{j+1}(v)/T_j(v)=v^2/(2(2j+1))\).
\end{enumerate}
In these estimates we used \eqref{ax28vo:small} on the
right of the splitting, where the total before the extra
powers of \(A\) is always less than \(c-\delta\).
The sum is less than \(0.000178\), as claimed.

\proofstep{The two factors}
Replace \(\mathcal T^{(2)}\) by \(\Pi_+T_ST_S\Pi_-\) and use
\eqref{ax28ce:fact2}. This gives the scalar case of the
factorization in Lemma~\ref{ax28ga:apply}, with both
orders of the two primes retained. In the identities for
the coefficients put
\[
 \mathbf v=-1,\qquad \mathbf e=1,\qquad
 p=g_M=g_*=1,\qquad \mathbf h=6,\qquad G_1=K=e=1 .
\]
The factor \(6\) is \(8e-2g_*\). We check separately the
estimates which used a restriction on \(e\).
Write \(a=1/4,\ \rho=\delta/2,\ R=1/2+\delta\), and set
\[
 \mathcal B=\Pi_+(2T_{S_l}-T_{C_l}+6T_{D_l})-L_\rho,
 \qquad \mathcal D=D_1+6D_2,\qquad
 \mathcal U=\Pi_+T_{S_s}(T_{S_s}-T_{C_s})\Pi_- .
\]
Here the subscript \(l\) denotes \(m<x\le c\), and
\(L_\rho\) is given by \eqref{ax28gt:operator}.
For \(N'=2A\) we obtain
\begin{equation}\label{ax28vo:data}
 \mathcal T M_0\simeq(\mathcal B+\Pi_+T_{\mathsf F})W+
                          \mathcal D+\mathcal U+\mathcal J .
\end{equation}
Indeed, before compression, the scalar convolutions commute and
\(C=C_s+C_l+C_h\). Therefore
\[
 S^2-SC=S_s(S_s-C_s)+(2S_l-C_l)S_s
                      +S_l^2-S_lC-S_sC_h .
\]
Use \eqref{ax28gt:error} on \(S_l C'\). Since \(D_s=0\),
\eqref{ax28ce:fact2} gives
\[
 6\Pi_+S_sD_l\Pi_-+6D_2+6\Pi_+S_sD_h\Pi_-\simeq0 .
\]
Adding this expression gives the \(D_l\) and \(D_2\) terms
in \eqref{ax28vo:data}. The remaining high displacements give
\(\Pi_+S_s(6D_h-C_h)\Pi_-\), to which we apply the joint
estimate \(E_h\) of Lemma~\ref{ax28ga:apply}. Thus
\begin{align*}
 E_t&<0.013795,\qquad
 E_l=\tfrac{11\delta}{28}\sqrt{J_\ell}<0.003420,\\
 E_h&=\frac{4\delta^{3/2}}{15\sqrt2}\sqrt{4-12(c-R+3\delta/14)}
              <0.000333 .
\end{align*}
Here \(f_\ell(t)=(1-t)^2/t\), \(d=\delta\) and \(\chi_h=-12\).

\proofstep{Combining the products}
By \eqref{ax28vo:small},
\([B-N']_2\le7\delta^2/\sqrt{60}+4\delta^3/\sqrt{840}<0.000178\).
We combine \(\mathcal T^{(1)}B\) with the negative product
containing \(T_{\mathsf e}\). The part
\(\mathcal T^{(1)}(B-N')\) contributes at most
\(0.000178\sqrt{c\delta/2}\) in trace norm, since the
prime density is bounded by \(c\) on the lower triangle.

For the rest, \(N'=2A\). Split the product at the
intermediate point \(y=\delta u\), \(0\le u\le2\).
On \(0\le u\le1\) the left polynomial is \(2S-\mathsf F\),
and on \(1<u\le2\) it is \(-\mathsf F\).
The prime and the longer lists are orthogonal on the
diagonal. The two squared densities, in the variable \(y\),
are bounded respectively by
\[
 \begin{cases}
 (4c+D_F)u,&u\le1,\\ D_F,&u>1,
 \end{cases}
 \qquad
 \frac{\delta}{2}
 \begin{cases}
 u^2,&u\le1,\\1-(u-1)^2,&u>1 .
 \end{cases}
\]
Indeed the left displacement is in \([c-y,b-y]\cap[0,c]\)
and the right displacement in \([y-\delta,y]\cap[0,\delta]\).
Apply Lemma~\ref{ax28hl:local} separately on the two parts,
as in its proof by partitions. Thus
\begin{align*}
 &[\mathcal T^{(1)}B-\Pi_+T_{\mathsf F}T_{\mathsf e}\Pi_-]_1\\
 &\quad\le0.000178\sqrt{c\delta/2}
 +\sqrt{\delta^3/2}\left(\tfrac25\sqrt{4c+D_F}
                        +\tfrac{11}{14}\sqrt{D_F}\right)<0.001406 .
\end{align*}

Next put
\[
 \mathsf P=S|_{[m-3\delta/2,z]}+2S|_{(z,c]} .
\]
On total displacements in \([c-\delta,b]\) we have
\[
 S^2=\mathsf P\mathsf u'+2S_l\mathsf e .
\]
Indeed if both entries lie in \((\delta,z]\), each is at
least \(c-\delta-z=m-3\delta/2\), and the product counts
both orders. If just one exceeds \(z\), it occurs with
coefficient two. Two entries above \(z\) are impossible,
and an entry at most \(\delta\) requires the other to be
at least \(c-2\delta>z\). Boundary strips disappear as in
\eqref{ax28vo:expand}. The restriction concerns the translation
after \(B\), whose output still belongs to \(J_-\).

Combine \(\mathsf P+\mathsf H\) on the left of
\(T_{\mathsf u'}\Pi_- B\). Their squared masses add because
the list lengths differ. The prime in \(\mathsf u'\) is
distinguished from all entries in the powers of \(A\).
In \(2S_l\mathsf e\) restrict \(S_l\) to \([c-2\delta,c]\),
since the total is at least \(c-\delta\) and the right
prime contributes at most \(\delta\). This right prime
may also occur among the small primes, so we use \(b_1-1\)
instead of \(\sigma\). More precisely, the two products are
\[
 \Pi_+T_{\mathsf P+\mathsf H}T_{\mathsf u'}\Pi_- B,\qquad
 2\Pi_+ T_{S|_{[c-2\delta,c]}} T_{\mathsf e}\Pi_- B .
\]
In both products the support of the right prime before
multiplication by \(B\) lies below \(c-\delta\), since
\(z<c-\delta\). Applying \eqref{ax28vo:small} gives
\begin{align}
 &[\mathcal T^{(2)} B+\Pi_+T_{\mathsf H}T_{\mathsf u'}\Pi_-B]_1
 \notag\\
 &\ \le \sigma\sqrt{\frac{z^2-\delta^2}2}
 \sqrt{2(c^2-z^2)+\frac{z^2-(m-3\delta/2)^2}2+0.05019}
 \notag\\
 &\qquad+2\sqrt{\frac{c^2-(c-2\delta)^2}2}\,
           0.016474\,\delta/\sqrt2 <0.003010 .
 \label{ax28vo:markcost}
\end{align}
Including \(\mathcal R\) gives
\begin{equation}\label{ax28vo:E}
 E:=[\mathcal J]_1+[M_0-I_--N']_2<0.02233 .
\end{equation}
Indeed the seven bounds in units of \(10^{-6}\) sum to
\[
 13795+3420+333+178+1406+3010+178=22320<22330 .
\]
This argument uses only the two indicated norms of the errors.

\proofstep{The two triangles}
For \(u-v>c\), \(\mathcal U\) has zero contribution in
the squared limit. Integrating the square of the derivative
of the tensor of \(\mathcal D\), as in \eqref{ax28ga:D},
gives \eqref{ax28rt:displace} with
\[
 \mathcal Q(t)=4(c+\delta t)^2+1/12-4(c+\delta t-R)^3 .
\]
For \(u-v<c\), the squared norm of the restriction of
\((\mathcal B+\Pi_+T_{\mathsf F})W+\mathcal D+\mathcal U\)
in the normalization of \eqref{ax28ga:data} is bounded by
\begin{equation}\label{ax28vo:D}
 D_-=\frac{\delta}{2}\left\{c+
  \left(0.4+\sqrt{0.00047}
               +\sqrt{(c-a+\delta)U_2}\right)^2\right\}
       <0.006759 ,
\end{equation}
where \(U_2\) is as in \eqref{ax28gt:transferbound}.
To see this, fix \(c-\delta<x<c\) and first replace
\(L_\rho W\) by \(\Pi_+S_l C_s\Pi_-\).
On the joint squarefree diagonal at displacement \(x\),
\(D_1=S+SC\) and \(D_2=-S_sD\). No entry exceeds \(c\)
and at most one exceeds \(m\). Thus the coefficient of
\(\mathcal B W+\mathcal D+\mathcal U\) is given by
\[
 (2S_l-C_l+6D_l)S_s-S_lC_s+D_1+6D_2+S_s(S_s-C_s)
       =S+S^2 .
\]
In particular the single prime has density \(x\).
For a list of length \(j\ge3\), let \(r\) count its entries
in \((\delta,m]\). In \(T_{\mathsf F}T_{\mathsf u}\) the
coefficient is zero if \(r=0\). Otherwise each of the \(r\)
choices leaves \(r-1\) such entries, so by
\eqref{ax28vo:mark} the coefficient relative to \(S^j\)
is \(r/(1+r-1)=1\).
We estimate the contribution with final mark
\(\mathsf e\) separately on the same scalar diagonal.

For displacements less than \(c\) the density of the
terms of lengths at least two is then at most
\(f'(c)-c<0.16\) by \eqref{ax28tri:limit}. The residual
of the transfer is orthogonal to the single prime on
the scalar diagonal, and the bound for its squared norm
is unchanged from the proof of \eqref{ax28ga:D}.
The joint diagonal on this triangle follows by the same
cutoffs as in Lemma~\ref{ax28ga:apply}.

For \(T_{\mathsf F} T_{\mathsf e}\) on a list of length \(j+1\)
with \(k\) entries at most \(\delta\), the ratio of its
coefficient to the full power is at most \(k\) by summing
over all possible marks in \eqref{ax28vo:mark}. Use
\(k^2\le(j+1)k\), select one small entry and integrate
it separately. For total \(x\le c\) this gives the
additional squared density bound
\[
 \sum_{j\ge2}
 (j+1)^2(j+1)!\,\frac{\delta^2}{2}
               \frac{c^{2j-1}}{(2j-1)!}<0.00047
\]
by the terms through \(j=5\) and a geometric tail of ratio
less than \(1/5\). The triangle inequality on the
composite scalar coefficients proves \eqref{ax28vo:D}.
No restriction of a trace class error is required.

\proofstep{The mean square of the longer factor}
Take \(w_i\) on the twelve intervals of Lemma~\ref{ax28ce:sing}
and \(\theta\) as follows,
\[
 \begin{gathered}
 8(w_1,\ldots,w_{12})=(174,142,118,104,96,89,84,81,75,64,57,57),\\
 \theta=89/100
 \end{gathered} .
\]
For \(\mathcal B+\Pi_+T_{\mathsf F}\) we prove that one may take
\begin{equation}\label{ax28vo:B}
                         B_\theta=0.28117
\end{equation}
in \eqref{ax28ga:data}. Use the positive quadratic form
of \eqref{ax28rt:long} for the sum before passing to the
scalar diagonal. Indeed at fixed prime cutoffs \({\mathsf F}\) is
an additional polynomial of bounded length, as allowed
in the proof of Lemma~\ref{ax28gt:joint}. The scalar
squares converge on removing these cutoffs by
\eqref{ax28vo:tail} and the simplex estimate above.

In the product with \(W\) on the smaller triangle the
same assertion follows by extracting the distinguished
prime as at the end of Lemma~\ref{ax28ga:apply}.
For precision, write \(\mathsf F_\lambda\) for the lists
with all entries at least \(\lambda\). Fix the auxiliary
cutoff \(\xi_1\) of Section~\ref{ax28gt:section},
distinct from the spatial parameter \(\xi\) of
Section~\ref{ax28jo:section}, and take the
inverse cutoff \(0<\vartheta<\xi_1\). In the joint calculation
replace \(\mathsf F_\vartheta\) by \(\mathsf F_{\xi_1}\).
Selecting one entry below \(\xi_1\) and using \eqref{ax28vo:mark}
gives
\[
 \mathcal M(\mathsf F_\vartheta-\mathsf F_{\xi_1})
 \le\frac{\xi_1^2}{2}\sum_{j\ge2}
           \frac{(j+1)^2 j!\,j\,c^{2j-2}}{(2j-2)!}\ll\xi_1^2 .
\]
The direct estimate and the product inequality give an
\(O_n(\xi_1)\) error in normalized mean trace norm for the
product with \(W\) before triangular restriction. For the
restricted squared norm, extract the distinguished prime
as above. The same scalar mass bound applies up to a constant,
uniformly in \(\vartheta<\xi_1\). Thus the inverse cutoff can
be removed with \(\xi_1\) fixed, followed by \(\xi_1\downarrow0\).

Use this common cutoff in the direct coefficients. First
hold all these approximants fixed while trimming \(W\)
as in Proposition~\ref{ax28ga:test}. The change in the
product tends to zero in trace norm by the product
inequality. In its triangular mean square the omitted
primes tend to zero by the same distinguished-prime
estimate. Thus we can take a diagonal sequence, without
applying a triangular restriction to a trace norm error.
The coefficient of \({\mathsf F}\) is constant under simultaneous
translation, so it does not enter the variance term.

Put \(r(x)=1/w(x+\delta)\) as in
Section~\ref{ax28rt:mean}. For \(\mathcal B\) alone,
write \(z=c-x\), \(A=\gamma_1(x+t)\), \(|t|\le\rho\).
The first integrand in \eqref{ax28gt:JB} before the
variance and the factor \(r(x)\) is
\[
        2A+z(2-A)^2-36(z-R)_+ .
\]
The convexity of \(P_1\) implies that \(\gamma_1\)
is nonincreasing, with values \(4\) up to \(a-\rho\)
and \(1/u\) at \(u\ge a+\rho\). Thus
\[
  2<A_-(x):=\frac1{\max(a,x)+\rho}\le A
         \le A_+(x):=\frac1{\max(a,x-\rho)} .
\]
The integrand increases with \(A\) on this range.
For \(x\le a+\rho\) bound \(A\) by four. Otherwise bound \(A\)
by \(1/(x+t)\). By convexity, the mean in \(t\) of the resulting
expression is bounded by the mean of its two endpoint values.
Define \(B^{(0)}\) by integrating these bounds against \(r(x)\,dx\).
For the second integral and the variances the proof of
Lemma~\ref{ax28gt:weighted} applies without change, with
\(V_0=1\). Thus \(B^{(0)}+B^{(1)}\) bounds the scalar
square before the variance. 

\proofstep{The mixed terms of lengths two through five}
Write \(p_i\) for prime displacements, \(p_I=\sum_{i\in I}p_i\),
\(z=\sum p_i\), and \(i_0=\#\{i:\delta<p_i\le m\}\).
Let \(b_j(\mathbf p,t)\) denote the scalar coefficient of
\(\mathcal B\), with \(t\) uniform on \([-\rho,\rho]\).
By Lemma~\ref{ax28gt:joint} and \eqref{ax28vo:mark}, the mixed
term of length \(j\ge2\) is
\[
 I_j=2(j+1)\int_{m<z\le c}
   r(c-z)\frac{\mathbf E_t b_j(\mathbf p,t)}{1+i_0}\,d\mathbf p .
\]
Indeed the product in \eqref{ax28vo:mark} cancels the denominators
in \(\prod_i dp_i/p_i\), and the unordered lists contribute \(1/j!\).
The lower limit follows from \(0\le c-z<m\).
The part from \(-C_l+6D_l\) is
\[
 \sum_{I\subseteq\{1,\dots,j\}}(-1)^{|I|}
 \{-4(a-p_I)_++6(p_{I^c}-R)_+\}
\]
by the squarefree expansion of \eqref{ax28ce:recip}.

There is at most one entry \(p>m\). Only in this case do we
add the contribution from \(-L_\rho\). Write \(n=j-1\),
\(\mathbf y\) for the other entries, \(h=\sum y_i\),
\(H=c-p\) and \(v=H+t\). By \eqref{ax28gt:F} this contribution is
\[
 -\frac p v\sum_{I\subseteq\{1,\dots,n\}}(-1)^{|I|}
  \{P_0(y_I)-P_1(v-y_{I^c})\}.
\]
It vanishes for \(v\le a-\rho\), since then \(h\le H\le a\).
In the alternating sum the affine parts cancel since
\(y_I-(v-y_{I^c})=h-v\) and \(n\ge1\). Thus we may replace
the braces by
\[
 4\left((y_I-a)_+-
 \frac{(v-a+\rho-y_{I^c})_+^2-(v-a-\rho-y_{I^c})_+^2}{2\delta}\right).
\]

\proofstep{Evaluation on simplices}
Extend \(r\) by its last value and write
\(r(x)=\sum_e r_e\ind_{\{x\ge e\}}\) almost everywhere,
using the jumps at \(0\) and \(i/32-\delta\), \(1\le i\le11\),
with \(r_0=r(0)\). Expand
\[
 (1+i_0)^{-1}=\int_0^1\prod_i
 (1-u\ind_{\{p_i>\delta\}}+u\ind_{\{p_i>m\}})\,du .
\]
For the exterior term omit \(p\) and the shifts by \(m\),
since \(h\le m\). For each subset \(I\) and each choice of
shifts \(0,\delta,m\), translate the variables to start at zero.
Write \(X,Y\) for the sums of shifts in \(I,I^c\), respectively,
and \(k=|I|\). In each formula below sum over these choices and
\(e\) with multiplier
\[
 r_e(-1)^{k+N_\delta}/(1+N_\delta+N_m),
\]
where \(N_s\) counts shifts by \(s\).

For \(Z,T>0,\ 1\le k\le N\), put
\[
 Q_{N,k,q}(Z,T)=\int_0^{\min(Z,T)}
 \frac{u^{k-1}(Z-u)^{N-k}(T-u)^q}{(k-1)!(N-k)!}\,du .
\]
Set this to zero for \(Z\le0\) or \(T\le0\), and put
\(Q_{N,0,q}=Z_+^NT_+^q/N!\).
This integrates \((T-y_I)_+^q\) over the positive simplex of
total at most \(Z\), by fixing \(y_I=u\). For \((y_I-T)_+\)
the integral is therefore
\[
 Q^+_{N,k}(Z,T)=Q_{N,k,1}(Z,T)+
 \frac{kZ_+^{N+1}}{(N+1)!}-\frac{TZ_+^N}{N!}.
\]
The direct contribution to \(I_j\) is the indicated sum of
\[
 2(j+1)\left[-4Q_{j,k,1}(V-X-Y,a-X)
        +6Q^+_{j,j-k}(V-X-Y,R-Y)\right]_{V=m}^{c-e}.
\]

For the exterior term put \(Z=b'-e-X-Y\) and
\begin{align*}
 \Psi_N(b')&=Q^+_{N,k}(Z,a-X)\\
 &\quad-\frac{Q_{N,n-k,2}(Z,v-a+\rho-Y)
       -Q_{N,n-k,2}(Z,v-a-\rho-Y)}{2\delta},\\
 J(b')&=(c-b')\Psi_{n+1}(b')+\Psi_{n+2}(b').
\end{align*}
Indeed, integrating \(c-H\) from \(e+h\) to \(b'\) gives
\((c-b')(b'-e-h)_++(b'-e-h)_+^2/2\) on the admissible simplex,
which introduces one and two additional variables, respectively.
At fixed \(v\), \(v-\rho\le H\le\min(v+\rho,m)\).
Counting the \(j\) choices for \(p\), the contribution is the sum of
\[
 -\frac{8j(j+1)}{\delta}\int_{a-\rho}^{m+\rho}
 \{J(\min(v+\rho,m))-J(v-\rho)\}\,\frac{dv}{v}.
\]

Split at \(m-\rho\) and the isolated zeros of \(Z,T,Z-T\)
for each argument above. On each interval the numerator is
a polynomial of degree at most \(n+4\). Integrate it against
\(\frac{16}5\sum_{\nu=0}^{13}(1-16v/5)^\nu\).
Since \(|1-16v/5|<1/4\), the error in the reciprocal is at most
\(4^{-14}/(a-\rho)\). Before expanding the shifts, use
\(|P_0(y_I)-P_1(v-y_{I^c})|\le2\), \(p\le c\) and
\(\int_0^m H^n\,dH/n!=m^j/j!\). The total error for each
\(2\le j\le5\) is at most
\[
 \frac{4j(j+1)r(m)c\,2^{j-1}m^j}{j!(a-\rho)4^{14}}<10^{-8}.
\]
Including this error gives the following upper bounds.
\[
 \begin{array}{c|rrrr}
 j&2&3&4&5\\ \hline
 I_j&-0.014135&0.002221&0.000336&0.000006
 \end{array}
 \qquad \sum_{j=2}^5 I_j<-0.01155 .
\]

\proofstep{The remaining lengths}
Put \(Z_j=\int_0^c r(c-v)\,dP_j(v)\) and
\[
 Z=\sum_{j=2}^5 Z_j+P_*/w_{12},\qquad
 Z_{\ge6}=\frac{\sum_{j=6}^8P_j(c)+(20/19)100T_9(c)}{w_{12}} .
\]
By \eqref{ax28vo:tail} and its proof these bound the full
square of \(\mathsf F\) and its part of length at least six.
The variance vanishes for this factor. By orthogonality of
lengths and Cauchy--Schwarz for the remaining mixed terms
it suffices to bound
\begin{equation}\label{ax28vo:combined}
 B^{(0)}+B^{(1)}+\tfrac{89}{11}V_B+Z+\sum_{j=2}^5 I_j
       +2\sqrt{Z_{\ge6}(B^{(0)}+B^{(1)})}.
\end{equation}
Use the upper sums of Lemma~\ref{ax28ce:sing} with eight times
as many subdivisions for \(B^{(0)},B^{(1)},V_B\).
In \(B^{(0)}\) on \([x_0,x_1]\) take \(x_0,c-x_0\) for
the positive terms and \(c-x_1\) for the subtraction.
Summing increments of \(P_j\) against the constant values of
\(r\) gives, together with these sums,
\begin{align*}
 B^{(0)}&<0.257986,& B^{(1)}&<0.028324,& V_B&<0.000263,\\
 Z&<0.004018,& Z_{\ge6}&<0.000000054 .
\end{align*}
Substitution in \eqref{ax28vo:combined} proves \eqref{ax28vo:B}.

\proofstep{Application of the singular value criterion}
In the proof of Proposition~\ref{ax28ga:test}, take
\(Y=\mathcal T,\ s=\gamma=1\) and
\[
 r_*=0.3934,\qquad \ell_0=0.102,\qquad
                   z_0=0.379,\quad z_1=0.32 .
\]
The input dimension estimate used in
\eqref{ax28ga:center} follows by the input projection of
Lemma~\ref{ax28br:rank} on \(J_-\) at fixed \(\vartheta\).
Indeed, for that projection \(P_0\), the contribution
from its orthogonal complement to the truncated trace
is at most \(\|\mathcal T(I-P_0)\|_{\rm HS}^2\), since
\(T_0^2\le I\). The remaining contribution is bounded
by the rank of \(P_0\).

Pair \eqref{ax28vo:data} with the scaled \(Z\) in that
proof. Since \(U=Z^*\mathcal T\) satisfies \(0\le U\le I_-\)
and \(\mathfrak l(\operatorname{tr}U)=r_*\), the absolute
contribution of \(M_0-I_--N'\) is at most
\(\sqrt{r_*}[M_0-I_--N']_2\), included in \eqref{ax28vo:E}.
The remaining multiplier \(N'=2A\) agrees with \(N/2\)
in \([\,\cdot\,]_2\) up to a vanishing error.

Therefore
in the proof of \eqref{ax28rt:pair} the second component
of \(\mathbf k\) is divided by two. Its mixed integral
still vanishes on the scalar diagonal. Replace
\(8d^2t\) by \(2\delta^2t\) in \eqref{ax28rt:dual}
and take \(T_*=\sqrt{D_-}+\delta\sqrt{2/3}\) in the
bound using \eqref{ax28ga:triangle}. These are the only
changes in the criterion. All triangular restrictions
are made on the explicit approximants before taking limits.

With the two remaining upper sums of Lemma~\ref{ax28ce:sing}
we obtain
\begin{align*}
 a_*&=11067/32768,& R_*&<0.063161,& H_*&<0.037693,\\
 D_*&<0.030744,& L_*&>0.53968,& A_*&>0.35104,\\
 F_*&<0.031511,& T_*&<0.09365 .
\end{align*}
In particular
\(H_*-D_*=R_*(z_0-z_1)/J_*<(1-\theta)a_*\) and
\(0<D_*<\theta a_*\). The last integral with its factor
is less than \(0.035394\). Thus the left side of
\eqref{ax28ga:criterion} is less than
\begin{align*}
 &0.28117/2+(11067/32768)\cdot0.3934+0.02233+0.031511\\
 &\qquad +0.102\cdot0.3934/2+0.09365^2/(4\cdot0.35104)+0.035394
 <0.391656<0.3934 .
\end{align*}
Here \(A_*\le a_*+\ell_0/2<0.389\), so Corollary~\ref{ns:affine} applies with the same changes.
Indeed the error from \(M_0-I_--N'\) is still bounded
using \(\sqrt{r_*}\) when the trace decreases. Thus
\[
 r<0.3934-(0.3934-0.391656)/(1-0.35104)<0.39075 .
\]
To complete the proof, apply Lemma~\ref{ns:jointbound}
with \(\nu_0=1/2\) and
\[
 (k,\mu,\tau',p)=(1.15,0.06,0.341,0.114),\qquad
 (z,r_0,p l_1)=(0.37,0.385,0.03073).
\]
The input projection at fixed \(\vartheta\) above also
approximates \(P_-\) by the Fourier estimate of
\eqref{ax28ga:center}. Thus the centering of the third
coordinate applies. For the multiplier error use
\(\sqrt r\le1\). The upper sums of Lemma~\ref{ax28ce:sing}
with the new parameters give \(p l_0<(1-\theta)a_*\) and
\[
 A_3>0.31968,\quad C_3<0.41235,\quad L_3'>0.53971,\quad
 R_3^2<0.00401071 .
\]
The last integral with its factor is below \(0.035393\).
Hence \eqref{ns:jointineq} gives \(r<0.38518\), proving
\eqref{ax28vo:clip}.
\end{proof}

\subsection{The common subspace after the singular value cutoff}
\label{ax28vo:common}
In this subsection, we prove Proposition~\ref{ax28vo:result}.
We return to the notation of Section~\ref{ax28jo:section}.
In particular \(\Pi_-,\Pi_+\) now refer to the two intervals
of length \(l\), and \(m=L_1(l)\). Keep \(b=c+\delta\)
as above. Use the successive limits of
Lemma~\ref{ax28jo:proj}, and put
\[
          L^\#=2L_1(c)-L_1(c-\delta)+0.38518\delta .
\]
Set \(d_*=b-0.684=0.08\). We first allow any
lower bound \(d'\in(0,d_*]\) for the normalized rank.

\begin{lemma}[Trace bounds for the full spectral projection]\label{ax28vo:profile}
Let \(0<d'\le d_*\). Suppose that, for a fixed smooth
spectral weight \(h\), there is a sequence of heights along which
\[
 \lim\mathbb E_h(N_{\rm orb}/N_*)\le b-d'.
\]
Use the full projection \(Q\) of \(YY^*\) on
\([1-\epsilon,\infty)\) in Lemma~\ref{ax28jo:proj}.
With \(E=(I-Q)Y\), take the same final limit
\(\epsilon\downarrow0\). On taking subsequences, write
\(d=\mathfrak t(Q)\). Then
\begin{align}
 d'&\le d\le L^\#,\qquad
                  d+\mathfrak t(EE^*)\le L^\#,\label{ax28vo:total}\\
 \mathfrak t\big(\ind_{[z,b]}(Q+EE^*)\big)
        &\le L^\#-L_1(z)\qquad (0\le z\le c),\label{ax28vo:final}\\
 \mathfrak t\big(M_\phi(Q+EE^*)\big)
        &\le\int_0^c\phi(y)f(y)\,dy
 \label{ax28vo:initial}
\end{align}
for nonnegative bounded piecewise continuous \(\phi\) supported
on \([0,c]\), with the same finite-list convention as there.
The identities \(E=Y(I-\mathcal A Q\mathcal A)\) and
\(\mathcal A E\mathcal A=E^*\) of \eqref{ax28jo:split} hold.
\end{lemma}
\begin{proof}
The count of large eigenvalues in Lemma~\ref{ax28jo:proj}
gives the lower bound for \(d\). Since the full projection
is chosen, the positive operator
\[
                 J=(1-\epsilon)Q+EE^*
\]
satisfies \(J\le I\) and \(J\le YY^*\). In fact it equals
the spectral minimum of \(YY^*\) and \(1-\epsilon\).
For each of the indicated \(\phi\),
\[
 \operatorname{tr}(M_\phi J)
 =\operatorname{tr}(M_{\sqrt\phi}J M_{\sqrt\phi})
 \le \operatorname{tr}(M_\phi YY^*) .
\]
The direct calculation in \eqref{ax28jo:profile} bounds the
normalized upper mean on the right by \(\int_0^c\phi(y)f(y)\,dy\).
We pass from \(J\) to \(Q+EE^*\) below. On the remaining interval use
\(V=\ind_{[c,b]}Y\ind_{[\delta,b]}\).

Put \(P=\ind_{[c,b]}\) and \(J_c=PJP\).
Splitting the input at \(\delta\) gives
\(PYY^*P=\mathcal T\mathcal T^*+VV^*\), with \(\mathcal T\)
as in Lemma~\ref{ax28vo:corner}. On the range of \(P\) let
\(R=\ind_{(1,\infty)}(\mathcal T\mathcal T^*)\).
Since \(J_c\le P\) and \(J_c\le PYY^*P\),
\begin{align*}
 \operatorname{tr}(RJ_cR)&\le\#\{i:y_i>1\},\\
 \operatorname{tr}((P-R)J_c(P-R))&\le\sum_{y_i\le1}y_i^2+\|V\|_2^2 .
\end{align*}
Adding the traces requires no commutation of \(P\) or \(R\)
with \(J\). We obtain
\[
 \operatorname{tr}(\ind_{[c,b]}J)
     \le\sum_i\min(y_i^2,1)+\|V\|_2^2 .
\]
All displacements in \(V\) are at most \(c\). Its normalized
upper mean square is at most
\(\int_c^b f(y-\delta)\,dy=L_1(c)-L_1(c-\delta)\) by the
same direct calculation, translating the initial point
of the input to \(\delta\). This estimate and
Lemma~\ref{ax28vo:corner} bound the trace on \([c,b]\).
Here \(\mathfrak m\) uses \(\mathcal E\), whereas
\(\mathfrak t\) uses \(\mathcal E/\mathcal E(1)\).
The bounds agree after spatial exhaustion since
\(\mathcal E(1)\to1\).

Write \(\mathfrak t_\epsilon\) for the limit before
\(\epsilon\downarrow0\). Adding the bound on \([z,c]\) gives
\[
 \mathfrak t_\epsilon(\ind_{[z,b]}J)
 \le L_1(c)-L_1(z)+0.38518\delta+L_1(c)-L_1(c-\delta)
 =L^\#-L_1(z).
\]
At \(z=0\) this gives \((1-\epsilon)\mathfrak t_\epsilon(Q)\le L^\#\).
For every bounded nonnegative weight \(\psi\) under consideration,
\[
 0\le\mathfrak t_\epsilon\big(M_\psi(Q+EE^*-J)\big)
 =\epsilon\mathfrak t_\epsilon(M_\psi Q)
 \le\|\psi\|_\infty\frac{\epsilon L^\#}{1-\epsilon}.
\]
Letting \(\epsilon\downarrow0\) proves
\eqref{ax28vo:total}--\eqref{ax28vo:initial}.
For both direct estimates one can first remove
a strip at \(c\) and then restore it as in the proof of
\eqref{ax28vo:small}, since the possible additional
displacement is \(O(\eta_T)\).
The full projection commutes with \(YY^*\), so the
reflection identities follow as in Lemma~\ref{ax28jo:proj}.
\end{proof}

\proofstep{The larger central square}
Put \(u=(b-l)/2\). We use \(l\) sufficiently close to \(3/8\)
from below. The square
\[
 [l,l+u]\times[u,b-l]
\]
is disjoint, up to boundaries, from the first output interval
and the last input interval. Translation by \(-u\) gives
\([l-u,l]\times[0,u]\), where now \(u>l/2\).
We justify the second and fourth moment estimates for this
square before using it in Lemma~\ref{ax28jo:intersection}.

Put \(g=l-u\), so \(l/3<g<l/2<u<2l/3\).
The midpoint calculation in Lemma~\ref{ax28br:geometry} uses only
the lengths and relative positions of the two intervals. Thus
\eqref{ax28br:length} for the corner and \(0\le W_2\le2W_1\)
remain valid. The dimension estimate in Lemma~\ref{ax28br:rank}
uses only the length \(u\) of the input interval.

For a positive displacement \(t\) the translation length is
\[
 |[g,l]\cap[t,t+u]|=
 \begin{cases}
 u-g+t,&0<t\le g,\\
 l-t,&g<t\le l,\\
 0,&t>l.
 \end{cases}
\]
Hence the second moment after exhaustion is
\[
 \int_0^l \big((l-t)-2(g-t)_+\big)f'(t)\,dt
     =L_1(l)-2L_1(g).
\]
Indeed the proof of Lemma~\ref{ax28br:moments} applies to
each length, and the majorant for the full square is summable.

For the fourth moment use the separation at \(z_0=4l/3\)
in the proof of \eqref{ax28br:long}. When \(s\le t\) and
\(s+t>z_0\), put \(v=(s+t)/2\). Then \(v>g\), so
\(\delta_0=v-g\) and \(D_0=(l-v)_+\).
On the diagonal \(x=y=v-s\) in Lemma~\ref{ax28br:geometry}.
Consequently
\[
 (W_2)_{s+t}(s,s)=\big(\min(l-t,g-s)\big)_+ .
\]
With \(D=g-l/3\), the substitutions \(x=g-s,\ y=l-t\)
therefore give
\[
 H_2=4\int_{\substack{x,y\ge0\\x+y<D}}
          (g-x)(l-y)\min(x,y)\,dx\,dy .
\]
Here \(s<t\) throughout since \(s\le g<l-D<t\).
The same estimate for \(H_j/H_2\)
as in \eqref{ax28br:long} applies since \(s,t\le l\).
Hence the fourth moment is at most
\(K([l-u,l],[0,u])+H_2/(2(1-2l^2))\).

At \(l=3/8,\ u=0.1945\) the resulting lower and upper
bounds for the two moments may be taken to be
\[
 m_1=0.0069472634,\qquad k_1=0.0005632917 .
\]
For the lower bound take the terms through \(j=6\) in the
second moment, each being an integral of a nonnegative function
over the square. For the upper bound integrate
\eqref{ax28br:fourth} through \(j=6\) on the three intervals
with endpoints \(0,l-u,u,l\) and add \(e_K\) from
Section~\ref{ax28jo:values} and the preceding correction.
For \(H_2\), split at \(x=y\). Integrating first in the larger
variable gives
\begin{align*}
 H_2&=4\int_0^{D/2}x(D-2x)
  \big((g-x)(l-D/2)+(l-x)(g-D/2)\big)\,dx\\
 &=glD^3/3-(g+l)D^4/8+D^5/24 .
\end{align*}
Both comparisons are strict. The endpoint
values here and below are used only for the numerical bounds.

\begin{lemma}[Dependence on the rank]\label{ns:rank}
Put \(d_-=0.079839,\ L_0=0.0840646107\). Then \(L^\#<L_0\).
At \(l=3/8\) take \(c_i=il/16,\ x_i=b-l+c_i\),
\(\beta=0.084\), and
\[
 \begin{aligned}
 10^4(\eta_1,\ldots,\eta_8)&=(10,39,118,238,377,516,646,764),\\
 10^4(\eta_9,\ldots,\eta_{16})&=(871,982,982,1042,1098,1134,1134,1134).
 \end{aligned}
\]
Use Section~\ref{ax28jo:values} with this partition, with
\(u=l-\delta\) in \eqref{ax28jo:loss} only, and with the
preceding central moments. At \(l=3/8\) we evaluate only the
numerical expressions. For \(d_-\le d\le L_0\), define
\[
 D_1(d)=(D_{1,*}-0.058(d-d_-))_+,\qquad
 D_{\rm tail}(c_i,d)=(D_{i,*}^{\rm tail}-0.058(d-d_-))_+ ,
\]
where the starred quantities are the rounded estimates at \(d_-\)
specified below. These are lower bounds for the corresponding
normalized mean squared errors for all \(l<3/8\) sufficiently
close to \(3/8\), with \(u=(b-l)/2\) and \(c_i=il/16\).
Writing the numerical expressions at \(l=3/8\) as
\begin{align*}
 A_0(d)&=L_0-2m_0-D_1(d),\\
 r^+(d)&=\sum_{i=1}^{15}(s_{i+1}-s_i)
 \big(L_0-L_1^-(x_i)-D_{\rm tail}(c_i,d)\big),\\
 C(d)&=2(\mathcal H^+-\mathcal P)+(C_0-C_1)d+C_1A_0(d)+r^+(d),
\end{align*}
we have, for \(v=d-d_-\),
\begin{equation}\label{ns:comparison}
 A_0(d)<0.06599262+0.058v,\qquad C(d)<0.01155223-0.14v .
\end{equation}
\end{lemma}
\begin{proof}
The tail of \(L_1(c)\) from \(j=19\) is at most
\(2\cdot19!\,c^{39}/39!<10^{-31}\). Hence
\[
 L^\#\le 2L_1^-(c)-L_1^-(c-\delta)+2\cdot10^{-31}
              +0.38518\delta<L_0 .
\]
At \(d_-\) use \eqref{ax28br:D} with \(m_1,k_1,u\)
for the central square and with the moment bounds of
Section~\ref{ax28jo:values} for \(1\le i\le9\) in the tails.
Use zero for \(i\ge10\). In every retained term the shorter side
\(U\) satisfies \(2d_-<U\). Round the square roots strictly
upwards to the next multiple of \(10^{-13}\).

For the test function in \eqref{ax28jo:loss} replace the final
weight by \(\eta_{16}\) and sum over all sixteen intervals.
On each nonempty interval \([x,y]\) the same polynomial test
gives
\[
 x>1.31\eta_i,\quad p_i(x)\ge0,\quad
 (1+\eta_i)p_i(y)\le\min(\eta_i,0.06).
\]
Thus \(0\le a\le\eta\). The rational comparisons give
\begin{align*}
 (C_0,C_1,C_2)&=(0.0149445,0.1794165,0.584),\\
 \mathcal H^+&<0.003916992,\qquad \mathcal P>0.000242816,\\
 A_0(d_-)&<0.06599262,\qquad r^+(d_-)<0.00549499 .
\end{align*}
Substitution gives \(C(d_-)<0.01155223\).

For the dependence on \(d\), let \(M,K\) be the lower and upper
moment bounds in any retained term. In the proof of
Lemma~\ref{ax28br:rank}, denote the limiting normalized mean
rank of the auxiliary projection by \(x\le\min(d,U)\).
Before replacing this rank by an upper bound, Cauchy--Schwarz
gives the lower estimate
\[
 F(x)=(1-x/U)M-\sqrt{x(1-x/U)(K-M^2/U)} .
\]
It increases with \(M\) and decreases with \(K\) throughout
\(0\le x\le U\). We use the tangent at \(d_-\) to this convex
function. If the rounded lower estimate \(D_*\) there is positive,
put \(p=1-d_-/U\). Since \(\sqrt{d_-p(K-M^2/U)}<pM\),
\[
 0\le-F'(d_-)=\frac MU+
 \frac{(1-2d_-/U)\sqrt{K-M^2/U}}{2\sqrt{d_-p}}
 \le\frac{M}{2d_-}<0.058 .
\]
Here \(M<0.009\). Since \(F(x)\ge F(d_-)+F'(d_-)(x-d_-)\)
and \(x\le d\), the lower bound \((D_*-0.058v)_+\) is admissible,
also when \(d\ge U/2\). This argument uses the trace inequality
before the convention following \eqref{ax28br:D}. If \(D_*=0\)
retain zero.

To justify the same bounds inside the support, keep the starred
numbers fixed. For each positive \(D_*\) the strict upward rounding
of the radical gives \(F(d_-)>D_*\) at the endpoint. The moment
bounds before rounding and \(U\) vary continuously with \(l\)
by the integral formulas above. Thus \(F(d_-)>D_*\), \(M<0.009\)
and \(2d_-<U\) persist on a common left neighborhood for the finitely
many positive terms. The tangent estimate there gives precisely the
stated lower bounds for every \(d\) in the interval. Zero terms
require only nonnegativity.

Since the \(s_i\) are nondecreasing and
\[
 C_0-C_1+0.058(C_1+s_{16}-s_1)<-0.14 ,
\]
the two estimates in \eqref{ns:comparison} follow.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ax28vo:result}]
Suppose that a limiting mean is at most \(b-d_-\).
We first choose \(l<3/8\), so \(2l<b_n\), independently of
the subsequences defining the limiting rank. For this choice
we require the following estimates for every \(d\in[d_-,L_0]\).
Keep \(b,c,\delta\) fixed and put \(u=(b-l)/2,\ c_i=il/16\).
Rescale the test function as in Section~\ref{ax28jo:values}
and truncate at \(l-\delta\). For \(i<16\) we still have \(x_i<c\).
In \(C(d)\) use \(-\mathcal I\) from \eqref{ax28jo:w} in place
of \(\mathcal P\). At the limit \(-\mathcal I\ge\mathcal P\)
by \eqref{ax28jo:loss}, and both \(\mathcal I\) and the moment
integrals vary continuously by bounded convergence.
Keep the lower bounds of Lemma~\ref{ns:rank} fixed as functions of
\(d\). In \(r^+(d)\) only the arguments \(x_i\) of \(L_1^-\)
then vary with \(l\). The strict comparisons at \(d_-\) persist
by continuity, and the coefficients of \(v=d-d_-\) in their
upper bounds are unchanged. This gives \eqref{ns:comparison}
uniformly in \(d\), without applying \eqref{ax28br:long} at
the boundary of its support.

Fix such an \(l\). Apply Lemma~\ref{ax28vo:profile} with
\(d'=d_-\), taking the height limit first and
\(\epsilon\downarrow0\) last. The resulting rank satisfies
\(d_-\le d\le L^\#<L_0\) by Lemma~\ref{ns:rank}.
We may use a common subsequence for the interval traces below.
Indeed, take successive refinements of the finite partition
containing all the indicated endpoints, with mesh tending to zero.
At each limiting stage diagonal extraction over these countably
many intervals preserves the preceding bounds. For the traces
against \(Q+EE^*\), uniform approximation of a weight on each
piece introduces at most its uniform error times \(L^\#\)
in the limit, by \eqref{ax28vo:total}.

We apply the common subspace estimates with three changes.
\begin{enumerate}
\item In \eqref{ax28jo:final} and \eqref{ax28jo:u} use
\(L^\#\) in place of \(L\), by \eqref{ax28vo:total}.
For \(q_1\le w\) apply \eqref{ax28vo:initial} on
\([0,l]\), and for \(\mathfrak t(U)\le L^\#-2m+w+t-D_1\)
apply \eqref{ax28vo:final} at \(z=l\).
The remaining inequalities for \(q_1,q_2,t,w\) and
\eqref{ax28jo:t} are unchanged. The local moments on
the two end intervals are unchanged. For the central square
use the translate of \([l-u,l]\times[0,u]\) treated above.
\item For \(x_i=b-l+c_i\le c\) in \eqref{ax28ow:R} use
\[
          R_i=L^\#-L_1(x_i)-D_{\rm tail}(c_i)
\]
by \eqref{ax28vo:final}. We use this only for \(i<16\).
\item In Lemma~\ref{ax28jo:weighted} take \(a(z)=0\)
for \(z>l-\delta\), and \(F_1(z)=f(b-l+z)\)
elsewhere on the support of \(a\). Both uses of the
trace estimate on a subinterval with nonzero \(a\) follow
from \eqref{ax28vo:initial}, since \(Q+EE^*\) is positive
and \(E\Pi_+\) on the second output summand equals
\(WY_+\). No estimate for the pointwise output density
above \(c\) is necessary. Include \(l-\delta\) in
the refinement of the partition.
\end{enumerate}

\proofstep{The two quadratic terms}
Use \(D',J,V_2\) from Lemma~\ref{ax28jo:intersection}.
For each form take an orthonormal eigenbasis \(e_i\) of
\(D'\) and put \(x_i=\langle D'e_i,e_i\rangle\),
\(y_i=\langle Je_i,e_i\rangle\). In this calculation
\(\langle\!\langle f\rangle\!\rangle\) denotes the normalized
mean of \(\sum_i f(x_i,y_i)\), with further subsequences if
necessary. Thus
\[
 \langle\!\langle 1\rangle\!\rangle=d,\quad
 \langle\!\langle x^j\rangle\!\rangle=q_j,\quad
 \langle\!\langle y\rangle\!\rangle=w,\quad
 \langle\!\langle xy\rangle\!\rangle=t .
\]
For \(x_i<1\), the vectors \(f_i=V_2e_i/\sqrt{1-x_i}\)
are orthonormal and \(Uf_i=(1-x_i)f_i\), \(Wf_i=x_i f_i\).
If \(x_i=1\), then \(V_2e_i=0\) and \(y_i=0\).

In the proof of \eqref{ax28ow:var} retain
\[
 \tfrac12\mathfrak t((B_0-\beta I+D')^2)
       +\tfrac12\mathfrak t(D_\beta^2 Z_U).
\]
For \(x=x_i<1\), write \(a=\langle D_\beta f_i,f_i\rangle
\le0.1134-\beta=0.0294\). The diagonal terms before averaging
contribute at least
\begin{align*}
 &\tfrac12\big(((1-x)a-\beta+x)^2+x(1-x)a^2\big)\\
 &=\tfrac12\big((1-x)(a-\beta+x)^2+x(\beta-x)^2\big)\\
 &\ge R(x):=\tfrac12\big((1-x)(0.0546-x)_+^2+x(\beta-x)^2\big).
\end{align*}
At \(x=1\) the first square alone gives \(R(1)\).
Adding twice \eqref{ax28jo:w} to \eqref{ax28ow:var}
cancels the commutator terms. Since \(d-A_0(d)-w-t\le q_1\le w\),
\begin{align*}
 2w+t&\ge d-A_0(d),\\
 (2-C_1)w+\langle\!\langle R(x)\rangle\!\rangle
 &\le C(d)+C_1t+C_2q_2 .
\end{align*}

For the mixed fourth moment retain the diagonal squares of
\(U^{1/2}XW^{1/2}\) in the system \(f_i\). This gives
\[
 \mathfrak t(UXWX)\ge
 \left\langle\!\left\langle\frac{xy^2}{1-x}
                  \right\rangle\!\right\rangle ,
\]
with value zero at \(x=1\). Also
\(\mathfrak t(UXUX)=\mathfrak t(J^2)\) is at least both
\(\langle\!\langle y^2\rangle\!\rangle\) and \(q_2\)
by Lemma~\ref{ax28jo:intersection}.
Take \(s=0.00765,\ \xi=0.12\). Since \(0.514\xi^2<s\),
the estimate of \(\mathfrak t(WXWX)\) in that lemma gives
at least \(e-2sw\), where \(e=0.0001182444\), by
\[
 s(2m_0-ls)+\int_0^\xi(s-0.514z^2)^2\,dz>e .
\]

\proofstep{A polynomial comparison}
Put
\[
 M_1=1.023,\quad u_1=0.809,\quad T_1=0.8762,\quad v_1=0.0343,
 \qquad G_1=0.001365 .
\]
Multiply the fourth moment bound by \(M_1\), using
\(u_1q_2+(M_1-u_1)\langle\!\langle y^2\rangle\!\rangle\)
for its first term. Add the upper bound for \((2-C_1)w\)
above and add \(v_1(q_1-w)\le0\) on the left.
With \(B=2-C_1-2sM_1-2T_1-v_1\), this gives
\[
 T_1(2w+t)+\langle\!\langle F(x,y)\rangle\!\rangle
 \le C(d)+M_1(k-e),
\]
where
\begin{align*}
 F(x,y)={}&R(x)+(u_1-C_2)x^2+v_1x
       +(B-(C_1+T_1)x)y\\
 &+\left(M_1-u_1+\frac{2M_1x}{1-x}\right)y^2 .
\end{align*}
Again the last term is zero at \((1,0)\).
We claim \(F(x,y)\ge G_1\). Minimizing over \(y\ge0\)
for \(x<1\) reduces this to
\begin{align*}
 &4(M_1-u_1+(M_1+u_1)x)
   \big(R(x)+(u_1-C_2)x^2+v_1x-G_1\big)\\
 &\hspace{50pt}-(1-x)((C_1+T_1)x-B)_+^2\ge0 .
\end{align*}
The same inequality suffices at \(x=1\).
Split \([0,1]\) at \(B/(C_1+T_1)\) and \(0.0546\).
Use the Bernstein coefficients of degree four as in
Section~\ref{ax28fd:uniform}. Bisecting each interval
\(1,0,6\) times, respectively, gives strictly positive
coefficients on every subinterval.

It follows that
\[
 T_1(d-A_0(d))+G_1d\le C(d)+M_1(k-e).
\]
By \eqref{ns:comparison} the lower estimate on the left increases
and the upper estimate on the right decreases with \(d\). But
\[
 T_1(d_--0.06599262)+G_1d_--0.01155223-M_1(k-e)>0.000003 .
\]
This contradiction and exhaustion as in Section~\ref{ax28tri:finish}
give \(\kappa_n^{\rm orb}\ge b-d_-=0.684161>0.68416\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ax28z:thm}]
The first bound is Proposition~\ref{ax28ce:result}. The second
follows from Proposition~\ref{ax28vo:result} and \(N_{\rm d}\ge N_{\rm orb}\).
\end{proof}

\part{Simple critical zeros for a set of forms of density one}

\section{A differential inequality and mollified moments}
\label{ax28ls:section}
\sectionopening{In this section, we prove the differential inequality
used in Theorem~\ref{ax28maj:main}. We apply
Proposition~\ref{ax28cv:l1} to the product of a mollifier and
a Dirichlet polynomial. The resulting diagonal formula permits
the insertion of further prime sums in Section~\ref{ax28maj:section}.
We also obtain a smooth approximate functional equation with an
error estimated after multiplication by the mollifier.}

\subsection{An inequality away from simple zeros}\label{ax28ls:ineq}
In this subsection, we use the orders of vanishing at the multiple
zeros to justify two integrations by parts. Write \(\ell=n\log T\), \(x_m=(\log m)/\ell\),
\(\partial=\ell^{-1}d/dt\), and use the norm
\(\|f\|^2=T^{-1}\int_{\mathbb R}|f(t)|^2\,dt\) in this section
and Section~\ref{ax28maj:section}.

\begin{lemma}[An inequality for the first derivative]\label{ax28ls:diff}
Let \(Z\) be real analytic and real valued on the real axis, with
\(Z\) not identically zero. Let \(U\) be a complex valued Lipschitz
function of compact support vanishing on a neighborhood of every
simple zero of \(Z\). For \(a_0>0\) and \(0<\beta_0<2/3\) one has
\begin{align}
 2a_0(1+\beta_0)\|U\partial Z\|^2
 &\le \|U\partial^2 Z\|^2+a_0^2\|UZ\|^2
       +4a_0\|UZ\|\|(\partial U)\partial Z\|\notag\\
 &\qquad+\frac{4\beta_0^2}{9(2\beta_0/3-\beta_0^2)}
                 \|(\partial U)\partial Z\|^2 .
 \label{ax28ls:inequality}
\end{align}
\end{lemma}
\begin{proof}
Put \(w=|U|^2\) and integrate with measure \(dt/T\). At a zero
of order \(k\ge2\) the functions \((\partial Z)^2/Z\) and
\((\partial Z)^3/Z\) extend analytically with orders of vanishing
\(k-2\) and \(2k-3\), respectively. The latter vanishes there.
Integration by parts therefore gives
\[
 3\int w(\partial^2Z)\frac{(\partial Z)^2}{Z}
 =\int w\frac{(\partial Z)^4}{Z^2}
       -\int(\partial w)\frac{(\partial Z)^3}{Z}.
\]
Expand the nonnegative squared norm of
\(U(\partial^2Z+a_0Z-\beta_0(\partial Z)^2/Z)\), using zero
on the deleted neighborhoods. The term containing
\(\int w(\partial Z)^4/Z^2\) has coefficient
\(-d_0=\beta_0^2-2\beta_0/3<0\). Its sum with
\((2\beta_0/3)\int(\partial w)(\partial Z)^3/Z\) is at most
\(4\beta_0^2\|(\partial U)\partial Z\|^2/(9d_0)\), by
\(|\partial w|\le2|U||\partial U|\) and completion of the square.
The mixed term in \(Z\partial^2 Z\) is
\(-2a_0\|U\partial Z\|^2-2a_0\int(\partial w)Z\partial Z\).
Cauchy--Schwarz on its last integral gives
\eqref{ax28ls:inequality}.
\end{proof}

\subsection{Mollified Dirichlet polynomials}\label{ax28ls:poly}
In this subsection, we use Proposition~\ref{ax28cv:l1}
to obtain convergence in the first mean to the diagonal
of Lemma~\ref{ax28dg:diag}. Use the notation \(s_t,\mu_F,
M_P,D_W,X_{P,W},b_P,b_W\) and the weights \(h,a,w\) of
Section~\ref{ax28dg:coeffs}. Write
\(\mathcal E(Y)=\mathbb E_h(m_a(F)Y_F)\).

Convergence in the first mean will refer to \(\mathcal E\).
Write \(o_{\rm p}(1)\) for a quantity whose absolute value exceeds
each fixed \(\epsilon>0\) on a set of \(\mathcal E\)-mass tending to
zero. We keep \(n,h,a\) and all smooth functions fixed in the height
limit. Let \(w\ge0\) be smooth of compact support on \(\mathbb R\)
with integral one and write
\[
 [Y]_w=\frac1T\int_{\mathbb R} w(t/T)Y(t)\,dt,\qquad s_t=\tfrac12+it .
\]

\begin{proposition}[Second and fourth moments]\label{ax28ls:mom}
For \(b_P+b_W<\tau_n\), one has in the first mean
\begin{equation}\label{ax28ls:second}
 [|X_{P,W}|^2]_w\ \longrightarrow\
 |P(0)W(0)|^2+
 \int_0^\infty\!\!\int_0^\infty
     |P'(u)W(v)-P(u)W'(v)|^2\,du\,dv .
\end{equation}
For \(2(b_P+b_W)<\tau_n\), \([|X_{P,W}|^4]_w\) likewise
converges in the first mean to a constant depending only on
\(P,W\). In particular, for \(P=P_\theta\) with
\(P_\theta(u)=P_0(u/\theta)\), \(P_0\) fixed and \(0<\theta\le1\),
this last constant is \(O_{P_0,W}(\theta^{-4})\).
\end{proposition}

\begin{proof}
Use \eqref{ax28ls:remove} and \eqref{ax28ls:rough} with
\(k=1\) or \(2\) and \(b=k(b_P+b_W)<\tau_n\).
Keep \(m=1\) and squarefree \(m\)
with all primes at least \(T^\xi\). Then
\(\Omega_0(m)\le J_\xi=\lceil nb/\xi\rceil\) and \(b_m\ll_{\xi,n,P,W}1\),
by the bounded number of splittings in the original convolution.
The index one interacts only with itself up to negligible error.

Proposition~\ref{ax28cv:l1} with \(b'=b\) and \(J=J_\xi\),
applied to all the other terms
after the same truncation of the Fourier transform of \(w\)
gives the sum of \(|b_m|^2/m\) over the retained indices, up to
an error tending to zero in the first mean. For the omitted
indices use \eqref{ax28ls:rough}, \eqref{ax28ls:remove}
and Cauchy--Schwarz to restore the full squared norm.
Taking \(\xi\downarrow0\) yields
\begin{equation}\label{ax28ls:diag}
 \mathcal E\left(\left|[|X_{P,W}|^{2k}]_w
       -\sum_{m\ {\rm squarefree}}\frac{|b_m|^2}{m}\right|\right)
 \longrightarrow0 .
\end{equation}

Apply Lemma~\ref{ax28dg:diag} to the last sum. This proves
both assertions.
\end{proof}

\subsection{An upper bound for the mean over forms}\label{ax28ee:mean}
In this subsection, we extend the upper bound for the second
moment in Proposition~\ref{ax28ls:mom} to the range needed
for \eqref{ax28ee:log}. We use the estimate for squarefree
indices in Lemma~\ref{ax28tri:gram}.

\begin{lemma}[A mean bound up to three quarters]\label{ax28ee:sharp}
For \(P,W\) as in \eqref{ax28ls:polys}, with \(W(0)=0\)
and \(b_P+b_W<3/4\), one has
\begin{equation}\label{ax28ee:sharpmean}
 \limsup_{T\to\infty}\mathcal E\left([|M_P D_W|^2]_w\right)
 \le \alpha_a
 \int_0^\infty\!\!\int_0^\infty
          |P'(u)W(v)-P(u)W'(v)|^2\,du\,dv.
\end{equation}
\end{lemma}
\begin{proof}
Apply Lemma~\ref{ax28dg:twosigns} to the plus sign with
\(K(u,v)=P(u)W(v)\), \(D_0=1\) and \(b_0=b_n\). The
boundary term is zero since \(W(0)=0\).
\end{proof}

\subsection{A smooth formula on the critical line}\label{ax28ls:afe}
In this subsection, we use \eqref{ax28ls:rough} and
Proposition~\ref{ax28ls:mom} to justify
a choice of weight in the approximate functional equation which
is independent of the spectral parameters. Write the functional equation as
\(\Lambda(s,F)=\varepsilon_F\overline{\Lambda(1-\bar s,F)}\)
and choose a square root of \(\varepsilon_F\). Define
\[
 e^{i\phi_F(t)}=\varepsilon_F^{-1/2}
             \frac{G_F(s_t)}{|G_F(s_t)|},\qquad
 Z(t)=e^{i\phi_F(t)}L(s_t,F).
\]
On the regular spectral set of \(h\) the gamma factors are
finite and nonzero on the line. Thus \(Z\) is real valued,
real analytic and has exactly the critical zeros of \(\Lambda\)
with the same orders. Fix an interval in \((-1,1)\) containing
the support of \(w\). For the present estimates use only forms
for which throughout this interval
\begin{equation}\label{ax28ls:away}
 |t+t_{j,F}|\ge c_0 T\qquad(1\le j\le n,\ t/T
                 \text{ in the interval})
\end{equation}
with fixed \(c_0>0\). An estimate in probability under this
restriction means that the set of exceptions satisfying
\eqref{ax28ls:away} has \(\mathcal E\)-mass tending to zero.

Choose once and for all a nonnegative even smooth function
\(\varphi\) supported in \((-1,1)\) of integral one. Let
\[
 0<\theta<1/100,\qquad
 Q_\theta(v)=\int_{(v-1/2)/\theta}^{\infty}\varphi(r)\,dr.
\]
Weights specified only on \(v\ge0\) below are extended smoothly
with compact support to the left. Write
\(q_j(v)=(i(1/2-v))^j\).

\begin{lemma}[A mollified approximate functional equation]\label{ax28ls:smooth}
If \(P\in C_c^\infty(\mathbb R)\) vanishes for \(u>\theta\),
then for \(j=0,1,2\) under \eqref{ax28ls:away} one has
\begin{equation}\label{ax28ls:afeerr}
 \left[|M_P|^2\left|\partial^j Z-
     2\Rea\big(e^{i\phi_F}D_{q_j Q_\theta}\big)\right|^2
          \right]_w=o_{\rm p}(1).
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{The two halves}
Put \(J(z)=\int\varphi(r)e^{\theta rz}\,dr\), which is even
and satisfies \(J(0)=1\). Consider
\[
 I(t)=\frac{1}{2\pi i}\int_{(2)}
    \Lambda(s_t+s,F)J(\ell s)e^{s^2}\,\frac{ds}{s}.
\]
The notation \((c)\) indicates the line \(\Rea s=c\)
traversed upwards. Shift to \((-2)\), using entireness and
order one of the completed function and the Gaussian decay.
By the functional equation, conjugation and evenness, the
new integral is \(-\varepsilon_F\overline{I(t)}\), and the
residue is \(\Lambda(s_t,F)\). Thus
\begin{align}
 Z(t)&=2\Rea\left(e^{i\phi_F(t)}
       \sum_m\frac{\lambda_F(m)}{m^{s_t}} A_F(t,x_m)\right),
 \notag\\
 A_F(t,v)&=\frac{1}{2\pi i}\int_{(2)}
  \frac{G_F(s_t+s)}{G_F(s_t)}
            e^{-\ell sv}J(\ell s)e^{s^2}\,\frac{ds}{s}.
 \label{ax28ls:afeformula}
\end{align}
The Dirichlet series converges absolutely on this contour.

\proofstep{Uniform estimates}
On the interval in \eqref{ax28ls:away}, Stirling's formula gives
\begin{equation}\label{ax28ls:phase}
 \phi_F'(t)=\ell/2+O(1),\qquad
 \phi_F^{(r)}(t)\ll_r T^{1-r}\quad(r\ge2).
\end{equation}
Here and throughout this proof the constants may depend on
\(n,h,c_0,\theta\). Insert a smooth cutoff \(\rho(v)\) equal
to one for \(0\le v\le1/2+2\theta\) and supported for
\(v\ge0\) in \(v\le1/2+3\theta\). The error is \(O_A(T^{-A})\)
in \eqref{ax28ls:afeformula} and in each of its first two
normalized derivatives. Indeed for each \(m\) in the tail move
the integral to \((B)\) with \(B>2\) fixed and large.

There
the gamma ratio together with \(e^{s^2}\) is
\(\ll_B e^{B\ell/2}e^{-(\Im s)^2/2}\), also after at most
two normalized \(t\)-derivatives. For \(|\Im s|\le c_0T/2\)
this follows from Stirling and the factor
\(e^{O_n(|\Im s|)}\) in the absolute value of the ratio.
For larger \(|\Im s|\) use the Gaussian to absorb
\(e^{O_{n,h}(T)}\) and polynomial factors, since the real
parts of the gamma arguments stay positive. With
\(|J(\ell s)|\le e^{\theta B\ell}\), the resulting bound
for the tail is
\[
 \ll_B e^{(1/2+\theta)B\ell}
 \sum_{m\ge e^{(1/2+2\theta)\ell}}
             m^{-B+1/4}(1+x_m)^2 .
\]
We used \(|\lambda_F(m)|\le d_n(m)m^{1/2}\) by the parameter
bound of Proposition~\ref{ax28u:pair}, where \(d_n\) is the
\(n\)-fold divisor function. This proves the assertion by taking
\(B\) large enough. Multiplication by \(M_P\) introduces at most a fixed
power of \(T\), by the same parameter bound.

For the remaining finite sum move each contour to
\(s=(1+iy)/\ell\). There are no gamma poles in this shift.
Write \(z=1+iy\) and
\[
 B_F(t,y)=e^{-z/2+s^2}\frac{G_F(s_t+s)}{G_F(s_t)} .
\]
For \(0\le l\le2\),
\begin{equation}\label{ax28ls:ratio}
 \big|\partial^l(B_F(t,y)-1)\big|
 \ll \ell^{-1}(1+|y|)^2 .
\end{equation}
For \(|y|\le\ell\), the logarithmic derivative of \(G_F\)
on the segment of length \(|s|\) is \(\ell/2+O(1)\)
by Stirling, including its bounded imaginary part.
Its next two derivatives are \(O(1/T)\), which proves
\eqref{ax28ls:ratio} by integration on this segment. For
\(|y|>\ell\) use the preceding bounds with real part
\(1/\ell\), uniform there since the real parts of the gamma
arguments stay away from zero. The ratio after multiplication
by the Gaussian and \(e^{-z/2}\), and its first two normalized
derivatives, are bounded.

\proofstep{Removing the error after mollification}
On replacing \(B_F\) by one the weight in \eqref{ax28ls:afeformula}
is
\[
 \frac1{2\pi i}\int_{(1)}
             e^{(1/2-v)z}J(z)\,\frac{dz}{z}=Q_\theta(v).
\]
This follows by differentiation in \(v\), Fourier inversion and
the limit zero at \(+\infty\). Also \(\rho Q_\theta=Q_\theta\)
for \(v\ge0\). Differentiation of \(e^{i\phi_F}m^{-it}\)
gives the weight \(q_j(x_m)\) up to an error polynomial of
degree at most two in \(x_m\), whose coefficients are
\(O(1/\ell)\) by \eqref{ax28ls:phase}.
More precisely, after differentiating the integral the errors
are sums of at most a fixed number of integrals with
Dirichlet polynomials \(D_{W_{r,y}}\), where
\[
 W_{r,y}(v)=\rho(v)v^r e^{-v} e^{-iyv},\qquad 0\le r\le2 .
\]
The coefficients outside these polynomials are
\(O_L(\ell^{-1}(1+|y|)^{-L})\) for every \(L>0\), by
\eqref{ax28ls:ratio} and rapid decay of \(J(1+iy)\).
This bound is uniform on \eqref{ax28ls:away}, even though
the coefficients depend on \(F,t\). Take absolute values
of these coefficients first.

Minkowski's inequality, applied
in the joint squared norm for \(F,t\) with the weights
\(\mathcal E,w\), and the polynomial bound following
\eqref{ax28ls:rough} show that the error after multiplication
by \(M_P\) has squared norm \(O(\ell^{-2})+o(1)\).
Here \(b_P+b_{W_{r,y}}\le1/2+4\theta<1\), which suffices
for \eqref{ax28ls:rough}.
This proves \eqref{ax28ls:afeerr}.
\end{proof}

\subsection{Two weights in the approximate functional equation}
\label{ax28ls:derivatives}
In this subsection, we specify the two cutoffs used in Section~\ref{ax28maj:section}.
One has variable width near the middle of the approximate
functional equation. The other restricts the length of the
polynomial used in the fourth moment. Put
\[
 \psi_d(v)=\psi((1/2-v)/d),\qquad 0<d<1/100,\quad v\ge0 ,
\]
where \(0\le\psi\le1\) is smooth, zero for arguments at most
two, and one for arguments at least three. We use a common
smooth extension to the left of zero with compact support.

Fix a real \(P_0\in C_c^\infty((-1,1))\) with \(P_0(0)=1\).
Put
\[
 A=\int_0^\infty |P_0'(u)|^2\,du>0,\qquad
 P_\theta(u)=P_0(u/\theta) .
\]
Choose a real smooth \(\chi\), \(0\le\chi\le1\), equal to one
on \([0,15/64]\) and supported for \(v\ge0\) in \(v<1/4\).
Define
\begin{equation}\label{ax28ls:short}
 S(t)=2\Rea\big(e^{i\phi_F(t)}D_{q_1\chi}(t)\big),\quad
 \mu_{2j}=2\int_0^{1/2}(1/2-v)^{2j}\,dv,\quad
 \mu_*=\frac{1-(17/32)^3}{12}.
\end{equation}
\begin{lemma}[Contribution of the short polynomial]\label{ns:short}
For the cutoff \(\chi\) of \eqref{ax28ls:short},
\[
 2\int_0^{1/2}|q_1(v)(1-\chi(v))|^2\,dv\le\mu_2-\mu_* .
\]
For \(a_0=1/9\) and \(\beta_0=13/20\) we have
\begin{equation}\label{ax28ls:gap}
 2a_0(1+\beta_0)\mu_*=
 \frac{11}{30}\frac{1-(17/32)^3}{12}
 >\frac1{80}+\frac1{81}=\mu_4+a_0^2\mu_0 .
\end{equation}
\end{lemma}
\begin{proof}
Since \(|q_1(v)|=1/2-v\) on \([0,1/2]\) and \(\chi=1\)
on \([0,15/64]\), the integral with its factor two is at most
\[
 2\int_{15/64}^{1/2}(1/2-v)^2\,dv
 =\frac{(17/32)^3}{12}=\mu_2-\mu_* .
\]
The identity \(\mu_{2j}=2^{-2j}/(2j+1)\) gives
\(\mu_0=1,\ \mu_2=1/12,\ \mu_4=1/80\).
Substitution gives \eqref{ax28ls:gap}.
\end{proof}

In Section~\ref{ax28maj:section} we use this strict inequality
together with \eqref{ax28ls:inequality} to bound the number of
simple critical zeros from below.

\section{A mollifier on successive intervals of primes}
\label{ax28maj:section}
\sectionopening{In this section, we prove the first assertion of
Theorem~\ref{ax28maj:main} and a preliminary estimate for the second.
We extend the mollifier of Section~\ref{ax28ls:section} by using
primes in \(N\) disjoint intervals. Each time the length allowed
by Proposition~\ref{ax28cv:l1} decreases we omit certain prime
sums. We impose conditions on their real parts so that the
change in the weight has a pointwise bound. The probability of
these conditions for Gaussian variables determines the fourth
moment in Proposition~\ref{ax28maj:moments}.}

We retain the notation of Section~\ref{ax28ls:section}, including
the meaning of \(o_{\rm p}(1)\). All limits in the height are taken
for fixed \(n\). In the estimates for the resulting constants it
is important to keep track of the dependence on \(n\).

\subsection{Conditions on sums of independent real variables}
\label{ax28maj:walk}

In this subsection, we introduce the conditions on the partial
sums used in Section~\ref{ax28df:manysection} and estimate
their probability.

Let \(N\) be a sufficiently large integer and use coordinates
\(X_1,\ldots,X_N\) on
\(\mathbb R^N\). Write
\[
 S_i^X=\sum_{l=1}^i X_l,\qquad
 a_i=\lfloor i^{1/8}\rfloor,\qquad B_i=S_i^X-S_{a_i}^X .
\]
Fix two sufficiently large absolute constants \(B,C_0\), in this
order. By omitting the first \(a_i\) coordinates in \(B_i\) we
ensure that each coordinate occurs in only a bounded number of
the conditions below, with a bound depending on its index but
independent of \(N\). Impose at step \(i\) the conditions
\begin{equation}\label{ax28maj:event}
 |X_i|\le Bi,\qquad B_i\ge
 \begin{cases}
  i^{1/3}-C_0 &(1\le i<N),\\
  2\sqrt N &(i=N).
 \end{cases}
\end{equation}
For \(0\le r\le N\) let \(E_r\) consist of the first conditions
for \(i>r\) and the second conditions for \(i>r\) with \(a_i\ge r\).
Thus \(E_r\) depends only on \(X_{r+1},\ldots,X_N\).
Let \(\mathbb P_0\) be the law of independent centered real Gaussian
variables of variance \(1/2\), and put \(p_N=\mathbb P_0(E_0)\).

\begin{lemma}[Gaussian partial sums]\label{ax28maj:walklem}
One has
\begin{equation}\label{ax28maj:prob}
 p_N\asymp (1+N)^{-1/2},\quad S_N^X\ge\sqrt N,\quad
 S_i^X\ge \tfrac12 i^{1/3}-C_1\quad(1\le i\le N,\ X\in E_0)
\end{equation}
with an absolute \(C_1\). If the variables have real means \(b_l\)
and the same variances and independence, denote their law by
\(\mathbb P_b\) and put \(D=\sum_l|b_l|\). Then
\begin{align}
 \mathbb P_b(E_r)&\ll (1+r)^4(1+D)p_N,\notag\\
 \mathbb E_b\big((1+|X_i|)\ind_{E_0}\big)
    &\ll (1+D)^2p_N\qquad(1\le i\le N).
 \label{ax28maj:drift}
\end{align}
\end{lemma}

\begin{proof}
\proofstep{The upper bounds}
The two bounds for \(S_i^X\) on \(E_0\) follow from
\(\sum_{l\le a_i} Bl\ll B i^{1/4}\). On \(E_r\), the same argument
gives \(S_i^X-S_r^X\ge-C_1\) for \(i\ge(r+1)^8\).
For a centered Gaussian walk of variance \(1/2\) per step, started
at \(x\ge0\), the probability of staying nonnegative for \(m\)
steps is \(O((1+x)/\sqrt{1+m})\). Indeed, stopping at the first
negative position or at \(m\) shows that the expectation of the
final position on survival, with the indicator included, is at
most \(x+O(1)\).

At a first crossing from any nonnegative
position the conditional expectation of the absolute value
of the new position is bounded, since
\(\mathbb P_0(X_1>u+v)/\mathbb P_0(X_1>u)\le e^{-v^2}\)
for \(u,v\ge0\). On the other hand the positive part of the
final position and the survival indicator are increasing in each
increment. Their covariance is nonnegative, by the one variable
inequality applied successively to the independent increments.
The expected positive part is \(\gg\sqrt m\) for \(m\ge1\).
This proves the estimate.

Subtracting the means lowers the required boundary by at
most \(D\).
Starting the estimate at \((r+1)^8\) gives an expected initial
absolute position \(O((1+r)^4)\) for the centered walk. If this
starting time exceeds \(N/2\), use the trivial estimate. This
proves the first bound of \eqref{ax28maj:drift} with
\((1+N)^{-1/2}\) in place of \(p_N\).
For the second, fix \(X_i=x\) and delete that increment. All the
partial sums of the remaining centered walk must be at least
\(-C_1-D-|x|\) on \(E_0\). The same estimate followed by integration
in \(x\) proves the assertion with the same replacement.

\proofstep{A lower bound}
Let \(Y_i\) be independent centered Gaussian variables of variance
\(1/2\). Set \(T_0=0,\ T_i=\sum_{j\le i}Y_j\), let \(\tau\) be the
first \(i\) with \(T_i<0\), and put \(q_m^+=\mathbb P(\tau>m)\).
The minimum of \(T_0,\ldots,T_m\) is unique almost surely.
It occurs at \(j\) with probability \(q_j^+q_{m-j}^+\), by
reversing and negating the increments preceding this minimum.
Consequently
\[
 \left(\sum_{m\ge0}q_m^+z^m\right)^2=\frac1{1-z},\qquad
 q_m^+=4^{-m}\binom{2m}{m}\asymp(1+m)^{-1/2}.
\]
With \(\mathcal A=\{\tau>N\}\) we claim that
\begin{equation}\label{ax28maj:conditional}
 \mathbb E(|T_i|\mid\mathcal A)\ll\sqrt i,\qquad
 \mathbb P(|Y_i|>u\mid\mathcal A)\ll e^{-u^2/2}
 \quad(1\le i\le N,\ u\ge0).
\end{equation}
In fact
\[
 \mathbb E(T_{\min(i,\tau)}^2)
     =\frac12\sum_{j=0}^{i-1}q_j^+\ll\sqrt i
\]
by expanding the square of the stopped sum. For \(i\le N/2\)
the probability of survival after step \(i\), conditional on
the walk up to that step with \(\tau>i\), is
\(O((1+T_i)/\sqrt N)\) by the upper bound. Hence
\[
 \mathbb E(|T_i|\ind_{\mathcal A})
 \ll N^{-1/2}\mathbb E\big((1+T_i^2)\ind_{\{\tau>i\}}\big)
 \ll \sqrt{i/N}.
\]
For \(i>N/2\) use Cauchy--Schwarz and the same second moment
to bound the left side by \(O((\sqrt i\,q_N^+)^{1/2})\).
Finally, on fixing \(Y_i=x\) and deleting this increment, the
remaining walk must stay above \(-|x|\) on \(\mathcal A\).
Integrating the upper bound \(O((1+|x|)/\sqrt N)\) against the
Gaussian density for \(|x|>u\) proves \eqref{ax28maj:conditional}.

The events \(\mathcal A\) and \(T_N\ge4\sqrt N\) are increasing
in all the increments. By the same covariance inequality as
above,
\[
 \mathbb P(T_N\ge4\sqrt N\mid\mathcal A)
 \ge\mathbb P(T_N\ge4\sqrt N)=c_0'>0 ,
\]
where \(c_0'\) is independent of \(N\). By
\eqref{ax28maj:conditional} choose \(B\) so large that on
\(\mathcal A\) the conditional probability of violating any
of the bounds \(|Y_i|\le Bi/2\) is less than \(c_0'/2\).
Let \(\mathcal A'\) be the intersection of \(\mathcal A\)
with these bounds and \(T_N\ge4\sqrt N\).

With \(v_i=2(i^{1/3}-(i-1)^{1/3})\) the vector
\((Y_i+v_i)_i\) belongs to \(E_0\) on \(\mathcal A'\), by taking
\(B\ge4\) and then \(C_0\) sufficiently large. Indeed the partial
sums are at least \(2i^{1/3}\), and the omitted initial sum has
absolute value \(O(Bi^{1/4})\). At \(i=N\) we have
\(B_N\ge 4\sqrt N-O(BN^{1/4})\ge2\sqrt N\)
for sufficiently large \(N\). Also
\(\sum_i v_i^2\ll1\), and summation by parts gives
\[
 \mathbb E\left(\left|\sum_i v_iY_i\right|\ \bigg|\ \mathcal A'\right)
 \ll v_N\sqrt N+\sum_{i<N}(v_i-v_{i+1})\sqrt i\ll1.
\]
Changing the Gaussian density and applying Jensen's inequality
on \(\mathcal A'\) now gives
\[
 p_N\ge
 \mathbb E\left(\ind_{\mathcal A'}
      \exp\left(-2\sum_i v_iY_i-\sum_i v_i^2\right)\right)
 \gg (1+N)^{-1/2}.
\]
This completes the proof.
\end{proof}

\subsection{Polynomial bounds for the weight}\label{ax28maj:polys}

In this subsection, we approximate the weights in
\eqref{ax28maj:event} by polynomials. These bounds permit the
use of Lemma~\ref{ax28maj:transfer} below. For \(k=1,2\) define
\[
 F_{r,k}(X)=\exp\left(k(N-r)-2k\sum_{i>r}X_i\right)\ind_{E_r}.
\]
In particular \(F_{0,2}=F_{0,1}^2\). By \eqref{ax28maj:prob},
\begin{equation}\label{ax28maj:omit}
 F_{0,1}\le C\exp(r-r^{1/3})F_{r,1}\qquad(0\le r\le N).
\end{equation}
The next approximation keeps the degree in each early variable
bounded independently of \(N\). For complex numbers \(\nu_i\)
let \(\mathcal G_\nu\) denote integration in the variables \(i>r\)
against
\[
 \prod_{i>r}\left(\pi^{-1/2}\exp(-(X_i-\nu_i)^2)\,dX_i\right)
 \quad\text{on }\mathbb R^{N-r}.
\]
Set
\[
 L_{r,k}(X)=\exp\left(k(N-r)-2k\sum_{i>r}X_i\right).
\]

\begin{lemma}[Polynomial majorants and minorants]\label{ax28maj:envelope}
Let \(0<\varepsilon_{\rm app}<1\) be the error allowed
in the polynomial approximation. There exist real polynomials
\(P_{r,k}^-\le F_{r,k}\le P_{r,k}^+\) in \(X_i,\ i>r\), each
of degree at most \(C_{\varepsilon_{\rm app}}(1+i)^{C_{\varepsilon_{\rm app}}}\) in \(X_i\).
For \(\mu_i\in\mathbb C,\ |\mu_i|\le 8\), and
\(D=\sum_{i>r}|\mu_i|\), both signs satisfy
\begin{align}
 \left|e^{(k^2-k)(N-r)}\mathcal G_{k+\mu}(P_{r,k}^\pm)\right|
 &\ll (1+r)^4e^{CD}p_N,\label{ax28maj:gupper}\\
 \left|e^{(k^2-k)N}\mathcal G_{k+\mu}(P_{0,k}^\pm)-p_N\right|
 &\ll (\varepsilon_{\rm app}+D)e^{CD}p_N\qquad(r=0).
 \label{ax28maj:gmain}
\end{align}
The constants in these two bounds are absolute.
\end{lemma}

\begin{proof}
\proofstep{Approximation in one variable}
We give the details since a fixed error in each prime interval
would not suffice. In this proof take
\(\delta_i=c_2\varepsilon_{\rm app}(1+i)^{-60}\) with a sufficiently small
absolute \(c_2>0\), and \(q_i^\circ=1000(1+i)^2\).
For each interval or half-line condition on \(Z=X_i\) or
\(Z=B_i\) in \eqref{ax28maj:event} there exist nonnegative
polynomials \(U,V\) of degrees \(\ll_{\varepsilon_{\rm app}}(1+i)^{C}\)
such that, for its indicator \(J\),
\begin{equation}\label{ax28maj:one}
 0\le U-J\le V,\qquad
 \|U\|_{q_i^\circ}\le1+\delta_i,\quad
 \|V\|_{q_i^\circ}\ll1,\quad \|V\|_8\le\delta_i .
\end{equation}
These norm bounds hold for any independent Gaussian coordinates
of variance \(1/2\) with means of absolute value at most \(8\).
Omit the vacuous second condition at \(i=1\).

Here is an explicit construction. Take Lipschitz majorants in
\([0,1]\) for \(J\) and \(1-J\) which equal the respective
indicators outside intervals of width \(\eta\) about the endpoints,
with Lipschitz constants at most \(2/\eta\). Choose
\(\eta=c_3\delta_i^{10}\) for a sufficiently small absolute
\(c_3\). On \([-M,M]\), where
\[
 M=C_3(i+\sqrt{i q_i^\circ d}),
\]
approximate each majorant within \(\eta\) by a real polynomial
of degree \(d\). Indeed substitute \(Z=M\cos v\) and convolve
with the Fej\'er kernel of degree \(d\). Its first absolute moment
on \([-\pi,\pi]\), with normalized measure, is
\(O(\log(2+d)/(1+d))\) by the bound
\(O(\min(d+1,1/((d+1)v^2)))\). The even trigonometric polynomial
is a polynomial in \(\cos v\). Thus \(d\) sufficiently large
but polynomial in \(i,(\varepsilon_{\rm app})^{-1}\) suffices, with \(C_3\)
a large absolute constant.

Square the two approximating polynomials and add
\(3\eta+(Z/M)^{2d}\) to each, obtaining \(U,U'\), respectively.
They majorize the two indicators everywhere. Take \(V=U+U'-1\).
To check the norms, \(\|Z\|_q\ll i+\sqrt{iq}\) for \(q\ge1\).
Outside \([-M,M]\) the approximating polynomials are bounded by
\((C|Z|/M)^d\), by expanding in the cosines above and using the
recursion for \(\cos(lv)\).

Hence the \(q_i^\circ\)-norms of the
squares there and of \((Z/M)^{2d}\) everywhere are \(O(2^{-d})\)
on choosing \(C_3\) large. Inside the interval, apart from the
added power, \(U,U'\le1+O(\eta)\) and \(V=O(\eta)\) off the
endpoint neighborhoods. Each nonconstant \(Z\) has density
bounded by an absolute constant. This proves \eqref{ax28maj:one}
after increasing \(d\) if necessary.

We also use a nonnegative polynomial \(T_i(X_i)\) for the
factor \(e^{k-2kX_i}\). Writing \(T_i^*=T_i e^{-k+2kX_i}\),
we may arrange
\[
 1\le T_i^*\le1+\delta_i\quad (|X_i|\le Bi),\qquad
 \|T_i^*\|_{q_i^\circ}\le1+\delta_i
\]
with the same degree bound. In fact take
\[
 T_i=e^k(1+\delta_i/2)
          \left(\sum_{l=0}^d(-kX_i)^l/l!\right)^2 .
\]
After multiplication of the inner sum by \(e^{kX_i}\), its
error from one is at most
\(e^{2k|X_i|}|kX_i|^{d+1}/(d+1)!\). On the indicated interval
and in \(L^{2q_i^\circ}\) this is at most \(\delta_i/100\) for sufficiently
large polynomial \(d\) in \(i,(\varepsilon_{\rm app})^{-1}\). For the latter
claim use Cauchy--Schwarz and the Gaussian moment bound, giving
\(e^{O(q_i^\circ)}(C\sqrt{q_i^\circ/(d+1)})^{d+1}\).

\proofstep{Products of the approximations}
For step \(i>r\) let \(J_i\) denote the indicator of the
conditions retained at this step. Use \(U_l,V_l\) for the
approximations of its one or two conditions, indexed here by
\(l\). Put
\[
 A_i=T_i\prod_l U_l,\qquad
 R_i=T_i\left(\delta_i\prod_l U_l+
                         \sum_l V_l\prod_{l'\ne l} U_{l'}\right).
\]
Use a star for division by \(e^{k-2kX_i}\). By construction
\begin{align}
 0&\le A_i^*-J_i\le R_i^*,\notag\\
 \|A_i^*\|_{q_i^\circ/4}&\le1+C\delta_i,\qquad
 \|R_i^*\|_{q_i^\circ/4}\ll1,\qquad \|R_i^*\|_2\ll\delta_i .
 \label{ax28maj:small}
\end{align}
The first bound uses the constraint on \(X_i\) whenever \(J_i=1\).
The others follow by H\"older. Define
\[
 P_{r,k}^+=\prod_{i>r} A_i,\qquad
 P_{r,k}^-=P_{r,k}^+-\sum_{j>r} R_j
                              \prod_{\substack{i>r\\ i\ne j}} A_i .
\]
They bound \(F_{r,k}\) pointwise. Since \(X_l\) occurs in \(B_i\)
only for \(l\le i<l^8\), the degrees satisfy the required estimates.

For any real means \(b_i\) of modulus at most \(8\), set
\(D_b=\sum_{i>r}|b_i|\), taking the means with \(i\le r\) to be
zero. We claim
\begin{equation}\label{ax28maj:polyerror}
 \mathbb E_b\left(\frac{P_{r,k}^+-P_{r,k}^-}{L_{r,k}}\right)
                   \ll\varepsilon_{\rm app}(1+D_b)p_N .
\end{equation}
Fix the marked index \(j\) of \(R_j^*\) in this difference.
In the product after \(j\) replace the factors \(A_i^*\) by
\(J_i\) successively from the last index downwards, retaining
the error terms. Each resulting summand has a last error at
\(l\ge j\), bounded by \(R_l^*\), and has only the indicators
\(J_i\) for \(i>l\). For \(l=j\) this includes the term with no
later error. The earlier factors are \(A_i^*\), with at most one
replaced by \(R_j^*\).

Their product has bounded \(L^2\)-norm
by \eqref{ax28maj:small} and \(\sum_i 4/q_i^\circ<1/2\).
These factors and \(R_l^*\) depend only on variables up to \(l\).
The conditions imposed for \(i>l\) include all those defining
\(E_l\), so \(\prod_{i>l}J_i\le\ind_{E_l}\).
The latter event is independent of the first \(l\) variables.
By \eqref{ax28maj:drift} its probability is at most
\(C(1+l)^4(1+D_b)p_N\).
Independence and Cauchy--Schwarz now bound the summand by this
quantity times \(C\delta_l\). Summing over \(j\le l\) proves
\eqref{ax28maj:polyerror}.

\proofstep{Complex means}
Completing the square gives, for either polynomial \(P\),
\[
 e^{(k^2-k)(N-r)}\mathcal G_{k+\mu}(P)
  =\mathbb E_0\left(\frac{P}{L_{r,k}}\,D_\mu(X)\right),\qquad
 D_\mu(X)=\exp\sum_{i>r}(2\mu_i X_i-\mu_i^2-2k\mu_i).
\]
The absolute value of \(D_\mu\) times the centered density is at
most \(e^{CD}\) times the density of real means \(\Rea\mu_i\).
Apply \eqref{ax28maj:polyerror} and \eqref{ax28maj:drift} to obtain
\eqref{ax28maj:gupper}. For \(r=0\), replace \(P/L_{0,k}\) by
\(\ind_{E_0}\) with error \(O(\varepsilon_{\rm app} e^{CD}p_N)\). Differentiate
\(D_{u\mu}\) for \(0\le u\le1\). The absolute value of its derivative
is at most \(C|D_{u\mu}|\sum_i|\mu_i|(1+|X_i|)\). The second
estimate of \eqref{ax28maj:drift} gives
\(\mathbb E_0(\ind_{E_0}|D_\mu-1|)\ll De^{CD}p_N\), as required.
\end{proof}

\subsection{Prime sums and the limiting integrals}
\label{ax28maj:limits}

In this subsection, we compute the effect of inserting a
polynomial in the real parts of the prime sums into the
moments of Proposition~\ref{ax28ls:mom}. Choose \(0<\gamma<1/100\), \(L\ge 2\), and put
\[
 H_i=\gamma e^{1-i},\qquad
 N\ge N_*,\qquad \vartheta=H_{N+1}/L .
\]
Here \(N_*\) is an absolute integer to be fixed below. We
write \(N(T,F)\) for the zero count. We choose \(N\) in
Section~\ref{ax28ls:conclusion}, in terms of either \(n\)
or \(\epsilon\). Write \(\mathrm i=\sqrt{-1}\)
to distinguish it from an interval index. For real \(\alpha_i\) take
\begin{equation}\label{ax28maj:primes}
 X_i(t;\alpha_i)=\Rea\sum_{H_{i+1}<x_p\le H_i}
              \lambda_F(p)p^{-s_t}e^{-\mathrm i\alpha_i x_p}.
\end{equation}
Put
\[
 m_0(t)=\sqrt{\vartheta/A}\,M_{P_\vartheta}(t),\qquad
 m_1(t)=\vartheta^{-1}\partial m_0(t).
\]
Thus \(m_1\) is obtained from \(m_0\) by replacing \(P_0(u)\)
by \(-\mathrm i uP_0(u)\).

\begin{lemma}[Insertion of prime sums]\label{ax28maj:transfer}
Let \(P\) be a fixed polynomial in the coordinates \(X_i,\ i>r\),
of degrees at most \(D_i\) in the indicated variables, and put
\(b=\sum_{i>r}D_iH_i\). Let \(W\) be as in
\eqref{ax28ls:polys}, \(k=1,2\), \(l=0,1\), and suppose
\begin{equation}\label{ax28maj:length}
 k(\vartheta+b_W)+b<\tau_n .
\end{equation}
Then
\[
 \left[|m_lD_W|^{2k}P(X(t;\alpha))\right]_w
\]
converges in the first mean. Its limit is the integral in the
proof of Lemma~\ref{ax28dg:diag}, with the following factors
\begin{equation}\label{ax28maj:int}
 \left(\frac{\vartheta}{A}\right)^k
 \prod_{a,c=1}^k\frac{(s_a+w_c)(z_a+t_c)}
                         {(s_a+t_c)(z_a+w_c)}
 \ \mathcal G_{k+\mu}(P).
\end{equation}
Here \(s_a,t_c\) are on the line of real part one,
\(z_a=Z_a/\vartheta,\ w_c=Y_c/\vartheta\) with
\(\Rea Z_a=\Rea Y_c=1\). Integrate against the transforms of
\(W,\overline W\) at \(s_a,t_c\), and of
\((-\mathrm i u)^lP_0(u)\) and its conjugate at \(Z_a,Y_c\),
using the measure
\[
 \prod_{a=1}^k \frac{ds_a\,dZ_a}{(2\pi\mathrm i)^2}
 \prod_{c=1}^k \frac{dt_c\,dY_c}{(2\pi\mathrm i)^2}.
\]
The substitutions for \(z_a,w_c\) cancel the factors
\(\vartheta\) from their transforms. Here \(k+\mu\) denotes the vector with coordinates
\(k+\mu_i\), given by
\begin{align}
 k+\mu_i
 =\frac12\int_{H_{i+1}}^{H_i}
 &\left(e^{\mathrm i\alpha_i x}
          \sum_{a=1}^k(e^{-s_a x}-e^{-z_a x})\right.\notag\\
 &\left.\quad+e^{-\mathrm i\alpha_i x}
          \sum_{c=1}^k(e^{-t_c x}-e^{-w_c x})\right)\frac{dx}{x}.
 \label{ax28maj:means}
\end{align}
The convergence holds also after averaging the shifts against a
fixed probability measure. When \(k=1\) and
\(2b_W+\vartheta+b<1\), the same assertions under
\eqref{ax28ls:away} hold with
\(\left|2\Rea(e^{\mathrm i\phi_F}D_W)\right|^2\)
in place of \(|D_W|^2\) and twice the limit.
\end{lemma}

\begin{proof}
\proofstep{Insertion of the prime factors}
Expand a monomial in the real parts in \eqref{ax28maj:primes}
as a sum of products of a Dirichlet polynomial and a conjugate
one. The lengths of the two polynomials, including the \(k\)
copies of \(M_{P_\vartheta}D_W\) on each side with the indicated
change of \(P_0\), have exponents bounded by the left side of
\eqref{ax28maj:length}. The reduction to the squarefree diagonal
in \eqref{ax28ls:diag} holds for these mixed products, by
polarization.

We justify the bounds used in that reduction.
The number of inserted prime factors is fixed in the height
limit. At primes in their intervals, before contour inversion
one has the local norm majorants of \eqref{ax28ls:eulerbound}
with the additional allowance \(C(1+j)^C\) at exponent \(j>0\).
Indeed the extra factors are prime operators with coefficients
of modulus at most one, and one sums over only boundedly many
choices of inserted factors at a prime.

One can obtain a
multiplicative majorant by allowing every subset of the extra
factors at each prime, without requiring that a given factor
occur at just one prime. The extra Euler product is
bounded by
\(\exp(C\sum_{H_{N+1}<x_p\le H_1}1/p)\), bounded for fixed
\(n\) and the other parameters. For \(\xi<n\vartheta\) the small
primes are unchanged, and the contribution from additional repeated primes is
\(O(\sum_{p\ge T^\xi}p^{-2})\) times the product bound.

The divisor bound for each Hecke coefficient still holds, and
on the retained squarefree indices the scalar convolution is
bounded, since the number of factors is bounded. Thus
\eqref{ax28ls:remove}, \eqref{ax28ls:rough} and
Proposition~\ref{ax28cv:l1} give the asserted diagonal reduction.
The upper estimates are independent of the shifts.

\proofstep{The diagonal with the insertions}
Compute the moments by inserting formally
\(\exp(\sum_{i>r}u_iX_i)\) and differentiating at zero. This
is a coefficient identity, requiring only finitely many powers
of the \(u_i\). In the local factor on the squarefree diagonal
the two sums in \eqref{ax28ls:scalar} and its conjugate acquire
the additions \(u_i e^{-\mathrm i\alpha_i x_p}/2\) and
\(u_i e^{\mathrm i\alpha_i x_p}/2\) for a prime in interval \(i\).
Indeed only a single insertion on each side can occur at a
squarefree prime. Multiplying and retaining the linear term in
\(1/p\), the extra factor in the limit of the Euler product is
\[
 \exp\sum_{i>r}\big((k+\mu_i)u_i+u_i^2/4\big).
\]
Here \(\sum_{H_{i+1}<x_p\le H_i} f(x_p)/p\) tends to
\(\int_{H_{i+1}}^{H_i} f(x)\,dx/x\) for continuous \(f\), by
Mertens' formula. The quadratic errors in \(1/p\) on these
intervals tend to zero uniformly for bounded auxiliary variables.
The unchanged product gives \eqref{ax28ls:limprod}. The extra
factor is the moment generating function for \(\mathcal G_{k+\mu}\).
The preceding product bounds justify inversion and dominated
convergence, also for the averaged shifts.

For the last assertion
the phase in the additional term has derivative at least
\((1-2b_W-\vartheta-b)\ell+O(1)\) by \eqref{ax28ls:phase}.
Indeed the extra term comes from \(e^{2\mathrm i\phi_F}D_W^2\)
multiplied by \(|m_l|^2\) and the prime polynomial.
The higher derivatives of its phase of orders \(j\ge2\) are
\(O_j(T^{1-j})\) by \eqref{ax28ls:phase}. Repeated integration
by parts in \(t/T\) saves any fixed power of \(T\), uniformly
in the shifts. This absorbs the polynomial bound on the number
and size of the coefficients.
\end{proof}

\subsection{A positive weight and bounds for the transition}
\label{ax28maj:bounds}

In this subsection, we smooth the weight in the height
variable and prove the
estimates for the derivatives in Lemma~\ref{ax28ls:diff}.
Let \(0<\sigma<1\) be a sufficiently small absolute number.
In all the intervals take a common shift
\[
 \alpha_i=\sigma y/\gamma,\qquad d\nu(y)=\tfrac12 e^{-|y|}\,dy.
\]
Define
\begin{equation}\label{ax28maj:weight}
 V(t)^2=\int F_{0,1}(X(t;\alpha))\,d\nu(y),\qquad
 m(t)=p_N^{-1/2}m_0(t)V(t),\qquad V\ge0 .
\end{equation}
The factor \(\exp(-2\sum X_i)\) in this weight cancels the
constant part of the Gaussian means in \eqref{ax28maj:means}
when estimating a second moment. For the fourth moment the same
cancellation occurs on squaring the weight, with the extra
factor \(e^{-2N}\) in \eqref{ax28maj:gupper}.
The function \(V\) is bounded for fixed \(N\) and Lipschitz,
and
\begin{equation}\label{ax28maj:weightder}
 |\partial V|\ll(\gamma/\sigma)V\qquad\text{almost everywhere}.
\end{equation}
Indeed \(F_{0,1}\) is bounded on account of \eqref{ax28maj:event}.
Replacing \(t\) by \(t+u/\ell\) translates \(y\) by
\(u\gamma/\sigma\) in the argument of \(F_{0,1}\).
The density changes by factors between
\(\exp(-C|u|\gamma/\sigma)\) and \(\exp(C|u|\gamma/\sigma)\).
In particular
\[
 e^{-|u|\gamma/(2\sigma)} V(t)\le V(t+u/\ell)
                      \le e^{|u|\gamma/(2\sigma)} V(t),
\]
which proves \eqref{ax28maj:weightder}, including the case
where \(V\) vanishes.

Fix a small positive \(d_0<1/100\). For \(0\le r\le N\)
and \(0\le j\le2\) put
\begin{align}
 d_r&=d_0\exp(-r+r^{1/3}/2),\qquad
 W_{j,{\rm e}}=q_j(Q_\vartheta-\psi_{d_N}),\notag\\
 \mathcal R_F(w)&=p_N^{-1}
  \sum_{l=0}^1\sum_{j=0}^2[V^2|m_l D_{W_{j,{\rm e}}}|^2]_w .
 \label{ax28maj:widths}
\end{align}
We will treat the last interval in two ways. To allow the
choice of the height interval to depend on \(F\), we also
allow \(w\) to be a convex combination of a fixed finite
list of nonnegative smooth weights of integral one. In estimates
using \eqref{ax28ls:away}, each weight occurring with positive
coefficient must satisfy that condition for \(F\).

\begin{proposition}[The mollified derivatives]\label{ax28maj:moments}
Given any sufficiently small \(\eta_0>0\), we can fix
\(d_0,\gamma,\sigma,L,N_*\) independently of \(n\) so that
the following assertions hold for every fixed \(n\ge2\)
and \(N\ge N_*\). For each fixed weight \(w\) we have
\begin{equation}\label{ax28ee:lastmass}
 \limsup_{T\to\infty}\mathcal E(\mathcal R_F(w))
   \ll d_0\sqrt N\,e^{-2\sqrt N+N^{1/3}/2}.
\end{equation}
If \(1/2+2\vartheta<\tau_n\), then
\(\mathcal R_F(w)\le\eta_0^2/4+o_{\rm p}(1)\).
For all the above weights, including the convex combinations,
on forms satisfying \eqref{ax28ls:away} and
\(\mathcal R_F(w)\le\eta_0^2\) we have
\begin{align}
 [|m\partial^jZ|^2]_w&=\mu_{2j}+O(\eta_0)+o_{\rm p}(1)
                                      &&(0\le j\le2),\notag\\
 [|m(\partial Z-S)|^2]_w
 &\le \mu_2-\mu_*+O(\eta_0)+o_{\rm p}(1),\notag\\
 [|(\partial m)\partial Z|^2]_w&\ll\eta_0^2+o_{\rm p}(1),\notag\\
 [|mS|^4]_w&\ll_{\eta_0} p_N^{-1}+o_{\rm p}(1).
 \label{ax28maj:mom}
\end{align}
Except for the indicated dependence in the fourth moment, the
constants outside \(o_{\rm p}(1)\) are absolute.
\end{proposition}

\begin{proof}
\proofstep{Bounds for the contour integrals}
In Lemma~\ref{ax28maj:transfer} put
\(U=1+\sum_a(|s_a|+|t_a|)\). From \eqref{ax28maj:means},
\(|\mu_i|\le 3k\), and for \(D=\sum_{i>r}|\mu_i|\) one has
\begin{equation}\label{ax28maj:Dbound}
 D\ll \log(1+U H_{r+1})+e^{-L}
             +\sigma |y|e^{-r}.
\end{equation}
In fact for the first exponentials in the sums use
\(|e^{-sx}-1|\le\min(2,|s|x)\), and integrate the other
exponentials in absolute value with \(x\ge L\vartheta\).
For the common shift, the change is bounded by a constant
times \(\sigma |y|H_{r+1}/\gamma=\sigma |y|e^{-r}\).
For each fixed absolute \(C\), taking \(\sigma\) sufficiently
small, the averages of \(e^{CD}\) and
\((\varepsilon_{\rm app}+D)e^{CD}\) are at most
\begin{align}
 &C'(1+U H_{r+1})^{C'},\notag\\
 &C'(\varepsilon_{\rm app}+U H_{r+1}+e^{-L}+\sigma)
                                      (1+U H_{r+1})^{C'},
 \label{ax28maj:aver}
\end{align}
respectively. This follows from the convergence of
\(\int_{\mathbb R}(1+|y|)e^{|y|/2}\,d\nu(y)\).
Also, directly from the denominators in \eqref{ax28maj:int},
\begin{equation}\label{ax28maj:rat}
 \vartheta\left|\frac{(s_a+w_c)(z_a+t_c)}
                      {(s_a+t_c)(z_a+w_c)}\right|
 \ll \frac{(1+|Z_a|+|Y_c|+\vartheta U)^2}{|s_a+t_c|}.
\end{equation}
The transforms in \(Z_a,Y_c\) are fixed and rapidly decreasing.

\proofstep{Lengths}
Take the polynomials of Lemma~\ref{ax28maj:envelope}. Their
length contribution in Lemma~\ref{ax28maj:transfer} satisfies
\[
 b\le C_{\varepsilon_{\rm app}}(1+r)^{C_{\varepsilon_{\rm app}}}H_{r+1}.
\]
Use \eqref{ax28maj:widths}. Consecutive ratios lie between \(e^{-1}\) and \(e^{-1/2}\).
Since \(\exp(r^{1/3}/2)\) eventually exceeds any fixed polynomial
in \(r\), by making \(\gamma\) sufficiently small we have
\begin{equation}\label{ax28maj:allowed}
 b+2\vartheta+H_{r+1}\le d_r,\qquad
 2b_{q_1\chi}+b+2\vartheta<1/2\quad(r=0\text{ in the second bound}).
\end{equation}
Here \(b_{q_1\chi}<1/4\) is fixed. Use \(\psi_d\) of
Section~\ref{ax28ls:derivatives}. For \(k=1\) any weight supported for
\(v\ge0\) in \(v\le1/2-2d_r\) satisfies both length conditions
in Lemma~\ref{ax28maj:transfer} at this value of \(r\).

\proofstep{The main part}
For \(W=q_j\psi_{d_0}\) or \(q_1(\psi_{d_0}-\chi)\) apply the
two pointwise polynomial bounds for \(F_{0,1}\) to the integrals
with weight \(V^2\). They give upper and lower bounds which
converge in probability by Lemma~\ref{ax28maj:transfer}.
By \eqref{ax28maj:gmain}, \eqref{ax28maj:aver} and
\eqref{ax28maj:rat}, after division by \(p_N\) each limiting
bound differs from the integral without the prime insertions
by at most
\[
 C_{d_0}(\varepsilon_{\rm app}+\gamma+e^{-L}+\sigma).
\]
Indeed \(W\) is fixed for fixed \(d_0\), so its transforms
absorb the powers of \(U\). By \eqref{ax28ls:second} with
\(P=P_\vartheta\), the unmodified integral for \(l=0\),
including the factor two for the real part, is
\(2\int_0^\infty |W(v)|^2\,dv+O_{d_0}(\vartheta)\).
For \(l=1\) the same argument with \(-\mathrm i uP_0(u)\) in
place of \(P_0\) gives a bounded integral. Thus, on making
\(\varepsilon_{\rm app},\gamma,\sigma,e^{-L}\) sufficiently small and then
taking \(N_*\) sufficiently large,
\begin{align}
 \left[|m|^2\left|2\Rea(e^{\mathrm i\phi_F}D_W)\right|^2\right]_w
 &=2\int_0^\infty |W|^2+O(\eta_0)+o_{\rm p}(1),\notag\\
 p_N^{-1}\left[V^2|m_1D_W|^2\right]_w&\ll 1+o_{\rm p}(1).
 \label{ax28maj:core}
\end{align}
The constant in the second bound may be taken absolute since
the leading integral for \(m_1\) is a fixed multiple of
\(\int |W|^2\), and the terms involving \(W'\) tend to zero
for fixed \(d_0\).

\proofstep{The transition}
For \(1\le r\le N\) put \(W_r=q_j(\psi_{d_r}-\psi_{d_{r-1}})\),
using extensions which agree to the left of zero. Its transform
on the line of real part one satisfies
\[
 |\widetilde W_r(s)|\ll_A d_r(1+d_r|s|)^{-A}
\]
for any fixed \(A>0\), with absolute constants for the fixed
cutoff. The same holds for the conjugate. By
\eqref{ax28maj:omit}, \eqref{ax28maj:gupper} and
Lemma~\ref{ax28maj:transfer} with the upper polynomial for
\(F_{r,1}\), for \(l=0,1\) we have
\begin{equation}\label{ax28maj:transition}
 p_N^{-1}\left[V^2|m_lD_{W_r}|^2\right]_w
 \ll e^{r-r^{1/3}}(1+r)^4d_r\log(2/d_r)+o_{\rm p}(1).
\end{equation}
Indeed, in \eqref{ax28maj:aver} and \eqref{ax28maj:rat} we have
\(H_{r+1},\vartheta\le d_r\), so the powers of \(1+d_r U\)
are absorbed by the transforms. The two remaining integrations
are bounded by
\[
 C d_r^2\iint_{\mathbb R^2}
 \frac{(1+d_r|x|)^{-3}(1+d_r|y|)^{-3}}
      {1+|x+y|}\,dx\,dy\ll d_r\log(2/d_r)
\]
by convolution and integration in \(x+y\).

\proofstep{The last interval}
On \(E_0\) we have \(S_N^X\ge\sqrt N\). Therefore \(V^2\le
\exp(N-2\sqrt N)\) pointwise. For \(W=W_{j,{\rm e}}\) we have
\(W(0)=0\), \(\int_0^\infty|W|^2\ll d_N\) and
\(\int_0^\infty|W'|^2\ll 1/\vartheta\). The functions defining
\(m_l\) before the factor \(\sqrt{\vartheta/A}\) have squared
norms \(O(\vartheta)\) and squared derivative norms
\(O(1/\vartheta)\). Since \(\vartheta\le d_N\) and
\(\vartheta+b_W\le1/2+2\vartheta<3/4\), Lemma~\ref{ax28ee:sharp}
gives, for every fixed \(w\),
\[
 \limsup_{T\to\infty}\mathcal E\big([|m_lD_W|^2]_w\big)\ll d_N .
\]
The constant is absolute as \(\alpha_a\le1\). It follows that
\(\limsup_T\mathcal E(\mathcal R_F(w))\ll
p_N^{-1}e^{N-2\sqrt N}d_N\), proving \eqref{ax28ee:lastmass}.
If \(1/2+2\vartheta<\tau_n\), \eqref{ax28ls:second} gives
the stronger conclusion
\begin{equation}\label{ax28maj:last}
 \mathcal R_F(w)\ll p_N^{-1} e^{N-2\sqrt N}d_N+o_{\rm p}(1).
\end{equation}

\proofstep{The choice of constants}
By \eqref{ax28maj:widths} the sum over \(r\)
of the square roots of the deterministic bounds in
\eqref{ax28maj:transition} is
\[
 \ll \sqrt{d_0\log(2/d_0)}
           \sum_{r\ge1}(1+r)^3 e^{-r^{1/3}/4}
 \ll \sqrt{d_0\log(2/d_0)}
\]
with an absolute constant. The deterministic bound in
\eqref{ax28maj:last} is
\(O(d_0\sqrt{1+N}\exp(-2\sqrt N+N^{1/3}/2))\).
Take \(d_0\) first so that this sum is at most \(\eta_0\)
and \(d_0\le\eta_0\). Next choose \(\varepsilon_{\rm app},\sigma,e^{-L}\)
for \eqref{ax28maj:core}, and finally \(\gamma\)
for \eqref{ax28maj:allowed} and \eqref{ax28maj:core}, requiring
also \(\gamma/\sigma\le\eta_0\). Increase \(N_*\) so that
\eqref{ax28maj:core} holds, \(\vartheta\le\eta_0\), and the
last bound is at most \(\eta_0^2/4\) for all \(N\ge N_*\).

\proofstep{The derivatives and the fourth moment}
The error in Lemma~\ref{ax28ls:smooth} with \(\theta=\vartheta\)
remains \(o_{\rm p}(1)\) in the squared norms after multiplication
by \(p_N^{-1/2}V\), since this multiplier is bounded for fixed
\(N\). This holds simultaneously for every admissible member
of the finite list of weights. The same is true of the estimates
for the main part and the differences. Since the averages are
linear in \(w\), these estimates hold for their convex
combinations even if the coefficients depend on \(F\).

Use the triangle inequality for the weighted norm, first summing
the square roots of the bounds in \eqref{ax28maj:transition}
and then restoring the last interval. The complex polynomial
has norm at most \(\sqrt{\mathcal R_F(w)}\), so its contribution
after taking twice the real part has norm at most
\(2\sqrt{\mathcal R_F(w)}\le2\eta_0\) under the restriction
on \(\mathcal R_F(w)\).

Together with
\eqref{ax28maj:core} and \(|2\Rea z|\le2|z|\), this gives
the first two lines of \eqref{ax28maj:mom}, using
\eqref{ax28ls:short} and
\(2\int_{15/64}^{1/2}(1/2-v)^2\,dv=\mu_2-\mu_*\).
It also gives
\(p_N^{-1}[V^2|m_1\partial Z|^2]_w\ll1+o_{\rm p}(1)\).
Since \(\partial m_0=\vartheta m_1\), \eqref{ax28maj:weightder}
and the product rule give the third bound.

For the last bound use \(V^4\le\int F_{0,2}(X(t;\alpha))\,d\nu(y)\)
and \(|S|^4\le16|D_{q_1\chi}|^4\). Apply the upper polynomial
for \(k=2,r=0\), using \eqref{ax28maj:allowed}. Each of the four
ratios in \eqref{ax28maj:int} is bounded by
\(\vartheta^{-1}\) times the polynomial in \eqref{ax28maj:rat}.
The transforms for \(q_1\chi\) are fixed. By \eqref{ax28maj:gupper}
and \eqref{ax28maj:aver} the bound is
\[
 \ll p_N^{-2}\vartheta^{2-4}e^{-2N}p_N+o_{\rm p}(1)
   =(L/\gamma)^2 O(p_N^{-1})+o_{\rm p}(1).
\]
In particular the same estimates before imposing the
restriction on \(\mathcal R_F(w)\) give
\begin{equation}\label{ax28ee:rough}
 [|m\partial Z|^2]_w\ll 1+\mathcal R_F(w)+o_{\rm p}(1) .
\end{equation}
This follows by squaring the sum of the two bounds for
the norm from the main part with the differences and the
last interval. This proves the proposition.
\end{proof}

\subsection{Removal of neighborhoods of the simple zeros}
\label{ax28ls:conclusion}
In this subsection, we apply Proposition~\ref{ax28maj:moments}
to the differential inequality of Lemma~\ref{ax28ls:diff}.
We choose the intervals in the height variable to avoid the exceptional points
in \eqref{ax28ls:away} while keeping the weight bounded uniformly
in \(n\).

\begin{proposition}[The first estimate for the exceptional proportion]\label{ax28nf:prelim}
There is an absolute \(c>0\) for which \eqref{ax28maj:goal}
holds and, for each fixed \(0<\epsilon\le1/2\),
\begin{equation}\label{ax28ee:log}
 P_n\left(\frac c{1+\log(1/\epsilon)}\right)\ge1-\epsilon .
\end{equation}
\end{proposition}
\begin{proof}
\proofstep{A bounded weight in the height variable}
Choose \(2n\) centers \(y_j=-1+(j-1/2)/n\) for
\(1\le j\le2n\). Call an index \(j\) admissible for \(F\) if
the closed interval of radius \(1/(3n)\) about \(y_j\)
contains none of the points \(-t_{i,F}/T\). The intervals
are disjoint, so the number \(q_F\) of admissible indices
is at least \(n\). Fix a real smooth function \(\omega\)
of compact support in \((-1/4,1/4)\) with \(\int\omega^2=1\).
Put
\[
 \omega_j(v)=\sqrt n\,\omega(n(v-y_j)),\qquad
 \omega_F(v)=q_F^{-1/2}\!\!\sum_{j\ {\rm admissible}}\omega_j(v),
 \qquad w_F(v)=\omega_F(v)^2 .
\]
Then \(\int w_F=1\), \(\|w_F\|_\infty\le\|\omega\|_\infty^2\),
and \eqref{ax28ls:away} holds with \(c_0=1/(12n)\) on the
interval of radius \(1/(4n)\) about each admissible center.
For any nonnegative integrand \(Y_F\),
\begin{equation}\label{ax28ee:disjoint}
 [Y_F]_{w_F}\le\frac1n\sum_{j=1}^{2n}[Y_F]_{\omega_j^2}.
\end{equation}
Thus \eqref{ax28ee:lastmass} applies to \(w_F\) with at most
a factor two in the upper bound. Also, by \eqref{ax28ee:rough}
and \eqref{ax28ee:lastmass} for each fixed derivative weight
\((\omega_j')^2/\int(\omega_j')^2\) we have
\begin{equation}\label{ax28ls:wtprime}
 \|(\partial\,\omega_F(t/T))m\partial Z\|=o_{\rm p}(1).
\end{equation}
Indeed there are finitely many weights for fixed \(n\).
After multiplication by \((T\ell)^{-2}\) the term involving
\(\mathcal R_F\) tends to zero in probability by Markov's
inequality.

For the moment restrict to forms with
\(\mathcal R_F(w_F)\le\eta_0^2\), so that
Proposition~\ref{ax28maj:moments} holds for \(w_F\).

\proofstep{A short polynomial on the omitted set}
Take fixed \(R>1,\ c_4>0\), to be chosen below, and restrict to
forms satisfying
\begin{equation}\label{ax28ls:bad}
 N_0(T,F)\le c_4p_N N(T,F).
\end{equation}
Let \(\mathcal Z\) be the set of simple zeros of \(Z\) in
\([-T,T]\), and let \(E\) be the union of the intervals of
radius \(2R/\ell\) about them. Proposition~\ref{ax28u:pair}
gives \(N(T,F)=T\ell/\pi+O(T)\) uniformly on the spectral
set. Consequently
\begin{equation}\label{ax28ls:size}
 [\ind_E]_{w_F}\ll |E|/T\ll Rc_4p_N
\end{equation}
for all sufficiently large \(T\), with absolute constants.
Let \(0\le\eta\le1\) vanish at distance at most \(R/\ell\)
from \(\mathcal Z\), equal one outside \(E\), and vary
linearly in the distance between these bounds. Take
\(\eta=1\) for the empty set. Thus \(|\partial\eta|\le1/R\)
almost everywhere. Define
\[
 U(t)=\omega_F(t/T)\eta(t)m(t),\qquad
 X(t)=m(t)\partial Z(t),\qquad Y(t)=m(t)S(t).
\]
The function \(U\) satisfies Lemma~\ref{ax28ls:diff}, since
it is Lipschitz by \eqref{ax28maj:weightder} and its support is
compactly contained in \((-T,T)\).

We use the short polynomial only in a lower estimate.
Pointwise, \(\eta^2|X|^2\ge
 \eta^2(2\Rea(X\overline Y)-|Y|^2)\), whence
\begin{align}
 \|U\partial Z\|^2
 &\ge [|X|^2]_{w_F}-[|X-Y|^2]_{w_F}
                       -2[\ind_E |XY|]_{w_F}\notag\\
 &\ge \mu_*-O(\eta_0)-O_{\eta_0}((Rc_4)^{1/4})-o_{\rm p}(1).
 \label{ax28ls:lower}
\end{align}
Indeed the last integral on the first line is bounded by
\[
 [|X|^2]_{w_F}^{1/2}[|Y|^4]_{w_F}^{1/4}
                  [\ind_E]_{w_F}^{1/4}
 \ll_{\eta_0} (Rc_4)^{1/4}+o_{\rm p}(1)
\]
by \eqref{ax28maj:mom} and \eqref{ax28ls:size}. The factor
\(p_N^{-1/4}\) in the fourth moment bound cancels the factor
\(p_N^{1/4}\) from \eqref{ax28ls:size}.

\proofstep{Comparison of the constants}
For \(j=0,2\) the bound \(\eta\le1\) gives
\[
 \|U\partial^j Z\|^2\le\mu_{2j}+O(\eta_0)+o_{\rm p}(1).
\]
By the product rule, \eqref{ax28ls:wtprime} and
\eqref{ax28maj:mom},
\[
 \|(\partial U)\partial Z\|\ll R^{-1}+\eta_0+o_{\rm p}(1).
\]
Take \(a_0=1/9\), \(\beta_0=13/20\) in Lemma~\ref{ax28ls:diff}.
The last two bounds and \eqref{ax28ls:lower} give
\[
 2a_0(1+\beta_0)\mu_*-\mu_4-a_0^2\mu_0
 \le O(\eta_0+R^{-1})+O_{\eta_0}((Rc_4)^{1/4})+o_{\rm p}(1).
\]
The left side is strictly positive by Lemma~\ref{ns:short}.
Choose \(\eta_0\) sufficiently small, then \(R\) sufficiently
large, and finally \(c_4>0\) sufficiently small, so that the
deterministic errors are together smaller than half the left
side. All choices are absolute. Consequently the set satisfying both
\eqref{ax28ls:bad} and \(\mathcal R_F(w_F)\le\eta_0^2\)
has \(\mathcal E\)-mass tending to zero.

\proofstep{The two choices of the number of intervals}
For \eqref{ax28maj:goal} take
\(N=\max\{N_*,\lceil 2\log n\rceil\}\). Then
\(\vartheta\le 1/(100n^2)\) and \(1/2+2\vartheta<\tau_n\).
By Proposition~\ref{ax28maj:moments} applied to the fixed
weights \(\omega_j^2\) and by \eqref{ax28ee:disjoint} we have
\(\mathcal R_F(w_F)\le\eta_0^2/2+o_{\rm p}(1)\). Hence
\(\mathcal R_F(w_F)\le\eta_0^2\) off a set of \(\mathcal E\)-mass
tending to zero. Moreover \(p_N\gg1/\sqrt{\log(2n)}\)
by Lemma~\ref{ax28maj:walklem}.

For \eqref{ax28ee:log} instead take
\[
 N=\left\lceil C_6(1+\log(1/\epsilon))^2\right\rceil
\]
with \(C_6\) a sufficiently large absolute constant. Then
\(N\ge N_*\) and \(p_N\gg (1+\log(1/\epsilon))^{-1}\).
By \eqref{ax28ee:lastmass} and \eqref{ax28ee:disjoint},
\[
 \limsup_{T\to\infty}\mathcal E(\mathcal R_F(w_F))
 \ll d_0\sqrt N\,e^{-2\sqrt N+N^{1/3}/2}
 \ll e^{-\sqrt N}.
\]
Choose \(C_6\) so large that this upper limit is at most
\(\epsilon\eta_0^2\). By Markov's inequality the upper
limiting \(\mathcal E\)-mass of the set in
\eqref{ax28ls:bad} is at most \(\epsilon\).

\proofstep{The natural family}
Choose \(c>0\) so that the threshold in each assertion of
the proposition is at most \(c_4p_N\) for the corresponding
choice of \(N\).

Apply Lemma~\ref{ns:transfer} to the set in
\eqref{ax28ls:bad}, with \(e=0\) and \(e=\epsilon\), respectively.
This set depends only on the zero counts and the fixed threshold,
even though the estimates used to bound its mass involve \(w_F\).
We obtain \eqref{ax28maj:goal}
and \eqref{ax28ee:log}. Equation~\eqref{ax28maj:goal}
implies \(P_n(1/n)=1\) as soon as \(cn\ge\sqrt{\log(2n)}\).
\end{proof}

\section{A smaller exceptional proportion by separating a prime divisor}
\label{ax28nf:section}
\sectionopening{In this section, we sharpen Proposition~\ref{ax28nf:prelim}
for a prescribed exceptional proportion. We estimate the last interval of the approximate
functional equation in the first absolute moment in the height variable.
For this purpose we separate a prime divisor and use the absence of
smaller prime divisors in a specified range. The terms for which this
does not give two sufficiently short polynomials have a smaller squared
norm in the mean over the forms.}

We prove \eqref{ax28nf:result} by showing that the
exceptional proportion in the proof of
Proposition~\ref{ax28nf:prelim} is \(O(e^{-N/2})\)
after one more restriction in the height variable.

We retain the notation of Sections~\ref{ax28ls:section}
and~\ref{ax28maj:section}, with the height limit always taken first.
All constants in estimates for limiting quantities below are absolute,
allowing dependence on fixed smooth functions. In particular they are
independent of the degree, the smooth spectral and spatial weights,
and the number \(N\) of prime intervals. Error terms tending to zero
in the height limit need not have this uniformity.

\subsection{A restriction on the prime divisors}
\label{ax28nf:restrict}
In this subsection, we restrict the prime divisors in the
diagonal term of Proposition~\ref{ax28ls:mom}. The restriction
must preserve cancellation in the sum over divisors in
\eqref{ax28nf:coeff}. Write \(b=\vartheta\) and \(H=16b\). For a fixed smooth function
\(P\) of compact support in \((-1,1)\) put
\[
 m_P^*(t)=\sqrt b\,M_{P(\cdot/b)}(t),\qquad
 D_{U,f}(t)=\sum_{u\ge1}\lambda_F(u)u^{-s_t}f(u)U(x_u).
\]
We take multiplicative factors \(f\) of absolute value at most one
which equal one on integers supported on \(x_p<H\). Here and below
the factors and the restrictions on the indices may depend on
\(T\) but are independent of \(F\) and \(t\). For the mean square of this product
use its scalar squarefree diagonal, denoted by \(\mathcal D(U,f)\).
Thus \(\mathcal D(U,f)\) is the sum over squarefree \(m\) of the
squared absolute values of the following coefficients divided by \(m\),
\begin{equation}\label{ax28nf:coeff}
 \sqrt b\sum_{d\mid m}\mu(d)P(x_d/b) f(m/d)U(x_{m/d}),
\end{equation}
where \(\mu\) is the ordinary M\"obius function.

For fixed \(b>0\) and \(U\) as in \eqref{ax28ls:polys}, the proof of
Proposition~\ref{ax28ls:mom} gives
\begin{equation}\label{ax28nf:transfer}
 [|m_P^*D_{U,f}|^2]_w-\mathcal D(U,f)
       \longrightarrow0\quad\text{in the first mean}
       \qquad(b+b_U<\tau_n).
\end{equation}
For \(U(0)=0,\ b+b_U<3/4\) the proof of Lemma~\ref{ax28ee:sharp}
gives
\begin{equation}\label{ax28nf:sharp}
 \limsup_T\mathcal E([|m_P^*D_{U,f}|^2]_w)
 \le \alpha_a\limsup_T\mathcal D(U,f).
\end{equation}
Both statements also hold if we restrict the sum over \(u\) to
integers whose factor composed of primes with \(x_p\ge H\) belongs
to an arbitrary specified set. In the diagonal one makes the same
restriction. Indeed, the factor of \(m=du\) composed of these primes
equals the corresponding factor of \(u\) whenever \(P(x_d/b)\ne0\).
The restrictions and the multiplier are therefore just bounded
scalar multipliers of the original Hecke coefficients \(U_m\).

This preserves \eqref{ax28ls:remove} and \eqref{ax28ls:rough},
by the estimate of the nonsquarefree part in the geometric norm
in the proof of Lemma~\ref{ax28dg:twosigns}, and all the hypotheses on the retained squarefree indices. The
diagonal need not have a limit for these applications. The bound
in \eqref{ax28ls:rough} for a variable Fourier parameter remains
valid, uniformly in these restrictions. More generally,
multiplying the coefficient at the total index \(m\)
by a scalar of modulus at most one, independent of \(F,t\),
preserves the comparisons with the correspondingly modified
diagonal.

We need a uniform bound for the diagonal when some prime factors
are excluded.

\begin{lemma}[The small prime divisors]\label{ax28nf:smallprimes}
Take \(H\le X\le 1\) and require that \(f(u)=0\)
if \(u\) has any prime divisor with \(H\le x_p<X\). For a smooth
function \(G\) supported on \([-3,3]\), a real \(y\) and \(v\ge-b\)
let
\[
 U(x)=G((x-v)/b)\exp(-\mathrm i y(x-v)/b).
\]
We will use this estimate only with \(v\le1\). There is an absolute
\(C\), with constants depending only on fixed functions, such that
\begin{equation}\label{ax28nf:diag}
 \limsup_T\mathcal D(U,f)
 \ll b(1+|y|)^C\big(b/X+e^{-2v/b}\big).
\end{equation}
The same bound holds for a bounded set of smooth functions, using
only finitely many seminorms.
\end{lemma}
\begin{proof}
\proofstep{The primes below \(H\)}
In \eqref{ax28nf:coeff} write \(m=rw\), where \(r\) has all its
prime divisors in \(x_p\ge X\) and \(w\) has all its prime divisors
in \(x_p<H\). Then \(d\mid w\), and \(f(m/d)=f(r)\).
After taking out \(\sqrt b f(r)\), the sum of the squared
coefficients over \(w\) with weight \(1/w\) has upper limit at most
\begin{equation}\label{ax28nf:small}
 C(1+|y|)^C e^{2(x_r-v)/b}\ind_{\{x_r\le v+3b\}} .
\end{equation}
More precisely the same bound holds for all sufficiently large \(T\),
uniformly in \(r\). The support gives the indicator. To prove the
estimate invert the two smooth functions with
\(z=-1+\mathrm i z'\), \(s=-1+\mathrm i s'\), using
the arguments \(x_d/b\) and \((x_{w/d}+x_r-v)/b\), respectively.
The product over primes of the local square sums before integration
is bounded by
\[
 \prod_{x_p<H}
 \left(1+\frac{|e^{-sx_p/b}-e^{-zx_p/b}|^2}{p}\right)
 \ll (2+|z'|+|s'|)^C .
\]
Indeed the difference is
\(O(\min(1,(1+|z'|+|s'|)x_p/b))\), since \(x_p/b<16\).
The estimates for the prime sums in \eqref{ax28ls:eulerbound}
apply with \(b\ell\) in place of \(\ell\), with the fixed upper
limit \(16\) in place of infinity. The factor from \(r,v\)
has modulus \(e^{(x_r-v)/b}\). Minkowski's inequality and
rapid decay of the two transforms, with translation of the second
Fourier variable by \(y\), give \eqref{ax28nf:small}.

\proofstep{The remaining prime divisors}
On a fixed compact interval the measures
\[
 \sum_{\substack{r\ {\rm squarefree}\\p\mid r\ \Rightarrow\ x_p\ge X}}
       \frac{\delta_{x_r}}r
\]
converge against continuous functions of compact support to
\(\delta_0+g_X(t)\,dt\). Here
\[
 g_X(t)\,dt
   =\sum_{k\ge1}\frac1{k!}
       \left(\ind_{\{x\ge X\}}\frac{dx}x\right)^{*k}.
\]
This follows from Mertens' formula, since on compact intervals only
finitely many convolutions occur and repeated primes have vanishing
mass. For \(t\ge X\), multiplication by \(t\) in each convolution
gives
\[
 t g_X(t)=1+\int_0^{t-X}g_X(u)\,du .
\]
Thus \(g_X(t)\le1/X\) almost everywhere, by induction on successive
intervals of length \(X\), using \(g_X=0\) below \(X\).
The endpoint \(v+3b\) is positive and is not an atom. Summing
\eqref{ax28nf:small} over \(r\) with weight \(b/r\) proves
\eqref{ax28nf:diag}.
\end{proof}

\subsection{An estimate in the height variable}
\label{ax28nf:last}
In this subsection, we separate a prime from the indices
in the last interval. Lemma~\ref{ax28nf:smallprimes} will bound
the contribution of the remaining prime divisors.

Take
\(0<b\le d\), with \(d\) sufficiently small, and suppose that
the restriction of \(W\) to \([0,\infty)\) is supported in
\([1/2-3d,1/2+b]\), with
\(\|W^{(j)}\|_\infty\ll_j b^{-j}\). We may take \(W\) supported
in the same interval on the whole real line. Fix a nonnegative
smooth height weight \(\varpi\) of compact support and integral one, bounded below by
a positive constant on \([-2,2]\).

\begin{lemma}[Separation of a prime divisor]\label{ax28nf:split}
There is a decomposition
\[
 m_P^*D_W=I+J+E
\]
such that, with \(K=1+d/b\),
\begin{align}
 [|I|]_\varpi
 &\ll K\sqrt b\,\log(2/b)+o_{\rm p}(1),
                                      \label{ax28nf:interior}\\
 \limsup_T\mathcal E([|J|^2]_\varpi)
 &\ll K^2 b d,\qquad
 [|E|^2]_\varpi=o_{\rm p}(1).          \label{ax28nf:exception}
\end{align}
The same estimates hold for the first normalized derivatives of
these terms.
\end{lemma}

\begin{proof}
\proofstep{The omitted indices}
Partition \(W\) by a smooth partition of unity into \(O(K)\)
functions \(W_a(x)=G_a((x-a)/b)\), with \(G_a\) supported on
\([-1,1]\) and bounded uniformly with each fixed number of
derivatives. We can use translates of a fixed partition at spacing
\(b\). In particular \(1/2-3d-b\le a\le1/2+2b\).
We first work with one such function. For the index \(u\) of
\(D_{W_a}\) separate the prime divisors satisfying
\begin{equation}\label{ax28nf:range}
 H\le x_p<B,\qquad B=1/2-10d .
\end{equation}
If none occur put the term in \(J\). The only possibilities for
the factor of \(u\) composed of primes with \(x_p\ge H\) are
one and a single prime with \(B\le x_p\le 1/2+b\), since \(2B>1/2+b\).
By \eqref{ax28nf:sharp} and \eqref{ax28nf:small}, its contribution
to the limiting squared norm is
\[
 \ll b\left(e^{-2a/b}
       +\limsup_T\sum_{B\le x_p\le1/2+b}\frac1p\right)
 \ll b d .
\]
In applying \eqref{ax28nf:small} we have \(x_p\le a+b\) for a
nonzero term. The length condition in \eqref{ax28nf:sharp} holds
since \(1/2+2b<3/4\). This proves the required estimate for one
piece. The triangle inequality in the joint norm gives the
assertion for \(J\).

\proofstep{Separation of one prime}
Divide \([H,B)\) into the intervals
\([X,\min(2X,B))\) for \(X=2^jH<B\), \(j\ge0\).
For a remaining index \(u\) let \(X\) correspond to the first
such interval which contains a prime divisor of \(u\).
For \(0\le z\le1\) define
\[
 f_{X,z}(r)=
 \ind_{\{p\mid r\ \Rightarrow\ x_p\notin[H,X)\}}
 z^{\sum_{p\mid r,\ X\le x_p<\min(2X,B)} v_p(r)}
\]
with \(0^0=1\). Form the sum over these \(X\) of
\begin{equation}\label{ax28nf:decomp}
 m_P^*(t)\int_0^1
 \sum_{X\le x_p<\min(2X,B)}
 \frac{\lambda_F(p)}{p^{s_t}}
 \sum_{r\ge1}\frac{\lambda_F(r)f_{X,z}(r)}{r^{s_t}}
          W_a(x_p+x_r)\,dz .
\end{equation}
This defines \(I\) for the piece in question. If \(u\) has
\(k\ge1\) distinct prime divisors in its first interval and all
have exponent one, the \(k\) choices of \(p\) give the required
coefficient by multiplicativity and
\(\int_0^1kz^{k-1}\,dz=1\). Every difference from the required
sum is therefore supported on total indices \(m\) divisible by
\(p^2\) with \(x_p\ge H\). The Hecke norms of the coefficients of
this difference are \(O_\rho(T^\rho)\) for every \(\rho>0\), by
the divisor bound and \eqref{eq:hecke-norm}, with \(b\) fixed.
Since
\[
 \sum_{\substack{m\le T^{n(1/2+2b)}\\p^2\mid m\ {\rm for\ some}\ p\ge T^{nH}}}\frac1m
 \ll_n (\log T)T^{-nH},
\]
the trace argument of \eqref{ax28ls:rough} applies to this
difference and gives the claim for \(E\). That trace argument
requires just the Hecke norm bound and a strict support below one.

\proofstep{The two shorter polynomials}
Subdivide the interval for \(p\) at spacing \(b\), writing \(c\)
for a left endpoint and \(C_c\) for the corresponding cell,
possibly shortened at the right endpoint. Put \(v=a-c\).
For \(p\) in this cell and a nonzero summand we have
\(|x_r-v|\le2b\). Insert a fixed smooth cutoff \(G((x_r-v)/b)\),
where \(G=1\) on \([-2,2]\) and is supported in \([-3,3]\).
Here \(v\ge 7d-b>0\), and
\[
 b+v+3b\le 1/2+6b-H<1/2 .
\]
Fourier inversion of \(G_a\) in \eqref{ax28nf:decomp} now gives
an integral over \(y,z\) of the product
\[
 \left(\sum_{x_p\in C_c}\lambda_F(p)p^{-s_t}
             e^{-\mathrm i y(x_p-c)/b}\right)
          m_P^*D_{U,f_{X,z}}(t),
 \qquad U(x)=G((x-v)/b)e^{-\mathrm i y(x-v)/b}.
\]
The Fourier coefficient is \(O_L((1+|y|)^{-L})\) for every
fixed \(L\). Bound the absolute first moment of the integral
by Cauchy--Schwarz in \(t,y,z\), using a sufficiently large
fixed \(L\) in this bound. The first factor has squared height
norm converging in the first mean to \(\int_{C_c}dx/x\ll b/X\)
by Proposition~\ref{ax28cv:l1} and the Fourier truncation of
\eqref{ax28ls:diag}, since \(c+b\le B+b<1/2\).

The second factor satisfies \eqref{ax28nf:transfer} and
\eqref{ax28nf:diag}. These estimates hold after integration with
the indicated Fourier majorant. For clarity, for fixed \(n,b\)
one can use \(|\widehat G_a(y)|\) itself in Cauchy--Schwarz.
The integrated first-mean errors tend to zero by dominated
convergence, using \eqref{ax28ls:rough} with its polynomial
bound in \(y\), uniform in \(z\). In the limiting bound only the
absolute polynomial exponent of \eqref{ax28nf:diag} is needed.
Thus the cell contributes at most
\[
 C\sqrt{b/X}\sqrt b\,\big(\sqrt{b/X}+e^{-v/b}\big)
     +o_{\rm p}(1).
\]
There are \(O(X/b)\) cells for each \(X\), and
\(\sum_c e^{-(a-c)/b}\ll1\) by their spacing and \(c<a\).
The contribution is \(O(\sqrt b)+o_{\rm p}(1)\) per interval
for \(X\). Summing over the \(O(\log(2/b))\) intervals and
over the \(O(K)\) pieces proves \eqref{ax28nf:interior}.
All these sums are finite with the parameters fixed.

The normalized derivative of \(m_P^*\) replaces \(P(u)\) by
\(-\mathrm i b uP(u)\), and that of the other polynomial
replaces \(W_a(x)\) by \(-\mathrm i xW_a(x)\). These replacements
preserve all the derivative bounds and the decompositions. This
proves the assertion for the derivatives.
\end{proof}

\subsection{Deletion in the height variable}
\label{ax28nf:delete}
In this subsection, we complete the proof of
Theorem~\ref{ax28maj:main}. We use the derivative estimate
of Lemma~\ref{ax28nf:split} to control neighborhoods of
the heights removed in addition to those in
Section~\ref{ax28ls:conclusion}.

\begin{proof}[Proof of \eqref{ax28nf:result}]
\proofstep{The last interval}
Use the constants, cutoffs and \(N\) prime intervals of
Proposition~\ref{ax28maj:moments}, with \(\eta_0\) a sufficiently
small absolute constant. We use its proof up to the last interval
and its fourth moment estimate without imposing any bound on
\(\mathcal R_F\). Take \(b=\vartheta\), \(d=d_N\) and
\(W=W_{j,{\rm e}}\) in Lemma~\ref{ax28nf:split}, for
\(j=0,1,2\) and \(m_P^*=m_l\), \(l=0,1\).
Here \(P(u)=(-\mathrm i u)^lP_0(u)/\sqrt A\).
Take \(N\) sufficiently large, independently of the degree.
The support and derivative conditions hold because
\(\vartheta\le d_N\). Write
\[
 C_N=p_N^{-1/2}e^{N/2-\sqrt N},\qquad
 A_F(t)=C_N\sum_{j=0}^2\sum_{l=0}^1|m_l D_{W_{j,{\rm e}}}(t)|.
\]
By the bound on \(S_N^X\) in \eqref{ax28maj:prob},
applied to \eqref{ax28maj:weight}, we have
\(p_N^{-1/2}V(t)\le C_N\). There is a set of forms of upper
limiting \(\mathcal E\)-mass \(O(e^{-N/2})\) outside which
\begin{equation}\label{ax28nf:L1}
 [A_F+|\partial A_F|]_\varpi
       \ll e^{-\sqrt N/2}+o_{\rm p}(1).
\end{equation}
Indeed \(K\ll e^{N^{1/3}/2}\),
\(C_N\ll(1+N)^{1/4}e^{N/2-\sqrt N}\), and \(b=\gamma e^{-N}/L\).
Thus \eqref{ax28nf:interior}, including its derivative, gives
the bound in \eqref{ax28nf:L1}. For each \(J\) in
\eqref{ax28nf:exception} we have
\[
 \limsup_T \mathcal E\big(C_N^2[|J|^2+|\partial J|^2]_\varpi\big)
 \ll C_N^2 K^2 b d
 \ll (1+N)^{1/2}e^{-N-2\sqrt N+3N^{1/3}/2}.
\]
Markov's inequality with threshold \(e^{-\sqrt N}\), followed
by Cauchy--Schwarz in height, suffices. The normalized derivative
of an absolute value is bounded almost everywhere by the absolute
value of the normalized derivative. This proves
\eqref{ax28nf:L1}.

\proofstep{An extra cutoff}
Use \(w_F=\omega_F^2\) and \(R>1\) of
Section~\ref{ax28ls:conclusion}. Let
\(\mathcal B=\{t\in[-T,T]:A_F(t)\ge\eta_0\}\) and take a
Lipschitz function \(\xi\in[0,1]\) equal to zero on \(\mathcal B\),
one at distance at least \(R/\ell\) from it, and linear in
the distance in between. For the empty set take \(\xi=1\).
Then \(|\partial\xi|\le1/R\) almost everywhere and, outside
the exceptional forms above,
\begin{equation}\label{ax28nf:size}
 [\ind_{\{\xi<1\}}]_{w_F}
      \ll_{R,\eta_0} e^{-\sqrt N/2}+o_{\rm p}(1).
\end{equation}
Indeed the supremum of a nonnegative absolutely continuous
function on \([t-R/\ell,t+R/\ell]\) is at most its average on
that interval plus the integral of its absolute derivative there.
Integrate in \(|t|\le T\) and apply \eqref{ax28nf:L1}, using the
lower bound for \(\varpi\) and the uniform upper bound for \(w_F\).
In particular for all sufficiently large \(N\) the deterministic
term in \eqref{ax28nf:size} is at most \(R c_4 p_N\) for any
fixed absolute \(c_4>0\) selected below.

\proofstep{The differential inequality}
We detail the use of the cutoff since \eqref{ax28nf:L1} alone
does not give the squared norm of the last interval. Define
\[
 X_j=m\,2\Rea(e^{\mathrm i\phi_F}D_{q_j\psi_{d_0}}),
 \qquad Y=m S,\qquad \|f\|_w=[|f|^2]_w^{1/2}.
\]
On \([-T,T]\setminus\mathcal B\) the contribution of the last
interval to each of the expressions with multiplier
\(p_N^{-1/2}V m_l\) is bounded pointwise by \(2\eta_0\).
Consequently \eqref{ax28ls:afeerr}, \eqref{ax28maj:core} and
the sum of the square roots in \eqref{ax28maj:transition} give
\begin{align}
 \|\ind_{\{\xi>0\}}(m\partial^jZ-X_j)\|_{w_F}
      &\ll\eta_0+o_{\rm p}(1),\notag\\
 \|\ind_{\{\xi>0\}}p_N^{-1/2}V m_1\partial Z\|_{w_F}
      &\ll1+o_{\rm p}(1),\notag\\
 \|X_j\|_{w_F}^2&=\mu_{2j}+O(\eta_0)+o_{\rm p}(1),\notag\\
 \|X_1-Y\|_{w_F}^2&\le\mu_2-\mu_*+O(\eta_0)+o_{\rm p}(1),
 \qquad [|Y|^4]_{w_F}\ll_{\eta_0}p_N^{-1}+o_{\rm p}(1).
 \label{ax28nf:core}
\end{align}
Here the core estimates use \(d_0\le\eta_0\) and
\eqref{ax28ls:short}. The fourth moment uses only the short
polynomial, as in the last step of Proposition~\ref{ax28maj:moments}.
These estimates for the core hold on the full height interval.
The same estimates with the indicator in the first two lines
hold with each normalized derivative weight
\((\omega_j')^2/\int(\omega_j')^2\) for admissible \(j\).
As there are only finitely many for fixed \(n\), the term with
\(\partial\omega_F(t/T)\) after multiplication by \(\xi\)
is \(o_{\rm p}(1)\) in the norm of \eqref{ax28ls:wtprime}.

Assume now \(N_0(T,F)\le c_4p_N N(T,F)\), and take the cutoff
\(\eta\) of Section~\ref{ax28ls:conclusion} about the simple
zeros. Use \(U=\omega_F(t/T)\eta\xi m\).
By \eqref{ax28ls:size} and \eqref{ax28nf:size} the omitted set
\(\{\eta\xi<1\}\) has \(w_F\)-measure \(O(Rc_4p_N)+o_{\rm p}(1)\)
for \(N\) sufficiently large.

As in \eqref{ax28ls:lower}, use
\((\eta\xi)^2|X_1|^2\ge
  (\eta\xi)^2(2\Rea(X_1\overline Y)-|Y|^2)\).
The loss is at most twice the integral of \(|X_1Y|\) on
the omitted set with weight \(w_F\). Applying H\"older and
\eqref{ax28nf:core}, then using the first line of
\eqref{ax28nf:core} on \(\{\eta\xi>0\}\) to replace
\(X_1\) by \(m\partial Z\) in squared norm, gives
\[
 \|U\partial Z\|^2
 \ge \mu_*-O(\eta_0)-O_{\eta_0}((Rc_4)^{1/4})-o_{\rm p}(1).
\]
The same estimates give
\(\|U\partial^j Z\|^2\le\mu_{2j}+O(\eta_0)+o_{\rm p}(1)\)
for \(j=0,2\). The derivative of \(\xi\) vanishes almost
everywhere on \(\{\xi=0\}\). By the product rule,
\eqref{ax28maj:weightder}, \(\partial m_0=b m_1\) and
\eqref{ax28nf:core},
\[
 \|(\partial U)\partial Z\|\ll R^{-1}+\eta_0+o_{\rm p}(1).
\]
Lemma~\ref{ax28ls:diff} and \eqref{ax28ls:gap} give the same
contradiction as in Section~\ref{ax28ls:conclusion}. Choose
\(\eta_0\) sufficiently small, then \(R\) large and \(c_4\)
small, and finally increase the absolute lower bound for \(N\)
to meet \eqref{ax28nf:size}. Outside the exceptional forms in
\eqref{ax28nf:L1}, the set satisfying the assumed upper bound
for \(N_0\) has \(\mathcal E\)-mass tending to zero.

Take \(N=\lceil C(1+\log(1/\epsilon))\rceil\) with a sufficiently
large absolute \(C\). The upper limiting exceptional mass is at
most \(\epsilon\), and \(p_N\gg(1+\log(1/\epsilon))^{-1/2}\)
by Lemma~\ref{ax28maj:walklem}. Removing the spatial weight by
Lemma~\ref{ax28u:tail} and approximating \(\ind_\Omega\) from
inside as in Section~\ref{ax28ls:conclusion} proves
\eqref{ax28nf:result}. Taking for \(c\) the smaller of the
constants obtained here and in Proposition~\ref{ax28nf:prelim},
and using that \(P_n\) is nonincreasing, completes the proof of
Theorem~\ref{ax28maj:main}.
\end{proof}

The estimate for \(J\) still involves a mean over forms
when \(1/2+2\vartheta\ge\tau_n\). The question whether
\(P_n(c)=1\) for some absolute \(c>0\) in all degrees
remains open.

\section{Simple critical zeros in intervals}\label{ax28df:section}
\sectionopening{In this section, we prove Theorem~\ref{ax28df:intro}.
The proof of Theorem~\ref{ax28maj:main} gives a lower bound
for the number of simple critical zeros. We now estimate the
number in intervals of length \(u/(n\log T)\). We first
estimate a fourth moment at two heights. A restriction on
one of the partial sums in Section~\ref{ax28maj:walk} will
then allow us to select the same ordinates for all lengths.}

Write \(\ell=n\log T\) and denote by \(\mathcal Z_F\) the set of
ordinates of simple critical zeros in \([-T,T]\). Put
\[
 J=\log(2+n^2),\qquad j(u)=\log(2+\min(u,n^2)),\qquad
 Q=\frac{T\ell}{\sqrt J}.
\]
For \(u\ge1\) let
\begin{equation}\label{ax28df:functions}
                    D_n(u)=u/\sqrt{j(u)} .
\end{equation}

\begin{theorem}[Separated ordinates]\label{ax28df:main}
For every fixed \(n\ge2\) and every \(\Omega\) as in
Theorem~\ref{ax28maj:main}, the following holds for a set of
forms of density one in \(\mathcal F_\Omega(T)\).
Let \(\mathcal Z_F^\circ\) be any maximal subset of \(\mathcal Z_F\)
with distinct points separated by at least \(1/\ell\).
There is a subset \(\mathcal Z_F'\subset\mathcal Z_F^\circ\)
such that
\begin{equation}\label{ax28df:subset}
 \#\mathcal Z_F'\gg Q,\qquad
 \#(\mathcal Z_F'\cap I)\ll D_n(u)
             \qquad (|I|=u/\ell,\ u\ge1).
\end{equation}
For every \(1\le u\le T\ell\) and every partition of the
real line into half-open intervals \(I\) of length \(u/\ell\),
\begin{equation}\label{ax28df:count}
 \#\big\{I:\#(\mathcal Z_F'\cap I)\ge c_7 D_n(u)\big\}
           \gg \sqrt{\frac{j(u)}J}\,\frac{T\ell}{u}.
\end{equation}
The selection may depend on \(F\) and \(\mathcal Z_F^\circ\)
and is independent of the partition and the length.
Here \(c_7>0\) and the implied constants are absolute.
\end{theorem}

For \(u\le n^2\) each of the indicated intervals contains
\(\gg u/\sqrt{\log(2+u)}\) selected zeros. For \(n^\alpha\le u\le
T\ell\), with \(0<\alpha\le2\) fixed, at least \(\gg_\alpha T\ell/u\)
intervals contain \(\gg u/\sqrt J\) of them. For all \(u\ge1\)
we obtain
\begin{equation}\label{ax28df:cap}
 \sum_I \min\big\{\#(\mathcal Z_F'\cap I),D_n(u)\big\}\gg Q .
\end{equation}
Indeed for \(u\le T\ell\) multiply the two bounds in
\eqref{ax28df:count}. For \(u>T\ell\) the sum is at least
\(\min(\#\mathcal Z_F',D_n(u))\).
Corollary~\ref{ax28de:main} gives corresponding estimates for
a prescribed exceptional proportion.

\subsection{The mollified height averages}
\label{ax28df:momentsection}
In this subsection, we specify the functions used in
Sections~\ref{ax28dl:model} and~\ref{ax28df:twoheight}
for the mean square estimate \eqref{ax28df:local}.
In the notation of Section~\ref{ax28maj:section}, fix
\(\eta_0\) sufficiently small in Proposition~\ref{ax28maj:moments}.

We can decrease \(\sigma\) and then \(\gamma\) in its proof,
so that \eqref{ax28maj:allowed} holds with twice the contribution
of the polynomials in the prime sums. All the parameters in that
proposition, except \(N\), are henceforth fixed absolutely.
Write \(b=\vartheta=\gamma e^{-N}/L\) and take
\[
 W=q_1\chi,\qquad
 A_F(t)=p_N^{-1}V(t)^2|m_0(t)D_W(t)|^2,\qquad
 A_{F,H}(t)=\frac1H\int_0^H A_F(t-u/\ell)\,du .
\]
In particular \(|mS|^2\le4 A_F\). We do not require
\eqref{ax28ls:away} in this subsection. The constants below
are independent of \(n,N,H\), with the height limit taken
first and all these parameters then fixed.

\subsection{A Gaussian expression for the limiting diagonal}
\label{ax28dl:model}
In this subsection, we give a common expression for the
limits used in the estimate at two heights of
Lemma~\ref{ax28df:moment} and in the averaging argument
of Section~\ref{ax28dl:section}.

Let \(\mathcal W(f)\) be a centered circular complex Gaussian
linear function of \(f\in L^2((0,\infty),dx/x)\), normalized by
\[
 \mathbf E\mathcal W(f)\overline{\mathcal W(g)}
           =\int_0^\infty f(x)\overline{g(x)}\,dx/x,\qquad
 \mathbf E\mathcal W(f)\mathcal W(g)=0 .
\]
For example, use independent standard circular Gaussians on an
orthonormal basis, with each real and imaginary part of variance
\(1/2\), and extend by convergence in the second mean.
Write \(e_v(x)=e^{-\mathrm i vx}\). Use the notation
\[
 \int_W f(s)=\int_{\Rea s=1}\widetilde W(s)f(s)
                           \frac{ds}{2\pi\mathrm i},\qquad
 \int_{P_0} f(Z)=\int_{\Rea Z=1}\widetilde P_0(Z)f(Z)
                           \frac{dZ}{2\pi\mathrm i}.
\]
The notation for the second integral will also be used with
an indicated restriction on its contour.

We take \(I_i=(H_{i+1},H_i]\) and a fixed smooth
nonnegative probability weight \(w\) of compact support.
We will use the following substitutions.
\begin{align}
 \sum_p \lambda_F(p)p^{-s_t} f(x_p)e^{-\mathrm i v x_p}
     &\ \longmapsto\ \mathcal W(e_v f),\notag\\
 (m_0D_W)(t+v/\ell)
     &\ \longmapsto\ \mathfrak D_v
      =\sqrt{b/A}\int_W\int_{P_0}
          \exp\mathcal W\big(e_v(e^{-sx}-e^{-Zx/b})\big).
 \label{ax28dl:sub}
\end{align}
Here \(f\) is bounded, piecewise continuous and supported in
a compact subinterval of \((0,\infty)\). Conjugates and real
parts use the corresponding operations. In particular write
\(\mathsf X_i(v,\alpha)=\Rea\mathcal W(e_{v+\alpha}\ind_{I_i})\).

\begin{lemma}\label{ax28dl:transferlemma}
Consider products of the factors in \eqref{ax28dl:sub}
and their conjugates, with at most two factors \(m_0D_W\)
on either side. Give these factors length exponent \(b+b_W\)
and each prime sum the upper endpoint of the support of
its coefficient function. If the sum of the lengths on
each side is strictly below \(\tau_n\), the height integral
against \(w\) converges in the first mean to the Gaussian
expectation of the product on the right. The assertion
holds also after averaging the shifts against fixed
probability measures.
\end{lemma}
\begin{proof}
We apply the squarefree diagonal argument of
Lemma~\ref{ax28maj:transfer} by polarization. Translating
one factor by \(v/\ell\) multiplies all splittings of
a given prime power in that factor by the same phase.
Thus it preserves the local norm bound.
For the additional prime sums let \([\alpha_0,\beta_0]\)
contain the supports in the \(x_p\) variable, with \(\alpha_0>0\).
Choose the small prime cutoff \(\xi<n\min(\alpha_0,b)\).
For the polynomial of Section~\ref{ax28dl:transfer} we may
take \(\alpha_0=be^{-3N}\). The extra Euler factors are bounded
in product by
\[
 \exp\left(C_N\sum_{\alpha_0\le x_p\le\beta_0}1/p\right)
      \ll_N1
\]
for the fixed parameters. In particular the additional
repeated prime factors contribute \(O_N(\sum_{p\ge T^\xi}p^{-2})\)
times a bounded product. The small primes are unchanged.
At index one only its own diagonal survives, by Fourier
decay of \(w\). Including the base factors, the product
of the local majorants is bounded by
\[
 C_{n,N}\left(1+\sum |s|+\sum |Z|\right)^{C_{n,N}}
\]
by \eqref{ax28ls:eulerbound} and the proof of
Lemma~\ref{ax28maj:transfer}. The fixed transforms absorb
this bound. Here \(n,N\) and all polynomial degrees are
fixed in the height limit.

For the products before
inversion let \(f_1\) be the sum of the functions multiplying
\(\mathcal W\) in all the direct exponentials in
\eqref{ax28dl:sub}, and \(f_2\) the analogous sum for the
conjugates. Use independent formal variables for the linear combinations
generating the prime insertions on the two sides. Only a
fixed finite number of derivatives at zero will be used.
With the formal variables included, the local squarefree
factor is \(1+f_1(x_p)\overline{f_2(x_p)}/p\).
The diagonal gives \(\exp(\int f_1\overline{f_2}\,dx/x)\).
Indeed the contribution of two base factors at shifts
\(u_a,u_c\) is
\begin{equation}\label{ax28df:ratio}
 \frac{(s_a+w_c+\mathrm i(u_a-u_c))(z_a+t_c+\mathrm i(u_a-u_c))}
      {(s_a+t_c+\mathrm i(u_a-u_c))(z_a+w_c+\mathrm i(u_a-u_c))},
\end{equation}
where \(z_a=Z_a/b,\ w_c=Y_c/b\) as in
\eqref{ax28maj:int}. This follows both by
\eqref{ax28ls:limprod} and by integrating the differences
of the exponentials. The insertions follow from
Mertens' formula. This is exactly the Gaussian expectation of
the product, by the complex Gaussian exponential formula.
Extracting any fixed coefficients proves the assertion.

For fixed \(b\), the \(L^p\) norms of the exponential in
\eqref{ax28dl:sub} are polynomially bounded in \(|s|+|Z|\)
for every fixed finite \(p\), by integration of the squared
difference with \(dx/x\). Hence the integrals converge in all
these norms. We can average in \(v,\alpha\) as in the cited
lemmas, also with scalar weights of polynomial growth in
\(\alpha=\sigma y/\gamma\) against \(d\nu(y)\). All uses of
\eqref{ax28dl:sub} on the height side will be for polynomials
and the displayed base factors. The additional exponentials
below are used only after the substitution.
\end{proof}

\paragraph{Cancellation of the exponential weight.}
Put \(c_*=\gamma/(LA)\) and
\begin{align*}
 f_{s,Z,\alpha}(x)&=e^{-sx}-e^{-Zx/b}
                    -e_\alpha(x)\ind_{\{Lb<x\le\gamma\}},\\
 \mathfrak F_{v,\alpha}
 &=\int_W\int_{P_0}\exp\mathcal W(e_v f_{s,Z,\alpha}).
\end{align*}
There is an exact identity of nonnegative random variables
\begin{equation}\label{ax28dl:cancel}
 |\mathfrak D_v|^2\exp\left(N-2\sum_i\mathsf X_i(v,\alpha)\right)
                   =c_*|\mathfrak F_{v,\alpha}|^2 .
\end{equation}
In fact the complex exponential with exponent
\(-\mathcal W(e_{v+\alpha}\ind_{\{Lb<x\le\gamma\}})\) has
squared modulus \(\exp(-2\sum_i\mathsf X_i)\), and \(be^N=\gamma/L\).

Use \(\|\cdot\|\) for the norm with measure \(dx/x\).
For \(f=f_{s,Z,\alpha}\) and \(M_1=2+|s|+|Z|+|\alpha|\),
\begin{equation}\label{ax28dl:size}
 \|f\|^2+\sum_i\|f\ind_{I_i}\|\ll\log M_1,\qquad
                         \|f\ind_{I_i}\|\le3 .
\end{equation}
To prove the first bound for the full function write it as the sum
\[
 (e^{-sx}-e_\alpha(x)\ind_{\{x\le\gamma\}})
      +(\ind_{\{x\le Lb\}}-e^{-Zx/b})
      +(e_\alpha(x)-1)\ind_{\{x\le Lb\}} .
\]
For the first summand at \(x\le\gamma\) use
\(\min(2,(|s|+|\alpha|)x)\), and above \(\gamma\) use \(e^{-x}\).
For the second at \(x\le Lb\) use \(\min(2,|Z|x/b)\), and
above \(Lb\) use \(e^{-x/b}\). For the third use
\(\min(2,|\alpha|x)\). Integration or summation over the geometric
intervals proves the bound, also for restrictions of the individual summands.
For the second bound in \eqref{ax28dl:size} use \( |f|\le3\)
and \(\int_{I_i}dx/x=1\).

\subsection{The squared norm at two heights}\label{ax28df:twoheight}
In this subsection, we apply the cancellation in
\eqref{ax28dl:cancel} twice. The remaining exponential
is estimated by a real change of Gaussian mean. The
dependence on the distance between the heights is then
determined by the two conditions on partial sums in
\eqref{ax28df:drift}.

\begin{lemma}\label{ax28df:moment}
For every smooth nonnegative height weight \(w\) of compact
support and integral one and every fixed \(1\le H\le b^{-1}\),
\begin{equation}\label{ax28df:local}
 [A_{F,H}^2]_w\ll
       \sqrt{\frac{1+N}{\log(2+H)}}+o_{\rm p}(1).
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{The two Gaussian coordinates}
Write \(u_1,u_2\in[-H,0]\) for the two shifts in the square,
so that we evaluate the polynomials at \(t+u_a/\ell\).
In the two copies of \eqref{ax28maj:weight} put
\[
 R=|u_1-u_2|,\quad \alpha_a=\sigma y_a/\gamma,\quad
 v_a=u_a+\alpha_a,\qquad \Delta=|v_1-v_2|.
\]
Majorize \(F_{0,1}\) in each copy by
\(P^+_{0,1}\) from Lemma~\ref{ax28maj:envelope}.
The resulting integral converges in the first mean by
Lemma~\ref{ax28dl:transferlemma}, with the factor \(p_N^{-2}\)
from the normalization of \(A_F\). Indeed
\eqref{ax28maj:allowed} with the doubled degrees suffices,
since \(2b_W<1/2\). Write
\[
 X_{ij}=\mathsf X_i(u_j,\alpha_j),\qquad
 \rho_i=\int_{I_i}\cos(\Delta x)\,\frac{dx}{x}.
\]
The pairs \((X_{i1},X_{i2})\) are independent for distinct
\(i\), and have variances \(1/2\) and covariance
\(\rho_i/2\). Write a star for division by \(L_{0,1}\)
as in the proof of Lemma~\ref{ax28maj:envelope}. By
\eqref{ax28dl:cancel} each copy in the expectation is
\[
 c_*(P_{0,1}^+)^*(X_{\cdot j})
                   |\mathfrak F_{u_j,\alpha_j}|^2 .
\]

\proofstep{A real change of mean}
Bound each squared absolute value by the integral of
the squared absolute value of its integrand against the
absolute transform measures, times their total mass.
For the two pairs of contour variables put
\[
 f=\sum_{j=1}^2 e_{u_j}f_{s_j,Z_j,\alpha_j},\qquad
 M_2=2+\sum_{j=1}^2(|s_j|+|Z_j|+|\alpha_j|).
\]
Multiplying the Gaussian measure by
\(\exp(2\Rea\mathcal W(f)-\|f\|^2)\) leaves the covariance
unchanged and gives the means
\begin{equation}\label{ax28df:means}
 d_{ij}=\Rea\int_{I_i}f(x)\overline{e_{v_j}(x)}\,\frac{dx}x .
\end{equation}
This follows from the real Gaussian exponential formula,
also for degenerate covariance matrices. By
\eqref{ax28dl:size},
\[
 |d_{ij}|\le6,\qquad E:=\sum_{i,j}|d_{ij}|\ll\log M_2,\qquad
                           e^{\|f\|^2}\ll M_2^C .
\]
It remains to estimate
\begin{equation}\label{ax28df:change}
 \mathbb E_d\left(
       (P_{0,1}^+)^*(X)(P_{0,1}^+)^*(X')\right),
\end{equation}
where \(X,X'\) are the two vectors with these real means.

\proofstep{Two conditions on partial sums}
Put
\[
 k=\min\{N-1,\lfloor\tfrac14\log(2+\gamma\Delta)\rfloor\}.
\]
For the events of \eqref{ax28maj:event} we have
\begin{equation}\label{ax28df:drift}
 \mathbb P_d(E_r(X)\cap E_r(X'))
 \ll\frac{(1+r)^8(1+E)^2}{\sqrt{(1+N)(1+k)}}
              \qquad(0\le r\le N).
\end{equation}
In the first vector use \eqref{ax28maj:drift}, giving the factor
\(O((1+r)^4(1+E)/\sqrt{1+N})\).
This already suffices if \(k\) is bounded or \(r\ge k\).
Otherwise condition on the whole first vector in \(E_r(X)\)
and retain only the conditions through step \(k\) for \(X'\).
They have the ordinary boundary \(i^{1/3}-C_0\) since \(k<N\).
The conditional coordinates for \(r<i\le k\) are independent
with means
\[
 d_{i2}+\rho_i(X_i-d_{i1})
\]
and variances \((1-\rho_i^2)/2\). For \(i\le k\),
\(|\rho_i|\ll e^k/(\gamma\Delta)\ll e^{-3k}\), so the sum of
the absolute values of these means is \(O(1+E)\), by
\(|X_i|\le Bi\) for \(i>r\). The joint density is at most
\(\prod_{i\le k}(1-\rho_i^2)^{-1/2}\ll1\) times the density
with the same means and all variances \(1/2\).
The upper-bound proof of \eqref{ax28maj:drift} with \(k\)
steps applies with the ordinary boundary at the last step,
since it only uses a constant lower bound for partial sums
starting at \((r+1)^8\). This gives the second factor
\(O((1+r)^4(1+E)/\sqrt{1+k})\), proving
\eqref{ax28df:drift}.

The expectation in \eqref{ax28df:change} is therefore
\begin{equation}\label{ax28df:pairbound}
 \ll\frac{(1+E)^2}{\sqrt{(1+N)(1+k)}} .
\end{equation}
To see this, use the starred factors \(A_i^*\) and the
indicators \(J_i\) in the proof of Lemma~\ref{ax28maj:envelope}.
Replace each pair of factors by the pair of indicators,
successively from \(N\) downwards. The term with no error is
bounded by \eqref{ax28df:drift} with \(r=0\). For an error at
step \(l\) the later indicators imply \(E_l(X)\cap E_l(X')\),
independently of the coordinates up to \(l\). Indeed all
the conditions retained for \(E_l\) were imposed among those
later indicators. The difference at \(l\) is at most
\[
 R_l^*(X)A_l^*(X')+A_l^*(X)R_l^*(X')
\]
by \eqref{ax28maj:small}. The product of the earlier factors
in both vectors and one further \(A_l^*\) has bounded second
norm by H\"older and \(\sum_i8/q_i^\circ<1/2\) in that proof.
The second norm of the remaining \(R_l^*\) is \(O((1+l)^{-60})\).
Cauchy--Schwarz and \eqref{ax28df:drift} with \(r=l\) permit
summation of the errors. No independence of the two vectors
at a fixed step was used in this argument.

\proofstep{Averaging over the two heights}
By \eqref{ax28df:pairbound} and \(p_N^{-2}\ll 1+N\),
the expectation, including the two normalizations, is
bounded after integration in the contours by
\[
  C(1+|y_1|+|y_2|)^C\sqrt{\frac{1+N}{1+k}} .
\]
Indeed \(M_2^C(1+E)^2\) has polynomial growth in the
contour variables and in \(y_1,y_2\). The fixed transforms
absorb any such power of the contour variables. Since
\(|R-\Delta|\le(\sigma/\gamma)(|y_1|+|y_2|)\)
and \(R\le b^{-1}\),
\[
 \frac{\log(2+R)}{1+k}\ll_{\gamma,L}1+|y_1|+|y_2| .
\]
The averages in \(y_1,y_2\) therefore give
\(O(\sqrt{(1+N)/\log(2+R)})\) on taking \(\sigma\) sufficiently
small. The average over \(u_1,u_2\) is
\(O(\sqrt{(1+N)/\log(2+H)})\), by bounding the relative measure
of \(R<\sqrt H\) by \(2/\sqrt H\) and using the bound at
\(\sqrt H\) elsewhere. This proves the lemma.
\end{proof}

\subsection{A common estimate for intervals of different lengths}
\label{ax28df:delete}
In this subsection, we pass from Lemma~\ref{ax28df:moment}
to an estimate for unions of intervals. It is important that
the estimate be uniform in the number of different lengths.
For this purpose we use a second polynomial, formed from
the shortest primes. We give the details of its construction
in Section~\ref{ax28dl:section}.

We work with the original mollifier of
Section~\ref{ax28maj:section}. Use \(N\) sufficiently large
with the parameters chosen as in Section~\ref{ax28df:momentsection},
and write \(Y^{(0)}=mS\). Let \(w_F=\omega_F^2\) be the
bounded weight of Section~\ref{ax28ls:conclusion}.
For a measurable \(E\subset[-T,T]\) put
\[
 \Lambda(E)=[\ind_E |Y^{(0)}|^2]_{w_F}.
\]
For \(1\le H\le b^{-1}\) let \(E_H\) be the enlargement
of \(E\) by \(H/\ell\) on both sides. For each fixed \(H\),
simultaneously for all \(E\),
\begin{equation}\label{ax28df:set}
 \Lambda(E)\ll (|E_H|/T)^{1/2}
                \left(\frac{N}{\log(2+H)}\right)^{1/4}
                 +o_{\rm p}(1).
\end{equation}
Indeed \(|Y^{(0)}|^2\le4A_F\). Translate the integral
of \(\ind_E A_F\) by \(v/\ell\), \(0\le v\le H\), and
enlarge the translated set to \(E_H\). Averaging gives
the integral of \(A_{F,H}\) on \(E_H\). Apply Cauchy--Schwarz
and Lemma~\ref{ax28df:moment} with a fixed smooth probability
weight bounded below by a positive constant on \([-2,2]\).
All the enlargements lie in \([-2T,2T]\) for sufficiently
large \(T\).

Let \(\varpi\in C_c^\infty(\mathbb R)\) be a fixed
nonnegative probability weight bounded below by a positive
constant on \([-3,3]\). Write
\[
 \langle U\rangle_H(t)=H^{-1}\int_{-H}^0 U(t+v/\ell)\,dv .
\]
We use the following approximation.

\begin{lemma}\label{ax28dl:approx}
There is a single nonnegative real polynomial \(P_F(t)\) in
prime sums, independent of \(r\), such that
\begin{equation}\label{ax28dl:slow}
 [P_F^2]_\varpi\ll 1+o_{\rm p}(1),\qquad
 [|\partial P_F|^2]_\varpi\ll e^{-N}+o_{\rm p}(1).
\end{equation}
For each integer \(16\le r\le N/8\), with \(H=e^r\), we have
pointwise
\begin{equation}\label{ax28dl:compare}
 A_{F,H}(t)\le C\sqrt{N/r}\,\langle P_F\rangle_H(t)
                     +U_{F,r}(t)+V_{F,r}(t),
\end{equation}
where the two errors are nonnegative and satisfy
\begin{equation}\label{ax28dl:errors}
 [U_{F,r}]_\varpi\ll r^{-12}+o_{\rm p}(1),\qquad
 [V_{F,r}^2]_\varpi\ll r^{-12}\sqrt N+o_{\rm p}(1).
\end{equation}
\end{lemma}

The proof occupies Section~\ref{ax28dl:section}.
The restriction \(1/2+2b<\tau_n\) will enter only in
estimating the total mass near the simple zeros in the
density one assertion.

For \(2\le Y_\circ\le b^{-1}\) write
\[
 J=\log(2+Y_\circ),\qquad j(u)=\log(2+\min(u,Y_\circ)),\qquad
 D(u)=u/\sqrt{j(u)},\qquad Q=T\ell/\sqrt J .
\]
We take \(1+N\asymp J\), with absolute comparison constants.
We will use \(Y_\circ=n^2\) in Theorem~\ref{ax28df:main}
and \(Y_\circ=1/\epsilon\) in Corollary~\ref{ax28de:main}.

\begin{proposition}\label{ax28dl:removal}
Given \(\eta_1>0\) there is \(\delta>0\), depending only
on \(\eta_1\) and the absolute constants above, with
the following property. Off a set of \(\mathcal E\)-mass
tending to zero, every finite collection of intervals \(I_i\)
of lengths \(u_i/\ell\), \(u_i\ge1\), satisfies
\begin{equation}\label{ax28df:removal}
 \sum_iD(u_i)\le\delta Q
 \quad\Longrightarrow\quad
 \Lambda\left([-T,T]\cap\bigcup_i I_i\right)\le\eta_1 .
\end{equation}
\end{proposition}
\begin{proof}
\proofstep{Removal of a common set}
Put \(H_0=e^{N/8}\). For a large absolute \(M\) discard
\[
 \mathcal B=\{t\in[-T,T]:\sup_{|v|\le 2H_0}P_F(t+v/\ell)> M\}.
\]
The enlargement \(\mathcal B_{H_0}\) lies where the analogous
supremum with \(3H_0\) exceeds \(M\). Its measure divided by
\(T\) is \(O(M^{-2})+o_{\rm p}(1)\). Indeed on \([-2T,2T]\)
the supremum is bounded by
\[
 P_F(t)+\int_{-3H_0}^{3H_0}|\partial P_F(t+v/\ell)|\,dv,
\]
whose squared integral divided by \(T\) is
\(O(1+H_0^2e^{-N})+o_{\rm p}(1)\) by \eqref{ax28dl:slow},
using \(\varpi\) on the enlarged interval. Thus
\eqref{ax28df:set} with \(H=H_0\) gives
\(\Lambda(\mathcal B)\ll M^{-1}+o_{\rm p}(1)\).
Let \(\Lambda^\flat\) be the restriction of \(\Lambda\) to
the complement of \(\mathcal B\).

The translation argument proving \eqref{ax28df:set}, applied
to \(E\setminus\mathcal B\), now yields for \(H=e^r\) as in
Lemma~\ref{ax28dl:approx}
\begin{align}
 \Lambda^\flat(E)\ll\;& M\sqrt{N/r}\,|E_H|/T+r^{-12}\notag\\
 &+r^{-6}N^{1/4}(|E_H|/T)^{1/2}+o_{\rm p}(1).
 \label{ax28dl:setbetter}
\end{align}
In fact \(\langle P_F\rangle_H\le M\) on the enlargement of
\(E\setminus\mathcal B\), since \(H\le H_0\). Integrate
\eqref{ax28dl:compare} there, applying \eqref{ax28dl:errors}
and Cauchy--Schwarz to the last error. Both estimates are
uniform over the sets under consideration.

\proofstep{Summation over the lengths}
Consider any finite collection of intervals of lengths \(u_i/\ell\),
\(u_i\ge1\), with \(\sum_iD(u_i)\le \delta Q\) for a small
constant \(\delta\). Group them by \(2^k\le j(u_i)<2^{k+1}\)
and put \(\delta_k=Q^{-1}\sum_{i\ {\rm in\ group}\ k}D(u_i)\).
If \(E_k\) is their union in \([-T,T]\), then for \(H\le u_i\)
throughout the group we have
\[
       |(E_k)_H|/T\ll \delta_k\sqrt{2^k/J}.
\]
Fix a large absolute \(r_0\ge16\). In groups with
\(r_0\le r=2^{k-1}\le N/8\) take \(H=e^r\), which is at most
every \(u_i\) there. By \eqref{ax28dl:setbetter} their total
contribution is
\[
 \sum_k\Lambda^\flat(E_k)
       \ll M\delta+r_0^{-12}
                  +\sum_k r^{-6+1/4}\sqrt{\delta_k}
                  +o_{\rm p}(1)
       \ll M\delta+r_0^{-12}+\sqrt\delta+o_{\rm p}(1).
\]
There are \(O(1+\log r_0)\) remaining groups since \(J\asymp N\).
Use \eqref{ax28df:set} there with
\(H=\max(1,e^{2^k}-2)\le\min(u_i,Y_\circ)\) to bound the sum
by \(O_{r_0}(\sqrt\delta)+o_{\rm p}(1)\).
All the estimates are simultaneous in the collections since
only a fixed finite list of lengths was used at each fixed
degree and exceptional proportion.

Choose \(M\) large enough that \(\Lambda(\mathcal B)\)
is at most \(\eta_1/3\), off a set of vanishing mass.
Choosing \(r_0\) sufficiently large and then \(\delta\)
sufficiently small bounds the sum of the restricted masses
by \(2\eta_1/3\) off a set of vanishing mass. This proves
\eqref{ax28df:removal}.
\end{proof}

\subsection{Mass near the simple zeros}
\label{ax28dl:masssection}
In this subsection, we use the differential inequality
of Section~\ref{ax28ls:ineq} to obtain a lower bound for
the measure of neighborhoods of simple critical zeros.
Proposition~\ref{ax28dl:removal} will allow us to discard
intervals where this measure is large.

Take \(N=\max(N_*,\lceil2\log n\rceil)\) as in the proof
of \eqref{ax28maj:goal}, increasing the absolute \(N_*\)
if needed. Thus \(1+N\asymp J\), \(n^2\le b^{-1}\) and
\(1/2+2b<\tau_n\). We return to \(Y_\circ=n^2\) and
the notation of \eqref{ax28df:functions}. Let
\(\mathcal D\) be the union of intervals of radius
\(2R_0/\ell\) about the simple critical zeros in \([-T,T]\).
Use the function \(\eta\) of Section~\ref{ax28ls:conclusion}
with radius parameter \(R_0\).

\begin{proposition}\label{ax28df:cover}
For sufficiently small \(\eta_0\) and sufficiently large
\(R_0\), there is an absolute \(c_9>0\) such that
\[
                 \Lambda(\mathcal D\cap[-T,T])\ge c_9
\]
off a set of \(\mathcal E\)-mass tending to zero.
\end{proposition}
\begin{proof}
Use \eqref{ax28maj:mom} and \eqref{ax28ls:wtprime}.
Write \(X=m\partial Z\), \(U=\omega_F(t/T)\eta m\).
If the assertion fails for a given form, the contribution
of the deleted neighborhoods in \eqref{ax28ls:lower}
is at most
\[
 2[|X|^2]_{w_F}^{1/2}\Lambda(\mathcal D\cap[-T,T])^{1/2}
       \ll_{\eta_0}\sqrt{c_9}+o_{\rm p}(1).
\]
It follows that
\[
 \|U\partial Z\|^2\ge
   \mu_*-O(\eta_0)-O_{\eta_0}(\sqrt{c_9})-o_{\rm p}(1).
\]
The upper estimates of Section~\ref{ax28ls:conclusion}
for \(\|UZ\|^2,\|U\partial^2 Z\|^2\) and
\(\|(\partial U)\partial Z\|\) are unchanged. Thus
Lemma~\ref{ax28ls:diff} gives, for \(a_0=1/9,\ \beta_0=13/20\),
\[
 2a_0(1+\beta_0)\mu_*-\mu_4-a_0^2\mu_0
 \le O(\eta_0+R_0^{-1})
         +O_{\eta_0}(\sqrt{c_9})+o_{\rm p}(1).
\]
By \eqref{ax28ls:gap}, choosing \(\eta_0\) small,
\(R_0\) large and then \(c_9\) small excludes this
off a set of vanishing mass. The parameters of
Lemmas~\ref{ax28df:moment} and~\ref{ax28dl:approx}
are fixed after \(\eta_0\) and before \(c_9\).
\end{proof}

\subsection{A condition at an intermediate prime sum}
\label{ax28df:manysection}
In this subsection, we impose an additional restriction on
the prime sums in Section~\ref{ax28maj:walk}. The index \(r\)
depends on the length \(u/\ell\) of the intervals in
Theorem~\ref{ax28df:main}. In Lemma~\ref{ax28df:howmany}
we will use this restriction to estimate the number of
intervals accounting for a fixed part of the integral in
\eqref{ax28df:mass}.

Fix \(u\ge1\) with \(r=\lceil\log(2+u)\rceil\le N/2\).
We have \(uH_{r+1}\le\gamma\). We use \(u\le n^2\) for
Theorem~\ref{ax28df:main}, and allow \(u\le1/\epsilon\)
with the choice of \(N\) in Section~\ref{ax28de:section}. In \eqref{ax28maj:event} impose also
\begin{equation}\label{ax28df:extra}
 B_r\le A_1\sqrt r,\qquad
 |X_{r+s}|\le A_2s\quad (1\le s\le N-r)
\end{equation}
with \(A_1,A_2\) sufficiently large absolute constants.
Here \(B_r\) is the sum starting after \(a_r\) in
Section~\ref{ax28maj:walk}.
Write \(E_l^{(r)}\) for \(E_l\) with these conditions, keeping
the first only when \(r>l,\ a_r\ge l\), and each of the others
when \(r+s>l\). 
\begin{lemma}\label{ax28df:condition}
For suitable fixed \(A_1,A_2\) one has, uniformly for
the above \(r\),
\[
 p_{N,r}=\mathbb P_0(E_0^{(r)})\asymp p_N .
\]
The estimates \eqref{ax28maj:mom}, \eqref{ax28ls:wtprime}
and \eqref{ax28df:set} hold with the corresponding events
and normalization, uniformly in \(r\).
\end{lemma}
\begin{proof}
For the first assertion only the lower bound needs proof. In the
proof of Lemma~\ref{ax28maj:walklem}, restrict \(\mathcal A'\)
further to
\[
  |T_r|\le A_1\sqrt r/2,\qquad
  |Y_{r+s}|\le A_2s/2\quad(1\le s\le N-r).
\]
By \eqref{ax28maj:conditional}, the conditional probability given
\(\mathcal A\) that any of these new conditions fails is at most
\(O(1/A_1+\sum_{s\ge1}\exp(-A_2^2s^2/8))\).
Hence we can keep at least half the probability of \(\mathcal A'\).
For \(X_i=Y_i+v_i\) in that proof,
\(S_r^X=T_r+2r^{1/3}\) and \(|S_{a_r}^X|\ll B r^{1/4}\).
Thus \eqref{ax28df:extra} holds on the restricted event on
increasing \(A_1,A_2\) if necessary. The conditional first
absolute moment of \(\sum v_iY_i\) remains bounded, so the same
change of Gaussian density gives the claim.

Use these events and \(p_{N,r}\) in all the definitions beginning
with \(F_{l,k}\) in Section~\ref{ax28maj:polys}. The estimates
\eqref{ax28maj:mom}, \eqref{ax28ls:wtprime} and
\eqref{ax28df:set} then hold with constants uniform in \(r\).
Here are the details concerning this change. The upper bounds
in \eqref{ax28maj:drift} and \eqref{ax28df:drift} continue to
hold by inclusion, and \(E_0^{(r)}\subset E_l^{(r)}\) gives
\eqref{ax28maj:omit}.

At each step we have only shortened an
interval or replaced a half-line by an interval. If \(r\)
is fixed and the upper constraint on \(B_r\) is retained,
the lower constraint there is unchanged. The estimates
\eqref{ax28maj:one} are independent of its endpoints. The same
variables are used and all later indicators still imply
\(E_l^{(r)}\) after step \(l\).

Thus the proof of
Lemma~\ref{ax28maj:envelope} applies with the same degree bounds
and with \(p_{N,r}\) in the main term. This gives
Proposition~\ref{ax28maj:moments} and Lemma~\ref{ax28df:moment}
as before, since the upper and lower bounds on the partial sums
used there are unchanged. In choosing the fixed parameters
we allow for these uniform constants and for the additional
degree bound in the proof of Lemma~\ref{ax28df:howmany}.
\end{proof}

We continue to write \(X=m\partial Z\) and \(Y=mS\)
using the modified mollifier.

\paragraph{Intervals where the weight contributes.}
Let \(\mathcal D\) be as in Proposition~\ref{ax28df:cover}.
First take \(N\) as in Proposition~\ref{ax28df:cover}, so that
\(1/2+2b<\tau_n\). For \(R_0\) sufficiently large and \(\eta_0\)
sufficiently small the comparison in that proposition gives
\begin{equation}\label{ax28df:mass}
           [\ind_{\mathcal D}|Y|^2]_{w_F}\ge c_9
\end{equation}
off a set of \(\mathcal E\)-mass tending to zero, for some
absolute \(c_9>0\). Indeed if the left side were less than
\(c_9\), the deletion error in \eqref{ax28ls:lower} would be
\(O(\sqrt{c_9})+o_{\rm p}(1)\) by Cauchy--Schwarz and the
bound for \(X\). This contradicts \eqref{ax28ls:gap} for
sufficiently small \(c_9\).

Fix a large absolute \(A_3\). Given a partition \(\mathcal P\)
as in Theorem~\ref{ax28df:main}, let \(\mathcal P_r\) be
the intervals \(I\in\mathcal P\) for which there exist
\(t\in I\cap[-T,T]\) and \(|y|\le A_3\) with
\begin{equation}\label{ax28df:shift}
  (X_i(t;\sigma y/\gamma))_{1\le i\le N}\in E_0^{(r)} .
\end{equation}
Put \(\mathcal M=\bigcup_{I\in\mathcal P_r}I\).

\begin{lemma}\label{ax28df:howmany}
For each fixed \(u\ge1\) with \(r=\lceil\log(2+u)\rceil\le N/2\),
outside a set of \(\mathcal E\)-mass tending to zero, the
following hold simultaneously for all partitions \(\mathcal P\)
as above. The first bound applies whenever \eqref{ax28df:mass}
holds for the form in question. The second requires no mass
hypothesis.
\begin{align}
 [\ind_{\mathcal D\cap\mathcal M}|Y|^2]_{w_F}&\ge c_9/2,\label{ax28df:markedmass}\\
 \#\mathcal P_r&\ll \sqrt{\frac rN}\,\frac{T\ell}{u}.
 \label{ax28df:markedcount}
\end{align}
\end{lemma}
\begin{proof}
\proofstep{The lower bound for the integral}
On the intervals outside \(\mathcal P_r\)
only the integral with \(|y|>A_3\) in \eqref{ax28maj:weight}
can contribute on the support of \(w_F\). Its contribution to
\([|Y|^2]_{w_F}\) is \(O(e^{-A_3/2})+o_{\rm p}(1)\).
Indeed bound \(|S|^2\) by \(4|D_W|^2\), take a fixed smooth
probability weight \(\varpi\) bounded below on \([-2,2]\) in
place of \(w_F\), using \(w_F\ll\varpi\), and apply
Lemma~\ref{ax28maj:transfer} with the upper polynomial for
\(F_{0,1}\).

By \eqref{ax28maj:gupper},
\eqref{ax28maj:Dbound} and \eqref{ax28maj:rat}, after division
by \(p_{N,r}\) the limiting integrand in \(y\) is bounded by
\(O(e^{C\sigma|y|})\). The fixed transforms absorb the polynomial
in the contour variables. We take \(C\sigma<1/2\).

Therefore \eqref{ax28df:mass} implies
\eqref{ax28df:markedmass} for sufficiently large \(A_3\),
uniformly in \(\mathcal P\). In Section~\ref{ax28de:section}
we obtain the required mass bound outside a common exceptional
set of upper limiting mass \(O(e^{-N/2})\) and a set of mass
tending to zero. The implication just proved applies there
without a restriction on \(1/2+2b\).

\proofstep{Conditions on the remaining coordinates}
We prove \eqref{ax28df:markedcount} by using the last
\(N-r\) prime sums.
Let \(m'=N-r\), put \(Z_s(t)=X_{r+s}(t;0)\) for \(1\le s\le m'\),
and use the sums
\[
 T'_s=\sum_{j=1}^s Z_j,\qquad B'_s=T'_s-T'_{a_s}.
\]
At \(t'=t+\sigma y/(\gamma\ell)\) from \eqref{ax28df:shift}
we have \(S_r^X\le A_1\sqrt r+O(Br^{1/4})\) by
\eqref{ax28df:extra}. By \eqref{ax28maj:prob} and
\(|Z_j(t')|\le A_2 j\) we therefore have
\[
 |Z_s(t')|\le A_2s,\qquad
 B'_s(t')\ge -A_4\sqrt r-A_4 s^{1/4}
                      \quad(1\le s\le m')
\]
for a sufficiently large absolute \(A_4\).
Put
\begin{align*}
 D_1(t)&=\min_{1\le s\le m'}(1+A_2s-|Z_s(t)|),\\
 D_2(t)&=\min_{1\le s\le m'}(1+B'_s(t)+A_4\sqrt r+A_4s^{1/4}),\\
 \Psi(t)&=\max(0,\min(1,D_1(t),D_2(t))).
\end{align*}
This function is locally Lipschitz.
It is one at \(t'\). Let \(\mathcal B_0\) denote the event in these
coordinates defined by
\[
 |Z_s|\le1+A_2s,\qquad B'_s\ge-1-A_4\sqrt r-A_4s^{1/4}
                               \quad(1\le s\le m').
\]
Then \(0\le\Psi\le\ind_{\mathcal B_0}\) and almost everywhere
\[
 |\partial\Psi|\le\ind_{\mathcal B_0}
                      \sum_{s=1}^{m'}|\partial Z_s|.
\]
Let \(\mathcal B_l\) retain the first conditions for \(s>l\)
and the second conditions for \(s>l,\ a_s\ge l\).

\proofstep{A Gaussian bound with a moving boundary}
For independent centered Gaussian \(Z_s\) of variance \(1/2\),
we have
\begin{equation}\label{ax28df:suffix}
 \mathbb P_0(\mathcal B_l)\ll
             (1+l)^4\sqrt{\frac{1+r}{1+N}}\qquad(0\le l\le m').
\end{equation}
First consider a centered Gaussian walk \(W_j\) of this variance
per step starting at zero, and set
\[
 q_k=\mathbb P\{x+W_j+Kj^{1/4}\ge0\ (1\le j\le k)\},
 \qquad x\ge0,\quad K\ge0.
\]
We claim \(q_k\ll_K(1+x)/\sqrt{1+k}\). Stop the walk with drift
at its first negative position or at \(k\). The expected absolute value of the position at the first
crossing, multiplied by the indicator of a crossing by step
\(k\), is bounded by an absolute constant by the Gaussian tail ratio in the proof of
Lemma~\ref{ax28maj:walklem}, since the drift increments are
nonnegative. The expectation of the stopped position is
\(x+K\sum_{j\le k}(j^{1/4}-(j-1)^{1/4})q_{j-1}\).
The positive part of the position at \(k\) and the survival
indicator have nonnegative covariance as in that proof.
Consequently for \(k\ge1\)
\[
 \sqrt k\,q_k\ll 1+x+K\sum_{j\le k}j^{-3/4}q_{j-1}.
\]
Putting \(b_j=\sqrt{1+j}\,q_j\), this gives
\(b_k\le C(1+x)+CK\sum_{j=1}^k j^{-5/4}b_{j-1}\).
Induction bounds \(b_k\) by
\(C(1+x)\prod_{j\le k}(1+CKj^{-5/4})\), proving the claim.

Set \(s_0=(l+1)^8\). If \(s_0>m'/2\), the trivial bound suffices
in \eqref{ax28df:suffix} since \(m'\ge N/2\).
Otherwise, for all \(s\ge s_0\), the conditions in \(\mathcal B_l\)
give
\[
 T'_s-T'_l\ge -C\sqrt r-C s^{1/4},
\]
since the sum of \(1+A_2j\) for \(l<j\le a_s\) is \(O(s^{1/4})\).
Condition on the coordinates through step \(s_0\) and apply the
claim to the remaining steps with
\(x=C\sqrt r+C s_0^{1/4}+|T'_{s_0}-T'_l|\) and \(K=C\),
using \((s_0+j)^{1/4}\le s_0^{1/4}+j^{1/4}\).
The expectation of the last absolute value is \(O((1+l)^4)\).
This proves \eqref{ax28df:suffix}.

\proofstep{The height integral of the cutoff and its derivative}
We have
\begin{align}
 [\Psi]_\varpi &\ll \sqrt{(1+r)/(1+N)}+o_{\rm p}(1),\notag\\
 [|\partial\Psi|]_\varpi
       &\ll H_{r+1}\sqrt{(1+r)/(1+N)}+o_{\rm p}(1).
 \label{ax28df:cutnorm}
\end{align}
Indeed, take the product \(P\) of the upper polynomials \(U\)
in \eqref{ax28maj:one} for the conditions of \(\mathcal B_0\),
using the index \(s\) in the approximation, and omitting the
vacuous condition on \(B'_1\). Then \(P\ge\ind_{\mathcal B_0}\)
and under the centered law
\[
 \mathbb E_0P\ll\sqrt{(1+r)/(1+N)}.
\]
To verify this, replace the products at the steps \(s\) by their
indicators in decreasing order. With the error at \(l\), the
later indicators imply \(\mathcal B_l\), independently of the
variables up to \(l\). The earlier factors have product with
bounded second norm, and the error at \(l\) has second norm
\(O((1+l)^{-60})\) by \eqref{ax28maj:one} and H\"older.
Thus \eqref{ax28df:suffix} bounds the sum, including the term
with no error. Since \(Z_j\) occurs in \(B'_s\) only for
\(j\le s<j^8\), its degree in \(P\) is \(O((1+j)^C)\).

For these prime polynomials alone the argument of
Lemma~\ref{ax28maj:transfer} gives convergence in the first
mean to the centered Gaussian integral. It applies also to
\(P|\partial Z_s/H_{r+s}|^2\). Indeed the sums have no base
factors \(m_lD_W\), and all coefficients multiplying the prime
operators have modulus at most one, including
\(-\mathrm i x_p/H_{r+s}\) for the normalized derivative.

The sum of the degrees times the corresponding \(H_{r+j}\),
including the two extra degrees, is \(O(\gamma)\) and can be
taken less than \(1/2\). As in the diagonal reduction of that
lemma, all the primes are bounded below by a fixed power of
\(T\), and terms with repeats on the same side have negligible
squared norm. The squarefree diagonal gives the joint Gaussian
moments by the same generating function, with zero linear term.

The normalized derivative coordinate is independent of all the
\(Z_j\) in this law, since the real part of its coefficient
times the conjugate coefficient of \(Z_s\) is zero. Its variance is
\(\tfrac12\int_{H_{r+s+1}}^{H_{r+s}}(x/H_{r+s})^2\,dx/x\le1/2\).
It follows that \([P]_\varpi\) and each
\([P|\partial Z_s/H_{r+s}|^2]_\varpi\) are bounded by
\(O(\sqrt{(1+r)/(1+N)})+o_{\rm p}(1)\).
Cauchy--Schwarz with the common weight \(P\), followed by
\(\sum_{s\ge1}H_{r+s}\ll H_{r+1}\), proves \eqref{ax28df:cutnorm}.

Enlarge each marked interval by \(\sigma A_3/(\gamma\ell)\)
on each side to \(I^+\), so \(t'\in I^+\). Absolute continuity
gives
\[
 1\le |I^+|^{-1}\int_{I^+}\Psi(t)\,dt+
                      \ell\int_{I^+}|\partial\Psi(t)|\,dt .
\]
The enlarged intervals have overlap bounded in terms of the
absolute constants \(\sigma,A_3,\gamma\), since \(u\ge1\),
and lie in \([-2T,2T]\) for sufficiently large \(T\).
Thus \eqref{ax28df:cutnorm}, \(|I^+|\ge u/\ell\) and
\(uH_{r+1}\le\gamma\) give \eqref{ax28df:markedcount}.
Here and below an \(o_{\rm p}(1)\) in a bound can be absorbed
into its positive deterministic term off a set of vanishing
mass because the parameters are fixed in the height limit.

\end{proof}

\subsection{A single selection of separated ordinates}
\label{ax28df:selection}
In this subsection, we prove Theorem~\ref{ax28df:main}.
We use the same measure to select the ordinates for all the
partitions. We then apply Lemma~\ref{ax28df:howmany} at each
of a finite list of lengths.

\begin{proof}[Proof of Theorem~\ref{ax28df:main}]
\proofstep{The measures}
Write \(Y^{(r)}\) for the weighted function \(Y\), and \(Y^{(0)}\) for
the original weighted function with multiplier from \eqref{ax28maj:weight},
without \eqref{ax28df:extra}. We take the same choices of all
the constants throughout, including \(R_0,\eta_0\), so
\eqref{ax28df:mass} holds also for \(Y^{(0)}\). Define a measure
on \([-T,T]\) by
\[
 \lambda(E)=[\ind_{E\cap\mathcal D}|Y^{(0)}|^2]_{w_F},
\]
and define \(\lambda_r\) similarly using \(Y^{(r)}\).
Then \(\lambda_r\le C\lambda\) for an absolute \(C\), by inclusion
of the events and \(p_{N,r}\asymp p_N\). Also
\(c_9\le\lambda([-T,T])\ll1\) by \eqref{ax28df:mass} and
the first two bounds of \eqref{ax28maj:mom}, off a set of
vanishing mass.

Place \([-T,T]\) in a half-open interval of length
\(2^l/\ell\), with \(2T\ell<2^l\le4T\ell\), and bisect
down to intervals of length \(1/\ell\).
For an absolute \(A_5>1\) let \(\mathcal O\) be the union
of the maximal intervals \(I\) of this subdivision with
\[
 \lambda(I)>A_5 D_n(u_I)/Q,\qquad u_I=\ell|I|.
\]
By disjointness \(\sum_I D_n(u_I)\ll Q/A_5\) over these
intervals. Since \(\lambda\le\Lambda\), choose \(A_5\) by
Proposition~\ref{ax28dl:removal} so large that deleting
\(\mathcal O\) loses at most \(c_9/8\) in \(\lambda\)
and in every \(\lambda_r\), off a set of vanishing mass.
This is possible with a single absolute \(A_5\), by the
domination \(\lambda_r\le C\lambda\).
Let \(\lambda'\) and \(\lambda'_r\) be the restrictions to
the complement of \(\mathcal O\).
Then
\begin{equation}\label{ax28df:regular}
 \lambda'(I)\ll D_n(u)/Q\qquad (|I|=u/\ell,\ u\ge1).
\end{equation}
For a dyadic interval of the subdivision this holds by
construction. If \(1\le u\le 2^l\), an interval of length
\(u/\ell\) meets at most three dyadic intervals at the
first length \(v/\ell\ge u/\ell\). Since \(u\le v<2u\),
we have \(D_n(v)\ll D_n(u)\) by \eqref{ax28df:functions}.
If \(u>2^l\) use the full interval, since \(D_n\) is linear
above \(n^2\) and \(2^l>n^2\) for sufficiently large \(T\).

\proofstep{Selection of the ordinates}
Assign each point of \(\mathcal D\cap[-T,T]\) to the nearest
member of \(\mathcal Z_F^\circ\), breaking ties to the left.
Its distance is at most \((2R_0+1)/\ell\) by maximality.
Let \(b_z\) be the mass of \(\lambda'\) assigned to \(z\).
By \eqref{ax28df:regular}, \(Q b_z\le A_6\) with an absolute
\(A_6\ge1\), and
\[
  Q\sum_{z\in I} b_z\ll D_n(u)\qquad (|I|=u/\ell,\ u\ge1).
\]
For the second bound use \(D_n(u+4R_0+2)\ll_{R_0} D_n(u)\),
by iterating the comparison of lengths within a factor two.
In increasing order of \(z\), retain a point each time the floor
of the cumulative sum of \(Q b_z/A_6\) increases. These increments
are zero or one, and on any interval the number retained differs
from the sum of these weights by at most one. Thus the retained
set \(\mathcal Z_F'\) satisfies \eqref{ax28df:subset} by the
total remaining mass and \(D_n(u)\gg1\). It is independent
of \(r\), the length under consideration and the partition.

\proofstep{Counting the intervals}
First take \(1\le u\le n^2\) and \(r=\lceil\log(2+u)\rceil\le N/2\).
For \(I\in\mathcal P_r\) write \(I^*\) for its enlargement
by \((2R_0+1)/\ell\) on each side, including endpoints. Let
\[
 \mathcal P_r^0=\{I\in\mathcal P_r:\#(I^*\cap\mathcal Z_F')<
                              c_{10}u/\sqrt{j(u)}\}
\]
with \(c_{10}>0\) to be chosen. By the assignment, the
rounding estimate and \(\lambda'_r\le C\lambda'\), we have
\[
 \lambda'_r(I)\le C\sum_{z\in I^*}b_z
       \le \frac{C A_6}{Q}\left(1+c_{10}\frac u{\sqrt{j(u)}}\right)
                           \qquad (I\in\mathcal P_r^0).
\]
Consequently the sum over \(\mathcal P_r^0\) is
\(O(\sqrt{j(u)}/u+c_{10})\) by \eqref{ax28df:markedcount}.
Take \(c_{10}\) small enough and \(u_0\) sufficiently large,
both absolute, that for \(u\ge u_0\) this sum is at most \(c_9/8\).
By \eqref{ax28df:markedmass} and the choice of \(A_5\),
the intervals of \(\mathcal P_r\setminus\mathcal P_r^0\) account for at least \(c_9/4\)
in \(\lambda'_r\).

Writing \(M\) for their number, we obtain by
\eqref{ax28df:regular}
\[
 \frac{c_9}4\le \sum_{I\in\mathcal P_r\setminus\mathcal P_r^0}
                   \lambda'_r(I)\ll\frac{M D_n(u)}Q,
 \qquad M\gg\sqrt{\frac{j(u)}J}\frac{T\ell}u .
\]
Each \(I^*\) meets at most an absolute number of cells of the
original partition. Assign \(I\) to one of them containing
\(\gg u/\sqrt{j(u)}\) points of \(\mathcal Z_F'\).
Each cell receives at most a bounded number of assignments,
which proves \eqref{ax28df:count} in this range. For \(1\le u<u_0\)
use \(\#\mathcal Z_F'\gg Q\) and separation, which permits at
most \(u+1\) points in any cell. Since \(u_0\) is absolute,
one point in each occupied cell gives the desired conclusion
after decreasing the constants.

\proofstep{All lengths simultaneously}
If \(u>n^2\) or \(\lceil\log(2+u)\rceil>N/2\), then
\(j(u)\asymp J\) and \(D_n(u)\ll u/\sqrt J\).
For \(u\le T\ell\) at most \(2+2T\ell/u\) intervals
meet \([-T,T]\). Those with fewer than \(c_6u/\sqrt J\) selected
points together contain at most \(4c_6 Q\) of them. By
\eqref{ax28df:subset} we may take \(c_6>0\) so small that at
least half of the selected points remain. As each interval
contains \(O(u/\sqrt J)\) of them, \eqref{ax28df:count} follows.

In the first range it suffices to use the proof for dyadic
\(u\), a finite list at fixed degree. Given any \(v\) in that
range take dyadic \(u\le v<2u\). Each cell of length \(u/\ell\)
meets at most two cells of any partition into half-open intervals
of length \(v/\ell\), and each of the latter meets at most three
of the former.

Since \(j(v)\asymp j(u)\), assigning each counted
cell to one containing at least half its points proves the
claim for \(v\). All the exceptional sets were independent of
the partitions and the maximal subset. Removing the weights
by Lemma~\ref{ax28u:tail} and approximating \(\ind_\Omega\)
from inside as in the proof of \eqref{ax28maj:goal}
completes the proof.
\end{proof}

\subsection{Intervals for a prescribed exceptional proportion}
\label{ax28de:section}

In this subsection, we apply Section~\ref{ax28nf:delete}
with a common cutoff for all the weights of
Lemma~\ref{ax28df:condition}. This gives an analogue of
Theorem~\ref{ax28df:main} with a prescribed exceptional
proportion.

Fix \(0<\epsilon\le1/2\) and put
\[
 U_\epsilon=\epsilon^{-1},\qquad
 J_\epsilon=\log(2+U_\epsilon),\qquad
 j_\epsilon(u)=\log(2+\min(u,U_\epsilon)).
\]
Write \(D_\epsilon(u)=u/\sqrt{j_\epsilon(u)}\) as in
\eqref{ax28df:functions},
and put \(Q_\epsilon=T\ell/\sqrt{J_\epsilon}\).

\begin{corollary}\label{ax28de:main}
For every fixed \(n\ge2\) and every \(\Omega\) as in
Theorem~\ref{ax28maj:main}, the following holds for a subset of
\(\mathcal F_\Omega(T)\) of lower limiting proportion at least
\(1-\epsilon\). For every maximal \(1/\ell\)-separated subset
\(\mathcal Z_F^\circ\) of \(\mathcal Z_F\) there is a single
\(\mathcal Z_F'\subset\mathcal Z_F^\circ\) such that
\[
 \#\mathcal Z_F'\gg Q_\epsilon,\qquad
 \#(\mathcal Z_F'\cap I)\ll D_\epsilon(u)
             \qquad (|I|=u/\ell,\ u\ge1).
\]
For every \(1\le u\le T\ell\) and every partition of the real
line into half-open intervals \(I\) of length \(u/\ell\),
\begin{equation}\label{ax28de:count}
 \#\{I:\#(\mathcal Z_F'\cap I)\ge c D_\epsilon(u)\}
       \gg \sqrt{\frac{j_\epsilon(u)}{J_\epsilon}}\,\frac{T\ell}{u}.
\end{equation}
For all \(u\ge1\) the sum in \eqref{ax28df:cap}, taken with
\(\mathcal Z_F'\) and \(D_\epsilon\), is \(\gg Q_\epsilon\).
All these assertions hold simultaneously in the lengths and
intervals, with \(c>0\) and the implied constants absolute.
\end{corollary}

\begin{proof}
\proofstep{A common cutoff}
Choose the parameters of the mollifier as in the proof of
Theorem~\ref{ax28df:main}, leaving \(N\) free.
Take \(N=\lceil C_*(1+\log(1/\epsilon))\rceil\) with a sufficiently
large absolute \(C_*\). Thus \(1+N\asymp J_\epsilon\),
\(\lceil J_\epsilon\rceil\le N/2\) and
\(U_\epsilon\le b^{-1}\), where \(b=\gamma e^{-N}/L\).
Use the original event for \(r=0\) and the restriction
\eqref{ax28df:extra} for \(2\le r\le\lceil J_\epsilon\rceil\).
Write \(p_{N,0}=p_N\) and denote the corresponding functions
in \eqref{ax28maj:weight} by \(V^{(r)},m^{(r)}\).
By inclusion and \(p_{N,r}\asymp p_N\),
\[
 p_{N,r}^{-1/2}V^{(r)}(t)\le C' p_N^{-1/2} e^{N/2-\sqrt N}
\]
with a single absolute \(C'\). In Section~\ref{ax28nf:delete}
multiply \(C_N\) by \(C'\) and use \(R=R_0\). The resulting
function in \eqref{ax28nf:L1} is independent of \(r\).
Thus one cutoff \(\xi\) satisfies \eqref{ax28nf:size} outside
one exceptional set of upper limiting \(\mathcal E\)-mass
\(O(e^{-N/2})\).

For each \(r\) use \(X_j^{(r)},Y^{(r)}\) of
\eqref{ax28nf:core} with \(m=m^{(r)}\). That estimate holds
with the common \(\xi\). Indeed the polynomial bounds and
transition estimates with the restricted events follow from Lemma~\ref{ax28df:condition}, and on \(\{\xi>0\}\)
in \([-T,T]\) the contribution of the last interval is at most \(2\eta_0\)
pointwise. This argument allows \(1/2+2b\ge\tau_n\).

\proofstep{Mass near the simple zeros}
Use \(\mathcal D,\eta\) of Proposition~\ref{ax28df:cover} and
put \(\lambda_r(E)=[\ind_{E\cap\mathcal D}|Y^{(r)}|^2]_{w_F}\).
In the lower estimate of Section~\ref{ax28nf:delete} for
\(U=\omega_F(t/T)\eta\xi m^{(r)}\), the loss on \(\mathcal D\)
is at most \(2\|X_1^{(r)}\|_{w_F}\lambda_r([-T,T])^{1/2}\).
The additional loss is bounded by
\[
 2\|X_1^{(r)}\|_{w_F}
 [|Y^{(r)}|^4]_{w_F}^{1/4}[\ind_{\{\xi<1\}}]_{w_F}^{1/4}
 \ll_{R_0,\eta_0}(1+N)^{1/8}e^{-\sqrt N/8}+o_{\rm p}(1).
\]
The replacement of \(X_1^{(r)}\) by \(m^{(r)}\partial Z\)
on \(\{\eta\xi>0\}\) and the estimates for the right side of
\eqref{ax28ls:inequality} are unchanged. Hence, by
\eqref{ax28ls:gap}, taking \(\eta_0\) small, \(R_0\) large
and then \(C_*\) sufficiently large gives
\(\lambda_r([-T,T])\gg1\). The upper bound \(\ll1\) follows
from the norms of \(X_1^{(r)}\) and \(X_1^{(r)}-Y^{(r)}\)
in \eqref{ax28nf:core}.

These bounds hold for all the indicated
\(r\) outside the common exceptional set and a set of vanishing
mass, since \(\epsilon\) is fixed in the height limit.
We take the finite union over \(r\) only for the sets of
vanishing mass. The exceptional set of upper limiting mass
\(O(e^{-N/2})\) comes from the single cutoff \(\xi\).
Fix \(C_*\) large enough also to make the upper limiting
exceptional mass at most \(\epsilon\).

\proofstep{The lengths}
The products used in Lemma~\ref{ax28df:moment}, the estimate
for \(|y|>A_3\) and the proof of \eqref{ax28df:cutnorm} all
have length exponent below \(1/2\) on each side of the diagonal
comparison. Thus \eqref{ax28df:set}
holds with \(N\asymp J_\epsilon\) for each fixed
\(1\le H\le b^{-1}\). This includes \(e^{N/8}\) in
Proposition~\ref{ax28dl:removal} even when \(e^{N/8}>U_\epsilon\).
Only finitely many such \(H\) are used at fixed \(\epsilon\).

With the mass bound just proved, \eqref{ax28df:markedmass} and
\eqref{ax28df:markedcount} apply at each dyadic \(u\le U_\epsilon\)
with \(r=\lceil\log(2+u)\rceil\) and \(j_\epsilon,J_\epsilon\)
in place of \(j,J\), choosing \(A_3\) sufficiently large.
Decrease \(c_9\) to the smaller of the two absolute lower
bounds for the total mass, choosing \(A_3\) after this decrease.
Use Proposition~\ref{ax28dl:removal} with \(Y_\circ=U_\epsilon\).

It applies to \(\Lambda\) with the original mollifier and
requires no condition on \(1/2+2b\). Since
\(\lambda_r\le C\lambda_0\le C\Lambda\), the same deletion of dyadic intervals, rounding and passage from
dyadic lengths in Theorem~\ref{ax28df:main} give the asserted
selection and \eqref{ax28de:count} up to \(U_\epsilon\).
Above \(U_\epsilon\) we have \(D_\epsilon(u)=u/\sqrt{J_\epsilon}\),
so the last counting argument in Section~\ref{ax28df:selection} applies
up to \(T\ell\).

For \(1\le u\le T\ell\) each interval counted
in \eqref{ax28de:count} contributes at least
\(\min(1,c)D_\epsilon(u)\) to the capped sum. For \(u>T\ell\)
the sum is at least
\(\min(\#\mathcal Z_F',D_\epsilon(u))\).
Removing the spatial weight and
approximating \(\ind_\Omega\) from inside as in the proof of
\eqref{ax28nf:result} gives the stated proportion.
\end{proof}

\subsection{Covers and pairs of ordinates}
\label{ax28dl:pairssection}
In this subsection, we deduce two consequences of
Theorem~\ref{ax28df:main} and Corollary~\ref{ax28de:main}.
Write \(Y_\circ=n^2\) or \(Y_\circ=1/\epsilon\), respectively,
and use \(D,j,J,Q\) of Section~\ref{ax28df:delete}.

\begin{corollary}\label{ax28dl:pairs}
For the same sets of forms and selected ordinates, every
finite cover of \(\mathcal Z_F\) by intervals of lengths
\(u_i/\ell\), \(u_i\ge1\), satisfies
\begin{equation}\label{ax28df:covering}
                        \sum_i D(u_i)\gg Q .
\end{equation}
There exist absolute \(0<c<1\) and \(u_0>1\) such that the
same set of ordinates satisfies
\[
 \#\big\{(z,z')\in(\mathcal Z_F')^2:
                 cu\le\ell|z-z'|\le u\big\}
              \asymp QD(u)\qquad (u_0\le u\le T\ell).
\]
Moreover for every such \(u\), at least \(\gg Q\) choices of
\(z\) have \(\gg D(u)\) such neighbors \(z'\).
\end{corollary}
\begin{proof}
The two results give
\begin{equation}\label{ax28dl:upper}
       \#(\mathcal Z_F'\cap I)\ll D(u)
                     \qquad (|I|=u/\ell,\ u\ge1).
\end{equation}
Summing over a cover gives \eqref{ax28df:covering}, since
\(\#\mathcal Z_F'\gg Q\). Applying \eqref{ax28dl:upper}
to \([-T,T]\) gives \(\#\mathcal Z_F'\ll Q\), and applying
it to the interval of radius \(u/\ell\) about each selected
point gives the upper bound for the pairs.
For the lower bound, in any partition as in \eqref{ax28df:count}
at least \(\gg Q/D(u)\) cells contain at least \(c'D(u)\)
selected points for an absolute \(c'>0\), using
\eqref{ax28de:count} in the second case.
For \(0<c<1/2\) and \(2cu\ge1\) we have
\[
       D(2cu)\le2c\sqrt{1+\log(1/(2c))}\,D(u)
\]
since \(j(u)\le j(2cu)+\log(1/(2c))\) and \(j(2cu)\ge1\).
By \eqref{ax28dl:upper} choose \(c\) sufficiently small and
then \(u_0\ge1/(2c)\) so that at most \(c'D(u)/2\) selected
points are within \(cu/\ell\) of any given point. Each selected
point of the indicated cells thus has at least \(c'D(u)/2\)
neighbors in the required range in its own cell.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ax28df:intro}]
Use Theorem~\ref{ax28df:main} with \(Y=n^2\) and
Corollary~\ref{ax28de:main} with \(Y=1/\epsilon\).
In both cases put \(j_Y(k)=\log(2+\min(k,Y))\),
\(J_Y=\log(2+Y)\). For \(A\ge1\) take
\[
 u=A k\sqrt{j_Y(k)} .
\]
Then \(j_Y(k)\le j_Y(u)\le (2+\log A) j_Y(k)\).
The lower bound on the number of points in each interval
of \eqref{ax28df:count} or \eqref{ax28de:count} is therefore
at least
\[
 \frac{c A}{\sqrt{2+\log A}} k
\]
for some absolute \(c>0\). Fix \(A\) sufficiently large
that this exceeds \(k\). The restriction \(k\le T\ell/(A\sqrt{J_Y})\)
implies \(u\le T\ell\). Writing \(M\) for the number of these intervals, we have
\[
 M\gg\sqrt{\frac{j_Y(u)}{J_Y}}\frac{T\ell}{u}
   \gg \frac{T\ell}{k\sqrt{J_Y}} .
\]
These intervals are disjoint and all the selected points
are separated by at least \(1/\ell\). This proves the theorem.
\end{proof}

\section{Height averages and the shortest primes}
\label{ax28dl:section}
\sectionopening{In this section, we prove
Lemma~\ref{ax28dl:approx}. We separate three ranges of
primes in the diagonal of Section~\ref{ax28df:momentsection}.
The shortest primes give a single polynomial with small
mean squared derivative. For the longest primes the average
in height has small variance. On the intervening intervals
of primes we retain enough of the conditions on partial
sums to preserve the factor \(1/\sqrt N\) in this variance.
These estimates allow us to treat all lengths by
Proposition~\ref{ax28dl:removal}.}

Use the original weight of \eqref{ax28maj:weight} before
imposing \eqref{ax28df:extra}. Keep \(b=\vartheta=\gamma e^{-N}/L\),
\(W=q_1\chi\), and \(A_F,A_{F,H}\) of
Section~\ref{ax28df:momentsection}. As in
Section~\ref{ax28ls:section}, write \(A=\int_0^\infty|P_0'|^2\).
We may decrease \(\gamma\) and increase the lower bound for
\(N\). In each height limit the parameters and degree are fixed.

\subsection{The polynomials for the prime intervals}
\label{ax28dl:poly}
In this subsection, we adapt the polynomials of
Lemma~\ref{ax28maj:envelope} to a length \(e^r/\ell\).
We keep the initial and final conditions on the partial
sums separately. Fix \(r\) as in Lemma~\ref{ax28dl:approx}
and put
\[
 h=\lfloor r/4\rfloor,\qquad l=2r,\qquad m=\lfloor N/2\rfloor.
\]
For a vector \(X=(X_i)_{1\le i\le N}\) use the polynomials of
Lemma~\ref{ax28maj:envelope} with \(k=1\). For \(i\le h\)
let \(A_i\) be its full factor for \(E_0\). For \(i>l\) write
\(U_i\) for the product of the one or two upper polynomials
in \eqref{ax28maj:one} for the conditions of \(E_l\) at \(i\).
Let \(V_i\) be the sum of the same products with one \(U\)
replaced by its error polynomial \(V\). Define
\[
 U_l^\circ=\prod_{i>l}U_i,\qquad
 R_l^\circ=\sum_{i>l} V_i\prod_{\substack{j>l\\ j\ne i}}U_j,
 \qquad G_h=\prod_{i\le h} A_i^*,\qquad
 \Theta_h=\prod_{i>h}T_i^* .
\]
Here the star denotes division by \(e^{1-2X_i}\) as in that
lemma. We have pointwise
\begin{align}
 &\ind_{E_l}\le U_l^\circ\le1+R_l^\circ,\notag\\
 &F_{0,1}\le
    \left(\prod_{i\le h}A_i\right)
    \left(\prod_{i>h}T_i\right)U_l^\circ
    = e^{N-2S_N^X}G_h\Theta_h U_l^\circ .
 \label{ax28dl:polys}
\end{align}
For the first inequality let \(J_i\) denote the indicator of
the conditions retained at step \(i\) in \(E_l\). Then
\(0\le U_i-J_i\le V_i\). Telescoping the two products and
using \(J_i\le U_i\) gives
\(0\le U_l^\circ-\ind_{E_l}\le R_l^\circ\).
For the second inequality it suffices to work on \(E_0\),
where \(E_l\) holds, \(A_i^*\ge1\) for \(i\le h\) and
\(T_i^*\ge1\) for \(i>h\).
The variables used by \(U_l^\circ\) have indices strictly
larger than \(l\).

\begin{lemma}\label{ax28dl:polybound}
For independent real Gaussian coordinates of variance \(1/2\)
and real means \(d_i\), \(|d_i|\le8\), let \(D_*=\sum_i|d_i|\).
Then
\begin{align}
 \mathbf E_d G_h&\ll (1+D_*)/\sqrt r,\qquad
             \|G_h\|_{L^4(d)}+\|R_l^\circ\|_{L^2(d)}
                         +\|U_l^\circ\|_{L^4(d)}\ll1,\notag\\
 \mathbf E_d (U_l^\circ)^2
     &\ll (1+D_*)r^4/\sqrt N,\qquad
 \mathbf E_d R_l^\circ\ll (1+D_*)r^{-40}/\sqrt N,\notag\\
 \mathbf E_d \big(G_h^2(U_l^\circ)^2|\Theta_h-1|^2\big)
     &\ll (1+D_*)r^{-40}/\sqrt N .
 \label{ax28dl:epoly}
\end{align}
\end{lemma}
\begin{proof}
The first expectation follows by the last error argument in
\eqref{ax28maj:polyerror} on \(h\) steps, using the ordinary
lower boundary at the last step, as in \eqref{ax28df:drift}.
In detail, the term with no error is \(O((1+D_*)/\sqrt h)\)
by the proof of \eqref{ax28maj:drift}.

The term with last
error at \(i\) is bounded by this quantity times
\(C(1+i)^4\delta_i\), since the later conditions with the
initial coordinates omitted are independent of the earlier
factors. Here \(\delta_i\ll(1+i)^{-60}\) is as in
Lemma~\ref{ax28maj:envelope}. The norm bounds follow by
H\"older and \eqref{ax28maj:one}, \eqref{ax28maj:small}.
For \(R_l^\circ\) use \(\|V_i\|_4\ll\delta_i\) and sum.

For \(a\ge l\), replacing the factors \(U_i^2\), \(i>a\),
by the indicators in decreasing order gives a term with no
error bounded by \(\ind_{E_a}\). With last error at \(i>a\)
the later indicators are bounded by \(\ind_{E_i}\), independently
of all factors up to \(i\). The error in \(U_i^2\) has second
norm \(O(\delta_i)\) since \(U_i-J_i\le V_i\) for its indicator
\(J_i\).

In particular, with \(a=l\) this proves the bound on
\(\mathbf E_d(U_l^\circ)^2\) by \eqref{ax28maj:drift}.
For \(R_l^\circ\) the same expansion of the unsquared factors
after its marked index \(j\) bounds the terms with last error at
\(i\ge j\) by \(C\delta_i(1+i)^4(1+D_*)/\sqrt N\). Sum over
\(l<j\le i\) to obtain the stated estimate.

Finally telescope
\[
 \Theta_h-1=\sum_{j>h}(T_j^*-1)\prod_{h<i<j}T_i^* .
\]
By the Taylor estimate for \(T_j\) in
Lemma~\ref{ax28maj:envelope},
\(\|T_j^*-1\|_{q_j^\circ}\ll\delta_j\).
For each summand multiplied by \(G_hU_l^\circ\), bound the
squared norm by the preceding expansion of \(U_i^2\) for
\(i>a=\max(j,l)\). In the no-error term the factors through
\(a\), including \(|T_j^*-1|^2\), have product of first norm
\(O(\delta_j^2)\), and \(E_a\) is independent of them.

In an error term at \(i>a\) the factors through \(i-1\)
have product of second norm \(O(\delta_j^2)\) by H\"older.
Indeed each step uses at most a bounded number of factors
from \eqref{ax28maj:one} and the Taylor estimate, and
\(\sum_{i\ge1}16/q_i^\circ<1/2\). Thus the squared norm is
\(\ll\delta_j^2(1+a)^4(1+D_*)/\sqrt N\).
In fact
\[
 \sum_{j>h}\delta_j(1+\max(j,l))^2\ll
 \sum_{j>h}(1+j)^{-58}\ll r^{-57},
\]
since \(l=2r\) and \(h=\lfloor r/4\rfloor\).
Summing the square roots and squaring proves the last bound.
\end{proof}

\subsection{Separation in the Gaussian integral}
\label{ax28dl:split}
In this subsection, we use Lemma~\ref{ax28dl:polybound}
to separate the two ranges of primes in the Gaussian
expression for \(|m_0D_W|^2\). Put \(a=H_{h+1}\),
\(d=H_{m+1}\). Thus
\(Lb<d<a\). We use the functions
\begin{align*}
 g_{s,\alpha}(x)&=(e^{-sx}-e_\alpha(x)\ind_{\{x\le\gamma\}})
                                               \ind_{\{x>a\}},\\
 k_Z(x)&=(\ind_{\{x\le Lb\}}-e^{-Zx/b})\ind_{\{x\le d\}} .
\end{align*}
As in Section~\ref{ax28dl:model}, put
\[
 \mathfrak H_{v,\alpha}
 =\int_W\exp\mathcal W(e_v g_{s,\alpha}),\qquad
 \mathfrak B_v=\int_{P_0}\exp\mathcal W(e_v k_Z).
\]
In particular \(\mathfrak B_v\) is independent of \(r\).
We will use the polynomial bounds from the previous subsection
with \(X=\mathsf X(v,\alpha)\).

\begin{lemma}\label{ax28dl:sep}
Uniformly in \(v,\alpha\) we have
\begin{align}
 &\mathbf E\left[
  G_h^2(U_l^\circ)^2
    \left|\Theta_h|\mathfrak F_{v,\alpha}|^2
             -|\mathfrak H_{v,\alpha}|^2|\mathfrak B_v|^2\right|^2
   \right]\ll (1+|\alpha|)^C r^{-20}/\sqrt N,\notag\\
 &\mathbf E\big((U_l^\circ)^2|\mathfrak B_v|^4\big)
                  \ll r^4/\sqrt N,\qquad
 \mathbf E\big(R_l^\circ|\mathfrak B_v|^2\big)
                  \ll r^{-40}/\sqrt N .
 \label{ax28dl:sepbounds}
\end{align}
\end{lemma}
\begin{proof}
\proofstep{Bounds for the functions}
Use \(\|\cdot\|\) for the norm with measure \(dx/x\) in this
proof and write \(M_1=2+|s|+|Z|+|\alpha|\).
For \(f\) equal to any of \(f_{s,Z,\alpha},g_{s,\alpha},k_Z\)
or \(g_{s,\alpha}+k_Z\), the bounds \eqref{ax28dl:size}
hold by the same proof, since \(d<a\) and the last two
functions are restrictions of the first two summands there.
For \(q=f_{s,Z,\alpha}-g_{s,\alpha}-k_Z\), we have
\begin{equation}\label{ax28dl:small}
 \|q\|+\sum_i\|q\ind_{I_i}\|
       \le C\big((1+|s|+|\alpha|)a+e^{-d/b}\big)=:\Delta_* .
\end{equation}
Indeed the difference is exactly
\[
 q=(e^{-sx}-1)\ind_{\{x\le Lb\}}
  +(e^{-sx}-e_\alpha(x))\ind_{\{Lb<x\le a\}}
  -e^{-Zx/b}\ind_{\{x>d\}} .
\]
The first two terms are bounded by \((|s|+|\alpha|)x\)
on \((0,a]\). Their interval norms sum geometrically.
On \(de^j<x\le de^{j+1}\), \(j\ge0\), the last term has
norm at most \(e^{-de^j/b}\). These intervals agree with
the prime intervals up to \(\gamma\), and \(d/b\ge1\),
so their sum is \(O(e^{-d/b})\).

\proofstep{Exponential changes of measure}
For a nonnegative function \(R\) of the \(\mathsf X_i\) we have
\[
 \mathbf E\big(R\, \exp(\Rea\mathcal W(e_v f))\big)
       =e^{\|f\|^2/4}\mathbf E_\delta R,\qquad
 \delta_i=\tfrac12\Rea\int_{I_i} f(x)\overline{e_\alpha(x)}\,dx/x .
\]
This follows by the Gaussian exponential formula. In particular
with \(4f\) in place of \(f\) in this identity for a function
from \eqref{ax28dl:size}, the means have absolute values at most
six, their sum of absolute values is \(O(\log M_1)\), and the
scalar factor is \(O(M_1^C)\). The same statements with bound
eight on the means hold if we add any one of
\(\pm q/\Delta_*,\ \pm\mathrm i q/\Delta_*\) to \(4f\),
by \eqref{ax28dl:small}.

It follows from Minkowski's inequality in the weighted fourth
norm, \eqref{ax28dl:epoly} and independence of the first \(h\)
and the last \(N-l\) coordinates under any of these changes that
\begin{align*}
 \mathbf E\big(G_h^2(U_l^\circ)^2
        (|\mathfrak F_{v,\alpha}|^4+
                     |\mathfrak H_{v,\alpha}\mathfrak B_v|^4)\big)
      &\ll (1+|\alpha|)^C r^4/\sqrt N,\\
 \mathbf E\big(G_h^2(U_l^\circ)^2|\Theta_h-1|^2
                          |\mathfrak F_{v,\alpha}|^4\big)
      &\ll (1+|\alpha|)^C r^{-40}/\sqrt N .
\end{align*}
The same argument for \(k_Z\) alone, which has no dependence
on \(\alpha,s\), proves the second line of
\eqref{ax28dl:sepbounds}. For the difference of the complex
integrals use
\[
 |e^z-e^{z'}|\le |z-z'|(e^{\Rea z}+e^{\Rea z'}),\qquad
 |w|^4\ll e^{\Rea w}+e^{-\Rea w}+e^{\Im w}+e^{-\Im w}.
\]
In the latter inequality take \(w=\mathcal W(e_vq)/\Delta_*\).
Thus the same four additional changes of mean give
\[
 \mathbf E\big(G_h^2(U_l^\circ)^2
       |\mathfrak F_{v,\alpha}-\mathfrak H_{v,\alpha}\mathfrak B_v|^4
       \big)\ll (1+|\alpha|)^C e^{-4h}r^4/\sqrt N .
\]
In all these estimates the fixed transforms absorb every required
power of \(|s|+|Z|\), and \(e^{-d/b}\ll e^{-h}\).
Cauchy--Schwarz applied to the difference of the squared moduli
now proves the first line of \eqref{ax28dl:sepbounds}.
\end{proof}

\subsection{The contribution of the first intervals}
\label{ax28dl:high}
In this subsection, we estimate the covariance between
the first \(h\) coordinates at two heights. The separation
in Lemma~\ref{ax28dl:sep} will allow us to average this
estimate independently of the remaining coordinates.

Write
\[
 L_{v,\alpha}=G_h(\mathsf X(v,\alpha))|\mathfrak H_{v,\alpha}|^2,
 \qquad c_\alpha=\mathbf E L_{v,\alpha}.
\]
The expectation is independent of \(v\) since multiplication by
\(e_v\) preserves the Gaussian law. All the \(L_{v,\alpha}\)
together depend only on the Gaussian variables for \(x>a\).
The variables \(U_l^\circ(\mathsf X(v,\alpha))\) and
\(\mathfrak B_v\) together use only \(x\le a\).

\begin{lemma}\label{ax28dl:cov}
For every real \(v,\alpha\) we have
\begin{align}
 0\le c_\alpha&\ll(1+|\alpha|)^C/\sqrt r,\qquad
       \mathbf E L_{v,\alpha}^2\ll(1+|\alpha|)^C,\notag\\
 |\mathbf E\big((L_{v,\alpha}-c_\alpha)(L_{v',\alpha}-c_\alpha)\big)|
       &\ll(1+|\alpha|)^C e^{-r/8}
              \qquad (|v-v'|\ge e^{r/2}).
 \label{ax28dl:covbound}
\end{align}
\end{lemma}
\begin{proof}
For the first line apply the exponential changes in
Lemma~\ref{ax28dl:sep} to \(g_{s,\alpha}\) together with the
first line of \eqref{ax28dl:epoly}. For instance,
\(|\mathfrak H_{v,\alpha}|^2\) is bounded by a fixed constant
times the integral of \(\exp(2\Rea\mathcal W(e_v g_{s,\alpha}))\)
against the absolute contour measure for \(W\).

\proofstep{The Gaussian comparison}
Expand each squared modulus using two contour variables \(s,t\).
Its integrand, including \(G_h\), is
\[
    G_h(X)\exp\left(Z_1+\overline {Z_2}\right),\quad
    X_i=\mathsf X_i(v,\alpha)\ (i\le h),\quad
    (Z_1,Z_2)=\big(\mathcal W(e_v g_{s,\alpha}),
                         \mathcal W(e_v g_{t,\alpha})\big).
\]
View this as a function of \(h+4\) real Gaussian coordinates
using the real and imaginary parts of \(Z_1,Z_2\). In the
second copy use \(v',s',t'\). For \(R=|v-v'|>0\), every
cross covariance between the copies is
\begin{equation}\label{ax28dl:cross}
     \ll (2+|s|+|t|+|s'|+|t'|+|\alpha|)^C/(aR).
\end{equation}
Indeed it is a real or imaginary part of an integral with
oscillation \(e_{v-v'}\) and amplitude \(f\bar g/x\), up to
a factor of modulus at most one. The functions here are
\(e_\alpha\ind_{I_i}\) with \(i\le h\) or the indicated
\(g_{s,\alpha}\) and its counterparts. They vanish below \(a\).
Endpoint terms and the integral of the derivative of the
amplitude are bounded by \(a^{-1}\) times the displayed
polynomial. This follows on the finitely many intervals of
continuity from the formulas for the functions and exponential
decay above \(\gamma\). Integration by parts proves
\eqref{ax28dl:cross}.

Every first derivative of the displayed integrand has second
norm bounded by a polynomial in \(r,2+|s|+|t|+|\alpha|\).
For the derivatives in \(Z_1,Z_2\) this follows by the
exponential change of mean as above. For the other derivatives
write \(G_h=\exp(-h+2\sum_{i\le h}X_i)P(X)\) with \(P\) a
polynomial of degree \(O((1+h)^C)\) in each variable.

Under independent variance \(1/2\) coordinates of arbitrary
means, a polynomial of degree at most \(d_i\) in \(X_i\) satisfies
\(\|\partial_i P\|_2^2\le2d_i\|P\|_2^2\). This follows by
expanding in the orthonormal Hermite polynomials in that
coordinate, for which differentiation lowers the degree \(j\)
with coefficient \(\sqrt{2j}\), and integrating the other
coordinates. Absorb the square of the exponential in \(G_h\)
into the Gaussian measure to apply this inequality. It gives
\[
   \mathbf E_\delta|\partial_i G_h|^2
       \le (8+4d_i)\mathbf E_\delta G_h^2 .
\]
The means \(\delta\) after absorbing
\(\exp(2\Rea(Z_1+Z_2))\) have absolute values at most four.
Thus \eqref{ax28dl:epoly} gives the claimed bound.

Interpolate between independent copies and the given joint
law by multiplying all cross covariances by \(z\in[0,1]\),
keeping the two marginal laws fixed. For functions \(f_1,f_2\)
of the two vectors the derivative of the expectation of their
product is
\[
 \sum_{i,j} C_{ij}\mathbf E_z
              \big((\partial_i f_1)(\partial_j f_2)\big),
\]
where \(C_{ij}\) are the original cross covariances.
For the functions used here the formula follows directly by
differentiating the Gaussian exponential formula, then taking
derivatives in auxiliary variables for the polynomial factors.
It applies also to singular covariance matrices.
Integrate from zero to one using Cauchy--Schwarz with the
fixed marginal derivative norms just proved. By
\eqref{ax28dl:cross}, after integrating the four contours
the absolute covariance is
\[
             \ll (1+r+|\alpha|)^C/(aR).
\]
Here the sum over the \((h+4)^2\) pairs of derivatives is
included in the polynomial. For \(R\ge e^{r/2}\) we have
\[
 \frac{(1+r)^C}{aR}\le
   \gamma^{-1}(1+r)^C e^{-r/4}\ll_\gamma e^{-r/8}.
\]
This gives the second line of \eqref{ax28dl:covbound}.
We fix \(\gamma\) absolutely before using this estimate.
\end{proof}

For fixed \(\alpha\) put
\[
 K_{v,\alpha}=U_l^\circ(\mathsf X(v,\alpha))|\mathfrak B_v|^2 .
\]
The second line of \eqref{ax28dl:sepbounds} gives
\(\mathbf E K_{v,\alpha}^2\ll r^4/\sqrt N\). By independence
of the two frequency ranges, for \(H=e^r\)
\begin{equation}\label{ax28dl:average}
 \mathbf E\left|\frac1H\int_{-H}^0
       (L_{v,\alpha}-c_\alpha) K_{v,\alpha}\,dv\right|^2
     \ll (1+|\alpha|)^C r^{-20}/\sqrt N .
\end{equation}
Indeed the integrand in the square after taking expectation
is the covariance of the \(L\)'s times the expectation of
the product of the \(K\)'s. The latter is \(O(r^4/\sqrt N)\).
The relative measure of \(|v-v'|<e^{r/2}\) is at most
\(2e^{-r/2}\), so the two estimates in
\eqref{ax28dl:covbound} prove \eqref{ax28dl:average}.

\subsection{The polynomial for the shortest primes and transfer to height}
\label{ax28dl:transfer}
In this subsection, we approximate the last Gaussian
factor of Section~\ref{ax28dl:split} by a polynomial and
complete the proof of Lemma~\ref{ax28dl:approx}.
Set \(D_0=N^3\) and write \(E_j(z)=\sum_{i=0}^j z^i/i!\).
Recall that \(d=H_{\lfloor N/2\rfloor+1}\).
Use \(k_Z^0=k_Z\ind_{\{x\ge be^{-3N}\}}\), with \(k_Z\)
as in Section~\ref{ax28dl:split}, and define
\begin{align}
 B_F(t)&=\int_{P_0,\ |\Im Z|\le e^N}
      E_{D_0}\left(\sum_p\lambda_F(p)p^{-s_t}k_Z^0(x_p)\right),
           &P_F(t)&=|B_F(t)|^2,\notag\\
 \mathfrak B_v^0&=\int_{P_0,\ |\Im Z|\le e^N}
             E_{D_0}\left(\mathcal W(e_v k_Z^0)\right).
 \label{ax28dl:shortpoly}
\end{align}
We have uniformly in \(v\)
\begin{equation}\label{ax28dl:approxB}
 \|\mathfrak B_v-\mathfrak B_v^0\|_8\ll e^{-N},\qquad
 \|\mathfrak B_v^0\|_8\ll1,\qquad
 \left\|\frac{d}{dv}\mathfrak B_v^0\right\|_4\ll d .
\end{equation}
Here the derivative is in the indicated Gaussian norm.
In fact \(\|k_Z\|^2\ll \log(2+|Z|)\) by the proof of
\eqref{ax28dl:size}, so for all fixed finite \(p\) the
exponential has \(p\)-norm polynomial in \(2+|Z|\), including
with \(k_Z^0\) in place of \(k_Z\). The discarded contour
has negligible contribution by rapid decay. On the retained
contour \(\|k_Z-k_Z^0\|\ll |Z|e^{-3N}\ll e^{-2N}\).
The inequality for differences of exponentials in
Lemma~\ref{ax28dl:sep} and Cauchy--Schwarz give the required
error for this truncation after integration. For the Taylor
truncation the \(p\)-norm of the tail is at most
\[
        \sum_{i>D_0}\big(C_p\sqrt{(1+N)/i}\big)^i
                           \ll_p e^{-2N}
\]
by the Gaussian moment bound and \(i!\ge(i/e)^i\).
For the derivative use the same bound with \(D_0-1\) and
the extra factor \(\mathcal W(-\mathrm i x e_v k_Z^0)\),
whose eighth norm is \(O(d\sqrt{\log(2+|Z|)})\). This proves
\eqref{ax28dl:approxB}.

\begin{proof}[Proof of Lemma~\ref{ax28dl:approx}]
\proofstep{The two height averages}
In \eqref{ax28dl:polys} let
\[
 \mathcal P_r=\left(\prod_{i\le h}A_i\right)
          \left(\prod_{i>h}T_i\right) U_l^\circ .
\]
In the following height averages put \(\alpha=\sigma y/\gamma\)
and \(X=X(t;\alpha)\) in the integrands before translation.
Use
\begin{align*}
 Z_{F,r}&=\left\langle |m_0D_W|^2
                  \int\mathcal P_r(X)\,d\nu(y)\right\rangle_H,\\
 M_{F,r}&=c_*\left\langle P_F
                   \int c_\alpha U_l^\circ(X)\,d\nu(y)\right\rangle_H,\\
 E_{F,r}&=c_*\left\langle P_F
                   \int c_\alpha R_l^\circ(X)\,d\nu(y)\right\rangle_H .
\end{align*}
All three are nonnegative. By \eqref{ax28dl:polys},
\eqref{ax28dl:covbound} and the exponential tails of \(d\nu\),
\begin{equation}\label{ax28dl:major}
 p_N A_{F,H}\le Z_{F,r},\qquad
 M_{F,r}\le C r^{-1/2}\langle P_F\rangle_H+E_{F,r}.
\end{equation}

\proofstep{Lengths}
The substitutions \eqref{ax28dl:sub} apply to the squared
difference of the first two averages, the first moment of
the third, and the moments in \eqref{ax28dl:slow}.
Indeed a product uses at most two copies of \(m_0D_W\)
on each side. The degrees for the other prime intervals are
\(O((1+i)^C)\) per variable by the construction in
Lemma~\ref{ax28maj:envelope}. Thus their contribution to the
length on either side, including both shifts, is \(O(\gamma)\).

The additional length for \eqref{ax28dl:shortpoly} is bounded
by \(4N^3 H_{\lfloor N/2\rfloor+1}=O(\gamma)\).
Taking \(\gamma\) sufficiently small therefore leaves a strict
bound below \(1/2\), since \(2b_W<1/2\). The contour in
\eqref{ax28dl:shortpoly} is compact for fixed \(N\), and the
prime coefficients there have modulus at most two.

These
finite integrals and the averages in the shifts can be taken
in \eqref{ax28dl:sub}. The normalized derivative corresponds
to \(d/dv\) there by multiplication of a prime coefficient by
\(-\mathrm i x_p\). In particular the two diagonal limits for \eqref{ax28dl:slow}
are bounded respectively by
\[
 \|\mathfrak B_0^0\|_4^4,\qquad
 4\|\mathfrak B_0^0\|_4^2
       \left\|\left.\frac{d}{dv}\mathfrak B_v^0\right|_{v=0}\right\|_4^2
 \ll d^2\ll e^{-N}
\]
where the last estimates apply to the second expression.
The first is \(O(1)\) by \eqref{ax28dl:approxB}.

\proofstep{The errors in the two averages}
We claim
\begin{equation}\label{ax28dl:twoerr}
 [E_{F,r}]_\varpi\ll r^{-20}/\sqrt N+o_{\rm p}(1),\qquad
 [|Z_{F,r}-M_{F,r}|^2]_\varpi
                          \ll r^{-20}/\sqrt N+o_{\rm p}(1).
\end{equation}
For the first estimate the limiting integral uses
\(\mathbf E(|\mathfrak B_v^0|^2 R_l^\circ)\).
Replacing \(\mathfrak B_v^0\) by \(\mathfrak B_v\) gives an error
\(O(e^{-N})\) by \eqref{ax28dl:epoly} and
\eqref{ax28dl:approxB}. The second line of
\eqref{ax28dl:sepbounds} gives the result.

For the second estimate the limiting integral is the squared
Gaussian norm of the average over \(v\in[-H,0]\) and \(d\nu(y)\)
of
\[
 c_*\left(
     G_h\Theta_h U_l^\circ |\mathfrak F_{v,\alpha}|^2
               -c_\alpha U_l^\circ |\mathfrak B_v^0|^2\right)
\]
by \eqref{ax28dl:cancel}. Here and in the rest of the proof
the coordinate vector is \(\mathsf X(v,\alpha)\).
Replacing \(\mathfrak B_v^0\) by \(\mathfrak B_v\) gives an error
\(O((1+|\alpha|)^C e^{-N})\) in second norm before averaging,
by H\"older with \(\|U_l^\circ\|_4\ll1\).
Replace \(\Theta_h|\mathfrak F_{v,\alpha}|^2\) by
\(|\mathfrak H_{v,\alpha}|^2|\mathfrak B_v|^2\)
using the first line of \eqref{ax28dl:sepbounds}.

The resulting difference inside the parentheses is exactly
\((L_{v,\alpha}-c_\alpha)K_{v,\alpha}\).
Use \eqref{ax28dl:average} for its average over \(v\), then
integrate against \(d\nu(y)\), which absorbs the polynomial
in \(|\alpha|\). The triangle inequality for the second norm
proves \eqref{ax28dl:twoerr}.

Finally take \(U_{F,r}=E_{F,r}/p_N\) and
\(V_{F,r}=|Z_{F,r}-M_{F,r}|/p_N\). Since \(p_N\asymp N^{-1/2}\),
\eqref{ax28dl:major} and \eqref{ax28dl:twoerr} give
\eqref{ax28dl:compare} and \eqref{ax28dl:errors}.
\end{proof}

\part{Individual forms}

\section{Reflection orbits of an individual form}
\label{ax28uo:section}
\sectionopening{In this section, we prove \eqref{ax28uo:fixed}
and \eqref{ax28uo:uniform} for \(2\le n\le19\).
We use the explicit formula of Section~\ref{ax28u:zeros} and
the argument on the positive spectral subspace in
Section~\ref{ax28tri:finish}. All estimates are uniform for
fixed \(n\ge2,\ A>0\) and \(\max_i|t_{i,F}|\le AT\),
including parameters on the walls, unless we specify that \(F\)
is fixed. We write \(t_i=t_{i,F}\).}

\subsection{A vertical average for the Rankin--Selberg function}
\label{ax28uo:rs}
In this subsection, we estimate the measure on prime powers
needed in Section~\ref{ax28uo:inverse}. Put
\[
 \ell=n\log T,\quad M=T\ell/(2\pi),\quad x_d=(\log d)/\ell,\quad
 D_F(s)=L(s,F\times\widetilde F).
\]
For \(d=p^e\), \(e\ge1\), write
\[
 w_d=\frac{\log p}{\ell},\qquad
 c_d=\frac{w_d a_F(d)}{\sqrt d},\qquad
 m_d=\frac{w_d|a_F(d)|^2}{d},\qquad
 \nu_\ell=\sum_{d=p^e}m_d\delta_{x_d}.
\]
Here \(a_F(p^e)=\sum_i\alpha_{i,F}(p)^e\). In particular
\(|c_d|^2=w_dm_d\le x_dm_d\).

Let \(\mu_\ell\) be the image of \(\nu_\ell/n\) under \(y=nx\).
In this section we use angular frequency for vertical averages,
so the Fourier transform of \(k\) is \(\int k(v)e^{-iuv}\,dv\).

\begin{lemma}[The measure on prime powers]\label{ax28uo:mass}
Let \(h\) be a nonnegative, even, continuous, integrable
function on \(\mathbb R\), with \(h(0)=1\), which is the Fourier
transform of a probability density \(k_h\) having finite
logarithmic moment \(\int k_h(v)\log(2+|v|)\,dv\). Then
\begin{align}
 \int h(y)\,d\mu_\ell(y)&\le
 \frac{n-1}{4n}+\frac1{n^2}\int_0^\infty h(y)\,dy
                  +O_{n,A,h}(\ell^{-1}),\label{ax28gv:mass}\\
 \sup_p\sum_{e\ge1}m_{p^e}&\ll_n\ell^{-1}.
 \label{ax28uo:lap}
\end{align}
For a fixed \(F\) the measures \(\nu_\ell\) converge vaguely on
\([0,\infty)\) to Lebesgue measure.
\end{lemma}
\begin{proof}
We use the Rankin--Selberg theory of Jacquet, Piatetski-Shapiro
and Shalika \cite{JPSS} and M\oe glin--Waldspurger \cite{MW}.
For the local factors and the completed function see
\cite[Section~3.2]{BTZ}. We use the parameter bounds of
M\"uller--Speh \cite[Proposition~3.3]{MS}.

The real inducing
characters of \(F\) are \(\operatorname{sgn}^{e_F}|\cdot|^{\mu_i}\).
Write \(\delta=1/(n^2+1)\).
Thus \(|\Rea\mu_i|\le1/2-\delta\) and
\(|\alpha_{i,F}(p)|\le p^{1/2-\delta}\).
The completed function with the poles removed is
\[
 \Xi_F(s)=s(s-1)G_D(s)D_F(s),\qquad
 G_D(s)=\prod_{i,j}\Gamma_{\mathbb R}(s+\mu_i-\mu_j).
\]
Indeed unitarity identifies the multiset of dual parameters
with the conjugates, the signs cancel and the finite conductor
is one. This entire function of order one satisfies the
functional equation relating \(s\) and \(1-\bar s\).
Its zeros lie in \(0\le\Rea s\le1\), by absolute convergence
of the Euler product on the right, the gamma bounds and
reflection. As in the Hadamard product argument of
Section~\ref{ax28u:zeros}, for \(\sigma>1\) and \(v\) real,
\[
 \Rea\frac{\Xi_F'}{\Xi_F}(\sigma+iv)
 =\sum_{\Xi_F(\rho)=0}\Rea\frac1{\sigma+iv-\rho}\ge0 .
\]
In fact centering the product at \(1/2\), after removing a
possible central zero, gives a purely imaginary logarithmic
derivative there. The real parts of the convergence terms
cancel by reflection, with absolute convergence by order one
and the strip bound.

\proofstep{The first average}
We subtract a vertical average while retaining the positivity
of each pair of reflected zeros. Put
\[
 h_0(u)=\frac1{1+e^{|u|}},\qquad
 k(v)=\frac1{2\pi}\int_{\mathbb R} h_0(u)e^{iuv}\,du,\qquad
 \mathcal H f=f-k*f .
\]
We have \(k\ge0,\ k(v)\ll(1+v^2)^{-1}\) and
\(\int k=h_0(0)=1/2\). In fact, for \(v\ne0\), two integrations
by parts give
\[
 k(v)=\frac1{\pi v^2}
          \int_0^\infty h_0''(u)(1-\cos(uv))\,du\ge0
\]
by convexity on the positive half-line. Continuity at zero
and Fourier inversion give the other claims.

For \(a>0\) put \(K_a(v)=a/(a^2+v^2)\). Its transform at
angular frequency \(u\) is \(\pi e^{-a|u|}\). Since
\((1-h_0(u))(1+e^{-|u|})=1\), we have
\(\mathcal H(K_a+K_{a+1})=K_a\). More generally
\begin{equation}\label{ax28uo:strip}
 \mathcal H(K_{a+x}+K_{a+1-x})(v)\ge0
 \qquad(0\le x\le1,\ v\in\mathbb R).
\end{equation}
The left side is harmonic in the variables \(x,v\) in the
open strip, since convolution acts only in \(v\) and the
kernels and their first two derivatives are bounded for fixed
\(a>0\). The boundary values at both edges are \(K_a(v)\).
As \(|v|\to\infty\) the expression tends to zero uniformly in
\(x\), by the same property of the two kernels and \(k\in L^1\).
The minimum principle on increasing rectangles gives
\eqref{ax28uo:strip}.

For \(\sigma=1+a\), a reflected pair with ordinate \(\gamma\)
contributes the two terms of \eqref{ax28uo:strip} at \(v-\gamma\).
For a single zero on the critical line take half that expression.
Thus for every real \(v\),
\[
 \mathcal H\left[\Rea\frac{\Xi_F'}{\Xi_F}(\sigma+i\,\cdot)\right](v)
 \ge0 .
\]
We may pass the convolution through the sum by Tonelli's theorem,
since \(k\) and the summands are nonnegative. The convolution
is finite by Stirling's formula and absolute convergence of the
logarithmic derivative of \(D_F\) on this vertical line.

\proofstep{The second average}
Convolve this last inequality with the nonnegative probability
density \((\ell/n)k_h(v\ell/n)\) and evaluate at zero. For
\(0<a\le1\), each gamma term before the two operations is
\(\tfrac12\log(2+|t_i-t_j+v|)+O_n(1)\), since its real argument
before halving is at least \(2\delta\). Use
\[
 |\log(2+|w+v|)-\log(2+|w|)|\le\log(1+|v|)
\]
and the finite logarithmic moments of both kernels. The total
gamma contribution is
\[
 \frac14\sum_{i,j}\log(2+|t_i-t_j|)+O_{n,h}(1)
 \le\frac{n(n-1)}4\log T+O_{n,A,h}(1).
\]
The two pole terms after applying \(\mathcal H\) give \(K_a\).
By Fourier inversion their second average is
\(\int_0^\infty e^{-au}h(nu/\ell)\,du\).

The unramified parameters of \(D_F\) are
\(\alpha_{i,F}(p)\overline{\alpha_{j,F}(p)}\).
The coefficients of its Euler logarithm are \(|a_F(p^e)|^2/e\).
The first operation multiplies the cosine at frequency
\(\log d\) by \(1-h_0(\log d)=d/(1+d)\), and the second gives
the additional factor \(h(nx_d)\). Since \(|h|\le1\), removing
\(d/(1+d)\) changes the sum by \(O_n(1)\), by the parameter
bound and \(\sum_{d\ge2}(\log d)d^{-1-2\delta}<\infty\).
It follows that
\[
 \sum_{d=p^e}\frac{(\log p)|a_F(d)|^2}{d^{1+a}} h(nx_d)
 \le\frac{n(n-1)}4\log T+\int_0^\infty e^{-au}h(nu/\ell)\,du
        +O_{n,A,h}(1).
\]
Let \(a\downarrow0\) for each fixed \(T\) by monotone convergence
and divide by \(n\ell\). This proves \eqref{ax28gv:mass}.
Taking \(h(y)=e^{-y^2}\) gives \(\nu_\ell([0,1])\ll_{n,A}1\).
For \eqref{ax28uo:lap} use
\[
 \sum_{e\ge1}m_{p^e}\le
 \frac{n^2}{\ell}\frac{\log p}{p^{2\delta}-1}.
\]
For fixed \(F\), at \(\sigma=1+s/\ell\) the simple pole of
\(D_F\) gives \(\int e^{-sx}d\nu_\ell(x)\to1/s\) for every
\(s>0\). To conclude, for continuous compactly supported \(f\)
approximate \(f(-\log v)/v\), extended by zero at zero,
uniformly by polynomials on \([0,1]\). Multiply by \(v=e^{-x}\).
The error is bounded by an arbitrarily small constant times
\(e^{-x}\), whose integrals stay bounded. This proves the
vague convergence.
\end{proof}

\subsection{The inverse on a short interval}
\label{ax28uo:inverse}
In this subsection, we retain every prime power in the
operator of Section~\ref{ax28tri:cut}. We take \(q=0\) in
\eqref{ax28mob:operators}. For fixed \(0<\theta<b<1/n\) let
\[
 S=\sum_{\theta\le x_d\le b}c_d J_{x_d},\qquad
 R=\sum_{j=1}^{J} S^j,\quad J=\lfloor b/\theta\rfloor,\qquad
 C=I+R=(I-S)^{-1}.
\]
With \(P,A_F\) as in \eqref{ax28tri:op} and
\(E_F=A_F-P+SP+PS^*\), the congruence of
Lemma~\ref{ax28mob:identity} reduces to
\begin{equation}\label{ax28uo:identity}
 C A_F C^*=P-RPR^*+C E_F C^* .
\end{equation}
By \eqref{ax28mob:two}, with constant multipliers,
\[
 \operatorname{tr}(PCC^*)=\operatorname{tr}P+
                    \operatorname{tr}(RPR^*)
\]
for large \(T\), since the linear terms have displacement at
least \(\theta\).

The count \(N=2M+O_{n,A}(T)\), the extension to all zeros and
\eqref{ax28u:explicit} hold by the individual estimates of
Section~\ref{ax28u:zeros}. Choose \(nb<d'<1\) and a Fourier
cutoff exponent \(0<\beta<1-d'\) in \eqref{ax28tri:height}.
Every translate meeting \([-b,b]\) in the explicit formula
has \(d\le T^{d'}\). The corresponding logarithms are separated
by at least \(T^{-d'}\), so the translates are disjoint.

As in Lemma~\ref{ax28tri:boundary} the error at the endpoint
of the shift \(J_{x_d}\) has squared norm \(O_H(|c_d|^2)\),
including shifts \(x_d>b\). Their sum is \(O_{n,A,H}(1)\)
by Lemma~\ref{ax28uo:mass}. The omitted small shifts have squared
norm \(O_H(M\sum_{x_d<\theta}|c_d|^2)=O_{n,A,H}(M\theta)\),
since \(w_d\le x_d\) and \(\nu_\ell([0,b])\ll_{n,A}1\).
The gamma error has squared norm \(O_H(M/\ell^2)\)
by \eqref{ax28u:explicit}. Thus
\begin{equation}\label{ax28uo:small}
 M^{-1}\|E_F\|_{\rm HS}^2\ll_{n,A,H}\theta+o(1).
\end{equation}

\begin{lemma}[Products of prime powers]\label{ax28uo:ordered}
Put \(J=\lfloor b/\theta\rfloor\). For fixed \(b,\theta,H\)
as above, uniformly in \(F\),
\begin{multline}\label{ax28uo:ordered-eq}
 M^{-1}\operatorname{tr}(RPR^*)\\
 \le\left(\int H\right)\sum_{j=1}^J j!\,
 \int_{[\theta,b]^j}
      (b-x_1-\cdots-x_j)_+\prod_{i=1}^j x_i\,d\nu_\ell(x_i)
 +o(1).
\end{multline}
\end{lemma}
\begin{proof}
Every nonzero shift in \(R\) has displacement \(x_m\)
with \(m\le T^{nb}\). By the separation of the logarithms and
\eqref{ax28mob:two}, terms from unequal products have zero
inner product in the squared Hilbert--Schmidt norm of
\(M^{-1/2}RP^{1/2}\). The diagonal factor at \(m\) is
\((b-x_m)\int H_T\). However, the same integer may occur from
several tuples of powers, even of different lengths.

For fixed \(j\) let \(\mathcal A_j(m)\) denote the ordered
factorizations \(m=d_1\cdots d_j\) into prime powers occurring
in \(S\). Let \(\mathcal A'_j(m)\) consist of those with some
prime base used more than once. By Cauchy--Schwarz,
\begin{equation}\label{ax28uo:repeats}
 \left|\sum_{\mathcal A'_j(m)}\prod_i c_{d_i}\right|^2
 \le \left(\sum_{\mathcal A_j(m)}\prod_i w_{d_i}\right)
      \left(\sum_{\mathcal A'_j(m)}\prod_i m_{d_i}\right).
\end{equation}
For \(x_m\le b\) the first factor is at most \(b^j\), by
induction on \(j\) using \(\sum_{p^e\mid m,\ e\ge1}w_{p^e}=x_m\).
The sum of the second factor over \(m\), for \(j\ge2\), is at most
\[
 \binom j2\nu_\ell([0,b])^{j-1}\sup_p\sum_{e\ge1}m_{p^e}=o(1).
\]
Indeed one first fixes a pair of positions with the same base
and then uses \eqref{ax28uo:lap}. The triangle inequality over
the finitely many lengths shows that these terms together have
norm \(o(1)\).

For every remaining factorization each base dividing \(m\)
occurs once with its full exponent. Thus the length \(j\)
is determined and there are \(j!\) orders. The squared coefficient
is \(j!\) times the ordered sum of
\(\prod_i|c_{d_i}|^2\) over those orders. Use
\(|c_{d_i}|^2\le x_{d_i}m_{d_i}\) and then admit all ordered
tuples in the resulting nonnegative sum. This gives the integrals
in \eqref{ax28uo:ordered-eq}, bounded for fixed \(\theta\) by Lemma~\ref{ax28uo:mass}. Restoring the terms of norm \(o(1)\) by
the triangle inequality and using \(\int H_T=\int H+o(1)\)
proves the lemma.
\end{proof}

If the sum of integrals with the displayed coefficients in
\eqref{ax28uo:ordered-eq} has upper limit at most \(L\),
independently of \(\theta\), then
\begin{equation}\label{ax28uo:index}
 \liminf_{T\to\infty}\frac{N_{\rm orb}}N\ge b-L .
\end{equation}
Indeed \eqref{ax28tri:finite} applies to \eqref{ax28uo:identity}
with \(Z=R\) and \(E'_F=E_F\). Divide by \(2M\) and use
\eqref{ax28tri:dimension}, \eqref{ax28tri:p} and
\eqref{ax28uo:small}. Writing \(h_H=\int H\), this gives
\begin{align*}
 (1-\gamma)\liminf_{T\to\infty}\frac{N_{\rm orb}}N
 &\ge\frac{(1-\gamma)b}2
        \left(h_H-\gamma^{-1}\int H(1-H)\right)\\
 &\quad-\frac{h_H}2\left(L+K^{-2}(b+L)\right)
                  -O_{n,A,H,\gamma}(K^2\sqrt\theta).
\end{align*}
Let \(\theta\downarrow0\), then \(K\to\infty\), approximate
\(\ind_{[-1,1]}\) from inside by \(H_0\) and let
\(\gamma\downarrow0\). This proves \eqref{ax28uo:index} along
any sequence of the specified forms.

\begin{proof}[Proof of \eqref{ax28uo:fixed}]
For a fixed \(F\) the restrictions of \(\nu_\ell\) to
\([\theta,b]\) converge weakly to Lebesgue measure by
Lemma~\ref{ax28uo:mass}. Take the limit with \(J\) fixed
and drop the lower cutoffs afterwards. By the convolution
formula following \eqref{ax28mob:integral} we may take
\[
 L=\sum_{j\ge1}j!\int_0^b (b-x)\frac{x^{2j-1}}{(2j-1)!}\,dx
   =\sum_{j\ge1}\frac{j!\,b^{2j+1}}{(2j+1)!}.
\]
Let \(b\uparrow1/n\) in \eqref{ax28uo:index}. The first two
terms of the series give the stated expansion.
\end{proof}

\subsection{An estimate uniform in the form}\label{ax28gv:section}
In this subsection, we combine Lemmas~\ref{ax28uo:mass}
and~\ref{ax28uo:ordered}. For a finite positive measure
\(\mu\) on \([0,1]\) write
\[
 \mathcal L(\mu)=
 \sum_{j\ge1}j!\int_{[0,1]^j}
      (1-y_1-\cdots-y_j)_+\prod_{i=1}^j y_i\,d\mu(y_i).
\]
In \eqref{ax28uo:ordered-eq} enlarge \(b\) to \(1/n\) on
the right and drop the lower cutoffs. Changing variables to
\(y_i=nx_i\) shows that the sum of integrals is at most
\(n^{-1}\mathcal L(\mu_\ell|_{[0,1]})\) truncated at \(J\).
Consequently a uniform upper bound \(U\) for the upper limits
of all these truncations gives
\begin{equation}\label{ax28gv:reduction}
 d_n(A)\ge1-U .
\end{equation}
Here we first use \eqref{ax28uo:index} for fixed \(b<1/n\)
and then let \(b\uparrow1/n\).

For \(2\le n\le19\) we prove \(d_n(A)>D\) with
\(D\) as in Table~\ref{tab:individualweights}.
Here \(R\) is the radius of the support of the autocorrelation.
The last column gives the maximum number of bisections in the
proof of Lemma~\ref{ax28gv:sharp}.
\begin{papertable}{Autocorrelations and uniform bounds for individual forms}\label{tab:individualweights}
\small
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{cccc}
\toprule
Degree interval \([n_1,n_2]\)&\(R\)&\(D\)&Bisections\\
\midrule
\(2\)&1.945&0.88365&4\\
\(3\)&3.14&0.91369&5\\
\(4\)&3.5&0.92414&5\\
\(5\)&3.6&0.92866&5\\
\(6,7\)&4&0.93092&4\\
\(8,9\)&4.75&0.93320&4\\
\(10\)--\(12\)&5.5&0.93427&5\\
\(13\)--\(15\)&6.5&0.93503&6\\
\(16\)--\(19\)&7.5&0.93538&3\\
\bottomrule
\end{tabular}
\end{papertable}

For \(|t|\le1\) put
\[
 P(t)=
 \begin{cases}
 (1-t^2)(1-1.855t^2+4.668t^4-0.743t^6),&n=2,\\
 (1-t^2)^2,&n\ge3,
 \end{cases}
\]
and extend by zero. Both functions are nonnegative, since
\(1-1.855z+3.925z^2>0\) for real \(z\).
With \(w(v)=P(2v/R)\) define
\begin{equation}\label{ax28gv:polynomial}
 h(y)=\frac{\int w(v)w(v+y)\,dv}{\int w(v)^2\,dv},\qquad
 I=\int_0^\infty h(y)\,dy
 =\frac{R(\int_0^1 P(t)\,dt)^2}{2\int_0^1 P(t)^2\,dt}.
\end{equation}
The inverse Fourier transform of \(h\) is a probability density
by autocorrelation and \(h(0)=1\). It is \(O((1+|v|)^{-4})\)
by two integrations by parts on the support of \(w\), including
the boundary terms from \(w'\). Thus Lemma~\ref{ax28uo:mass}
applies. For the indicated degree interval put
\[
 r=\max_{j\in\{n_1,n_2\}}\left(\frac{j-1}{4j}+\frac I{j^2}\right),
 \qquad M_1=\frac{1-D}{r}.
\]
By convexity in \(1/j\) this choice bounds the main term in
\eqref{ax28gv:mass} throughout the interval. Direct integration
gives \(r<0.35\) in all cases.

\begin{lemma}[Polynomial weights]\label{ax28gv:sharp}
For each choice in Table~\ref{tab:individualweights} there
exists \(\eta>0\) such that for all finite positive measures
on \([0,1]\),
\begin{equation}\label{ax28gv:exact}
 \int h\,d\mu\le r\quad\Longrightarrow\quad
 \mathcal L(\mu)\le r(M_1-\eta).
\end{equation}
\end{lemma}
\begin{proof}
Write \(F(y)=y(1-y)\), \(f=F/h\), \(g=-h'/h\) and
\(D_1=M_1-\eta-f\). The weight is positive on \([0,1]\)
since \(R>1\). For \(j\ge2\) put
\(G_j(y)=j!r^{j-1}(1-jy)_+(y/h(y))^j\).
We verify below that for sufficiently small \(\eta>0\),
\begin{equation}\label{ax28gv:polycheck}
 \begin{aligned}
 D_1&>0,\quad f''<0,\quad g'<4+16(y-1/2)^2 &&\quad(0\le y\le1),\\
 G_2&\le0.94D_1,\quad G_3\le0.05D_1 &&\quad(0\le y\le1),\\
 D_1&\ge0.07,\quad h\ge0.9 &&\quad(0\le y\le1/4).
 \end{aligned}
\end{equation}
For \(0<x<y,\ x+y\le1\) and \(x\le t\le y\),
\[
 g'(t)<4+16(1/2-x)^2\le\frac1{x(1-x)}\le\frac1{xy}.
\]
It follows by integration that the logarithmic derivative of
\(t/h(t)\) at \(x\) exceeds that at \(y\). Thus for fixed
\(0<s=\sum y_i\le1\) a maximum of
\(\prod_i(y_i/h(y_i))\) has no zero coordinate and all
coordinates equal. Indeed moving any unequal pair towards
its mean increases the product.

Complete \(h\,d\mu\) to mass \(r\) at zero and divide by \(r\).
For independent \(Y_i\) of this law let \(\bar Y_j\) be the
mean of the first \(j\). The preceding maximum gives
\[
 \mathcal L(\mu)/r\le\mathbb E f(Y_1)+
                 \sum_{j\ge2}\mathbb E G_j(\bar Y_j).
\]
For \(j\ge4\) the support of \(G_j\) lies in \([0,1/4]\).
Maximizing \((1-jy)y^j\) on \(0\le y\le1/j\) gives
\[
 \sum_{j\ge4}\sup G_j\le
 \frac{10}9\sum_{j\ge4}\frac{j!\,(0.39)^{j-1}}{(j+1)^{j+1}}
 \le\frac{10}9\frac{24(0.39)^3}{5^5}\frac65<0.0007,
\]
since consecutive ratios are less than \(0.39/e<1/6\).
Consequently \(G_j\le c_jD_1\) with \(c_2=0.94,\ c_3=0.05\)
and \(c_j=(\sup G_j)/0.07\) for \(j\ge4\), so that
\(\sum c_j\le1\). By convexity,
\(\mathbb E D_1(\bar Y_j)\le\mathbb E D_1(Y_1)\).
This proves \eqref{ax28gv:exact}.

\proofstep{Verification of \eqref{ax28gv:polycheck}}
It suffices to prove strict polynomial inequalities at
\(\eta=0\), by compactness. For \(u=y/R\), expand
\(P(u+v)=\sum_i p_i(u)v^i\) using the polynomial on \([-1,1]\).
Centering the overlap of the two translates gives
\[
 h(y)=\frac1{\int_0^1P^2}
 \sum_{i+j\ {\rm even}}
 \frac{(-1)^j p_i(u)p_j(u)(1-u)^{i+j+1}}{i+j+1}.
\]
Put \(B=M_1 h-F,\ U=F'h-Fh'\). The following polynomials
are strictly positive on the indicated intervals.
\[
\begin{array}{lc}
 \text{Polynomial}&\text{Interval}\\ \hline
 B,\quad 2Uh'-U'h,\quad (4+16(y-1/2)^2)h^2+h''h-(h')^2 &[0,1]\\
 0.94Bh-2r(1-2y)y^2 &[0,1/2]\\
 0.05Bh^2-6r^2(1-3y)y^3 &[0,1/3]\\
 B-0.07h,\quad h-0.9 &[0,1/4]
\end{array}
\]
For reproducibility, for each polynomial \(\sum_{j=0}^m a_jy^j\)
and interval \([0,t]\) use the Bernstein coefficients
\[
 b_i=\sum_{j=0}^i a_jt^j\binom ij/\binom mj,\qquad 0\le i\le m .
\]
If all are positive, stop on this interval. Otherwise put
\(b_i^{(0)}=b_i\) and recursively take
\(b_i^{(k)}=(b_i^{(k-1)}+b_{i+1}^{(k-1)})/2\).
For the two halves repeat with
\((b_0^{(k)})_{k=0}^m\) and \((b_k^{(m-k)})_{k=0}^m\),
respectively. These formulas follow by the binomial theorem
in the Bernstein basis. Rational arithmetic gives the depths
in Table~\ref{tab:individualweights}, with all final
coefficients positive. Division by the indicated powers of
\(h\) proves \eqref{ax28gv:polycheck}.
\end{proof}

\begin{proof}[Proof of \eqref{ax28uo:uniform} for \(2\le n\le19\)]
By \eqref{ax28gv:mass}, the restriction of \(\mu_\ell\) to
\([0,1]\) satisfies \(\int h\,d\mu_\ell\le r+o(1)\).
Dividing this restriction by a factor \(1+o(1)\) if necessary
changes each fixed truncation by \(o(1)\), since \(h\) has a
positive minimum on \([0,1]\). Lemma~\ref{ax28gv:sharp} and
\eqref{ax28gv:reduction} give
\(d_n(A)\ge1-r(M_1-\eta)>D\).
The larger degrees are treated in Proposition~\ref{ax28iv:mainuniform}.
\end{proof}

\section{Fourth and sixth moments for an individual form}\label{ax28bg:section}
\sectionopening{In this section, we complete the proof of
\eqref{ax28uo:uniform} and give four refinements
of \eqref{ax28uo:fixed}. In the index argument we need only the part of the
squared norm of the inverse term coming from singular values
at or above a threshold tending to one. We estimate the part
below this threshold. By considering the first half of the output
interval, we can separate the ratios of the prime powers in
a fourth moment. Reflection gives a second estimate on the
last half of the interval of integration. For fixed \(F\), a shorter
interval allows a sixth moment in Section~\ref{ax28le:section}.}

Retain the notation \(d_n(A)\) and the height restriction
\(\max_i|t_{i,F}|\le AT\) of Theorem~\ref{ax28uo:main}.
The degree \(n\ge2\) and \(A>0\) are fixed in the height limit.

\subsection{The spectral projection}
\label{ax28bg:projection}
In this subsection, we put the inverse term in
\eqref{ax28uo:identity} in a form symmetric under reflection
and use its singular values in the dimension estimate.
Use \(y_m=\log m/\log T=nx_m\) and \(M_0=M/n\).
Fix \(0<\theta<b<1\) in this new scale.

Dilate the interval
\([0,b/n]\) unitarily onto \([0,b]\), with \(\theta/n\) the
original lower cutoff. In the operator calculation we use the
Fourier convention with \(2\pi\) in the phase. In
\eqref{ax28tri:height} take \(H_0\) with \(\int H\ge1\) and put
\(G=G_T/\max(1,\sup_{\mathbb R}|G_T|)\).
Thus \(G\) is real on the real line and \(G^2=H_T\).
Write
\[
 M_*=M_0\int_{\mathbb R}H_T,\qquad
 g(v)=M_0\widehat G(-M_0v),\qquad
 (Cf)(u)=\int_{\mathbb R}g(u-v)f(v)\,dv\quad(0\le u\le b).
\]
By Plancherel \(C:L^2(\mathbb R)\to L^2[0,b]\)
is a contraction, \(P=CC^*\) is the dilated operator in
\eqref{ax28tri:p}, and \(\int|g|^2=M_*\).
The support of \(g\) lies in \([-\rho_T,\rho_T]\), where
\(\rho_T=2T^\beta/M_0\). Choose \(0<\beta<1-b\) sufficiently
small as in Section~\ref{ax28uo:inverse}. Distinct integers
at most \(T^b\) have normalized logarithms separated by
at least \(T^{-b}/\log T>10\rho_T\)
for large \(T\).

Use the coefficients \(c_d\) of Section~\ref{ax28uo:rs} and set
\[
 S=\sum_{\theta\le y_d\le b}c_dJ_{y_d},\quad
 R=\sum_{j=1}^{\lfloor b/\theta\rfloor}S^j
    =\sum_{1<m\le T^b}r_mJ_{y_m},\qquad B=I+R .
\]
Thus \(B=(I-S)^{-1}\) denotes the inverse called \(C\) in
Section~\ref{ax28uo:inverse}. The sums over \(d\) below are
over the prime powers retained in \(S\). The coefficient
\(r_m\) includes all ordered factorizations with that product,
also when \(y_m=b\). Extend operators with output on \([0,b]\)
by zero to the full line. Define \(Y\) by its kernel and put
\begin{align*}
 Y(u,v)&=\ind_{[0,b]^2}(u,v)\sum_m r_mg(u-v-y_m),\qquad
 \omega=\sum_m|r_m|^2 ,\\
 D&=Y^*Y,\qquad
 Q=\ind_{[1-\gamma,\infty)}(D),\qquad 0<\gamma<1/4 .
\end{align*}
Here \(Q\) is an orthogonal projection of finite rank on the
full line. We use \(\|\cdot\|_2\) for the Hilbert--Schmidt norm
and \(\|\cdot\|_1\) for the trace norm.
The operator \(Y\) is strictly triangular since every \(y_m\)
in the sum with nonzero coefficient is at least \(\theta\).
By disjointness, for every \(v\),
\begin{equation}\label{ax28bg:diag}
 D(v,v)\le M_*\omega,\qquad
 \frac{\|RC\|_2^2}{M_*}=\sum_m(b-y_m)|r_m|^2,\qquad
 \|Y-RC\|_2^2\ll \rho_T M_*\omega .
\end{equation}
Indeed the kernel of \(RC\) uses \(u\in[y_m,b]\) and all
\(v\in\mathbb R\) for each translate. The change to \(Y\)
is confined to \(v\) within \(\rho_T\) of zero, and the
integral of each squared translated kernel in \(u\) is at
most \(M_*\). There is no contribution from \(v>b\), since
\(u-y_m+\rho_T\le b-\theta+\rho_T<b\).
Thus if \(\omega\) stays bounded we have
\(\|YY^*-RPR^*\|_1=o(M_*)\) by the product inequality for
Hilbert--Schmidt operators, and
\(\operatorname{tr}D=\|RC\|_2^2+o(M_*)\).
In particular, since \(Q\le D/(1-\gamma)\), for every bounded
nonnegative integrable multiplier \(W\),
\begin{equation}\label{ax28bg:local}
 \operatorname{tr}(WQ)\le \frac{M_*\omega}{1-\gamma}\int W .
\end{equation}

\begin{lemma}[The index estimate]\label{ax28bg:index}
Along a sequence of the specified forms, suppose that for each
fixed \(\theta\), the upper limit of \(\omega\) is bounded
independently of \(\theta\). Suppose also that
\begin{equation}\label{ax28bg:criterion}
 \frac{\operatorname{tr}D-\|Y(I-Q)\|_2^2}{M_*}
 \le U+\eta(H,\gamma)+o(1)
\end{equation}
for a bound \(U\) independent of \(\theta,H,\gamma\), with
\(\eta(H,\gamma)\) tending to zero as \(\int H\to2\) followed
by \(\gamma\downarrow0\). Then
\[
 \liminf_{T\to\infty} nN_{\rm orb}/N\ge b-U .
\]
\end{lemma}
\begin{proof}
Take \(V_0\) for \(P\) on \([1-\gamma/2,1]\) as in
\eqref{ax28tri:dimension}. Fix \(K>1\). Delete the eigenvectors
of the compression of \(BB^*\) to \(V_0\) above \(K^2\) and
intersect with the orthogonal complement of the spectral subspace
of \(YY^*\) at or above \(1-\gamma\). The first deletion removes at most
\(O(M_* K^{-2}(b+\omega b))\) by \eqref{ax28mob:two} with
constant multipliers and \eqref{ax28bg:diag}, since
\(\operatorname{tr}(PBB^*)=bM_*+\|RC\|_2^2\).
To see the trace identity, the two linear terms vanish by
separation from zero. In the quadratic term,
\[
 \operatorname{tr}(PRR^*)=\|R^*C\|_2^2
   =M_*\sum_m(b-y_m)|r_m|^2=\|RC\|_2^2 .
\]
Indeed the adjoint shifts restrict the output to \([0,b-y_m]\)
and again have disjoint kernels. The second deletion removes at
most \(\operatorname{rank}Q\), by equality of nonzero singular spectra,
and
\[
 (1-\gamma)\operatorname{rank}Q\le\operatorname{tr}(DQ)
      =\operatorname{tr}D-\|Y(I-Q)\|_2^2 .
\]
On the remaining subspace the compression of \(P-YY^*\)
dominates \((\gamma/2)I\). In \eqref{ax28uo:identity} the
compressed error has trace norm
\(O(\sqrt{M_0}K^2\|E_F\|_2)+o(M_*)\), including the
replacement of \(RPR^*\) by \(YY^*\), as in the proof of
\eqref{ax28uo:index}. Its contribution to the lost dimension
is at most \(2/\gamma\) times this norm. Since the positive
index of \(BA_FB^*\) is at most \(N_{\rm orb}\), we obtain
\begin{align*}
 N_{\rm orb}
 &\ge bM_*-\frac{2}{\gamma}\operatorname{tr}(P-P^2)
      -\frac{\operatorname{tr}(DQ)}{1-\gamma}
      -O\big(M_* K^{-2}b(1+\omega)\big)\\
 &\qquad -O_\gamma\big(\sqrt{M_0}K^2\|E_F\|_2\big)-o(M_*).
\end{align*}
Divide by \(N/n=2M_0+O_{n,A}(T)\). By \eqref{ax28uo:small}
one may let \(T\to\infty\), then \(\theta\downarrow0\),
then \(K\to\infty\). Since \(M_* /M_0\to\int H\), use
\eqref{ax28tri:p} and \eqref{ax28bg:criterion}, approximate
the interval indicator from inside by \(H_0\), and let
\(\gamma\downarrow0\). This proves the lemma.
\end{proof}

\subsection{The fourth moment with a variable weight}
\label{ax28bg:fourth}
In this subsection, we estimate the contribution of the
complement of the spectral projection \(Q\) of
Section~\ref{ax28bg:projection} on the first half of the interval.
Let \(E\) be multiplication by \(\ind_{(-\infty,b/2]}\)
on the full line. Write
\[
 F_1=ESC,\quad u_d=|c_d|^2,\quad h_d=b/2-y_d,\quad
 a_1=\sum_{h_d\ge0}h_du_d,\quad
 a_2=M_*^{-1}\|E(R-S)C\|_2^2 .
\]
Then \(\|F_1\|_2^2=M_* a_1\).
The estimates in this subsection are uniform in the form, with
\(n,b,\theta,H,\gamma\) fixed in the height limit.

\begin{lemma}[The contribution below the threshold]\label{ax28bg:leak}
Suppose \(\omega\le 3/10\) and \(\sum_d u_d\ll1\). Put
\[
 \psi(u)=u+\sqrt{(31/20)u(1-u)},\qquad
 \Phi(u)=(1-\psi(u))(2-\psi(u)).
\]
We have
\begin{equation}\label{ax28bg:fourthresult}
 M_*^{-1}\|F_1 Q\|_2^2\le a_1\psi(\omega)+o(1)
             +O\big(\sqrt{\gamma+2/\int H-1}\big).
\end{equation}
Consequently
\begin{equation}\label{ax28bg:saving}
 M_*^{-1}\|Y(I-Q)\|_2^2
 \ge\frac{23}{25}\Phi(\omega)a_1-23a_2
        -o(1)-O\big(\sqrt{\gamma+2/\int H-1}\big).
\end{equation}
The constants outside \(o(1)\) depend only on the bound on the
sum of the \(u_d\), for \(\int H\ge1\).
\end{lemma}
\begin{proof}
\proofstep{The diagonal and the equal prime bases}
Use the decreasing function \(W_0\) on the nonnegative half-line
and the multiplier \(W\) on the full line given by
\[
 W_0(u)=\sum_{h_d\ge u}u_d,\qquad
 W(v)=\sum_{h_d\ge0}u_d\ind_{[-\rho_T,h_d+\rho_T]}(v).
\]
Thus \(\int_0^\infty W_0=a_1\) and \(\int W=a_1+o(1)\).
Expand \(F_1^*F_1\) as a sum over \(d,e\). Its diagonal part
is \(C^* W_0 C\le W\). Indeed the output of \(C\) on
\([0,h_d]\) sees only inputs on \([-\rho_T,h_d+\rho_T]\),
and \(C\) is a contraction. The contribution of this part to
\(\operatorname{tr}(QF_1^*F_1)\) is at most
\(M_*\omega(a_1+o(1))/(1-\gamma)\) by \eqref{ax28bg:local}.

The off-diagonal summands are \(\bar c_d c_e K_{de}\), where
only \(y_d,y_e\le b/2\) enter and
\[
 K_{de}(v,w)=
 \int_{\max(y_d,y_e)}^{b/2}
       \overline{g(u-y_d-v)}g(u-y_e-w)\,du .
\]
They are supported where
\(|v-w-(y_e-y_d)|\le2\rho_T\). Unequal ratios \(e/d\)
give disjoint supports since the cross products are at most
\(T^b\). For distinct bases each ratio determines \(d,e\)
uniquely. Write \(J\) for the sum over distinct bases and
\(J'\) for the remaining off-diagonal terms. The operators in
\(J'\) from different bases have disjoint supports.

For each
base \(p\) the sum of the absolute values of its coefficients
\(|c_{p^j}|\) is at most
\(n(\log p)/(\ell(p^\delta-1))\ll_n\ell^{-1}\) by the parameter
bound with \(\delta=1/(n^2+1)\). The operator
\(F_p=\sum_{d=p^j}c_d E J_{y_d}C\) thus has operator norm
\(O_n(\ell^{-1})\) and \(\|F_p\|_2^2\le M_*\sum_{d=p^j}u_d\)
by disjointness. Removing the diagonal from \(F_p^*F_p\)
can only decrease its squared Hilbert--Schmidt norm by the
same support separation. Hence
\[
 \|J'\|_2^2\le\sum_p\|F_p\|^2\|F_p\|_2^2
         \ll_n M_*\ell^{-2}\sum_d u_d=o(M_*).
\]
Since \(\operatorname{rank}Q\ll M_*\) this part contributes
\(o(M_*)\).

\proofstep{The kernel for distinct prime bases}
We claim that
\begin{equation}\label{ax28bg:weighted}
 \iint_{\mathbb R^2}
      \frac{2|J(v,w)|^2}{W(v)+W(w)}\,dv\,dw\le \frac{31}{20}M_* a_1 ,
\end{equation}
using zero where both weights vanish. By disjointness and
symmetry sum over \(y_d<y_e\), doubling. For each \(w\),
contractivity of \(C^*\) gives
\[
 \int_{\mathbb R}|K_{de}(v,w)|^2\,dv
       \le\int_{y_e}^{b/2}|g(u-y_e-w)|^2\,du .
\]
On the support of \(K_{de}\) one has \(W(v)\ge W_0(h_d)\),
since \(-\rho_T\le v\le h_d+\rho_T\). In the last integral
\(W(w)\ge W_0(u-y_e)\) wherever the integrand is nonzero.
Use the first bound before integrating in \(v\) and the
second afterwards. Enlarging the sum to all pairs in the
indicated order with positive weights, we bound the left side
of \eqref{ax28bg:weighted} by
\[
 4M_*\int_0^\infty
     \sum_{h_d>h_e\ge u}\frac{u_d u_e}{W_0(h_d)+W_0(u)}\,du .
\]
For fixed \(u\) with \(w=W_0(u)>0\), sum first over \(e\).
The resulting expression in the integrand is
\[
 \sum_{h_d\ge u}u_d\frac{w-W_0(h_d)}{w+W_0(h_d)}
 \le\int_0^w\frac{w-t}{w+t}\,dt=(2\log2-1)w .
\]
Indeed in decreasing order of \(h_d\), the numbers \(W_0(h_d)\)
are the successive partial sums of the weights, and the
integrand is decreasing. Now \(4(2\log2-1)<31/20\).
For instance \(\log2<111/160\) follows by summing the first
three terms of \(2\sum_{j\ge0}3^{-2j-1}/(2j+1)\) and bounding
the tail geometrically. This proves \eqref{ax28bg:weighted}.

\proofstep{The trace against the spectral projection}
Let \(\Pi\) be the full-line Fourier projection onto frequencies
\([-M_0,M_0]\) with the \(2\pi\) convention. We use it to
subtract the mean in estimating the off-diagonal trace.
Indeed
\[
 \|C(I-\Pi)\|_2^2
     =bM_0\int_{|x|>1}|G(x)|^2\,dx=O_L(T^{-L})
       \qquad(L>0)
\]
by Plancherel and the rapid approximation in
\eqref{ax28tri:height}. Since \(R\) has at most polynomial
growth for fixed \(\theta,n\), \eqref{ax28bg:diag} gives
\(\|Y(I-\Pi)\|_2^2=o(M_*)\), hence
\(\|(I-\Pi)Q\|_2^2=o(M_*)\) by \(Q\le D/(1-\gamma)\).
Also \(\operatorname{tr}(\Pi J)=o(1)\).

In fact
\(\operatorname{tr}J=0\) by separation, and \(J=C^*J_0 C\)
with \(\|J_0\|\le(\sum_d|c_d|)^2\) of polynomial growth.
The trace of \((I-\Pi)J\) is bounded in modulus by
\(\|C(I-\Pi)\|_2\|J_0\|\|C\|_2\).
For the self-adjoint \(Z=Q-\omega\Pi\), the identity
\(Q^2=Q\), the rapid bounds and
\(\operatorname{tr}(W^{1/2}\Pi W^{1/2})=2M_0\int W\)
now give
\begin{align*}
 \|W^{1/2}Z\|_2^2
 &=(1-2\omega)\operatorname{tr}(WQ)+
                          2\omega^2 M_0\int W+o(M_*)\\
 &\le M_* (a_1+o(1))
        \left(\frac{(1-2\omega)\omega}{1-\gamma}
                      +\frac{2\omega^2}{\int H_T}\right)+o(M_*).
\end{align*}
In the first line, for instance, the error with one factor
\((I-\Pi)Q\) is bounded using its trace norm, at most
\((\operatorname{rank}Q)^{1/2}\|(I-\Pi)Q\|_2\).
By symmetry of the squared kernel,
\(\|W^{1/2}Z\|_2^2=\iint(W(v)+W(w))|Z(v,w)|^2\,dv\,dw/2\).
Thus Cauchy--Schwarz and \eqref{ax28bg:weighted} give
\[
 |\operatorname{tr}(QJ)|\le
    \|W^{1/2}Z\|_2\big((31/20)M_*a_1\big)^{1/2}+o(1).
\]
All kernel pairings here are legitimate on the compact support
of \(J\), on which the restriction of the kernel of \(\Pi\)
is square integrable. This yields \eqref{ax28bg:fourthresult}
on adding the diagonal estimate, since
\[
 \frac{(1-2\omega)\omega}{1-\gamma}
            +\frac{2\omega^2}{\int H_T}
 =\omega(1-\omega)+O\left(\gamma+\frac2{\int H}-1\right)+o(1).
\]

\proofstep{Reflection of the interval}
Let \(\mathcal R f(v)=\overline{f(b-v)}\).
By the form of the kernel,
\(\mathcal R Y\mathcal R=Y^*\), so
\(\mathcal R Q\mathcal R=\ind_{[1-\gamma,\infty)}(YY^*)\).
Consequently \(Y_0=Y(I-Q)\) satisfies
\(\mathcal R Y_0\mathcal R=Y_0^*\), by the singular value
decomposition. Since \(\mathcal R E\mathcal R=I-E\),
\(\|Y_0(I-E)\|_2^2=\|EY_0\|_2^2\), whence
\begin{equation}\label{ax28bg:corners}
 \|Y_0\|_2^2\ge \|EY_0\|_2^2+\|EY_0 E\|_2^2 .
\end{equation}
Replace \(EY\) in these two terms by \(F_1\). For each squared
norm use \(\|X+Z\|_2^2\ge(23/25)\|X\|_2^2-(23/2)\|Z\|_2^2\).
The squared norm of \(EY-F_1\) is \(M_*(a_2+o(1))\) by
\eqref{ax28bg:diag} and the triangle inequality. The first
new squared norm is
\[
 \|F_1(I-Q)\|_2^2=M_*a_1-\|F_1Q\|_2^2 .
\]
Moreover \(F_1 E=F_1\), since the shifts are at least
\(\theta>\rho_T\). Thus
\[
 \|F_1(I-Q)E\|_2\,\|F_1\|_2\ge
       \operatorname{tr}(F_1(I-Q)E F_1^*)=\|F_1(I-Q)\|_2^2 .
\]
For \(a_1>0\) the sum of the two new squared norms divided
by \(M_*\) is at least \(a_1(r+r^2)\), with
\(r=1-\|F_1Q\|_2^2/(M_*a_1)\in[0,1]\).
Use \eqref{ax28bg:fourthresult} and the Lipschitz constant \(3\)
for \(r+r^2\) on \([0,1]\), noting that
\(\psi(\omega)\le1\) for \(0\le\omega\le3/10\).
This proves \eqref{ax28bg:saving}, including the trivial
case \(a_1=0\).
\end{proof}

\subsection{Comparison of the traces}
\label{ax28bg:loss}
In this subsection, we compare the trace of the full inverse
term with the bound \eqref{ax28bg:saving}. We retain a
quadratic term for the displacements larger than half the
interval. It allows us to use the autocorrelation in the
proof of Proposition~\ref{ax28iv:mainuniform}.

For a finite positive measure \(\mu\) on \([0,1]\), let
\(s=z_1+\cdots+z_j\) in a \(j\)-fold integral and put
\begin{align*}
 L_j&=j!\int (1-s)_+\prod_i z_i\,d\mu(z_i),&
 A_j&=j!\int (1/2-s)_+\prod_i z_i\,d\mu(z_i),\\
 \Omega_j&=j!\int\ind_{s\le1}\prod_i z_i\,d\mu(z_i),&
 L&=\sum_{j\ge1} L_j,\quad \Omega=\sum_{j\ge1}\Omega_j .
\end{align*}
Write \(A_+=\sum_{j\ge2} A_j\).
For \(\|\mu\|\le1/3\) all series converge uniformly by comparison
with \(\sum_{j\ge1} j!/(3j)^j\), by the arithmetic and geometric
means inequality on \(s\le1\).

Put
\[
 m=\|\mu\|,\qquad h_\pm(z)=(\pm(1/2-z))_+,\qquad
 H_\pm=\int h_\pm\,d\mu,\qquad V_\pm=\int h_\pm^2\,d\mu .
\]

\begin{lemma}[Comparison of the two traces]\label{ax28bg:optimization}
Suppose \(m\le1/4+0.102H_-\). Then
\(\Omega\le0.264+0.264^2/2<3/10\) and
\begin{equation}\label{ax28bg:opt}
 L-\frac{23}{25}\Phi(\Omega)A_1+23A_+
       \le \frac m4-0.9V_-.
\end{equation}
\end{lemma}
\begin{proof}
We may take \(m>0\). Since \(H_-\le m/2\), the hypothesis
gives \(m\le0.25/0.949<0.264\). Directly from the definitions we have
\[
 A_1=H_+/2-V_+,\qquad L_1=m/4-V_+-V_-,\qquad
 \Omega_1=m/2-H_++H_- .
\]

\proofstep{The estimate for \(\Omega\)}
For \(s\le a\) and \(j>2a\), Cauchy--Schwarz gives
\begin{equation}\label{ax28bg:deviation}
 \sum_{i=1}^j h_+(z_i)^2\ge\frac{(j/2-a)^2}{j},
\end{equation}
since \(\sum_i h_+(z_i)\ge j/2-s\). We have
\(\Omega_2\le m^2/2\) by \(z_1z_2\le1/4\) for \(s\le1\).
For \(j\ge3\) use \(\prod_i z_i\le j^{-j}\) on \(s\le1\)
and multiply this bound by the ratio of the left side of
\eqref{ax28bg:deviation} to the right side with \(a=1\).
Integration gives
\[
 \Omega_j\le C_j V_+,\qquad
 C_j=\frac{4j^2j!\,m^{j-1}}{(j-2)^2j^j}.
\]
Here \(C_3=8m^2\) and
\(C_{j+1}/C_j\le m(j/(j+1))^j\le m/2\), so
\(\sum_{j\ge3}C_j\le8m^2/(1-m/2)<2/3\). Since
\(V_+\le H_+/2\), it follows that
\[
 \Omega\le\frac{m+m^2}{2}-\frac23 H_++H_-
       \le m+\frac{m^2}{2}<\frac3{10}.
\]
Put \(\Delta=(m-1/4)_+\). The first upper bound is
at most \(5/32+\Delta-2H_+/3+H_-\), since the function
\((m+m^2)/2\) has derivative less than one on \([0,0.264]\).

The function \(\Phi\) is decreasing and convex on \([0,3/10]\).
Indeed \(\psi\) is increasing and concave there with values in
\([0,1]\), and \((1-x)(2-x)\) is decreasing and convex on
\([0,1]\). At \(u_0=5/32\) one has
\[
 \frac35<\psi(u_0)=\frac{10+\sqrt{837}}{64}<\frac{609}{1000},
 \qquad
 2<\psi'(u_0)=1+\frac{(31/20)(1-2u_0)}{2(\psi(u_0)-u_0)}
                 <\frac{11}{5}.
\]
Thus \((23/25)\Phi(u_0)>1/2\) and
\(3.2<d_0:=-(23/25)\Phi'(u_0)<3.7\).
The tangent at \(u_0\) gives
\begin{equation}\label{ax28bg:psi}
 \frac{23}{25}\Phi(\Omega)
        \ge\frac12+d_0(2H_+/3-H_--\Delta).
\end{equation}

\proofstep{The term of order two on the full interval}
We claim
\begin{equation}\label{ax28bg:two}
 L_2\le(2m-4H_+)A_1 .
\end{equation}
In fact, writing \(h=h_+\), we have
\[
 yz(1-y-z)_+\le\tfrac12(yh(y)+zh(z))-(y+z)h(y)h(z).
\]
This is an equality for \(y,z\le1/2\) and also when both
exceed \(1/2\). If \(y\le1/2<z\), use
\(z(1-y-z)_+\le h(y)/2\), since the left side is
nonincreasing in \(z\) there. Interchanging \(y,z\) gives
the remaining case. Integrate and use \(A_1=\int zh(z)\,d\mu(z)\)
to obtain \eqref{ax28bg:two}.

\proofstep{The other terms}
For \(a=1,\ j\ge3\) or \(a=1/2,\ j\ge2\), we have
\[
 (a-s)\prod_i z_i\le\frac{a^{j+1}}{(j+1)^{j+1}}\qquad(s\le a)
\]
by including \(a-s\) in the arithmetic and geometric means
inequality. As in the estimate for \(\Omega_j\), apply
\eqref{ax28bg:deviation} to bound \(L_j\) for \(a=1\) and
\(A_j\) for \(a=1/2\) by \(B_j(a)V_+\), where
\[
 B_j(a)=\frac{4j^2j!\,m^{j-1}a^{j+1}}
                 {(j-2a)^2(j+1)^{j+1}}.
\]
Since \((j+1)(j-2a)\le j(j+1-2a)\), consecutive ratios
are at most \(ma((j+1)/(j+2))^{j+2}<ma/e<a/10\).
The initial values are
\[
 B_3(1)=\frac{27m^2}{32},\qquad B_2(1/2)=\frac{4m}{27},
 \qquad B_3(1/2)=\frac{27m^2}{2048}.
\]
Using \(m<0.264\) we conclude that
\begin{align*}
 \sum_{j\ge3}L_j
 &\le \frac{10}{9}\frac{27m^2}{32}V_+\le0.066V_+,\\
 A_+&\le\left(\frac{4m}{27}+
                  \frac{20}{19}\frac{27m^2}{2048}\right)V_+
               \le0.0405V_+ .
\end{align*}

Combining these estimates with \eqref{ax28bg:psi} and
\eqref{ax28bg:two}, we obtain
\begin{align*}
 L-\frac{23}{25}\Phi(\Omega)A_1+23A_+
 &\le\frac m4-0.0025V_+-V_--(4+2d_0/3)H_+A_1\\
 &\qquad+\big(d_0H_-+(2+d_0)\Delta\big)A_1.
\end{align*}
Since \(\Delta\le0.102H_-\), the coefficient in parentheses on
the last line is at most \(4.3H_-\). By \(H_-^2\le mV_-\)
and \(A_1\le H_+/2\),
\[
 4.3H_-A_1-0.1V_-
 \le\frac{(4.3)^2\cdot0.264}{0.4}A_1^2
 \le6.1017H_+A_1 .
\]
As \(4+2d_0/3>6.13\), this proves \eqref{ax28bg:opt}.
\end{proof}

\subsection{A uniform estimate using an autocorrelation}
\label{ax28bg:uniform}
In this subsection, we finish the proof of \eqref{ax28uo:uniform}.
The variance term \(V_-\) in Lemma~\ref{ax28bg:optimization}
allows us to compare the weight with its value at the midpoint
of the interval.

\begin{proposition}[The estimate in large degree]\label{ax28iv:mainuniform}
For \(n\ge20\)
let \(c=4(2\pi^2/n)^{1/3}/(3n)\). Then
\begin{equation}\label{ax28iv:tilt}
 d_n(A)\ge
 1-\frac{1-1/n+c/2}{16(1-c/4+0.03c^2)}
            -0.0049c^2>\frac{15}{16}.
\end{equation}
The first lower bound is
\(15/16+1/(16n)-(2\pi^2)^{1/3}/(16n^{4/3})+O(n^{-7/3})\).
\end{proposition}
\begin{proof}
For the prime powers occurring in \(S\), take the measure
\begin{equation}\label{ax28bg:measure}
 \mu=\sum_{\theta\le y_d\le b}
                \frac{|c_d|^2}{y_d/b}\,\delta_{y_d/b}.
\end{equation}
\proofstep{The ordered products}
Whenever \eqref{ax28bg:measure} satisfies the hypothesis of
Lemma~\ref{ax28bg:optimization}, we have
\begin{equation}\label{ax28bg:factor}
 \omega\le\Omega+o(1),\qquad
 \frac{\operatorname{tr}D}{M_*}\le bL+o(1),\qquad
 a_1=bA_1,\qquad a_2\le bA_++o(1).
\end{equation}
Indeed, by \eqref{ax28uo:repeats} and the bound following it,
the factorizations with repeated prime bases contribute \(o(1)\)
to the sum of squared coefficients, also without the length
factor. For the other factorizations the length \(j\) is
determined by the product, and the \(j!\) orders give the factor
\(j!\) in the ordered sum after squaring. We may then include
all ordered tuples in the resulting nonnegative sum.

Since
\(z\,d\mu(z)\) puts weight \(|c_d|^2\) at \(z=y_d/b\),
the upper bound for the unweighted sum is \(\Omega\).
For \(\operatorname{tr}D/M_*\) the factor \(b(1-s)\) in
\eqref{ax28bg:diag} gives \(bL\). For \(a_2\) retain
only lengths \(j\ge2\) with the factor \(b(1/2-s)_+\).
This gives \(bA_+\) by the same disjointness calculation.
Since \(m<0.264<1/3\) by Lemma~\ref{ax28bg:optimization},
these series converge uniformly after the height limit, so restoring the omitted
factorizations by the triangle inequality preserves an
\(o(1)\) error for fixed \(\theta\).

In particular \(\omega<3/10\) for large \(T\) by the strict
margin in Lemma~\ref{ax28bg:optimization}, and
\(\sum_d u_d\le m<0.264\). Since \(\Phi\) is decreasing and
uniformly continuous on \([0,3/10]\), \eqref{ax28bg:saving}
and \eqref{ax28bg:factor} give
\begin{align*}
 M_*^{-1}\operatorname{tr}(DQ)
 &\le b\left(L-\frac{23}{25}\Phi(\Omega)A_1+23A_+\right)\\
 &\qquad +o(1)+O\left(\sqrt{\gamma+2/\int H-1}\right).
\end{align*}
By Lemma~\ref{ax28bg:optimization} the expression in parentheses
is bounded above by \(m/4-0.9V_-\).

\proofstep{The autocorrelation}
Since \(n\ge20\), we have \(3c/4<0.99565/n\)
by \(\pi<3.1416\), so \(0<c\le1/15\).
Take the weight
\[
 g_0(v)=(1+\cos v)\mathbf1_{[-\pi,\pi]}(v),\qquad
 H_0(s)=\frac{(g_0*g_0)(s)}{3\pi},\qquad
 h(y)=H_0(\sqrt{6c}\,y).
\]
Here \(H_0\) is local notation for the autocorrelation.
Since \(\int g_0^2=3\pi\), we have \(h(0)=1\).
The inverse Fourier transform of \(h\) is nonnegative by
autocorrelation and has a finite logarithmic moment by two
integrations by parts on \(g_0\). The function \(h\) is
nonnegative and decreasing on the positive half-line, as
is seen by expressing \(g_0\) by its level intervals and
using the decreasing overlap length for each pair. Also
\(\|H_0''\|_\infty\le\|g_0'\|_2^2/(3\pi)=1/3\).
Consequently
\[
 \int_0^\infty h(y)\,dy
       =\frac{2\pi}{3\sqrt{6c}}=:I_c,\qquad
 |h'(y)|\le 2cy\quad(y\ge0).
\]
We claim
\begin{equation}\label{ax28iv:mid}
 h_*:=h(1/2)\ge1-c/4+0.03 c^2>59/60 .
\end{equation}
Indeed for \(0\le s\le2\pi\) direct integration gives
\[
 H_0(s)=\frac23+\frac{\cos s}{3}
       +\frac{3\sin s-2s-s\cos s}{6\pi}.
\]
At \(s=\sqrt{6c}/2\) we have \(s^2=3c/2\le1/10\). The alternating
series for cosine and the last numerator give
\[
 H_0(s)\ge1-\frac{s^2}6+\frac{s^4}{72}
                 -\frac{s^6}{2160}-\frac{s^5}{360\pi}.
\]
For the numerator the terms start with \(-s^5/60\), with
successive absolute coefficients \((2j-2)/(2j+1)!\) on
\(s^{2j+1}\), \(j\ge2\). The two subtracted remainders are
together less than \(0.001c^2\) by \(s^2\le1/10,\ \pi>3\),
giving \eqref{ax28iv:mid}.

\proofstep{The mass bound}
Take any \(0<b<1\). We have
\[
 m_0=\frac{b(1-1/n+4I_c/n^2)}{4h_*}<\frac14,\qquad
 \beta_c=c/h_*<4/59 .
\]
Indeed \(I_c=n^2c/8\) and \(3c/4<1/n\), so the assertion
follows from \eqref{ax28iv:mid}.
For \(d=p^e\) the mass at \(z=y_d/b\) contributed by
\eqref{ax28bg:measure} is \(b|c_d|^2/y_d=bm_d/(ne)\).
Since \(z\ge y_d\) and \(h\) is nonincreasing on the
positive half-line, \(\int h\,d\mu\le b\int h\,d\mu_\ell\).
Thus \eqref{ax28gv:mass} gives
\[
 \int_0^1 \frac{h(z)}{h_*}\,d\mu(z)
       \le m_0+o(1).
\]
Thus the restriction to \([0,1/2]\) has mass at most \(1/4\)
for large heights. By the bound on \(h'\),
\begin{equation}\label{ax28iv:excess}
 m\le m_0+\beta_c(H_-+V_-)+o(1),\qquad
 \Delta=(m-1/4)_+\le0.102H_- .
\end{equation}
For the second inequality use \(V_-\le H_-/2\) and the
strict margin \(m_0<1/4\). Since \(H_-\le m/2\), this gives
\(m\le0.25/0.949<0.264\).

This verifies the hypothesis of Lemma~\ref{ax28bg:optimization}.
Finally \eqref{ax28iv:excess} gives
\[
 \frac m4-0.9V_-
 \le\frac{m_0}4+
      \frac{0.264\,\beta_c^2}{64(0.9-\beta_c/4)}+o(1)
 \le\frac{m_0}4+0.0049 c^2+o(1)
\]
by maximizing the quadratic in \(\sqrt{V_-}\), using
\(\beta_c/c<60/59,\ \beta_c/4<1/59\).
Apply Lemma~\ref{ax28bg:index} to the bound for
\(\operatorname{tr}(DQ)/M_*\). We obtain
\[
 d_n(A)\ge b\big(1-m_0/4-0.0049c^2\big).
\]
Let \(b\uparrow1\) and use \eqref{ax28iv:mid}.
For the strict inequality in \eqref{ax28iv:tilt}, the margin
before subtracting \(0.0049 c^2\) is
\[
 \frac{1/n-3c/4+0.03c^2}{16(1-c/4+0.03c^2)}
 \ge\frac{0.00435/n+0.03c^2}{16}>0.0049c^2 .
\]
Use \(n\ge20,\ c<4/(3n)\) and
\(0.00435\cdot9\cdot20/16+0.03>16\cdot0.0049\).
The expansion follows by Taylor's formula.
\end{proof}

\subsection{A refinement for a fixed form}
\label{ax28bg:fixedproof}
In this subsection, we apply the fourth moment estimate on half
the interval to a fixed form. The resulting improvement over
\eqref{ax28uo:fixed} is strict in every degree. Put
\[
 l_j=\frac{j!}{n^{2j}(2j+1)!},\qquad l=\sum_{j\ge1}l_j .
\]
\begin{proposition}[A fixed form]\label{ax28bg:fixedexact}
Put
\[
 \sigma_n=\sum_{j\ge1}(2j+1)l_j,\qquad
 a_n=\sum_{j\ge2}\frac{l_j}{2^{2j+1}} .
\]
For a fixed form \(F\) and every \(n\ge2\) we have
\begin{equation}\label{ax28bg:fixedcorner}
 \liminf_T n\frac{N_{\rm orb}}{N}
 \ge 1-l+
     \left(\sqrt{\frac{\Phi(\sigma_n)}{48n^2}}-\sqrt{2a_n}\right)_+^2  .
\end{equation}
\end{proposition}
\begin{proof}
For \eqref{ax28bg:fixedcorner}, use the triangle inequality in
the direct sum of the two Hilbert--Schmidt spaces of
\eqref{ax28bg:corners}, before squaring. In the proof of
\eqref{ax28bg:saving} this gives the saving
\[
 \left(\sqrt{\Phi(\omega)a_1}-\sqrt{2a_2}\right)_+^2
\]
after removal of errors, by continuity. Thus by
\eqref{ax28bg:factor} an upper bound for the loss in units of
\(b\) is
\[
 L-\left(\sqrt{\Phi(\Omega)A_1}-\sqrt{2A_+}\right)_+^2 .
\]
This functional increases under addition of positive measures
as long as \(\Omega\le3/10\). Indeed the saving as a function
of \(A_1\) with the other arguments fixed is increasing with
Lipschitz constant at most \(\Phi(\Omega)\le2\), and increasing
\(\Omega\) or \(A_+\) decreases the saving. The increase of
\(L_1\) alone dominates twice the increase of \(A_1\), since
\(1-z\ge2(1/2-z)_+\).

For fixed \(b,\theta\) majorize the measure in
\eqref{ax28bg:measure} by the image of \((b/n)d\nu_\ell(x)\)
under \(z=nx/b\) on \([\theta/b,1]\) in the new variable.
By Lemma~\ref{ax28uo:mass} this majorant converges weakly to
\(b^2\,dz/n^2\) there. Its mass is less than \(1/4\) at all
sufficiently large heights since \(b<1\) and \(n\ge2\).
Thus Lemma~\ref{ax28bg:optimization} bounds \(\Omega\) away
from \(3/10\) for both measures and \eqref{ax28bg:factor}
applies.

The integrals for the majorant converge, since the
hyperplanes \(s=1\) have measure zero for the limiting product
measures, and the series converge uniformly for mass at most
\(1/3\).
Enlarge the limiting measure to \(dz/n^2\) on \([0,1]\).
By the convolution formula following \eqref{ax28mob:integral},
the \(j\)-fold integral for \(L_j\) on this measure equals
\[
 \frac{j!}{n^{2j}}\int_0^1(1-s)\frac{s^{2j-1}}{(2j-1)!}\,ds
   =l_j .
\]
Omitting \(1-s\) gives \(\Omega_j=(2j+1)l_j\), and replacing
it by \((1/2-s)_+\) gives \(A_j=l_j/2^{2j+1}\).
Thus \(L=l,\ \Omega=\sigma_n,\ A_1=1/(48n^2)\), and
\(A_+=a_n\). Use Lemma~\ref{ax28bg:index} and let \(b\uparrow1\)
to obtain \eqref{ax28bg:fixedcorner}.

\end{proof}

The correction to \(1-l\) in \eqref{ax28bg:fixedcorner}
is strictly positive for all \(n\ge2\). Indeed geometric
summation using the ratios of successive terms gives
\[
 \sigma_n\le\frac{1}{2n^2(1-1/(6n^2))}<\frac5{32},
 \qquad
 2a_n\le\frac{1}{960n^4(1-1/(56n^2))}<\frac1{96n^2}.
\]
The estimate at \(5/32\) in the proof of
Lemma~\ref{ax28bg:optimization} gives \(\Phi(\sigma_n)>1/2\).
Consequently \eqref{ax28bg:fixedcorner} improves
\eqref{ax28uo:fixed} in every degree.

\subsection{A fourth moment on rectangles for a fixed form}
\label{ax28iv:section}
In this subsection, we give an explicit estimate which
has the first two terms of \eqref{ax28iv:intro}.
For fixed \(F\) we can estimate the contribution from the
displacements below \(b/2\) on the whole interval. To separate
it from the contribution of the longer displacements, we
restrict the operator to a collection of disjoint rectangles.

\begin{proposition}[The estimate with the localized fourth moment]\label{ax28iv:fixed}
For \(n\ge2\) define
\[
 e_n=\sum_{j\ge2}\frac{j!}{n^{2j}(2j+1)!}.
\]
Let \(U_n\) be the unique positive solution of
\begin{equation}\label{ax28iv:scalar}
 U_n=\frac1{12n^2}+
   \left(\sqrt{\frac7{20}}\,\frac{U_n^{1/4}}n+\sqrt{e_n}\right)^2 .
\end{equation}
For a fixed form \(F\),
\begin{align}
 \liminf_{T\to\infty}\frac{N_{\rm orb}(T,F)}{N(T,F)}
 &\ge\frac{1-U_n}{n}\notag\\
 &=\frac1n-\frac1{12n^3}
       -\frac7{40\sqrt3\,n^4}+O(n^{-9/2}) .
 \label{ax28iv:fixedresult}
\end{align}
The implied constant is absolute.
\end{proposition}

The first order loss in the scale \(nN_{\rm orb}/N\) is the
energy from the displacements \(y_d>b/2\). To estimate its
interaction with the shorter displacements we retain the squared
distance between the contribution of the long displacements
and the part of the inverse above the spectral threshold. On the side \(u-v<b/2\) this
distance controls all the matrix entries of the part of the
inverse above the singular value threshold. A decomposition
into rectangles preserves the rank bound on each piece.

\subsubsection{A local fourth moment}
\label{ax28iv:rectangle}
In this subsection, we estimate the fourth moment on a
rectangle. We sum these estimates in Section~\ref{ax28iv:dyadic}.

Put \(h=b/2\). Use the operators \(Y,D,Q\) and the kernel
\(g\) of Section~\ref{ax28bg:projection}. For operators on the
full line write \(|X|_*^2=\|X\|_2^2/M_*\) and
\(\langle X,Z\rangle_*=\operatorname{tr}(XZ^*)/M_*\).
Set
\[
 L(u,v)=\mathbf1_{[0,b]^2}(u,v)\sum_{y_d\le h}c_d g(u-v-y_d),
 \qquad
 H_1(u,v)=\mathbf1_{[0,b]^2}(u,v)\sum_{y_d> h}c_d g(u-v-y_d).
\]
The sums over \(d\) are restricted to the prime powers in \(S\).
For intervals \(I,J\subset[0,b]\) define
\[
 f_{I,J}(v)=\mathbf1_J(v)\int_I
       (u-v)\mathbf1_{0<u-v\le h}\,du,\qquad
 f'_{I,J}(u)=\mathbf1_I(u)\int_J
       (u-v)\mathbf1_{0<u-v\le h}\,dv .
\]
The prime on \(f'_{I,J}\) denotes the other marginal. Put
\[
 B_{I,J}=\int f_{I,J}^2+\int(f'_{I,J})^2.
\]

\begin{lemma}[The fourth moment on a rectangle]\label{ax28iv:four}
For fixed \(I,J\) one can write
\(\mathbf1_I L\mathbf1_J=L_{I,J}+Z_{I,J}\), where
\begin{equation}\label{ax28iv:fourbound}
 |Z_{I,J}|_*=o(1),\qquad
 |L_{I,J}^*L_{I,J}|_*^2\le B_{I,J}/n^4+o(1).
\end{equation}
\end{lemma}
\begin{proof}
With \(C\) the convolution restricted to \([0,b]\) in
Section~\ref{ax28bg:projection}, take
\[
 L_{I,J}=\sum_{y_d\le h} c_d \mathbf1_I J_{y_d}\mathbf1_J C .
\]
In each translated kernel the input restriction has moved
from \(v\in J\) to \(u-y_d\in J\). A difference is possible
only within \(\rho_T\) of an endpoint of \(J\) in the variable
\(v\), since \(\operatorname{supp}g\subset[-\rho_T,\rho_T]\).
By disjointness the normalized squared error is
\(O(\rho_T\sum_d |c_d|^2)=o(1)\).

Write \(w_d^*=|c_d|^2\) and let
\[
 W(v)=\mathbf1_J(v)\sum_{y_d\le h} w_d^* \mathbf1_I(v+y_d),
 \qquad
 W'(u)=\mathbf1_I(u)\sum_{y_d\le h} w_d^* \mathbf1_J(u-y_d).
\]
In \(L_{I,J}^*L_{I,J}\) the diagonal part is \(C^*WC\).
Its normalized squared norm is at most \(\int W^2\) by
contractivity and the diagonal of \(CC^*\). For each pair
of different powers \(d,e\), the squared norm of the kernel
before multiplying by the coefficients, divided by \(M_*\),
is at most
\[
 \int_I \mathbf1_J(u-y_d)\mathbf1_J(u-y_e)\,du
\]
by the same contractivity, exactly as for \(K_{de}\) in
Lemma~\ref{ax28bg:leak}. The supports separate for distinct
ratios since \(y_d,y_e\le h\). Pairs of distinct bases have
unique ratios, so their normalized squared norms sum to at
most \(\int (W')^2\). Off-diagonal pairs from the same base
give \(o(1)\) as in that lemma, since the additional
multipliers are contractions and preserve the support bounds.

The majorant \(w_d^*\le y_d m_d/n\) and
Lemma~\ref{ax28uo:mass} give
\(\limsup W(v)\le f_{I,J}(v)/n^2\) and
\(\limsup W'(u)\le f'_{I,J}(u)/n^2\). Indeed the bounding
measures converge to \(y\,dy/n^2\) on the retained interval
and the endpoints have zero limiting mass. Drop the lower
cutoff after taking the limit. Both sums are uniformly bounded,
so the two integral bounds give \eqref{ax28iv:fourbound}.
\end{proof}

\subsubsection{Rectangles below the long displacements}
\label{ax28iv:dyadic}
In this subsection, we sum the fourth moment bounds of
Lemma~\ref{ax28iv:four} over dyadic rectangles to prove
Proposition~\ref{ax28iv:fixed}.

The region \(0<u-v<h\) inside the square is covered, up to
null sets, by pairwise disjoint rectangles contained in
\(u-v\le h\), allowing also negative displacements.
First use the two diagonal squares of side \(h\). In the
remaining square write \(x=u-h,\ y=v\), so the region is
\(0<x<y<h\). For every dyadic subinterval of \([0,h]\)
take \(x\) in its left half and \(y\) in its right half.
Every pair \(x<y\) away from dyadic endpoints occurs once
by the first subdivision which separates the two coordinates.
Call the resulting collection \(\mathcal D\).

\begin{lemma}[Summation over the rectangles]\label{ax28iv:sum}
For this collection,
\begin{equation}\label{ax28iv:sumval}
 \sum_{I\times J\in\mathcal D}\sqrt{B_{I,J}}<\frac7{20}.
\end{equation}
\end{lemma}
\begin{proof}
On each diagonal square \(B_{I,J}=h^5/10\) by integrating
the squares of \(v^2/2\) and \((h-v)^2/2\) on \([0,h]\).
For each dyadic pair of halves of length \(r=h/2^j\),
\(j\ge1\), the displacement \(h+x-y\) has mean \(h-r\),
and either marginal divided by \(r\) varies linearly with
slope of modulus one. Consequently
\[
 B_{I,J}=2r^3\big((h-r)^2+r^2/12\big)
      \le 2r^3(h-19r/20)^2
\]
by \(r\le h/2\). There are \(2^{j-1}\) such rectangles.
Summing the two geometric series with \(h\le1/2\) gives
\[
 \sum_{\mathcal D}\sqrt{B_{I,J}}
 \le\frac1{4\sqrt5}+\frac18
       \left(\sqrt2+1-\frac{19}{20(2\sqrt2-1)}\right)<\frac7{20}.
\]
For the last comparison one may use \(\sqrt2<1.415\) and
\(\sqrt5>2.236\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ax28iv:fixed}]
Set \(W=YQ,\ u=|W|_*^2,\ d=|W-H_1|_*\), and
\(Z=Y-H_1-L\). Uniformly for fixed cutoff parameters we have
\begin{equation}\label{ax28iv:norms}
 |H_1|_*^2\le1/(12n^2)+o(1),\qquad
 |Z|_*^2\le e_n+o(1),\qquad \langle H_1,Z\rangle_*=o(1).
\end{equation}
Indeed, by the weak limit used in the proof of
Proposition~\ref{ax28bg:fixedexact}, the single prime powers
with \(y_d>h\) contribute at most
\[
 \frac{b^3}{n^2}\int_{1/2}^1 z(1-z)\,dz
 \le \frac1{12n^2}
\]
in the upper limit. The sum of the contributions for
lengths at least two is at most \(\sum_{j\ge2}l_j=e_n\)
by the same ordered product calculation. The
inner product vanishes for distinct products, and a product
of length at least two equal to a prime power has repeated
bases. Such terms have negligible norm by
\eqref{ax28uo:repeats}. In particular \(u,d\) are bounded.
Since \(\langle W,Y\rangle_*=u\), expansion gives
\begin{align}
 u&=|H_1|_*^2-d^2+
           2\Rea\langle W,L\rangle_*+2\Rea\langle W,Z\rangle_*
 \notag\\
 &\le\frac1{12n^2}-d^2+
           2\Rea\langle W,L\rangle_*+2d\sqrt{e_n}+o(1).
 \label{ax28iv:distance}
\end{align}

Restrict first to a fixed finite number of levels of
\(\mathcal D\). Each \(W_{I,J}=\mathbf1_I W\mathbf1_J\)
has rank at most \(\operatorname{rank}Q\le M_*u/(1-\gamma)\).
If \(P_{I,J}\) projects onto the range of \(W_{I,J}^*\),
then Cauchy--Schwarz in the trace gives
\begin{align*}
 |\langle W_{I,J}, L_{I,J}\rangle_*|
 &\le |W_{I,J}|_*\,|L_{I,J}P_{I,J}|_*\\
 &\le |W_{I,J}|_*\,\left(\frac{u}{1-\gamma}\right)^{1/4}
                    |L_{I,J}^*L_{I,J}|_*^{1/2}.
\end{align*}
On the union of the rectangles \(H_1\) has normalized norm
\(o(1)\), since only \(h<y_d\le h+\rho_T\) can contribute
and their total squared coefficients tend to zero by
Lemma~\ref{ax28uo:mass}. Thus the sum of \(|W_{I,J}|_*^2\)
is at most \(d^2+o(1)\). Use Lemma~\ref{ax28iv:four},
Cauchy--Schwarz over the rectangles and \eqref{ax28iv:sumval}.
The resulting bound is
\begin{equation}\label{ax28iv:cross}
 |\langle W,L\rangle_*|\le
 d\left(\frac u{1-\gamma}\right)^{1/4}\frac{\sqrt{7/20}}n+o(1).
\end{equation}
To justify removal of the restriction on the levels, after
\(k\) levels the uncovered part with \(0<u'-v<h\), using
\(u'\) for the output coordinate, lies in
\(h-h2^{-k}<u'-v<h\). Its squared norm contribution from \(L\)
divided by \(M_*\) has upper limit \(O(2^{-k})\), by separation
and the same majorant \(y\,dy/n^2\).

The part above \(h\)
has negligible norm since only \(y_d\) within \(\rho_T\) of
\(h\) can occur, and negative displacements are absent for
large \(T\). Pair the uncovered part with \(W\) by
Cauchy--Schwarz and let \(k\to\infty\) after the height limit.
This proves \eqref{ax28iv:cross} without a uniformity assumption
on \eqref{ax28iv:fourbound} for a growing grid.

Insert \eqref{ax28iv:cross} into \eqref{ax28iv:distance} and
maximize the quadratic in \(d\). It follows that
\[
 u\le\frac1{12n^2}+
  \left(\frac{\sqrt{7/20}}n
          \left(\frac{u}{1-\gamma}\right)^{1/4}
                            +\sqrt{e_n}\right)^2+o(1).
\]
The right side without \(o(1)\), divided by \(u>0\), decreases
strictly from infinity to zero. Thus its positive fixed point
is unique and tends to \(U_n\) as \(\gamma\downarrow0\).
Use \eqref{ax28bg:criterion}, whose left side is \(u\), and
let \(b\uparrow1\) to obtain the lower bound.
Since \(e_n=O(n^{-4})\), \eqref{ax28iv:scalar} first gives
\(U_n=O(n^{-2})\), then \(U_n=1/(12n^2)+O(n^{-3})\).
Substitution once more gives
\(U_n=1/(12n^2)+7/(40\sqrt3\,n^3)+O(n^{-7/2})\),
which proves the expansion.
\end{proof}

\subsection{Two ranges of displacements for a fixed form}
\label{ax28le:section}
In this subsection, we obtain the first estimate for the
coefficient of \(1/n^4\) in \eqref{ax28iv:intro}.
Section~\ref{ax28si:section} improves this coefficient.
We estimate a sixth moment for displacements
up to one third of the interval. Between one third and one half
we estimate a fourth moment on rectangles with short input
intervals. We use disjoint rectangles for the two estimates so
that their contributions add before taking a square root.

\begin{proposition}[The term of order four]\label{ax28le:fixed}
Put
\[
 C_*=\frac{4+2\int_0^1\sqrt{4+4z-z^2-2z^3/3}\,dz}{36\sqrt6}.
\]
For a fixed form \(F\) of degree \(n\ge2\) we have
\begin{equation}\label{ax28le:result}
 \liminf_{T\to\infty}\frac{N_{\rm orb}(T,F)}{N(T,F)}
 \ge\frac1n-\frac1{12n^3}-\frac{C_*}{\sqrt{12}\,n^4}
                                  +O(n^{-13/3}).
\end{equation}
The implied constant is absolute.
\end{proposition}

\begin{proof}
Use the notation of Section~\ref{ax28bg:projection}. Throughout
the proof \(o(1)\) refers to the height limit with \(F,n,b,\theta,
H,\gamma\) fixed. All subdivisions will be fixed in that limit.
Constants in the estimates remaining after the height limit are
absolute. Write
\[
 |X|_*^2=\frac{\operatorname{tr}(X^*X)}{M_*},\qquad
 \langle X,Z\rangle_*=\frac{\operatorname{tr}(XZ^*)}{M_*},
 \qquad a=b/3,\quad h=b/2 .
\]
For the prime powers retained in \(S\), split the kernels
\[
 \ind_{[0,b]^2}(x,v)c_d g(x-v-y_d)
\]
into three sums \(L_0,L_1,H_1\) according as \(y_d\le a\),
\(a<y_d\le h\), or \(y_d>h\). Put
\[
 L=L_0+L_1,\quad Z=Y-L-H_1,\quad W=YQ,\quad
 u=|W|_*^2,\quad p=\frac{u}{1-\gamma},\quad r=|W-H_1|_* .
\]
The definition of \(Q\) gives
\(\operatorname{rank}W\le\operatorname{rank}Q\le pM_*\).

\proofstep{The distance to the part with long displacements}
Since \(|c_d|^2\le y_dm_d/n\), Lemma~\ref{ax28uo:mass} gives
the following majorant and weak limit on \([\theta,b]\),
\begin{equation}\label{ax28le:measure}
 \sum_d |c_d|^2\delta_{y_d}\le
       \sum_d\frac{y_dm_d}{n}\delta_{y_d}
       \ \longrightarrow\ \frac{y\,dy}{n^2}.
\end{equation}
Here \(y_d=nx_d\). We assert weak convergence only for the
majorizing measure on the right. For an upper bound we may extend the limiting
measure to \([0,b]\). An interval enlarged by \(O(\rho_T)\)
has the same limiting bound as the original interval, since
the limiting measure has no atoms.

As in the proof of Proposition~\ref{ax28bg:fixedexact},
\begin{align*}
 \omega&\le \sum_{j\ge1}\frac{j!b^{2j}}{n^{2j}(2j)!}+o(1)
                                         \ll n^{-2}+o(1),\\
 |Z|_*^2&\le\sum_{j\ge2}\frac{j!b^{2j+1}}{n^{2j}(2j+1)!}
                       +o(1)\ll n^{-4}+o(1).
\end{align*}
Indeed the terms with a repeated prime base have total squared
coefficient \(o(1)\) by \eqref{ax28uo:repeats} and its proof,
with the cutoffs \(b/n,\theta/n\) in the old scale. For each
remaining product the length \(j\) is determined by the product,
and its \(j!\) orders give the factor \(j!\) in the ordered sum
after squaring. The resulting upper bounds allow all ordered
tuples, since their weights are nonnegative.

For \(\omega\) use
\eqref{ax28le:measure} on \(\sum_i y_i\le b\), whose boundary
has zero limiting measure. For \(|Z|_*^2\) use also the factor
\((b-\sum_i y_i)_+\), with \(j\ge2\). In fact distinct
products have disjoint kernel supports and the squared norm
in our normalization of a single translated kernel at \(y\)
on the square is
\[
 M_*^{-1}\int (b-|t|)_+|g(t-y)|^2\,dt
                  =(b-y)_++O(\rho_T)\qquad (y\ge0).
\]
Integration over the simplices gives the two series above,
where we have extended the finite sums to infinity. The
terms with repeated bases can then be restored by the triangle
inequality with an error \(o(1)\) for fixed \(\theta\). In
particular \(u\le |Y|_*^2\ll n^{-2}+o(1)\) and
\(p\ll n^{-2}+o(1)\), since \(0<\gamma<1/4\).
Also
\[
 |H_1|_*^2\le\frac1{n^2}\int_h^b y(b-y)\,dy+o(1)
              \le\frac1{12n^2}+o(1),\qquad
 \langle H_1,Z\rangle_*=o(1).
\]
For the inner product, a product of length at least two equal
to a prime power necessarily has a repeated base. Since
\(\langle W,Y\rangle_*=u\), expansion of \(r^2\) gives
\begin{align}
 u&=|H_1|_*^2-r^2+2\Rea\langle W,L\rangle_*
                         +2\Rea\langle W,Z\rangle_*\notag\\
 &\le \frac1{12n^2}-r^2+2\Rea\langle W,L\rangle_*
                                  +O(r/n^2)+o(1).
 \label{ax28le:distance}
\end{align}
In the last term we paired \(Z\) with \(W-H_1\).

\proofstep{Individual translates on a rectangle}
Let \(R=I\times J\subset[0,b]^2\) be a rectangle and let
\(X=\ind_I L_j\ind_J=\sum_d c_dX_d\) for \(j=0\) or \(1\).
Here
\[
 X_d(x,v)=\ind_I(x)g(x-v-y_d)\ind_J(v).
\]
Each \(X_d\) is a contraction, by translation and the
full-line Fourier multiplier bound \(|G|\le1\) of
Section~\ref{ax28bg:projection}. A separate bound follows by
integrating the squared kernel first in either variable,
\begin{equation}\label{ax28le:single}
 |X_d|_*^2=
     \frac1{M_*}\int_I\int_J |g(x-v-y_d)|^2\,dv\,dx
                  \le\min(|I|,|J|),
\end{equation}
since \(\int_{\mathbb R}|g|^2=M_*\). We may omit every \(d\)
whose displacement lies outside the \(\rho_T\)-enlargement
of \(I-J\). For the remaining terms write
\[
 A_R=\sum_d|c_d|^2,\qquad
 B_R=\sup_{q\ {\rm prime}}\sum_{d=q^k}|c_d|.
\]
By \eqref{ax28le:measure},
\(A_R\le h(|I|+|J|)/n^2+o(1)\), with \(h\) replaced by
\(a\) for \(j=0\). As in Lemma~\ref{ax28bg:leak},
\[
 B_R\le \sup_q\frac{n\log q}{\ell(q^{1/(n^2+1)}-1)}
                 \ll_n\ell^{-1}.
\]
We will bound \(|XP_1|_*^2\) for any orthogonal projection
\(P_1\) of rank at most \(pM_*\).

\proofstep{The sixth moment for \(L_0\)}
Suppose \(R\) is a square of side \(s\). We claim that
\begin{equation}\label{ax28le:six}
 |XP_1|_*^2\ll \frac{p^{2/3}}{n^2}s^{4/3}+o(1).
\end{equation}
Expand \(XX^*X\). The kernel of
\(X_{d_1}X_{d_2}^*X_{d_3}\) is supported within \(3\rho_T\)
of the displacement \(\log(d_1d_3/d_2)/\log T\). Unequal
ratios give disjoint supports since the cross products
are at most \(T^{3a}=T^b\), and their normalized logarithms
are separated by more than \(10\rho_T\). By contractivity of
two factors and \eqref{ax28le:single} for the third,
\[
 |X_{d_1}X_{d_2}^*X_{d_3}|_*^2\le s .
\]
For primes \(q\) let \(z_q\) be independent random variables
uniform on the unit circle, and put
\(V_q=\sum_{d=q^k}|c_d|z_q^k\).
The triangle inequality within each ratio gives
\[
 |XX^*X|_*^2
 \le s\sum_{\alpha}
     \left(\sum_{d_1d_3/d_2=\alpha}|c_{d_1}c_{d_2}c_{d_3}|\right)^2
 =s\,\mathbb E\left|\sum_q V_q\right|^6 .
\]
The equality follows by expanding the squared modulus of
\((\sum V_q)\overline{(\sum V_q)}(\sum V_q)\) and using
unique factorization.

Every contributing base occurs at least twice. With three
bases, each occurs once on each side with matching powers,
giving at most \(6A_R^3\). For one or two bases use independence
and
\[
 \mathbb E|V_q|^t\le B_R^{t-2}\sum_{d=q^k}|c_d|^2
                        \qquad(t\ge2).
\]
Thus these terms contribute \(O(B_R^4 A_R+B_R^2 A_R^2)=o(1)\).
Since \(A_R\le 2as/n^2+o(1)\), we have
\(|XX^*X|_*^2\ll s^4/n^6+o(1)\).
Trace H\"older gives
\[
 |XP_1|_*^2=M_*^{-1}\operatorname{tr}(P_1X^*X)
 \le p^{2/3}\big(M_*^{-1}\operatorname{tr}((X^*X)^3)\big)^{1/3}
 =p^{2/3}\big(|XX^*X|_*^2\big)^{1/3},
\]
proving \eqref{ax28le:six}.

\proofstep{The fourth moment for \(L_1\)}
For an arbitrary rectangle define
\[
 F_{I,J}(x)=\ind_I(x)\int_J (x-v)\ind_{a<x-v\le h}\,dv .
\]
We claim that
\begin{equation}\label{ax28le:four}
 |XP_1|_*^2\le
 \frac1{n^2}\big(h(|I|+|J|)p+\sqrt p\,\|F_{I,J}\|_{L^2}\big)
 +o(1).
\end{equation}
In \(X^*X\) the diagonal sum \(\sum_d|c_d|^2 X_d^*X_d\)
has operator norm at most \(A_R\), hence contributes at most
\(pA_R\) to the normalized trace against \(P_1\).
In the off-diagonal sum distinct ratios \(e/d\) give disjoint
supports by \(2h=b\). Pairs from the same base have ratios
that are nontrivial powers of that prime, with either sign
of the exponent. Their contribution to the normalized squared
Hilbert--Schmidt norm is at most
\(\sum_q\mathbb E|V_q|^4\le B_R^2 A_R=o(1)\)
by the same grouping argument, using \(|X_d^*X_e|_*\le1\)
and now forming \(V_q\) with the indices for \(L_1\) on \(R\).

For distinct bases the ratio determines the pair. Write
\(J^+\) for the \(\rho_T\)-enlargement of \(J\).
In \(X_d^*X_e\) we may insert the two multipliers
\(\ind_{J^+}(x-y_d)\ind_{J^+}(x-y_e)\)
at the common output, by the support of \(g\). Contractivity
of \(X_d^*\) and integration in the input of \(X_e\) give
\[
 |X_d^*X_e|_*^2
 \le\int_I\ind_{J^+}(x-y_d)\ind_{J^+}(x-y_e)\,dx .
\]
After summing with coefficients \(|c_dc_e|^2\), the bound
is at most
\[
 \int_I\left(\sum_d |c_d|^2\ind_{J^+}(x-y_d)\right)^2\,dx
          \le n^{-4}\int F_{I,J}^2+o(1).
\]
Indeed for each fixed \(x\) use \eqref{ax28le:measure} with
the interval \(x-J\) intersected with \((a,h]\).
The upper limits are bounded by \(F_{I,J}(x)/n^2\) on \(I\),
and the sums are bounded by the total mass in
\eqref{ax28le:measure}. Cauchy--Schwarz for the off-diagonal
trace, with \(|P_1|_*\le\sqrt p\), proves \eqref{ax28le:four}.

\proofstep{Squares for the shorter displacements}
Put
\[
 m=\max(6,\lceil n^{2/3}\rceil),\qquad
 K=\min\{k\ge1:2^{-k}\le m^{-2}\}.
\]
We construct a family \(\mathcal R_0\) of disjoint squares
in \(x-v\le a\). Boundaries of rectangles can be ignored.
First divide \([0,b]\) into three intervals of length \(a\)
and take the three diagonal squares. In \(0<x-v<a\) there
remain two triangles, each in a square with the output
interval immediately following the interval of integration.

In local coordinates \(x',v'\in[0,a]\) on such a square,
the displacement is \(a+x'-v'\) and the triangle is \(x'<v'\).
For \(1\le k\le K\), subdivide \([0,a]\) into \(2^{k-1}\)
equal intervals. In each interval take \(x'\) in its left
half and \(v'\) in its right half. A pair occurs only at the
first subdivision separating the coordinates. The pairs
still uncovered have \(0<v'-x'\le a2^{-K}\), hence
\[
 a-a m^{-2}\le x-v<a .
\]
At level \(k\) there are \(2^k\) squares of side \(a2^{-k}\)
in the two triangles together. Consequently the sum of the
\(4/3\) powers of the sides is bounded by
\(3a^{4/3}+a^{4/3}\sum_{k\ge1}2^{-k/3}\).
For \(R=I\times J\in\mathcal R_j\) write
\(X_R=\ind_I L_j\ind_J\) and allow a separate projection
\(P_R\) of rank at most \(pM_*\) for each rectangle. We obtain
from \eqref{ax28le:six}
\begin{equation}\label{ax28le:shortsum}
 \sum_{R\in\mathcal R_0}|X_RP_R|_*^2
    \ll n^{-2}p^{2/3}+o(1)\ll n^{-10/3}+o(1).
\end{equation}

\proofstep{Reflection of the kernel}
On the intermediate range we will weight both kernels in the
pairing, using reflection to preserve the pairing and the squared
distance in \eqref{ax28le:distance}. Let
\(\mathcal A f(x)=\overline{f(b-x)}\) and put
\(Q'=\ind_{[1-\gamma,\infty)}(YY^*)\). By the form of the kernel,
\(\mathcal A Y\mathcal A=Y^*\), so
\(\mathcal A Q\mathcal A=Q'\). The singular value decomposition
gives \(W=YQ=Q'Y\) and consequently
\(\mathcal A W\mathcal A=W^*\). Thus the kernel of \(W\)
is invariant under
\[
 (x,v)\longmapsto(b-v,b-x).
\]
Indeed the kernel of \(\mathcal A W\mathcal A\) at
\((x,v)\) is \(\overline{W(b-x,b-v)}\), while the kernel
of \(W^*\) is \(\overline{W(v,x)}\).
The kernels of \(H_1,L_0,L_1\) have the same invariance.

Write \(w=b-x\). Reflection interchanges \(v,w\) and preserves
the displacement \(y=b-v-w=x-v\). For \(v,w\in[0,b]\) put
\[
 \tau(v,w)=\frac{2(h-v)_+}{(h-v)_++(h-w)_+},
\]
with value one if the denominator is zero. The two reflected
weights sum to two. To make the weight depend only on the
output on each rectangle, partition \([0,b]\) into \(m\) equal
intervals and denote the midpoint of the interval containing
\(v\) by \(v^\flat\). Put
\[
 \tau_m(v,w)=\tau(v^\flat,w^\flat),\qquad
 \Theta(x,v)=
 \begin{cases}
 \tau_m(v,b-x),&a<x-v\le h,\\
 1,&\text{otherwise}.
 \end{cases}
\]
On the intermediate range the denominator in \(\tau\) is
at least \(y\ge a\). Each positive part changes by at most
\(b/(2m)\) under midpoint replacement. Thus the denominator
changes by at most \(b/m\le a/2\) for \(m\ge6\), and
\begin{equation}\label{ax28le:weight}
 \begin{gathered}
  0\le\Theta\le2,\qquad\Theta(x,v)+\Theta(b-v,b-x)=2,\\
  |\tau_m(v,b-x)-\tau(v,b-x)|\ll m^{-1}
                \qquad(a<x-v\le h).
 \end{gathered}
\end{equation}
For any kernel \(U\) on the square denote by \(\widetilde U\)
the kernel \(\sqrt{\Theta(x,v)}U(x,v)\). Changing variables
by reflection in the kernel integrals gives the exact equalities
\begin{equation}\label{ax28le:preserve}
 \langle W,L\rangle_*=\langle\widetilde W,\widetilde L\rangle_*,
 \qquad |\widetilde W-\widetilde H_1|_*^2=r^2 .
\end{equation}

\proofstep{Rectangles for the intermediate displacements}
We construct a family \(\mathcal R_1\) in \(a\le x-v\le h\).
For each of the initial \(m\) intervals of integration \(J\) take
the output interval
\[
 I(J)=[a+\sup J,h+\inf J]\cap[0,b].
\]
Before intersecting with \([0,b]\) the endpoints are in this
order since \(b/m\le h-a\). Divide each initial interval \(J_0\)
into \(m\) equal parts \(J\), including when \(I(J_0)\) is empty.
For each part add the two output intervals
\[
 [a+\sup J,a+\sup J_0),\qquad (h+\inf J_0,h+\inf J],
\]
intersected with \([0,b]\). These give \(I(J)\setminus I(J_0)\).
The rectangles are disjoint up to boundaries, also from
\(\mathcal R_0\). For every input \(v\) in a final interval
\(J\) the selected intervals cover \(I(J)\). In particular, the
rectangles cover \(a+b/m^2\le x-v\le h-b/m^2\) inside the square.

On each \(R=I\times J\in\mathcal R_1\), \(\Theta(x,v)\) agrees
almost everywhere with a multiplier \(D_J(x)\), since
\(v^\flat\) is constant on \(J\). For \(X_R=\ind_I L_1\ind_J\)
and an arbitrary projection \(P_R\) of rank at most \(pM_*\)
we use the following version of \eqref{ax28le:four},
\begin{equation}\label{ax28le:weightedfour}
 |\widetilde X_R P_R|_*^2
 \le\frac{1}{n^2}\left(2h(|I|+|J|)p+
                  \sqrt p\,\|D_J F_{I,J}\|_{L^2}\right)+o(1).
\end{equation}
Indeed \(\widetilde X_R=D_J^{1/2}X_R\).
In \(X_R^*D_JX_R\) the diagonal has norm at most \(2A_R\),
and the off-diagonal terms from equal prime bases contribute
at most \(4B_R^2A_R=o(1)\) in normalized squared norm by
the grouping argument for \eqref{ax28le:four}. For distinct
bases the ratios still separate. With \(J^+\) as in that
proof, contractivity of the unweighted \(X_d^*\) gives
\[
 |X_d^*D_J X_e|_*^2
 \le\int_I D_J(x)^2
            \ind_{J^+}(x-y_d)\ind_{J^+}(x-y_e)\,dx .
\]
Summing with coefficients \(|c_dc_e|^2\) and applying
\eqref{ax28le:measure} gives at most
\(n^{-4}\int D_J^2 F_{I,J}^2+o(1)\). This proves
\eqref{ax28le:weightedfour} by Cauchy--Schwarz for the
off-diagonal trace.

\proofstep{The integral in the fourth moment}
On the initial \(m\) rectangles Minkowski's integral inequality
in \(L^2(dx)\), followed by enlarging the output range at each
fixed \(v\), gives
\begin{align*}
 \sum_J\|D_JF_{I(J),J}\|_{L^2}
 &\le\int_0^{b-a}
    \left(\int_a^{\min(h,b-v)}
        y^2\tau_m(v,b-v-y)^2\,dy\right)^{1/2}dv\\
 &\le\int_0^{b-a}
    \left(\int_a^{\min(h,b-v)}
        y^2\tau(v,b-v-y)^2\,dy\right)^{1/2}dv+O(m^{-1}).
\end{align*}
Here we used \(y=x-v\) and the triangle inequality with
\eqref{ax28le:weight}. The choice of weight gives
\[
 y\tau(v,b-v-y)=2\min\big(y,(h-v)_+\big)\qquad (y>0).
\]
Indeed \(h-(b-v-y)=y-(h-v)\), so the denominator
is \(y\) when \(0\le h-v\le y\), and just one of the
two positive parts is nonzero in the other cases.
For \(v<h\) the upper endpoint of the inner integral is \(h\).
Consequently the last integral is
\begin{align}
 2\int_0^h\left(\int_a^h\min(y,t)^2\,dy\right)^{1/2}dt
 &=a^2\sqrt{h-a}
       +2\int_a^h\left(\frac{t^3-a^3}{3}+(h-t)t^2\right)^{1/2}dt
       \notag\\
 &= b^{5/2}C_*\le C_* .\label{ax28le:constant}
\end{align}
To see the second equality set \(s=b/6\), so \(a=2s,\ h=3s\).
At \(t=s(2+z)\) the expression inside the last square root
is \(s^3(4+4z-z^2-2z^3/3)\). Thus
\[
 C_*=\frac{4+2\int_0^1\sqrt{4+4z-z^2-2z^3/3}\,dz}{36\sqrt6}.
\]

Each new rectangle has \(|I|\le b/m\). There are at most
two new rectangles per final interval of integration, so
\[
 \sum_{\rm new}\|D_J F_{I,J}\|_{L^2}
 \le 2h\sum_{\rm new}|J|\sqrt{|I|}\le4hb\sqrt{b/m}.
\]
The sum of \(|I|+|J|\) over all rectangles in \(\mathcal R_1\)
is \(O(m)\), since the new intervals of integration have length \(b/m^2\)
and there are at most \(2m^2\) new rectangles. By
\eqref{ax28le:weightedfour},
\begin{align}
 \sum_{R\in\mathcal R_1}|\widetilde X_RP_R|_*^2
 &\le \frac1{n^2}\left(C_*\sqrt p+
              O\big(mp+\sqrt{p/m}\big)\right)+o(1)\notag\\
 &\le \frac{C_*\sqrt p}{n^2}+O(n^{-10/3})+o(1).
 \label{ax28le:middlesum}
\end{align}

\proofstep{Combining the rectangles}
Let \(\mathcal R=\mathcal R_0\cup\mathcal R_1\) and let
\(X_\circ\) be the restriction of the kernel of \(L\)
to the complement of these rectangles in the square. We have
\begin{equation}\label{ax28le:remainder}
 \left|\widetilde L-\widetilde X_\circ-
                 \sum_{R\in\mathcal R}\widetilde X_R\right|_*=o(1),
 \qquad |\widetilde X_\circ|_*^2\ll n^{-2}m^{-2}+o(1).
\end{equation}
Indeed, on a rectangle assigned to the other sum a term must
have \(|y_d-a|\le\rho_T\). The support of each retained
translate lies in \(x-v>0\) for large \(T\) since
\(\rho_T<\theta\). By the two covering estimates, a displacement
contributing to \(X_\circ\) must lie within \(b/m^2+\rho_T\)
of \(a\) or \(h\). The translates have disjoint supports and
each has normalized squared norm at most one before weighting
and multiplication by its coefficient. Both assertions follow
from \(\Theta\le2\) and \eqref{ax28le:measure}. All collections
are finite at fixed \(n\).

Let \(W_R=\ind_I W\ind_J\) on a rectangle \(R=I\times J\).
For \(R\in\mathcal R_0\) the weight is one almost everywhere,
so \eqref{ax28le:shortsum} holds for \(\widetilde X_R=X_R\).
For \(R\in\mathcal R_1\) we have
\(\widetilde W_R=D_J^{1/2}\ind_I W\ind_J\).
Thus every \(\widetilde W_R\) has rank at most \(pM_*\).

Take \(P_R\) to project onto the range of \(\widetilde W_R^*\),
so \(\widetilde W_RP_R=\widetilde W_R\).
Let \(V_\circ\) denote the restriction of
\(\widetilde W-\widetilde H_1\) to the complement of the
rectangles. On the rectangles \(\widetilde H_1\) uses only
shifts \(h<y_d\le h+\rho_T\) and has normalized squared norm
\(o(1)\) there by \eqref{ax28le:measure}. Disjointness and
\eqref{ax28le:preserve} give
\[
 \sum_{R\in\mathcal R}|\widetilde W_R|_*^2+|V_\circ|_*^2
 \le r^2+o(1).
\]
The kernels of \(H_1\) and \(L\) have disjoint supports by
separation of the translates. Hence
\(\langle\widetilde W,\widetilde X_\circ\rangle_*=
\langle V_\circ,\widetilde X_\circ\rangle_*\).
By \eqref{ax28le:preserve}, \eqref{ax28le:remainder} and
Cauchy--Schwarz over the rectangles and the uncovered part,
\begin{align*}
 |\langle W,L\rangle_*|
 &\le\sum_{R\in\mathcal R}|\widetilde W_R|_*\,|\widetilde X_RP_R|_*
                 +|V_\circ|_*\,|\widetilde X_\circ|_*+o(1)\\
 &\le r\sqrt{\mathcal B}+o(1),\qquad
 \mathcal B=\sum_{R\in\mathcal R}|\widetilde X_RP_R|_*^2+
                       |\widetilde X_\circ|_*^2 .
\end{align*}
By \eqref{ax28le:shortsum}, \eqref{ax28le:middlesum} and
\eqref{ax28le:remainder},
\[
 \mathcal B\le\frac{C_*\sqrt p}{n^2}+O(n^{-10/3})+o(1)
                         \ll n^{-3}+o(1).
\]

\proofstep{The coefficient in the lower bound}
Maximizing the quadratic in \(r\) in \eqref{ax28le:distance}
now gives
\begin{align*}
 u&\le\frac1{12n^2}+\big(\sqrt{\mathcal B}+O(n^{-2})\big)^2+o(1)\\
  &\le\frac1{12n^2}+\frac{C_*}{n^2}\sqrt{\frac{u}{1-\gamma}}
                           +O(n^{-10/3})+o(1).
\end{align*}
First \(u\ll n^{-2}+o(1)\) gives
\(u\le1/(12n^2)+O(n^{-3})+o(1)\).
Thus \(\sqrt u\le1/(\sqrt{12}\,n)+O(n^{-2})+o(1)\), and substitution
yields
\[
 u\le\frac1{12n^2}+\frac{C_*}{\sqrt{12}\,n^3}
                         +O(n^{-10/3}+\gamma n^{-3})+o(1).
\]
The left side of \eqref{ax28bg:criterion} equals \(u\).
The bound for \(\omega\) is independent of \(\theta\) after
the height limit. Apply Lemma~\ref{ax28bg:index}. As in that lemma, take
the height limit first, then let \(\theta\downarrow0\),
exhaust the height cutoff and let \(\gamma\downarrow0\).
Let \(b\uparrow1\) and divide by \(n\).
Finally, Cauchy--Schwarz and
\(\int_0^1(4+4z-z^2-2z^3/3)\,dz=11/2\) give
\[
 \frac{C_*}{\sqrt{12}}
 \le\frac{2\sqrt2+\sqrt{11}}{216}<0.02845 ,
\]
using \(\sqrt2<1.41422\) and \(\sqrt{11}<3.31663\).
This proves \eqref{ax28le:result}.
\end{proof}

\subsection{The common left singular subspace}\label{ax28si:section}
In this subsection, we complete the proof of
\eqref{ax28iv:intro}. We use the notation of
Proposition~\ref{ax28le:fixed}. In that proposition the
projection in \eqref{ax28le:weightedfour} could be chosen
separately on every rectangle. We now use the same left
singular subspace of \(Y\) for all of them.

We can therefore remove products of two shifts with total displacement
less than \(b\), up to strips of width \(O(b/m+\rho_T)\).
We also change the reflection weights. A shift of length
greater than \(b/2\) has negligible mass on the lower half
of the output interval. Thus on this half we can double
the weight of the intermediate shifts without affecting
the contribution removed from the longer ones.

Put \(a_0=1/3,\ h_0=1/2,\ \delta_0=h_0-a_0,\ \chi=99999/100000\).
We use two further constants \(\xi=2/5\) and \(\lambda=3/25\).
We increase the weight by \(\lambda\) for inputs in
\([0,b(h_0-\xi)]\) on the upper half of the output interval
and decrease it by the same amount on the reflected set.
For \(0\le s\le h_0\) set
\begin{align*}
 L_*(s)&=s_+^2/4+s_+^3/6,\qquad
 J_0(s)^2=\frac{19}{648}+(s^3-a_0^3)_+,\\
 J_*(s)^2&=J_0(s)^2+
 \frac{2\lambda+\lambda^2}{3}\ind_{\{s\ge\xi\}}(h_0^3-s^3)
 -\frac{2\lambda-\lambda^2}{3}(h_0^3-(s+\xi)^3)_+,\\
 B_*(s)&=\begin{cases}
  \chi L_*(a_0-s)+L_*(\delta_0),&s\le\delta_0,\\
  2L_*((h_0-s)/2)-(1-\chi)L_*(a_0-s),&s>\delta_0 ,
 \end{cases}\\
 B(s)&=B_*(s)-\lambda L_*(h_0-\xi-s),\qquad
 C_{\rm s}=\int_0^{h_0}J_*(s)\sqrt{1/12-B(s)}\,ds ,
\end{align*}
where \(L_*\) is defined on all of \(\mathbb R\) by the
same formula, and we take \(J_*(s)>0\). The expression
for \(B_*\) has a useful integral form,
\begin{align}
 B_*(s)&=\chi\int_{h_0}^1 z(a_0+h_0-s-z)_+\,dz\notag\\
 &\qquad+\int_{a_0}^{h_0}\int_{h_0}^{\min(h_0-s+y,1-y)}
                                    z\,dz\,dy .
 \label{ax28si:retained}
\end{align}
An integral with reversed endpoints in the second term
means zero. Indeed the second term equals
\(\int_{a_0}^{h_0} L_*'(\min(y-s,h_0-y))\,dy\).
Split at \((h_0+s)/2\) if this belongs to the interval.
The first term is \(\chi L_*(a_0-s)\), proving the identity.
Both integrals decrease with \(s\), so
\(B(s)\le B_*(s)\le B_*(0)<0.04167\).
The subtracted integral in \(B\) is part of the second term
of \eqref{ax28si:retained}, as we show below.

\begin{proposition}\label{ax28si:bound}
For each fixed \(F\) of degree \(n\ge2\) one has
\begin{equation}\label{ax28si:main}
 \liminf_{T\to\infty}\frac{N_{\rm orb}(T,F)}{N(T,F)}
 \ge\frac1n-\frac1{12n^3}-\frac{C_{\rm s}}{n^4}
                                  +O(n^{-13/3}),
 \qquad C_{\rm s}<0.02674313,
\end{equation}
with an absolute implied constant.
\end{proposition}

\begin{proof}
We use the reflection \( (x,t)\mapsto(b-t,b-x) \) of
\eqref{ax28le:preserve}. It suffices to take \(9/10<b<1\) and
\(m=30\lceil n^{2/3}/30\rceil\) in the subdivisions in
the proof of Proposition~\ref{ax28le:fixed}.
We recall that \(a=b/3,\ h=b/2\),
and the symbols \(o(1)\) below refer to the height limit with
all other parameters fixed. Put
\[
 q=\frac{\operatorname{rank}Q}{M_*},\qquad
 u=|W|_*^2,\qquad W=YQ,\qquad r=|W-H_1|_*,
 \qquad B_0=\frac{b^3}{12n^2}.
\]
We will bound \(q\) directly. In Lemma~\ref{ax28bg:index}
the two projections have equal rank, so the second deletion removes at most \(q M_*\). Hence an upper
bound for \(q\) with errors vanishing in the subsequent cutoff
limits can be used in place of the trace estimate divided by
\(1-\gamma\).

\proofstep{The polar factor}
We may suppose \(q\ge B_0\), since otherwise the desired
estimate already holds. Retaining \(b\) in the estimate of
\(|H_1|_*^2\), the distance identity and the rectangle estimates
of Proposition~\ref{ax28le:fixed} give
\begin{equation}\label{ax28si:near}
 (1-\gamma)q\le u\le B_0-r^2+O(r n^{-3/2})+o(1),
 \qquad |H_1|_*^2\le B_0+o(1).
\end{equation}
Indeed the integral of \(y(b-y)\) on \([h,b]\) is \(b^3/12\)
and only \(\mathcal B\ll n^{-3}+o(1)\) is needed in the
previous argument. Thus \(q\ll n^{-2}+o(1)\),
\(u\le B_0+O(n^{-3})+o(1)\), and
\[
 r\ll n^{-3/2}+\sqrt\gamma/n+o(1).
\]
Let \(V\) be the partial isometry in the polar decomposition
of \(W\), with initial space \(Q\) and final space \(Q'\).
For a singular value \(s\ge\sqrt{1-\gamma}\) one has
\((s-1)^2\le s^2-1+2\gamma\). Consequently
\[
 |W-V|_*^2\le u-q+2\gamma q,\qquad
 |V-H_1|_*\ll n^{-3/2}+\sqrt\gamma/n+o(1).
\]
In particular, writing \(e_0=n^{-5/2}+\sqrt\gamma/n^2\),
\begin{equation}\label{ax28si:replace}
 q=|V|_*^2=|H_1|_*^2+O(e_0)+o(1).
\end{equation}

\proofstep{Enlarging the output interval}
On \(a<x-t\le h\) put \(s=(h-t)/b,\ z=(x-h)/b\).
Reflection interchanges \(s,z\). We use
\[
 \Theta(x,t)=\begin{cases}
  2,&z<0,\\
  1+\lambda(\ind_{\{s\ge\xi\}}-\ind_{\{z\ge\xi\}}),
       &s,z\ge0,\\
  0,&s<0 .
 \end{cases}
\]
Keep \(\Theta=1\) elsewhere. Since \(s+z=(x-t)/b>0\)
on the indicated range, the cases are disjoint and the
two reflected weights add to two. Thus \eqref{ax28le:preserve}
still holds. Since \(30\mid m\), the endpoints \(a,h,h-b\xi\)
belong to the initial subdivision. On every intermediate
rectangle the weight depends only on the output and is at
most two, as required for \eqref{ax28le:weightedfour}.

For an initial interval \(J=[v,v+b/m]\) with \(v<h\) let
\[
 I=[a+\sup J,h+v],\qquad O=[0,a+v],\qquad
 d_J=1+\lambda\ind_{\{(h-v)/b>\xi\}} .
\]
Because the subdivision contains \(h-b\xi\), the strict
inequality at \(v\) gives the value of \(\ind_{\{s\ge\xi\}}\)
throughout the interior of \(J\).
For \(t\) in this interior put
\[
 D_J(x)=\Theta(x,t)\ind_I(x)+\chi\ind_O(x).
\]
Define
\[
 X_J=D_J^{1/2}\ind_I L_1\ind_J,\quad
 W_J=D_J^{1/2}W\ind_J,\quad
 P_J=\operatorname{proj}_{\operatorname{ran}(D_J^{1/2}V)} .
\]
Here \(I,O\) are disjoint and \(D_J\) is independent of \(t\).
On \(I\cap[h,b]\) we have
\(D_J(x)=d_J-\lambda\ind_{\{x\ge h+b\xi\}}\).
If \(d_J>1\), then \(O\subset[0,h)\) and \(x<h+b\xi\)
on \(I\) since \(v<h-b\xi<b\xi\).
We have \(P_JW_J=W_J\), and \(X_J\) vanishes on \(O\).
The initial rectangles with \(v\ge h\) have weight zero,
by the definition of \(\Theta\), so they can be omitted.

\proofstep{Removing part of the common subspace}
Let \(H_J\) be obtained from \(H_1\) as follows. Keep all its
terms on the interval \(O\), and on \(I\) keep the summand of
displacement \(z=y_d\) only where
\[
 z\le b-x+v-2\rho_T .
\]
Take zero elsewhere. Define
\[
 F_J=\min(1,D_J/d_J),\qquad
 A_J^*=P_J F_J^{1/2}V,\qquad A_{J,0}^*=F_J^{1/2}H_J,\qquad
 Z_J=P_J-A_J^* A_{J,0}.
\]
Then \(\|A_J\|\le1\) and \(A_JP_J=A_J\).
The multiplier \(F_J^{1/2}-d_J^{-1/2}D_J^{1/2}\)
vanishes on \([h,b]\). This normalization preserves the
contraction bound even where the new weight exceeds one.
Since \(d_J\ge1\), replacing \(D_J^{1/2}V\) by
\(d_J^{-1/2}D_J^{1/2}V\) preserves its range and does
not increase the approximation error.
Moreover \(|\ind_{[0,h)}H_1|_*=o(1)\), since only shifts
\(h<y_d\le h+\rho_T\) can contribute, by \eqref{ax28le:measure}.
Since \(P_JD_J^{1/2}V=D_J^{1/2}V\), it follows that
\begin{align*}
 |A_J^*-F_J^{1/2}H_1|_*
 &\le |F_J^{1/2}(V-H_1)|_*+
           |(\mathrm{Id}-P_J)F_J^{1/2}H_1|_*\\
 &\le(1+\sqrt2)|V-H_1|_*+o(1).
\end{align*}
By disjointness of the translates, replacing \(A_J^*\) by
\(F_J^{1/2}H_1\) in the pairing with \(A_{J,0}^*\) gives
\(|A_{J,0}|_*^2\). The error is \(O(e_0)+o(1)\) by
Cauchy--Schwarz and \(|A_{J,0}|_*\le |H_1|_*\).
Since
\(\operatorname{rank}P_J\le qM_*\), expansion gives
\begin{align}
 |Z_J|_*^2
 &\le q-2\operatorname{Re}\langle A_J,A_{J,0}\rangle_*
           +|A_{J,0}|_*^2\notag\\
 &\le |H_1|_*^2-|A_{J,0}|_*^2+O(e_0)+o(1)\notag\\
 &\le \frac{b^3}{n^2}\left(\frac1{12}-B((h-v)/b)\right)
                    +O(e_0+1/(mn^2))+o(1).
 \label{ax28si:deficit}
\end{align}
For the last inequality, put \(s=(h-v)/b\). For \(z\ge h\)
the remaining weight at displacement \(z\), up to a uniform
\(O(\rho_T)\) from the endpoints, is
\[
 b-z-\chi|O\cap[z,b]|-
 \int_{I\cap[z,b]\cap(-\infty,b+v-z]}F_J(x)\,dx .
\]
Indeed \(F_J=\chi\) on \(O\cap[h,b]\) whenever this set has
positive length. Integrating the squared translated kernel
first in the input variable gives the stated error. This
weight is continuous and nonnegative by disjointness and
\(F_J\le1\). Hence \eqref{ax28le:measure} applies to the
difference, without a lower bound on the retained terms.
We may enlarge the range to \([h,b]\) and then move the
lower endpoint of \(I\) to \(a+v\) in this majorizing
integral with an error \(O(1/(mn^2))\).

With \(F_J\) replaced by one on \(I\), the two subtractions
give \(b^3B_*(s)/n^2\) by \eqref{ax28si:retained}, using
\(y=(x-v)/b\) and scaling \(z\) by \(b\).
On \(I\cap[h,b]\) the actual multiplier \(F_J\) equals one
except when \(x\ge h+b\xi\), where it is \(1-\lambda\).
Indeed this exceptional range requires \(v\ge b\xi\), hence
\(d_J=1\). In scaled variables it is \(y\ge s+\xi\).
There \(1-y\le h_0-s+y\), as \(2\xi>h_0\).
The reduction in \(B_*(s)\) is therefore
\[
 \lambda\int_{s+\xi}^{h_0}
       \int_{h_0}^{1-y}z\,dz\,dy=\lambda L_*(h_0-s-\xi),
\]
with zero for an empty range. This proves \eqref{ax28si:deficit}.

\proofstep{The separated ratios}
We claim
\begin{equation}\label{ax28si:small}
 \sum_J |A_{J,0} X_J|_*^2\ll n^{-4}+o(1).
\end{equation}
In a nonzero term with displacements \(z\) from \(H_J\) and
\(y\) from \(L_1\), the common output \(x\) belongs to \(I\).
Its input \(t\in J\) gives \(y\le x-v+\rho_T\). Thus \(y+z\le b\).
We explain why this also separates the different ratios in
the square, where the cross products use opposite pairs.
For pairs \(y,z\) and \(y',z'\) with overlapping kernels one has
\(|(y-z)-(y'-z')|\le4\rho_T\). Hence
\[
 y+z',\ y'+z\le \tfrac12(y+z+y'+z')+2\rho_T\le b+2\rho_T .
\]
The corresponding two integers are at most \(T^{b+2\rho_T}\).
If unequal, their normalized logarithms differ by more than
\(4\rho_T\) for all large \(T\), a contradiction. For distinct
prime bases each ratio therefore determines the pair. Terms
from a common base give \(o(1)\) after squaring by the
fourth moment estimate for a common prime base in the proof
of \eqref{ax28le:four}.

Use there the union of the two
sets of indices for \(V_p\), with multipliers bounded by
an absolute constant since
\(A_{J,0}X_J=H_J^*\sqrt{F_JD_J}\ind_I L_1\ind_J\)
and \(\sqrt{F_JD_J}\le\sqrt2\). There is no equal-index
term as \(y\le h<z\).
For the remaining pairs, contractivity of a single translate
restricted in the output and the squared norm bound \(|J|\)
for a translate on the interval of integration \(J\) give
\[
 |A_{J,0}X_J|_*^2
 \ll |J|\left(\sum_d|c_d|^2\right)^2+o(1)
 \ll |J|n^{-4}+o(1).
\]
This proves \eqref{ax28si:small}, since \(m\) is fixed in the
height limit.

\proofstep{The fourth moment}
Write \(\mathcal T=\sum_J |P_J X_J|_*^2\). Since
\(|A_JX_J|_*\le |P_J X_J|_*\), the definition of \(Z_J\) and
\eqref{ax28si:small} give
\begin{equation}\label{ax28si:test}
 \mathcal T\le\sum_J
        M_*^{-1}|\operatorname{tr}(Z_J X_JX_J^*)|
            +O(n^{-2}\sqrt{\mathcal T})+o(1).
\end{equation}
Here \(\mathcal T\) is bounded as the sum of the squared norms
of the restricted \(L_1\) kernels with weights at most two.
To estimate the trace use the polar decomposition
\(X_J=U_J(X_J^*X_J)^{1/2}\), and test \(X_J^*X_J\) against
\(U_J^*Z_JU_J\). This step keeps the shorter side \(J\) on
the input in the off-diagonal bound. The testing operator
has normalized Hilbert--Schmidt norm at most \(|Z_J|_*\)
and trace norm divided by \(M_*\) at most
\[
 M_*^{-1}\|Z_J\|_1\le q+|A_J|_* |A_{J,0}|_*
                         \ll n^{-2}+o(1).
\]
In the proof of \eqref{ax28le:weightedfour} the diagonal
of \(X_J^*X_J\) has operator norm \(O(n^{-2})+o(1)\).
The remaining part has normalized Hilbert--Schmidt norm
at most \(n^{-2}\|D_J F_{I,J}\|_{L^2}+o(1)\).
Consequently the sum in \eqref{ax28si:test} is at most
\[
 n^{-2}\sum_J |Z_J|_*\,\|D_JF_{I,J}\|_{L^2}
                   +O(m n^{-4})+o(1).
\]
By the triangle inequality in \(L^2(dx)\) as in
\eqref{ax28le:constant} we have
\[
 \|D_J F_{I,J}\|_{L^2}
 \le b^{3/2}\int_J J_*((h-t)/b)\,dt .
\]
Indeed for \(s=(h-t)/b\) and \(y=(x-t)/b\), the
multiplier on the intermediate range is
\[
 D(s,y)=\begin{cases}
 2,&y<s,\\
 1+\lambda(\ind_{\{s\ge\xi\}}-\ind_{\{y\ge s+\xi\}}),&y\ge s.
 \end{cases}
\]
With \(\lambda=0\) the integral of \(y^2D(s,y)^2\) from
\(a_0\) to \(h_0\) is \(J_0(s)^2\).
For \(s\ge\xi\) the change is \(2\lambda+\lambda^2\)
in the squared multiplier on \(s\le y\le h_0\).
For \(s\le h_0-\xi\) it is \(-2\lambda+\lambda^2\)
on \(s+\xi\le y\le h_0\). Thus the integral is precisely
\(J_*(s)^2\) in all cases. The function \(J_*\) is bounded
and piecewise Lipschitz, with a possible jump at \(\xi\).
Only \(\sqrt{1/12-B}\) is replaced by an endpoint value in
the sum below. It is Lipschitz by the formula for \(B\)
and \(1/12-B(s)\ge1/12-B_*(0)>1/25\).
Hence \(\sqrt{X+E}\le\sqrt X+E/(2\sqrt X)\)
applied to \eqref{ax28si:deficit} gives
\[
 |Z_J|_*\le\frac{b^{3/2}}n\sqrt{\frac1{12}-B((h-v)/b)}
   +O\big(ne_0+1/(mn)\big)+o(1),
\]
so the error is linear in \(e_0\) and \(1/m\).
This and the Riemann sum bound give
\[
 \mathcal T\le\frac{b^4 C_{\rm s}}{n^3}
  +O(n^{-10/3}+\sqrt\gamma\,n^{-3}+n^{-2}\sqrt{\mathcal T})
  +o(1).
\]
First this gives \(\mathcal T\ll n^{-3}+o(1)\), and substitution
absorbs \(n^{-2}\sqrt{\mathcal T}\) into the other errors.

\proofstep{The shorter displacements}
On each initial rectangle use
\(\langle W_J,X_J\rangle_*=\langle W_J,P_JX_J\rangle_*\).
The additional rectangles \(O\times J\) are disjoint
in the second variable \(t\). They lie in \(x-t\le a\),
where \(H_1\) vanishes for large \(T\). Since \(D_J=\chi\) on \(O\), their total contribution to the
squared distance is at most
\[
 \frac{\chi}{M_*}\iint_{\substack{0\le x,t\le b\\x-t\le a}}
                  |W(x,t)|^2\,dx\,dt .
\]
Split the uncovered part at \(x-t=a\). On the side
\(x-t\le a\), including the rectangles of \(\mathcal R_0\),
multiply the distance factor in Cauchy--Schwarz by
\(\sqrt{1-\chi}\) and the test factor by its reciprocal.
Keep the old factors on \(x-t>a\) outside the initial
rectangles. Thus the sum of the squared distance factors
is still at most \(r^2+o(1)\). Indeed, writing
\(D_-=\{(x,t)\in[0,b]^2:x-t\le a\}\), the combined
contribution on this set is at most
\[
 \frac{1-\chi}{M_*}\iint_{D_-}|W|^2+
 \frac{\chi}{M_*}\sum_J\iint_{O\times J}|W|^2
 \le\frac1{M_*}\iint_{D_-}|W-H_1|^2 .
\]
The reciprocal factor in the squared test norms is the
absolute constant \(1/(1-\chi)=100000\).

As in
Proposition~\ref{ax28le:fixed} the overlap with \(H_1\)
on \(x-t\le h\) has squared norm \(o(1)\).
The sum of
the squared test factors outside the initial rectangles
remains \(O(n^{-10/3})+o(1)\) by \eqref{ax28le:shortsum},
the bound \(O(mp+\sqrt{p/m})/n^2\) for the new rectangles
in \eqref{ax28le:middlesum}, and \eqref{ax28le:remainder}.
We have obtained
\[
 |\langle W,L\rangle_*|
    \le r\left(\frac{b^4 C_{\rm s}}{n^3}
            +O(n^{-10/3}+\sqrt\gamma\,n^{-3})\right)^{1/2}
             +o(1).
\]
Maximizing the quadratic in \(r\) in
\eqref{ax28le:distance}, with the term \(B_0\) retained,
now gives
\[
 (1-\gamma)q\le u\le
 \frac{b^3}{12n^2}+\frac{b^4 C_{\rm s}}{n^3}
           +O(n^{-10/3}+\sqrt\gamma\,n^{-3})+o(1).
\]
The resulting upper bound for \(q\) also holds if \(q<B_0\).
Apply the dimension estimate as at the start of the proof,
take the cutoff limits there, then let \(b\uparrow1\) and
divide by \(n\).

\proofstep{The coefficient}
Put \(s_i=i/240\) for \(0\le i\le120\) and
\[
 A_i=\int_{s_{i-1}}^{s_i}J_*(s)^2\,ds,\qquad
 B_i=\int_{s_{i-1}}^{s_i}(1/12-B(s))\,ds .
\]
All breakpoints \(1/10,1/6,1/3,2/5\) are subdivision
points. On each open interval integrate the polynomial
there, using the one-sided values at its ends. By
Cauchy--Schwarz and integer comparison,
\[
 C_{\rm s}\le\sum_{i=1}^{120}\sqrt{A_iB_i}
 <10^{-12}\sum_{i=1}^{120}
    \left(1+\lfloor\sqrt{10^{24}A_iB_i}\rfloor\right)
 =0.026743129893<0.02674313 .
\]
This proves \eqref{ax28si:main} and \eqref{ax28iv:intro}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ax28uo:main}]
For \eqref{ax28uo:uniform} use Table~\ref{tab:individualweights}
and Section~\ref{ax28gv:section} for \(2\le n\le19\), and
Proposition~\ref{ax28iv:mainuniform} for \(n\ge20\). The estimate
\eqref{ax28uo:fixed} is proved in Section~\ref{ax28uo:section},
and \eqref{ax28iv:intro} is Proposition~\ref{ax28si:bound}.
\end{proof}

\medskip
\noindent Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA\\
Email address: \href{mailto:liu2053@purdue.edu}{\texttt{liu2053@purdue.edu}}

\end{document}